\documentclass[10pt,reqno]{extarticle}
\usepackage[a4paper,hmargin=1in,vmargin=27mm,includefoot]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{amsthm}
\usepackage{needspace}
\usepackage{enumerate}
\usepackage{float}
\usepackage{graphicx}
\usepackage{array}
\usepackage{longtable}
\usepackage[pdfusetitle,hidelinks]{hyperref}

\allowdisplaybreaks[1]
\makeatletter
\AddToHook{cmd/deferred@thm@head/after}{\leavevmode}
\AddToHook{env/enumerate/begin}{\@beginparpenalty=\@M}
\AddToHook{env/Thm/begin}{\@beginparpenalty=7500}
\AddToHook{env/Cor/begin}{\@beginparpenalty=7500}
\AddToHook{env/Lem/begin}{\@beginparpenalty=7500}
\AddToHook{env/Prop/begin}{\@beginparpenalty=7500}
\AddToHook{env/Conj/begin}{\@beginparpenalty=7500}
\makeatother
\newtheorem{Thm}{Theorem}[section]
\newtheorem{Lem}[Thm]{Lemma}
\newtheorem{Prop}[Thm]{Proposition}
\newtheorem{Cor}[Thm]{Corollary}

\newtheorem{Conj}[Thm]{Conjecture}

\DeclareFontEncoding{OT2}{}{}
\DeclareFontSubstitution{OT2}{cmr}{m}{n}
\DeclareFontFamily{OT2}{cmr}{\hyphenchar\font45 }
\DeclareFontShape{OT2}{cmr}{m}{n}{
<5><6><7><8><9>gen*wncyr
<10><10.95><12><14.4><17.28><20.74><24.88>wncyr10}{}
\DeclareFontShape{OT2}{cmr}{b}{n}{
<5><6><7><8><9>gen*wncyb
<10><10.95><12><14.4><17.28><20.74><24.88>wncyb10}{}
\DeclareMathAlphabet{\mathcyr}{OT2}{cmr}{m}{n}
\DeclareMathAlphabet{\mathcyb}{OT2}{cmr}{b}{n}
\SetMathAlphabet{\mathcyr}{bold}{OT2}{cmr}{b}{n}

\DeclareMathOperator{\rel}{rel}
\DeclareMathOperator{\rot}{rot}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\cyc}{cyc}
\DeclareMathOperator{\dep}{dep}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\height}{ht}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\fr}{fr}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Res}{Res}

\newcommand{\F}[5]{{}_{#1}F_{#2}\left[\begin{matrix}#3\\#4\end{matrix};#5\right]}

\newcommand{\EF}[5]{{}_{#1}^{}F_{#2}^{\calE}\left[\begin{matrix}#3\\#4\end{matrix};#5\right]}
\newcommand{\GF}[5]{{}_{#1}^{}F_{#2}^{\calG}\left[\begin{matrix}#3\\#4\end{matrix};#5\right]}
\newcommand{\ECF}[5]{{}_{#1}^{}F_{#2}^{\calEC}\left[\begin{matrix}#3\\#4\end{matrix};#5\right]}
\newcommand{\GCF}[5]{{}_{#1}^{}F_{#2}^{\calGC}\left[\begin{matrix}#3\\#4\end{matrix};#5\right]}
\newcommand{\ECFN}[5]{{}_{#1}^{}F_{#2}^{\calEC,N}\left[\begin{matrix}#3\\#4\end{matrix};#5\right]}
\newcommand{\GCFN}[5]{{}_{#1}^{}F_{#2}^{\calGC,N}\left[\begin{matrix}#3\\#4\end{matrix};#5\right]}
\newcommand{\BH}[4]{{}_{#1}H_{#1}\left[\begin{matrix}#2\\#3\end{matrix};#4\right]}
\newcommand{\EH}[4]{{}_{#1}H_{#1}^{\calE,+}\left[\begin{matrix}#2\\#3\end{matrix};#4\right]}
\newcommand{\GH}[4]{{}_{#1}H_{#1}^{\calG}\left[\begin{matrix}#2\\#3\end{matrix};#4\right]}
\newcommand{\ECH}[4]{{}_{#1}H_{#1}^{\calEC}\left[\begin{matrix}#2\\#3\end{matrix};#4\right]}
\newcommand{\GCH}[4]{{}_{#1}H_{#1}^{\calGC}\left[\begin{matrix}#2\\#3\end{matrix};#4\right]}
\newcommand{\ECHN}[4]{{}_{#1}H_{#1}^{\calEC,N}\left[\begin{matrix}#2\\#3\end{matrix};#4\right]}
\newcommand{\GCHN}[4]{{}_{#1}H_{#1}^{\calGC,N}\left[\begin{matrix}#2\\#3\end{matrix};#4\right]}

\newcommand{\GHp}[4]{{}_{#1}^{}H_{#1}^{\calG,+}\left[\begin{matrix}#2\\#3\end{matrix};#4\right]}

\newcommand{\Q}[5]{{}_{#1}\phi_{#2}\left[\begin{matrix}#3\\#4\end{matrix};#5\right]}
\newcommand{\BQ}[4]{{}_{#1}\psi_{#1}\left[\begin{matrix}#2\\#3\end{matrix};#4\right]}
\newcommand{\CC}{\mathbb{C}}

\newcommand{\EE}{\mathbb{E}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\LL}{\mathbb{L}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\MM}{\mathbb{M}}
\newcommand{\OO}{\mathbb{O}}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\renewcommand{\SS}{\mathbb{S}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\bk}{\boldsymbol{k}}
\newcommand{\bl}{\boldsymbol{l}}
\newcommand{\bh}{\boldsymbol{h}}

\newcommand{\bN}{\boldsymbol{N}}

\newcommand{\block}{\mathrm{bl}}
\newcommand{\sblock}{\overline{\mathrm{bl}}}
\newcommand{\alt}{\mathrm{alt}}
\newcommand{\alg}{\mathrm{alg}}
\newcommand{\sh}{\mathbin{\mathcyr{sh}}}
\newcommand{\up}{\uparrow}
\newcommand{\down}{\downarrow}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calEC}{\mathcal{EC}}
\newcommand{\calEK}{\mathcal{EK}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calG}{\mathcal{G}}
\newcommand{\calGA}{\mathcal{GA}}
\newcommand{\calGC}{\mathcal{GC}}
\newcommand{\calGK}{\mathcal{GK}}
\newcommand{\calGQ}{\mathcal{GQ}}
\newcommand{\calGQC}{\mathcal{GQC}}
\newcommand{\calGRS}{\mathcal{GRS}}
\newcommand{\calGS}{\mathcal{GS}}
\newcommand{\calQA}{\mathcal{QA}}
\newcommand{\calQC}{\mathcal{QC}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calI}{\mathcal{I}}

\newcommand{\calK}{\mathcal{K}}

\newcommand{\calM}{\mathcal{M}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calQ}{\mathcal{Q}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calRS}{\mathcal{RS}}
\newcommand{\calX}{\mathcal{X}}
\newcommand{\calY}{\mathcal{Y}}
\newcommand{\calZ}{\mathcal{Z}}
\newcommand{\frakd}{\mathfrak{d}}
\newcommand{\frakl}{\mathfrak{l}}
\newcommand{\frakm}{\mathfrak{m}}
\newcommand{\frakH}{\mathfrak{H}}
\newcommand{\frakR}{\mathfrak{R}}
\newcommand{\frakX}{\mathfrak{X}}
\newcommand{\stir}[2]{\genfrac{\{}{\}}{0pt}{}{#1}{#2}}
\newcommand{\CT}{\mathrm{CT}}
\newcommand{\KZ}{\mathrm{KZ}}
\newcommand{\corr}{\mathrm{corr}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\eo}{\mathrm{eo}}
\renewcommand{\oe}{\mathrm{oe}}
\newcommand{\od}{\mathrm{od}}
\newcommand{\rod}{\mathrm{rod}}
\newcommand{\rec}{\mathrm{rec}}
\newcommand{\com}{\mathrm{com}}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\jump}{\mathrm{jump}}

\newcommand{\bsh}{\,\widetilde{\sh}\,}
\newcommand{\ish}{\,\overline{\sh}\,}
\newcommand{\hsh}{\,\widehat{\sh}\,}
\newcommand{\hast}{\,\widehat{*}\,}
\renewcommand{\Re}{\mathrm{Re}}
\renewcommand{\Im}{\mathrm{Im}}
\begin{document}

\title{Multiple Eisenstein series and their\texorpdfstring{\\}{ }elliptic, cyclotomic, and symmetric analogues}
\author{Takumi Maesaka}
\date{}

\begingroup
\renewcommand{\thefootnote}{}
\footnotetext[0]{%
}
\endgroup

\maketitle

\begin{abstract}
We introduce elliptic diamond series as a common generalization of the Eisenstein analogues of two-variable multiple zeta values and their finite-sum counterparts.
Using the connected sum method, we prove a Kaneko--Xu--Yamamoto-type identity and derive several families of relations, including duality, derivation relations, and an Ohno--Zagier-type relation.
We extend multiple Eisenstein series to all admissible indices and show that they coincide with the multiple Eisenstein diamond series of Bachmann--Kanno--Maesaka.
We derive the Fourier expansions of these series and prove the harmonic relation and the differentiation formula conjectured by these authors.
We also establish summation and transformation formulas for Eisenstein analogues of hypergeometric and bilateral hypergeometric series.
Finally, we construct cyclotomic and symmetric analogues of multiple Eisenstein series and prove a Kaneko--Zagier-type theorem relating them.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:introduction}

Suppose that $\Im(\tau)>0$ and set $\ZZ(\tau):=\ZZ+\ZZ\tau$. Writing each lattice point as $\omega=m\tau+n\in\ZZ(\tau)$, we order the lattice points by the lexicographic order $\prec$ on the pairs $(m,n)$. Set $\ZZ_+(\tau):=\{\omega\in\ZZ(\tau);0\prec\omega\}$. An \emph{index} is a finite sequence of positive integers. We say that an index has \emph{maximal height} if all its components are at least $2$. Gangl--Kaneko--Zagier~\cite{gkz} introduced multiple Eisenstein series in depth $2$. Bachmann~\cite{bac6} extended the definition to arbitrary depth and obtained the Fourier expansion (see also~\cite{bac4}). We recall the definition of multiple Eisenstein series following Bachmann--Tasaka~\cite[Definition~2.1]{bt}. For an index $\bk=(k_1,\dots,k_r)$ of maximal height, the multiple Eisenstein series is defined by
\[
G(\bk)(\tau):=\lim_{N\to\infty}\sum_{\substack{0\prec\omega_1\prec\cdots\prec \omega_r\prec N\tau\\\omega_1,\dots,\omega_r\in\ZZ(\tau)}}\frac 1{\omega_1^{k_1}\cdots \omega_r^{k_r}}.
\]
For consistency, we write $\zeta_\calG:=G$ throughout this paper.

\subsection{Multiple Eisenstein series and their extensions}\label{subsec:intro_eisen}

An index is \emph{admissible} if it is empty or its last component is at least $2$. For an admissible index $\bk=(k_1,\dots,k_r)$, the multiple zeta value is given by
\[
\zeta(\bk):=\sum_{0<n_1<\cdots<n_r}\frac 1{n_1^{k_1}\cdots n_r^{k_r}}.
\]
The Fourier expansion of multiple Eisenstein series implies that, for every index $\bk$ of maximal height,
\[
\lim_{\tau\to i\infty}\zeta_\calG(\bk)(\tau)=\zeta(\bk).
\]
As in the case of multiple zeta values, for indices $\bk,\bl$ of maximal height we also have the harmonic relation
\[
\zeta_{\calG}(\bk)\zeta_\calG(\bl)=\zeta_\calG(\bk*\bl),
\]
where $*$ denotes the harmonic product of indices. Many other families of relations are known for multiple zeta values, including duality, the regularized double shuffle relations, the derivation relations, the Ohno--Zagier relation, and Kawashima's relation. A difficulty in formulating analogues for multiple Eisenstein series is that many of these relations involve indices with components equal to $1$. Several extensions of multiple Eisenstein series to indices containing $1$ have already been studied. Bachmann--Tasaka~\cite{bt} expressed the Fourier expansion of multiple Eisenstein series in terms of Goncharov's coproduct and used this expression to introduce the shuffle regularization of multiple Eisenstein series. Bachmann~\cite{bac,bac5} introduced the harmonic regularization by regularizing multitangent functions.

Hirose--Maesaka--Seki--Watanabe~\cite{hmsw} introduced an operator $\calD$ on admissible indices. For every admissible index $\bk$, they proved that the image $\calD(\bk)$ is a $\ZZ$-linear combination of indices of maximal height, each of the same weight as $\bk$, and that
\[
\zeta(\bk)=\zeta(\calD(\bk)).
\]
This is called the Drop1 relation. Using this operator, Bachmann--Kanno--Maesaka~\cite[Definition~5.4]{bkm} introduced the multiple Eisenstein diamond series for an admissible index $\bk$ by
\[
G^{\diamondsuit}(\overleftarrow{\bk}):=\zeta_\calG(\calD(\bk)).
\]
Our convention for the order of the components of an index is the reverse of that in~\cite{bkm}. We therefore use the index $\overleftarrow{\bk}$ obtained by reversing the order of the components of $\bk$. It follows from the definition that
\[
\lim_{\tau\to i\infty}G^{\diamondsuit}(\overleftarrow{\bk})(\tau)=\zeta(\bk).
\]
In~\cite{bkm}, the authors asked whether $G^\diamondsuit$ admits a lattice sum representation that does not involve the operator $\calD$. They also conjectured a harmonic relation and a differentiation formula for this series. In Section~\ref{sec:eisen}, we use multitangent functions to extend $\zeta_\calG$ to all admissible indices and prove the following theorem.

\begin{Thm}[Proposition~\ref{prop:zeta_g_harmonic}, Theorems~\ref{thm:zeta_reg_duality}, \ref{thm:eisen_drop1}, \ref{thm:diff}]\label{thm:zeta_g}
For admissible indices $\bk,\bl$, the following assertions hold.
\begin{enumerate}[(i)]
\item The harmonic relation
\[
\zeta_\calG(\bk)\zeta_\calG(\bl)=\zeta_\calG(\bk*\bl).
\]
\item Duality
\[
\zeta_\calG(\bk)=\zeta_\calG(\bk^\dagger).
\]
\item The Drop1 relation
\[
\zeta_\calG(\bk)=\zeta_\calG(\calD(\bk)).
\]
\item The differentiation formula
\[
2\pi i\frac{d}{d\tau}\zeta_\calG(\bk)=\zeta_\calG(\bk\sh(2)-\bk*(2)).
\]
\end{enumerate}
\end{Thm}

Here $\bk^\dagger$ is the dual index of $\bk$, and $\sh$ is the shuffle product of indices. In particular, (iii) implies that, for every admissible index $\bk$,
\[
\zeta_\calG(\bk)=G^\diamondsuit(\overleftarrow{\bk}).
\]
Thus our definition of $\zeta_{\calG}$ gives a representation of $G^\diamondsuit$ that does not involve the operator $\calD$. Moreover, (i) and (iv) prove the first two parts of the conjecture of Bachmann--Kanno--Maesaka~\cite[Conjecture~5.5 (i), (ii)]{bkm}, respectively. Using the Fourier expansion of multiple Eisenstein series and derivations on motivic multiple zeta values, we also obtain the following result on the algebraic structure of multiple Eisenstein series.
\begin{Thm}[Theorem~\ref{thm:eisen_polynomial}]
The graded $\QQ$-algebra $\calZ_{\calG}$ of multiple Eisenstein series is a polynomial ring over the algebra of level-$1$ quasimodular forms
\[
\widetilde{\calM}=\QQ[\zeta_\calG(2),\zeta_\calG(4),\zeta_\calG(6)].
\]
\end{Thm}
We also give the Fourier expansion of multiple Eisenstein series for arbitrary admissible indices and establish, among other results, derivation relations, an Ohno--Zagier-type relation, a cyclic sum formula, and a Kawashima-type relation.

\subsection{Two-variable multiple Eisenstein series and their elliptic analogues}\label{subsec:intro_2var_eisen}

To derive the families of relations for multiple Eisenstein series described in the preceding subsection, we introduce Eisenstein analogues of both the two-variable multiple zeta values and their finite-sum analogues studied in our earlier work~\cite{ma3}.
For an admissible index $\bk$, the two-variable multiple zeta value $\xi(\bk|x,y)$ generalizes the multiple zeta value in the sense that
\[
\lim_{x\to i\infty}\lim_{y\to i\infty}\xi(\bk|x,y)=\zeta(\bk).
\]
Duality for multiple zeta values extends to two-variable multiple zeta values in the form
\[
\xi(\bk|x,y)=\xi(\bk^\dagger|y,x).
\]
As a finite-sum analogue of $\xi(\bk|x,y)$, we introduced $\xi_N^\diamondsuit(\bk|x)$ for a positive integer $N$ and an admissible index $\bk$. This analogue also satisfies a duality relation,
\[
\xi_N^\diamondsuit(\bk|x)=\xi_N^\diamondsuit(\bk^\dagger|1-x-N)
\]
(see~\cite[Theorems~2.12 and 6.7]{ma3}). In Section~\ref{subsec:2var_eisen} of the present paper, we introduce the Eisenstein analogue $\xi_\calG(\bk|x,y)(\tau)$ of the two-variable multiple zeta value. It satisfies
\[
\lim_{\tau\to i\infty}\xi_\calG(\bk|x,y)(\tau)=\xi(\bk|x,y).
\]
For example, for an integer $k$ greater than or equal to $2$, put
\[
\zeta_{\calG}(k|x)(\tau):=\lim_{N\to\infty}\sum_{\substack{0\preceq \omega\prec N\tau\\\omega\in\ZZ(\tau)}}\frac 1{(\omega+x)^k}.
\]
Then in depth $1$ we have
\[
\xi_\calG(k|x,y)=\zeta_\calG(k)+(-1)^{k-1}\zeta_\calG(k|x)-\zeta_\calG(k|y)+(-1)^k\zeta_\calG(k|x+y).
\]
In Section~\ref{subsec:eisen_isom}, we extend the finite-sum analogue $\xi_N^\diamondsuit(\bk|x)$ to the Eisenstein setting. For $\Omega\in\ZZ_+(\tau)$, we denote the resulting series by $\xi_{\calG,\Omega}^\diamondsuit(\bk|x)(\tau)$. For a positive integer $N$, we have
\[
\xi_{\calG,N}^\diamondsuit(\bk|x)(\tau)=\xi_{N}^\diamondsuit(\bk|x),
\]
and we also have
\[
\xi_{\calG,\tau}^\diamondsuit(\bk|x)(\tau)=\xi(\bk|x,1-x-\tau).
\]
Thus $\xi_{\calG,\Omega}^{\diamondsuit}(\bk|x)$ is a common generalization of two-variable multiple zeta values and their finite-sum analogues. It is therefore natural to seek a common generalization of the two series
\[
\xi_\calG(\bk|x,y),\quad \xi_{\calG,\Omega}^{\diamondsuit}(\bk|x).
\]
In Section~\ref{subsec:ellip_diamond}, we introduce an elliptic analogue as follows. Suppose that $1,\tau,\sigma$ are linearly independent over $\QQ$ and set $\ZZ(\tau,\sigma):=\ZZ+\ZZ\tau+\ZZ\sigma$. Writing each element as $l\sigma+m\tau+n$, we order the elements by the lexicographic order $\prec$ on the triples $(l,m,n)$ and put
\[
\ZZ_+(\tau,\sigma):=\{\omega\in\ZZ(\tau,\sigma);0\prec\omega\}.
\]
For $\Omega\in\ZZ_+(\tau,\sigma)$ and an admissible index $\bk$, we introduce the elliptic diamond series $\xi_{\calE,\Omega}^{\diamondsuit}(\bk|x)(\tau,\sigma)$. For $\Omega\in\ZZ_+(\tau)$, it satisfies
\[
\xi_{\calE,\Omega}^{\diamondsuit}(\bk|x)(\tau,\sigma)=\xi_{\calG,\Omega}^{\diamondsuit}(\bk|x)(\tau),
\]
while for $\Omega=\sigma$ we have
\[
\xi_{\calE,\sigma}^{\diamondsuit}(\bk|x)(\tau,\sigma)=\xi_\calG(\bk|x,1-x-\sigma)(\tau).
\]
Using the connected sum method of Seki--Yamamoto~\cite{sy}, we prove a Kaneko--Xu--Yamamoto-type identity for elliptic diamond series (Theorem~\ref{thm:kxy}). This identity yields several families of relations. One example is the following duality theorem.

\begin{Thm}[Theorem~\ref{thm:duality}]
For $\Omega\in\ZZ_+(\tau,\sigma)$ and every admissible index $\bk$, we have
\[
\xi_{\calE,\Omega}^{\diamondsuit}(\bk|x)=\xi_{\calE,\Omega}^{\diamondsuit}(\bk^\dagger|1-x-\Omega).
\]
\end{Thm}

Taking $\Omega=\sigma$ in this theorem and replacing $\sigma$ by $1-x-y$, we obtain the duality relation for two-variable multiple Eisenstein series
\[
\xi_\calG(\bk|x,y)=\xi_\calG(\bk^\dagger|y,x).
\]
In Section~\ref{sec:1var_eisen}, we introduce the one-variable multiple Eisenstein series
\[
\xi_\calG(\bk|x),\quad \lambda_\calG(\bk|x).
\]
They arise from two-variable multiple Eisenstein series by taking the limits
\begin{align*}
\lim_{y\to i\infty}\xi_\calG(\bk|x,y)&=\xi_\calG(\bk|x)\\
\lim_{y\to i\infty}\xi_\calG(\bk|y,x)&=\lambda_\calG(\bk|x).
\end{align*}
Taking limits in the duality relation for two-variable multiple Eisenstein series therefore gives
\[
\xi_\calG(\bk|x)=\lambda_\calG(\bk^\dagger|x).
\]
Moreover, in Proposition~\ref{prop:zeta_limit} we prove that
\[
\lim_{x\to i\infty}\xi_\calG(\bk|x)=\lim_{x\to i\infty}\lambda_\calG(\bk|x)=\zeta_\calG(\bk).
\]
Thus letting $x\to i\infty$ in the preceding duality relation gives Theorem~\ref{thm:zeta_g}~(ii). In Section~\ref{sec:1var_eisen} we also introduce, for $\Omega\in\ZZ_+(\tau)$, a series satisfying
\[
\zeta_{\calG,\Omega}^{\diamondsuit}(\bk)=\lim_{x\to i\infty}\xi_{\calG,\Omega}^{\diamondsuit}(\bk|x).
\]
This series $\zeta_{\calG,\Omega}^{\diamondsuit}(\bk)$ is an Eisenstein analogue of $\zeta_N^{\diamondsuit}(\bk)$, which was introduced by Hirose--Maesaka--Seki--Watanabe~\cite{hmsw}. In Proposition~\ref{prop:zeta_limit} we also prove that
\[
\lim_{N\to\infty}\zeta_{\calG,N\tau}^{\diamondsuit}(\bk)=\zeta_{\calG}(\bk).
\]
In Section~\ref{subsec:drop1} we also establish the identity
\[
\zeta_{\calG,\Omega}^{\diamondsuit}(\bk)=\zeta_{\calG,\Omega}^{\diamondsuit}(\calD(\bk))
\]
(Corollary~\ref{cor:drop1}). Taking the same limit as above gives Theorem~\ref{thm:zeta_g}~(iii).

\subsection[An Ohno--Zagier-type relation and Eisenstein analogues of hypergeometric series]{An Ohno--Zagier-type relation and\\Eisenstein analogues of hypergeometric series}\label{subsec:intro_hypergeometric}

As another example of the families of relations obtained in this paper, we describe an Ohno--Zagier-type relation. We define the weight, depth, and height of an index $\bk=(k_1,\dots,k_r)$, respectively, by
\begin{align*}
\wt(\bk)&:=k_1+\dots+k_r\\
\dep(\bk)&:=r\\
\height(\bk)&:=\#\{i\in\{1,\dots,r\};k_i\geq 2\}.
\end{align*}
For nonnegative integers $k,r,s$, let $I_0(k,r,s)$ be the set of all admissible indices of weight $k$, depth $r$, and height $s$. Ohno--Zagier~\cite{oza} showed that the sum of multiple zeta values of fixed weight, depth, and height can be expressed as a polynomial in Riemann zeta values and gave an explicit formula for the generating function of these sums. If $\alpha+\beta=u+v,\alpha\beta=w$, their formula gives, in the ring of formal power series in $u,v,w$,
\[
\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\zeta(\bk)\right)u^{k-r-s}v^{r-s}w^{s-1}=\frac 1{uv-w}\left(1-\frac{\Gamma(1-u)\Gamma(1-v)}{\Gamma(1-\alpha)\Gamma(1-\beta)}\right).
\]
This is called the Ohno--Zagier relation. To state its Eisenstein analogue, we set $q=e^{2\pi i\tau}$ and define an Eisenstein analogue of the gamma function by
\[
\Gamma_\calG(a)(\tau):=\Gamma(a)\prod_{0<n}\frac{1-q^n}{1-e^{2\pi ia}q^n}.
\]
It satisfies
\[
\lim_{\tau\to i\infty}\Gamma_\calG(a)(\tau)=\Gamma(a).
\]
We obtain the following result.
\begin{Thm}[Theorem~\ref{thm:zeta_ohno-zagier}~(i)]\label{thm:intro_ohno-zagier}
Suppose that $\alpha+\beta=u+v,\alpha\beta=w$. Then, in the ring of formal power series in $u,v,w$, we have
\[
\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\zeta_\calG(\bk)\right)u^{k-r-s}v^{r-s}w^{s-1}=\frac 1{uv-w}\left(1-\frac{\Gamma_\calG(1-u)\Gamma_\calG(1-v)}{\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)}\right).
\]
\end{Thm}

By Lemma~\ref{lem:gamma_expansion}~(i), we have
\[
\frac{\Gamma_\calG(1-u)\Gamma_\calG(1-v)}{\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)}=\exp\left(\sum_{2\leq n}\frac{\zeta_\calG(n)}{n}(u^n+v^n-\alpha^n-\beta^n)\right).
\]
Thus, comparing coefficients on both sides of the identity in Theorem~\ref{thm:intro_ohno-zagier}, we see that the sum of multiple Eisenstein series of fixed weight, depth, and height is a polynomial in Eisenstein series of depth $1$. We first prove an Ohno--Zagier-type relation for elliptic diamond series (Theorem~\ref{thm:ohno-zagier}). Specializing this relation gives Ohno--Zagier-type relations for two-variable and one-variable multiple Eisenstein series (Theorems~\ref{thm:eisen_ohno-zagier} and~\ref{thm:1var_ohno-zagier}, respectively). Taking a further limit yields Theorem~\ref{thm:intro_ohno-zagier}.

We next consider an interpolated analogue of the Ohno--Zagier relation. For an index $\bk$ and an indeterminate $t$, put
\[
S^t(\bk):=\sum_{\bl\preceq \bk}t^{\dep(\bk)-\dep(\bl)}\bl,
\]
where $\bl\preceq\bk$ means that $\bl$ is obtained from $\bk$ by replacing $0$ or more of the commas between its components by $+$ signs. This map was introduced by Yamamoto~\cite{y}. For an admissible index $\bk$, set
\[
\zeta^t(\bk):=\zeta(S^t(\bk)).
\]
At $t=0,1$, we recover the multiple zeta value and the multiple zeta-star value, respectively. Aoki--Kombu--Ohno~\cite{ako} studied an Ohno--Zagier-type generating function for multiple zeta-star values, and Li--Qin~\cite{lq} generalized their result to interpolated multiple zeta values. In both cases, the generating function is expressed in terms of hypergeometric series. For elliptic diamond series and two-variable multiple Eisenstein series, we likewise define
\begin{align*}
\xi_{\calE,\Omega}^{\diamondsuit,t}(\bk|x)&:=\xi_{\calE,\Omega}^{\diamondsuit}(S^t(\bk)|x)\\
\xi_{\calG}^{t}(\bk|x,y)&:=\xi_{\calG}(S^t(\bk)|x,y)
\end{align*}
and give explicit formulas for their interpolated Ohno--Zagier-type generating functions (Theorems~\ref{thm:t-ohno-zagier} and~\ref{thm:eisen_t-ohno-zagier}). These formulas involve elliptic and Eisenstein analogues of hypergeometric series. In Sections~\ref{subsec:eisen_hyp}--\ref{subsec:eisen_vwp_bihyp}, we introduce Eisenstein analogues of hypergeometric and bilateral hypergeometric series and establish analogues of several identities, including Dougall's summation formula (Theorem~\ref{thm:eisen_dougall}), Bailey's transformation formula (Theorem~\ref{thm:eisen_bailey}), and Slater's transformation formula (Theorems~\ref{thm:eisen_slater_general} and~\ref{thm:eisen_slater}). In our earlier work~\cite[Theorem~2.36]{ma3}, we generalized a result of Li~\cite{l} on the Kaneko--Ohno conjecture. Using the results on hypergeometric series obtained here, we prove an Eisenstein analogue of this generalization (Theorem~\ref{thm:li}).

\subsection{Cyclotomic and symmetric analogues}\label{subsec:intro_analogues}

Another aim of this paper is to introduce and study Eisenstein analogues of finite and symmetric multiple zeta values. Kaneko--Zagier~\cite{kz} conjectured that there is an index-preserving isomorphism of $\QQ$-algebras between the algebras of finite and symmetric multiple zeta values. We introduce cyclotomic and symmetric analogues of multiple Eisenstein series and prove an Eisenstein analogue of the Kaneko--Zagier conjecture for them. We also explain their connection with the finite multiple harmonic $q$-series at roots of unity introduced by Bachmann--Takeyama--Tasaka~\cite{btt}. First, in Section~\ref{sec:2var_cycl}, for a positive integer $N$ and an index $\bk$, we define cyclotomic analogues of both the two-variable multiple Eisenstein series and its elliptic analogue by
\begin{align*}
\xi_{\calGC,N}(\bk|x,y)&:=\lim_{\tau\to \frac 1N}\xi_{\calG,N\tau-1}^+(\bk|x,y)(\tau)\\
\xi_{\calEC,N}(\bk|x,y)(\tau)&:=\lim_{\sigma\to \frac 1N}\xi_{\calE,N\sigma-1}^+(\bk|x,y)(\tau,\sigma).
\end{align*}
Here $\xi_{\calG,\Omega}^+,\xi_{\calE,\Omega}^+$ are the truncated sums introduced in Sections~\ref{subsec:2var_eisen} and~\ref{subsec:ellip_diamond}, respectively. In particular, setting $N=1$ gives
\begin{align*}
\xi_{\calGC,1}(\bk|x,y)&=\xi_\calRS(\bk|x,y)\\
\xi_{\calEC,1}(\bk|x,y)&=\xi_\calGRS(\bk|x,y).
\end{align*}
Here $\xi_{\calRS}(\bk|x,y)$ is the two-variable refined symmetric multiple zeta value introduced in our earlier work~\cite[Section~3]{ma3}, and $\xi_{\calGRS}(\bk|x,y)$ is its Eisenstein analogue. In Section~\ref{sec:1var_cycl}, we introduce the one-variable cyclotomic analogues
\[
\xi_\calGC(\bk|x),\quad\lambda_\calGC(\bk|x),\quad\chi_\calGC(\bk|x),
\]
which arise as limits of the two-variable cyclotomic analogues. In Section~\ref{sec:cycl}, we introduce $\zeta_{\calGC}(\bk)=(\zeta_{\calGC,N}(\bk))_N$, which in turn arises as a limit of these one-variable analogues. More explicitly, we have
\[
\lim_{x\to i\infty}\xi_\calGC(\bk|x)=\lim_{x\to i\infty}\lambda_\calGC(\bk|x)=\lim_{x\to -i\infty}\chi_\calGC(\bk|x)=\zeta_{\calGC}(\bk)
\]
(Proposition~\ref{prop:gc_limit}). In particular, for $N=1$ we obtain
\begin{align*}
\zeta_{\calGC,1}(\bk)=\zeta_{\calRS}(\bk).
\end{align*}
Here $\zeta_{\calRS}(\bk)$ is the refined symmetric multiple zeta value introduced by Bachmann--Takeyama--Tasaka~\cite{btt} and Hirose~\cite{hi1}. We next turn to the symmetric analogue. Let $\calZ_{\calG,k}$ be the $\QQ$-vector space spanned by the values $\zeta_{\calG}(\bk)$ for admissible indices of weight $k$, and take the formal direct sum
\[
\calZ_{\calG}:=\bigoplus_{0\leq k}\calZ_{\calG,k}.
\]
Write the algebra of level-$1$ quasimodular forms as
\[
\widetilde{\calM}:=\QQ[\zeta_\calG(2),\zeta_\calG(4),\zeta_\calG(6)].
\]
The constant term map
\begin{align*}
\CT:\widetilde{\calM}&\to\QQ[\pi i]\\
f&\mapsto\lim_{\tau\to i\infty}f(\tau)
\end{align*}
makes $\QQ[\pi i]$ into a $\widetilde{\calM}$-algebra. We now define
\begin{align*}
\calZ_{\calGRS}&:=\calZ_{\calG}\otimes_{\widetilde{\calM}}\QQ[\pi i]\\
\calZ_{\calGS}&:=\calZ_{\calGRS}/\pi i\calZ_{\calGRS}.
\end{align*}
In $\QQ[\pi i]$ we assign degree $1$ to $\pi i$, and we denote the degree-$k$ component of $\calZ_{\calGRS}$ by $\calZ_{\calGRS,k}$. If $\widetilde{\calM}_+$ denotes the space of quasimodular forms of positive weight, then
\[
\calZ_{\calGS}\simeq \calZ_{\calG}/\widetilde{\calM}_+\calZ_{\calG}.
\]
In Section~\ref{sec:cycl}, we use regularization of multiple Eisenstein series to construct, for each index $\bk$, an element
\begin{align*}
\zeta_{\calGRS}(\bk)\in\calZ_{\calGRS}
\end{align*}
and denote its image in $\calZ_{\calGS}$ by $\zeta_{\calGS}(\bk)$. We prove that, for every nonnegative integer $k$,
\[
\calZ_{\calGRS,k}=\mathrm{span}_{\QQ}\{\zeta_{\calGRS}(\bk);\wt(\bk)=k\}
\]
(Theorem~\ref{thm:sym_generate}). The two families are Eisenstein analogues of refined symmetric multiple zeta values and symmetric multiple zeta values, respectively. They admit the specializations
\begin{align*}
\zeta_{\calGRS}(\bk)&\mapsto \zeta_{\calRS}(\bk)\\
\zeta_{\calGS}(\bk)&\mapsto \zeta_{\calS}(\bk)
\end{align*}
(Proposition~\ref{prop:sym_specialization}). On the cyclotomic side, let $\calZ_{\calGC,k}$ be the $\QQ$-vector space spanned by the values $\zeta_{\calGC}(\bk)$ for indices of weight $k$, and set
\begin{align*}
\calZ_{\calGC}&:=\bigoplus_{0\leq k}\calZ_{\calGC,k}\\
\calZ_{\calGA}&:=\calZ_{\calGC}/\zeta_{\calGC}(1)\calZ_{\calGC}.
\end{align*}
We denote the image of $\zeta_{\calGC}(\bk)$ in $\calZ_{\calGA}$ by $\zeta_{\calGA}(\bk)$. As we have seen, both $\zeta_{\calGC}(\bk)$
and $\zeta_{\calGRS}(\bk)$ specialize to $\zeta_{\calRS}(\bk)$, the former at $N=1$ and the latter as $\tau\to i\infty$.
\begin{Thm}[Kaneko--Zagier-type theorem, Theorem~\ref{thm:kz}~(i)]

The assignment given for each index $\bk$ by
\[
\zeta_{\calGRS}(\bk)\mapsto \zeta_{\calGC}(\bk)
\]
induces a well-defined isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calGRS}\simeq\calZ_{\calGC}.
\]
In particular, the assignment
\[
\zeta_{\calGS}(\bk)\mapsto \zeta_{\calGA}(\bk)
\]
induces a well-defined isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calGS}\simeq\calZ_{\calGA}.
\]
\end{Thm}

We now describe the connection with the finite multiple harmonic $q$-series at roots of unity introduced by Bachmann--Takeyama--Tasaka~\cite{btt}. For a positive integer $N$, set $\eta_N:=e^{\frac{2\pi i}{N}}$. For an index $\bk=(k_1,\dots,k_r)$, define
\[
\zeta_{\calQC,N}(\bk):=\sum_{0<n_1<\cdots<n_r<N}\prod_{j=1}^r\frac{\eta_N^{(k_j-1)n_j}}{(1-\eta_N^{n_j})^{k_j}},\qquad\zeta_{\calQC}(\bk):=(\zeta_{\calQC,N}(\bk))_N.
\]
If we put $[n]_q:=\frac{1-q^n}{1-q}$, then for $N>1$ the identity
\[
(1-\eta_N)^{\wt(\bk)}\zeta_{\calQC,N}(\bk)=\sum_{0<n_1<\cdots<n_r<N}\prod_{j=1}^r\frac{\eta_N^{(k_j-1)n_j}}{[n_j]_{\eta_N}^{k_j}}
\]
expresses the finite multiple harmonic $q$-series of Bachmann--Takeyama--Tasaka in our convention for the order of the components. The harmonic relation for $\zeta_{\calQC}$
involves terms of lower weight. For a nonnegative integer $k$, we therefore put
\[
\calZ_{\calQC,\leq k}:=\mathrm{span}_{\QQ}\{\zeta_{\calQC}(\bk);\wt(\bk)\leq k\}
\]
and consider the associated graded algebra for the weight filtration
\[
\gr\calZ_{\calQC}:=\bigoplus_{0\leq k}\calZ_{\calQC,\leq k}/\calZ_{\calQC,\leq k-1},
\]
where $\calZ_{\calQC,\leq-1}:=0$. We denote the class of $\zeta_{\calQC}(\bk)$ in $\gr\calZ_{\calQC}$ by $[\zeta_{\calQC}(\bk)]$. We further set
\[
\calZ_{\calQA}:=\gr\calZ_{\calQC}/[\zeta_{\calQC}(1)]\gr\calZ_{\calQC}
\]
and denote the image of $[\zeta_{\calQC}(\bk)]$ in $\calZ_{\calQA}$ by $\zeta_{\calQA}(\bk)$.

\begin{Thm}[Theorem~\ref{thm:cycl_q_iso}~(ii), (iii)]
The assignment given for each index $\bk$ by
\[
\zeta_{\calGC}(\bk)\mapsto[\zeta_{\calQC}(\bk)]
\]
induces a well-defined isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calGC}\simeq\gr\calZ_{\calQC}.
\]
In particular, the assignment
\[
\zeta_{\calGA}(\bk)\mapsto\zeta_{\calQA}(\bk)
\]
induces a well-defined isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calGA}\simeq\calZ_{\calQA}.
\]
\end{Thm}

We thus obtain the commutative diagram
\[
\begin{array}{ccccc}
\calZ_{\calGRS}&\overset{\kappa}{\simeq}&\calZ_{\calGC}&\simeq&\gr\calZ_{\calQC}\\[3pt]
\downarrow&&\downarrow&&\downarrow\\[3pt]
\calZ_{\calGS}&\overset{\overline{\kappa}}{\simeq}&\calZ_{\calGA}&\simeq&\calZ_{\calQA}
\end{array}
\]
in which the vertical maps are the natural projections and all the horizontal maps are index-preserving isomorphisms of graded $\QQ$-algebras.

Let $\zeta_{\calA}(\bk)$ denote the usual finite multiple zeta value. Using the relation between finite multiple harmonic $q$-series and finite multiple zeta values established by Bachmann--Takeyama--Tasaka, we obtain a specialization
\[
\zeta_{\calQA}(\bk)\mapsto\zeta_{\calA}(\bk)
\]
(Corollary~\ref{cor:qa_specialization}). Composing this specialization with the lower right horizontal isomorphism in the diagram gives the specialization
\[
\zeta_{\calGA}(\bk)\mapsto\zeta_{\calA}(\bk).
\]
In this sense, the Kaneko--Zagier-type theorem in this paper can be viewed as an Eisenstein analogue of the Kaneko--Zagier conjecture for finite and symmetric multiple zeta values.

We outline the proof of the Kaneko--Zagier-type theorem. First, in Section~\ref{subsec:cycl_q}, for each index $\bk$ we construct a function satisfying
\[
\zeta_{\calGC}^{\ext}(\bk)\left(\frac1N\right)=N^{-\wt(\bk)}\zeta_{\calGC,N}(\bk),\qquad\zeta_{\calGC}^{\ext}(\bk)(0)=\zeta_{\calRS}(\bk).
\]
This function $\zeta_{\calGC}^{\ext}(\bk):\RR\to\CC$ is right-continuous and has period $1$. It is continuous at every irrational point and may have jumps at rational points.
We also prove that, in each fixed weight, the rational linear relations among the values $\zeta_{\calGC}(\bk)$ are precisely those among the functions $\zeta_{\calGC}^{\ext}(\bk)$.

Next, in Section~\ref{subsec:kz}, we denote the jump at a rational point $x$ by
\[
\zeta_{\calGC}^{\jump}(\bk)(x):=\zeta_{\calGC}^{\ext}(\bk)(x)-\zeta_{\calGC}^{\ext}(\bk)(x-),
\]
where $f(x-)$ denotes the left-hand limit. Proposition~\ref{prop:jump} gives a formula for this jump. For real numbers $s<t$, we also prove the variation formula
\begin{align*}
\zeta_{\calGC}^{\ext}(\bk)(t)-\zeta_{\calGC}^{\ext}(\bk)(s)&=\pi i\int_s^t\zeta_{\calGC}^{\ext}(D_2\bk)(x)\,dx+\sum_{x\in\QQ\cap(s,t]}\zeta_{\calGC}^{\jump}(\bk)(x)
\end{align*}
(Proposition~\ref{prop:variation}). Here $D_2$ is a linear map that lowers the weight by $2$.

These formulas allow us to reduce rational linear relations among the functions $\zeta_{\calGC}^{\ext}$ to relations of lower weight. The derivations on multiple Eisenstein series introduced in Section~\ref{sec:eisen} give an analogous reduction for rational linear relations among the values of $\zeta_{\calGRS}$. The same operators on indices occur in the two reductions. Combining this observation with the identity
\[
\zeta_{\calGC}^{\ext}(\bk)(0)=\zeta_{\calRS}(\bk)=\CT(\zeta_{\calGRS}(\bk)),
\]
we prove the Kaneko--Zagier-type theorem by induction on the weight. In Section~\ref{sec:cycl} we also give an Eisenstein analogue of Drinfeld's $3$-cycle relation for the KZ associator (Theorem~\ref{thm:3-cycle}). In this analogue, the coefficients of the noncommutative formal power series are regularized multiple Eisenstein series.

\subsection{Organization of the paper}\label{subsec:intro_structure}

This paper is organized as follows. In Section~\ref{sec:ellip_diamond} we introduce two-variable multiple Eisenstein series and elliptic diamond series and use the connected sum method to establish basic families of relations for elliptic diamond series. In Section~\ref{sec:2var_eisen} we specialize these relations to two-variable multiple Eisenstein series. We also introduce Eisenstein analogues of hypergeometric and bilateral hypergeometric series and give summation and transformation formulas for them. Sections~\ref{sec:2var_cycl} and~\ref{sec:sym} deal with the two-variable cyclotomic and symmetric analogues, respectively. In Section~\ref{sec:1var_eisen} we introduce one-variable multiple Eisenstein series as limits of two-variable multiple Eisenstein series and study their properties and special values at $x=\frac 12$. In Section~\ref{sec:1var_cycl} we carry out a similar study of their one-variable cyclotomic analogues.
In Section~\ref{sec:eisen} we extend multiple Eisenstein series to arbitrary admissible indices and establish families of relations for them by taking limits of the results of Section~\ref{sec:1var_eisen}. We also derive the Fourier expansion and use it to prove the differentiation formula. Using derivations on motivic multiple zeta values, we then prove that the algebra of multiple Eisenstein series is a polynomial ring over the algebra of quasimodular forms. In Section~\ref{sec:cycl} we introduce cyclotomic and symmetric analogues of multiple Eisenstein series and prove a Kaneko--Zagier-type theorem for them. We also establish families of relations and special value formulas common to both analogues and study their algebraic structure.
Finally, Appendix~\ref{app:dimension-tables} summarizes the numerical results on the dimensions of the spaces studied in this paper.

\section{Elliptic analogues}\label{sec:ellip_diamond}

In this section we introduce $\xi_{\calG}(\bk|x,y)$ and $\xi_{\calG}^{\diamondsuit}(\bk|x)$ as the Eisenstein analogues of the two-variable multiple zeta value $\xi(\bk|x,y)$ introduced in our earlier work~\cite[Section~2]{ma3} and its finite-sum analogue $\xi^{\diamondsuit}(\bk|x)$, respectively. We then define the elliptic diamond series $\xi_{\calE}^{\diamondsuit}(\bk|x)$, which unifies these two analogues, and study its properties.

\subsection{Algebraic preliminaries}\label{subsec:algebraic}

We begin by recalling the definition of a quasi-shuffle algebra. Let $L$ be a set of letters and let $\QQ L$ be the $\QQ$-vector space of formal $\QQ$-linear combinations of elements of $L$. Write $\QQ\langle L\rangle$ for the free noncommutative algebra on $L$. Given a commutative, associative bilinear product $\circ$ on $\QQ L$, we define the quasi-shuffle product $*$ on $\QQ\langle L\rangle$ recursively by
\begin{align*}
w*1&=1*w=w\\
wa*vb&=(w*vb)a+(wa*v)b+(w*v)(a\circ b),
\end{align*}
where $1$ is the unit of $\QQ\langle L\rangle$, $w,v$ are elements of $\QQ\langle L\rangle$, and $a,b$ are elements of $\QQ L$. For a word $w$ and $a,b\in\QQ L$, set
\[
1\circ a:=0,\quad wb\circ a:=w(b\circ a)
\]
and extend $w\circ a$ by linearity to all $w\in\QQ\langle L\rangle$. We define the $\QQ$-linear map $S:\QQ\langle L\rangle\to \QQ\langle L\rangle$ recursively by requiring that, for every $a\in \QQ L$,
\[
S(1):=1,\quad S(wa):=S(w)a+S(w)\circ a.
\]
Hoffman~\cite{ho2} introduced quasi-shuffle algebras. The formulation above in terms of $\QQ L$ is essentially due to Ihara--Kajikawa--Ohno--Okuda~\cite{ikoo}. See also Hoffman--Ihara~\cite{hi}.

For a complex number $x$, put $\ZZ^x:=\{n+x;n\in\ZZ\}$. Let $R$ be a positive integer. Given complex numbers $x_1,\dots,x_R$, form the ordered $R$-tuple $\mathcal{X}:=(x_1,\dots,x_R)$. Set $\ZZ_{\calX}:=\ZZ^{x_1}\sqcup\cdots\sqcup\ZZ^{x_R}$, where $\sqcup$ denotes a formal disjoint union. For distinct $i,j$, we distinguish the two entries by their positions in $\calX$ even if $x_i=x_j$. We treat $\ZZ^{x_i},\ZZ^{x_j}$ as separate copies even when they coincide as sets. We equip $\ZZ_{\calX}$ with the total order $\prec$ given by
\[
n+x_1\prec n+x_2\prec\dots\prec n+x_R\prec n+x_1+1,\quad n\in\ZZ.
\]
Let
\[
\mathfrak{X}:=\QQ\langle z_{k,x_i};1\leq i\leq R,\quad k\geq 1\rangle
\]
denote the free noncommutative algebra on the generators $z_{k,x}$ over $\QQ$. Assigning degree $k$ to $z_{k,x}$ makes $\mathfrak{X}$ a graded $\QQ$-algebra. Write $\mathfrak{X}_k$ for its component of degree $k$. For the two letters $z_{k,x_i},z_{l,x_j}\in\mathfrak{X}$, we suppress the subscripts on the shifts and set
\[
z_{k,x}\circ z_{l,y}:=\delta_{x,y}z_{k+l,x},
\]
where $\delta_{x,y}$ is the Kronecker delta, with $x,y$ distinguished by their positions in $\calX$. On $\mathfrak{X}$ we take $*,S$ to be the product and map defined above from $\circ$, respectively. For each component $y$ of $\calX$, we also define a linear map $S_y:\mathfrak{X}\to \mathfrak{X}$ recursively by
\begin{align*}
S_y(1_{\mathfrak{X}})&:=1_{\mathfrak{X}}\\
S_y(wz_{k,x})&:=S_y(w)z_{k,x}+\delta_{x,y}S_y(w)\circ z_{k,x},\quad w\in\mathfrak{X}.
\end{align*}
Set $S_{y_1,\dots,y_r}:=S_{y_1}\circ\cdots\circ S_{y_r}$. By definition, this composition is independent of the order of $y_1,\dots,y_r$. For $z_{k_1,y_1}\cdots z_{k_r,y_r}\in\mathfrak{X}$ and $M,N\in\ZZ_{\calX}$, we define the mixed multiple harmonic sum as a linear map on $\frakX$ by
\begin{align*}
\zeta_{M,N}^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r};t)&:=\sum_{\substack{M\prec n_1\prec\dots\prec n_r\prec N\\n_1\in\ZZ^{y_1},\dots,n_r\in\ZZ^{y_r}}}\frac 1{(n_1+t)^{k_1}\cdots (n_r+t)^{k_r}}\\
\zeta_{M,N}^{\prec}(1_{\mathfrak{X}};t)&:=1
\end{align*}
and set
\[
\zeta_{M,N}^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r}):=\zeta_{M,N}^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r};0).
\]
We interpret an empty sum as $0$. Throughout this paper we define such sums only when none of the denominators is $0$. For the unit $1_{\mathfrak{X}}$, we set $\zeta_{M,N}^{\prec}(1_{\mathfrak{X}}):=1$. There exists a polynomial $P(T)$ with coefficients in $\CC$ such that, as $N\to\infty$, we have the asymptotic expansion
\[
\zeta_{M,N}^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r};t)=P(\ln N+\gamma)+O\left(\frac{\ln^r N}{N}\right),
\]
where $\gamma$ is the Euler--Mascheroni constant. The existence of this expansion follows from a general result of Manchon--Paycha~\cite[Propositions~8 and 11]{mp}. We use it to define the harmonically regularized value by
\[
\zeta_{M,\infty}^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r};t):=P(0).
\]
Similarly, there exists a polynomial $Q(T)$ with coefficients in $\CC$ such that, as $M\to-\infty$, we have the asymptotic expansion
\[
\zeta_{M,N}^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r};t)=Q(\ln(-M)+\gamma)+O\left(\frac{\ln^r(-M)}{M}\right).
\]
We therefore set
\[
\zeta_{-\infty,N}^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r};t):=Q(0).
\]
Suppose that $M,L,N\in\ZZ_{\calX}, M\prec L\prec N$. Splitting the interval $M\prec n\prec N$ into the three parts $M\prec n\prec L, n=L, L\prec n\prec N$, we obtain
\begin{align*}
\zeta_{M,N}^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r};t)&=\sum_{i=0}^r\zeta_{M,L}^{\prec}(z_{k_1,y_1}\cdots z_{k_i,y_i};t)\zeta_{L,N}^{\prec}(z_{k_{i+1},y_{i+1}}\cdots z_{k_r,y_r};t)\\
&\qquad+\sum_{\substack{1\leq i\leq r\\L\in\ZZ^{y_i}}}\zeta_{M,L}^{\prec}(z_{k_1,y_1}\cdots z_{k_{i-1},y_{i-1}};t)\frac 1{(L+t)^{k_i}}\zeta_{L,N}^{\prec}(z_{k_{i+1},y_{i+1}}\cdots z_{k_r,y_r};t).
\end{align*}
Comparing the asymptotic expansions as $M\to -\infty, N\to\infty$, we are led to define the bilateral sum by
\begin{align*}
\zeta_{-\infty,\infty}^{\prec}(z_{k_1,y_1}\cdots z_{k_r,y_r};t)&=\sum_{i=0}^r\zeta_{-\infty,L}^{\prec}(z_{k_1,y_1}\cdots z_{k_i,y_i};t)\zeta_{L,\infty}^{\prec}(z_{k_{i+1},y_{i+1}}\cdots z_{k_r,y_r};t)\\
&\qquad+\sum_{\substack{1\leq i\leq r\\L\in\ZZ^{y_i}}}\zeta_{-\infty,L}^{\prec}(z_{k_1,y_1}\cdots z_{k_{i-1},y_{i-1}};t)\frac 1{(L+t)^{k_i}}\zeta_{L,\infty}^{\prec}(z_{k_{i+1},y_{i+1}}\cdots z_{k_r,y_r};t).
\end{align*}
By definition, this is independent of the choice of $L$. Recall that for $M,N\in\ZZ_{\calX}, M\prec N$ and a word $w$ in $\mathfrak{X}$, we write
\[
\zeta_{M,N}^{\prec}(w):=\zeta_{M,N}^{\prec}(w;0).
\]
We use the same notation when $M$ is $-\infty$ or $N$ is $\infty$, and write $\widehat{\zeta}^{\prec}:=\zeta_{-\infty,\infty}^{\prec}$. In what follows, whenever exactly one of $x_1,\dots,x_R$ is $0$, we set $z_k:=z_{k,0}$ and identify the index $(k_1,\dots,k_r)$ with the word $z_{k_1}\cdots z_{k_r}$. Throughout this paper we extend objects and operations defined on words in $\mathfrak{X}$ by linearity to elements of $\mathfrak{X}$. We use the same convention for indices.

When $R=4$, we call $\calX=(x_1,x_2,x_3,x_4)$ a frame and the ordered set $\ZZ_{\calX}=(\ZZ_{\calX},\prec)$ its lattice. Let $K$ be a positive integer. We call an ordered list $\widehat{\calX}=(\calX_1,\dots,\calX_K)$ of frames a sequence of frames and define its lattice to be the formal disjoint union $\ZZ_{\widehat{\calX}}:=\ZZ_{\calX_1}\sqcup\dots\sqcup\ZZ_{\calX_K}$. We define the order $\prec$ on $\ZZ_{\widehat{\calX}}$ as follows. For $n,m\in\ZZ_{\widehat{\calX}}$ with $n\in\ZZ_{\calX_i}, m\in\ZZ_{\calX_j}$, we write $n\prec m$ if either $i<j$ or both $i=j$ and $n\prec_i m$. Here $\prec_i$ denotes the order on $\ZZ_{\calX_i}$. For a frame $\calX$ and a positive integer $k$, put
\[
z_{k,\calX}:=z_{k,x_1}+(-1)^{k-1}z_{k,x_2}-\delta_{k,1}(z_{k,x_3}+z_{k,x_4}).
\]
Using this notation, for an index $\bk=(k_1,\dots,k_r)$ and $M,N\in\ZZ_{\calX}$ we define
\[
\zeta_{M,N}(\bk|\calX;t):=\zeta_{M,N}^\prec(S_{x_2,x_4}(z_{k_1,\calX}\cdots z_{k_r,\calX});t).
\]
If $\bk=\varnothing$, we set $\zeta_{M,N}(\bk|\calX;t):=1$. For any index we write $\zeta_{M,N}(\bk|\calX):=\zeta_{M,N}(\bk|\calX;0)$. The same formula applies when $M$ is $-\infty$ or $N$ is $\infty$. In particular, we write
\[
\widehat{\zeta}(\bk|\calX;t):=\zeta_{-\infty,\infty}(\bk|\calX;t)
\]
and put $\widehat{\zeta}(\bk|\calX):=\widehat{\zeta}(\bk|\calX;0)$. The sum $\zeta_{M,N}(\bk|\calX;t)$ satisfies the following harmonic relation.
\begin{Prop}[Harmonic relation]\label{prop:frame_harmonic}
Suppose that $M\prec N\in\{-\infty\}\cup\ZZ_{\calX}\cup\{\infty\}$. For every index $\bk$ and every index $\bl$ of maximal height, we have
\[
\zeta_{M,N}(\bk|\calX;t)\zeta_{M,N}(\bl|\calX;t)=\zeta_{M,N}(\bk*\bl|\calX;t).
\]
\end{Prop}

\begin{proof}
The proof is analogous to that of the corresponding proposition in our earlier work~\cite[Proposition~2.2]{ma3}.
\end{proof}

Given a sequence of frames $\widehat{\calX}:=(\calX_1,\dots,\calX_K)$ and $M,N\in\ZZ_{\widehat{\calX}}$, choose $i,j$ such that $M\in\ZZ_{\calX_i}, N\in\ZZ_{\calX_j}$ and put
\[
\zeta_{M,N}(\bk|\widehat{\calX};t):=\begin{cases}
\displaystyle\sum_{(\bk_i,\dots,\bk_j)=\bk}\zeta_{M,\infty}(\bk_i|\calX_i;t)\widehat{\zeta}(\bk_{i+1}|\calX_{i+1};t)\cdots \widehat{\zeta}(\bk_{j-1}|\calX_{j-1};t)\zeta_{-\infty,N}(\bk_j|\calX_j;t),&i<j\\
\zeta_{M,N}(\bk|\calX_i;t),&i=j\\
\delta_{\bk,\varnothing},&i>j
\end{cases}.
\]
Here the sum
\[
\sum_{(\bk_i,\dots,\bk_j)=\bk}
\]
runs over all decompositions $\bk_i,\dots,\bk_j$ of the index $\bk$ satisfying $(\bk_i,\dots,\bk_j)=\bk$, where each of $\bk_i,\dots,\bk_j$ may be the empty index. Let $M$ vary over the lattice $\ZZ_{\calX_i}$ of the $i$th frame and $N$ over the lattice $\ZZ_{\calX_j}$ of the $j$th frame. We denote the limits of
\[
\zeta_{M,N}(\bk|\widehat{\calX};t)
\]
as $M\to\pm\infty$, as $N\to\pm\infty$, and as both endpoints tend to the indicated limits by
\[
\zeta_{\pm\infty_{\calX_i},N}(\bk|\widehat{\calX};t),\quad \zeta_{M,\pm\infty_{\calX_j}}(\bk|\widehat{\calX};t),\zeta_{\pm\infty_{\calX_i},\pm\infty_{\calX_j}}(\bk|\widehat{\calX};t),
\]
respectively. For a frame $\calX$ and $n\in\ZZ_{\calX}$, put
\[
\epsilon_k^{\calX}(n):=\begin{cases}
1,&n\in\ZZ^{x_1}\\
(-1)^{k-1},&n\in\ZZ^{x_2}\\
-\delta_{k,1},&n\in\ZZ^{x_3}\sqcup\ZZ^{x_4}
\end{cases}.
\]
For $n,m\in\ZZ_{\calX}$, we write $n\triangleleft m$ if either $n\prec m$ or both $n=m$ and $n\in\ZZ^{x_2}\sqcup\ZZ^{x_4}$. It follows from the definition that, for $M,N\in\ZZ_{\calX}$ and an index $\bk=(k_1,\dots,k_r)$,
\[
\zeta_{M,N}(\bk|\calX;t)=\sum_{\substack{M\prec n_1\triangleleft\cdots\triangleleft n_r\prec N\\n_1,\dots,n_r\in\ZZ_{\calX}}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\calX}(n_i)}{(n_i+t)^{k_i}}.
\]
For a nonempty index, consider the limit of this sum as $N\to\infty$. If $k_r\geq 2$, the sum converges as in the case of ordinary multiple zeta values. If $k_r=1$, writing $n_r=n$ gives
\begin{align*}
&\zeta_{M,N}(\bk|\calX;t)\\
&=\sum_{\substack{M\prec n\prec N\\n\in\ZZ_{\calX}}}\left(\frac{\epsilon_1^{\calX}(n)}{n+t}\zeta_{M,n}(k_1,\dots,k_{r-1}|\calX;t)+O\left(\frac{\ln^{r-2} n}{n^2}\right)\right)\\
&=\sum_{\substack{M\prec n+x_1\prec N\\n\in\ZZ}}\left(\frac 1{n+x_1+t}+\frac 1{n+x_2+t}-\frac 1{n+x_3+t}-\frac 1{n+x_4+t}\right)\\*
&\qquad\cdot\zeta_{M,n+x_1}(k_1,\dots,k_{r-1}|\calX;t)+C+O\left(\frac{\ln^{r-1}N}{N}\right)\\
&=\sum_{\substack{M\prec n+x_1\prec N\\n\in\ZZ}}O\left(\frac{\ln^{r-1}n}{n^2}\right)+C+O\left(\frac{\ln^{r-1}N}{N}\right),
\end{align*}
where $C$ is a constant independent of $N$. Thus the sum converges in the usual sense as $N\to\infty$. The same holds as $M\to -\infty$. In what follows, we use
\[
\sum_{\substack{M\prec n_1\triangleleft\cdots\triangleleft n_r\\n_1,\dots,n_r\in\ZZ_{\calX}}},\quad \sum_{\substack{ n_1\triangleleft\cdots\triangleleft n_r\prec N\\n_1,\dots,n_r\in\ZZ_{\calX}}},\quad \sum_{\substack{ n_1\triangleleft\cdots\triangleleft n_r\\n_1,\dots,n_r\in\ZZ_{\calX}}}
\]
to denote the corresponding limits of
\[
\sum_{\substack{M\prec n_1\triangleleft\cdots\triangleleft n_r\prec N\\n_1,\dots,n_r\in\ZZ_{\calX}}}
\]
obtained by letting the omitted endpoints tend to infinity as appropriate ($M\to-\infty,N\to\infty$).

\begin{Prop}\label{prop:order_swap}
Let $\calX=(x_1,x_2,x_3,x_4)$. On $\ZZ_\calX$, let $\prec'$ be the total order determined, for $n\in\ZZ$, by
\[
n+x_1\prec' n+x_2\prec' n+x_4\prec' n+x_3\prec' n+x_1+1.
\]
If $M\in\{-\infty\}\cup\ZZ^{x_1}\sqcup\ZZ^{x_2}, N\in\ZZ^{x_1}\sqcup\ZZ^{x_2}\cup\{\infty\}$, then for every index $\bk=(k_1,\dots,k_r)$ we have
\[
\zeta_{M,N}(\bk|\calX;t)=\zeta_{M,N}^{\prec'}(S_{x_2,x_4}(z_{k_1,\calX}\cdots z_{k_r,\calX});t).
\]
\end{Prop}

\begin{proof}
Define $\triangleleft'$ on this lattice by the condition that either $n\prec' m$ or both $n=m$ and $n\in\ZZ^{x_2}\sqcup\ZZ^{x_4}$. It suffices to show that, for $M,N\in \ZZ^{x_1}\sqcup\ZZ^{x_2}$,
\[
\sum_{\substack{M\triangleleft n_1\triangleleft\cdots\triangleleft n_r\triangleleft N\\n_1,\dots,n_r\in\ZZ_\calX}}\prod_{i=1}^r\frac{\epsilon_1^\calX(n_i)}{n_i+t}=\sum_{\substack{M\triangleleft' n_1\triangleleft'\cdots\triangleleft' n_r\triangleleft' N\\n_1,\dots,n_r\in\ZZ_\calX}}\prod_{i=1}^r\frac{\epsilon_1^\calX(n_i)}{n_i+t}.
\]
The decomposition below also holds when either or both of the endpoint inequalities are strict. Applying the appropriate version to each run of consecutive $1$'s in $\bk$, with strict inequalities at the outer endpoints of the original sum, gives the desired equality. As in the proof of~\cite[Lemma~2.6]{ma3}, we can decompose the left-hand side as
\[
\sum_{\substack{0\leq a,b,c,d\\a+b+c+d=r}}\sum_{\substack{M\triangleleft n_1^{(1)}\triangleleft \cdots\triangleleft  n_a^{(1)}\triangleleft  N\\M\triangleleft n_1^{(2)}\triangleleft \cdots\triangleleft  n_b^{(2)}\triangleleft  N\\M\triangleleft n_1^{(3)}\triangleleft \cdots\triangleleft  n_c^{(3)}\triangleleft  N\\M\triangleleft n_1^{(4)}\triangleleft \cdots\triangleleft  n_d^{(4)}\triangleleft  N\\n_1^{(1)},\dots,n_a^{(1)}\in\ZZ^{x_1},n_1^{(2)},\dots,n_b^{(2)}\in\ZZ^{x_2}\\n_1^{(3)},\dots,n_c^{(3)}\in\ZZ^{x_3},n_1^{(4)},\dots,n_d^{(4)}\in\ZZ^{x_4}}}\left(\prod_{i=1}^a\frac 1{n_i^{(1)}+t}\right)\left(\prod_{i=1}^b\frac{1}{n_i^{(2)}+t}\right)\left(\prod_{i=1}^c\frac{-1}{n_i^{(3)}+t}\right)\left(\prod_{i=1}^d\frac{-1}{n_i^{(4)}+t}\right).
\]
The right-hand side is obtained by replacing $\triangleleft$ with $\triangleleft'$ in this expression. By definition, the resulting sum agrees with the one above, proving the assertion.
\end{proof}

For an index $\bk$, we use the star operation defined below and put
\[
\zeta_{M,N}^\star(\bk|\calX;t):=\zeta_{M,N}(\bk^\star|\calX;t).
\]
We write $n\trianglelefteq m$ if either $n\prec m$ or both $n=m$ and $n,m\in\ZZ^{x_1}\sqcup\ZZ^{x_4}$.

\begin{Prop}\label{prop:reverse}
For $\calX=(x_1,x_2,x_3,x_4)$, put $\calX^*=(-x_2,-x_1,1-x_3,1-x_4)$. If $M,N\in\ZZ^{x_1}\sqcup\ZZ^{x_2}$, then for every index $\bk=(k_1,\dots,k_r)$ we have
\[
\zeta_{M,N}^\star(\bk|\calX;t)=(-1)^{\dep(\bk)}\zeta_{-N,-M}(\overleftarrow{\bk}|\calX^*;-t).
\]
\end{Prop}

\begin{proof}
For an index $\bk=(k_1,\dots,k_r)$, we have
\[
\sum_{(l_1,\dots,l_s)\preceq \bk}S_{x_2,x_4}(z_{l_1,\calX}\cdots z_{l_s,\calX})=S_{x_1,x_4}(z_{k_1,\calX}\cdots z_{k_r,\calX}).
\]
Hence
\begin{align*}
\zeta_{M,N}^\star(\bk|\calX;t)&=\sum_{\substack{M\prec n_1\trianglelefteq\cdots\trianglelefteq n_r\prec N\\n_1,\dots,n_r\in\ZZ_{\calX}}}\prod_{i=1}^r\frac{\epsilon_{k_i}^\calX(n_i)}{(n_i+t)^{k_i}}.
\end{align*}
Making the substitution $n\mapsto -n$, we obtain
\begin{align*}
\zeta_{M,N}^\star(\bk|\calX;t)&=(-1)^{\dep(\bk)}\sum_{\substack{-N\prec' n_r\triangleleft'\cdots\triangleleft' n_1\prec' -M\\n_1,\dots,n_r\in\ZZ_{\calX^*}}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\calX^*}(n_i)}{(n_i-t)^{k_i}}\\
&=(-1)^{\dep(\bk)}\zeta^{\prec'}_{-N,-M}(S_{-x_1,1-x_4}(z_{k_r,\calX^*}\cdots z_{k_1,\calX^*});-t),
\end{align*}
where $\prec'$ is the order on $\ZZ_{\calX^*}$ determined, for $n\in\ZZ$, by
\[
n-x_2\prec'n-x_1\prec' n+1-x_4\prec' n+1-x_3\prec'n+1-x_2.
\]
By Proposition~\ref{prop:order_swap}, we have
\[
\zeta^{\prec'}_{-N,-M}(S_{-x_1,1-x_4}(z_{k_r,\calX^*}\cdots z_{k_1,\calX^*});-t)=\zeta_{-N,-M}(\overleftarrow{\bk}|\calX^*;-t),
\]
which gives the desired equality.
\end{proof}

Let $r$ be a positive integer, let $\widehat{\calX}=(\calX_1,\dots,\calX_K)$ be a sequence of frames, and let $M,N\in\ZZ_{\widehat{\calX}}$ satisfy $M\in\ZZ_{\calX_i},N\in\ZZ_{\calX_j}$. If $i<j$, we use the convention
\[
\sum_{\substack{M\prec n_1\triangleleft\cdots\triangleleft n_r\prec N\\n_1,\dots,n_r\in\ZZ_{\widehat{\calX}}}}:=\sum_{0\leq I_i\leq \cdots\leq I_{j-1}\leq r}\sum_{\substack{M\prec n_{1}\triangleleft\cdots\triangleleft n_{I_i}\\n_1,\dots,n_{I_i}\in\ZZ_{\calX_i}}}\sum_{\substack{n_{I_i+1}\triangleleft\cdots\triangleleft n_{I_{i+1}}\\n_{I_i+1},\dots,n_{I_{i+1}}\in\ZZ_{\calX_{i+1}}}}\cdots\sum_{\substack{n_{I_{j-1}+1}\triangleleft\cdots\triangleleft n_{r}\prec N\\n_{I_{j-1}+1},\dots,n_r\in\ZZ_{\calX_j}}}.
\]
If $i=j$, we set
\[
\sum_{\substack{M\prec n_1\triangleleft\cdots\triangleleft n_r\prec N\\n_1,\dots,n_r\in\ZZ_{\widehat{\calX}}}}:=\sum_{\substack{M\prec n_1\triangleleft\cdots\triangleleft n_r\prec N\\n_1,\dots,n_r\in\ZZ_{\calX_i}}}.
\]
If $i>j$, we interpret the sum as $0$. For a positive integer $k$ and $n\in\ZZ_{\widehat{\calX}}$, define
\[
\epsilon_k^{\widehat{\calX}}(n):=\epsilon_k^{\calX_i}(n),\qquad n\in\ZZ_{\calX_i}.
\]
Write $\triangleleft_i$ for the relation $\triangleleft$ defined by the order $\prec_i$ on $\ZZ_{\calX_i}$. For $n,m\in\ZZ_{\widehat{\calX}}$, we write $n\triangleleft m$ if either $n\prec m$ or there exists an $i$ such that $n,m\in\ZZ_{\calX_i}$ and $n\triangleleft_i m$. Then for $M,N\in\ZZ_{\widehat{\calX}}$ and an index $\bk$ we have
\[
\zeta_{M,N}(\bk|\widehat{\calX};t)=\sum_{\substack{M\prec n_1\triangleleft\cdots\triangleleft n_r\prec N\\n_1,\dots,n_r\in\ZZ_{\widehat{\calX}}}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\widehat{\calX}}(n_i)}{(n_i+t)^{k_i}},
\]
where the right-hand side is understood to be $1$ for the empty index. In what follows, we use notation such as $\zeta_{M,N}(\bk|\widehat{\calX}):=\zeta_{M,N}(\bk|\widehat{\calX};0)$ for all choices of the endpoint symbols $M,N$. For $\zeta^\prec_{M,N}$ and the objects defined in terms of it, we omit $\prec$ when the order is clear from the context and write simply $\zeta_{M,N}$, for example.

\subsection{Definition of two-variable multiple Eisenstein series}\label{subsec:2var_eisen}
Let $\calX$ be a frame such that exactly one of $\ZZ^{x_1},\dots,\ZZ^{x_4}$ contains $0$. For an index $\bk$ and $N\in\ZZ_{\calX}$, we write
\[
\zeta_N(\bk|\calX):=\zeta_{0,N}(\bk|\calX),\quad \zeta(\bk|\calX):=\zeta_{0,\infty}(\bk|\calX).
\]
We can express the two-variable multiple zeta values introduced in our earlier work~\cite[Section~2.1]{ma3} in terms of frames. For an index $\bk=(k_1,\dots,k_r)$, the frames
\[
\calX^+_{x,y}:=(0,x,1-y,x+y),\quad \calX^-_{x,y}:=(-x-y,-y,1-x-2y,0)
\]
give the representations
\begin{align*}
\xi^+(\bk|x,y)&=\zeta(\bk|\calX^+_{x,y})\\
\xi^-(\bk|x,y)&=(-1)^{\dep(\bk)}\zeta_{-\infty,0}(\overleftarrow{\bk}|\calX^-_{x,y}),\qquad k_1\geq 2.
\end{align*}
We also put $\xi^-(\varnothing|x,y):=1$. In terms of these two functions, for an admissible index $\bk$ we have
\[
\xi(\bk|x,y)=\sum_{i=0}^r(-1)^{r-i}\xi^+(k_1,\dots,k_i|x,y)\xi^-(k_r,\dots,k_{i+1}|x,y).
\]
We gave the above frame representation of $\xi^+$ in our earlier work~\cite[Section~3.11]{ma3}. We obtain the representation of $\xi^-$ by reversing the order in the corresponding formula in the same section. More explicitly, the notation $\zeta^-$ used there is related to ours as follows. For $\calX=(x_1,x_2,x_3,x_4)$, put $\calX^-=(-x_1,-x_2,-x_3,-x_4)$. Then
\[
\zeta^-(\bk|\calX)=(-1)^{\wt(\bk)}\zeta_{-\infty,0}(\overleftarrow{\bk}|\calX^-).
\]
For an admissible index $\bk=(k_1,\dots,k_r)$, we can use the sequence of frames $\widehat{\calX}_{x,y}=(\calX^+_{x,y},\calX^-_{x,y})$ to rewrite the expression for $\xi$ as
\[
\xi(\bk|x,y)=\sum_{i=0}^r\zeta(k_1,\dots,k_i|\calX^+_{x,y})\zeta_{-\infty,0}(k_{i+1},\dots,k_r|\calX^-_{x,y})=\zeta_{0^+,0^-}(\bk|\widehat{\calX}_{x,y}),
\]
where $0^+,0^-$ are the copies of $0$ in the lattices $\ZZ_{x,y}^+,\ZZ_{x,y}^-$ of the frames $\calX_{x,y}^+,\calX_{x,y}^-$, respectively. For a frame $\calX=(x_1,x_2,x_3,x_4)$ and $t\in\CC$, we denote the translated frame by $\calX^t=(x_1+t,x_2+t,x_3+t,x_4+t)$. In what follows, assume that $\Im(\tau)>0$ and put $\ZZ(\tau):=\ZZ+\ZZ\tau$. For integers $M<N$, define the sequence of frames $\calX_{M,N}(\tau)$ by
\[
\calX_{M,N}(\tau):=(\calX^{M\tau},\calX^{(M+1)\tau},\dots,\calX^{N\tau}).
\]
We call the infinite sequence of frames $\calX(\tau):=(\dots,\calX^{-2\tau},\calX^{-\tau},\calX^0,\calX^\tau,\calX^{2\tau},\dots)$ the Eisenstein frame with respect to $\tau$. We define its lattice by
\[
\ZZ_{\calX}(\tau):=\bigsqcup_{n\in\ZZ}\ZZ_{\calX^{n\tau}}=\cdots\sqcup\ZZ_{\calX^{-2\tau}}\sqcup\ZZ_{\calX^{-\tau}}\sqcup\ZZ_{\calX^0}\sqcup\ZZ_{\calX^{\tau}}\sqcup\ZZ_{\calX^{2\tau}}\sqcup\cdots
\]
and equip it with the order $\prec$ induced by the orders on the lattices of the finite sequences of frames ${\calX}_{M,N}(\tau)$.

In what follows, $A\ll B$ or $B\gg A$ means that there exists a positive constant $C$, independent of the variables under consideration, such that $|A|\leq C|B|$.

\begin{Lem}\label{lem:asymp}
Let $\calX$ be a frame and $\bk$ a nonempty index. Then as $|\Im(t)|\to \infty$,
\[
\widehat{\zeta}(\bk|\calX;t)=O(e^{-2\pi|\Im(t)|}).
\]
\end{Lem}

\begin{proof}
Let $\calX=(x_1,x_2,x_3,x_4)$ and $\bk=(k_1,\dots,k_r)$.
For each $n\in\ZZ$,
group the four points $n+x_1,n+x_2,n+x_3,n+x_4$ together. Fix the number of summation variables taking values in each group and first sum over their possible values within the groups.
As $|\Im(t)|\to\infty$, we have
\[
\frac1{n+x_1+t}+\frac1{n+x_2+t}-\frac1{n+x_3+t}-\frac1{n+x_4+t}=O(|n+t|^{-2}).
\]
Thus each group containing at least one summation variable contributes $O(|n+t|^{-2})$, and we obtain
\begin{align*}
|\widehat{\zeta}(\bk|\calX;t)|&\ll\sum_{j=1}^r\sum_{\substack{n_1<\cdots<n_j\\n_1,\dots,n_j\in\ZZ}}\prod_{i=1}^j\frac1{|n_i+t|^2}\\
&\leq\sum_{j=1}^r\left(\sum_{n\in\ZZ}\frac1{|n+t|^2}\right)^j=O\left(\frac1{|\Im(t)|}\right).
\end{align*}
Now $\widehat{\zeta}(\bk|\calX;t)$ is holomorphic for all sufficiently large $|\Im(t)|$ and has period $1$. Its Fourier expansion therefore gives the desired estimate.
\end{proof}

The argument in the proof of Lemma~\ref{lem:asymp} also gives the following estimates.
For $M\in\ZZ_\calX$ and a nonempty index $\bk$,
we have, as $|\Im(t)|\to\infty$,
\[
\zeta_{-\infty,M}(\bk|\calX;t),\quad\zeta_{M,\infty}(\bk|\calX;t)=O\left(\frac1{|\Im(t)|}\right).
\]

Let $\calX$ be a frame. Given $\omega,\Omega\in\ZZ_{{\calX}}(\tau)$ and an index $\bk$, choose integers $M<N$ such that $\omega,\Omega\in\ZZ_{{\calX}_{M,N}(\tau)}$ and set
\begin{align*}
\zeta_{\omega,\Omega}(\bk|{\calX}(\tau);t):=\zeta_{\omega,\Omega}(\bk|{\calX}_{M,N}(\tau);t).
\end{align*}
By definition, this is independent of the choice of $M,N$. Taking $m,n$ such that $\omega\in\ZZ_{\calX^{m\tau}},\Omega\in\ZZ_{\calX^{n\tau}}$, we can write this sum as
\begin{align*}
&\zeta_{\omega,\Omega}(\bk|{\calX}(\tau);t)\\
&=\begin{cases}
\begin{aligned}[c]&\displaystyle\sum_{\substack{0\leq j\\(\bk_0,\bk_1,\dots,\bk_j,\bk_{j+1})=\bk\\\bk_1,\dots\bk_j\neq \varnothing}}\sum_{m<n_1<\cdots<n_j<n}\zeta_{\omega,\infty}(\bk_0|\calX^{m\tau};t)\\*
&\qquad\cdot\widehat{\zeta}(\bk_1|\calX^{n_1\tau};t)\cdots\widehat{\zeta}(\bk_j|\calX^{n_j\tau};t)\zeta_{-\infty,\Omega}(\bk_{j+1}|\calX^{n\tau};t),\end{aligned}&m<n\\
\zeta_{\omega,\Omega}(\bk|\calX^{m\tau};t),&m=n\\
\delta_{\bk,\varnothing},&m>n
\end{cases}.
\end{align*}
This is an analogue of the representation of multiple Eisenstein series in terms of multitangent functions given by Bachmann--Tasaka~\cite[Section~2, Eq.~(5)]{bt}. Since $\widehat{\zeta}(\bk|\calX^{n\tau};t)=\widehat{\zeta}(\bk|\calX;t+n\tau)$ by definition, Lemma~\ref{lem:asymp} shows that replacing $\Omega$ by $\Omega+N\tau$ and letting $N\to\infty$ gives the well-defined limit
\begin{align*}
\zeta_{\omega,\infty\tau}(\bk|{\calX}(\tau);t)&:=\lim_{N\to\infty}\zeta_{\omega,\Omega+N\tau}(\bk|{\calX}(\tau);t)\\
&=\sum_{\substack{0\leq j\\(\bk_0,\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots\bk_j\neq \varnothing}}\sum_{\substack{m<n_1<\cdots<n_j\\n_1,\dots,n_j\in\ZZ}}\zeta_{\omega,\infty}(\bk_0|\calX^{m\tau};t)\widehat{\zeta}(\bk_1|\calX^{n_1\tau};t)\cdots\widehat{\zeta}(\bk_j|\calX^{n_j\tau};t).
\end{align*}
The last expression shows that this limit is independent of the choice of $\Omega$. Similarly, Lemma~\ref{lem:asymp} allows us to define
\begin{align*}
\zeta_{-\infty\tau,\Omega}(\bk|{\calX}(\tau);t)&:=\lim_{M\to-\infty}\zeta_{\omega+M\tau,\Omega}(\bk|{\calX}(\tau);t)\\
&=\sum_{\substack{0\leq j\\(\bk_1,\dots,\bk_j,\bk_{j+1})=\bk\\\bk_1,\dots\bk_j\neq \varnothing}}\sum_{\substack{n_1<\cdots<n_j<n\\n_1,\dots,n_j\in\ZZ}}\widehat{\zeta}(\bk_1|\calX^{n_1\tau};t)\cdots\widehat{\zeta}(\bk_j|\calX^{n_j\tau};t)\zeta_{-\infty,\Omega}(\bk_{j+1}|\calX^{n\tau};t)\\
\zeta_{-\infty\tau,\infty\tau}(\bk|{\calX}(\tau);t)&:=\lim_{M\to-\infty}\lim_{N\to\infty}\zeta_{\omega+M\tau,\Omega+N\tau}(\bk|{\calX}(\tau);t)\\
&=\sum_{\substack{0\leq j\\(\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots\bk_j\neq \varnothing}}\sum_{\substack{n_1<\cdots<n_j\\n_1,\dots,n_j\in\ZZ}}\widehat{\zeta}(\bk_1|\calX^{n_1\tau};t)\cdots\widehat{\zeta}(\bk_j|\calX^{n_j\tau};t).
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$, these sums admit the representation
\begin{align*}
\zeta_{\omega,\Omega}(\bk|\calX(\tau);t)=\sum_{\substack{\omega\prec\omega_1\triangleleft\dots\triangleleft\omega_r\prec\Omega\\\omega_1,\dots,\omega_r\in\ZZ_{\calX}(\tau)}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\calX(\tau)}(\omega_i)}{(\omega_i+t)^{k_i}}.
\end{align*}
To extend the formula to $\omega$ equal to $-\infty\tau$ or $\Omega$ equal to $\infty\tau$, start with finite endpoints, make the substitution $\omega\mapsto \omega-N\tau$ or $\Omega\mapsto \Omega+N\tau$, respectively, and let $N\to\infty$. Here, for a positive integer $k$ and $\omega\in\ZZ_{\calX}(\tau)$, we define $\epsilon_k^{\calX(\tau)}(\omega)$ whenever $\omega\in\ZZ_{\calX^{n\tau}}$ by
\[
\epsilon_{k}^{\calX(\tau)}(\omega):=\epsilon_k^{\calX^{n\tau}}(\omega).
\]
The relation $\triangleleft$ is likewise induced by the corresponding relations for $\calX^{n\tau}$. We also use abbreviations such as $\zeta:=\zeta_{0,\infty\tau}, \widehat{\zeta}:=\zeta_{-\infty\tau,\infty\tau}$. To indicate that these are multiple Eisenstein-type series associated with the frame $\calX$, we also write
\[
\zeta_{\calG,\omega,\Omega}(\bk|\calX;t)(\tau):=\zeta_{\omega,\Omega}(\bk|{\calX}(\tau);t).
\]
We write simply $\zeta_{\calG,\omega,\Omega}(\bk|\calX;t)$ when we regard this expression as a function of $\tau$. Even when referring to a value, we suppress the argument if it is clear from the context. We use such notation without further comment below. For $\calX=(x_1,x_2,x_3,x_4)$ such that exactly one of $\ZZ^{x_1},\dots,\ZZ^{x_4}$ contains $0$, we abbreviate $\zeta_{\calG,0,\infty\tau}, \zeta_{\calG,0,\Omega}$ to $\zeta_{\calG},\zeta_{\calG,\Omega}$, respectively. In these sums, we omit $;t$ when $t=0$.

Put $\ZZ_{x,y}^+(\tau):=\ZZ_{{\calX}^+_{x,y}}(\tau)$. For an index $\bk$ and $\Omega\in \ZZ_{x,y}^+(\tau)\cup\{\infty\tau\}$, we define the Eisenstein analogue of the two-variable function $\xi^+$ by
\begin{align*}
\xi^+_{\calG,\Omega}(\bk|x,y;t):=\zeta_{\calG,\Omega}(\bk|\calX^+_{x,y};t),\quad\xi^+_{\calG,\Omega}(\bk|x,y):=\xi^+_{\calG,\Omega}(\bk|x,y;0)
\end{align*}
and write $\xi_{\calG}^+:=\xi_{\calG,\infty\tau}^+$. For an index $\bk$ whose first component is at least $2$, we set
\[
\xi^-_{\calG}(\bk|x,y):=(-1)^{\dep(\bk)}\zeta_{\calG,-\infty\tau, 0}(\overleftarrow{\bk}|\calX^-_{x,y})
\]
and for the empty index we put $\xi^-_{\calG}(\varnothing|x,y):=1$. For an admissible index $\bk=(k_1,\dots,k_r)$, we then define
\[
\xi_{\calG}(\bk|x,y)(\tau):=\sum_{i=0}^r(-1)^{r-i}\xi^+_{\calG}(k_1,\dots,k_i|x,y)(\tau)\xi^-_{\calG}(k_r,\dots,k_{i+1}|x,y)(\tau).
\]
For each sign, Lemma~\ref{lem:asymp} gives the following limit on the domain of the corresponding function
\[
\lim_{\tau\to i\infty}\xi^{\pm}_{\calG}(\bk|x,y)(\tau)=\xi^{\pm}(\bk|x,y).
\]
Thus we recover the two-variable multiple zeta values in the form
\[
\lim_{\tau\to i\infty}\xi_{\calG}(\bk|x,y)(\tau)=\xi(\bk|x,y).
\]

\subsection{Isomorphism conjectures}\label{subsec:eisen_isom}

We next recall the finite-sum analogue introduced in our earlier work~\cite[Section~6]{ma3}. For a positive integer $N$ and an admissible index $\bk$, it is defined by
\begin{align*}
\xi_N^+(\bk|x,y)&:=\zeta_N(\bk|\calX_{x,y}^+)\\
\xi_N^{\diamondsuit}(\bk|x)&:=\xi_N^+(\bk|x,1-x-N).
\end{align*}
Let $\NN$ denote the set of positive integers. For an admissible index $\bk$, put
\[
\xi^{\diamondsuit}(\bk|x):=(\xi^{\diamondsuit}_N(\bk|x))_N\in\QQ(x)^{\NN}.
\]
For a nonnegative integer $k$, consider the indices of weight $k$. Let $I(k), I_0(k)$ denote the set of all such indices and the subset of admissible ones, respectively. Set
\begin{align*}
\calZ^{\diamondsuit,x}_k&:=\mathrm{span}_\QQ\{\xi^\diamondsuit(\bk|x);\bk\in I_0(k)\}\\
\calZ^{x,y}_k&:=\mathrm{span}_\QQ\{\xi(\bk|x,y);\bk\in I_0(k)\}
\end{align*}
and take the formal direct sums
\[
\calZ^{\diamondsuit,x}:=\bigoplus_{0\leq k}\calZ^{\diamondsuit,x}_k,\quad \calZ^{x,y}:=\bigoplus_{0\leq k}\calZ^{x,y}_k.
\]
In our earlier work we made the following conjecture.
\begin{Conj}[Maesaka~{\cite[Conjectures~6.1, 2.45 and 6.31]{ma3}}]\label{conj:isom}
The following assertions hold.
\begin{enumerate}[(i)]
\item The spaces $\calZ^{x,y},\calZ^{\diamondsuit,x}$ are graded $\QQ$-algebras.
\item The assignment given on admissible indices $\bk$ by
\[
\xi^{\diamondsuit}(\bk|x)\mapsto  \xi(\bk|x,y)
\]
induces a well-defined isomorphism of graded $\QQ$-algebras
\[
\calZ^{\diamondsuit,x}\simeq \calZ^{x,y}.
\]
\end{enumerate}
\end{Conj}

To generalize $\xi^{\diamondsuit}$, we define the one-variable multiple Eisenstein series of diamond type for an admissible index $\bk$ and $\Omega\in\ZZ_+(\tau)$ by
\[
\xi_{\calG,\Omega}^{\diamondsuit}(\bk|x):=\left.\xi_{\calG,\Omega}^+(\bk|x,y)\right|_{y=1-x-\Omega}.
\]
We can write this series as
\begin{align*}
\xi_{\calG,\Omega}^{\diamondsuit}(\bk|x)(\tau)=\zeta_{0,0'}(\bk|\calX_{x,1-x-\Omega}^+(\tau)).
\end{align*}
Here $0$ denotes the copy of $0$ in the first component of the unshifted frame $\calX_{x,1-x-\Omega}^+$. Writing $\Omega=m\tau+n,\quad m,n\in\ZZ$, we let $0'$ denote the copy of $0$ represented by $(n-1)+(1-\Omega)+m\tau$ in the lattice of $(\calX_{x,1-x-\Omega}^+)^{m\tau}$. By definition, when $\Omega$ is a positive integer $N$, the series is independent of $\tau$ and we have
\[
\xi_{\calG,N}^{\diamondsuit}(\bk|x)(\tau)=\xi_N^{\diamondsuit}(\bk|x).
\]
When $\Omega=\tau$, we have
\[
\xi_{\calG,\tau}^{\diamondsuit}(\bk|x)(\tau)=\sum_{i=0}^r\zeta(k_1,\dots,k_i|\calX_{x,1-x-\tau}^+)\zeta_{-\infty,0}(k_{i+1},\dots,k_r|\calX_{x,1-x-\tau}^-)=\xi(\bk|x,1-x-\tau).
\]
Thus, replacing $\tau$ by $1-x-y$, we obtain the two-variable function $\xi$ as a specialization. We collect these series into a family indexed by $\Omega\in\ZZ_+(\tau)$ and write
\[
\xi^\diamondsuit_{\calG}(\bk|x):=(\xi^\diamondsuit_{\calG,\Omega}(\bk|x))_{\Omega}.
\]
For a nonnegative integer $k$, set
\begin{align*}
\calZ^{\diamondsuit,x}_{\calG,k}&:=\mathrm{span}_\QQ\{\xi^\diamondsuit_{\calG}(\bk|x);\bk\in I_0(k)\}\\
\calZ^{x,y}_{\calG,k}&:=\mathrm{span}_\QQ\{\xi_{\calG}(\bk|x,y);\bk\in I_0(k)\}
\end{align*}
and take the formal direct sums
\[
\calZ^{\diamondsuit,x}_\calG:=\bigoplus_{0\leq k}\calZ^{\diamondsuit,x}_{\calG,k},\quad \calZ^{x,y}_\calG:=\bigoplus_{0\leq k}\calZ^{x,y}_{\calG,k}.
\]
We can generalize Conjecture~\ref{conj:isom} as follows.
\begin{Conj}
The following assertions hold.
\begin{enumerate}[(i)]
\item $\calZ_{\calG}^{\diamondsuit,x}$ is a graded $\QQ$-algebra.
\item The specialization
\[
\xi^{\diamondsuit}_{\calG}(\bk|x)\mapsto\xi^{\diamondsuit}(\bk|x)
\]
induces an isomorphism of graded $\QQ$-algebras
\[
\calZ^{\diamondsuit,x}_{\calG}\simeq \calZ^{\diamondsuit,x}.
\]
\item The specialization
\[
\xi^{\diamondsuit}_{\calG}(\bk|x)\mapsto\xi(\bk|x,y)
\]
induces an isomorphism of graded $\QQ$-algebras
\[
\calZ^{\diamondsuit,x}_{\calG}\simeq \calZ^{x,y}.
\]
\end{enumerate}
\end{Conj}

We also conjecture the following Eisenstein analogue of Conjecture~\ref{conj:isom}.
\begin{Conj}\label{conj:isom_eisen}
The following assertions hold.
\begin{enumerate}[(i)]
\item The spaces $\calZ_{\calG}^{x,y},\calZ_{\calG}^{\diamondsuit,x}$ are graded $\QQ$-algebras.
\item The assignment given on admissible indices $\bk$ by
\[
\xi_{\calG}^{\diamondsuit}(\bk|x)\mapsto  \xi_{\calG}(\bk|x,y)
\]
induces a well-defined isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calG}^{\diamondsuit,x}\simeq \calZ_{\calG}^{x,y}.
\]
\end{enumerate}
\end{Conj}

\subsection{Definition of elliptic diamond series}\label{subsec:ellip_diamond}

In this section we introduce a common generalization of $\xi_{\calG}^{\diamondsuit}(\bk|x)$ and $\xi_{\calG}(\bk|x,y)$.
For a positive integer $K$, a sequence of Eisenstein frames with respect to $\tau$ is an ordered list $\widehat{\calX}(\tau)=({\calX}_1(\tau),\dots,{\calX}_K(\tau))$ of Eisenstein frames with the same parameter $\tau$.
We define its lattice to be the formal disjoint union $\ZZ_{\widehat{\calX}}(\tau):=\ZZ_{\calX_1}(\tau)\sqcup\cdots\sqcup\ZZ_{\calX_K}(\tau)$.
We define the order $\prec$ on this lattice as follows. For $\omega,\Omega\in\ZZ_{\widehat{\calX}}(\tau)$ with $\omega \in\ZZ_{\calX_i}(\tau),\Omega\in\ZZ_{\calX_j}(\tau)$, we write $\omega\prec\Omega$ if either $i<j$ or both $i=j$ and $\omega\prec_i\Omega$.
Here $\prec_i$ denotes the order on $\ZZ_{\calX_i}(\tau)$.

Given a sequence of Eisenstein frames $\widehat{\calX}(\tau):=(\calX_1(\tau),\dots,\calX_K(\tau))$ and $\omega,\Omega\in\ZZ_{\widehat{\calX}}(\tau)$, choose $i,j$ such that $\omega\in\ZZ_{\calX_i}(\tau),\Omega\in\ZZ_{\calX_j}(\tau)$ and put
\[
\zeta_{\omega,\Omega}(\bk|\widehat{\calX}(\tau);t):=\begin{cases}
\displaystyle\sum_{(\bk_i,\dots,\bk_j)=\bk}\zeta_{\omega,\infty\tau}(\bk_i|\calX_i(\tau);t)\left(\prod_{l=i+1}^{j-1}\widehat{\zeta}(\bk_l|\calX_l(\tau);t)\right)\zeta_{-\infty\tau,\Omega}(\bk_j|\calX_j(\tau);t),&i<j\\
\zeta_{\omega,\Omega}(\bk|\calX_i(\tau);t),&i=j\\
\delta_{\bk,\varnothing},&i>j
\end{cases}.
\]
We also write $\zeta_{\omega,\Omega}(\bk|\widehat{\calX}(\tau)):=\zeta_{\omega,\Omega}(\bk|\widehat{\calX}(\tau);0)$. Let $r$ be a positive integer, let $\widehat{\calX}(\tau)=(\calX_1(\tau),\dots,\calX_K(\tau))$ be a sequence of Eisenstein frames, and let $\omega\prec\Omega\in\ZZ_{\widehat{\calX}}(\tau)$ satisfy $\omega\in\ZZ_{\calX_i}(\tau),\Omega\in\ZZ_{\calX_j}(\tau)$. If $i<j$, we use the convention
\[
\sum_{\substack{\omega\prec \omega_1\triangleleft\cdots\triangleleft \omega_r\prec \Omega\\\omega_1,\dots,\omega_r\in\ZZ_{\widehat{\calX}}(\tau)}}:=\sum_{0\leq I_i\leq \cdots\leq I_{j-1}\leq r}\sum_{\substack{\omega\prec \omega_{1}\triangleleft\cdots\triangleleft \omega_{I_i}\\\omega_1,\dots,\omega_{I_i}\in\ZZ_{\calX_i}(\tau)}}\sum_{\substack{\omega_{I_i+1}\triangleleft\cdots\triangleleft \omega_{I_{i+1}}\\\omega_{I_i+1},\dots,\omega_{I_{i+1}}\in\ZZ_{\calX_{i+1}}(\tau)}}\cdots\sum_{\substack{\omega_{I_{j-1}+1}\triangleleft\cdots\triangleleft \omega_{r}\prec \Omega\\\omega_{I_{j-1}+1},\dots,\omega_r\in\ZZ_{\calX_j}(\tau)}}.
\]
If $i=j$, we set
\[
\sum_{\substack{\omega\prec \omega_1\triangleleft\cdots\triangleleft \omega_r\prec\Omega\\\omega_1,\dots,\omega_r\in\ZZ_{\widehat{\calX}}(\tau)}}:=\sum_{\substack{\omega\prec \omega_1\triangleleft\cdots\triangleleft \omega_r\prec \Omega\\\omega_1,\dots,\omega_r\in\ZZ_{\calX_i}(\tau)}}.
\]
In what follows, we use analogous notation without further comment when relations other than $\prec$ and $\triangleleft$ occur in the sums. Then for an index $\bk=(k_1,\dots,k_r)$ we have
\[
\zeta_{\omega,\Omega}(\bk|\widehat{\calX}(\tau);t)=\sum_{\substack{\omega\prec\omega_1\triangleleft\cdots\triangleleft\omega_r\prec \Omega\\\omega_1,\dots,\omega_r\in\ZZ_{\widehat{\calX}}(\tau)}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\widehat{\calX}(\tau)}(\omega_i)}{(\omega_i+t)^{k_i}}.
\]
Here, for a positive integer $k$, we define $\epsilon_k^{\widehat{\calX}(\tau)}(\omega)$ for $\omega\in\ZZ_{\calX_i}(\tau)$ by
\[
\epsilon_k^{\widehat{\calX}(\tau)}(\omega):=\epsilon_k^{\calX_i(\tau)}(\omega).
\]
We write simply $\epsilon_k$ for $\epsilon_k^{\bullet}$ whenever the superscript is clear from the context. For an admissible index $\bk$, the function $\xi_\calG$ defined above can be expressed in terms of the sequence of Eisenstein frames $\widehat{\calX}_{x,y}(\tau):=({\calX}_{x,y}^+(\tau),{\calX}_{x,y}^-(\tau))$ as
\[
\xi_{\calG}(\bk|x,y)=\zeta_{0^+,0^-}(\bk|\widehat{\calX}_{x,y}(\tau)),
\]
where $0^+,0^-$ are the copies of $0$ in the lattices of ${\calX}_{x,y}^+(\tau),{\calX}_{x,y}^-(\tau)$, respectively. Let $\sigma$ be a complex number such that $1,\tau,\sigma$ are linearly independent over $\QQ$. Put $\ZZ(\tau,\sigma):=\ZZ+\ZZ\tau+\ZZ\sigma$. Writing the elements of this group as $n+m\tau+l\sigma$, we order them by the lexicographic order $\prec$ on the triples $(l,m,n)$. Also put $\ZZ_+(\tau,\sigma):=\{\omega\in\ZZ(\tau,\sigma);0\prec\omega\}$. For an Eisenstein frame $\calX(\tau)$ and integers $M<N$, define the sequence of Eisenstein frames $\calX_{M,N}(\tau,\sigma)$ by
\[
\calX_{M,N}(\tau,\sigma):=(\calX^{M\sigma}(\tau),\dots,\calX^{N\sigma}(\tau)).
\]
Here we use the convention $\calX^t(\tau):=(\calX^t)(\tau)$. We call the infinite sequence of Eisenstein frames
\[
\calX(\tau,\sigma):=(\dots,\calX^{-2\sigma}(\tau),\calX^{-\sigma}(\tau),\calX^0(\tau),\calX^{\sigma}(\tau),\calX^{2\sigma}(\tau),\dots)
\]
an elliptic frame. We define its lattice by
\[
\ZZ_{\calX}(\tau,\sigma):=\bigsqcup_{n\in\ZZ}\ZZ_{\calX^{n\sigma}}(\tau)=\cdots\sqcup\ZZ_{\calX^{-2\sigma}}(\tau)\sqcup\ZZ_{\calX^{-\sigma}}(\tau)\sqcup\ZZ_{\calX^0}(\tau)\sqcup\ZZ_{\calX^{\sigma}}(\tau)\sqcup\ZZ_{\calX^{2\sigma}}(\tau)\sqcup\cdots
\]
and equip it with the order $\prec$ induced by the orders on the lattices of the finite sequences of Eisenstein frames $\calX_{M,N}(\tau,\sigma)$. Let $\calX$ be a frame. Given $\omega,\Omega\in\ZZ_{\calX}(\tau,\sigma)$ and an index $\bk$, choose integers $M<N$ such that $\omega,\Omega\in\bigsqcup_{n=M}^N\ZZ_{\calX^{n\sigma}}(\tau)$ and set
\[
\zeta_{\omega,\Omega}(\bk|\calX(\tau,\sigma);t):=\zeta_{\omega,\Omega}(\bk|\calX_{M,N}(\tau,\sigma);t).
\]
By definition, this is independent of the choice of $M,N$. Taking $m,n$ such that $\omega\in\ZZ_{\calX^{m\sigma}}(\tau),\Omega\in\ZZ_{\calX^{n\sigma}}(\tau)$, we can write this sum as
\begin{align*}
&\zeta_{\omega,\Omega}(\bk|{\calX}(\tau,\sigma);t)\\
&=\begin{cases}
\begin{aligned}[c]&\displaystyle\sum_{\substack{0\leq j\\(\bk_0,\bk_1,\dots,\bk_j,\bk_{j+1})=\bk\\\bk_1,\dots\bk_j\neq \varnothing}}\sum_{m<n_1<\cdots<n_j<n}\zeta_{\omega,\infty\tau}(\bk_0|\calX^{m\sigma}(\tau);t)\\*
&\qquad\cdot\left(\prod_{i=1}^j\widehat{\zeta}(\bk_i|\calX^{n_i\sigma}(\tau);t)\right)\zeta_{-\infty\tau,\Omega}(\bk_{j+1}|\calX^{n\sigma}(\tau);t),\end{aligned}&m<n\\
\zeta_{\omega,\Omega}(\bk|\calX^{m\sigma}(\tau);t),&m=n\\
\delta_{\bk,\varnothing},&m>n
\end{cases}.
\end{align*}
To indicate that this is an elliptic analogue of the multiple Eisenstein-type series associated with the frame $\calX$, we also write
\[
\zeta_{\calE,\omega,\Omega}(\bk|\calX;t)(\tau,\sigma):=\zeta_{\omega,\Omega}(\bk|\calX(\tau,\sigma);t).
\]
We write simply $\zeta_{\calE,\omega,\Omega}(\bk|\calX;t)$ when we regard this expression as a function of $\tau,\sigma$. Even when referring to a value, we suppress the arguments if they are clear from the context. We use such notation without further comment below.
For $\calX=(x_1,x_2,x_3,x_4)$ such that exactly one of $\ZZ^{x_1},\dots,\ZZ^{x_4}$ contains $0$, we abbreviate $\zeta_{\calE,0,\Omega}$ to $\zeta_{\calE,\Omega}$.
In these sums, we omit $;t$ when $t=0$. Put $\ZZ_{x,y}^+(\tau,\sigma):=\ZZ_{\calX^+_{x,y}}(\tau,\sigma)$. For an index $\bk$ and $0\prec \Omega\in\ZZ_{x,y}^+(\tau,\sigma)$, we define
\[
\xi^+_{\calE,\Omega}(\bk|x,y;t):=\zeta_{\calE,\Omega}(\bk|\calX_{x,y}^+;t),\quad \xi^+_{\calE,\Omega}(\bk|x,y):=\xi^+_{\calE,\Omega}(\bk|x,y;0).
\]
For an admissible index $\bk$ and $\Omega\in\ZZ_+(\tau,\sigma)$, we define the elliptic diamond series $\xi_{\calE,\Omega}^{\diamondsuit}(\bk|x)$ by
\[
\xi_{\calE,\Omega}^{\diamondsuit}(\bk|x):=\left.\xi^+_{\calE,\Omega}(\bk|x,y)\right|_{y=1-x-\Omega}.
\]
We can write this series as
\begin{align*}
\xi_{\calE,\Omega}^{\diamondsuit}(\bk|x)(\tau,\sigma)=\zeta_{0,0'}(\bk|\calX_{x,1-x-\Omega}^+(\tau,\sigma)).
\end{align*}
Here $0$ denotes the copy of $0$ in the first component of the unshifted frame $\calX_{x,1-x-\Omega}^+$. Writing $\Omega=l\sigma+m\tau+n,\quad l,m,n\in\ZZ$, we let $0'$ denote the copy of $0$ represented by $(n-1)+(1-\Omega)+l\sigma+m\tau$ in the lattice of $(\calX_{x,1-x-\Omega}^+)^{l\sigma+m\tau}$. By definition, when $\Omega\in\ZZ_+(\tau)$, the series is independent of $\sigma$ and we have
\[
\xi_{\calE,\Omega}^{\diamondsuit}(\bk|x)(\tau,\sigma)=\xi_{\calG,\Omega}^{\diamondsuit}(\bk|x)(\tau).
\]
When $\Omega=\sigma$, writing $\bk=(k_1,\dots,k_r)$, we obtain
\[
\xi_{\calE,\sigma}^{\diamondsuit}(\bk|x)(\tau,\sigma)=\sum_{i=0}^r\zeta(k_1,\dots,k_i|\calX_{x,1-x-\sigma}^+(\tau))\zeta_{-\infty\tau,0}(k_{i+1},\dots,k_r|\calX_{x,1-x-\sigma}^-(\tau))=\xi_{\calG}(\bk|x,1-x-\sigma)(\tau).
\]
Thus, replacing $\sigma$ by $1-x-y$, we recover the two-variable function $\xi_\calG$. We collect these series into a family indexed by $\Omega\in\ZZ_+(\tau,\sigma)$ and write
\[
\xi_{\calE}^{\diamondsuit}(\bk|x):=(\xi_{\calE,\Omega}^{\diamondsuit}(\bk|x))_{\Omega}.
\]
For an admissible index $\bk$, we also put
\[
\xi_{\calE,\Omega}^{\diamondsuit,\star}(\bk|x):=\xi_{\calE,\Omega}^{\diamondsuit}(\bk^\star|x),\quad\xi_{\calE}^{\diamondsuit,\star}(\bk|x):=\xi_{\calE}^{\diamondsuit}(\bk^\star|x).
\]
For a nonnegative integer $k$, set
\[
\calZ_{\calE,k}^{\diamondsuit,x}:=\mathrm{span}_\QQ\{\xi_{\calE}^{\diamondsuit}(\bk|x);\bk\in I_0(k)\}
\]
and take the formal direct sum
\[
\calZ_{\calE}^{\diamondsuit,x}:=\bigoplus_{0\leq k}\calZ_{\calE,k}^{\diamondsuit,x}.
\]
We can generalize Conjecture~\ref{conj:isom_eisen} as follows.
\begin{Conj}
The following assertions hold.
\begin{enumerate}[(i)]
\item $\calZ_{\calE}^{\diamondsuit,x}$ is a graded $\QQ$-algebra.
\item The specialization
\[
\xi_{\calE}^{\diamondsuit}(\bk|x)\mapsto \xi^{\diamondsuit}_{\calG}(\bk|x)
\]
induces an isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calE}^{\diamondsuit,x}\simeq \calZ^{\diamondsuit,x}_{\calG}.
\]
\item The specialization
\[
\xi_{\calE}^{\diamondsuit}(\bk|x)\mapsto \xi_{\calG}(\bk|x,y)
\]
induces an isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calE}^{\diamondsuit,x}\simeq \calZ^{x,y}_{\calG}.
\]
\end{enumerate}
\end{Conj}
In what follows, for an index $\bk$ we put
\[
\zeta^\star_{M,N}(\bk|\calX;t):=\zeta_{M,N}(\bk^\star|\calX;t),\quad \zeta^\star_{\calE,\omega,\Omega}(\bk|\calX;t):=\zeta_{\calE,\omega,\Omega}(\bk^\star|\calX;t).
\]
For a complex number $x$, put $\ZZ^x(\tau,\sigma):=\{l\sigma+m\tau+n+x;l,m,n\in\ZZ\}$.
The elliptic analogues of multiple Eisenstein series associated with a frame $\calX$ satisfy the following harmonic relations.
\begin{Prop}[Harmonic relations]\label{prop:ellip_harmonic}
Let $\calX=(x_1,x_2,x_3,x_4)$. The following assertions hold.
\begin{enumerate}[(i)]
\item Let $\omega,\Omega\in\ZZ_{\calX}(\tau,\sigma)$. For every index $\bk$ and every index $\bl$ of maximal height, we have
\begin{align*}
\zeta_{\calE,\omega,\Omega}(\bk|\calX;t)\zeta_{\calE,\omega,\Omega}(\bl|\calX;t)=\zeta_{\calE,\omega,\Omega}(\bk*\bl|\calX;t).
\end{align*}
\item Let $\omega,\Omega\in\ZZ_{\calX}(\tau,\sigma)$. For every index $\bk$, we have
\begin{align*}
\zeta_{\calE,\omega,\Omega}(\bk|\calX;t)\zeta_{\calE,\omega,\Omega}(1|\calX;t)=\zeta_{\calE,\omega,\Omega}(\bk*(1)|\calX;t)+\left(\frac{\partial}{\partial x_3}-\frac{\partial}{\partial x_4}\right)\zeta_{\calE,\omega,\Omega}(\bk|\calX;t).
\end{align*}
\item Put $\calX':=(x_1,x_2,x_4,x_3)$. If $\omega,\Omega\in\ZZ^{x_1}(\tau,\sigma)\sqcup\ZZ^{x_2}(\tau,\sigma)$, then for every index $\bk=(k_1,\dots,k_r)$ we have
\[
\sum_{i=0}^r(-1)^i\zeta_{\calE,\omega,\Omega}(k_1,\dots,k_i|\calX;t)\zeta_{\calE,\omega,\Omega}^\star(k_r,\dots,k_{i+1}|\calX';t)=\delta_{r,0}.
\]
\end{enumerate}
\end{Prop}

\begin{proof}
We first prove (i). The coproduct in the harmonic algebra
\[
(k_1,\dots,k_r)\mapsto \sum_{i=0}^r(k_1,\dots,k_i)\otimes (k_{i+1},\dots,k_r)
\]
sends an index of maximal height to a sum of tensors in which both factors have maximal height. Using this fact and the bialgebra structure of the harmonic algebra (see Hoffman~\cite[Theorem~3.1]{ho2} and Hoffman--Ihara~\cite[Theorem~4.2]{hi}), we deduce from Proposition~\ref{prop:frame_harmonic} that for any sequence of frames $\widehat{\calX}$ and any $\omega,\Omega\in\ZZ_{\widehat{\calX}}$ the identity
\[
\zeta_{\omega,\Omega}(\bk|\widehat{\calX};t)\zeta_{\omega,\Omega}(\bl|\widehat{\calX};t)=\zeta_{\omega,\Omega}(\bk*\bl|\widehat{\calX};t)
\]
holds for every index $\bk$ and every index $\bl$ of maximal height. In particular, taking $\widehat{\calX}=\calX_{M,N}(\tau)$ and passing to the limit as $M\to-\infty,N\to\infty$, we obtain
\[
\zeta_{\omega,\Omega}(\bk|\calX(\tau);t)\zeta_{\omega,\Omega}(\bl|\calX(\tau);t)=\zeta_{\omega,\Omega}(\bk*\bl|\calX(\tau);t).
\]
Taking limits in the endpoints, we see that the identity also holds when $\omega=-\infty\tau$ or $\Omega=\infty\tau$. Hence for every sequence of Eisenstein frames $\widehat{\calX}(\tau)$ we have
\[
\zeta_{\omega,\Omega}(\bk|\widehat{\calX}(\tau);t)\zeta_{\omega,\Omega}(\bl|\widehat{\calX}(\tau);t)=\zeta_{\omega,\Omega}(\bk*\bl|\widehat{\calX}(\tau);t).
\]
Specializing to an elliptic frame gives the desired identity. For (ii), the same argument as in~\cite[Lemma~2.14]{ma3} shows that, for $M,N\in\ZZ_\calX$,
\[
\zeta_{M,N}(\bk|\calX;t)\zeta_{M,N}(1|\calX;t)=\zeta_{M,N}(\bk*(1)|\calX;t)+\left(\frac{\partial}{\partial x_3}-\frac{\partial}{\partial x_4}\right)\zeta_{M,N}(\bk|\calX;t).
\]
Since differentiation acts as a derivation with respect to multiplication, we can use the bialgebra structure of the harmonic algebra and argue as in (i) to obtain the desired identity. For (iii), the same argument as in~\cite[Proposition~3.3]{ma3} shows that, for $M,N\in\ZZ^{x_1}\sqcup\ZZ^{x_2}$,
\[
\sum_{i=0}^r(-1)^i\zeta_{M,N}(k_1,\dots,k_i|\calX;t)\zeta_{M,N}^\star(k_r,\dots,k_{i+1}|\calX';t)=\delta_{r,0}.
\]
Using the bialgebra structure of the harmonic algebra and arguing as in (i), we obtain the desired identity.
\end{proof}
In particular, the elliptic diamond series satisfy the following harmonic relation.
\begin{Cor}[Harmonic relation]
For every admissible index $\bk$ and every index $\bl$ of maximal height, we have
\begin{align*}
\xi_{\calE}^\diamondsuit(\bk|x)\xi_{\calE}^\diamondsuit(\bl|x)=\xi_{\calE}^\diamondsuit(\bk*\bl|x).
\end{align*}
\end{Cor}

The frame $\calX'$ appearing in Proposition~\ref{prop:ellip_harmonic}~(iii) has the following property.
\begin{Prop}\label{prop:ellip_coincide}
Given $\calX=(x_1,x_2,x_3,x_4)$, put $\calX'=(x_1,x_2,x_4,x_3)$. Suppose that $\omega,\Omega\in\ZZ^{x_1}(\tau,\sigma)\sqcup\ZZ^{x_2}(\tau,\sigma)$. If $\bk$ is an index with no consecutive $1$'s, then
\begin{align*}
\zeta_{\calE,\omega,\Omega}(\bk|\calX)=\zeta_{\calE,\omega,\Omega}(\bk|\calX').
\end{align*}
\end{Prop}

\begin{proof}
For an index $\bk=(k_1,\dots,k_r)$ with no consecutive $1$'s, we have
\[
S_{x_3}(z_{k_1,\calX}\cdots z_{k_r,\calX})=S_{x_4}(z_{k_1,\calX}\cdots z_{k_r,\calX})=z_{k_1,\calX}\cdots z_{k_r,\calX}.
\]
It follows that, for $M,N\in\ZZ^{x_1}\sqcup\ZZ^{x_2}$,
\[
\zeta_{M,N}(\bk|\calX)=\zeta_{M,N}(\bk|\calX').
\]
Since the coproduct
\[
(k_1,\dots,k_r)\mapsto \sum_{i=0}^r(k_1,\dots,k_i)\otimes (k_{i+1},\dots,k_r)
\]
preserves the condition of having no consecutive $1$'s in each tensor factor, the assertion follows by the same argument as in the proof of Proposition~\ref{prop:ellip_harmonic}~(i).
\end{proof}

\subsection{A Kaneko--Xu--Yamamoto-type identity}\label{subsec:kxy}
For a frame $\calX=(x_1,x_2,x_3,x_4)$ and $i=1,\dots,4$, we have the natural inclusion $\ZZ^{x_i}(\tau,\sigma)\subset \ZZ_{\calX}(\tau,\sigma)$. We obtain the relation $\trianglelefteq$ from $\prec$ by allowing equality on $\ZZ^{x_1}(\tau,\sigma),\ZZ^{x_4}(\tau,\sigma)$.
For an index $\bk$ and $\Omega\in\ZZ_+(\tau,\sigma)$, set
\begin{align*}
\xi_{\calEK,\Omega}^+(\bk|x,y):=(-1)^{\wt(\bk)}\zeta_{\calE,1-x-y-\Omega,0}(\overleftarrow{\bk}|\calX^+_{1-x-y,y})
\end{align*}
and define
\[
\xi_{\calEK,\Omega}^{\diamondsuit}(\bk|x;t):=\left.\xi_{\calEK,\Omega}^+(\bk|x,y)\right|_{y=1-x-\Omega-t}.
\]
In other words,
\[
\xi_{\calEK,\Omega}^{\diamondsuit}(\bk|x;t)=(-1)^{\wt(\bk)}\zeta_{\calE,t,0}(\overleftarrow{\bk}|\calX^+_{\Omega+t,1-x-\Omega-t}).
\]
We also put $\xi_{\calEK,\Omega}^{\diamondsuit,\star}(\bk|x;t):=\xi_{\calEK,\Omega}^{\diamondsuit}(\bk^\star|x;t)$. Here we use the notation
\[
\bk^\star:=S(\bk)=\sum_{\bl\preceq\bk}\bl.
\]
In what follows, for a nonnegative integer $n$ and an index $\bk=(k_1,\dots,k_r)$, we write $\{k_1,\dots,k_r\}^n$ for the index obtained by concatenating $n$ copies of $\bk$, namely
\[
(\underbrace{\bk,\dots,\bk}_n).
\]
When $n=0$, we take this to be the empty index. Let $\bk$ be a nonempty index. For some nonnegative integer $s$, we can write
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}),\qquad a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1.
\]
We define its Hoffman dual $\bk^{\vee}$ by
\[
\bk^{\vee}:=(a_1,\{1\}^{b_1-1},a_2+1,\dots,\{1\}^{b_{s-1}-1},a_s+1,\{1\}^{b_s-1},a_{s+1}).
\]
When $s=0$, the expression on the right is understood to mean $(a_1-1)$. For an index $\bk=(k_1,\dots,k_r)$, put
\[
\bk_{\up}:=(k_1,\dots,k_{r-1},k_r+1),\quad \bk_{\to}:=(k_1,\dots,k_r,1).
\]
The first formula applies to nonempty indices. Seki~\cite{se1} introduced this arrow notation. To prove the Kaneko--Xu--Yamamoto-type identity, we use the connected sum method of Seki--Yamamoto~\cite{sy}. For the rest of this subsection, fix $\Omega\in\ZZ_+(\tau,\sigma)$ and put $y=1-x-\Omega-t$. We define a connector $C_u(\omega,\nu)$ for $0\preceq\omega\in\ZZ_{x,y}^+(\tau,\sigma), \nu\in\ZZ_{1-x-y,y}^+(\tau,\sigma), \nu\preceq 0$. First, for $\omega\in\ZZ(\tau,\sigma),\nu\in\ZZ(\tau,\sigma)$ with $0\preceq \omega,\quad \nu\preceq 0$, set
\begin{align*}
C_u(\omega,\nu)&=\prod_{\substack{0\preceq j\prec\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+\nu)(j+x+u)(j+1-y+u)(j+x+y-\nu+2u)}{(j+u)(j+x-\nu+2u)(j+1-y+\nu)(j+x+y+u)}\\*
&\qquad\cdot\prod_{\substack{\nu\preceq j\prec 0\\j\in\ZZ(\tau,\sigma)}}\frac{(j-u)(j+1-x-u)(j+1-y)(j+1-x-y-2u)}{j(j+1-x-2u)(j+1-y-u)(j+1-x-y-u)}.
\end{align*}
We interpret such infinite products in the same way as the infinite sums defined earlier in this section. On the lattice of each frame we take the limit of the finite partial products and then multiply the resulting limits. For $\omega,\nu\in\ZZ(\tau,\sigma)$ with $\nu\preceq 0\preceq \omega$, define
\begin{align*}
C_u(\omega,\nu-x)&=C_u(\omega,\nu-y)=\frac{x-\nu+u}{\omega-\nu+x+2u}C_u(\omega,\nu)\\
C_u(\omega,\nu-x-y)&=\frac{(x-\nu+u)(y-\nu-\omega)}{(\omega-\nu+x+2u)(y-\nu+u)}C_u(\omega,\nu)\\
C_u(\omega+x,\nu)&=\frac{(\omega+\nu)(\omega+x+u)}{(\omega+u)(\omega-\nu+x+2u)}C_u(\omega,\nu)\\
C_u(\omega+x,\nu-x)&=C_u(\omega+x,\nu-y)=-\frac{(\omega+x+u)(x-\nu+u)}{(\omega+u)(\omega-\nu+x+2u)}C_u(\omega,\nu)\\
C_u(\omega+x,\nu-x-y)&=-\frac{(\omega+x+u)(x-\nu+u)(\omega+x+y-\nu+2u)}{(\omega+u)(\omega-\nu+x+2u)(y-\nu+u)}C_u(\omega,\nu)\\
C_u(\omega+1-y,\nu)&=C_u(\omega+x+y,\nu)\\
&=\frac{(\omega+\nu)(\omega+x+u)(\omega+1-y+u)}{(\omega+u)(\omega-\nu+x+2u)(\omega+1-y+\nu)}C_u(\omega,\nu)\\
C_u(\omega+1-y,\nu-x)&=C_u(\omega+x+y,\nu-x)\\
&=C_u(\omega+1-y,\nu-y)=C_u(\omega+x+y,\nu-y)=0\\
C_u(\omega+1-y,\nu-x-y)&=C_u(\omega+x+y,\nu-x-y)\\
&=-\frac{(\omega+x+u)(x-\nu+u)(\omega+x+y-\nu+2u)(\omega+1-y+u)}{(\omega+u)(\omega-\nu+x+2u)(y-\nu+u)(\omega+1+x-\nu+2u)}C_u(\omega,\nu).
\end{align*}
Using this connector, we define the connected sum for nonempty indices $\bk=(k_1,\dots,k_r),\bl=(l_1,\dots,l_s)$ by
\begin{align*}
Z^{\star}_{\Omega}(\bk;\bl|x;t,u)(\tau,\sigma)&:=\sum_{\substack{0\prec \omega_1\trianglelefteq\cdots\trianglelefteq\omega_r\preceq\Omega\\\omega_1,\dots,\omega_r\in\ZZ_{x,1-x-\Omega-t}^+(\tau,\sigma)\\t\prec \nu_1\trianglelefteq\cdots\trianglelefteq \nu_s\prec 0\\\nu_1,\dots,\nu_s\in\ZZ_{\Omega+t,1-x-\Omega-t}^+(\tau,\sigma)}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+u)^{k_i}}\right)\left(\prod_{i=1}^s\frac{\epsilon_{l_i}(\nu_i)}{(\nu_i-u)^{l_i}}\right)C_u(\omega_r,\nu_s).
\end{align*}

\begin{Lem}\label{lem:nu_diff}
Let $\omega,\nu\in\ZZ(\tau,\sigma)$ satisfy $0\preceq \omega,\quad \nu\preceq-\omega$. Then
\[
C_u(\omega,\nu)=C_u(\omega,-\omega)\prod_{\substack{\nu\preceq j\prec-\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j-u)(j+1-x-u)(j+\omega+1-y)(j+1-\omega-x-y-2u)}{(j+\omega)(j+1-\omega-x-2u)(j+1-y-u)(j+1-x-y-u)}.
\]
\end{Lem}

\begin{proof}
By definition,
\begin{align*}
C_u(\omega,\nu)&=C_u(\omega,-\omega)\prod_{\substack{0\preceq j\prec\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+\nu)(j+x+\omega+2u)(j+1-y-\omega)(j+x+y-\nu+2u)}{(j-\omega)(j+x-\nu+2u)(j+1-y+\nu)(j+x+y+\omega+2u)}\\*
&\qquad\cdot\prod_{\substack{\nu\preceq j\prec -\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j-u)(j+1-x-u)(j+1-y)(j+1-x-y-2u)}{j(j+1-x-2u)(j+1-y-u)(j+1-x-y-u)}.
\end{align*}
For the first product on the right-hand side, we have
\begin{align*}
&\prod_{\substack{0\preceq j\prec\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+\nu)(j+x+\omega+2u)(j+1-y-\omega)(j+x+y-\nu+2u)}{(j-\omega)(j+x-\nu+2u)(j+1-y+\nu)(j+x+y+\omega+2u)}\\
&=\left(\prod_{\substack{0\preceq j\prec\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+\nu)(j+1-y-\omega)}{(j-\omega)(j+1-y+\nu)}\right)\prod_{\substack{0\preceq j\prec\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+x+\omega+2u)(j+x+y-\nu+2u)}{(j+x-\nu+2u)(j+x+y+\omega+2u)}\\
&=\prod_{\substack{-\omega\preceq j\prec 0\\j\in\ZZ(\tau,\sigma)}}\frac{(j+\omega+\nu)(j+1-y)(j+1-x-\omega-2u)(j+1-x-y+\nu-2u)}{j(j+1-y+\omega+\nu)(j+1-x+\nu-2u)(j+1-x-y-\omega-2u)}\\
&=\frac{y(y-\nu)}{(y-\omega-\nu)(y+\omega)}\left(\prod_{\substack{-\omega\preceq j\prec 0\\j\in\ZZ(\tau,\sigma)}}\frac{(j-y)(j+1-x-\omega-2u)}{j(j+1-x-y-\omega-2u)}\right)\\*
&\qquad\cdot\prod_{\substack{-\omega\preceq j\prec 0\\j\in\ZZ(\tau,\sigma)}}\frac{(j+\omega+\nu)(j+1-x-y+\nu-2u)}{(j-y+\omega+\nu)(j+1-x+\nu-2u)}\\
&=\frac{y(y-\nu)}{(y-\omega-\nu)(y+\omega)}\left(\prod_{\substack{-\omega\preceq j\prec 0\\j\in\ZZ(\tau,\sigma)}}\frac{(j-y)(j+1-x-\omega-2u)}{j(j+1-x-y-\omega-2u)}\right)\\*
&\qquad\cdot\prod_{\substack{\nu\preceq j\prec \omega+\nu\\j\in\ZZ(\tau,\sigma)}}\frac{j(j+1-x-y-\omega-2u)}{(j-y)(j+1-x-\omega-2u)}\\
&=\frac{y(y-\nu)}{(y-\omega-\nu)(y+\omega)}\left(\prod_{\substack{\omega+\nu\preceq j\prec 0\\j\in\ZZ(\tau,\sigma)}}\frac{(j-y)(j+1-x-\omega-2u)}{j(j+1-x-y-\omega-2u)}\right)\\*
&\qquad\cdot\prod_{\substack{\nu\preceq j\prec-\omega\\j\in\ZZ(\tau,\sigma)}}\frac{j(j+1-x-y-\omega-2u)}{(j-y)(j+1-x-\omega-2u)}\\
&=\frac{y(y-\nu)}{(y-\omega-\nu)(y+\omega)}\prod_{\substack{\nu\preceq j\prec-\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+\omega-y)(j+1-x-2u)}{(j+\omega)(j+1-x-y-2u)}\frac{j(j+1-x-y-\omega-2u)}{(j-y)(j+1-x-\omega-2u)}\\
&=\prod_{\substack{\nu\preceq j\prec-\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+\omega+1-y)(j+1-x-2u)}{(j+\omega)(j+1-x-y-2u)}\frac{j(j+1-x-y-\omega-2u)}{(j+1-y)(j+1-x-\omega-2u)},
\end{align*}
which gives the desired identity. In the second equality, we make the substitutions $j\mapsto j+\omega$ and $j\mapsto -j-1$ in the first and second products, respectively, and combine the results. In the fourth equality, we make the substitution $j\mapsto j-\omega-\nu$ in the second product. In the penultimate equality, we make the substitution $j\mapsto j+\omega$ in the first product and combine the two products. We have also used the telescoping product identity
\[
\prod_{-\omega\preceq j\prec 0}\frac{(j+1-y)(j+\omega+\nu-y)}{(j-y)(j+\omega+\nu+1-y)}=\prod_{\nu\preceq j\prec -\omega}\frac{(j-y)(j+\omega+1-y)}{(j+1-y)(j+\omega-y)}=\frac{y(y-\nu)}{(y-\omega-\nu)(y+\omega)}.\qedhere
\]
\end{proof}

We now discuss the convergence of the connected sum. First take $1-x-\Omega$ to be a sufficiently large generic real number. Fix a real number $t\ne0$ near the origin so that $y=1-x-\Omega-t$ is also sufficiently large. Take $u$ on a sufficiently small circle centered at the origin. For $a,b\in\ZZ(\tau,\sigma)$, group the possible values of $\omega_i,\nu_j$ into the respective quadruples
\[
 (a+x,a+1-y,a+x+y,a+1),\qquad (b-x-y,b-y,b-x,b).
\]
With this grouping, the connected sum converges absolutely. We call these the groups based at $a,b$, respectively. At the endpoints we retain only the points in the range of summation. Fix the number of summation variables taking values in each group. The contribution of a group is the sum over all possible values of these variables within the group.

We sketch the proof. Put $\langle z\rangle=1+|z|$. By definition, a group based at $z\in\ZZ(\tau,\sigma)$ containing at least one summation variable but neither of the two final ones contributes $O(\langle z\rangle^{-3})$. On the other hand, when $\omega_r,\nu_s$ belong to the groups based at $a,b$, respectively, the representation in Lemma~\ref{lem:shifted_fac} below gives
\[
|C_u(a,b)|, |C_u(\omega_r,\nu_s)|\ll\min(\langle a\rangle,\langle b\rangle)^{1-2y}.
\]
Fix $\nu_s$. For each of the four possible values of $\omega_r$ in the group based at $a$, the definition expresses $C_u(\omega_r,\nu_s)$ as the product of $C_u(a,b)$ and a rational function of $a,b$. For example,
\[
C_u(a+x,b)=C_u(a,b)\frac{(a+b)(a+x+u)}{(a+u)(a-b+x+2u)}.
\]
Suppose that $\langle a\rangle$ is sufficiently large compared with $\langle b\rangle$. For each of these four points, multiply the corresponding rational function by the factors associated with the summation variables in the group based at $a$, and expand the product in powers of $a^{-1}$. On summing over the group, all terms up to and including the term of order $a^{-2}$ cancel. Combining this with the estimate for $C_u(a,b)$ above, we find that the contribution of the group on the $a$-side, including the connector, is
\[
O(\langle b\rangle^{3-2y}\langle a\rangle^{-3}).
\]
Each term on the $b$-side is $O(\langle b\rangle^{-1})$. The same argument applies with $a,b$ interchanged. When $\langle a\rangle, \langle b\rangle$ are of comparable size, we can use the bound for the connector directly. Since we have taken $y$ sufficiently large, the two groups containing $\omega_r,\nu_s$, respectively, contribute a total of $O(\langle a\rangle^{-3}\langle b\rangle^{-3})$ in all cases, including the factor from the connector. The assertion now follows from $\sum_{m,n\in\ZZ}\langle l\sigma+m\tau+n\rangle^{-3}<\infty$ and the fact that $l$ ranges over a finite set.

Moreover, if we multiply both sides of each identity in Proposition~\ref{prop:kxy_boundary} by $u$, each term on the right-hand sides is holomorphic at $u=0$. Thus the estimates above and the maximum modulus principle allow us to let $u\to0$ term by term after summing over each group. The same argument justifies the comparison of coefficients of powers of $t$ in the proof of Theorem~\ref{thm:kxy} below, since Lemma~\ref{lem:shifted_fac} shows that the products remaining after this limit are uniformly bounded in a neighborhood of $t=0$. Finally, the identity theorem allows us to remove the restriction on $x$.

\begin{Lem}\label{lem:kxy_transport}
Let $\omega\in\ZZ_{x,y}^+(\tau,\sigma),\nu\in\ZZ_{1-x-y,y}^+(\tau,\sigma)$. If $0\preceq\omega\preceq\Omega,t\preceq\nu\prec 0$, then we have
\begin{align*}
\sum_{\substack{\omega\trianglelefteq j\preceq \Omega\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\frac{\epsilon_1(j)}{j+u}C_u(j,\nu)&=-\frac{\epsilon_2(\nu)}{\nu-u}C_u(\omega,\nu)\\
\sum_{\substack{\nu\trianglelefteq j\prec 0\\j\in\ZZ_{1-x-y,y}^+(\tau,\sigma)}}\frac{\epsilon_1(j)}{j-u}C_u(\omega,j)&=-\frac{\epsilon_2(\omega)}{\omega+u}C_u(\omega,\nu),\qquad 0\prec\omega.
\end{align*}
\end{Lem}

\begin{proof}
Let $\omega^+,\nu^+$ denote the immediate successors of $\omega,\nu$ in their respective lattices. On each lattice set
\[
\delta(j):=\begin{cases}
1,&j\trianglelefteq j\\
0,&\mathrm{otherwise}
\end{cases}.
\]
A case-by-case check using the defining formulas shows that
\begin{align*}
\left(\frac{\epsilon_2(\nu)}{\nu-u}+\delta(\omega)\frac{\epsilon_1(\omega)}{\omega+u}\right)C_u(\omega,\nu)&=\left(\frac{\epsilon_2(\nu)}{\nu-u}-(1-\delta(\omega^+))\frac{\epsilon_1(\omega^+)}{\omega^++u}\right)C_u(\omega^+,\nu).
\end{align*}
Replacing $\omega$ by $j$ and rearranging, we obtain
\[
\delta(j)\frac{\epsilon_1(j)}{j+u}C_u(j,\nu)-\delta(j^+)\frac{\epsilon_1(j^+)}{j^++u}C_u(j^+,\nu)+\frac{\epsilon_1(j^+)}{j^++u}C_u(j^+,\nu)=-\frac{\epsilon_2(\nu)}{\nu-u}(C_u(j,\nu)-C_u(j^+,\nu)).
\]
Suppose that $\omega'\in\ZZ_{x,y}^+(\tau,\sigma),\Omega'\in\ZZ(\tau,\sigma)$ satisfy $0\preceq\omega'\preceq\Omega'$ and lie in the lattice of the same frame. Telescoping then gives
\begin{align*}
&\delta(\omega')\frac{\epsilon_1(\omega')}{\omega'+u}C_u(\omega',\nu)-\delta(\Omega')\frac{\epsilon_1(\Omega')}{\Omega'+u}C_u(\Omega',\nu)+\sum_{\substack{\omega'\preceq j\prec \Omega'\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\frac{\epsilon_1(j^+)}{j^++u}C_u(j^+,\nu)\\
&=-\frac{\epsilon_2(\nu)}{\nu-u}(C_u(\omega',\nu)-C_u(\Omega',\nu)).
\end{align*}
We can rewrite this as
\begin{align*}
\sum_{\substack{\omega'\trianglelefteq j\preceq \Omega'\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\frac{\epsilon_1(j)}{j+u}C_u(j,\nu)=\delta(\Omega')\frac{\epsilon_1(\Omega')}{\Omega'+u}C_u(\Omega',\nu)-\frac{\epsilon_2(\nu)}{\nu-u}(C_u(\omega',\nu)-C_u(\Omega',\nu)).
\end{align*}
In particular, taking a positive integer $N$, replacing $\Omega'$ by $\Omega'+N$, and letting $N\to\infty$, we obtain
\begin{align*}
\sum_{\substack{\omega'\trianglelefteq j\prec\Omega'+\infty\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\frac{\epsilon_1(j)}{j+u}C_u(j,\nu)=-\frac{\epsilon_2(\nu)}{\nu-u}(C_u(\omega',\nu)-C_u(\Omega'+\infty,\nu)).
\end{align*}
Here $\Omega'+\infty$ denotes $\infty$ in the lattice of the frame containing $\Omega'$, and $C_u(\Omega'+\infty,\nu)$ is defined by taking the limit. Similarly, writing $\Omega'-\infty$ for $-\infty$ in the lattice of the frame containing $\Omega'$, we have
\begin{align*}
\sum_{\substack{\Omega'-\infty\prec j\prec\Omega'+\infty\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\frac{\epsilon_1(j)}{j+u}C_u(j,\nu)=-\frac{\epsilon_2(\nu)}{\nu-u}(C_u(\Omega'-\infty,\nu)-C_u(\Omega'+\infty,\nu)).
\end{align*}
By definition, the values $C_u(\Omega'+\infty,\nu),C_u(\Omega'-\infty,\nu)$ depend on $\Omega'$ only through the lattice of the frame containing it. In particular, for $\nu\in\ZZ(\tau,\sigma)$ we have
\begin{align*}
C_u(\Omega'+\infty,\nu)&=\prod_{\substack{0\preceq j\prec\Omega'+\infty\\j\in\ZZ(\tau,\sigma)}}\frac{(j+\nu)(j+x+u)(j+1-y+u)(j+x+y-\nu+2u)}{(j+u)(j+x-\nu+2u)(j+1-y+\nu)(j+x+y+u)}\\*
&\qquad\cdot\prod_{\substack{\nu\preceq j\prec 0\\j\in\ZZ(\tau,\sigma)}}\frac{(j-u)(j+1-x-u)(j+1-y)(j+1-x-y-2u)}{j(j+1-x-2u)(j+1-y-u)(j+1-x-y-u)}\\
&=C_u(\Omega'+\tau-\infty,\nu).
\end{align*}
This and the defining formulas imply that, for every $\nu\in\ZZ_{1-x-y,y}^+(\tau,\sigma),\nu\prec 0$,
\[
C_u(\Omega'+\infty,\nu)=C_u(\Omega'+\tau-\infty,\nu).
\]
Thus, if $\omega'\in\ZZ_{x,y}^+(\tau,\sigma),\Omega'\in\ZZ(\tau,\sigma)$ satisfy $0\preceq\omega'\preceq\Omega'$ and lie in the lattice of the same Eisenstein frame, telescoping gives
\begin{align*}
\sum_{\substack{\omega'\trianglelefteq j\preceq \Omega'\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\frac{\epsilon_1(j)}{j+u}C_u(j,\nu)=\delta(\Omega')\frac{\epsilon_1(\Omega')}{\Omega'+u}C_u(\Omega',\nu)-\frac{\epsilon_2(\nu)}{\nu-u}(C_u(\omega',\nu)-C_u(\Omega',\nu)).
\end{align*}
Arguing as above, we obtain
\begin{align*}
\sum_{\substack{\omega'\trianglelefteq j\prec\omega'+\infty\tau\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\frac{\epsilon_1(j)}{j+u}C_u(j,\nu)=-\frac{\epsilon_2(\nu)}{\nu-u}(C_u(\omega',\nu)-C_u(\omega'+\infty\tau,\nu))\\
\sum_{\substack{\omega'-\infty\tau\prec j\prec\omega'+\infty\tau\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\frac{\epsilon_1(j)}{j+u}C_u(j,\nu)=-\frac{\epsilon_2(\nu)}{\nu-u}(C_u(\omega'-\infty\tau,\nu)-C_u(\omega'+\infty\tau,\nu)).
\end{align*}
As before, the values $C_u(\omega'\pm\infty\tau,\nu)$ are defined by taking limits. They depend on $\omega'$ only through the lattice of the Eisenstein frame containing it and satisfy
\[
C_u(\omega'+\infty\tau,\nu)=C_u(\omega'+\sigma-\infty\tau,\nu).
\]
Thus, for $\omega'\in\ZZ_{x,y}^+(\tau,\sigma),\Omega'\in\ZZ(\tau,\sigma)$ satisfying $0\preceq\omega'\preceq\Omega'$, telescoping gives
\[
\sum_{\substack{\omega'\trianglelefteq j\preceq \Omega'\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\frac{\epsilon_1(j)}{j+u}C_u(j,\nu)=\delta(\Omega')\frac{\epsilon_1(\Omega')}{\Omega'+u}C_u(\Omega',\nu)-\frac{\epsilon_2(\nu)}{\nu-u}(C_u(\omega',\nu)-C_u(\Omega',\nu)).
\]
In particular, setting $\omega'=\omega,\Omega'=\Omega$ gives the first identity, since $C_u(\Omega,\nu)=0$ by definition. For the second identity, we use the relation
\begin{align*}
\left(\frac{\epsilon_2(\omega)}{\omega+u}+\delta(\nu)\frac{\epsilon_1(\nu)}{\nu-u}\right)C_u(\omega,\nu)&=\left(\frac{\epsilon_2(\omega)}{\omega+u}-(1-\delta(\nu^+))\frac{\epsilon_1(\nu^+)}{\nu^+-u}\right)C_u(\omega,\nu^+),
\end{align*}
which can be checked case by case using Lemma~\ref{lem:nu_diff} and the defining formulas. The proof now proceeds as for the first identity, using Lemma~\ref{lem:nu_diff} to compute the required limits.
\end{proof}

Applying this lemma to the connected sum gives the following identities, known as transport relations in the connected sum method.
\begin{Prop}[Transport relations]\label{prop:kxy_transport}
For nonempty indices $\bk,\bl$, we have
\begin{align*}
Z^{\star}_{\Omega}(\bk_{\to};\bl|x;t,u)&=-Z^{\star}_{\Omega}(\bk;\bl_{\up}|x;t,u)\\
Z^{\star}_{\Omega}(\bk_{\up};\bl|x;t,u)&=-Z^{\star}_{\Omega}(\bk;\bl_{\to}|x;t,u).
\end{align*}
\end{Prop}
The following boundary conditions hold.
\begin{Prop}[Boundary conditions]\label{prop:kxy_boundary}
For a nonempty index $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
Z^{\star}_{\Omega}(\bk;1|x;t,u)&=-\sum_{\substack{0\prec\omega_1\trianglelefteq\cdots\trianglelefteq\omega_r\preceq \Omega\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^+(\tau,\sigma)}}C_u(\omega_r,t)\prod_{i=1}^r\frac{\epsilon_{k_i+\delta_{i,r}}(\omega_i)}{(\omega_i+u)^{k_i+\delta_{i,r}}}\\
Z^{\star}_{\Omega}(1;\bk|x;t,u)&=-\sum_{\substack{t\prec\nu_1\trianglelefteq\cdots\trianglelefteq\nu_r\prec 0\\\nu_1,\dots,\nu_r\in\ZZ_{1-x-y,y}^+(\tau,\sigma)}}\left(\frac 1u+\frac{\epsilon_2(\nu_r)}{\nu_r-u}\right)C_u(0,\nu_r)\prod_{i=1}^r\frac{\epsilon_{k_i}(\nu_i)}{(\nu_i-u)^{k_i}}.
\end{align*}
\end{Prop}

\begin{proof}
The first identity follows from the second identity in Lemma~\ref{lem:kxy_transport} with $\nu=t$, namely
\[
\sum_{\substack{t\prec j\prec 0\\j\in\ZZ_{1-x-y,y}^+(\tau,\sigma)}}\frac{\epsilon_1(j)}{j-u}C_u(\omega,j)=-\frac{\epsilon_2(\omega)}{\omega+u}C_u(\omega,t).
\]
For the second identity, we use the first identity in Lemma~\ref{lem:kxy_transport} with $\omega=0$, which gives
\[
\sum_{\substack{0\preceq j\preceq \Omega\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\frac{\epsilon_1(j)}{j+u}C_u(j,\nu)=-\frac{\epsilon_2(\nu)}{\nu-u}C_u(0,\nu).
\]
Subtracting $\frac 1uC_u(0,\nu)$ from both sides gives
\[
\sum_{\substack{0\prec j\preceq \Omega\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\frac{\epsilon_1(j)}{j+u}C_u(j,\nu)=-\left(\frac 1u+\frac{\epsilon_2(\nu)}{\nu-u}\right)C_u(0,\nu),
\]
from which the second identity follows.
\end{proof}

\begin{Lem}\label{lem:local_sum}
Suppose that $0\preceq \omega'\triangleleft\Omega'\in\ZZ_{x,y}^+(\tau,\sigma)$. Then in the ring of formal power series in $u$ we have
\begin{align*}
\sum_{0\leq r}u^r\sum_{\substack{\omega'\triangleleft\omega_1\triangleleft\cdots\triangleleft\omega_r\triangleleft\Omega'\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^+(\tau,\sigma)}}\prod_{i=1}^r\frac{\epsilon_1(\omega_i)}{\omega_i}=\prod_{\substack{\omega'\triangleleft j\triangleleft \Omega'\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\begin{cases}
1+\frac uj,&j\in\ZZ(\tau,\sigma)\\
\left(1-\frac uj\right)^{-1},&j\in\ZZ^x(\tau,\sigma)\\
1-\frac uj,&j\in\ZZ^{1-y}(\tau,\sigma)\\
\left(1+\frac uj\right)^{-1},&j\in\ZZ^{x+y}(\tau,\sigma)
\end{cases}.
\end{align*}
\end{Lem}

\begin{proof}
If $\omega',\Omega'$ lie in the lattice of the same frame, the proof is analogous to that of~\cite[Lemma~2.6]{ma3}. The general case follows by multiplying the resulting identities.
\end{proof}

For nonempty indices $\bk=(k_1,\dots,k_r),\bl=(l_1,\dots,l_s)$, define their circled harmonic product by
\[
\bk\circledast \bl:=((k_1,\dots,k_{r-1})*(l_1,\dots,l_{s-1}),k_r+l_s).
\]
This is the notation of Kaneko--Yamamoto~\cite{ky}.

\begin{Lem}\label{lem:kxy}
For a nonempty index $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
&\sum_{\substack{0\prec\omega_1\triangleleft\cdots\triangleleft\omega_r\preceq \Omega\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^+(\tau,\sigma)}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i+\delta_{i,r}}(\omega_i)}{\omega_i^{k_i+\delta_{i,r}}}\right)\prod_{\substack{0\prec j\triangleleft\omega_r\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\begin{cases}1-\frac tj,&j\in\ZZ(\tau,\sigma)\\
\left(1+\frac tj\right)^{-1},&j\in\ZZ^x(\tau,\sigma)\\
\left(1-\frac tj\right)^{-1},&j\in\ZZ^{1-y}(\tau,\sigma)\\
1+\frac tj,&j\in\ZZ^{x+y}(\tau,\sigma)
\end{cases}\\
&=\sum_{0\leq j}\xi_{\calE,\Omega}^{\diamondsuit}(\bk\circledast \{1\}^{j+1}|x)(-t)^j.
\end{align*}
\end{Lem}

\begin{proof}
Using Lemma~\ref{lem:local_sum}, we argue as in the proof of~\cite[Lemma~2.7]{ma3}.
\end{proof}

The following analogue of the identity of Kaneko--Xu--Yamamoto~\cite{kxy} generalizes our earlier result~\cite[Theorem~6.4]{ma3}.
\begin{Thm}[Kaneko--Xu--Yamamoto-type identity]\label{thm:kxy}
Let $\bk$ be a nonempty index. Then in the ring of formal power series in $t$ we have
\[
\sum_{0\leq j}(-1)^j\xi_{\calE,\Omega}^{\diamondsuit}((\bk^{\vee})^{\star}\circledast \{1\}^{j+1}|x)t^{j+1}=\xi^{\diamondsuit,\star}_{\calEK,\Omega}(\bk|x;t).
\]
\end{Thm}

\begin{proof}
Since $t+x+y=1-\Omega\in\ZZ(\tau,\sigma)$, the definition gives, for $\omega\in\ZZ_+(\tau,\sigma)$,
\begin{align*}
\lim_{u\to 0}uC_u(\omega,t)&=\frac{(y+t)(x+\omega+t)}{(y+t-\omega)(x+t)}\lim_{u\to 0}uC_u(\omega,t+x+y)\\
&=\frac{(y+t)(x+\omega+t)}{(y+t-\omega)(x+t)}\lim_{u\to 0}u\prod_{\substack{0\preceq j\prec\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+t+x+y)(j+x+u)(j+1-y+u)(j-t+2u)}{(j+u)(j-y-t+2u)(j+1+x+t)(j+x+y+u)}\\
&=-\frac{(y+t)(x+\omega+t)}{(y+t-\omega)(x+t)}\frac{\omega t}{\omega-t}\prod_{\substack{0\preceq j\prec\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+1-t)(j+x)(j+1-y)(j+t+x+y)}{(j+1)(j+1+x+t)(j-y-t)(j+x+y)}\\
&=-\frac{\omega t}{\omega-t}\prod_{\substack{0\preceq j\prec\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+1-t)(j+x)(j+1-y)(j+t+x+y)}{(j+1)(j+x+t)(j+1-y-t)(j+x+y)}\\
&=-t\prod_{\substack{0\prec j\triangleleft\omega\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\begin{cases}1-\frac tj,&j\in\ZZ(\tau,\sigma)\\
\left(1+\frac tj\right)^{-1},&j\in\ZZ^x(\tau,\sigma)\\
\left(1-\frac tj\right)^{-1},&j\in\ZZ^{1-y}(\tau,\sigma)\\
1+\frac tj,&j\in\ZZ^{x+y}(\tau,\sigma)
\end{cases}.
\end{align*}
By the definition of the connector, the final expression for the limit is also valid for all $0\prec\omega\in\ZZ^x(\tau,\sigma)$. On the other hand, for $\nu\in\ZZ_{1-x-y,y}^+(\tau,\sigma),\nu\prec 0$ we have
\[
\lim_{u\to 0}C_u(0,\nu)=1.
\]
Applying Proposition~\ref{prop:kxy_transport} a total of $\wt(\bk)-1$ times gives
\[
Z^\star_{\Omega}(\bk;1|x;t,u)=(-1)^{\wt(\bk)-1}Z^\star_{\Omega}(1;\overleftarrow{\bk}^{\vee}|x;t,u).
\]
Applying Proposition~\ref{prop:kxy_boundary} to this identity, multiplying both sides by $u$, and letting $u\to 0$, we obtain
\begin{align*}
&t\sum_{\substack{0\prec\omega_1\trianglelefteq\cdots\trianglelefteq\omega_r\preceq \Omega\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^+(\tau,\sigma)}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i+\delta_{i,r}}(\omega_i)}{\omega_i^{k_i+\delta_{i,r}}}\right)\prod_{\substack{0\prec j\triangleleft\omega_r\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\begin{cases}1-\frac tj,&j\in\ZZ(\tau,\sigma)\\
\left(1+\frac tj\right)^{-1},&j\in\ZZ^x(\tau,\sigma)\\
\left(1-\frac tj\right)^{-1},&j\in\ZZ^{1-y}(\tau,\sigma)\\
1+\frac tj,&j\in\ZZ^{x+y}(\tau,\sigma)
\end{cases}\\
&=(-1)^{\wt(\bk)}\zeta_{\calE,t,0}((\overleftarrow{\bk}^{\vee})^\star|\calX_{1-x-y,y}^+)\\
&=\xi_{\calEK,\Omega}^{\diamondsuit,\star}(\bk^{\vee}|x;t).
\end{align*}
Applying Lemma~\ref{lem:kxy} with $\bk\mapsto \bk^\star$ to the left-hand side, we obtain
\[
\sum_{0\leq j}(-1)^j\xi_{\calE,\Omega}^{\diamondsuit}(\bk^{\star}\circledast \{1\}^{j+1}|x)t^{j+1}=\xi^{\diamondsuit,\star}_{\calEK,\Omega}(\bk^\vee|x;t).
\]
The substitution $\bk\mapsto \bk^{\vee}$ gives the desired identity.
\end{proof}

\subsection{Families of relations}\label{subsec:ellip_relations}

Theorem~\ref{thm:kxy} yields various families of relations for elliptic diamond series. The argument follows the same lines as in our earlier work~\cite[Sections~2 and 6]{ma3}. In this subsection we omit proofs that can be carried out in the same way.

By Proposition~\ref{prop:ellip_harmonic}~(i), for every index $\bk$ and every index $\bl$ of maximal height we have the harmonic relation
\[
\xi^{\diamondsuit}_{\calEK,\Omega}(\bk|x;t)\xi^{\diamondsuit}_{\calEK,\Omega}(\bl|x;t)=\xi^{\diamondsuit}_{\calEK,\Omega}(\bk*\bl|x;t).
\]
Thus, defining the star harmonic product by $\bk\star\bl:=S^{-1}(\bk^\star*\bl^\star)$, we obtain
\[
\xi^{\diamondsuit,\star}_{\calEK,\Omega}(\bk|x;t)\xi^{\diamondsuit,\star}_{\calEK,\Omega}(\bl|x;t)=\xi^{\diamondsuit,\star}_{\calEK,\Omega}(\bk\star\bl|x;t).
\]
For nonempty indices, applying Theorem~\ref{thm:kxy} to both sides and comparing the coefficients of $t^{n}$ gives the following analogue of Kawashima's relation~\cite{kaw}. It generalizes the fourth identity in our earlier result~\cite[Theorem~2.10 (i)]{ma3} and the first identity in Theorem~6.6 of the same paper.

\begin{Thm}[Kawashima-type relation]\label{thm:kawashima}
Let $n$ be a positive integer. For every nonempty index $\bk$ and every nonempty index $\bl$ of maximal height, we have
\[
\sum_{\substack{1\leq i,j\\i+j=n}}\xi_{\calE}^\diamondsuit((\bk^\vee)^\star\circledast\{1\}^i|x)\xi_{\calE}^\diamondsuit((\bl^\vee)^\star\circledast\{1\}^j|x)=-\xi_{\calE}^{\diamondsuit}(((\bk\star\bl)^{\vee})^\star\circledast \{1\}^{n}|x).
\]
\end{Thm}

Let $\bk$ be an admissible index. For some nonnegative integer $s$, we can write
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1),\qquad a_1,\dots,a_s,b_1,\dots,b_s\geq 1.
\]
We define its dual by
\[
\bk^\dagger:=(\{1\}^{b_s-1},a_s+1,\dots,\{1\}^{b_1-1},a_1+1).
\]
The following theorem generalizes our earlier results~\cite[Theorems~2.12 and 6.7]{ma3}.
\begin{Thm}[Duality]\label{thm:duality}
For $\Omega\in\ZZ_+(\tau,\sigma)$ and an admissible index $\bk$, we have
\[
\xi_{\calE,\Omega}^{\diamondsuit}(\bk|x)=\xi_{\calE,\Omega}^{\diamondsuit}(\bk^\dagger|1-x-\Omega).
\]
\end{Thm}

\begin{proof}
For an index $\bk=(k_1,\dots,k_r)$, Proposition~\ref{prop:ellip_harmonic}~(iii) gives
\[
\sum_{i=0}^r(-1)^i\xi_{\calEK,\Omega}^{\diamondsuit}(k_1,\dots,k_i|x;t)\xi_{\calEK,\Omega}^{\diamondsuit,\star}(k_r,\dots,k_{i+1}|1-x-\Omega-t;t)=\delta_{r,0}.
\]
Applying Theorem~\ref{thm:kxy} and arguing as in the proof of~\cite[Theorem~2.12]{ma3}, we obtain the desired identity.
\end{proof}

In what follows, put $\mathfrak{H}:=\QQ\langle X,Y\rangle$ and identify the index $\bk=(k_1,\dots,k_r)$ with the word $YX^{k_1-1}\cdots YX^{k_r-1}$. Hoffman~\cite{ho1} introduced this formulation. For a positive integer $n$, define the derivation $\partial_n$ on $\mathfrak{H}$ by
\[
\partial_n(X):=Y(Y+X)^{n-1}X,\quad \partial_n(Y):=-Y(Y+X)^{n-1}X.
\]
This is the derivation $\partial_n$ defined by Ihara--Kaneko--Zagier~\cite[Section~6]{ikz}. We use these derivations to define the map $\Delta_u:\mathfrak{H}\to \mathfrak{H}[[u]]$ by
\[
\Delta_u:=\exp\left(\sum_{0<n}\frac{\partial_n}{n}(-u)^n\right).
\]
The following analogues of the derivation relations of Ihara--Kaneko--Zagier~\cite{ikz} generalize our earlier results~\cite[Theorems~2.15, 2.16 and 6.8]{ma3}.
\begin{Thm}[Derivation relations]\label{thm:derivation}
The following assertions hold.
\begin{enumerate}[(i)]
\item For $\Omega\in\ZZ_+(\tau,\sigma)$, a positive integer $n$, and $w\in Y\mathfrak{H}X$, we have
\[
\xi_{\calE,\Omega}^{\diamondsuit}(\partial_n(w)|x)=-\delta_{n,1}\frac d{dx}\xi_{\calE,\Omega}^\diamondsuit(w|x).
\]
\item Let $\Omega\in\ZZ_+(\tau,\sigma)$ and $w\in Y\mathfrak{H}X$. Then in the ring of formal power series in $u$ we have
\[
\xi_{\calE,\Omega}^{\diamondsuit}(\Delta_u(w)|x)=\xi_{\calE,\Omega}^{\diamondsuit}(w|x+u).
\]
\end{enumerate}
\end{Thm}

\begin{proof}
By Proposition~\ref{prop:ellip_harmonic}~(ii), for $w\in Y\mathfrak{H}$ we have
\[
\xi_{\calEK,\Omega}^{\diamondsuit}(w*Y|x;t)=\xi_{\calEK,\Omega}^\diamondsuit(w|x;t)\xi_{\calEK,\Omega}^{\diamondsuit}(Y|x;t)+\frac d{dx}\xi_{\calEK,\Omega}^{\diamondsuit}(w|x;t).
\]
Using Theorem~\ref{thm:kxy}, we now obtain (i) as in the proof of Theorem~2.15 of our earlier paper on two-variable analogues of multiple zeta values. Part (ii) follows from (i) as in the proof of Theorem~2.16 of that paper.
\end{proof}

For $\Omega\in\ZZ_+(\tau,\sigma)$ and a positive integer $k\geq 2$, define
\[
\zeta_{\calE,\Omega}(k)(\tau,\sigma):=\sum_{\substack{0\prec j\prec\Omega\\j\in\ZZ(\tau,\sigma)}}\frac 1{j^k},\quad \zeta_{\calE,\Omega}(k|x)(\tau,\sigma):=\sum_{\substack{0\preceq j\prec\Omega\\j\in\ZZ(\tau,\sigma)}}\frac 1{(j+x)^k}.
\]
For nonnegative integers $k,r,s$, write $I_0(k,r,s)$ for the set of admissible indices of weight $k$, depth $r$, and height $s$. The following analogue of the Ohno--Zagier relation~\cite{oza} generalizes our earlier results~\cite[Theorems~2.17 and 6.9]{ma3}.
\begin{Thm}[Ohno--Zagier-type relation]\label{thm:ohno-zagier}
Suppose that $\Omega\in\ZZ_+(\tau,\sigma), \alpha+\beta=u+v,\alpha\beta=w$. Then in the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_{\calE,\Omega}^{\diamondsuit}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\frac 1{uv-w}\left(1-\left(\prod_{\substack{0\prec j\prec \Omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j-\alpha)(j-\beta)}{(j-u)(j-v)}\right)\prod_{\substack{0\preceq j\prec\Omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+x)(j+x+u-v)}{(j+x+u-\alpha)(j+x+u-\beta)}\right).
\end{align*}
\end{Thm}

\begin{proof}
Applying Theorem~\ref{thm:derivation} and arguing as in the proof of~\cite[Theorem~2.17]{ma3}, we obtain
\begin{align*}
&1-(uv-w)\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_{\calE,\Omega}^{\diamondsuit}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\exp\left(\sum_{0<n}\frac{(-1)^{n-1}}{n}(w-uv)^n\xi_{\calE,\Omega}^{\diamondsuit}\left(YX^{2n-1}\frac 1{(1-Xu)^n(1-Xv)^n}\bigg|x-v\right)\right).
\end{align*}
The rest of the argument is the same as in the proof of Theorem~6.9 of that paper.
\end{proof}

Write $I_0(k,r)$ for the set of admissible indices of weight $k$ and depth $r$. Theorem~\ref{thm:ohno-zagier} has the following consequence.
\begin{Cor}[Sum formula]\label{cor:sum_formula}
For $\Omega\in\ZZ_+(\tau,\sigma)$ and positive integers $k>r\geq 1$, we have
\[
\sum_{\bk\in I_0(k,r)}\xi_{\calE,\Omega}^{\diamondsuit}(\bk|x)=\zeta_{\calE,\Omega}(k)+(-1)^{k-r}\binom{k-2}{r-1}\zeta_{\calE,\Omega}(k|x).
\]
\end{Cor}
For a positive integer $k\geq 2$, put
\[
\zeta_{\calE,\Omega}(k;t)(\tau,\sigma):=\sum_{\substack{0\prec j\prec\Omega\\j\in\ZZ(\tau,\sigma)}}\frac 1{(j+t)^k}.
\]
For $k\geq 2$, we have
\[
\xi_{\calEK,\Omega}^{\diamondsuit}(k|x;t)=\zeta_{\calE,\Omega}(k)-\zeta_{\calE,\Omega}(k;t).
\]
Using this identity and Theorem~\ref{thm:kxy}, we obtain the following result by the same argument as in the proofs of~\cite[Theorems~2.20 and 6.11]{ma3}.
\begin{Thm}[Cyclic sum formula]\label{thm:cyclic}
Let $\Omega\in\ZZ_+(\tau,\sigma)$. For every index $\bk=(k_1,\dots,k_r)$ with at least one component greater than or equal to $2$, we have
\begin{align*}
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi_{\calE,\Omega}^{\diamondsuit}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x)\\
&=\sum_{i=1}^r\xi_{\calE,\Omega}^{\diamondsuit}(k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i+1|x)+(-1)^rk(\xi^{\diamondsuit}_{\calE,\Omega}(k+1|x)-\zeta_{\calE,\Omega}(k+1))\\
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi_{\calE,\Omega}^{\diamondsuit,\star}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x)=k\zeta_{\calE,\Omega}(k+1),
\end{align*}
where $k:=\wt(\bk)$.
\end{Thm}
The counterparts of the first and second identities for multiple zeta values were proved by Hoffman--Ohno~\cite{ho} and Ohno--Wakabayashi~\cite{ow}, respectively.

\subsection{Two-one formula}\label{subsec:ellip_two-one_formula}
In what follows, when summing over $\ZZ(\tau,\sigma)$, we write $\omega=l\sigma+m\tau+n$ and sum over $n,m,l$ in that order. We use the analogous convention for sums over $\ZZ(\tau)$. For $\Omega\in\ZZ_+(\tau,\sigma)$ and an index $\bk=(k_1,\dots,k_r)$ of maximal height, define
\begin{align*}
\zeta_{\calE,\Omega}(\bk)(\tau,\sigma):=\sum_{\substack{0\prec\omega_1\prec\dots\prec\omega_r\prec\Omega\\\omega_1,\dots,\omega_r\in\ZZ(\tau,\sigma)}}\frac 1{\omega_1^{k_1}\cdots \omega_r^{k_r}}.
\end{align*}

Ohno--Zudilin~\cite{ozu} conjectured the two-one formula, and Zhao~\cite{z} proved it. We conjecture the following elliptic analogue of a special case of that formula.
\begin{Conj}[Two-one formula]
For a nonempty index $(k_1,\dots,k_r)$ and $\Omega\in\ZZ_+(\tau,\sigma)$, we have
\begin{align*}
\xi_{\calE,\Omega}^{\diamondsuit,\star}(1,\{2\}^{k_1},\dots,1,\{2\}^{k_r}|x)=\sum_{\bl\preceq (2k_1+1,\dots,2k_r+1)}2^{\dep(\bl)}\zeta_{\calE,\Omega}(\bl).
\end{align*}
\end{Conj}

Write the word corresponding to an index $\bk$ as
\[
Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s}Y^{a_{s+1}-1},\qquad s\geq 0,a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1
\]
and define
\[
\mu^{-1}(\bk):=\begin{cases}
Y^{a_1-1}XY^{b_1-1}X\cdots Y^{a_s-1}XY^{b_s-1}XY^{a_{s+1}-1},&a_1\geq 2\\
Y^{b_1}XY^{a_2-1}XY^{b_2-1}X\cdots Y^{a_s-1}XY^{b_s-1}XY^{a_{s+1}-1},&a_1=1
\end{cases}.
\]
When $s=0$, we use the convention $\mu^{-1}(\{1\}^{a_1-1})=(\{1\}^{a_1-1})$. Identifying words with indices, we obtain a bijection on the set of indices. For an index $\bk$, we define $\mu(\bk)$ to be its image under the inverse bijection. We next introduce the block shuffle product of Hirose--Sato~\cite{hs1}. We define the bilinear product $\widetilde{\sh}$ on $\QQ\oplus Y\mathfrak{H}$ recursively by requiring that, for words $w,v\in \QQ\oplus Y\mathfrak{H}$ and positive integers $k,l$,
\begin{align*}
w\bsh 1&=1\bsh w=w\\
wYX^{k-1}\bsh vYX^{l-1}&=(w\bsh vYX^{l-1})YX^{k-1}+(wYX^{k-1}\bsh v)YX^{l-1}-\begin{cases}
0,&w=v=1\\
(w\bsh v)X^{k+l},&\mathrm{otherwise}
\end{cases}.
\end{align*}
The following conjecture corresponds to~\cite[Conjecture~6.26 (ii)]{ma3}.
\begin{Conj}
Let $\bk$ be an admissible index and $\bl$ an index of maximal height with all components odd. Then
\begin{align*}
\xi_\calE^{\diamondsuit,\star}(\mu(\bk\bsh\bl)|x)=\xi_\calE^{\diamondsuit,\star}(\mu(\bk)|x)\xi_\calE^{\diamondsuit,\star}(\mu(\bl)|x).
\end{align*}
\end{Conj}

\subsection{Interpolated Ohno--Zagier-type relations}\label{subsec:ellip_t-ohno-zagier}
For an index $\bk$, put
\[
S^t(\bk)=\sum_{\bl\preceq\bk}t^{\dep(\bk)-\dep(\bl)}\bl.
\]
Yamamoto~\cite{y} introduced this map. For an admissible index we set $\xi^{\diamondsuit,t}_{\calE,\Omega}(\bk|x):=\xi_{\calE,\Omega}^\diamondsuit(S^t(\bk)|x)$. We also define the formal power series in $u,v,w$ given by
\[
\Phi_{\calE,\Omega}^{\diamondsuit,t}(u,v,w|x):=\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_{\calE,\Omega}^{\diamondsuit,t}(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}.
\]
In this subsection, let $p,q$ be complex numbers with $p\neq 0$ and $0<|q|<1$. For complex numbers $a,\nu$, we define the rising factorial in terms of the gamma function by
\begin{align*}
(a)_\nu:=\frac{\Gamma(a+\nu)}{\Gamma(a)}
\end{align*}
and write $(a_1,\dots,a_r)_{\nu}:=(a_1)_{\nu}\cdots(a_r)_{\nu}$. Let $a$ be a complex number and let $n$ be either an integer or $\infty$. We define the $q$-shifted factorial by
\[
(a;q)_n=\begin{cases}
\displaystyle\prod_{k=0}^{n-1}(1-aq^k),&n\geq 0\\
\displaystyle\frac 1{\prod_{k=1}^{-n}(1-aq^{-k})},&n<0
\end{cases}
\]
and write $(a_1,\dots,a_r;q)_n:=(a_1;q)_{n}\cdots(a_r;q)_n$. We then set
\begin{align*}
\theta(a;q):=(a,q/a;q)_{\infty}.
\end{align*}
Similarly, we write $\theta(a_1,\dots,a_r;q):=\theta(a_1;q)\cdots\theta(a_r;q)$. For a complex number $a$ and an integer $n$, define the elliptic shifted factorial by
\begin{align*}
(a;p,q)_n:=\begin{cases}
\displaystyle\prod_{k=0}^{n-1}\theta(ap^k;q),&n\geq 0\\
\displaystyle\frac 1{\prod_{k=1}^{-n}\theta(ap^{-k};q)},&n<0
\end{cases}
\end{align*}
and write $(a_1,\dots,a_r;p,q)_{n}:=(a_1;p,q)_{n}\cdots(a_r;p,q)_{n}$. We first prove a lemma that we will use to construct analogues of hypergeometric series.

\begin{Lem}\label{lem:shifted_fac}
Let $\Omega=l\sigma+m\tau+n\in\ZZ_+(\tau,\sigma)$. Put $p=e^{2\pi i\sigma},q=e^{2\pi i\tau}$ and, for $1\leq j\leq r$, set $A_j=e^{2\pi ia_j}, B_j=e^{2\pi ib_j}$. If $a_1+\cdots+a_r=b_1+\cdots+b_r$, then
\begin{align*}
&\prod_{\substack{0\preceq j\prec \Omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+a_1)\cdots(j+a_r)}{(j+b_1)\cdots(j+b_r)}\\
&=\frac{(a_1,\dots,a_r)_{\Omega}}{(b_1,\dots,b_r)_{\Omega}}\frac{(A_1q,\dots,A_rq;q)_{\infty}}{(B_1q,\dots,B_rq;q)_{\infty}}\frac{(B_1p^lq^{m+1},\dots,B_rp^lq^{m+1};q)_{\infty}}{(A_1p^lq^{m+1},\dots,A_rp^lq^{m+1};q)_{\infty}}\frac{(A_1p,\dots,A_rp;p,q)_l}{(B_1p,\dots,B_rp;p,q)_l}.
\end{align*}
In particular, the product on the left-hand side converges.
\end{Lem}

\begin{proof}
We first consider the case $l=0$. If $m=0$, the assertion follows from
\[
\prod_{\substack{0\preceq j\prec \Omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+a_1)\cdots(j+a_r)}{(j+b_1)\cdots(j+b_r)}=\prod_{j=0}^{n-1}\frac{(j+a_1)\cdots(j+a_r)}{(j+b_1)\cdots(j+b_r)}=\frac{(a_1,\dots,a_r)_n}{(b_1,\dots,b_r)_n}.
\]
Next suppose that $m>0$. Using the infinite product representations of the gamma and sine functions, we obtain
\begin{align*}
&\prod_{\substack{0\preceq j\prec \Omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+a_1)\cdots(j+a_r)}{(j+b_1)\cdots(j+b_r)}\\
&=\left(\prod_{0\leq j}\frac{(j+a_1)\cdots(j+a_r)}{(j+b_1)\cdots(j+b_r)}\right)\left(\prod_{h=1}^{m-1}\prod_{j\in\ZZ}\frac{(h\tau+j+a_1)\cdots(h\tau+j+a_r)}{(h\tau+j+b_1)\cdots(h\tau+j+b_r)}\right)\\*
&\qquad\cdot\prod_{\substack{j<n\\j\in\ZZ}}\frac{(m\tau+j+a_1)\cdots(m\tau+j+a_r)}{(m\tau+j+b_1)\cdots(m\tau+j+b_r)}\\
&=\frac{\Gamma(b_1)\cdots\Gamma(b_r)}{\Gamma(a_1)\cdots\Gamma(a_r)}\left(\prod_{h=1}^{m-1}\frac{\sin\pi(h\tau+a_1)\cdots\sin\pi(h\tau+a_r)}{\sin\pi(h\tau+b_1)\cdots\sin\pi(h\tau+b_r)}\right)\\*
&\qquad\cdot\frac{\Gamma(1-b_1-m\tau)\cdots\Gamma(1-b_r-m\tau)}{\Gamma(1-a_1-m\tau)\cdots\Gamma(1-a_r-m\tau)}\frac{(a_1+m\tau,\dots,a_r+m\tau)_n}{(b_1+m\tau,\dots,b_r+m\tau)_n}\\
&=\frac{(a_1,\dots,a_r)_{\Omega}}{(b_1,\dots,b_r)_{\Omega}}\prod_{h=1}^{m}\frac{\sin\pi(h\tau+a_1)\cdots\sin\pi(h\tau+a_r)}{\sin\pi(h\tau+b_1)\cdots\sin\pi(h\tau+b_r)}.
\end{align*}
Moreover,
\begin{align*}
\prod_{h=1}^{m}\frac{\sin\pi(h\tau+a_1)\cdots\sin\pi(h\tau+a_r)}{\sin\pi(h\tau+b_1)\cdots\sin\pi(h\tau+b_r)}
&=\prod_{h=1}^{m}\frac{(1-e^{2\pi i(h\tau+a_1)})\cdots(1-e^{2\pi i(h\tau+a_r)})}{(1-e^{2\pi i(h\tau+b_1)})\cdots(1-e^{2\pi i(h\tau+b_r)})}=\frac{(A_1q,\dots,A_rq;q)_m}{(B_1q,\dots,B_rq;q)_m}
\end{align*}
and hence
\begin{align*}
\prod_{\substack{0\preceq j\prec \Omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+a_1)\cdots(j+a_r)}{(j+b_1)\cdots(j+b_r)}
&=\frac{(a_1,\dots,a_r)_{\Omega}}{(b_1,\dots,b_r)_{\Omega}}\frac{(A_1q,\dots,A_rq;q)_m}{(B_1q,\dots,B_rq;q)_m}.
\end{align*}
This proves the identity in this case. In particular, passing to the limit over the nonnegative half of the lattice gives
\begin{align*}
\prod_{\substack{0\preceq j\\j\in\ZZ(\tau)}}\frac{(j+a_1)\cdots(j+a_r)}{(j+b_1)\cdots(j+b_r)}
&=\frac{\Gamma(b_1)\cdots\Gamma(b_r)}{\Gamma(a_1)\cdots\Gamma(a_r)}\frac{(e^{2\pi ia_1}q,\dots,e^{2\pi ia_r}q;q)_{\infty}}{(e^{2\pi ib_1}q,\dots,e^{2\pi ib_r}q;q)_{\infty}}.
\end{align*}
Multiplying this identity by its counterpart for the negative half of the lattice, obtained by the substitution $j\mapsto -j-1$, we obtain
\begin{align*}
\prod_{\substack{j\in\ZZ(\tau)}}\frac{(j+a_1)\cdots(j+a_r)}{(j+b_1)\cdots(j+b_r)}
&=\frac{\sin\pi a_1\cdots\sin\pi a_r}{\sin\pi b_1\cdots\sin\pi b_r}\frac{(A_1q,\dots,A_rq,q/A_1,\dots,q/A_r;q)_{\infty}}{(B_1q,\dots,B_rq,q/B_1,\dots,q/B_r;q)_{\infty}}=\frac{\theta(A_1,\dots,A_r;q)}{\theta(B_1,\dots,B_r;q)}.
\end{align*}
For $l>0$, the formulas above give
\begin{align*}
&\prod_{\substack{0\preceq j\prec \Omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+a_1)\cdots(j+a_r)}{(j+b_1)\cdots(j+b_r)}\\
&=\left(\prod_{\substack{0\preceq j\\j\in\ZZ(\tau)}}\frac{(j+a_1)\cdots(j+a_r)}{(j+b_1)\cdots(j+b_r)}\right)\left(\prod_{h=1}^{l-1}\prod_{j\in\ZZ(\tau)}\frac{(h\sigma+j+a_1)\cdots(h\sigma+j+a_r)}{(h\sigma+j+b_1)\cdots(h\sigma+j+b_r)}\right)\\*
&\qquad\cdot\prod_{\substack{j\prec m\tau+n\\j\in\ZZ(\tau)}}\frac{(l\sigma+j+a_1)\cdots(l\sigma+j+a_r)}{(l\sigma+j+b_1)\cdots(l\sigma+j+b_r)}\\
&=\frac{\Gamma(b_1)\cdots\Gamma(b_r)}{\Gamma(a_1)\cdots\Gamma(a_r)}\frac{(A_1q,\dots,A_rq;q)_{\infty}}{(B_1q,\dots,B_rq;q)_{\infty}}\prod_{h=1}^{l-1}\frac{\theta(A_1p^h,\dots,A_rp^h;q)}{\theta(B_1p^h,\dots,B_rp^h;q)}\\*
&\qquad\cdot\frac{\Gamma(1-b_1-l\sigma)\cdots\Gamma(1-b_r-l\sigma)}{\Gamma(1-a_1-l\sigma)\cdots\Gamma(1-a_r-l\sigma)}\frac{(p^{-l}q/A_1,\dots,p^{-l}q/A_r;q)_{\infty}}{(p^{-l}q/B_1,\dots,p^{-l}q/B_r;q)_{\infty}}\\*
&\qquad\cdot\frac{(a_1+l\sigma,\dots,a_r+l\sigma)_{m\tau+n}}{(b_1+l\sigma,\dots,b_r+l\sigma)_{m\tau+n}}\frac{(A_1p^lq,\dots,A_rp^lq;q)_m}{(B_1p^lq,\dots,B_rp^lq;q)_m}\\
&=\frac{(a_1,\dots,a_r)_{\Omega}}{(b_1,\dots,b_r)_{\Omega}}\frac{(A_1q,\dots,A_rq;q)_{\infty}}{(B_1q,\dots,B_rq;q)_{\infty}}\frac{(B_1p^lq^{m+1},\dots,B_rp^lq^{m+1};q)_{\infty}}{(A_1p^lq^{m+1},\dots,A_rp^lq^{m+1};q)_{\infty}}\prod_{h=1}^{l}\frac{\theta(A_1p^h,\dots,A_rp^h;q)}{\theta(B_1p^h,\dots,B_rp^h;q)}\\
&=\frac{(a_1,\dots,a_r)_{\Omega}}{(b_1,\dots,b_r)_{\Omega}}\frac{(A_1q,\dots,A_rq;q)_{\infty}}{(B_1q,\dots,B_rq;q)_{\infty}}\frac{(B_1p^lq^{m+1},\dots,B_rp^lq^{m+1};q)_{\infty}}{(A_1p^lq^{m+1},\dots,A_rp^lq^{m+1};q)_{\infty}}\frac{(A_1p,\dots,A_rp;p,q)_l}{(B_1p,\dots,B_rp;p,q)_l},
\end{align*}
which proves the desired identity.
\end{proof}

Let $0\preceq\Omega=l\sigma+m\tau+n\in\ZZ(\tau,\sigma)$ and suppose that $b_1+\cdots+b_r-a_1-\cdots-a_r=k\in\ZZ$. If $k\geq 0$, choose auxiliary parameters $c_1,\dots,c_k$ avoiding the zeros of the auxiliary denominators and put
\[
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\Omega}(\tau,\sigma):=\frac{c_1\cdots c_k}{(\Omega+c_1)\cdots(\Omega+c_k)}\prod_{\substack{0\preceq j\prec \Omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+a_1)\cdots(j+a_r)(j+c_1+1)\cdots(j+c_k+1)}{(j+b_1)\cdots(j+b_r)(j+c_1)\cdots(j+c_k)}.
\]
Put $p=e^{2\pi i\sigma},q=e^{2\pi i\tau}$, set $A_j=e^{2\pi ia_j}, B_j=e^{2\pi ib_j}$ for $1\leq j\leq r$, and set $C_j=e^{2\pi ic_j}$ for $1\leq j\leq k$. By Lemma~\ref{lem:shifted_fac}, we have
\begin{align*}
&\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\Omega}(\tau,\sigma)\\
&=\frac{c_1\cdots c_k}{(\Omega+c_1)\cdots(\Omega+c_k)}\frac{(a_1,\dots,a_r,c_1+1,\dots,c_k+1)_{\Omega}}{(b_1,\dots,b_r,c_1,\dots,c_k)_{\Omega}}\\*
&\qquad\cdot\frac{(A_1q,\dots,A_rq;q)_{\infty}}{(B_1q,\dots,B_rq;q)_{\infty}}\frac{(B_1p^lq^{m+1},\dots,B_rp^lq^{m+1};q)_{\infty}}{(A_1p^lq^{m+1},\dots,A_rp^lq^{m+1};q)_{\infty}}\frac{(A_1p,\dots,A_rp;p,q)_l}{(B_1p,\dots,B_rp;p,q)_l}\\
&=\frac{(a_1,\dots,a_r)_{\Omega}}{(b_1,\dots,b_r)_{\Omega}}\frac{(A_1q,\dots,A_rq;q)_{\infty}}{(B_1q,\dots,B_rq;q)_{\infty}}\frac{(B_1p^lq^{m+1},\dots,B_rp^lq^{m+1};q)_{\infty}}{(A_1p^lq^{m+1},\dots,A_rp^lq^{m+1};q)_{\infty}}\frac{(A_1p,\dots,A_rp;p,q)_l}{(B_1p,\dots,B_rp;p,q)_l}.
\end{align*}
Thus the definition is independent of the choice of $c_1,\dots,c_k$. If $k<0$, we define
\[
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\Omega}(\tau,\sigma):=\left[\begin{matrix}b_1,\dots,b_r\\a_1,\dots,a_r\end{matrix}\right]_{\Omega}(\tau,\sigma)^{-1}.
\]
Let $0\preceq\Omega\in\ZZ(\tau,\sigma)$. Suppose that $b_1+\cdots+b_r-a_1-\cdots-a_r$ is an integer greater than or equal to $2$ and that one of $a_1,\dots,a_r$ is $-\Omega$. Define
\[
\EH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{1}(\tau,\sigma):=\sum_{\substack{0\preceq \omega\preceq\Omega\\\omega\in\ZZ(\tau,\sigma)}}\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\omega}(\tau,\sigma).
\]
In this notation we suppress $\tau,\sigma$ when they are clear from the context. We shall use the convergence of this sum, a consequence of Theorem~\ref{thm:general_eisen_reduction} below. Aoki--Kombu--Ohno~\cite{ako} studied the Ohno--Zagier-type generating function for multiple zeta-star values, and Li--Qin~\cite[Theorem~3.5]{lq} generalized it to interpolated multiple zeta values. In our earlier work~\cite[Theorem~6.13]{ma3}, we generalized both results. The following theorem gives an elliptic analogue of that generalization.

\begin{Thm}\label{thm:t-ohno-zagier}
Let $\Omega\in\ZZ_+(\tau,\sigma)$. Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
&\alpha+\beta=u+tv,\quad \alpha\beta=t(uv-w)\\
&\gamma+\delta=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
Then in the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Phi_{\calE,\Omega}^{\diamondsuit,t}(u,v,w|x)\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\EH7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,x-v+\Omega,1-\Omega}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,1+v-\Omega,x+\Omega}{1}-1\right).
\end{align*}
\end{Thm}

\begin{proof}
Using Lemma~\ref{lem:local_sum} and arguing as in the proof of~\cite[Theorem~2.26]{ma3}, we obtain, for $y=1-x-\Omega$,
\begin{align*}
\Phi_{\calE,\Omega}^{\diamondsuit,t}(u,v,w|x)&=\sum_{0\preceq \omega\prec\Omega}\prod_{\substack{0\preceq j\prec\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+1-\gamma)(j+1-\delta)(j+x+\alpha)(j+x+\beta)(j+1-y-v)(j+x+y)}{(j+1-\alpha)(j+1-\beta)(j+x+\gamma)(j+x+\delta)(j+1-y)(j+x+y+v)}\\*
&\qquad\cdot\frac{(2\omega+x)(x+\gamma+\delta)}{(\omega-\gamma)(\omega-\delta)(\omega+x+\gamma)(\omega+x+\delta)}-\frac 1{\gamma\delta}.
\end{align*}
Rewriting this expression using the definitions gives the desired identity.
\end{proof}
For a nonnegative integer $r$ and complex numbers $a_1,\dots,a_{r+1},b_1,\dots,b_r$, whenever the series on the right is defined, we write
\[
\EF{r+1}r{a_1,\dots,a_{r+1}}{b_1,\dots,b_r}{1}:=\EH{r+1}{a_1,\dots,a_{r+1}}{b_1,\dots,b_r,1}{1}.
\]
We also obtain the following representation, which generalizes the first representation in~\cite[Theorem~6.16]{ma3}.

\begin{Thm}\label{thm:t-aoki-ohno}
Let $\Omega\in\ZZ_+(\tau,\sigma)$. Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
&\alpha+\beta=u+tv,\quad \alpha\beta=t(uv-w)\\
&\gamma+\delta=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
Then in the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Phi_{\calE,\Omega}^{\diamondsuit,t}(u,v,w|x)\\
&=-\frac 1{\gamma\delta}+\frac 1{\gamma\delta}\left[\begin{matrix}x,x+\gamma+\delta\\x+\gamma,x+\delta\end{matrix}\right]_{\Omega}\left[\begin{matrix}1-\alpha-\beta+\gamma,1-\alpha-\beta+\delta\\1-\alpha-\beta,1-v\end{matrix}\right]_{\Omega-1}\\*
&\qquad\cdot\EF98{-\alpha-\beta,1-\frac{\alpha+\beta}2,-\alpha,-\beta,1-x-\alpha-\beta,-\gamma,-\delta,x-v+\Omega,1-\Omega}{-\frac{\alpha+\beta}2,1-\alpha,1-\beta,x,1-\alpha-\beta+\gamma,1-\alpha-\beta+\delta,1-x-\gamma-\delta-\Omega,\Omega-\alpha-\beta}{1}.
\end{align*}
\end{Thm}

\begin{proof}
In the formula of Theorem~\ref{thm:t-ohno-zagier}, we apply Theorem~\ref{thm:ellip_bailey} below with $(a,b,c,d,e,f,g,\Omega)$ equal to
\[
(x,x+\alpha,x+\beta,1,-\gamma,-\delta,x-v+\Omega,\Omega-1).
\]
Simplifying gives the desired identity.
\end{proof}

In what follows, write $\Phi_{\calE,\Omega}^{\diamondsuit}:=\Phi_{\calE,\Omega}^{\diamondsuit,0},\Phi_{\calE,\Omega}^{\diamondsuit,\star}:=\Phi_{\calE,\Omega}^{\diamondsuit,1}$. Taking the limit as $t\to 1$ in Theorem~\ref{thm:t-aoki-ohno} gives the following corollary, which generalizes the first representation in~\cite[Corollary~6.17]{ma3}.

\begin{Cor}\label{cor:aoki-ohno}
Let $\Omega\in\ZZ_+(\tau,\sigma)$. Then in the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Phi_{\calE,\Omega}^{\diamondsuit,\star}(u,v,w|x)-\Phi_{\calE,\Omega}^{\diamondsuit,\star}(u,v,uv|x)\\
&=(uv-w)\sum_{\substack{0\prec\omega\prec\Omega\\\omega\in\ZZ(\tau,\sigma)}}\left[\begin{matrix}1-u,1-x-u-v,x-v+\Omega,1-\Omega\\1-v,x,1-x-u-\Omega,\Omega-u-v\end{matrix}\right]_{\omega}\frac{2\omega-u-v}{\omega(\omega-u)(\omega-u-v)((\omega-u)(\omega-v)-w)}.
\end{align*}
\end{Cor}

The following is an elliptic analogue of Dougall's ${}_7F_6$ summation formula~\cite[Section~4.3]{ba}.

\begin{Thm}\label{thm:ellip_dougall}
Let $0\preceq\Omega\in\ZZ(\tau,\sigma)$. If $1+2a+\Omega=b+c+d+e$, then
\begin{align*}
&\EF76{a,1+\frac a2,b,c,d,e,-\Omega}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a+\Omega}1\\
&=\left[\begin{matrix}1+a,1+a-b-c,1+a-b-d,1+a-c-d\\1+a-b,1+a-c,1+a-d,1+a-b-c-d\end{matrix}\right]_{\Omega}.
\end{align*}
\end{Thm}

\begin{proof}
Taking the limit as $t\to 0$ in Theorem~\ref{thm:t-ohno-zagier} gives, for $\gamma+\delta=u-v,\gamma\delta=w-uv$,
\begin{align*}
\Phi_{\calE,\Omega}^{\diamondsuit}(u,v,w|x)&=\frac 1{uv-w}\left(1-\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\EF76{x,1+\frac x2,x+u,-\gamma,-\delta,x-v+\Omega,1-\Omega}{\frac x2,1-u,1+x+\gamma,1+x+\delta,1+v-\Omega,x+\Omega}{1}\right).
\end{align*}
Now replace $\gamma,\delta$ by $u-\alpha,u-\beta$, respectively. Then $\alpha+\beta=u+v,\alpha\beta=w$ and
\begingroup\medmuskip=3.1mu
\begin{align*}
&\Phi_{\calE,\Omega}^{\diamondsuit}(u,v,w|x)\\
&=\frac 1{uv-w}\left(1-\frac{x(x+u-v)}{(x+u-\alpha)(x+u-\beta)}\EF76{x,1+\frac x2,x+u,\alpha-u,\beta-u,x-v+\Omega,1-\Omega}{\frac x2,1-u,1+x+u-\alpha,1+x+u-\beta,1+v-\Omega,x+\Omega}{1}\right).
\end{align*}
\endgroup
Comparing this with the expression for the left-hand side given by Theorem~\ref{thm:ohno-zagier}, we obtain
\begin{align*}
&\EF76{x,1+\frac x2,x+u,\alpha-u,\beta-u,x-v+\Omega,1-\Omega}{\frac x2,1-u,1+x+u-\alpha,1+x+u-\beta,1+v-\Omega,x+\Omega}{1}\\
&=\frac{(x+u-\alpha)(x+u-\beta)}{x(x+u-v)}\left[\begin{matrix}1-\alpha,1-\beta\\1-u,1-v\end{matrix}\right]_{\Omega-1}\left[\begin{matrix}x,x+u-v\\x+u-\alpha,x+u-\beta\end{matrix}\right]_{\Omega}\\
&=\left[\begin{matrix}1-\alpha,1-\beta,1+x,1+x+u-v\\1-u,1-v,1+x+u-\alpha,1+x+u-\beta\end{matrix}\right]_{\Omega-1}.
\end{align*}
Replace $\Omega$ by $\Omega+1$ and then replace $x,x+u,\alpha-u,\beta-u,x-v+\Omega+1$ by $a,b,c,d,e$, respectively. The condition $\alpha+\beta=u+v$ becomes $1+2a+\Omega=b+c+d+e$, giving the desired identity.
\end{proof}

The summation formula of Frenkel--Turaev~\cite[Theorem~5.5.2]{ft} generalizes Dougall's ${}_7F_6$ summation formula to a different form of elliptic hypergeometric series. The relation between their formula and Theorem~\ref{thm:ellip_dougall} remains to be investigated.

We next give an analogue for ${}_7H_7^{\calE,+}$ of a special case of the contiguous relations in~\cite[Corollary~6.1]{ma2}.
\begin{Lem}\label{lem:ellip_contiguous}
Let $\Omega\in\ZZ_+(\tau,\sigma)$. Suppose that one of $b,c,d,e,f,g$ is $-\Omega$ and that
\[
1+3a=b+c+d+e+f+g.
\]
Then the following identities hold.
\begin{enumerate}[(i)]
\item We have
\begin{align*}
&a\EH7{1+\frac a2,b,c,d,e,f,g}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g}{1}\\
&=\frac{(e+f+g-a)(a-e)(a-f)(a-g)}{(e+f-a)(e+g-a)(f+g-a)}\\
&\qquad+\frac{efg(1+a-b-c)(1+a-b-d)(1+a-c-d)}{(e+f-a)(e+g-a)(f+g-a)(1+a-b)(1+a-c)(1+a-d)}\\*
&\qquad\cdot(a+1)\EH7{1+\frac{a+1}2,b,c,d,e+1,f+1,g+1}{\frac{a+1}2,2+a-b,2+a-c,2+a-d,1+a-e,1+a-f,1+a-g}{1}.
\end{align*}
\item We have
\begin{align*}
&a\EH7{1+\frac a2,b,c,d,e,f,g}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g}{1}\\
&=\frac{(g-f-1)(a-b)(a-c)(a-d)(a-e)(a-f)}{(g-1)(a-b-f)(a-c-f)(a-d-f)(a-e-f)}\\
&\qquad+\frac{f(a-f)(1+a-b-g)(1+a-c-g)(1+a-d-g)(1+a-e-g)}{(g-1)(1+a-g)(a-b-f)(a-c-f)(a-d-f)(a-e-f)}\\*
&\qquad\cdot a\EH7{1+\frac{a}2,b,c,d,e,f+1,g-1}{\frac{a}2,1+a-b,1+a-c,1+a-d,1+a-e,a-f,2+a-g}{1}.
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
We first prove (i). For $0\preceq\omega\in\ZZ(\tau,\sigma)$, put
\begin{align*}
E_\omega&:=\frac{(\omega+e+f+g-a)(\omega+a-e)(\omega+a-f)(\omega+a-g)}{(e+f-a)(e+g-a)(f+g-a)}\\*
&\qquad\cdot\left[\begin{matrix}b,c,d,e,f,g\\1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g\end{matrix}\right]_{\omega}.
\end{align*}
Using the relation
\[
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\omega+1}=\frac{(\omega+a_1)\cdots(\omega+a_r)}{(\omega+b_1)\cdots(\omega+b_r)}\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\omega},\qquad b_1+\cdots+b_r-a_1-\cdots-a_r\in\ZZ,
\]
we compute
\begin{align*}
E_\omega-E_{\omega+1}&=(2\omega+a)\left[\begin{matrix}b,c,d,e,f,g\\1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g\end{matrix}\right]_{\omega}\\
&\qquad-\frac{efg(1+a-b-c)(1+a-b-d)(1+a-c-d)}{(e+f-a)(e+g-a)(f+g-a)(1+a-b)(1+a-c)(1+a-d)}\\*
&\qquad\cdot (2\omega+a+1)\left[\begin{matrix}b,c,d,e+1,f+1,g+1\\2+a-b,2+a-c,2+a-d,1+a-e,1+a-f,1+a-g\end{matrix}\right]_{\omega}.
\end{align*}
Summing over $0\preceq \omega\preceq\Omega$ gives, on the right-hand side,
\begin{align*}
&a\EH7{1+\frac a2,b,c,d,e,f,g}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g}{1}\\
&\qquad-\frac{efg(1+a-b-c)(1+a-b-d)(1+a-c-d)}{(e+f-a)(e+g-a)(f+g-a)(1+a-b)(1+a-c)(1+a-d)}\\*
&\qquad\cdot(a+1)\EH7{1+\frac{a+1}2,b,c,d,e+1,f+1,g+1}{\frac{a+1}2,2+a-b,2+a-c,2+a-d,1+a-e,1+a-f,1+a-g}{1}.
\end{align*}
On the left-hand side, telescoping in $n$ gives
\begin{align*}
&\sum_{\substack{0\preceq \omega\preceq \Omega\\\omega\in\ZZ(\tau,\sigma)}}(E_\omega-E_{\omega+1})\\
&=\sum_{0<l}\sum_{m\in\ZZ}\sum_{n\in\ZZ}(E_{l\sigma+m\tau+n}-E_{l\sigma+m\tau+n+1})+\sum_{0<m}\sum_{n\in\ZZ}(E_{m\tau+n}-E_{m\tau+n+1})+\sum_{0\leq n}(E_n-E_{n+1})\\
&=\sum_{0<l}\sum_{m\in\ZZ}(E_{l\sigma+m\tau-\infty}-E_{l\sigma+m\tau+\infty})+\sum_{0<m}(E_{m\tau-\infty}-E_{m\tau+\infty})+E_0-E_{\infty}.
\end{align*}
The first equality holds because $E_{\omega}$ is identically $0$ for $\Omega\prec\omega$. Here we write
\[
E_{\omega\pm\infty}:=\lim_{n\to\pm\infty}E_{\omega+n}.
\]
By definition, for $l>0, m\in\ZZ$ or $l=0, m>0$, we have
\[
E_{l\sigma+m\tau-\infty}=E_{l\sigma+(m-1)\tau+\infty}.
\]
Substituting this identity and telescoping in $m$, we obtain
\begin{align*}
&\sum_{\substack{0\preceq \omega\preceq \Omega\\\omega\in\ZZ(\tau,\sigma)}}(E_\omega-E_{\omega+1})\\
&=\sum_{0<l}\sum_{m\in\ZZ}(E_{l\sigma+(m-1)\tau+\infty}-E_{l\sigma+m\tau+\infty})+\sum_{0<m}(E_{(m-1)\tau+\infty}-E_{m\tau+\infty})+E_0-E_{\infty}\\
&=\sum_{0<l}(E_{l\sigma-\infty\tau}-E_{l\sigma+\infty\tau})-E_{\infty\tau}+E_0,
\end{align*}
where we write
\[
E_{\omega\pm\infty\tau}:=\lim_{n\to\pm\infty}E_{\omega+n\tau}.
\]
By definition, for $l>0$ we have
\[
E_{l\sigma-\infty\tau}=E_{(l-1)\sigma+\infty\tau}.
\]
Substituting this identity and telescoping in $l$, we obtain
\begin{align*}
\sum_{\substack{0\preceq \omega\preceq \Omega\\\omega\in\ZZ(\tau,\sigma)}}(E_\omega-E_{\omega+1})
&=\sum_{0<l}(E_{(l-1)\sigma+\infty\tau}-E_{l\sigma+\infty\tau})-E_{\infty\tau}+E_0\\
&=E_0.
\end{align*}
Here we have used the fact that, for all sufficiently large integers $l$, the value of $E_{l\sigma+\infty\tau}$ is $0$. Since $E_0$ is given explicitly by
\[
E_0=\frac{(e+f+g-a)(a-e)(a-f)(a-g)}{(e+f-a)(e+g-a)(f+g-a)},
\]
substitution gives the desired identity. Part (ii) follows from (i) by the same argument as in the proof of~\cite[Theorem~3.2]{ma2}.
\end{proof}

Applying this lemma to the representation in Theorem~\ref{thm:t-ohno-zagier} gives the following result.
\begin{Prop}\label{prop:xi_contiguous}
Let $\Omega\in\ZZ_+(\tau,\sigma)$. Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad\alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
Then
\begin{align*}
&1+(x+\Omega+\gamma)(x+\Omega+\delta)\Phi_{\calE,\Omega}^{\diamondsuit,t}(u,v,w|x+1)\\
&=\frac{(x+\Omega)(x+\Omega+\alpha-v)(x+\Omega+\beta-v)(x+\alpha+\beta)}{(x+\Omega-v)(x+\alpha)(x+\beta)(x+\gamma+\delta)}(1+(x+\gamma)(x+\delta)\Phi_{\calE,\Omega}^{\diamondsuit,t}(u,v,w|x))\\
&1+(x+\Omega+\gamma)(x+\Omega+\delta)\Phi_{\calE,\Omega+1}^{\diamondsuit,t}(u,v,w|x)\\
&=\frac{\Omega(x+\Omega)(x+\Omega+\alpha-v)(x+\Omega+\beta-v)}{(\Omega-v)(\Omega-\alpha)(\Omega-\beta)(x+\Omega-v)}(1+(\Omega-v-\gamma)(\Omega-v-\delta)\Phi_{\calE,\Omega}^{\diamondsuit,t}(u,v,w|x)).
\end{align*}
\end{Prop}

\begin{proof}
The case $\Omega=1$ follows directly from Theorem~\ref{thm:t-ohno-zagier}. We may therefore assume that $1\prec\Omega$. To prove the first identity, apply Lemma~\ref{lem:ellip_contiguous}~(i) with
\[
(a,b,c,d,e,f,g)=(x,-\gamma,-\delta,1-\Omega,x+\alpha,x+\beta,x-v+\Omega).
\]
Rewriting the result using Theorem~\ref{thm:t-ohno-zagier} and simplifying gives the first identity. For the second identity, apply Lemma~\ref{lem:ellip_contiguous}~(ii) with
\[
(a,b,c,d,e,f,g)=(x,x+\alpha,x+\beta,-\gamma,-\delta,x-v+\Omega,1-\Omega).
\]
Rewriting the result using Theorem~\ref{thm:t-ohno-zagier} and simplifying gives the second identity.
\end{proof}

\subsection{An elliptic analogue of Bailey's transformation}\label{subsec:ellip_bailey}
In the ring of formal power series in $s,t,u,v,w$, with coefficients in the noncommutative polynomial algebra, define
\begin{align*}
W(s,t,u,v,w):=\sum_{0\leq n,m}u^nv^m\left(Y\frac 1{1+Xw+Y(w-s)}X\right)^n\left(YX\frac 1{1+X(w-t)}\frac 1{1+Xw}\right)^m.
\end{align*}
We then have the following result.
\begin{Thm}\label{thm:9f8}
Let $\Omega\in\ZZ_+(\tau,\sigma)$ and let $\alpha,\beta,\gamma,\delta$ satisfy
\[
\alpha+\beta=s,\quad \alpha\beta=u,\quad \gamma+\delta=t,\quad\gamma\delta=v.
\]
Then in the ring of formal power series in $s,t,u,v,w$ we have
\begin{align*}
&\xi_{\calE,\Omega}^{\diamondsuit}(W(s,t,u,v,w)|x)\\
&=\frac{x(x-s)}{(x-\alpha)(x-\beta)}\left[\begin{matrix}1+w-\gamma,1+w-\delta\\1+w,1+w-t\end{matrix}\right]_{\Omega-1}\left[\begin{matrix}x-w,x-w+t\\x-w+\gamma,x-w+\delta\end{matrix}\right]_{\Omega}\\*
&\qquad\cdot\EF98{x,1+\frac x2,\alpha,\beta,x-w+\gamma,x-w+\delta,1+w-t,x+w-s+\Omega,1-\Omega}{\frac x2,1+x-\alpha,1+x-\beta,1+w-\gamma,1+w-\delta,x-w+t,1+s-w-\Omega,x+\Omega}{1}.
\end{align*}
\end{Thm}

\begin{proof}
Using Lemma~\ref{lem:local_sum}, we argue as in the proof of~\cite[Theorem~2.41 (i)]{ma3}.
\end{proof}

We need a lemma for the proof of the next theorem.
\begin{Lem}\label{lem:reverse}
Let $0\preceq \Omega\in\ZZ(\tau,\sigma)$. The following assertions hold.
\begin{enumerate}[(i)]
\item Let $\omega\in\ZZ(\tau,\sigma), 0\preceq \omega\preceq \Omega$. If $b_1+\cdots+b_r-a_1-\cdots-a_r\in\ZZ$, then
\[
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\Omega-\omega}=\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\Omega}\left[\begin{matrix}1-b_1-\Omega,\dots,1-b_r-\Omega\\1-a_1-\Omega,\dots,1-a_r-\Omega\end{matrix}\right]_{\omega}.
\]
\item If $b_1+\cdots+b_r-a_1-\cdots-a_r+\Omega$ is an integer greater than or equal to $2$, then
\begin{align*}
\EF{r+1}{r}{a_1,\dots,a_r,-\Omega}{b_1,\dots,b_r}1=\left[\begin{matrix}a_1,\dots,a_r,-\Omega\\b_1,\dots,b_r,1\end{matrix}\right]_{\Omega}\EF{r+1}{r}{1-b_1-\Omega,\dots,1-b_r-\Omega,-\Omega}{1-a_1-\Omega,\dots,1-a_r-\Omega}1.
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
We first prove (i). If $a_1+\cdots+a_r=b_1+\cdots+b_r$, then by definition
\begin{align*}
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\Omega-\omega}&=\prod_{\substack{0\preceq j\prec\Omega-\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(a_1+j)\cdots(a_r+j)}{(b_1+j)\cdots(b_r+j)}\\
&=\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\Omega}\prod_{\substack{\Omega-\omega\preceq j\prec\Omega\\j\in\ZZ(\tau,\sigma)}}\frac{(b_1+j)\cdots(b_r+j)}{(a_1+j)\cdots(a_r+j)}.
\end{align*}
Making the substitution $j\mapsto \Omega-1-j$ gives
\begin{align*}
\prod_{\substack{\Omega-\omega\preceq j\prec\Omega\\j\in\ZZ(\tau,\sigma)}}\frac{(b_1+j)\cdots(b_r+j)}{(a_1+j)\cdots(a_r+j)}&=\left[\begin{matrix}1-b_1-\Omega,\dots,1-b_r-\Omega\\1-a_1-\Omega,\dots,1-a_r-\Omega\end{matrix}\right]_{\omega},
\end{align*}
which proves the desired identity. If $b_1+\cdots+b_r-a_1-\cdots-a_r=k$ is a positive integer, the definition gives
\begin{align*}
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\Omega-\omega}=
\frac{c_1\cdots c_k}{(\Omega-\omega+c_1)\cdots(\Omega-\omega+c_k)}\left[\begin{matrix}a_1,\dots,a_r,c_1+1,\dots,c_k+1\\b_1,\dots,b_r,c_1,\dots,c_k\end{matrix}\right]_{\Omega-\omega}.
\end{align*}
This reduces the problem to the preceding case. The argument is similar when $k$ is a negative integer. To prove (ii), note that (i) gives
\begin{align*}
\left[\begin{matrix}a_1,\dots,a_r,-\Omega\\b_1,\dots,b_r,1\end{matrix}\right]_{\Omega-\omega}=\left[\begin{matrix}a_1,\dots,a_r,-\Omega\\b_1,\dots,b_r,1\end{matrix}\right]_{\Omega}\left[\begin{matrix}1-b_1-\Omega,\dots,1-b_r-\Omega,-\Omega\\1-a_1-\Omega,\dots,1-a_r-\Omega,1\end{matrix}\right]_{\omega}.
\end{align*}
Summing over $0\preceq \omega\preceq \Omega$ and making the substitution $\omega\mapsto \Omega-\omega$ on the left-hand side, we obtain the desired identity.
\end{proof}

Define the anti-automorphism $\iota:\mathfrak{H}\to\mathfrak{H}$ by $\iota(X):=Y,\iota(Y):=X$. The following theorem is an elliptic analogue of Bailey's two-term transformation for a terminating ${}_9F_8$ series~\cite[Section~4.3, Eq.~(7)]{ba}.

\begin{Thm}\label{thm:ellip_bailey}
Let $0\preceq\Omega\in\ZZ(\tau,\sigma)$. Suppose that
\[
w=1+2a-b-c-d,\quad 2+3a=b+c+d+e+f+g-\Omega.
\]
Then we have
\begin{align*}
&\EF98{a,1+\frac a2,b,c,d,e,f,g,-\Omega}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g,1+a+\Omega}1\\
&=\left[\begin{matrix}1+a,1+a-e-f,1+w-e,1+w-f\\1+w,1+w-e-f,1+a-e,1+a-f\end{matrix}\right]_{\Omega}\\*
&\qquad\cdot\EF98{w,1+\frac w2,w+b-a,w+c-a,w+d-a,e,f,g,-\Omega}{\frac w2,1+a-b,1+a-c,1+a-d,1+w-e,1+w-f,1+w-g,1+w+\Omega}1.
\end{align*}
\end{Thm}

\begin{proof}
Summing the identities in~\cite[Lemma~2.42]{ma3} gives
\begin{align*}
\iota\Delta_w(W(s,t,u,v,w))=W(t,s,v,u,w).
\end{align*}
Using this identity and Theorems~\ref{thm:duality} and~\ref{thm:derivation}, we obtain
\begin{align*}
\xi^{\diamondsuit}_{\calE,\Omega}(W(s,t,u,v,w)|x)=\xi^{\diamondsuit}_{\calE,\Omega}(W(t,s,v,u,w)|1-x-\Omega+w).
\end{align*}
Apply Theorem~\ref{thm:9f8} to both sides to express them in terms of ${}_9F_8^{\calE}$. Then make the substitution $\Omega\mapsto \Omega+1$ and set
\[
(a,b,c,d,e,f,g)=(x,\alpha,\beta,x+w-s+\Omega+1,x-w+\gamma,x-w+\delta,1+w-t).
\]
These parameters range over all tuples satisfying the balancing condition in the theorem. Temporarily writing $k=1+2a-b-c-d$ for the leading parameter of the transformed series and simplifying, we obtain
\begingroup\medmuskip=1.25mu\thinmuskip=2mu
\begin{align*}
&\EF98{a,1+\frac a2,b,c,d,e,f,g,-\Omega}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g,1+a+\Omega}1\\
&=\left[\begin{matrix}-a-\Omega,1+a-k-\Omega-b,1+a-k-\Omega-c,1+a-k-\Omega-d,e,f,g\\k+\Omega,b-a-\Omega,c-a-\Omega,d-a-\Omega,1+a-e,1+a-f,1+a-g\end{matrix}\right]_{\Omega}\\*
&\quad\cdot\EF98{-k-2\Omega,1-\frac k2-\Omega,b-a-\Omega,c-a-\Omega,d-a-\Omega,e-k-\Omega,f-k-\Omega,g-k-\Omega,-\Omega}{-\frac k2-\Omega,1+a-k-\Omega-b,1+a-k-\Omega-c,1+a-k-\Omega-d,1-e-\Omega,1-f-\Omega,1-g-\Omega,1-k-\Omega}{1}.
\end{align*}
\endgroup
Applying parts (i) and (ii) of Lemma~\ref{lem:reverse} to the right-hand side, simplifying, and renaming $k$ as $w$ gives the desired identity.
\end{proof}

The transformation of Frenkel--Turaev~\cite[Theorem~5.5.1]{ft} generalizes Bailey's ${}_9F_8$ transformation to a different form of elliptic hypergeometric series. The relation between their transformation and Theorem~\ref{thm:ellip_bailey} remains to be investigated.

\section{Two-variable multiple Eisenstein series}\label{sec:2var_eisen}
The specialization from elliptic diamond series to two-variable multiple Eisenstein series is given by
\[
\xi_{\calE,\sigma}^\diamondsuit(\bk|x)(\tau,\sigma)=\xi_{\calG}(\bk|x,1-x-\sigma)(\tau).
\]
In this section we specialize the results on elliptic diamond series proved in the preceding section. We also introduce Eisenstein hypergeometric series and bilateral Eisenstein hypergeometric series and give summation formulas for them. We use these formulas to prove a Li-type theorem. In addition, we introduce a regularization $\xi^{\sh}_{\calG}(w|x,y)$ that extends $\xi_{\calG}(\bk|x,y)$ to every element $w$ of $\mathfrak{H}$.

\subsection{Regularization and a Kaneko--Xu--Yamamoto-type identity}\label{subsec:reg_kxy}
With $q=e^{2\pi i\tau}$, we define an analogue of the gamma function by
\[
\Gamma_\calG(a)(\tau):=\Gamma(a)\frac{(q;q)_{\infty}}{(e^{2\pi ia}q;q)_{\infty}}.
\]
We also define an analogue of the sine function by
\[
\sin_{\calG}(a)(\tau):=\sin(a)\frac{(e^{2 ia}q,e^{-2 ia}q;q)_{\infty}}{(q;q)_{\infty}^2}.
\]
When we regard the two quantities above as functions of $\tau$ or when this argument is clear from the context, we write simply $\Gamma_\calG(a), \sin_\calG(a)$. The reflection formula for the gamma function gives
\[
\Gamma_{\calG}(a)\Gamma_{\calG}(1-a)=\frac{\pi}{\sin_{\calG}(\pi a)}.
\]

In our earlier work~\cite[Section~5.1]{ma3}, we extended the two-variable multiple zeta value $\xi(\bk|x,y)$ to arbitrary $w\in \mathfrak{H}$ by defining $\xi^{\sh}(w|x,y)$. We now extend the two-variable multiple Eisenstein series $\xi_\calG$ to $\mathfrak{H}$ in the same way. For a formal power series $f(s)$ in $s$, let $[s^n]f(s)$ denote the coefficient of $s^n$ in $f(s)$. For an index $\bk=(k_1,\dots,k_r)$ and a nonnegative integer $n$, put
\begin{align*}
\xi^+_\calG(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x,y)&:=[s^n]\xi^+_\calG(\bk|x,y;s)\\
\widetilde{\xi}_{\calG}^-(\bk|x,y;s)&:=(-1)^{\dep(\bk)}\zeta_{\calG,-\infty\tau,0}(\overleftarrow{\bk}|\calX_{x,y}^-;-s).
\end{align*}
Let $\bk=(k_1,\dots,k_r)$ be either the empty index or an index satisfying $k_1\geq 2$. For a nonnegative integer $n$, set
\[
\xi^-_\calG(\{1\}^n,\bk|x,y):=[s^n]\sum_{0\leq j}s^j\widetilde{\xi}^-_\calG(\{1\}^j,\bk|x,y;-s).
\]
Identifying indices with words, we thus define $\xi^-_\calG(\cdot|x,y)$ on $\QQ\oplus Y\mathfrak{H}$. Using these definitions, for an index $(k_1,\dots,k_r)$ and a nonnegative integer $n$ we put
\begin{align*}
&\widetilde{\xi}_{\calG}(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x,y)\\
&:=\sum_{i=0}^r(-1)^{r-i}\xi_{\calG}^+(X^nYX^{k_1-1}\cdots YX^{k_i-1}|x,y)\xi^-_{\calG}(YX^{k_r-1}\cdots YX^{k_{i+1}-1}|x,y).
\end{align*}
For $w\in\QQ\oplus Y\mathfrak{H}X$, the identity of formal power series in $u,v$
\begin{align*}
\sum_{0\leq n,m}\xi_{\calG}^{\sh}(X^nwY^m|x,y)u^nv^m&=\frac{\sin_{\calG}(\pi(y-u))\sin_{\calG}(\pi(y+v))}{\sin_\calG(\pi y)\sin_\calG(\pi(y-u+v))}\\*
&\qquad\cdot\left(\sum_{0\leq n,m}\widetilde{\xi}_{\calG}(X^nwY^m|x,y)u^nv^m\right)\left(\sum_{0\leq m}\widetilde{\xi}_{\calG}(Y^m|x,y)v^m\right)^{-1}
\end{align*}
defines $\xi^{\sh}_{\calG}$. Next put $\calX_{x,y}^{\calK,-}:=(x+y-1,0,x,y)$ and, for an index $\bk$, define
\begin{align*}
\xi_{\calGK}^+(\bk|x,y;t)&:=(-1)^{\wt(\bk)}\zeta_{\calG,-\infty\tau,0}(\overleftarrow{\bk}|\calX_{1-x-y,y}^+;-t)\\
\xi_{\calGK}^-(\bk|x,y;t)&:=(-1)^{\wt(\bk)-\dep(\bk)}\zeta_{\calG}(\bk|\calX^{\calK,-}_{x,y};t).
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$, we then put
\begin{align*}
\xi_{\calGK}(\bk|x,y;u,v):=\sum_{i=0}^r(-1)^{r-i}\xi_{\calGK}^+(k_1,\dots,k_i|x,y;u)\xi_{\calGK}^-(k_r,\dots,k_{i+1}|x,y;v).
\end{align*}
In what follows, we denote the regularization factor in the definition of $\xi^{\sh}_\calG$ by
\[
\Gamma^{\sh}_\calG(u,v):=\frac{\sin_{\calG}(\pi(y-u))\sin_{\calG}(\pi(y+v))}{\sin_\calG(\pi y)\sin_\calG(\pi(y-u+v))}\left(\sum_{0\leq m}\widetilde{\xi}_{\calG}(Y^m|x,y)v^m\right)^{-1}.
\]

\begin{Lem}
We have
\begin{align*}
\Gamma^{\sh}_\calG(u,v)&=\frac{\sin_\calG(\pi(y-u))}{\sin_\calG(\pi(y-u+v))}\frac{\Gamma_\calG(x)\Gamma_\calG(y)\Gamma_\calG(x+2y-1+2v)\Gamma_\calG(1+v)^2\Gamma_\calG(x+y)^2}{\Gamma_\calG(x-v)\Gamma_\calG(y+2v)\Gamma_\calG(x+2y-1+v)\Gamma_\calG(x+y+v)^2}.
\end{align*}
\end{Lem}

\begin{proof}
By definition,
\begin{align*}
\sum_{0\leq m}\widetilde{\xi}_\calG(Y^m|x,y)v^m&=\left(\sum_{0\leq m}\xi_\calG^+(Y^m|x,y)v^m\right)\sum_{0\leq m}\xi_\calG^-(Y^m|x,y)(-v)^m.
\end{align*}
Lemma~\ref{lem:local_sum} gives
\begin{align*}
\sum_{0\leq m}\xi_\calG^+(Y^m|x,y)v^m&=\prod_{0\preceq j\in\ZZ(\tau)}\frac{\left(1+\frac v{j+1}\right)\left(1-\frac v{j+1-y}\right)}{\left(1-\frac{v}{j+x}\right)\left(1+\frac{v}{j+x+y}\right)}\\
&=\frac{\Gamma_\calG(x-v)\Gamma_\calG(1-y)\Gamma_\calG(x+y+v)}{\Gamma_\calG(1+v)\Gamma_\calG(x)\Gamma_\calG(1-y-v)\Gamma_\calG(x+y)},
\end{align*}
and similarly
\begin{align*}
\sum_{0\leq m}\xi_\calG^-(Y^m|x,y)(-v)^m&=\sum_{0\leq m}(-v)^m\widetilde{\xi}_\calG^-(Y^m|x,y;v)\\
&=\prod_{\substack{j\preceq 0\\j\in\ZZ(\tau)}}\frac{\left(1+\frac{v}{j-x-y-v}\right)\left(1-\frac{v}{j+1-x-2y-v}\right)}{\left(1-\frac{v}{j-y-v}\right)\left(1+\frac{v}{j-1-v}\right)}\\
&=\prod_{0\preceq j\in\ZZ(\tau)}\frac{(j+x+y)(j+y+v)(j+x+2y-1+2v)(j+1+v)}{(j+x+y+v)(j+y+2v)(j+x+2y-1+v)(j+1)}\\
&=\frac{\Gamma_\calG(x+y+v)\Gamma_\calG(y+2v)\Gamma_\calG(x+2y-1+v)}{\Gamma_\calG(x+y)\Gamma_\calG(y+v)\Gamma_\calG(x+2y-1+2v)\Gamma_\calG(1+v)}.
\end{align*}
Substitution and the reflection formula give the desired identity.
\end{proof}

\begin{Lem}\label{lem:kxy_boundary}
Put $\sigma=1-x-y-u-v$ and let $\bk$ be a nonempty index. The following assertions hold.
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v$ we have
\begin{align*}
&uZ_{\sigma}^\star(\bk;1|x;u+v,u)(\tau,\sigma)\\
&=-\frac{\Gamma_{\calG}(x-v)\Gamma_{\calG}(x+v)\Gamma_{\calG}(x+2u)\Gamma_{\calG}(y-u)\Gamma_{\calG}(y+u)\Gamma_{\calG}(y+2v)\Gamma_{\calG}(x+y+u)^2\Gamma_{\calG}(x+y+v)^2}{\Gamma_{\calG}(x)\Gamma_{\calG}(x+u)^2\Gamma_{\calG}(y)\Gamma_{\calG}(y+v)^2\Gamma_{\calG}(x+y)^2\Gamma_{\calG}(x+y+2u)\Gamma_{\calG}(x+y+2v)}\\*
&\qquad\cdot\frac{\sin_\calG(\pi(u-v))}{\pi}\xi_{\calG}^{\sh}\left(\frac 1{1-Xu}S(\bk)X\frac 1{1-(X+Y)v}\bigg|x,y\right).
\end{align*}
\item In the ring of formal power series in $u,v$ we have
\begin{align*}
uZ_{\sigma}^\star(1;\bk|x;u+v,u)(\tau,\sigma)=(-1)^{\wt(\bk)+1}\xi_{\calGK}\left(\left(1+Yu\frac 1{1-(X+Y)u}\right)S(\overleftarrow{\bk})\bigg|x,y;u,v\right).
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
We first prove (i). The first identity in Proposition~\ref{prop:kxy_boundary} gives
\begin{align*}
-uZ_{\sigma}^\star(\bk;1|x;u+v,u)(\tau,\sigma)&=u\sum_{\substack{0\prec \omega_1\trianglelefteq\cdots\trianglelefteq\omega_r\prec\sigma-1+x+y\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^+(\tau,\sigma)}}C_u(\omega_r,1-\sigma-x-y)\prod_{i=1}^r\frac{\epsilon_{k_i+\delta_{i,r}}(\omega_i)}{(\omega_i+u)^{k_i+\delta_{i,r}}}.
\end{align*}
Here the terms with $\omega_r=\sigma$ vanish because $C_u(\sigma,1-\sigma-x-y)=0$ by the definition of the connector. The terms with $\omega_r=\sigma-1+x+y$ vanish because $\epsilon_{k_r+1}(\omega_r)=0$. By the definition of the connector, for $\omega\in\ZZ(\tau,\sigma), 0\preceq \omega\prec \sigma$ we have
\begin{align*}
&C_u(\omega,1-\sigma-x-y)\\
&=-\frac{(y+v)(\omega+x+u+v)}{(x+v)(\omega-y+u-v)}\prod_{\substack{0\preceq j\prec\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+x+y+u+v)(j+x+u)(j+1-y+u)(j+u-v)}{(j+u)(j-y+u-v)(j+1+x+u+v)(j+x+y+u)}\\*
&\qquad\cdot\prod_{\substack{1-\sigma\preceq j\prec 0\\j\in\ZZ(\tau,\sigma)}}\frac{(j-u)(j+1-x-u)(j+1-y)(j+1-x-y-2u)}{j(j+1-x-2u)(j+1-y-u)(j+1-x-y-u)}.
\end{align*}
For the two products, we have
\begingroup\medmuskip=2.5mu
\begin{align*}
&\prod_{\substack{0\preceq j\prec\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+x+y+u+v)(j+x+u)(j+1-y+u)(j+u-v)}{(j+u)(j-y+u-v)(j+1+x+u+v)(j+x+y+u)}\\
&=\frac{\prod_{\substack{0\preceq j\prec\sigma-1\\j\in\ZZ(\tau,\sigma)}}\frac{(j+x+y+u+v)(j+x+u)(j+1-y+u)(j+u-v)}{(j+u)(j-y+u-v)(j+1+x+u+v)(j+x+y+u)}}{\prod_{\substack{\omega\preceq j\prec\sigma-1\\j\in\ZZ(\tau,\sigma)}}\frac{(j+x+y+u+v)(j+x+u)(j+1-y+u)(j+u-v)}{(j+u)(j-y+u-v)(j+1+x+u+v)(j+x+y+u)}}\\
&=\frac{\Gamma_\calG(u)\Gamma_\calG(u-v-y)\Gamma_\calG(1+x+u+v)\Gamma_\calG(x+y+u)\Gamma_\calG(1+x+y+v)\Gamma_\calG(1+x+2y+2v)\Gamma_\calG(y)\Gamma_\calG(1+v)}{\Gamma_\calG(x+y+u+v)\Gamma_\calG(x+u)\Gamma_\calG(1-y+u)\Gamma_\calG(u-v)\Gamma_\calG(1+y+v)\Gamma_\calG(x+2y+v)\Gamma_\calG(1+x+y+2v)}\\*
&\qquad\cdot\prod_{\substack{\omega\preceq j\prec\sigma-1\\j\in\ZZ(\tau,\sigma)}}\frac{(j+u)(j-y+u-v)(j+1+x+u+v)(j+x+y+u)}{(j+x+y+u+v)(j+x+u)(j+1-y+u)(j+u-v)}
\end{align*}
\endgroup
and
\begingroup\medmuskip=3.8mu
\begin{align*}
&\prod_{\substack{1-\sigma\preceq j\prec 0\\j\in\ZZ(\tau,\sigma)}}\frac{(j-u)(j+1-x-u)(j+1-y)(j+1-x-y-2u)}{j(j+1-x-2u)(j+1-y-u)(j+1-x-y-u)}\\
&=\prod_{\substack{0\preceq j\prec \sigma-1\\j\in\ZZ(\tau,\sigma)}}\frac{(j+1+u)(j+x+u)(j+y)(j+x+y+2u)}{(j+1)(j+x+2u)(j+y+u)(j+x+y+u)}\\
&=\frac{\Gamma_{\calG}(x+2u)\Gamma_{\calG}(y+u)\Gamma_{\calG}(x+y+u)\Gamma_{\calG}(x+y+u+v)\Gamma_{\calG}(1+y-u+v)\Gamma_{\calG}(1+x+v)\Gamma_{\calG}(1+v)}{\Gamma_{\calG}(1+u)\Gamma_{\calG}(x+u)\Gamma_{\calG}(y)\Gamma_{\calG}(x+y+2u)\Gamma_{\calG}(x+y+v)\Gamma_{\calG}(1+y+v)\Gamma_{\calG}(1+x+u+v)\Gamma_{\calG}(1-u+v)}.
\end{align*}
\endgroup
We multiply these expressions and simplify using the reflection formula. Set
\[
A(u,v):=\frac{\begin{aligned}[c]&\Gamma_{\calG}(x-v)\Gamma_{\calG}(x+v)\Gamma_{\calG}(x+2u)\Gamma_{\calG}(y-u)\\*
&\qquad\cdot\Gamma_{\calG}(y+u)\Gamma_{\calG}(y+2v)\Gamma_{\calG}(x+y+u)^2\Gamma_{\calG}(x+y+v)^2\end{aligned}}{\begin{aligned}[c]&\Gamma_{\calG}(x)\Gamma_{\calG}(x+u)^2\Gamma_{\calG}(y)\Gamma_{\calG}(y+v)^2\\*
&\qquad\cdot\Gamma_{\calG}(x+y)^2\Gamma_{\calG}(x+y+2u)\Gamma_{\calG}(x+y+2v)\end{aligned}}\frac{\sin_\calG(\pi(u-v))}{\pi}.
\]
We then obtain
\begin{align*}
&uC_u(\omega,1-\sigma-x-y)\\
&=A(u,v)\Gamma^{\sh}_\calG(u,v)\frac{(\sigma-1+u)(\sigma-1+x+u+v)(\sigma-y+u-v)}{(\sigma-1+u-v)(\sigma-1+x+u)(\sigma-y+u)}\\*
&\qquad\cdot\prod_{\substack{\omega\preceq j\prec\sigma-1}}\frac{(j+u)(j+1-y+u-v)(j+x+u+v)(j+x+y+u)}{(j+x+y+u+v)(j+x+u)(j+1-y+u)(j+u-v)}\\
&=A(u,v)\Gamma^{\sh}_\calG(u,v)\prod_{\substack{\omega\trianglelefteq j\prec \sigma-1+x+y\\j\in\ZZ_{x,y}^+(\tau,\sigma)}}\begin{cases}
\left(1-\frac{v}{j+u}\right)^{-1},&j\in\ZZ(\tau,\sigma)\\
1+\frac{v}{j+u},&j\in\ZZ^x(\tau,\sigma)\\
1-\frac{v}{j+u},&j\in\ZZ^{1-y}(\tau,\sigma)\\
\left(1+\frac{v}{j+u}\right)^{-1},&j\in\ZZ^{x+y}(\tau,\sigma)
\end{cases}\\
&=A(u,v)\Gamma^{\sh}_\calG(u,v)\sum_{0\leq m}v^m\sum_{\substack{\omega\trianglelefteq j_1\trianglelefteq\cdots\trianglelefteq j_m\prec\sigma-1+x+y\\j_1,\cdots,j_m\in\ZZ_{x,y}^+(\tau,\sigma)}}\prod_{i=1}^m\frac{\epsilon_1(j_i)}{j_i+u}.
\end{align*}
The same calculation shows that the last expression is also valid for $\omega\in\ZZ^x(\tau,\sigma), 0\preceq \omega\prec \sigma$. For an index $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
\sum_{\substack{0\prec \omega_1\triangleleft\cdots\triangleleft\omega_r\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^+(\tau)}}\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+u)^{k_i}}&=\xi^+_\calG(\bk|x,y;u)\\
\sum_{\substack{\sigma-\infty\tau\prec \omega_1\triangleleft\cdots\triangleleft\omega_r\prec\sigma-1+x+y\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^+(\tau,\sigma)}}\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+u)^{k_i}}&=(-1)^r\widetilde{\xi}^-_\calG(\overleftarrow{\bk}|x,y;v),
\end{align*}
and hence
\begin{align*}
\sum_{\substack{0\prec \omega_1\trianglelefteq\cdots\trianglelefteq\omega_r\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^+(\tau)}}\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+u)^{k_i}}&=\xi^+_\calG(S(\bk)|x,y;u)\\
\sum_{\substack{\sigma-\infty\tau\prec \omega_1\trianglelefteq\cdots\trianglelefteq\omega_r\prec\sigma-1+x+y\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^+(\tau,\sigma)}}\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+u)^{k_i}}&=(-1)^r\widetilde{\xi}^-_\calG(S^{-1}(\overleftarrow{\bk})|x,y;v).
\end{align*}
Thus, splitting the interval $0\prec \omega\prec\sigma-1+x+y$ into the two intervals $0\prec \omega\prec\infty\tau, \sigma-\infty\tau\prec \omega\prec\sigma-1+x+y$, we obtain, for $\bl=\bk_{\up}$,
\begin{align*}
&u\sum_{\substack{0\prec \omega_1\trianglelefteq\cdots\trianglelefteq\omega_r\prec\sigma-1+x+y\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^+(\tau,\sigma)}}C_u(\omega_r,1-\sigma-x-y)\prod_{i=1}^r\frac{\epsilon_{l_i}(\omega_i)}{(\omega_i+u)^{l_i}}\\
&=A(u,v)\Gamma^{\sh}_\calG(u,v)\sum_{0\leq m}v^m\sum_{\substack{0\prec \omega_1\trianglelefteq\cdots\trianglelefteq\omega_r\trianglelefteq j_1\trianglelefteq\cdots\trianglelefteq j_m\prec\sigma-1+x+y\\\omega_1,\dots,\omega_r,j_1,\dots,j_m\in\ZZ_{x,y}^+(\tau,\sigma)}}\left(\prod_{i=1}^r\frac{\epsilon_{l_i}(\omega_i)}{(\omega_i+u)^{l_i}}\right)\prod_{i=1}^m\frac{\epsilon_1(j_i)}{j_i+u}\\
&=A(u,v)\Gamma^{\sh}_\calG(u,v)\\*
&\qquad\cdot\left(\left(\sum_{0\leq m}v^m\xi^+_\calG(S(l_1,\dots,l_r,\{1\}^m)|x,y;u)\right)\sum_{0\leq m}(-v)^m\widetilde{\xi}^-_\calG(S^{-1}(\{1\}^m)|x,y;v)\right.\\
&\qquad\qquad+\left.\sum_{i=0}^{r-1}(-1)^{r-i}\xi^+_\calG(S(l_1,\dots,l_i)|x,y;u)\sum_{0\leq m}(-v)^m\widetilde{\xi}^-_\calG(S^{-1}(\{1\}^m,l_r,\dots,l_{i+1})|x,y;v)\right)\\
&=A(u,v)\Gamma^{\sh}_\calG(u,v)\sum_{0\leq n,m}u^nv^m\widetilde{\xi}_\calG(X^nS(\bl,\{1\}^m)|x,y)\\
&=A(u,v)\sum_{0\leq n,m}u^nv^m\xi^{\sh}_\calG(X^nS(\bl,\{1\}^m)|x,y)\\
&=A(u,v)\xi^{\sh}_\calG\left(\frac 1{1-Xu}S(\bk)X\frac 1{1-(X+Y)v}\bigg|x,y\right).
\end{align*}
Combining this with the first identity in the proof gives (i). We now prove (ii). The second identity in Proposition~\ref{prop:kxy_boundary} gives
\begin{align*}
-uZ_{\sigma}^\star(1;\bk|x;u+v,u)(\tau,\sigma)&=\sum_{\substack{1-\sigma-x-y\prec\nu_1\trianglelefteq\cdots\trianglelefteq\nu_r\prec0\\\nu_1,\dots,\nu_r\in\ZZ_{1-x-y,y}^+(\tau,\sigma)}}\left(1+\frac{u\epsilon_2(\nu_r)}{\nu_r-u}\right)C_u(0,\nu_r)\prod_{i=1}^r\frac{\epsilon_{k_i}(\nu_i)}{(\nu_i-u)^{k_i}}.
\end{align*}
By the definition of the connector, for $\nu\in\ZZ(\tau,\sigma), \nu\preceq 0$ we have
\[
C_u(0,\nu)=\prod_{\substack{\nu\trianglelefteq j\prec 0\\j\in\ZZ(\tau,\sigma)}}\frac{(j-u)(j+1-x-u)(j+1-y)(j+1-x-y-2u)}{j(j+1-x-2u)(j+1-y-u)(j+1-x-y-u)}.
\]
Using this formula, for $\nu\in\ZZ_{1-x-y,y}^+(\tau,\sigma),\nu\prec 0$ we obtain
\begin{align*}
\left(1+\frac{u\epsilon_2(\nu)}{\nu-u}\right)C_u(0,\nu)&=\prod_{\substack{\nu\triangleleft j\prec 0\\j\in\ZZ_{1-x-y,y}^+(\tau,\sigma)}}\begin{cases}
\left(1+\frac {u}{j-u}\right)^{-1},&j\in\ZZ(\tau,\sigma)\\
1-\frac {u}{j-u},&j\in\ZZ^{1-x-y}(\tau,\sigma)\\
1+\frac {u}{j-u},&j\in\ZZ^{1-y}(\tau,\sigma)\\
\left(1-\frac {u}{j-u}\right)^{-1},&j\in\ZZ^{1-x}(\tau,\sigma)
\end{cases}\\
&=\sum_{0\leq m}(-u)^m\sum_{\substack{\nu\triangleleft j_1\trianglelefteq\cdots\trianglelefteq j_m\prec 0\\j_1,\dots,j_m\in\ZZ_{1-x-y,y}^+(\tau,\sigma)}}\prod_{i=1}^m\frac{\epsilon_1(j_i)}{j_i-u}.
\end{align*}
By definition, for an index $\bl=(l_1,\dots,l_s)$ we have
\begin{align*}
\sum_{\substack{1-\sigma-x-y\prec\nu_1\triangleleft\cdots\triangleleft \nu_s\prec-\sigma+\infty\tau\\\nu_1,\dots,\nu_s\in\ZZ_{1-x-y,y}^+(\tau,\sigma)}}\prod_{i=1}^s\frac{\epsilon_{l_i}(\nu_i)}{(\nu_i-u)^{l_i}}=(-1)^{\wt(\bl)-\dep(\bl)}\xi_{\calGK}^-(\bl|x,y;v)\\
\sum_{\substack{-\infty\tau\prec\nu_1\triangleleft\cdots\triangleleft \nu_s\prec0\\\nu_1,\dots,\nu_s\in\ZZ_{1-x-y,y}^+(\tau)}}\prod_{i=1}^s\frac{\epsilon_{l_i}(\nu_i)}{(\nu_i-u)^{l_i}}=(-1)^{\wt(\bl)}\xi_{\calGK}^+(\overleftarrow{\bl}|x,y;u).
\end{align*}
Thus, splitting the interval $1-\sigma-x-y\prec \nu\prec0$ into $1-\sigma-x-y\prec \nu\prec-\sigma+\infty\tau$ and $-\infty\tau\prec \nu\prec 0$, we obtain
\begin{align*}
\sum_{\substack{1-\sigma-x-y\prec\nu_1\triangleleft\cdots\triangleleft \nu_s\prec0\\\nu_1,\dots,\nu_s\in\ZZ_{1-x-y,y}^+(\tau,\sigma)}}\prod_{i=1}^s\frac{\epsilon_{l_i}(\nu_i)}{(\nu_i-u)^{l_i}}&=(-1)^{\wt(\bl)}\sum_{i=0}^s(-1)^{i}\xi_{\calGK}^-(l_1,\dots,l_i|x,y;v)\xi_{\calGK}^+(l_s,\dots,l_{i+1}|x,y;u)\\
&=(-1)^{\wt(\bl)}\xi_\calGK(\overleftarrow{\bl}|x,y;u,v).
\end{align*}
Combining these formulas gives
\begin{align*}
-uZ_{\sigma}^\star(1;\bk|x;u+v,u)(\tau,\sigma)&=\sum_{0\leq m}(-u)^m\sum_{\substack{1-\sigma-x-y\prec\nu_1\trianglelefteq\cdots\trianglelefteq\nu_r\triangleleft j_1\trianglelefteq\cdots\trianglelefteq j_m\prec0\\\nu_1,\dots,\nu_r,j_1,\dots,j_m\in\ZZ_{1-x-y,y}^+(\tau,\sigma)}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}(\nu_i)}{(\nu_i-u)^{k_i}}\right)\prod_{i=1}^m\frac{\epsilon_1(j_i)}{j_i-u}\\
&=(-1)^{\wt(\bk)}\xi_{\calGK}\left(\overleftarrow{\left(S(\bk)\left(1+Y\sum_{1\leq m}(Y+X)^{m-1}u^m\right)\right)}\bigg|x,y;u,v\right)\\
&=(-1)^{\wt(\bk)}\xi_{\calGK}\left(\left(1+Yu\frac 1{1-(X+Y)u}\right)S(\overleftarrow{\bk})\bigg|x,y;u,v\right),
\end{align*}
as desired.
\end{proof}

Define the automorphism $\phi$ of $\mathfrak{H}$ by $\phi(X):=X+Y,\phi(Y):=-Y$.
\begin{Thm}[Kaneko--Xu--Yamamoto-type identity]\label{thm:reg_kxy}
Let $w\in Y\mathfrak{H}$. Then in the ring of formal power series in $u,v$ we have
\begin{align*}
&\xi_{\calG}^{\sh}\left(\phi\left(\frac 1{1-Xu}w(X+Y)\frac 1{1-Xv}\right)\bigg|x,y\right)\\
&=\frac{\Gamma_{\calG}(x)\Gamma_{\calG}(x+u)^2\Gamma_{\calG}(y)\Gamma_{\calG}(y+v)^2\Gamma_{\calG}(x+y)^2\Gamma_{\calG}(x+y+2u)\Gamma_{\calG}(x+y+2v)}{\Gamma_{\calG}(x-v)\Gamma_{\calG}(x+v)\Gamma_{\calG}(x+2u)\Gamma_{\calG}(y-u)\Gamma_{\calG}(y+u)\Gamma_{\calG}(y+2v)\Gamma_{\calG}(x+y+u)^2\Gamma_{\calG}(x+y+v)^2}\\*
&\qquad\cdot\frac{\pi}{\sin_{\calG}(\pi(u-v))}\xi_{\calGK}(w|x,y;u,v).
\end{align*}
\end{Thm}

\begin{proof}
For a nonempty index $\bk$ and $\Omega\in\ZZ_+(\tau,\sigma)$, Propositions~\ref{prop:kxy_transport} and~\ref{prop:kxy_boundary} give
\[
Z^\star_{\Omega}(\bk;1|x;t,u)=(-1)^{\wt(\bk)-1}Z^\star_{\Omega}(1;\overleftarrow{\bk}^\vee|x;t,u).
\]
Substituting $\Omega=\sigma, t=u+v$, applying Lemma~\ref{lem:kxy_boundary} to both sides, and simplifying, we obtain
\begin{align*}
&\xi^{\sh}_\calG\left(\frac 1{1-Xu}S(\bk)X\frac 1{1-(X+Y)v}\bigg|x,y\right)\\
&=-\frac{\Gamma_{\calG}(x)\Gamma_{\calG}(x+u)^2\Gamma_{\calG}(y)\Gamma_{\calG}(y+v)^2\Gamma_{\calG}(x+y)^2\Gamma_{\calG}(x+y+2u)\Gamma_{\calG}(x+y+2v)}{\Gamma_{\calG}(x-v)\Gamma_{\calG}(x+v)\Gamma_{\calG}(x+2u)\Gamma_{\calG}(y-u)\Gamma_{\calG}(y+u)\Gamma_{\calG}(y+2v)\Gamma_{\calG}(x+y+u)^2\Gamma_{\calG}(x+y+v)^2}\\*
&\qquad\cdot\frac{\pi}{\sin_{\calG}(\pi(u-v))}\xi_{\calGK}\left(\left(1+Yu\frac 1{1-(X+Y)u}\right)S(\bk^{\vee})\bigg|x,y;u,v\right).
\end{align*}
The rest of the argument is the same as in the proof of~\cite[Theorem~5.12]{ma3}.
\end{proof}
For an index $\bk$, write $\xi_{\calGK}(\bk|x,y;t):=\xi_{\calGK}(\bk|x,y;0,t)$. We also put $\xi_{\calGK}^\star(\bk|x,y;t):=\xi_{\calGK}(\bk^\star|x,y;t)$. Specializing Theorem~\ref{thm:kxy} gives the following result.
\begin{Cor}\label{cor:kxy}
Let $\bk$ be a nonempty index. Then in the ring of formal power series in $t$ we have
\begin{align*}
\sum_{0\leq j}(-1)^j\xi_{\calG}((\bk^\vee)^\star\circledast\{1\}^{j+1}|x,y)t^{j+1}=\xi_{\calGK}^\star(\bk|x,y-t;t).
\end{align*}
\end{Cor}

For a nonempty index $\bk$ and a nonnegative integer $n$, define
\begin{align*}
\xi_\calG^{\star,\sh}(\bk_\up,\{1\}^n|x,y):=[t^{n+1}]\xi_{\calGK}^\star(\bk^\vee|x,y;t).
\end{align*}
The same argument as in the proof of~\cite[Corollary~2.9 (iv)]{ma3} gives the following result.
\begin{Cor}
For a nonempty index $\bk$ and a nonnegative integer $n$, we have
\begin{align*}
\xi_\calG^{\star,\sh}(\bk_\up,\{1\}^n|x,y)=\sum_{j=0}^n\frac{(-1)^{n-j}}{j!}\left(\frac{\partial}{\partial y}\right)^j\xi_\calG(\bk^\star\circledast \{1\}^{n-j+1}|x,y).
\end{align*}
\end{Cor}

We need a lemma for the proof of the next theorem.

\begin{Lem}\label{lem:xy_gen}
In the ring of formal power series in $u,v$ we have
\begin{align*}
&\sum_{0\leq m,n}\xi^{\sh}_\calG(X^mY^n|x,y)u^mv^n\\
&=\frac{\Gamma_\calG(1+u)\Gamma_\calG(1+v)\Gamma_\calG(x)\Gamma_\calG(x+u-v)\Gamma_\calG(y)\Gamma_\calG(y-u+v)\Gamma_\calG(x+y)\Gamma_\calG(x+y+u+v)}{\Gamma_\calG(1+u+v)\Gamma_\calG(x+u)\Gamma_\calG(x-v)\Gamma_\calG(y-u)\Gamma_\calG(y+v)\Gamma_\calG(x+y+u)\Gamma_\calG(x+y+v)}.
\end{align*}
\end{Lem}

\begin{proof}
By definition,
\begin{align*}
\sum_{0\leq m,n}\xi^{\sh}_\calG(X^mY^n|x,y)u^mv^n&=\frac{\sin_{\calG}(\pi(y-u))\sin_{\calG}(\pi(y+v))}{\sin_\calG(\pi y)\sin_\calG(\pi(y-u+v))}\\*
&\qquad\cdot\left(\sum_{0\leq n,m}\widetilde{\xi}_{\calG}(X^nY^m|x,y)u^nv^m\right)\left(\sum_{0\leq m}\widetilde{\xi}_{\calG}(Y^m|x,y)v^m\right)^{-1}
\end{align*}
and
\begin{align*}
\sum_{0\leq n,m}\widetilde{\xi}_{\calG}(X^nY^m|x,y)u^nv^m&=\left(\sum_{0\leq n,m}\xi^+_{\calG}(X^nY^m|x,y)u^nv^m\right)\sum_{0\leq m}\xi^-_{\calG}(Y^m|x,y)(-v)^m\\
\sum_{0\leq m}\widetilde{\xi}_{\calG}(Y^m|x,y)v^m&=\left(\sum_{0\leq m}\xi^+_{\calG}(Y^m|x,y)v^m\right)\sum_{0\leq m}\xi^-_{\calG}(Y^m|x,y)(-v)^m.
\end{align*}
It follows that
\begin{align*}
&\left(\sum_{0\leq n,m}\widetilde{\xi}_{\calG}(X^nY^m|x,y)u^nv^m\right)\left(\sum_{0\leq m}\widetilde{\xi}_{\calG}(Y^m|x,y)v^m\right)^{-1}\\
&=\left(\sum_{0\leq n,m}\xi^+_{\calG}(X^nY^m|x,y)u^nv^m\right)\left(\sum_{0\leq m}\xi^+_{\calG}(Y^m|x,y)v^m\right)^{-1}.
\end{align*}
By Lemma~\ref{lem:local_sum},
\begin{align*}
\sum_{0\leq n,m}\xi^+_{\calG}(X^nY^m|x,y)u^nv^m&=\sum_{0\leq m}\xi^+_{\calG}(\{1\}^m|x,y;u)v^m\\
&=\sum_{0\leq m}v^m\sum_{\substack{0\prec\omega_1\triangleleft\dots\triangleleft \omega_m\\\omega_1,\dots,\omega_m\in\ZZ_{x,y}^+(\tau)}}\prod_{i=1}^m\frac{\epsilon_1(\omega_i)}{\omega_i+u}\\
&=\prod_{0\prec\omega\in\ZZ_{x,y}^+(\tau)}\begin{cases}
1+\frac v{\omega+u},&\omega\in\ZZ(\tau)\\
\left(1-\frac v{\omega+u}\right)^{-1},&\omega\in\ZZ^x(\tau)\\
1-\frac v{\omega+u},&\omega\in\ZZ^{1-y}(\tau)\\
\left(1+\frac v{\omega+u}\right)^{-1},&\omega\in\ZZ^{x+y}(\tau)
\end{cases}\\
&=\frac{\Gamma_\calG(1+u)\Gamma_\calG(x+u-v)\Gamma_\calG(1-y+u)\Gamma_\calG(x+y+u+v)}{\Gamma_\calG(1+u+v)\Gamma_\calG(x+u)\Gamma_\calG(1-y+u-v)\Gamma_\calG(x+y+u)}.
\end{align*}
In particular, setting $u=0$ gives
\begin{align*}
\sum_{0\leq m}\xi^+_{\calG}(Y^m|x,y)v^m&=\frac{\Gamma_\calG(x-v)\Gamma_\calG(1-y)\Gamma_\calG(x+y+v)}{\Gamma_\calG(1+v)\Gamma_\calG(x)\Gamma_\calG(1-y-v)\Gamma_\calG(x+y)}.
\end{align*}
We substitute these expressions and simplify using the reflection formula
\[
\frac{\pi}{\sin_\calG \pi a}=\Gamma_\calG(a)\Gamma_\calG(1-a)
\]
to obtain the desired identity.
\end{proof}

Put $\xi_{\calGK}^\star(\bk|x,y;u,v):=\xi_{\calGK}(\bk^\star|x,y;u,v)$. Theorem~\ref{thm:reg_kxy} implies the following duality.
\begin{Thm}[Duality]\label{thm:reg_duality}
For every $w\in\mathfrak{H}$, we have
\[
\xi^{\sh}_\calG(w|x,y)=\xi^{\sh}_\calG(\iota(w)|y,x).
\]
\end{Thm}

\begin{proof}
By definition, for every index $\bk$ we have
\begin{align*}
\xi_{\calGK}^+(\bk^\star|x,y;t)&=\xi_{\calGK}^-(\bk|y,x;t).
\end{align*}
Making the substitution $\bk\mapsto S^{-1}(\bk)$ and interchanging $x,y$, we also obtain
\begin{align*}
\xi_{\calGK}^-(S^{-1}(\bk)|x,y;t)&=\xi_{\calGK}^+(\bk|y,x;t).
\end{align*}
Thus, for an index $\bk=(k_1,\dots,k_r)$,
\begin{align*}
\xi_{\calGK}^\star(\bk|x,y;u,v)&=(-1)^r\sum_{i=0}^r(-1)^i\xi_{\calGK}^-(k_1,\dots,k_i|y,x;u)\xi_{\calGK}^+(k_r,\dots,k_{i+1}|y,x;v)\\
&=(-1)^r\xi_{\calGK}(\overleftarrow{\bk}|y,x;v,u).
\end{align*}
If $\bk$ is nonempty, we apply Theorem~\ref{thm:reg_kxy} to both sides and simplify to obtain
\begin{align*}
\xi_{\calG}^{\sh}\left(W|x,y\right)=\xi_{\calG}^{\sh}\left(\iota(W)|y,x\right),
\end{align*}
where
\[
W=\phi\left(\frac 1{1-Xu}S(\bk)(X+Y)\frac 1{1-Xv}\right).
\]
Every element of $Y\mathfrak{H}$ is a linear combination of the elements $\phi(S(\bk))$ as $\bk$ ranges over the nonempty indices. Comparing the coefficients of $u^mv^n$ on both sides of the identity for $W$ proves duality for all elements of the form
\begin{align*}
(X+Y)^m\phi(S(\bk))X(X+Y)^n.
\end{align*}
As the index and $m,n$ vary, linear combinations of these expressions give every word in $\mathfrak{H}$ other than those of the form $X^aY^b,\quad a,b\geq 0$. This follows by induction on the number of initial $X$'s and the number of terminal $Y$'s. It remains to prove the theorem when $w=X^mY^n$. This follows from Lemma~\ref{lem:xy_gen}, since the series
\begin{align*}
\sum_{0\leq m,n}\xi^{\sh}_\calG(X^mY^n|x,y)u^mv^n
\end{align*}
is invariant under the interchange of $(x,u)$ and $(y,v)$.
\end{proof}

On $\mathfrak{H}$, we define the shuffle product recursively for words $w_1,w_2$ and one-letter words $u_1,u_2$ by
\begin{align*}
w_1\sh 1&=1\sh w_1=w_1\\
w_1u_1\sh w_2u_2&=(w_1\sh w_2u_2)u_1+(w_1u_1\sh w_2)u_2.
\end{align*}
To make the dependence of $\Gamma_\calG^{\sh}(u,v)$ on $x,y$ explicit, we write $\Gamma^{\sh}_\calG(u,v|x,y)$. For an index $\bk=(k_1,\dots,k_r)$, set
\[
\xi_\calG(\bk|x,y;u,v):=\sum_{i=0}^r\xi_\calG^+(k_1,\dots,k_i|x,y;u)\zeta_{\calG,-\infty\tau,0}(k_{i+1},\dots,k_r|\calX_{x,y}^-;-v).
\]
Identifying indices with words, we extend this definition by linearity to $\QQ\oplus Y\mathfrak{H}$.

\begin{Lem}\label{lem:shuffle_reg}
Let $w\in\QQ\oplus Y\mathfrak{H}X$. Then in the ring of formal power series in $u,v$ we have
\begin{align*}
\sum_{0\leq m,n}\xi_\calG^{\sh}(wY^n\sh X^m|x,y)u^mv^n=\frac{\Gamma^{\sh}_\calG(u,v|x,y)}{\Gamma_\calG^{\sh}(0,v|x+2u,y-u)}\sum_{0\leq n}\xi_\calG^{\sh}(wY^n|x+2u,y-u)v^n.
\end{align*}
\end{Lem}

\begin{proof}
Define a linear map $\eta_u$ on $\QQ\oplus Y\mathfrak{H}$ by the formal power series
\begin{align*}
\eta_u(YX^{k_1-1}\cdots YX^{k_r-1}):=\sum_{0\leq e_1,\dots,e_r}\left(\prod_{i=1}^r\binom{k_i+e_i-1}{e_i}\right)YX^{k_1+e_1-1}\cdots YX^{k_r+e_r-1}u^{e_1+\cdots+e_r}.
\end{align*}
For a frame $\calX=(x_1,x_2,x_3,x_4)$, put $(c_1,c_2,c_3,c_4)=(1,-1,0,0)$. Then for $n\in\ZZ^{x_j}$ we have
\[
\sum_{0\leq e}\binom{k+e-1}e\frac{\epsilon_{k+e}^{\calX}(n)}{(n+t)^{k+e}}u^e=\frac{\epsilon_k^{\calX}(n)}{(n+t-c_ju)^k}.
\]
It follows that, for every $w\in\QQ\oplus Y\mathfrak{H}$,
\[
\xi_\calG(\eta_u(w)|x,y;u,v)=\xi_\calG(w|x+2u,y-u;0,v).
\]
We use this identity together with
\[
w\sh \frac 1{1-Xu}=\frac 1{1-Xu}\eta_u(w)
\]
and the following consequence of the definition of regularization. For $w\in\QQ\oplus Y\mathfrak{H}X$, we have
\begin{align*}
\sum_{0\leq m,n}\xi_\calG^{\sh}(X^mwY^n|x,y)u^mv^n&=\Gamma_\calG^{\sh}(u,v|x,y)\sum_{0\leq n}\xi_\calG(wY^n|x,y;u,v)v^n.
\end{align*}
Combining these identities, we obtain
\begin{align*}
\sum_{0\leq m,n}\xi_\calG^{\sh}(wY^n\sh X^m|x,y)u^mv^n&=\sum_{0\leq m,n}\xi_\calG^{\sh}\left(X^m\eta_u(wY^n)|x,y\right)u^mv^n\\
&=\Gamma_\calG^{\sh}(u,v|x,y)\sum_{0\leq n}\xi_\calG\left(\eta_u(wY^n)|x,y;u,v\right)v^n\\
&=\Gamma_\calG^{\sh}(u,v|x,y)\sum_{0\leq n}\xi_\calG\left(wY^n|x+2u,y-u;0,v\right)v^n\\
&=\frac{\Gamma^{\sh}_\calG(u,v|x,y)}{\Gamma_\calG^{\sh}(0,v|x+2u,y-u)}\sum_{0\leq n}\xi_\calG^{\sh}(wY^n|x+2u,y-u)v^n.
\end{align*}
Here we have used the fact that
\[
\sum_{0\leq n}\eta_u(wY^n)v^n(1-Yv)=\eta_u(w)+\sum_{1\leq n}\eta_u(wY^{n-1})Y\frac{Xu}{1-Xu}v^n\in(\QQ\oplus Y\mathfrak{H}X)[[u,v]].\qedhere
\]
\end{proof}

\begin{Prop}\label{prop:shuffle_reg}
For $w\in\QQ\oplus Y\mathfrak{H}X$, we have
\begin{align*}
&\sum_{0\leq m,n}\xi_\calG^{\sh}(w\sh X^m\sh Y^n|x,y)u^mv^n\\
&=\frac{\Gamma_\calG(x)\Gamma_\calG(x+2u-v)}{\Gamma_\calG(x-v)\Gamma_\calG(x+2u)}\frac{\Gamma_\calG(y)\Gamma_\calG(y-u+2v)}{\Gamma_\calG(y-u)\Gamma_\calG(y+2v)}\left(\frac{\Gamma_\calG(x+y)\Gamma_\calG(x+y+u+v)}{\Gamma_\calG(x+y+u)\Gamma_\calG(x+y+v)}\right)^2\\*
&\qquad\cdot\xi_\calG(w|x+2u-v,y-u+2v).
\end{align*}
\end{Prop}

\begin{proof}
Lemma~\ref{lem:shuffle_reg} gives
\begin{align*}
\sum_{0\leq m,n}\xi_\calG^{\sh}(w\sh X^m\sh Y^n|x,y)u^mv^n&=\frac{\Gamma_\calG^{\sh}(u,v|x,y)}{\Gamma^{\sh}_\calG(0,v|x+2u,y-u)}\sum_{0\leq n}\xi_\calG^{\sh}(w\sh Y^n|x+2u,y-u)v^n.
\end{align*}
Here we have used the fact that, by the definition of the shuffle product,
\[
\left(\sum_{0\leq n}(w\sh Y^n)v^n\right)(1-Yv)\in(\QQ\oplus Y\mathfrak{H}X)[[v]].
\]
Combining duality with Lemma~\ref{lem:shuffle_reg}, we obtain
\begin{align*}
\sum_{0\leq n}\xi_\calG^{\sh}(w\sh Y^n|x+2u,y-u)v^n
&=\sum_{0\leq n}\xi_\calG^{\sh}(\iota(w)\sh X^n|y-u,x+2u)v^n\\
&=\xi_{\calG}(\iota(w)|y-u+2v,x+2u-v)\\
&=\xi_{\calG}(w|x+2u-v,y-u+2v).
\end{align*}
Substituting this expression and writing out the gamma factors, we obtain the desired identity.
\end{proof}

\subsection{Families of relations}\label{subsec:eisen_relations}
In this subsection we focus on families of relations obtained by specializing two sets of results, those on elliptic diamond series in the preceding section and those in the preceding subsection.

\begin{Thm}[Kawashima-type relations]\label{thm:eisen_kawashima}
For a positive integer $n$, a nonempty index $\bk$, and a nonempty index $\bl$ of maximal height, we have
\begin{align*}
\sum_{\substack{1\leq i,j\\i+j=n}}\xi^{\star,\sh}_\calG((\bk^{\vee})_{\up},\{1\}^{i-1}|x,y)\xi^{\star,\sh}_\calG((\bl^{\vee})_{\up},\{1\}^{j-1}|x,y)&=\xi^{\star,\sh}_\calG(((\bk\star\bl)^{\vee})_{\up},\{1\}^{n-1}|x,y)\\
\sum_{\substack{1\leq i,j\\i+j=n}}\xi_\calG((\bk^{\vee})^\star\circledast\{1\}^{i}|x,y)\xi_\calG((\bl^{\vee})^\star\circledast\{1\}^{j}|x,y)&=-\xi_\calG(((\bk\star\bl)^{\vee})^\star\circledast\{1\}^{n}|x,y).
\end{align*}
\end{Thm}

\begin{proof}
The second identity is a specialization of Theorem~\ref{thm:kawashima}. To prove the first, we use the identity
\begin{align*}
\xi_{\calGK}^\star(\bk|x,y;t)\xi_{\calGK}^\star(\bl|x,y;t)=\xi_{\calGK}^\star(\bk\star\bl|x,y;t).
\end{align*}
Comparing the coefficients of $t^n$ on both sides gives the first identity.
\end{proof}

Specializing Theorem~\ref{thm:derivation} gives the following result.
\begin{Thm}[Derivation relations]\label{thm:eisen_derivation}
Let $w\in\QQ\oplus Y\mathfrak{H}X$. The following assertions hold.
\begin{enumerate}[(i)]
\item For every positive integer $n$, we have
\begin{align*}
\xi_{\calG}(\partial_n(w)|x,y)=\delta_{n,1}\left(\frac{\partial}{\partial y}-\frac{\partial}{\partial x}\right)\xi_{\calG}(w|x,y).
\end{align*}
\item In the ring of formal power series in $u$ we have
\begin{align*}
\xi_\calG(\Delta_u(w)|x,y)=\xi_\calG(w|x+u,y-u).
\end{align*}
\end{enumerate}
\end{Thm}

If $b_1+\cdots+b_r-a_1-\cdots-a_r=k\in\ZZ$, then
\begin{align*}
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\sigma}(\tau,\sigma)=(-1)^k\frac{\Gamma_\calG(b_1)\cdots\Gamma_\calG(b_r)\Gamma_\calG(1-\sigma-b_1)\cdots\Gamma_\calG(1-\sigma-b_r)}{\Gamma_\calG(a_1)\cdots\Gamma_\calG(a_r)\Gamma_\calG(1-\sigma-a_1)\cdots\Gamma_\calG(1-\sigma-a_r)}.
\end{align*}
Thus, specializing Theorem~\ref{thm:ohno-zagier} at $\Omega=\sigma$, we obtain the following result.

\begin{Thm}[Ohno--Zagier-type relation]\label{thm:eisen_ohno-zagier}
Suppose that $\alpha+\beta=u+v,\alpha\beta=w$. Then in the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_{\calG}(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\frac 1{uv-w}\left(1-\frac{\begin{aligned}[c]&\Gamma_{\calG}(1-u)\Gamma_{\calG}(1-v)\Gamma_{\calG}(x-\alpha+u)\Gamma_{\calG}(x-\beta+u)\\*
&\qquad\cdot\Gamma_{\calG}(y-\alpha+v)\Gamma_{\calG}(y-\beta+v)\Gamma_{\calG}(x+y+u)\Gamma_{\calG}(x+y+v)\end{aligned}}{\begin{aligned}[c]&\Gamma_{\calG}(1-\alpha)\Gamma_{\calG}(1-\beta)\Gamma_{\calG}(x)\Gamma_{\calG}(x+u-v)\\*
&\qquad\cdot\Gamma_{\calG}(y)\Gamma_{\calG}(y+v-u)\Gamma_{\calG}(x+y+\alpha)\Gamma_{\calG}(x+y+\beta)\end{aligned}}\right).
\end{align*}
\end{Thm}

For consistency of notation, we write $\zeta_{\calG}:=G$ for the multiple Eisenstein series. For an integer $k$ greater than or equal to $2$, define
\[
\zeta_\calG(k|x):=\sum_{0\preceq \omega\in\ZZ(\tau)}\frac 1{(\omega+x)^k}.
\]
Specializing Corollary~\ref{cor:sum_formula} gives the following result.
\begin{Cor}[Sum formula]\label{cor:eisen_sum}
For positive integers $k>r\geq 1$, we have
\begin{align*}
\sum_{\bk\in I_0(k,r)}\xi_\calG(\bk|x,y)&=\zeta_\calG(k)+(-1)^k\zeta_\calG(k|x+y)+\binom{k-2}{r-1}((-1)^{k-r}\zeta_\calG(k|x)+(-1)^r\zeta_\calG(k|y)).
\end{align*}
\end{Cor}

Specializing Theorem~\ref{thm:cyclic} gives the following result.
\begin{Thm}[Cyclic sum formula]\label{thm:eisen_cyclic}
For every index $\bk=(k_1,\dots,k_r)$ with at least one component greater than or equal to $2$, we have
\begin{align*}
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi_{\calG}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x,y)\\
&=\sum_{i=1}^r\xi_{\calG}(k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i+1|x,y)+(-1)^rk((-1)^k\zeta_\calG(k+1|x)-\zeta_\calG(k+1|y))\\
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi_\calG^\star(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x,y)=k(\zeta_{\calG}(k+1)+(-1)^{k+1}\zeta_\calG(k+1|x+y)),
\end{align*}
where $k:=\wt(\bk)$.
\end{Thm}

\subsection{Interpolated Ohno--Zagier-type relations}\label{subsec:eisen_t-ohno-zagier}
Suppose that $b_1+\cdots+b_r-a_1-\cdots-a_r\in\ZZ$. For $0\preceq \Omega\in\ZZ(\tau)$, the expression
\begin{align*}
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\Omega}(\tau,\sigma)
\end{align*}
is independent of $\sigma$. We therefore write simply
\begin{align*}
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\Omega}(\tau).
\end{align*}
Write $A_j=e^{2\pi ia_j}, B_j=e^{2\pi ib_j}, \Omega=m\tau+n$, with $1\leq j\leq r$ in the first two expressions. The discussion following Lemma~\ref{lem:shifted_fac} gives
\[
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\Omega}(\tau)=\frac{(a_1,\dots,a_r)_{\Omega}}{(b_1,\dots,b_r)_{\Omega}}\frac{(A_1q,\dots,A_rq;q)_m}{(B_1q,\dots,B_rq;q)_m}.
\]
Now
\begin{align*}
(a)_{\Omega}(e^{2\pi ia}q;q)_m&=\frac{\Gamma(a+\Omega)}{\Gamma(a)}\frac{(e^{2\pi ia}q;q)_{\infty}}{(e^{2\pi i(a+\Omega)}q;q)_{\infty}}=\frac{\Gamma_{\calG}(a+\Omega)}{\Gamma_{\calG}(a)}.
\end{align*}
Thus, for an arbitrary complex number $\nu$, we set
\[
[a]_{\nu}:=\frac{\Gamma_{\calG}(a+\nu)}{\Gamma_{\calG}(a)}.
\]
Then for $0\preceq \Omega\in\ZZ(\tau)$ we have
\[
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\Omega}=\frac{[a_1]_{\Omega}\cdots[a_r]_{\Omega}}{[b_1]_\Omega\cdots[b_r]_\Omega}.
\]
We also use notation such as $[a_1,\dots,a_r]_{\Omega}:=[a_1]_{\Omega}\cdots[a_r]_{\Omega}$. We now define the series for general complex parameters. Let $w=e^{2\pi i\theta},\quad 0\leq \theta<1$. Under the conditions
\[
\Re(b_1+\cdots+b_r-a_1-\cdots-a_r)>1,\quad |zq^{1-\theta}|<1
\]
on the complex numbers $a_1,\dots,a_r,b_1,\dots,b_r,z$, we define the Eisenstein hypergeometric series by
\begin{align*}
\GHp{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{w,z}(\tau):=\sum_{0\preceq\omega=m\tau+n\in\ZZ(\tau)}\frac{[a_1,\dots,a_r]_{\omega}(\tau)}{[b_1,\dots,b_r]_{\omega}(\tau)}w^nz^m.
\end{align*}
When the last lower parameter is one, we use the abbreviation
\begin{align*}
\GF{r+1}r{a_1,\dots,a_{r+1}}{b_1,\dots,b_r}{w,z}(\tau):=\GHp{r+1}{a_1,\dots,a_{r+1}}{b_1,\dots,b_r,1}{w,z}(\tau).
\end{align*}
When $z=1$, we omit $z$, and we suppress $\tau$ whenever it is clear from the context. The following proposition describes a specialization of hypergeometric series.

\begin{Prop}\label{prop:special_hyp}
If $k=b_1+\cdots+b_{r+1}-a_1-\cdots-a_r+\sigma-1$ is an integer greater than or equal to $2$, then
\begin{align*}
&\EH{r+1}{a_1,\dots,a_r,1-\sigma}{b_1,\dots,b_{r+1}}1(\tau,\sigma)\\
&=\GHp{r+1}{a_1,\dots,a_r,1-\sigma}{b_1,\dots,b_{r+1}}1(\tau)\\
&\qquad+(-1)^k\frac{\Gamma_\calG(b_1)\cdots\Gamma_\calG(b_{r+1})\Gamma_\calG(2-\sigma-b_1)\cdots\Gamma_\calG(2-\sigma-b_{r+1})}{\Gamma_\calG(a_1)\cdots\Gamma_\calG(a_r)\Gamma_\calG(2-\sigma-a_1)\cdots\Gamma_\calG(2-\sigma-a_r)\Gamma_\calG(1-\sigma)}\\*
&\qquad\cdot\GF{r+1}r{2-\sigma-b_1,\dots,2-\sigma-b_{r+1}}{2-\sigma-a_1,\dots,2-\sigma-a_r}{1}(\tau).
\end{align*}
\end{Prop}

\begin{proof}
By definition,
\begin{align*}
\EH{r+1}{a_1,\dots,a_r,1-\sigma}{b_1,\dots,b_{r+1}}1&=\sum_{0\preceq\omega\in\ZZ(\tau)}\left[\begin{matrix}a_1,\dots,a_r,1-\sigma\\b_1,\dots,b_{r+1}\end{matrix}\right]_\omega+\sum_{\substack{\omega\prec \sigma\\\omega\in\ZZ^\sigma(\tau)}}\left[\begin{matrix}a_1,\dots,a_r,1-\sigma\\b_1,\dots,b_{r+1}\end{matrix}\right]_\omega.
\end{align*}
Making the substitution $\omega\mapsto \sigma-1-\omega$, we can rewrite the second term on the right-hand side as
\begin{align*}
\sum_{\substack{0\preceq\omega\in\ZZ(\tau)}}\left[\begin{matrix}a_1,\dots,a_r,1-\sigma\\b_1,\dots,b_{r+1}\end{matrix}\right]_{\sigma-1-\omega}.
\end{align*}
The desired identity now follows from Lemma~\ref{lem:reverse}.
\end{proof}

Let $t$ be an indeterminate. For an admissible index $\bk$, put $\xi^t_{\calG}(\bk|x,y):=\xi_\calG(S^t(\bk)|x,y)$. We define the corresponding interpolated Ohno--Zagier-type generating function by
\begin{align*}
\Phi_{\calG,0}^{t}(u,v,w|x,y):=\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_\calG^t(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}
\end{align*}
and put $\Phi_{\calG,0}^\star:=\Phi_{\calG,0}^1, \Phi_{\calG,0}:=\Phi_{\calG,0}^0$. The following theorem generalizes our earlier results~\cite[Theorems~2.26 (iv) and 2.38]{ma3}.

\begin{Thm}\label{thm:eisen_t-ohno-zagier}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad\alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Phi_{\calG,0}^t(u,v,w|x,y)\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\GHp7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,x+y+v,1-y}1-1\right)\\
&\qquad-\frac{\Gamma_\calG(x+\gamma)\Gamma_\calG(x+\delta)\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)\Gamma_\calG(1-y)\Gamma_\calG(x+y+v)}{\Gamma_\calG(x+\alpha)\Gamma_\calG(x+\beta)\Gamma_\calG(1-\gamma)\Gamma_\calG(1-\delta)\Gamma_\calG(1-y-v)\Gamma_\calG(x+y)}\\*
&\qquad\cdot\frac{(x+\gamma+\delta)\Gamma_\calG(x+2y+1)\Gamma_\calG(y-\gamma)\Gamma_\calG(y-\delta)\Gamma_\calG(x+y+\alpha)\Gamma_\calG(x+y+\beta)\Gamma_\calG(1-v)}{\Gamma_\calG(x+2y+v)\Gamma_\calG(1+y-\alpha)\Gamma_\calG(1+y-\beta)\Gamma_\calG(1+x+y+\gamma)\Gamma_\calG(1+x+y+\delta)}\\*
&\qquad\cdot\GF76{x+2y,1+\frac{x+2y}2,y-\gamma,y-\delta,x+y+\alpha,x+y+\beta,1-v}{\frac{x+2y}2,1+x+y+\gamma,1+x+y+\delta,1+y-\alpha,1+y-\beta,x+2y+v}1.
\end{align*}
\item In the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Phi_{\calG,0}^t(u,v,w|x,y)\\
&=-\frac 1{\gamma\delta}+\frac{\Gamma_\calG(1-\alpha-\beta)\Gamma_\calG(x+y+\alpha+\beta)\Gamma_\calG(x+y+v)\Gamma_\calG(1-v)}{\gamma\delta\Gamma_\calG(x)\Gamma_\calG(x+\gamma+\delta)\Gamma_\calG(y)\Gamma_\calG(y-\gamma-\delta)}\\*
&\qquad\cdot\frac{\Gamma_\calG(x+\gamma)\Gamma_\calG(x+\delta)\Gamma_\calG(y-\gamma)\Gamma_\calG(y-\delta)}{\Gamma_\calG(1-\alpha-\beta+\gamma)\Gamma_\calG(1-\alpha-\beta+\delta)\Gamma_\calG(x+y+\alpha+\beta-\gamma)\Gamma_\calG(x+y+\alpha+\beta-\delta)}\\*
&\qquad\cdot \GF98{-\alpha-\beta,1-\frac{\alpha+\beta}2,x+y,-\alpha,-\beta,1-x-\alpha-\beta,-\gamma,-\delta,1-y-v}{-\frac{\alpha+\beta}2,1-x-y-\alpha-\beta,1-\beta,1-\alpha,x,1-\alpha-\beta+\gamma,1-\alpha-\beta+\delta,y-\gamma-\delta}1\\
&\qquad-\frac{\alpha\beta y(x+\gamma+\delta)\Gamma_\calG(1+2x+2y+\alpha+\beta)\Gamma_\calG(1-x-y-\alpha-\beta)\Gamma_\calG(1-v)}{(x+y+\alpha+\beta)(x+y+\alpha)(x+y+\beta)\Gamma_\calG(1-x-\alpha-\beta)\Gamma_\calG(2x+y+\alpha+\beta)}\\*
&\qquad\cdot\frac{\Gamma_\calG(x+\gamma)\Gamma_\calG(x+\delta)\Gamma_\calG(y-\gamma)\Gamma_\calG(y-\delta)\Gamma_\calG(x+y+v)}{\Gamma_\calG(1-\gamma)\Gamma_\calG(1-\delta)\Gamma_\calG(1+x+y+\gamma)\Gamma_\calG(1+x+y+\delta)\Gamma_\calG(1-y-v)\Gamma_\calG(x+2y+v)}\\*
&\qquad\cdot\GF98{2x+2y+\alpha+\beta,1+x+y+\frac{\alpha+\beta}2,x+y,x+y+\alpha,x+y+\beta,\\1+y,x+y+\alpha+\beta-\gamma,x+y+\alpha+\beta-\delta,1+x+\gamma+\delta}{x+y+\frac{\alpha+\beta}2,1+x+y+\alpha+\beta,1+x+y+\beta,1+x+y+\alpha,\\2x+y+\alpha+\beta,1+x+y+\gamma,1+x+y+\delta,x+2y+v}1.
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
Part (i) follows by specializing Theorem~\ref{thm:t-ohno-zagier} using Proposition~\ref{prop:special_hyp}. Part (ii) follows by specializing Theorem~\ref{thm:t-aoki-ohno} using Proposition~\ref{prop:special_hyp}.
\end{proof}

Taking the limit as $t\to 1$ in Theorem~\ref{thm:eisen_t-ohno-zagier}~(ii) gives the following corollary, which generalizes our earlier result~\cite[Corollary~2.39]{ma3}.
\begin{Cor}\label{cor:xi_aoki-ohno}
In the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Phi_{\calG,0}^{\star}(u,v,w|x,y)-\Phi_{\calG,0}^{\star}(u,v,uv|x,y)\\
&=-(w-uv)\sum_{\omega\in\ZZ_+(\tau)}\frac{[1-u]_{\omega-1}[1-y-v,x+y,1-x-u-v]_\omega}{[1-v,y-u,x,1-x-y-u-v]_\omega}\frac{2\omega-u-v}{\omega(\omega-u-v)((\omega-u)(\omega-v)-w)}\\
&\qquad+(w-uv)\frac{\Gamma_\calG(x)\Gamma_\calG(1+x+u)\Gamma_\calG(1+y)\Gamma_\calG(y-u)}{\Gamma_\calG(1-u)\Gamma_\calG(1-y-v)\Gamma_\calG(x+y)}\\*
&\qquad\cdot\frac{\Gamma_\calG(1-v)\Gamma_\calG(x+y+v)\Gamma_\calG(1-x-y-u-v)\Gamma_\calG(2x+2y+u+v)}{\Gamma_\calG(x+2y+v)\Gamma_\calG(1+x+y+u)\Gamma_\calG(2x+y+u+v)\Gamma_\calG(1-x-u-v)}\\
&\qquad\sum_{0\preceq \omega\in\ZZ(\tau)}\frac{[1+y,2x+2y+u+v,1+x+u,x+y+v]_\omega}{[1,2x+y+u+v,1+x+y+u,x+2y+v]_\omega}\\*
&\qquad\cdot\frac{2x+2y+2\omega+u+v}{(\omega+x+y)(\omega+x+y+u+v)((\omega+x+y+u)(\omega+x+y+v)-w)}.
\end{align*}
\end{Cor}

Specializing Proposition~\ref{prop:xi_contiguous} gives the following result.
\begin{Prop}\label{prop:xi_eisen_contiguous}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad \alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
Then
\begin{align*}
&1+(x+y+v+\gamma)(x+y+v+\delta)\Phi_{\calG,0}^t(u,v,w|x+1,y)\\
&=\frac{(x+y+v)(x+y+\alpha)(x+y+\beta)(x+\alpha+\beta)}{(x+y)(x+\alpha)(x+\beta)(x+\gamma+\delta)}(1+(x+\gamma)(x+\delta)\Phi_{\calG,0}^t(u,v,w|x,y))\\
&1+(x+y+v+\gamma)(x+y+v+\delta)\Phi_{\calG,0}^t(u,v,w|x,y+1)\\
&=\frac{(x+y+v)(x+y+\alpha)(x+y+\beta)(y+v)}{(x+y)y(y+v-\alpha)(y+v-\beta)}(1+(y-\gamma)(y-\delta)\Phi_{\calG,0}^t(u,v,w|x,y)).
\end{align*}
\end{Prop}

\begin{proof}
In the second identity of Proposition~\ref{prop:xi_contiguous}, making the substitution $(x,\Omega)\mapsto (x+1,\Omega-1)$ gives
\begin{align*}
&1+(x+\Omega+\gamma)(x+\Omega+\delta)\Phi_{\calE,\Omega}^{\diamondsuit,t}(u,v,w|x+1)\\
&=\frac{(\Omega-1)(x+\Omega)(x+\Omega+\alpha-v)(x+\Omega+\beta-v)}{(\Omega-1-v)(\Omega-1-\alpha)(\Omega-1-\beta)(x+\Omega-v)}\\*
&\qquad\cdot\left(1+(\Omega-1-v-\gamma)(\Omega-1-v-\delta)\Phi_{\calE,\Omega-1}^{\diamondsuit,t}(u,v,w|x+1)\right).
\end{align*}
Comparing this with the first identity in the same proposition, we obtain
\begin{align*}
&\frac{(\Omega-1-v)(\Omega-1-\alpha)(\Omega-1-\beta)(x+\alpha+\beta)}{(\Omega-1)(x+\alpha)(x+\beta)(x+\gamma+\delta)}(1+(x+\gamma)(x+\delta)\Phi_{\calE,\Omega}^{\diamondsuit,t}(u,v,w|x))\\
&=1+(\Omega-1-v-\gamma)(\Omega-1-v-\delta)\Phi_{\calE,\Omega-1}^{\diamondsuit,t}(u,v,w|x+1).
\end{align*}
Setting $\Omega=\sigma=1-x-y$ gives
\[
\Phi_{\calE,\sigma}^{\diamondsuit,t}(u,v,w|x)=\Phi_{\calG,0}^{t}(u,v,w|x,y),\quad\Phi_{\calE,\sigma-1}^{\diamondsuit,t}(u,v,w|x+1)=\Phi_{\calG,0}^{t}(u,v,w|x+1,y),
\]
which yields the first identity. For the second identity, we argue similarly, first making the substitution $\Omega\mapsto \Omega-1$ in the second identity of Proposition~\ref{prop:xi_contiguous} and then setting $\Omega=\sigma=1-x-y$.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Eisenstein hypergeometric series}\label{subsec:eisen_hyp}

The following theorem is an Eisenstein analogue of Bailey's nonterminating extension of Dougall's summation formula~\cite[Section~6.6, Eq.~(3)]{ba}.
\begin{Thm}[Eisenstein analogue of Dougall's summation formula]\label{thm:eisen_dougall}
If $1+2a=b+c+d+e+f$, then
\begin{align*}
&\GF76{a,1+\frac a2,b,c,d,e,f}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f}1\\
&\qquad-\frac{\Gamma_\calG(1+a-b)\Gamma_\calG(1+a-c)\Gamma_\calG(1+a-d)\Gamma_\calG(1+a-e)\Gamma_\calG(1+a-f)}{\Gamma_\calG(1+a)\Gamma_\calG(1+b-a)\Gamma_\calG(1+b-c)\Gamma_\calG(1+b-d)\Gamma_\calG(1+b-e)\Gamma_\calG(1+b-f)}\\*
&\qquad\qquad\cdot\frac{\Gamma_\calG(b+c-a)\Gamma_\calG(b+d-a)\Gamma_\calG(b+e-a)\Gamma_\calG(b+f-a)\Gamma_\calG(1+2b-a)}{\Gamma_\calG(c)\Gamma_\calG(d)\Gamma_\calG(e)\Gamma_\calG(f)}\\
&\qquad\GF76{2b-a,1+\frac{2b-a}2,b,b+c-a,b+d-a,b+e-a,b+f-a}{\frac{2b-a}2,1+b-a,1+b-c,1+b-d,1+b-e,1+b-f}{1}\\
&=\frac{\Gamma_\calG(1+a-c)\Gamma_\calG(1+a-d)\Gamma_\calG(1+a-e)\Gamma_\calG(1+a-f)}{\Gamma_\calG(1+a)\Gamma_\calG(1+a-c-d)\Gamma_\calG(1+a-c-e)\Gamma_\calG(1+a-c-f)}\\*
&\qquad\cdot\frac{\Gamma_\calG(b+c-a)\Gamma_\calG(b+d-a)\Gamma_\calG(b+e-a)\Gamma_\calG(b+f-a)}{\Gamma_\calG(1+a-d-e)\Gamma_\calG(1+a-d-f)\Gamma_\calG(1+a-e-f)\Gamma_\calG(b-a)}.
\end{align*}
\end{Thm}

\begin{proof}
In Theorem~\ref{thm:ellip_dougall}, set $\Omega=\sigma-1$. Simplify using Proposition~\ref{prop:special_hyp} and then set $\sigma=1-b$ to obtain the desired identity.
\end{proof}

\begin{Lem}\label{lem:shifted_fac_limit}
The following assertions hold.
\begin{enumerate}[(i)]
\item If $a_1+\cdots+a_r=b_1+\cdots+b_r$, then
\[
\lim_{t\to i\infty}\frac{\Gamma_\calG(a_1+t)\cdots\Gamma_\calG(a_r+t)}{\Gamma_\calG(b_1+t)\cdots\Gamma_\calG(b_r+t)}=1.
\]
\item For $\omega=m\tau+n\in\ZZ(\tau)$, we have
\begin{align*}
\lim_{t\to i\infty}\frac{[a+t]_{\omega}}{[b+t]_{\omega}}&=1,\quad\lim_{t\to -i\infty}\frac{[a+t]_{\omega}}{[b+t]_{\omega}}=e^{2\pi im(a-b)}.
\end{align*}
\item Let $a,b\notin\ZZ(\tau)$, and let $N$ range over the positive integers. As $N\to\infty$, we have
\begin{align*}
\frac{\Gamma_\calG(a+N\tau)}{\Gamma_\calG(b+N\tau)}&=O(N^{\Re(a-b)}),\\
\frac{\Gamma_\calG(a-N\tau)}{\Gamma_\calG(b-N\tau)}&=O(N^{\Re(a-b)}|e^{2\pi i(b-a)}|^N).
\end{align*}
These estimates are locally uniform in $a,b$.
\end{enumerate}
\end{Lem}

\begin{proof}
Put $q=e^{2\pi i\tau}$. For (i), the definition gives
\begin{align*}
\lim_{t\to i\infty}\frac{\Gamma_\calG(a_1+t)\cdots\Gamma_\calG(a_r+t)}{\Gamma_\calG(b_1+t)\cdots\Gamma_\calG(b_r+t)}=\lim_{t\to i\infty}\frac{\Gamma(a_1+t)\cdots\Gamma(a_r+t)}{\Gamma(b_1+t)\cdots\Gamma(b_r+t)}\frac{(e^{2\pi i(b_1+t)}q,\dots,e^{2\pi i(b_r+t)}q;q)_{\infty}}{(e^{2\pi i(a_1+t)}q,\dots,e^{2\pi i(a_r+t)}q;q)_{\infty}}=1.
\end{align*}
Since $[a]_{\omega}=\frac{\Gamma_\calG(a+\omega)}{\Gamma_\calG(a)}$, the first identity in (ii) follows from (i). For the second identity, we have
\begin{align*}
\lim_{t\to -i\infty}\frac{[a+t]_{\omega}}{[b+t]_{\omega}}=\lim_{t\to -i\infty}\frac{(a+t)_{\omega}}{(b+t)_{\omega}}\frac{(e^{2\pi i(a+t)}q;q)_m}{(e^{2\pi i(b+t)}q;q)_m}=e^{2\pi i(a-b)m},
\end{align*}
where the second equality follows from the fact that, for nonzero parameters and any $m\in\ZZ$,
\[
\lim_{t\to \infty}\frac{(at;q)_m}{(bt;q)_m}=\left(\frac ab\right)^m.
\]
To prove (iii), we use the asymptotic formula for the ratio of gamma functions~\cite[Eq.~(5.11.12)]{dlmf}
\[
\frac{\Gamma(z+a)}{\Gamma(z+b)}=z^{a-b}(1+o(1)),\qquad |z|\to\infty,\quad |\mathrm{arg}\,z|\leq \pi-\delta,\quad \delta>0
\]
to obtain
\[
\frac{\Gamma(a\pm N\tau)}{\Gamma(b\pm N\tau)}=O(N^{\Re(a-b)}).
\]
We also have
\begin{align*}
\frac{(e^{2\pi ib}q^{1+N};q)_\infty}{(e^{2\pi ia}q^{1+N};q)_\infty}&\to 1,\\
\frac{(e^{2\pi ib}q^{1-N};q)_\infty}{(e^{2\pi ia}q^{1-N};q)_\infty}&=e^{2\pi iN(b-a)}\frac{(e^{-2\pi ib};q)_N(e^{2\pi ib}q;q)_\infty}{(e^{-2\pi ia};q)_N(e^{2\pi ia}q;q)_\infty}.
\end{align*}
These formulas give (iii). The estimates and the convergence are locally uniform in $a,b$.
\end{proof}

Using these results, we obtain the following summation formulas by specialization.
\begin{Cor}\label{cor:eisen_dougall}
The following assertions hold.
\begin{enumerate}[(i)]
\item If $0\preceq \Omega\in\ZZ(\tau), 1+2a=b+c+d+e-\Omega$, then
\begin{align*}
&\GF76{a,1+\frac a2,b,c,d,e,-\Omega}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a+\Omega}1\\
&=\left[\begin{matrix}1+a,1+a-b-c,1+a-b-d,1+a-c-d\\1+a-b,1+a-c,1+a-d,1+a-b-c-d\end{matrix}\right]_{\Omega}.
\end{align*}
\item Put $w=1+a-b-c-d$. If $\Re(w)>0,|e^{2\pi iw}q|<1$, then
\begin{align*}
&\GF54{a,1+\frac a2,b,c,d}{\frac a2,1+a-b,1+a-c,1+a-d}{1,e^{2\pi iw}}\\
&=\frac{\Gamma_\calG(1+a-b)\Gamma_\calG(1+a-c)\Gamma_\calG(1+a-d)\Gamma_\calG(1+a-b-c-d)}{\Gamma_\calG(1+a)\Gamma_\calG(1+a-b-c)\Gamma_\calG(1+a-b-d)\Gamma_\calG(1+a-c-d)}.
\end{align*}
\item If $1+a+b+c=d+e$, then
\begin{align*}
&\GF32{a,b,c}{d,e}1+\frac{\Gamma_\calG(d-1)\Gamma_\calG(1+a-d)\Gamma_\calG(1+b-d)\Gamma_\calG(1+c-d)\Gamma_\calG(e)}{\Gamma_\calG(1-d)\Gamma_\calG(a)\Gamma_\calG(b)\Gamma_\calG(c)\Gamma_\calG(1+e-d)}\\*
&\qquad\cdot\GF32{1+a-d,1+b-d,1+c-d}{2-d,1+e-d}1\\
&=\frac{\Gamma_\calG(1+a-d)\Gamma_\calG(1+b-d)\Gamma_\calG(1+c-d)\Gamma_\calG(e)}{\Gamma_\calG(1-d)\Gamma_\calG(e-a)\Gamma_\calG(e-b)\Gamma_\calG(e-c)}.
\end{align*}
\item For $0\preceq \Omega\in\ZZ(\tau)$, we have
\begin{align*}
\GF32{a,b,-\Omega}{c,1+a+b-\Omega-c}1&=\left[\begin{matrix}c-a,c-b\\c,c-a-b\end{matrix}\right]_\Omega.
\end{align*}
\item Put $w=c-a-b$. If $\Re(w)>0,|e^{2\pi iw}q|<1$, then
\begin{align*}
\GF21{a,b}{c}{1,e^{2\pi iw}}&=\frac{\Gamma_\calG(c)\Gamma_\calG(c-a-b)}{\Gamma_\calG(c-a)\Gamma_\calG(c-b)}.
\end{align*}
\end{enumerate}
\end{Cor}

\begin{proof}
To obtain (i), interchange $b,e$ in Theorem~\ref{thm:eisen_dougall} and then let $f\to -\Omega$, using the fact that
\[
\lim_{f\to -\Omega}\frac 1{\Gamma_\calG(f)}=0.
\]

We first prove (ii) under the assumption that $|e^{2\pi iw}|<1$. In (i), set $\Omega=N\tau,e=a+w+N\tau$. The parameters on the left-hand side that depend on $N$ are
\[
\begin{matrix}a+w+N\tau,-N\tau\\1+a+N\tau,1-w-N\tau\end{matrix}.
\]
The quantities $A,B,d-c$ in Lemma~\ref{lem:eisen_hyp_limit}~(ii) are $1+2w,1-w,1-w$, respectively. Thus, as $N\to\infty$, the left-hand side tends to that of (ii) by Lemma~\ref{lem:eisen_hyp_limit}~(ii), and the right-hand side tends to that of (ii) by Lemma~\ref{lem:shifted_fac_limit}~(i). The assertion follows by analytic continuation.

To prove (iii), in Theorem~\ref{thm:eisen_dougall} replace $a,b,c,d,e,f$ by $t,1+t-d,a,b,c,1+t-e$, respectively. Set $t=t_0+N\tau$ and let $N\to\infty$. By Lemma~\ref{lem:eisen_hyp_limit}~(i),
\begin{align*}
&\GF76{t,1+\frac t2,1+t-d,a,b,c,1+t-e}{\frac t2,d,1+t-a,1+t-b,1+t-c,e}1\\
&\to\GF32{a,b,c}{d,e}1,\\
&\GF76{2+t-2d,2+\frac t2-d,1+t-d,1+a-d,1+b-d,1+c-d,2+t-d-e}{1+\frac t2-d,2-d,2+t-a-d,2+t-b-d,2+t-c-d,1+e-d}1\\
&\to\GF32{1+a-d,1+b-d,1+c-d}{2-d,1+e-d}1.
\end{align*}
In both cases, the quantities $A,B$ in Lemma~\ref{lem:eisen_hyp_limit} are $2,1$, respectively. In the coefficient of the second term on the left-hand side and in the expression on the right-hand side, the ratios of products of $\Gamma_\calG$-factors depending on $t$ tend to $1$ by Lemma~\ref{lem:shifted_fac_limit}~(i). Using
\[
-\frac{\Gamma_\calG(d)}{\Gamma_\calG(2-d)}=\frac{\Gamma_\calG(d-1)}{\Gamma_\calG(1-d)}
\]
and simplifying, we obtain (iii).

Part (iv) follows from (iii) by replacing $c,d,e$ by $-\Omega,1+a+b-c-\Omega,c$, respectively.

For (v), we first assume that $|e^{2\pi iw}|<1$. Setting $\Omega=N\tau$ in (iv), we find that the quantities $A,B,d-c$ in Lemma~\ref{lem:eisen_hyp_limit}~(ii) are $1+w,0,1-w$, respectively. The assertion follows as in (ii).
\end{proof}

Parts (i) and (ii) are Eisenstein analogues of Dougall's ${}_7F_6$ and ${}_5F_4$ summation formulas, respectively. Parts (iii) and (iv) are Eisenstein analogues of Bailey's nonterminating extension of the Saalschütz summation formula and of the formula itself, respectively. Part (v) is an Eisenstein analogue of Gauss's summation formula. For these classical summation formulas, see Bailey~\cite{ba} and Slater~\cite{sl1}.

The following is an Eisenstein analogue of Bailey's four-term transformation for ${}_9F_8$ series~\cite[Section~6.8, Eq.~(3)]{ba}.
\begin{Thm}[Eisenstein analogue of Bailey's transformation]\label{thm:eisen_bailey} If
\[
w=1+2a-c-d-e,\quad 2+3a=b+c+d+e+f+g+h,
\]
then
\begingroup\medmuskip=1.6mu
\begin{align*}
&\GF98{a,1+\frac a2,b,c,d,e,f,g,h}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g,1+a-h}{1}\\
&\quad+\frac{\Gamma_\calG(1+2b-a)\Gamma_\calG(a-b)\Gamma_\calG(1+a-c)\Gamma_\calG(1+a-d)\Gamma_\calG(1+a-e)\Gamma_\calG(1+a-f)\Gamma_\calG(1+a-g)\Gamma_\calG(1+a-h)}{\Gamma_\calG(1+a)\Gamma_\calG(b-a)\Gamma_\calG(c)\Gamma_\calG(d)\Gamma_\calG(e)\Gamma_\calG(f)\Gamma_\calG(g)\Gamma_\calG(h)}\\*
&\quad\cdot\frac{\Gamma_\calG(b+c-a)\Gamma_\calG(b+d-a)\Gamma_\calG(b+e-a)\Gamma_\calG(b+f-a)\Gamma_\calG(b+g-a)\Gamma_\calG(b+h-a)}{\Gamma_\calG(1+b-c)\Gamma_\calG(1+b-d)\Gamma_\calG(1+b-e)\Gamma_\calG(1+b-f)\Gamma_\calG(1+b-g)\Gamma_\calG(1+b-h)}\\*
&\quad\GF98{2b-a,1+\frac{2b-a}2,b,b+c-a,b+d-a,b+e-a,b+f-a,b+g-a,b+h-a}{\frac{2b-a}2,1+b-a,1+b-c,1+b-d,1+b-e,1+b-f,1+b-g,1+b-h}1\\
&=\frac{\Gamma_\calG(1+w)\Gamma_\calG(b-w)\Gamma_\calG(1+a-f)\Gamma_\calG(1+a-g)\Gamma_\calG(1+a-h)\Gamma_\calG(b+f-a)\Gamma_\calG(b+g-a)\Gamma_\calG(b+h-a)}{\Gamma_\calG(1+a)\Gamma_\calG(b-a)\Gamma_\calG(1+w-f)\Gamma_\calG(1+w-g)\Gamma_\calG(1+w-h)\Gamma_\calG(b+f-w)\Gamma_\calG(b+g-w)\Gamma_\calG(b+h-w)}\\*
&\quad\cdot\GF98{w,1+\frac w2,b,w+c-a,w+d-a,w+e-a,f,g,h}{\frac w2,1+w-b,1+a-c,1+a-d,1+a-e,1+w-f,1+w-g,1+w-h}{1}\\
&\quad+\frac{\Gamma_\calG(1+2b-w)\Gamma_\calG(w-b)\Gamma_\calG(1+a-c)\Gamma_\calG(1+a-d)\Gamma_\calG(1+a-e)\Gamma_\calG(1+a-f)\Gamma_\calG(1+a-g)\Gamma_\calG(1+a-h)}{\Gamma_\calG(1+a)\Gamma_\calG(b-a)\Gamma_\calG(f)\Gamma_\calG(g)\Gamma_\calG(h)\Gamma_\calG(1+b-f)\Gamma_\calG(1+b-g)\Gamma_\calG(1+b-h)}\\*
&\quad\cdot\frac{\Gamma_\calG(b+c-a)\Gamma_\calG(b+d-a)\Gamma_\calG(b+e-a)\Gamma_\calG(b+f-a)\Gamma_\calG(b+g-a)\Gamma_\calG(b+h-a)}{\Gamma_\calG(w+c-a)\Gamma_\calG(w+d-a)\Gamma_\calG(w+e-a)\Gamma_\calG(1+a+b-w-c)\Gamma_\calG(1+a+b-w-d)\Gamma_\calG(1+a+b-w-e)}\\*
&\quad\cdot\GF98{2b-w,1+\frac{2b-w}2,b,b+c-a,b+d-a,b+e-a,b+f-w,b+g-w,b+h-w}{\frac{2b-w}2,1+b-w,1+a+b-w-c,1+a+b-w-d,1+a+b-w-e,1+b-f,1+b-g,1+b-h}1.
\end{align*}
\endgroup
\end{Thm}

\begin{proof}
In Theorem~\ref{thm:ellip_bailey}, set $\Omega=\sigma-1$. Simplify using Proposition~\ref{prop:special_hyp} and then set $\sigma=1-b$ to obtain the desired identity.
\end{proof}

Specializing this result gives various transformation formulas. Parts (i) and (ii) of the following corollary are Eisenstein analogues of Bailey's nonterminating extension of Whipple's transformation and of Whipple's ${}_7F_6$ transformation, respectively. Part (iv) is an Eisenstein analogue of Whipple's terminating ${}_4F_3$ transformation, and (iii) generalizes (iv). Part (v) is an Eisenstein analogue of a Thomae-type transformation for ${}_3F_2$ series. For these classical transformations, see Bailey~\cite{ba} and Slater~\cite{sl1}.

\begin{Cor}\label{cor:eisen_bailey}
The following identities hold.
\begin{enumerate}[(i)]
\item Put $w=2+2a-b-c-d-e-f$. If $\Re(w)>0, |e^{2\pi iw}q|<1$, then
\begin{align*}
&\GF76{a,1+\frac a2,b,c,d,e,f}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f}{1,e^{2\pi iw}}\\
&=\frac{\Gamma_\calG(1+a-d)\Gamma_\calG(1+a-e)\Gamma_\calG(1+a-f)\Gamma_\calG(1+a-d-e-f)}
{\Gamma_\calG(1+a)\Gamma_\calG(1+a-d-e)\Gamma_\calG(1+a-d-f)\Gamma_\calG(1+a-e-f)}\\*
&\qquad\cdot\GF43{1+a-b-c,d,e,f}{1+a-b,1+a-c,d+e+f-a}1\\
&\qquad+\frac{\Gamma_\calG(1+a-b)\Gamma_\calG(1+a-c)\Gamma_\calG(1+a-d)\Gamma_\calG(1+a-e)\Gamma_\calG(1+a-f)}
{\Gamma_\calG(d)\Gamma_\calG(e)\Gamma_\calG(f)\Gamma_\calG(1+a)\Gamma_\calG(1+a-b-c)}\\*
&\qquad\cdot\frac{\Gamma_\calG(d+e+f-a-1)\Gamma_\calG(2+2a-b-c-d-e-f)}
{\Gamma_\calG(2+2a-b-d-e-f)\Gamma_\calG(2+2a-c-d-e-f)}\\*
&\qquad\cdot\GF43{2+2a-b-c-d-e-f,1+a-d-e,1+a-d-f,1+a-e-f}{2+2a-b-d-e-f,2+2a-c-d-e-f,2+a-d-e-f}1.
\end{align*}
\item Let $0\preceq\Omega\in\ZZ(\tau)$ and put $w=2+2a-b-c-d-e+\Omega$. If $\Re(w)>0$, then
\begin{align*}
&\GF76{a,1+\frac a2,b,c,d,e,-\Omega}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a+\Omega}{1,e^{2\pi iw}}\\
&=\left[\begin{matrix}1+a,1+a-d-e\\1+a-d,1+a-e\end{matrix}\right]_\Omega
\GF43{1+a-b-c,d,e,-\Omega}{1+a-b,1+a-c,d+e-a-\Omega}1.
\end{align*}
\item If $1+a+b+c+d=e+f+g$, then
\begin{align*}
&\GF43{a,b,c,d}{e,f,g}1+\frac{\Gamma_\calG(e-1)\Gamma_\calG(f)\Gamma_\calG(g)\Gamma_\calG(1+a-e)\Gamma_\calG(1+b-e)\Gamma_\calG(1+c-e)\Gamma_\calG(1+d-e)}
{\Gamma_\calG(1-e)\Gamma_\calG(a)\Gamma_\calG(b)\Gamma_\calG(c)\Gamma_\calG(d)\Gamma_\calG(1+f-e)\Gamma_\calG(1+g-e)}\\*
&\qquad\cdot\GF43{1+a-e,1+b-e,1+c-e,1+d-e}{2-e,1+f-e,1+g-e}1\\
&=\frac{\Gamma_\calG(f)\Gamma_\calG(f-a-d)\Gamma_\calG(1+a-e)\Gamma_\calG(1+d-e)}
{\Gamma_\calG(1-e)\Gamma_\calG(1+a+d-e)\Gamma_\calG(f-a)\Gamma_\calG(f-d)}
\GF43{a,g-b,g-c,d}{g,1+a+d-e,1+a+d-f}1\\
&\qquad+\frac{\Gamma_\calG(f)\Gamma_\calG(g)\Gamma_\calG(1+a-e)\Gamma_\calG(1+b-e)\Gamma_\calG(1+c-e)\Gamma_\calG(1+d-e)\Gamma_\calG(a+d-f)}
{\Gamma_\calG(1-e)\Gamma_\calG(a)\Gamma_\calG(d)\Gamma_\calG(g-b)\Gamma_\calG(g-c)\Gamma_\calG(1+f-e)\Gamma_\calG(1+b+c-e)}\\*
&\qquad\qquad\cdot\GF43{f-a,f-d,1+b-e,1+c-e}{1+f-a-d,1+f-e,1+b+c-e}1.
\end{align*}
\item If $0\preceq\Omega\in\ZZ(\tau), 1+a+b+c-\Omega=d+e+f$, then
\begin{align*}
\GF43{a,b,c,-\Omega}{d,e,f}1
&=\left[\begin{matrix}e-a,d+e-b-c\\e,d+e-a-b-c\end{matrix}\right]_\Omega
\GF43{a,d-b,d-c,-\Omega}{d,1+a-e-\Omega,1+a-f-\Omega}1.
\end{align*}
\item Put $w=d+e-a-b-c$. If $\Re(w),\Re(e-c),\Re(a)>0$ and $|e^{2\pi iw}q|,|e^{2\pi i(e-c)}q|,|e^{2\pi ia}q|<1$, then
\begin{align*}
&\GF32{a,b,c}{d,e}{1,e^{2\pi iw}}\\
&=\frac{\Gamma_\calG(e)\Gamma_\calG(d+e-a-b-c)}
{\Gamma_\calG(e-c)\Gamma_\calG(d+e-a-b)}
\GF32{d-a,d-b,c}{d,d+e-a-b}{1,e^{2\pi i(e-c)}}\\
&=\frac{\Gamma_\calG(d)\Gamma_\calG(e)\Gamma_\calG(d+e-a-b-c)}
{\Gamma_\calG(a)\Gamma_\calG(d+e-a-b)\Gamma_\calG(d+e-a-c)}
\GF32{d-a,e-a,d+e-a-b-c}{d+e-a-b,d+e-a-c}{1,e^{2\pi ia}}.
\end{align*}
\end{enumerate}
\end{Cor}

\begin{proof}
We first prove (i) under the assumption that $\Im(w)>0$. In Theorem~\ref{thm:eisen_bailey}, replace $a,b,c,d,e,f,g,h$, respectively, by
\[
T,1+T+a-d-e-f,T-a+b,T-a+c,1+a-b-c,d,e,f.
\]
The parameter $w$ in Theorem~\ref{thm:eisen_bailey} then becomes $a$. Set $T=T_0+N\tau$ and let $N\to\infty$. For both hypergeometric series on the left-hand side of the transformed identity, the quantities $A,B$ in Lemma~\ref{lem:eisen_hyp_limit}~(i) are $2,1$, respectively. Hence
\begin{align*}
&\GF98{T,1+\frac T2,1+T+a-d-e-f,T-a+b,T-a+c,1+a-b-c,d,e,f}
{\frac T2,d+e+f-a,1+a-b,1+a-c,T-a+b+c,1+T-d,1+T-e,1+T-f}1\\
&\quad\to\GF43{1+a-b-c,d,e,f}{1+a-b,1+a-c,d+e+f-a}1,
\end{align*}
and similarly the second hypergeometric series converges to
\[
\GF43{2+2a-b-c-d-e-f,1+a-d-e,1+a-d-f,1+a-e-f}{2+2a-b-d-e-f,2+2a-c-d-e-f,2+a-d-e-f}1.
\]
In the first hypergeometric series on the right-hand side, the parameters that depend on $T$ are
\[
\begin{matrix}
1+T+a-d-e-f,1+2a-b-c-T,T-a+b+c,d+e+f-T
\end{matrix}.
\]
The quantities $A,B,d-c$ in Lemma~\ref{lem:eisen_hyp_limit}~(ii) are $1+2w,1-w,1-w$, respectively. Thus this series converges to
\[
\GF76{a,1+\frac a2,b,c,d,e,f}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f}{1,e^{2\pi iw}}.
\]
By Lemma~\ref{lem:eisen_hyp_limit}~(iii), the second hypergeometric series on the right-hand side grows at most polynomially in $N$. For one factor in its coefficient, Lemma~\ref{lem:shifted_fac_limit}~(iii) gives
\[
\frac{\Gamma_\calG(d+e+f-1-T)}{\Gamma_\calG(1+2a-b-c-T)}
=O\left(N^{-\Re(w)}|e^{2\pi iw}|^N\right).
\]
Since the remaining factors grow at most polynomially in $N$, the second term on the right-hand side tends to $0$. Taking the limits of the remaining coefficients by Lemma~\ref{lem:shifted_fac_limit}~(i) and simplifying, we obtain (i) by analytic continuation.

Part (ii) follows by setting $f=-\Omega$ in (i) and using $\Gamma_\calG(-\Omega)^{-1}=0$. Since the sum over $m$ is finite in each hypergeometric series on either side, we can remove the condition $|e^{2\pi iw}q|<1$ by analytic continuation.

To prove (iii), in Theorem~\ref{thm:eisen_bailey} replace $a,b,c,d,e,f,g,h$, respectively, by
\[
T,1+T-e,1+T-g,b,c,1+T-f,a,d.
\]
The parameter $w$ in Theorem~\ref{thm:eisen_bailey} then becomes $T+g-b-c$. Set $T=T_0+N\tau$ and let $N\to\infty$. For each of the four hypergeometric series, the quantities $A,B$ in Lemma~\ref{lem:eisen_hyp_limit}~(i) are $2,1$, respectively. Thus the four series converge, in order, to
\begin{align*}
&\GF43{a,b,c,d}{e,f,g}1,\quad\GF43{1+a-e,1+b-e,1+c-e,1+d-e}{2-e,1+f-e,1+g-e}1,\\
&\GF43{a,g-b,g-c,d}{g,1+a+d-e,1+a+d-f}1,\quad\GF43{f-a,f-d,1+b-e,1+c-e}{1+f-a-d,1+f-e,1+b+c-e}1.
\end{align*}
In each coefficient, the ratio of products of $\Gamma_\calG$-factors depending on $T$ tends to $1$ by Lemma~\ref{lem:shifted_fac_limit}~(i). This proves (iii).

Part (iv) follows from (iii) by replacing $d,e,f,g$ with $-\Omega,f,e,d$, respectively, and simplifying the result using
\[
1+a-f-\Omega=d+e-b-c,\qquad 1-f-\Omega=d+e-a-b-c.
\]

To prove the first equality in (v), we initially assume that $\Im(w),\Im(e-c)>0$. In (iv), replace $a,b,c,d,e,f,\Omega$, respectively, by
\[
c,a,b,d,e,1-w-N\tau,N\tau.
\]
This gives
\begin{align*}
\GF43{a,b,c,-N\tau}{d,e,1-w-N\tau}1
&=\left[\begin{matrix}e-c,w+c\\e,w\end{matrix}\right]_{N\tau}
\GF43{d-a,d-b,c,-N\tau}{d,w+c,1+c-e-N\tau}1.
\end{align*}
For the hypergeometric series on the left- and right-hand sides, the triples of values of $A,B,d-c$ in Lemma~\ref{lem:eisen_hyp_limit}~(ii) are, respectively,
\[
1+w,0,1-w,\qquad 1+e-c,0,1+c-e.
\]
Letting $N\to\infty$ and applying Lemmas~\ref{lem:shifted_fac_limit}~(i) and~\ref{lem:eisen_hyp_limit}~(ii), we obtain the first equality by analytic continuation. In this equality, replacing $a,b,c,d,e$, respectively, by
\[
d-b,c,d-a,d+e-a-b,d
\]
gives the second equality.
\end{proof}

As a corollary, we also obtain the following representation.
\begin{Cor}\label{cor:eisen_whipple}
Suppose that $1+a+b+c+d=e+f+g$ and put $w=d+g-e$. If $\Re(f-d)>0, |e^{2\pi i(f-d)}q|<1$, then
\begin{align*}
&\GF43{a,b,c,d}{e,f,g}1+\frac{\Gamma_\calG(e-1)\Gamma_\calG(f)\Gamma_\calG(g)\Gamma_\calG(1+a-e)\Gamma_\calG(1+b-e)\Gamma_\calG(1+c-e)\Gamma_\calG(1+d-e)}
{\Gamma_\calG(1-e)\Gamma_\calG(a)\Gamma_\calG(b)\Gamma_\calG(c)\Gamma_\calG(d)\Gamma_\calG(1+f-e)\Gamma_\calG(1+g-e)}\\*
&\qquad\cdot\GF43{1+a-e,1+b-e,1+c-e,1+d-e}{2-e,1+f-e,1+g-e}1\\
&=\frac{\Gamma_\calG(f)\Gamma_\calG(1+a-e)\Gamma_\calG(1+b-e)\Gamma_\calG(1+c-e)\Gamma_\calG(1+d-e)\Gamma_\calG(1+w)}
{\Gamma_\calG(1-e)\Gamma_\calG(1+g-e)\Gamma_\calG(f-d)\Gamma_\calG(1+a+d-e)\Gamma_\calG(1+b+d-e)\Gamma_\calG(1+c+d-e)}\\*
&\qquad\cdot\GF76{w,1+\frac w2,g-a,g-b,g-c,d,1+d-e}{\frac w2,1+a+d-e,1+b+d-e,1+c+d-e,1+g-e,g}{1,e^{2\pi i(f-d)}}.
\end{align*}
\end{Cor}

\begin{proof}
In Corollary~\ref{cor:eisen_bailey}~(i), replace $a,b,c,d,e,f$, respectively, by
\[
w,g-c,1+d-e,d,g-a,g-b.
\]
Since
\begin{align*}
2+2w-(g-c)-(1+d-e)-d-(g-a)-(g-b)&=f-d,\quad1+w-(g-c)-(1+d-e)=c,
\end{align*}
we obtain
\begingroup\medmuskip=3.9mu
\begin{align*}
&\GF76{w,1+\frac w2,g-a,g-b,g-c,d,1+d-e}{\frac w2,1+a+d-e,1+b+d-e,1+c+d-e,1+g-e,g}{1,e^{2\pi i(f-d)}}\\
&=\frac{\Gamma_\calG(1+g-e)\Gamma_\calG(1+a+d-e)\Gamma_\calG(1+b+d-e)\Gamma_\calG(f-c-d)}
{\Gamma_\calG(1+w)\Gamma_\calG(1+a-e)\Gamma_\calG(1+b-e)\Gamma_\calG(f-c)}
\GF43{c,d,g-a,g-b}{g,1+c+d-e,1+c+d-f}1\\
&\quad+\frac{\Gamma_\calG(1+c+d-e)\Gamma_\calG(g)\Gamma_\calG(1+g-e)\Gamma_\calG(1+a+d-e)\Gamma_\calG(1+b+d-e)}
{\Gamma_\calG(d)\Gamma_\calG(g-a)\Gamma_\calG(g-b)\Gamma_\calG(1+w)\Gamma_\calG(c)}\\*
&\qquad\cdot\frac{\Gamma_\calG(c+d-f)\Gamma_\calG(f-d)}
{\Gamma_\calG(1+f-e)\Gamma_\calG(1+a+b-e)}
\GF43{f-c,f-d,1+a-e,1+b-e}{1+f-c-d,1+f-e,1+a+b-e}1.
\end{align*}
\endgroup
Multiplying both sides by
\[
\frac{\Gamma_\calG(f)\Gamma_\calG(1+a-e)\Gamma_\calG(1+b-e)\Gamma_\calG(1+c-e)\Gamma_\calG(1+d-e)\Gamma_\calG(1+w)}
{\Gamma_\calG(1-e)\Gamma_\calG(1+g-e)\Gamma_\calG(f-d)\Gamma_\calG(1+a+d-e)\Gamma_\calG(1+b+d-e)\Gamma_\calG(1+c+d-e)}
\]
and applying Corollary~\ref{cor:eisen_bailey}~(iii) with $a,b,c,d$ replaced by $d,a,b,c$, respectively, we obtain the desired identity.
\end{proof}

\subsection{Bilateral Eisenstein hypergeometric series}\label{subsec:eisen_bihyp}

We define the bilateral Eisenstein hypergeometric series by
\begin{align*}
\GH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{w,z}(\tau):=\sum_{\omega=m\tau+n\in\ZZ(\tau)}\frac{[a_1,\dots,a_r]_{\omega}(\tau)}{[b_1,\dots,b_r]_{\omega}(\tau)}w^nz^m.
\end{align*}
Unless otherwise stated, we assume henceforth that the parameters are in general position. We recall Slater's transformation formulas.
\begin{Lem}[Slater~\cite{sl2}, Gasper--Rahman~{\cite[Eq.~(5.4.3)]{gr_basic}}]\label{lem:slater}
The following identities hold.
\begin{enumerate}[(i)]
\item Let $r$ be an integer greater than or equal to $2$. If $\Re(b_1+\cdots+b_r-a_1-\cdots-a_r)>1$, then
\begin{align*}
\BH r{a_1,\dots,a_r}{b_1,\dots,b_r}{1}&=\sum_{j=1}^{r-1}\left(\prod_{i=1}^r\frac{\Gamma(b_i)\Gamma(1-a_i)}{\Gamma(1+b_i-b_j)\Gamma(b_j-a_i)}\right)\prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi b_i}{\sin\pi(b_j-b_i)}\\*
&\qquad\cdot\F{r}{r-1}{1+a_1-b_j,\dots,1+a_r-b_j}{1+b_1-b_j,\dots,1+b_{j-1}-b_j,1+b_{j+1}-b_j,\dots,1+b_r-b_j}{1}.
\end{align*}
\item Let $r$ be a positive integer. If $|w|=1, w\neq 1, \Re(b_1+\cdots+b_r-a_1-\cdots-a_r)>0$, then
\begin{align*}
\BH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{w}&=\sum_{j=1}^r(-w)^{1-b_j}\left(\prod_{i=1}^r\frac{\Gamma(b_i)\Gamma(1-a_i)}{\Gamma(1+b_i-b_j)\Gamma(b_j-a_i)}\right)\prod_{\substack{1\leq i\leq r\\i\neq j}}\frac{\sin\pi b_i}{\sin\pi(b_j-b_i)}\\*
&\qquad\cdot\F{r}{r-1}{1+a_1-b_j,\dots,1+a_r-b_j}{1+b_1-b_j,\dots,1+b_{j-1}-b_j,1+b_{j+1}-b_j,\dots,1+b_r-b_j}{w}.
\end{align*}
Here we use the branch for which $-\pi<\arg(-w)<\pi$.
\item Let $r$ be a positive integer and set
\[
A:=\frac{a_1\cdots a_r}{b_1\cdots b_r}.
\]
If $0<|q|<1, |A|^{-1}<|z|<1$, then
\begin{align*}
\BQ{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{q,z}&=\sum_{j=1}^r\frac{q}{b_j}\frac{\theta(Ab_jz/q;q)}{\theta(Az;q)}\left(\prod_{i=1}^r\frac{(b_iq/b_j,b_j/a_i;q)_{\infty}}{(b_i,q/a_i;q)_{\infty}}\right)\prod_{\substack{1\leq i\leq r\\i\neq j}}\frac{\theta(b_i;q)}{\theta(b_j/b_i;q)}\\*
&\qquad\cdot\Q{r}{r-1}{a_1q/b_j,\dots,a_rq/b_j}{b_1q/b_j,\dots,b_{j-1}q/b_j,b_{j+1}q/b_j,\dots,b_rq/b_j}{q,z}.
\end{align*}
\end{enumerate}
\end{Lem}

The following identities relate bilateral Eisenstein hypergeometric series to classical hypergeometric series and bilateral basic hypergeometric series with base $q$.
\begin{Thm}\label{thm:general_eisen_reduction}
Let $r$ be an integer greater than or equal to $2$. Set $q=e^{2\pi i\tau}$ and
\[
A:=b_1+\cdots+b_r-a_1-\cdots-a_r.
\]
\begin{enumerate}[(i)]
\item If $\Re(A)>1, |e^{2\pi iA}q|<|z|<|q|^{-1}$, then
\begin{align*}
\GH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{1,z}&=\sum_{j=1}^{r-1}\left(\prod_{i=1}^r\frac{\Gamma(b_i)\Gamma(1-a_i)}{\Gamma(1+b_i-b_j)\Gamma(b_j-a_i)}\right)\prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi b_i}{\sin\pi(b_j-b_i)}\\*
&\qquad\cdot\F{r}{r-1}{1+a_1-b_j,\dots,1+a_r-b_j}{1+b_1-b_j,\dots,1+b_{j-1}-b_j,1+b_{j+1}-b_j,\dots,1+b_r-b_j}{1}\\*
&\qquad\cdot\BQ{r}{e^{2\pi ia_1},\dots,e^{2\pi ia_r}}{e^{2\pi ib_1}q^{\delta_{j,1}},\dots,e^{2\pi ib_{r-1}}q^{\delta_{j,r-1}},e^{2\pi ib_r}q}{q,zq}.
\end{align*}
\item Let $0<\theta<1, w=e^{2\pi i\theta}$. If $\Re(A)>1, |e^{2\pi iA}q^{\theta}|<|z|<|q|^{\theta-1}$, then
\begin{align*}
\GH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{w,z}&=\sum_{j=1}^r(-w)^{1-b_j}\left(\prod_{i=1}^r\frac{\Gamma(b_i)\Gamma(1-a_i)}{\Gamma(1+b_i-b_j)\Gamma(b_j-a_i)}\right)\prod_{\substack{1\leq i\leq r\\i\neq j}}\frac{\sin\pi b_i}{\sin\pi(b_j-b_i)}\\*
&\qquad\cdot\F{r}{r-1}{1+a_1-b_j,\dots,1+a_r-b_j}{1+b_1-b_j,\dots,1+b_{j-1}-b_j,1+b_{j+1}-b_j,\dots,1+b_r-b_j}{w}\\*
&\qquad\cdot\BQ{r}{e^{2\pi ia_1},\dots,e^{2\pi ia_r}}{e^{2\pi ib_1}q^{\delta_{j,1}},\dots,e^{2\pi ib_r}q^{\delta_{j,r}}}{q,zq^{1-\theta}}.
\end{align*}
Here we use the branch for which $-\pi<\arg(-w)<\pi$.
\end{enumerate}
\end{Thm}

\begin{proof}
We prove (i). By definition,
\begin{align*}
\GH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{1,z}&=\sum_{m\in\ZZ}\sum_{n\in\ZZ}\frac{[a_1,\dots,a_r]_{m\tau+n}}{[b_1,\dots,b_r]_{m\tau+n}}z^m\\
&=\sum_{m\in\ZZ}\frac{(e^{2\pi ia_1}q,\dots,e^{2\pi ia_r}q;q)_m}{(e^{2\pi ib_1}q,\dots,e^{2\pi ib_r}q;q)_m}z^m\sum_{n\in\ZZ}\frac{(a_1,\dots,a_r)_{m\tau+n}}{(b_1,\dots,b_r)_{m\tau+n}}\\
&=\sum_{m\in\ZZ}\frac{(e^{2\pi ia_1}q,\dots,e^{2\pi ia_r}q;q)_m}{(e^{2\pi ib_1}q,\dots,e^{2\pi ib_r}q;q)_m}z^m\frac{(a_1,\dots,a_r)_{m\tau}}{(b_1,\dots,b_r)_{m\tau}}\BH{r}{a_1+m\tau,\dots,a_r+m\tau}{b_1+m\tau,\dots,b_r+m\tau}1.
\end{align*}
By Lemma~\ref{lem:slater}~(i),
\begin{align*}
&\BH{r}{a_1+m\tau,\dots,a_r+m\tau}{b_1+m\tau,\dots,b_r+m\tau}1\\
&=\sum_{j=1}^{r-1}\left(\prod_{i=1}^r\frac{\Gamma(b_i+m\tau)\Gamma(1-a_i-m\tau)}{\Gamma(1+b_i-b_j)\Gamma(b_j-a_i)}\right)\prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(b_i+m\tau)}{\sin\pi(b_j-b_i)}\\*
&\qquad\cdot\F{r}{r-1}{1+a_1-b_j,\dots,1+a_r-b_j}{1+b_1-b_j,\dots,1+b_{j-1}-b_j,1+b_{j+1}-b_j,\dots,1+b_r-b_j}1.
\end{align*}
Substituting this expression, we obtain
\begin{align*}
&\GH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{1,z}\\
&=\sum_{m\in\ZZ}\sum_{n\in\ZZ}\frac{[a_1,\dots,a_r]_{m\tau+n}}{[b_1,\dots,b_r]_{m\tau+n}}z^m\\
&=\sum_{j=1}^{r-1}\left(\prod_{i=1}^r\frac{\Gamma(b_i)\Gamma(1-a_i)}{\Gamma(1+b_i-b_j)\Gamma(b_j-a_i)}\right)\prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi b_i}{\sin\pi(b_j-b_i)}\\*
&\qquad\cdot\F{r}{r-1}{1+a_1-b_j,\dots,1+a_r-b_j}{1+b_1-b_j,\dots,1+b_{j-1}-b_j,1+b_{j+1}-b_j,\dots,1+b_r-b_j}1\sum_{m\in\ZZ}c_{j,m},
\end{align*}
where
\begin{align*}
c_{j,m}&:=\frac{(e^{2\pi ia_1}q,\dots,e^{2\pi ia_r}q;q)_m}{(e^{2\pi ib_1}q,\dots,e^{2\pi ib_r}q;q)_m}z^m\frac{(a_1,\dots,a_r)_{m\tau}}{(b_1,\dots,b_r)_{m\tau}}\\*
&\qquad\cdot\left(\prod_{i=1}^r\frac{\Gamma(b_i+m\tau)\Gamma(1-a_i-m\tau)}{\Gamma(b_i)\Gamma(1-a_i)}\right)\prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(b_i+m\tau)}{\sin\pi b_i}.
\end{align*}
Simplifying by the reflection formula for the gamma function, we obtain
\begin{align*}
c_{j,m}&=\frac{(e^{2\pi ia_1}q,\dots,e^{2\pi ia_r}q;q)_m}{(e^{2\pi ib_1}q,\dots,e^{2\pi ib_r}q;q)_m}z^m\left(\prod_{i=1}^r\frac{\sin\pi a_i}{\sin\pi(a_i+m\tau)}\right)\prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(b_i+m\tau)}{\sin\pi b_i}\\
&=\frac{(e^{2\pi ia_1}q,\dots,e^{2\pi ia_r}q;q)_m}{(e^{2\pi ib_1}q,\dots,e^{2\pi ib_r}q;q)_m}z^m\left(\prod_{l=1}^rq^{\frac m2}\frac{1-e^{2\pi ia_l}}{1-e^{2\pi ia_l}q^m}\right)\prod_{\substack{1\leq l\leq r-1\\l\neq j}}q^{-\frac m2}\frac{1-e^{2\pi ib_l}q^m}{1-e^{2\pi ib_l}}\\
&=\frac{(e^{2\pi ia_1},\dots,e^{2\pi ia_r};q)_m}{(e^{2\pi ib_1}q^{\delta_{j,1}},\dots,e^{2\pi ib_{r-1}}q^{\delta_{j,r-1}},e^{2\pi ib_r}q;q)_m}(zq)^m.
\end{align*}
Substitution gives the desired identity. Part (ii) follows as in (i), using $(-w)^{-m\tau}=q^{m\left(\frac 12-\theta\right)}$ and Lemma~\ref{lem:slater}~(ii).
\end{proof}

In particular, setting $b_r=1$ in the proof of Theorem~\ref{thm:general_eisen_reduction}~(i) gives the following corollary, since the terms with $m<0$ vanish.

\begin{Cor}
Let $r$ be an integer greater than or equal to $2$. Set $q=e^{2\pi i\tau},b_r:=1$ and
\[
A:=b_1+\cdots+b_{r-1}-a_1-\cdots-a_r.
\]
If $\Re(A)>0, |zq|<1$, then
\begin{align*}
\GF{r}{r-1}{a_1,\dots,a_r}{b_1,\dots,b_{r-1}}{1,z}&=\sum_{j=1}^{r-1}\left(\prod_{i=1}^r\frac{\Gamma(b_i)\Gamma(1-a_i)}{\Gamma(1+b_i-b_j)\Gamma(b_j-a_i)}\right)\prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi b_i}{\sin\pi(b_j-b_i)}\\*
&\qquad\cdot\F{r}{r-1}{1+a_1-b_j,\dots,1+a_r-b_j}{1+b_1-b_j,\dots,1+b_{j-1}-b_j,1+b_{j+1}-b_j,\dots,1+b_r-b_j}{1}\\*
&\qquad\cdot\Q{r}{r-1}{e^{2\pi ia_1},\dots,e^{2\pi ia_r}}{e^{2\pi ib_1}q^{\delta_{j,1}},\dots,e^{2\pi ib_{r-1}}q^{\delta_{j,r-1}}}{q,zq}.
\end{align*}
\end{Cor}

We obtain the following corollary from Theorem~\ref{thm:general_eisen_reduction}~(ii) by setting $\theta=\frac 12$ and making the substitution $\tau\mapsto 2\tau$.

\begin{Cor}
Let $r$ be an integer greater than or equal to $2$. Set $q=e^{2\pi i\tau}$ and
\[
A:=b_1+\cdots+b_r-a_1-\cdots-a_r.
\]
If $\Re(A)>1,|e^{2\pi iA}q|<|z|<|q|^{-1}$, then
\begin{align*}
&\GH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{-1,z}(2\tau)\\
&=\sum_{j=1}^r\left(\prod_{i=1}^r\frac{\Gamma(b_i)\Gamma(1-a_i)}{\Gamma(1+b_i-b_j)\Gamma(b_j-a_i)}\right)\prod_{\substack{1\leq i\leq r\\i\neq j}}\frac{\sin\pi b_i}{\sin\pi(b_j-b_i)}\\*
&\qquad\cdot\F{r}{r-1}{1+a_1-b_j,\dots,1+a_r-b_j}{1+b_1-b_j,\dots,1+b_{j-1}-b_j,1+b_{j+1}-b_j,\dots,1+b_r-b_j}{-1}\\*
&\qquad\cdot\BQ{r}{e^{2\pi ia_1},\dots,e^{2\pi ia_r}}{e^{2\pi ib_1}q^{2\delta_{j,1}},\dots,e^{2\pi ib_r}q^{2\delta_{j,r}}}{q^2,zq}.
\end{align*}
\end{Cor}

The following theorem is an Eisenstein analogue of Slater's transformation.
\begin{Thm}\label{thm:eisen_slater_general}
Let $r$ be an integer greater than or equal to $2$. Set $q=e^{2\pi i\tau}$ and
\[
A:=b_1+\cdots+b_r-a_1-\cdots-a_r.
\]
If $\Re(A)>1, |e^{2\pi iA}q|<|e^{2\pi iw}|<|q|^{-1}$, then
\begin{align*}
&\GH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{1,e^{2\pi iw}}\\
&=\sum_{j=1}^r
\frac{\sin_\calG\pi(A-b_j-w)}{\sin_\calG\pi(w-A)}
\left(\prod_{i=1}^r
\frac{\Gamma_\calG(b_i)\Gamma_\calG(1-a_i)}
{\Gamma_\calG(1+b_i-b_j)\Gamma_\calG(b_j-a_i)}
\right)
\prod_{\substack{1\leq i\leq r\\i\neq j}}
\frac{\sin_\calG\pi b_i}{\sin_\calG\pi(b_j-b_i)}\\*
&\qquad\cdot
\GF{r}{r-1}{1+a_1-b_j,\dots,1+a_r-b_j}
{1+b_1-b_j,\dots,1+b_{j-1}-b_j,1+b_{j+1}-b_j,\dots,1+b_r-b_j}
{1,e^{2\pi iw}}.
\end{align*}
\end{Thm}

\begin{proof}
We multiply the bilateral basic hypergeometric series with base $q$ in Theorem~\ref{thm:general_eisen_reduction}~(i) by a product of $q$-shifted factorials and set
\begin{align*}
c_j&:=\left(\prod_{i=1}^r(e^{2\pi ib_i}q^{\delta_{j,i}+\delta_{r,i}},e^{-2\pi ia_i}q;q)_\infty\right)
\BQ{r}{e^{2\pi ia_1},\dots,e^{2\pi ia_r}}{e^{2\pi ib_1}q^{\delta_{j,1}},\dots,e^{2\pi ib_{r-1}}q^{\delta_{j,r-1}},e^{2\pi ib_r}q}{q,e^{2\pi iw}q}.
\end{align*}
We also set
\begin{align*}
\phi_{j,k}&:=\sum_{m=0}^\infty\left(\prod_{l=1}^r(e^{2\pi i(a_l-b_k)};q)_m(e^{2\pi i(b_l-b_k)}q^{m+\delta_{j,l}+\delta_{r,l}},e^{2\pi i(b_k-a_l)}q;q)_\infty\right)
(e^{2\pi iw}q)^m.
\end{align*}
For $k\in\{j,r\}$, we use the definition directly. For $k\notin\{j,r\}$, the term with $m=0$ vanishes, so we first shift the summation index by $1$. In either case, we obtain
\begin{align*}
\phi_{j,k}
&=\prod_{l=1}^r
(e^{2\pi i(b_l-b_k)}q^{1+\delta_{j,l}+\delta_{r,l}-\delta_{j,k}-\delta_{r,k}},
e^{2\pi i(b_k-a_l)}q^{\delta_{j,k}+\delta_{r,k}};q)_\infty
\\*
&\qquad\cdot
\Q{r}{r-1}{(e^{2\pi i(a_l-b_k)}q^{1-\delta_{j,k}-\delta_{r,k}})_{l=1}^r}
{(e^{2\pi i(b_l-b_k)}q^{1+\delta_{j,l}+\delta_{r,l}-\delta_{j,k}-\delta_{r,k}})_{\substack{1\leq l\leq r\\l\neq k}}}
{q,e^{2\pi iw}q}
\\*
&\qquad\cdot\begin{cases}
1 & (k\in\{j,r\}),\\
(-1)^re^{2\pi i(a_1+\cdots+a_r-rb_k+w)}q & (k\notin\{j,r\}).
\end{cases}
\end{align*}
Applying Lemma~\ref{lem:slater}~(iii) to $c_j$ and simplifying by means of
\[
\theta(xq;q)=-x^{-1}\theta(x;q),\quad\theta(q/x;q)=\theta(x;q),
\]
we obtain
\begin{align*}
c_j&=\sum_{k=1}^r e^{-2\pi ib_k}
\frac{\theta(e^{2\pi i(w-A+b_k)};q)}{\theta(e^{2\pi i(w-A)};q)}
\left(\prod_{\substack{1\leq i\leq r\\i\neq k}}
\frac{\theta(e^{2\pi ib_i};q)}{\theta(e^{2\pi i(b_i-b_k)};q)}\right)
\phi_{j,k}\\
&=(-1)^{r-2}\sum_{k=1}^r e^{(r-2)\pi ib_k}
\frac{\sin_\calG\pi(A-b_k-w)}{\sin_\calG\pi(w-A)}
\left(\prod_{\substack{1\leq i\leq r\\i\neq k}}
\frac{\sin_\calG\pi b_i}{\sin_\calG\pi(b_k-b_i)}\right)
\phi_{j,k}.
\end{align*}
To apply Theorem~\ref{thm:general_eisen_reduction}~(i), write
\[
f_j:=\F{r}{r-1}{1+a_1-b_j,\dots,1+a_r-b_j}
{1+b_1-b_j,\dots,1+b_{j-1}-b_j,1+b_{j+1}-b_j,\dots,1+b_r-b_j}{1}.
\]
We then obtain
\begin{align*}
&\GH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{1,e^{2\pi iw}}\\
&=\left(\prod_{i=1}^r
\frac{\Gamma_\calG(b_i)\Gamma_\calG(1-a_i)}{(q;q)_\infty^2}\right)
\sum_{j=1}^{r-1}\left(\prod_{i=1}^r\frac{1}{\Gamma(1+b_i-b_j)\Gamma(b_j-a_i)}\right)
\left(\prod_{\substack{1\leq l\leq r-1\\l\neq j}}\frac{-e^{-\pi ib_l}}{2i\sin\pi(b_j-b_l)}\right)f_jc_j\\
&=\left(\prod_{i=1}^r
\frac{\Gamma_\calG(b_i)\Gamma_\calG(1-a_i)}{(q;q)_\infty^2}\right)
\sum_{k=1}^r\frac{\sin_\calG\pi(A-b_k-w)}{\sin_\calG\pi(w-A)}\left(\prod_{\substack{1\leq i\leq r\\i\neq k}}\frac{\sin_\calG\pi b_i}{\sin_\calG\pi(b_k-b_i)}\right)\\*
&\qquad\cdot\sum_{j=1}^{r-1}\left(\prod_{i=1}^r\frac{1}{\Gamma(1+b_i-b_j)\Gamma(b_j-a_i)}\right)\left(\prod_{\substack{1\leq l\leq r-1\\l\neq j}}\frac{e^{\pi i(b_k-b_l)}}{2i\sin\pi(b_j-b_l)}\right)f_j\phi_{j,k}.
\end{align*}
We now apply Theorem~\ref{thm:general_eisen_reduction}~(i) with the substitutions $a_i\mapsto 1+a_i-b_k$ and $b_i\mapsto 1+b_i-b_k$. Setting
\[
g_k:=\GF{r}{r-1}{1+a_1-b_k,\dots,1+a_r-b_k}
{1+b_1-b_k,\dots,1+b_{k-1}-b_k,1+b_{k+1}-b_k,\dots,1+b_r-b_k}
{1,e^{2\pi iw}},
\]
we obtain
\begin{align*}
&\sum_{j=1}^{r-1}
\left(\prod_{i=1}^r
\frac{1}{\Gamma(1+b_i-b_j)\Gamma(b_j-a_i)}\right)
\left(\prod_{\substack{1\leq l\leq r-1\\l\neq j}}
\frac{e^{\pi i(b_k-b_l)}}{2i\sin\pi(b_j-b_l)}\right)f_j\phi_{j,k}\\
&=\left(\prod_{i=1}^r
\frac{(q;q)_\infty^2}{\Gamma_\calG(1+b_i-b_k)\Gamma_\calG(b_k-a_i)}\right)g_k.
\end{align*}
Substitution gives
\begin{align*}
&\GH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{1,e^{2\pi iw}}\\
&=\sum_{k=1}^r
\frac{\sin_\calG\pi(A-b_k-w)}{\sin_\calG\pi(w-A)}
\left(\prod_{i=1}^r
\frac{\Gamma_\calG(b_i)\Gamma_\calG(1-a_i)}
{\Gamma_\calG(1+b_i-b_k)\Gamma_\calG(b_k-a_i)}
\right)
\left(\prod_{\substack{1\leq i\leq r\\i\neq k}}
\frac{\sin_\calG\pi b_i}{\sin_\calG\pi(b_k-b_i)}\right)g_k,
\end{align*}
as desired.
\end{proof}

Setting $w=A-b_r$ in the preceding theorem gives the following corollary. In the corollary we omit the last lower parameter when forming the difference of the parameter sums.
\begin{Cor}\label{cor:eisen_slater_general}
Let $r$ be an integer greater than or equal to $2$. Set $q=e^{2\pi i\tau}$ and
\[
A:=b_1+\cdots+b_{r-1}-a_1-\cdots-a_r.
\]
If $\Re(A+b_r)>1, |e^{2\pi ib_r}q|<1, |e^{2\pi iA}q|<1$, then
\begin{align*}
&\GH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{1,e^{2\pi iA}}\\
&=\sum_{j=1}^{r-1}
\left(\prod_{i=1}^r
\frac{\Gamma_\calG(b_i)\Gamma_\calG(1-a_i)}
{\Gamma_\calG(1+b_i-b_j)\Gamma_\calG(b_j-a_i)}
\right)
\prod_{\substack{1\leq i\leq r-1\\i\neq j}}
\frac{\sin_\calG\pi b_i}{\sin_\calG\pi(b_j-b_i)}\\*
&\qquad\cdot
\GF{r}{r-1}{1+a_1-b_j,\dots,1+a_r-b_j}
{1+b_1-b_j,\dots,1+b_{j-1}-b_j,1+b_{j+1}-b_j,\dots,1+b_r-b_j}
{1,e^{2\pi iA}}.
\end{align*}
\end{Cor}

The following lemma describes the limiting behavior of Eisenstein hypergeometric series.
\begin{Lem}\label{lem:eisen_hyp_limit}
Let $r\geq 2,s\geq 0$ be integers, let $t_1,\dots,t_s$ be positive real numbers, and put
\[
A:=\sum_{i=1}^r(b_i-a_i),\quad B:=\sum_{j=1}^s(d_j-c_j).
\]
Then the following assertions hold.
\begin{enumerate}[(i)]
\item If $\Re(A),\Re(A+B)>1,|zq|<1$, then
\begin{align*}
\lim_{N\to\infty}\GHp{r+s}{a_1,\dots,a_r,c_1+t_1N\tau,\dots,c_s+t_sN\tau}{b_1,\dots,b_r,d_1+t_1N\tau,\dots,d_s+t_sN\tau}{1,z}
&=\GHp{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{1,z}.
\end{align*}
\item If $\Re(A),\Re(A+B+d-c)>1,|zq|,|ze^{2\pi i(c-d)}|<1$, then
\begin{align*}
&\lim_{N\to\infty}\GHp{r+s+1}{a_1,\dots,a_r,c_1+t_1N\tau,\dots,c_s+t_sN\tau,c-N\tau}{b_1,\dots,b_r,d_1+t_1N\tau,\dots,d_s+t_sN\tau,d-N\tau}{1,z}\\
&=\GHp{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{1,ze^{2\pi i(c-d)}}.
\end{align*}
\item If $\Re(A+B)>1,|zq|<1$, then as $N\to\infty$ we have
\begin{align*}
\GHp{r+s}{a_1,\dots,a_r,c_1+t_1N\tau,\dots,c_s+t_sN\tau}{b_1,\dots,b_r,d_1+t_1N\tau,\dots,d_s+t_sN\tau}{1,z}
&=\begin{cases}
O(1)&(\Re(A)>1),\\
O(\ln N)&(\Re(A)=1),\\
O(N^{1-\Re(A)})&(\Re(A)<1).
\end{cases}
\end{align*}
\end{enumerate}
In these limits, $N$ runs through the positive integers. We assume that the parameters are in general position, but we also allow $b_r=1$ and, in (ii), $c=0$. The convergence in (i) and (ii) is locally uniform in the regions specified above. Likewise, in (iii), for every $\varepsilon>0$, the bound $O(N^{\max\{0,1-\Re(A)\}+\varepsilon})$ holds locally uniformly in the indicated region.
\end{Lem}

\begin{proof}
Put $R=r+s,C=B$ in (i) and (iii), and $R=r+s+1,C=B+d-c$ in (ii). In each case, denote the upper and lower parameters of the hypergeometric series on the left-hand side by $a_{1,N},\dots,a_{R,N}$ and $b_{1,N},\dots,b_{R,N}$, respectively. For a fixed nonnegative integer $m$, we estimate the sum over $n$. As in Koornwinder~\cite[Lemma~3.1, Eq.~(5.4)]{koornwinder}, we use Stirling's formula and the reflection formula for the gamma function to obtain
\begin{align*}
\left|\prod_{j=1}^r\frac{(a_j)_{m\tau+n}}{(b_j)_{m\tau+n}}\right|&\ll(1+|n|)^{-\Re(A)},\\
\left|\prod_{j=r+1}^R\frac{(a_{j,N})_{m\tau+n}}{(b_{j,N})_{m\tau+n}}\right|&\ll\left(1+\frac{|n|}{N}\right)^{-\Re(C)}.
\end{align*}
Since $\Re(A+C)>1$, it follows that
\begin{align*}
\sum_{n\in\ZZ}\left|\frac{(a_{1,N},\dots,a_{R,N})_{m\tau+n}}{(b_{1,N},\dots,b_{R,N})_{m\tau+n}}\right|
&\ll\sum_{n\in\ZZ}(1+|n|)^{-\Re(A)}\left(1+\frac{|n|}{N}\right)^{-\Re(C)}\\
&\ll\sum_{n=1}^N n^{-\Re(A)}+N^{\Re(C)}\sum_{n>N}n^{-\Re(A+C)}\\
&\ll\sum_{n=1}^N n^{-\Re(A)}.
\end{align*}
When $m=0$, we consider only the sum over $n\geq0$. Moreover, if $\Re(A)>1$, then
\[
\left|\frac{(a_{1,N},\dots,a_{R,N})_{m\tau+n}}{(b_{1,N},\dots,b_{R,N})_{m\tau+n}}\right|\ll(1+|n|)^{-\min\{\Re(A),\Re(A+C)\}}.
\]
Thus, under this additional hypothesis, Lemma~\ref{lem:shifted_fac_limit}~(ii) and the dominated convergence theorem allow us to take the limit term by term in the sum over $n$ for each fixed $m$.

We next derive a bound uniform in $m$. By the proof of Theorem~\ref{thm:general_eisen_reduction}~(i), there exists a polynomial $P_N(X)$ of degree at most $R-1$ satisfying $P_N(0)=0$ such that, for every positive integer $m$,
\begin{align*}
\sum_{n\in\ZZ}\frac{[a_{1,N},\dots,a_{R,N}]_{m\tau+n}}{[b_{1,N},\dots,b_{R,N}]_{m\tau+n}}
&=P_N(q^m)\prod_{l=1}^R\frac{(e^{2\pi ia_{l,N}};q)_m}{(e^{2\pi ib_{l,N}}q;q)_m}.
\end{align*}
Suppose that $N\geq R$. Applying the preceding estimate for $m=1,\dots,R-1$, we obtain
\begin{align*}
|P_N(q^m)|&=\left|\prod_{l=1}^R\frac{1-e^{2\pi ia_{l,N}}q^m}{1-e^{2\pi ia_{l,N}}}\right|\left|\sum_{n\in\ZZ}\frac{(a_{1,N},\dots,a_{R,N})_{m\tau+n}}{(b_{1,N},\dots,b_{R,N})_{m\tau+n}}\right|\\
&\ll\sum_{n=1}^N n^{-\Re(A)}.
\end{align*}
Since $P_N(X)/X$ is a polynomial of degree at most $R-2$, the Lagrange interpolation formula gives, for every positive integer $m$,
\[
|P_N(q^m)|\ll |q|^m\sum_{n=1}^N n^{-\Re(A)},
\]
uniformly in $m,N$. To treat the case $c=0$ in (ii), consider the expression for $P_N(q^m)$ before taking absolute values. For $m=1,\dots,R-1$, this expression is holomorphic at $c=0$. By interpolation, so is each coefficient of $P_N(X)$. Thus it suffices to let $c\to0$ in the identity expressing the sum over the integers in terms of this polynomial.

On the other hand, by van de Bult--Rains~\cite[Lemmas~A.1 and A.3]{bult_rains}, we have
\begin{align*}
\left|\prod_{l=1}^r\frac{(e^{2\pi ia_l};q)_m}{(e^{2\pi ib_l}q;q)_m}\right|&\ll1,\\
\left|\prod_{l=1}^s\frac{(e^{2\pi ic_l}q^{t_lN};q)_m}{(e^{2\pi id_l}q^{1+t_lN};q)_m}\right|&\ll1,\\
\left|\frac{(e^{2\pi ic}q^{-N};q)_m}{(e^{2\pi id}q^{1-N};q)_m}\right|&\ll\left|\frac{e^{2\pi i(c-d)}}q\right|^{\min\{m,N\}},
\end{align*}
uniformly in $m,N$. When $c=0$, we have
\[
\frac{(q^{-N};q)_m}{(e^{2\pi id}q^{1-N};q)_m}
=\begin{cases}
\displaystyle(e^{-2\pi id}q^{-1})^m\frac{(q^{N-m+1};q)_m}{(e^{-2\pi id}q^{N-m};q)_m}&(m\leq N),\\
0&(m>N),
\end{cases}
\]
which gives the same bound. Combining these estimates, we obtain, for every positive integer $m$,
\begin{align*}
\left|z^m\sum_{n\in\ZZ}\frac{[a_{1,N},\dots,a_{R,N}]_{m\tau+n}}{[b_{1,N},\dots,b_{R,N}]_{m\tau+n}}\right|
&=\left|z^mP_N(q^m)\prod_{l=1}^R\frac{(e^{2\pi ia_{l,N}};q)_m}{(e^{2\pi ib_{l,N}}q;q)_m}\right|\\
&\ll\left(\sum_{n=1}^N n^{-\Re(A)}\right)
\begin{cases}
|zq|^m&\text{(i), (iii)},\\
\max\{|zq|,|ze^{2\pi i(c-d)}|\}^m&\text{(ii)}
\end{cases}.
\end{align*}
In (i) and (ii), we have $\Re(A)>1$, so another application of the dominated convergence theorem, this time to the sum over $m$, gives the desired limits. In (iii), we obtain
\begin{align*}
\left|\GHp{R}{a_{1,N},\dots,a_{R,N}}{b_{1,N},\dots,b_{R,N}}{1,z}\right|
&\ll\sum_{m=0}^\infty|zq|^m\sum_{n=1}^N n^{-\Re(A)}\\
&\ll\sum_{n=1}^N n^{-\Re(A)}\\
&\ll\begin{cases}
1&(\Re(A)>1),\\
\ln N&(\Re(A)=1),\\
N^{1-\Re(A)}&(\Re(A)<1),
\end{cases}
\end{align*}
which proves the assertion. In (i) and (ii), the above estimates and convergence are locally uniform in the parameters. For every fixed $\varepsilon>0$, the bound
\[
\sum_{n=1}^N n^{-\Re(A)}\ll N^{\max\{0,1-\Re(A)\}+\varepsilon}
\]
holds locally uniformly, proving the last assertion.
\end{proof}

\subsection{Very-well-poised bilateral Eisenstein hypergeometric series}\label{subsec:eisen_vwp_bihyp}

We recall Slater's transformation formulas.

\begin{Lem}[Slater~\cite{sl2}, Gasper--Rahman~{\cite[Eq.~(5.5.2)]{gr_basic}}]\label{lem:vwp_slater}
Let $r$ be an integer greater than or equal to $2$. Then the following identities hold.
\begin{enumerate}[(i)]
\item Put $A:=a_1+\cdots+a_{2r}$. If $\Re(A)>r+1$, then
\begin{align*}
&\BH{2r+1}{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_{2r}}{\alpha,\alpha+a_1,\dots,\alpha+a_{2r}}{1}\\
&=\sum_{j=1}^{r-1}\frac{\Gamma(3-2a_j)\Gamma(2a_j-1)}{\Gamma(1+2\alpha)\Gamma(1-2\alpha)}\left(\prod_{i=1}^{2r}\frac{\Gamma(a_i+\alpha)\Gamma(a_i-\alpha)}{\Gamma(1+a_i-a_j)\Gamma(a_i+a_j-1)}\right)\\*
&\qquad\cdot \prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(\alpha-a_i)\sin\pi(\alpha+a_i)}{\sin\pi(a_j-a_i)\sin\pi(a_j+a_i)}\\*
&\qquad\cdot\F{2r+1}{2r}{2-2a_j,2-a_j,2-a_1-a_j,\dots,2-a_{j-1}-a_j,2-a_{j+1}-a_j,\dots,2-a_{2r}-a_j}{1-a_j,1+a_1-a_j,\dots,1+a_{j-1}-a_j,1+a_{j+1}-a_j,\dots,1+a_{2r}-a_j}{1}.
\end{align*}
\item Put $A:=a_1+\cdots+a_{2r-1}$. If $\Re(A)>r+\frac 12$, then
\begingroup
\medmuskip=3mu
\begin{align*}
&\BH{2r}{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_{2r-1}}{\alpha,\alpha+a_1,\dots,\alpha+a_{2r-1}}{-1}\\
&=\sum_{j=1}^{r-1}\frac{\Gamma(3-2a_j)\Gamma(2a_j-1)}{\Gamma(1+2\alpha)\Gamma(1-2\alpha)}\left(\prod_{i=1}^{2r-1}\frac{\Gamma(a_i+\alpha)\Gamma(a_i-\alpha)}{\Gamma(1+a_i-a_j)\Gamma(a_i+a_j-1)}\right)\\*
&\qquad\cdot \prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(\alpha-a_i)\sin\pi(\alpha+a_i)}{\sin\pi(a_j-a_i)\sin\pi(a_j+a_i)}\\*
&\qquad\cdot\F{2r}{2r-1}{2-2a_j,2-a_j,2-a_1-a_j,\dots,2-a_{j-1}-a_j,2-a_{j+1}-a_j,\dots,2-a_{2r-1}-a_j}{1-a_j,1+a_1-a_j,\dots,1+a_{j-1}-a_j,1+a_{j+1}-a_j,\dots,1+a_{2r-1}-a_j}{-1}.
\end{align*}
\endgroup
\item If $0<|q|<1, |a_1\cdots a_{2r}|<|q|^{r+1}$, then
\begingroup
\thinmuskip=2mu
\begin{align*}
&\BQ{2r+2}{\alpha q,-\alpha q,\alpha q/a_1,\dots,\alpha q/a_{2r}}{\alpha,-\alpha,\alpha a_1,\dots,\alpha a_{2r}}{q,\frac{a_1\cdots a_{2r}}{q^{r+1}}}\\
&=\sum_{j=1}^{r-1}\frac{(\alpha^2q,q/\alpha^2;q)_{\infty}}{(q^3/a_j^2,a_j^2/q;q)_{\infty}}\left(\prod_{i=1}^{2r}\frac{(a_iq/a_j,a_ia_j/q;q)_{\infty}}{(\alpha a_i,a_i/\alpha;q)_{\infty}}\right)\\*
&\qquad\cdot \prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\theta(\alpha a_i,a_i/\alpha;q)}{\theta(a_iq/a_j,a_ia_j/q;q)}\\*
&\quad\cdot\Q{2r+2}{2r+1}{q^2/a_j^2,q^2/a_j,-q^2/a_j,q^2/a_1a_j,\dots,q^2/a_{j-1}a_j,q^2/a_{j+1}a_j,\dots,q^2/a_{2r}a_j}{q/a_j,-q/a_j,a_1q/a_j,\dots,a_{j-1}q/a_j,a_{j+1}q/a_j,\dots,a_{2r}q/a_j}{q,\frac{a_1\cdots a_{2r}}{q^{r+1}}}.
\end{align*}
\endgroup
\end{enumerate}
\end{Lem}

In the very-well-poised case, the following identities relate bilateral Eisenstein hypergeometric series to classical hypergeometric series and bilateral basic hypergeometric series with base $q$.
\begin{Thm}\label{thm:eisen_reduction}
Let $r$ be an integer greater than or equal to $2$ and put $q=e^{2\pi i\tau}$.
\begin{enumerate}[(i)]
\item Put $ A:=a_1+\cdots+a_{2r}$. If $\Re(A)>r+1,|e^{2\pi iA}q|<1$, then
\begin{align*}
&\GH{2r+1}{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_{2r}}{\alpha,\alpha+a_1,\dots,\alpha+a_{2r}}{1,e^{2\pi iA}}\\
&=\sum_{j=1}^{r-1}\frac{\Gamma(3-2a_j)\Gamma(2a_j-1)}{\Gamma(1+2\alpha)\Gamma(1-2\alpha)}\left(\prod_{i=1}^{2r}\frac{\Gamma(a_i+\alpha)\Gamma(a_i-\alpha)}{\Gamma(1+a_i-a_j)\Gamma(a_i+a_j-1)}\right)\\*
&\qquad\cdot \prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(\alpha-a_i)\sin\pi(\alpha+a_i)}{\sin\pi(a_j-a_i)\sin\pi(a_j+a_i)}\\*
&\qquad\cdot\F{2r+1}{2r}{2-2a_j,2-a_j,2-a_1-a_j,\dots,2-a_{j-1}-a_j,2-a_{j+1}-a_j,\dots,2-a_{2r}-a_j}{1-a_j,1+a_1-a_j,\dots,1+a_{j-1}-a_j,1+a_{j+1}-a_j,\dots,1+a_{2r}-a_j}{1}\\*
&\qquad\cdot\BQ{2r+2}{\begin{aligned}
&e^{2\pi i\alpha}q,-e^{2\pi i\alpha}q,e^{2\pi i(\alpha-a_1)}q^{1-\delta_{j,1}},\dots,\\
&\qquad e^{2\pi i(\alpha-a_{r-1})}q^{1-\delta_{j,r-1}},e^{2\pi i(\alpha-a_r)},\dots,e^{2\pi i(\alpha-a_{2r})}
\end{aligned}}{\begin{aligned}
&e^{2\pi i\alpha},-e^{2\pi i\alpha},e^{2\pi i(\alpha+a_1)}q^{\delta_{j,1}},\dots,\\
&\qquad e^{2\pi i(\alpha+a_{r-1})}q^{\delta_{j,r-1}},e^{2\pi i(\alpha+a_r)}q,\dots,e^{2\pi i(\alpha+a_{2r})}q
\end{aligned}}{q,e^{2\pi iA}q}.
\end{align*}
\item Put $ A:=a_1+\cdots+a_{2r-1}$. If $\Re(A)>r+\frac 12,|e^{2\pi iA}q^\frac 12|<1$, then
\begingroup
\medmuskip=3mu
\begin{align*}
&\GH{2r}{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_{2r-1}}{\alpha,\alpha+a_1,\dots,\alpha+a_{2r-1}}{-1,-e^{2\pi iA}}\\
&=\sum_{j=1}^{r-1}\frac{\Gamma(3-2a_j)\Gamma(2a_j-1)}{\Gamma(1+2\alpha)\Gamma(1-2\alpha)}\left(\prod_{i=1}^{2r-1}\frac{\Gamma(a_i+\alpha)\Gamma(a_i-\alpha)}{\Gamma(1+a_i-a_j)\Gamma(a_i+a_j-1)}\right)\\*
&\qquad\cdot \prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(\alpha-a_i)\sin\pi(\alpha+a_i)}{\sin\pi(a_j-a_i)\sin\pi(a_j+a_i)}\\*
&\qquad\cdot\F{2r}{2r-1}{2-2a_j,2-a_j,2-a_1-a_j,\dots,2-a_{j-1}-a_j,2-a_{j+1}-a_j,\dots,2-a_{2r-1}-a_j}{1-a_j,1+a_1-a_j,\dots,1+a_{j-1}-a_j,1+a_{j+1}-a_j,\dots,1+a_{2r-1}-a_j}{-1}\\*
&\qquad\cdot\BQ{2r+1}{\begin{aligned}
&e^{2\pi i\alpha}q,-e^{2\pi i\alpha}q,e^{2\pi i(\alpha-a_1)}q^{1-\delta_{j,1}},\dots,\\
&\qquad e^{2\pi i(\alpha-a_{r-1})}q^{1-\delta_{j,r-1}},e^{2\pi i(\alpha-a_r)},\dots,e^{2\pi i(\alpha-a_{2r-1})}
\end{aligned}}{\begin{aligned}
&e^{2\pi i\alpha},-e^{2\pi i\alpha},e^{2\pi i(\alpha+a_1)}q^{\delta_{j,1}},\dots,\\
&\qquad e^{2\pi i(\alpha+a_{r-1})}q^{\delta_{j,r-1}},e^{2\pi i(\alpha+a_r)}q,\dots,e^{2\pi i(\alpha+a_{2r-1})}q
\end{aligned}}{q,-e^{2\pi iA}q^\frac 12}.
\end{align*}
\endgroup
\end{enumerate}
\end{Thm}

\begin{proof}
We prove (i). By definition,
\begin{align*}
&\GH{2r+1}{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_{2r}}{\alpha,\alpha+a_1,\dots,\alpha+a_{2r}}{1,e^{2\pi iA}}\\
&=\sum_{m\in\ZZ}\sum_{n\in\ZZ}\frac{[1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_{2r}]_{m\tau+n}}{[\alpha,\alpha+a_1,\dots,\alpha+a_{2r}]_{m\tau+n}}e^{2\pi imA}\\
&=\sum_{m\in\ZZ}\frac{(e^{2\pi i(\alpha-a_1)}q,\dots,e^{2\pi i(\alpha-a_{2r})}q;q)_m}{(e^{2\pi i(\alpha+a_1)}q,\dots,e^{2\pi i(\alpha+a_{2r})}q;q)_m}e^{2\pi imA}\sum_{n\in\ZZ}\frac{(1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_{2r})_{m\tau+n}}{(\alpha,\alpha+a_1,\dots,\alpha+a_{2r})_{m\tau+n}}\\
&=\sum_{m\in\ZZ}\frac{(e^{2\pi i(\alpha-a_1)}q,\dots,e^{2\pi i(\alpha-a_{2r})}q;q)_m}{(e^{2\pi i(\alpha+a_1)}q,\dots,e^{2\pi i(\alpha+a_{2r})}q;q)_m}e^{2\pi imA}\frac{(1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_{2r})_{m\tau}}{(\alpha,\alpha+a_1,\dots,\alpha+a_{2r})_{m\tau}}\\*
&\qquad\cdot\BH{2r+1}{1+\alpha+m\tau,1+\alpha-a_1+m\tau,\dots,1+\alpha-a_{2r}+m\tau}{\alpha+m\tau,\alpha+a_1+m\tau,\dots,\alpha+a_{2r}+m\tau}{1}.
\end{align*}
By Lemma~\ref{lem:vwp_slater}~(i),
\begin{align*}
&\BH{2r+1}{1+\alpha+m\tau,1+\alpha-a_1+m\tau,\dots,1+\alpha-a_{2r}+m\tau}{\alpha+m\tau,\alpha+a_1+m\tau,\dots,\alpha+a_{2r}+m\tau}{1}\\
&=\sum_{j=1}^{r-1}\frac{\Gamma(3-2a_j)\Gamma(2a_j-1)}{\Gamma(1+2\alpha+2m\tau)\Gamma(1-2\alpha-2m\tau)}\left(\prod_{i=1}^{2r}\frac{\Gamma(a_i+\alpha+m\tau)\Gamma(a_i-\alpha-m\tau)}{\Gamma(1+a_i-a_j)\Gamma(a_i+a_j-1)}\right)\\*
&\qquad\cdot \prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(\alpha-a_i+m\tau)\sin\pi(\alpha+a_i+m\tau)}{\sin\pi(a_j-a_i)\sin\pi(a_j+a_i)}\\*
&\qquad\cdot\F{2r+1}{2r}{2-2a_j,2-a_j,2-a_1-a_j,\dots,2-a_{j-1}-a_j,2-a_{j+1}-a_j,\dots,2-a_{2r}-a_j}{1-a_j,1+a_1-a_j,\dots,1+a_{j-1}-a_j,1+a_{j+1}-a_j,\dots,1+a_{2r}-a_j}{1}.
\end{align*}
Substituting this expression, we obtain
\begingroup
\medmuskip=3.5mu
\begin{align*}
&\GH{2r+1}{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_{2r}}{\alpha,\alpha+a_1,\dots,\alpha+a_{2r}}{1,e^{2\pi iA}}\\*
&=\sum_{j=1}^{r-1}\frac{\Gamma(3-2a_j)\Gamma(2a_j-1)}{\Gamma(1+2\alpha)\Gamma(1-2\alpha)}\left(\prod_{i=1}^{2r}\frac{\Gamma(a_i+\alpha)\Gamma(a_i-\alpha)}{\Gamma(1+a_i-a_j)\Gamma(a_i+a_j-1)}\right)\\*
&\qquad\cdot \prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(\alpha-a_i)\sin\pi(\alpha+a_i)}{\sin\pi(a_j-a_i)\sin\pi(a_j+a_i)}\\*
&\qquad\cdot\F{2r+1}{2r}{2-2a_j,2-a_j,2-a_1-a_j,\dots,2-a_{j-1}-a_j,2-a_{j+1}-a_j,\dots,2-a_{2r}-a_j}{1-a_j,1+a_1-a_j,\dots,1+a_{j-1}-a_j,1+a_{j+1}-a_j,\dots,1+a_{2r}-a_j}{1}\sum_{m\in\ZZ}c_{j,m},
\end{align*}
\endgroup
where
\begin{align*}
c_{j,m}&:=\frac{(e^{2\pi i(\alpha-a_1)}q,\dots,e^{2\pi i(\alpha-a_{2r})}q;q)_m}{(e^{2\pi i(\alpha+a_1)}q,\dots,e^{2\pi i(\alpha+a_{2r})}q;q)_m}e^{2\pi imA}\frac{(1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_{2r})_{m\tau}}{(\alpha,\alpha+a_1,\dots,\alpha+a_{2r})_{m\tau}}\\*
&\qquad\cdot\frac{\Gamma(1+2\alpha)\Gamma(1-2\alpha)}{\Gamma(1+2\alpha+2m\tau)\Gamma(1-2\alpha-2m\tau)}\prod_{i=1}^{2r}\frac{\Gamma(a_i+\alpha+m\tau)\Gamma(a_i-\alpha-m\tau)}{\Gamma(a_i+\alpha)\Gamma(a_i-\alpha)}\\*
&\qquad\cdot\prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(\alpha-a_i+m\tau)\sin\pi(\alpha+a_i+m\tau)}{\sin\pi(\alpha-a_i)\sin\pi(\alpha+a_i)}.
\end{align*}
Simplifying by the reflection formula for the gamma function, we obtain
\begingroup
\thinmuskip=2.5mu
\begin{align*}
&c_{j,m}=\frac{(e^{2\pi i(\alpha-a_1)}q,\dots,e^{2\pi i(\alpha-a_{2r})}q;q)_m}{(e^{2\pi i(\alpha+a_1)}q,\dots,e^{2\pi i(\alpha+a_{2r})}q;q)_m}e^{2\pi imA}\frac{\sin 2\pi(\alpha+m\tau)}{\sin 2\pi\alpha}\prod_{i=1}^{2r}\frac{\sin\pi(\alpha-a_i)}{\sin\pi(\alpha-a_i+m\tau)}\\*
&\qquad\cdot\prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(\alpha-a_i+m\tau)\sin\pi(\alpha+a_i+m\tau)}{\sin\pi(\alpha-a_i)\sin\pi(\alpha+a_i)}\\
&=\frac{(e^{2\pi i(\alpha-a_1)}q,\dots,e^{2\pi i(\alpha-a_{2r})}q;q)_m}{(e^{2\pi i(\alpha+a_1)}q,\dots,e^{2\pi i(\alpha+a_{2r})}q;q)_m}e^{2\pi imA}q^{-m}\frac{1-e^{4\pi i\alpha}q^{2m}}{1-e^{4\pi i\alpha}}\prod_{i=1}^{2r}q^{\frac m2}\frac{1-e^{2\pi i(\alpha-a_i)}}{1-e^{2\pi i(\alpha-a_i)}q^m}\\*
&\qquad\cdot\prod_{\substack{1\leq i\leq r-1\\i\neq j}}q^{-m}\frac{(1-e^{2\pi i(\alpha-a_i)}q^m)(1-e^{2\pi i(\alpha+a_i)}q^m)}{(1-e^{2\pi i(\alpha-a_i)})(1-e^{2\pi i(\alpha+a_i)})}\\
&=\frac{(e^{2\pi i\alpha}q,-e^{2\pi i\alpha}q,e^{2\pi i(\alpha-a_1)}q^{1-\delta_{j,1}},\dots,e^{2\pi i(\alpha-a_{r-1})}q^{1-\delta_{j,r-1}},e^{2\pi i(\alpha-a_r)},\dots,e^{2\pi i(\alpha-a_{2r})};q)_m}{(e^{2\pi i\alpha},-e^{2\pi i\alpha},e^{2\pi i(\alpha+a_1)}q^{\delta_{j,1}},\dots,e^{2\pi i(\alpha+a_{r-1})}q^{\delta_{j,r-1}},e^{2\pi i(\alpha+a_r)}q,\dots,e^{2\pi i(\alpha+a_{2r})}q;q)_m}(e^{2\pi iA}q)^m.
\end{align*}
\endgroup
Substitution gives the desired identity. Part (ii) follows as in (i) by Lemma~\ref{lem:vwp_slater}~(ii).
\end{proof}

The following theorem is an Eisenstein analogue of Slater's transformation.
\begin{Thm}\label{thm:eisen_slater}
Let $r$ be an integer greater than or equal to $2$ and put $A:=a_1+\cdots+a_{2r}$. If $\Re(A)>r+1, |e^{2\pi iA}q|<1$, then
\begin{align*}
&\GH{2r+1}{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_{2r}}{\alpha,\alpha+a_1,\dots,\alpha+a_{2r}}{1,e^{2\pi iA}}\\
&=\sum_{j=1}^{r-1}\frac{\Gamma_\calG(3-2a_j)\Gamma_\calG(2a_j-1)}{\Gamma_\calG(1+2\alpha)\Gamma_\calG(1-2\alpha)}\left(\prod_{i=1}^{2r}\frac{\Gamma_\calG(a_i+\alpha)\Gamma_\calG(a_i-\alpha)}{\Gamma_\calG(1+a_i-a_j)\Gamma_\calG(a_i+a_j-1)}\right)\\*
&\qquad\cdot \prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin_\calG\pi(\alpha-a_i)\sin_\calG\pi(\alpha+a_i)}{\sin_\calG\pi(a_j-a_i)\sin_\calG\pi(a_j+a_i)}\\*
&\qquad\cdot\GF{2r+1}{2r}{2-2a_j,2-a_j,2-a_1-a_j,\dots,2-a_{j-1}-a_j,2-a_{j+1}-a_j,\dots,2-a_{2r}-a_j}{1-a_j,1+a_1-a_j,\dots,1+a_{j-1}-a_j,1+a_{j+1}-a_j,\dots,1+a_{2r}-a_j}{1,e^{2\pi iA}}.
\end{align*}
\end{Thm}

\begin{proof}
Consider the series in Theorem~\ref{thm:eisen_reduction}~(i) given by
\begin{align*}
c_j&:=\BQ{2r+2}{\begin{aligned}
&e^{2\pi i\alpha}q,-e^{2\pi i\alpha}q,e^{2\pi i(\alpha-a_1)}q^{1-\delta_{j,1}},\dots,\\
&\qquad e^{2\pi i(\alpha-a_{r-1})}q^{1-\delta_{j,r-1}},e^{2\pi i(\alpha-a_r)},\dots,e^{2\pi i(\alpha-a_{2r})}
\end{aligned}}{\begin{aligned}
&e^{2\pi i\alpha},-e^{2\pi i\alpha},e^{2\pi i(\alpha+a_1)}q^{\delta_{j,1}},\dots,\\
&\qquad e^{2\pi i(\alpha+a_{r-1})}q^{\delta_{j,r-1}},e^{2\pi i(\alpha+a_r)}q,\dots,e^{2\pi i(\alpha+a_{2r})}q
\end{aligned}}{q,e^{2\pi iA}q}.
\end{align*}
We apply Lemma~\ref{lem:vwp_slater}~(iii) to this series, making the substitution $\alpha\mapsto e^{2\pi i\alpha}$ in the lemma and taking $a_1,\dots,a_{r-1}$ to be
\[
e^{2\pi ia_{r+2}}q,\dots,e^{2\pi ia_{2r}}q.
\]
Writing
\begingroup
\thinmuskip=2mu
\[
\phi_{j,k}:=\Q{2r+2}{2r+1}{e^{-4\pi ia_k},e^{-2\pi ia_k}q,-e^{-2\pi ia_k}q,(e^{-2\pi i(a_l+a_k)}q^{1-\delta_{j,l}})_{l=1}^{r-1},(e^{-2\pi i(a_l+a_k)})_{\substack{r\leq l\leq 2r\\l\neq k}}}{e^{-2\pi ia_k},-e^{-2\pi ia_k},(e^{2\pi i(a_l-a_k)}q^{\delta_{j,l}})_{l=1}^{r-1},(e^{2\pi i(a_l-a_k)}q)_{\substack{r\leq l\leq 2r\\l\neq k}}}{q,e^{2\pi iA}q},
\]
\endgroup
we obtain
\begin{align*}
c_j&=\sum_{k=r+2}^{2r}\frac{(e^{4\pi i\alpha}q,e^{-4\pi i\alpha}q;q)_{\infty}}{(e^{-4\pi i a_k}q,e^{4\pi ia_k}q;q)_{\infty}}\left(\prod_{l=1}^{r-1}\frac{(e^{2\pi i(a_l-a_k)}q^{\delta_{j,l}},e^{2\pi i(a_l+a_k)}q^{\delta_{j,l}};q)_{\infty}}{(e^{2\pi i(a_l+\alpha)}q^{\delta_{j,l}},e^{2\pi i(a_l-\alpha)}q^{\delta_{j,l}};q)_{\infty}}\right)\\*
&\qquad\cdot \prod_{l=r}^{2r}\frac{(e^{2\pi i(a_l-a_k)}q,e^{2\pi i(a_l+a_k)}q;q)_{\infty}}{(e^{2\pi i(a_l+\alpha)}q,e^{2\pi i(a_l-\alpha)}q;q)_{\infty}}\\*
&\qquad\cdot\left(\prod_{\substack{r+2\leq l\leq 2r\\l\neq k}}\frac{\theta(e^{2\pi i(a_l+\alpha)}q,e^{2\pi i(a_l-\alpha)}q;q)}{\theta(e^{2\pi i(a_l-a_k)}q,e^{2\pi i(a_l+a_k)}q;q)}\right)\phi_{j,k}.
\end{align*}
Combining the first two products in each summand, we obtain
\begin{align*}
&\left(\prod_{l=1}^{r-1}\frac{(e^{2\pi i(a_l-a_k)}q^{\delta_{j,l}},e^{2\pi i(a_l+a_k)}q^{\delta_{j,l}};q)_{\infty}}{(e^{2\pi i(a_l+\alpha)}q^{\delta_{j,l}},e^{2\pi i(a_l-\alpha)}q^{\delta_{j,l}};q)_{\infty}}\right)\prod_{l=r}^{2r}\frac{(e^{2\pi i(a_l-a_k)}q,e^{2\pi i(a_l+a_k)}q;q)_{\infty}}{(e^{2\pi i(a_l+\alpha)}q,e^{2\pi i(a_l-\alpha)}q;q)_{\infty}}\\
&=\left(\prod_{l=1}^{2r}\frac{(e^{2\pi i(a_l-a_k)}q,e^{2\pi i(a_l+a_k)}q;q)_{\infty}}{(e^{2\pi i(a_l+\alpha)}q,e^{2\pi i(a_l-\alpha)}q;q)_{\infty}}\right)\prod_{\substack{1\leq l\leq r-1\\l\neq j}}\frac{(1-e^{2\pi i(a_l-a_k)})(1-e^{2\pi i(a_l+a_k)})}{(1-e^{2\pi i(a_l+\alpha)})(1-e^{2\pi i(a_l-\alpha)})}\\
&=\left(\prod_{l=1}^{2r}\frac{(e^{2\pi i(a_l-a_k)}q,e^{2\pi i(a_l+a_k)}q;q)_{\infty}}{(e^{2\pi i(a_l+\alpha)}q,e^{2\pi i(a_l-\alpha)}q;q)_{\infty}}\right)\prod_{\substack{1\leq l\leq r-1\\l\neq j}}\frac{\sin\pi(a_k-a_l)\sin\pi(a_k+a_l)}{\sin\pi(\alpha-a_l)\sin\pi(\alpha+a_l)}.
\end{align*}
To apply Theorem~\ref{thm:eisen_reduction}~(i), write
\[
f_j:=\F{2r+1}{2r}{2-2a_j,2-a_j,2-a_1-a_j,\dots,2-a_{j-1}-a_j,2-a_{j+1}-a_j,\dots,2-a_{2r}-a_j}{1-a_j,1+a_1-a_j,\dots,1+a_{j-1}-a_j,1+a_{j+1}-a_j,\dots,1+a_{2r}-a_j}{1}.
\]
We then obtain
\begin{align*}
&\GH{2r+1}{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_{2r}}{\alpha,\alpha+a_1,\dots,\alpha+a_{2r}}{1,e^{2\pi iA}}\\
&=\sum_{j=1}^{r-1}\frac{\Gamma(3-2a_j)\Gamma(2a_j-1)}{\Gamma(1+2\alpha)\Gamma(1-2\alpha)}\left(\prod_{i=1}^{2r}\frac{\Gamma(a_i+\alpha)\Gamma(a_i-\alpha)}{\Gamma(1+a_i-a_j)\Gamma(a_i+a_j-1)}\right)\\*
&\qquad\cdot \left(\prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(\alpha-a_i)\sin\pi(\alpha+a_i)}{\sin\pi(a_j-a_i)\sin\pi(a_j+a_i)}\right)f_jc_j\\
&=\sum_{j=1}^{r-1}\frac{\Gamma(3-2a_j)\Gamma(2a_j-1)}{\Gamma(1+2\alpha)\Gamma(1-2\alpha)}\left(\prod_{i=1}^{2r}\frac{\Gamma(a_i+\alpha)\Gamma(a_i-\alpha)}{\Gamma(1+a_i-a_j)\Gamma(a_i+a_j-1)}\right)f_j\\*
&\qquad\cdot \sum_{k=r+2}^{2r}\frac{(e^{4\pi i\alpha}q,e^{-4\pi i\alpha}q;q)_{\infty}}{(e^{-4\pi i a_k}q,e^{4\pi ia_k}q;q)_{\infty}}\left(\prod_{l=1}^{2r}\frac{(e^{2\pi i(a_l-a_k)}q,e^{2\pi i(a_l+a_k)}q;q)_{\infty}}{(e^{2\pi i(a_l+\alpha)}q,e^{2\pi i(a_l-\alpha)}q;q)_{\infty}}\right)\\*
&\qquad\cdot \left(\prod_{\substack{r+2\leq l\leq 2r\\l\neq k}}\frac{\theta(e^{2\pi i(a_l+\alpha)}q,e^{2\pi i(a_l-\alpha)}q;q)}{\theta(e^{2\pi i(a_l-a_k)}q,e^{2\pi i(a_l+a_k)}q;q)}\right)\\*
&\qquad\cdot \left(\prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(a_k-a_i)\sin\pi(a_k+a_i)}{\sin\pi(a_j-a_i)\sin\pi(a_j+a_i)}\right)\phi_{j,k}\\
&=\sum_{k=r+2}^{2r}\frac{(e^{4\pi i\alpha}q,e^{-4\pi i\alpha}q;q)_{\infty}}{(e^{-4\pi i a_k}q,e^{4\pi ia_k}q;q)_{\infty}}\left(\prod_{l=1}^{2r}\frac{(e^{2\pi i(a_l-a_k)}q,e^{2\pi i(a_l+a_k)}q;q)_{\infty}}{(e^{2\pi i(a_l+\alpha)}q,e^{2\pi i(a_l-\alpha)}q;q)_{\infty}}\right)\\*
&\qquad\cdot \left(\prod_{\substack{r+2\leq l\leq 2r\\l\neq k}}\frac{\theta(e^{2\pi i(a_l+\alpha)}q,e^{2\pi i(a_l-\alpha)}q;q)}{\theta(e^{2\pi i(a_l-a_k)}q,e^{2\pi i(a_l+a_k)}q;q)}\right)\\*
&\qquad\cdot \sum_{j=1}^{r-1}\frac{\Gamma(3-2a_j)\Gamma(2a_j-1)}{\Gamma(1+2\alpha)\Gamma(1-2\alpha)}\left(\prod_{i=1}^{2r}\frac{\Gamma(a_i+\alpha)\Gamma(a_i-\alpha)}{\Gamma(1+a_i-a_j)\Gamma(a_i+a_j-1)}\right)\\*
&\qquad\cdot \left(\prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(a_k-a_i)\sin\pi(a_k+a_i)}{\sin\pi(a_j-a_i)\sin\pi(a_j+a_i)}\right)f_j\phi_{j,k}.
\end{align*}
We now apply Theorem~\ref{thm:eisen_reduction}~(i) with $\alpha=1-a_k$. Setting
\begingroup
\medmuskip=3.8mu
\[
g_k:=\GF{2r+1}{2r}{2-2a_k,2-a_k,2-a_1-a_k,\dots,2-a_{k-1}-a_k,2-a_{k+1}-a_k,\dots,2-a_{2r}-a_k}{1-a_k,1+a_1-a_k,\dots,1+a_{k-1}-a_k,1+a_{k+1}-a_k,\dots,1+a_{2r}-a_k}{1,e^{2\pi iA}},
\]
\endgroup
we obtain
\begin{align*}
&\sum_{j=1}^{r-1}\frac{\Gamma(3-2a_j)\Gamma(2a_j-1)}{\Gamma(1+2\alpha)\Gamma(1-2\alpha)}\left(\prod_{i=1}^{2r}\frac{\Gamma(a_i+\alpha)\Gamma(a_i-\alpha)}{\Gamma(1+a_i-a_j)\Gamma(a_i+a_j-1)}\right)\\*
&\qquad\cdot \left(\prod_{\substack{1\leq i\leq r-1\\i\neq j}}\frac{\sin\pi(a_k-a_i)\sin\pi(a_k+a_i)}{\sin\pi(a_j-a_i)\sin\pi(a_j+a_i)}\right)f_j\phi_{j,k}\\
&=\frac{\Gamma(3-2a_k)\Gamma(2a_k-1)}{\Gamma(1+2\alpha)\Gamma(1-2\alpha)}\left(\prod_{i=1}^{2r}\frac{\Gamma(a_i+\alpha)\Gamma(a_i-\alpha)}{\Gamma(1+a_i-a_k)\Gamma(a_i+a_k-1)}\right)g_k.
\end{align*}
Substitution gives
\begin{align*}
&\GH{2r+1}{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_{2r}}{\alpha,\alpha+a_1,\dots,\alpha+a_{2r}}{1,e^{2\pi iA}}\\*
&=\sum_{k=r+2}^{2r}\frac{\Gamma(3-2a_k)\Gamma(2a_k-1)}{\Gamma(1+2\alpha)\Gamma(1-2\alpha)}\frac{(e^{4\pi i\alpha}q,e^{-4\pi i\alpha}q;q)_{\infty}}{(e^{-4\pi i a_k}q,e^{4\pi ia_k}q;q)_{\infty}}\\*
&\qquad\cdot \left(\prod_{l=1}^{2r}\frac{\Gamma(a_l+\alpha)\Gamma(a_l-\alpha)}{\Gamma(1+a_l-a_k)\Gamma(a_l+a_k-1)}\frac{(e^{2\pi i(a_l-a_k)}q,e^{2\pi i(a_l+a_k)}q;q)_{\infty}}{(e^{2\pi i(a_l+\alpha)}q,e^{2\pi i(a_l-\alpha)}q;q)_{\infty}}\right)\\*
&\qquad\cdot\left(\prod_{\substack{r+2\leq l\leq 2r\\l\neq k}}\frac{\theta(e^{2\pi i(a_l+\alpha)}q,e^{2\pi i(a_l-\alpha)}q;q)}{\theta(e^{2\pi i(a_l-a_k)}q,e^{2\pi i(a_l+a_k)}q;q)}\right)g_k\\
&=\sum_{k=r+2}^{2r}\frac{\Gamma_\calG(3-2a_k)\Gamma_\calG(2a_k-1)}{\Gamma_\calG(1+2\alpha)\Gamma_\calG(1-2\alpha)}\left(\prod_{l=1}^{2r}\frac{\Gamma_\calG(a_l+\alpha)\Gamma_\calG(a_l-\alpha)}{\Gamma_\calG(1+a_l-a_k)\Gamma_\calG(a_l+a_k-1)}\right)\\*
&\qquad\cdot \left(\prod_{\substack{r+2\leq l\leq 2r\\l\neq k}}\frac{\sin_\calG\pi(\alpha-a_l)\sin_\calG\pi(\alpha+a_l)}{\sin_\calG\pi(a_k-a_l)\sin_\calG\pi(a_k+a_l)}\right)g_k.
\end{align*}
Permuting $a_1,\dots,a_{2r}$ yields the desired identity.
\end{proof}

The following theorem is an Eisenstein analogue of Dougall's ${}_5H_5$ summation formula~\cite[Eq.~(6.1.2.5)]{sl1}.

\begin{Thm}\label{thm:dougall5h5}
If $\Re(1+2a-b-c-d-e)>0, |e^{2\pi i(2a-b-c-d-e)}q|<1$, then
\begin{align*}
&\GH5{1+\frac a2,b,c,d,e}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e}{1,e^{2\pi i(2a-b-c-d-e)}}\\
&=\frac{\Gamma_\calG(1-b)\Gamma_\calG(1-c)\Gamma_\calG(1-d)\Gamma_\calG(1-e)\Gamma_\calG(1+2a-b-c-d-e)}{\Gamma_\calG(1+a)\Gamma_\calG(1-a)\Gamma_\calG(1+a-b-c)\Gamma_\calG(1+a-b-d)\Gamma_\calG(1+a-b-e)}\\*
&\qquad\cdot\frac{\Gamma_\calG(1+a-b)\Gamma_\calG(1+a-c)\Gamma_\calG(1+a-d)\Gamma_\calG(1+a-e)}{\Gamma_\calG(1+a-c-d)\Gamma_\calG(1+a-c-e)\Gamma_\calG(1+a-d-e)}.
\end{align*}
\end{Thm}

\begin{proof}
Setting $r=2$ in Theorem~\ref{thm:eisen_slater} gives
\begin{align*}
&\GH5{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_4}{\alpha,\alpha+a_1,\dots,\alpha+a_4}{1,e^{2\pi i(a_1+\cdots+a_4)}}\\
&=\frac{\Gamma_\calG(3-2a_1)\Gamma_\calG(2a_1-1)}{\Gamma_\calG(1+2\alpha)\Gamma_\calG(1-2\alpha)}\prod_{i=1}^4\frac{\Gamma_\calG(a_i+\alpha)\Gamma_\calG(a_i-\alpha)}{\Gamma_\calG(1+a_i-a_1)\Gamma_\calG(a_i+a_1-1)}\\*
&\qquad\cdot\GF54{2-2a_1,2-a_1,2-a_1-a_2,2-a_1-a_3,2-a_1-a_4}{1-a_1,1+a_2-a_1,1+a_3-a_1,1+a_4-a_1}{1,e^{2\pi i(a_1+\cdots+a_4)}}.
\end{align*}
By Corollary~\ref{cor:eisen_dougall}~(ii),
\begin{align*}
&\GF54{2-2a_1,2-a_1,2-a_1-a_2,2-a_1-a_3,2-a_1-a_4}{1-a_1,1+a_2-a_1,1+a_3-a_1,1+a_4-a_1}{1,e^{2\pi i(a_1+\cdots+a_4)}}\\
&=\frac{\Gamma_\calG(1+a_2-a_1)\Gamma_\calG(1+a_3-a_1)\Gamma_\calG(1+a_4-a_1)\Gamma_\calG(a_1+a_2+a_3+a_4-3)}{\Gamma_\calG(3-2a_1)\Gamma_\calG(a_2+a_3-1)\Gamma_\calG(a_2+a_4-1)\Gamma_\calG(a_3+a_4-1)}.
\end{align*}
Substituting this expression and simplifying, we obtain
\begin{align*}
&\GH5{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_4}{\alpha,\alpha+a_1,\dots,\alpha+a_4}{1,e^{2\pi i(a_1+\cdots+a_4)}}\\
&=\frac{\Gamma_\calG(a_1+a_2+a_3+a_4-3)\prod_{i=1}^4\Gamma_\calG(a_i+\alpha)\Gamma_\calG(a_i-\alpha)}{\Gamma_\calG(1+2\alpha)\Gamma_\calG(1-2\alpha)\prod_{1\leq i<j\leq 4}\Gamma_\calG(a_i+a_j-1)}.
\end{align*}
Replacing $(\alpha,a_1,a_2,a_3,a_4)$ by
\[
\left(\frac a2,1+\frac a2-b,1+\frac a2-c,1+\frac a2-d,1+\frac a2-e\right)
\]
gives the desired identity.
\end{proof}

The following theorem is an Eisenstein analogue of the summation formula of Rahman--Suslov~\cite[Eq.~(3.19)]{rs}.
\begin{Thm}\label{thm:rahman-suslov}
If $a+b+c+d+e=f+4$, then
\begin{align*}
&\GH7{1+\alpha,1+\alpha-a,1+\alpha-b,1+\alpha-c,1+\alpha-d,1+\alpha-e,\alpha+f}{\alpha,\alpha+a,\alpha+b,\alpha+c,\alpha+d,\alpha+e,1+\alpha-f}1\\
&=\frac{\Gamma_\calG(\alpha+a)\Gamma_\calG(\alpha+b)\Gamma_\calG(\alpha+c)\Gamma_\calG(\alpha+d)\Gamma_\calG(\alpha+e)\Gamma_\calG(a-\alpha)\Gamma_\calG(b-\alpha)\Gamma_\calG(c-\alpha)\Gamma_\calG(d-\alpha)\Gamma_\calG(e-\alpha)}{\Gamma_\calG(1+2\alpha)\Gamma_\calG(1-2\alpha)\Gamma_\calG(\alpha+f)\Gamma_\calG(f-\alpha)\Gamma_\calG(a+b-1)\Gamma_\calG(a+c-1)\Gamma_\calG(a+d-1)\Gamma_\calG(a+e-1)}\\*
&\qquad\cdot\frac{\Gamma_\calG(1+f-a)\Gamma_\calG(1+f-b)\Gamma_\calG(1+f-c)\Gamma_\calG(1+f-d)\Gamma_\calG(1+f-e)}{\Gamma_\calG(b+c-1)\Gamma_\calG(b+d-1)\Gamma_\calG(b+e-1)\Gamma_\calG(c+d-1)\Gamma_\calG(c+e-1)\Gamma_\calG(d+e-1)}\\
&\qquad+\left(1-\frac{\sin_\calG\pi(\alpha+a)\sin_\calG\pi(\alpha+b)\sin_\calG\pi(\alpha+c)\sin_\calG\pi(\alpha+d)\sin_\calG\pi(\alpha+e)\sin_\calG\pi(f-\alpha)}{\sin_\calG\pi(a-\alpha)\sin_\calG\pi(b-\alpha)\sin_\calG\pi(c-\alpha)\sin_\calG\pi(d-\alpha)\sin_\calG\pi(e-\alpha)\sin_\calG\pi(\alpha+f)}\right)\\*
&\qquad\cdot\frac{\Gamma_\calG(\alpha+a)\Gamma_\calG(\alpha+b)\Gamma_\calG(\alpha+c)\Gamma_\calG(\alpha+d)\Gamma_\calG(\alpha+e)\Gamma_\calG(1+\alpha-f)}{2\alpha\Gamma_\calG(1+\alpha-a)\Gamma_\calG(1+\alpha-b)\Gamma_\calG(1+\alpha-c)\Gamma_\calG(1+\alpha-d)\Gamma_\calG(1+\alpha-e)\Gamma_\calG(\alpha+f)}\\*
&\qquad\cdot\frac{\Gamma_\calG(1+f-a)\Gamma_\calG(1+f-b)\Gamma_\calG(1+f-c)\Gamma_\calG(1+f-d)\Gamma_\calG(1+f-e)\Gamma_\calG(1+2f)}{\Gamma_\calG(a+f)\Gamma_\calG(b+f)\Gamma_\calG(c+f)\Gamma_\calG(d+f)\Gamma_\calG(e+f)}\\*
&\qquad\cdot\GF76{2f,f+1,1+f-a,1+f-b,1+f-c,1+f-d,1+f-e}{f,a+f,b+f,c+f,d+f,e+f}{1}.
\end{align*}
\end{Thm}

\begin{proof}
In Theorem~\ref{thm:eisen_slater}, set $r=3$ and assume that $a_1+\cdots+a_6=5$. We obtain
\begin{align*}
&\GH7{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_6}{\alpha,\alpha+a_1,\dots,\alpha+a_6}{1}\\
&=\frac{\Gamma_\calG(3-2a_1)\Gamma_\calG(2a_1-1)}{\Gamma_\calG(1+2\alpha)\Gamma_\calG(1-2\alpha)}\left(\prod_{i=1}^6\frac{\Gamma_\calG(a_i+\alpha)\Gamma_\calG(a_i-\alpha)}{\Gamma_\calG(1+a_i-a_1)\Gamma_\calG(a_i+a_1-1)}\right)\frac{\sin_\calG\pi(\alpha-a_2)\sin_\calG\pi(\alpha+a_2)}{\sin_\calG\pi(a_1-a_2)\sin_\calG\pi(a_1+a_2)}\\*
&\qquad\cdot \GF 76{2-2a_1,2-a_1,2-a_1-a_2,\dots,2-a_1-a_6}{1-a_1,1+a_2-a_1,\dots,1+a_6-a_1}{1}\\
&\qquad+\frac{\Gamma_\calG(3-2a_2)\Gamma_\calG(2a_2-1)}{\Gamma_\calG(1+2\alpha)\Gamma_\calG(1-2\alpha)}\left(\prod_{i=1}^6\frac{\Gamma_\calG(a_i+\alpha)\Gamma_\calG(a_i-\alpha)}{\Gamma_\calG(1+a_i-a_2)\Gamma_\calG(a_i+a_2-1)}\right)\frac{\sin_\calG\pi(\alpha-a_1)\sin_\calG\pi(\alpha+a_1)}{\sin_\calG\pi(a_2-a_1)\sin_\calG\pi(a_2+a_1)}\\*
&\qquad\cdot \GF 76{2-2a_2,2-a_2,2-a_2-a_1,2-a_2-a_3,\dots,2-a_2-a_6}{1-a_2,1+a_1-a_2,1+a_3-a_2,\dots,1+a_6-a_2}{1}.
\end{align*}
Applying Theorem~\ref{thm:eisen_dougall} to the second ${}_7F_6^\calG$ series gives
\begin{align*}
&\GF 76{2-2a_2,2-a_2,2-a_2-a_1,2-a_2-a_3,\dots,2-a_2-a_6}{1-a_2,1+a_1-a_2,1+a_3-a_2,\dots,1+a_6-a_2}{1}\\
&=\frac{\prod_{i=3}^6\Gamma_\calG(1+a_i-a_2)\Gamma_\calG(2-a_1-a_i)}{\Gamma_\calG(3-2a_2)\Gamma_\calG(a_2-a_1)\prod_{3\leq i< j\leq 6}\Gamma_\calG(a_i+a_j-1)}\\
&\qquad+\frac{\Gamma_\calG(1+a_1-a_2)\Gamma_\calG(3-2a_1)}{\Gamma_\calG(3-2a_2)\Gamma_\calG(1+a_2-a_1)}\prod_{i=3}^6\frac{\Gamma_\calG(1+a_i-a_2)\Gamma_\calG(2-a_1-a_i)}{\Gamma_\calG(2-a_2-a_i)\Gamma_\calG(1+a_i-a_1)}\\*
&\qquad\cdot\GF 76{2-2a_1,2-a_1,2-a_1-a_2,\dots,2-a_1-a_6}{1-a_1,1+a_2-a_1,\dots,1+a_6-a_1}{1}.
\end{align*}
Substituting this expression and simplifying by the reflection formula, we obtain
\begin{align*}
&\GH7{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_6}{\alpha,\alpha+a_1,\dots,\alpha+a_6}{1}\\
&=\frac{\sin_\calG\pi(a_1-\alpha)\sin_\calG\pi(a_1+\alpha)}{\pi^2}\frac{\left(\prod_{i=1}^6\Gamma_\calG(a_i+\alpha)\Gamma_\calG(a_i-\alpha)\right)\prod_{i=2}^6\Gamma_\calG(2-a_1-a_i)}{\Gamma_\calG(1+2\alpha)\Gamma_\calG(1-2\alpha)\prod_{2\leq i< j\leq 6}\Gamma_\calG(a_i+a_j-1)}\\
&\qquad+\frac{\Gamma_\calG(3-2a_1)\prod_{i=1}^6\Gamma_\calG(a_i+\alpha)\Gamma_\calG(a_i-\alpha)}{\pi^5\sin_\calG\pi(a_2-a_1)\Gamma_\calG(1+2\alpha)\Gamma_\calG(1-2\alpha)}\prod_{i=2}^6\frac{\Gamma_\calG(2-a_1-a_i)}{\Gamma_\calG(1+a_i-a_1)}\\*
&\qquad\cdot\Biggl(\sin_\calG\pi(\alpha-a_2)\sin_\calG\pi(\alpha+a_2)\prod_{i=3}^6\sin_\calG\pi(a_i+a_1)\\
&\qquad\qquad{}-\sin_\calG\pi(\alpha-a_1)\sin_\calG\pi(\alpha+a_1)\prod_{i=3}^6\sin_\calG\pi(a_i+a_2)\Biggr)\\*
&\qquad\cdot\GF 76{2-2a_1,2-a_1,2-a_1-a_2,\dots,2-a_1-a_6}{1-a_1,1+a_2-a_1,\dots,1+a_6-a_1}{1}.
\end{align*}
Here we use the identity
\[
\sin_\calG(\pi t)=ie^{-\pi it}\frac{\theta(e^{2\pi it};q)}{2(q;q)_{\infty}^2}.
\]
In the identity of van Diejen--Spiridonov~\cite[Lemma~A.2, Eq.~(A.2)]{ds}, set $n=3, p=q$ and substitute
\[
(t_0,\dots,t_7)=(e^{2\pi i\alpha},e^{-2\pi i\alpha},e^{2\pi ia_1},\dots,e^{2\pi ia_6}).
\]
Simplifying by means of the formula for the Eisenstein analogue of the sine function, we obtain
\begin{align*}
&\frac{\sin_\calG\pi(\alpha-a_2)\sin_\calG\pi(\alpha+a_2)\prod_{i=3}^6\sin_\calG\pi(a_i+a_1)-\sin_\calG\pi(\alpha-a_1)\sin_\calG\pi(\alpha+a_1)\prod_{i=3}^6\sin_\calG\pi(a_i+a_2)}{\sin_\calG\pi(a_2-a_1)}\\
&=\frac{\prod_{i=1}^6\sin_\calG\pi(a_i-\alpha)-\prod_{i=1}^6\sin_\calG\pi(a_i+\alpha)}{\sin_\calG2\pi\alpha}.
\end{align*}
Substitution now gives
\begin{align*}
&\GH7{1+\alpha,1+\alpha-a_1,\dots,1+\alpha-a_6}{\alpha,\alpha+a_1,\dots,\alpha+a_6}{1}\\
&=\frac{\sin_\calG\pi(a_1-\alpha)\sin_\calG\pi(a_1+\alpha)}{\pi^2}\frac{\left(\prod_{i=1}^6\Gamma_\calG(a_i+\alpha)\Gamma_\calG(a_i-\alpha)\right)\prod_{i=2}^6\Gamma_\calG(2-a_1-a_i)}{\Gamma_\calG(1+2\alpha)\Gamma_\calG(1-2\alpha)\prod_{2\leq i< j\leq 6}\Gamma_\calG(a_i+a_j-1)}\\
&\qquad+\frac{\Gamma_\calG(3-2a_1)\prod_{i=1}^6\Gamma_\calG(a_i+\alpha)\Gamma_\calG(a_i-\alpha)}{\pi^5\Gamma_\calG(1+2\alpha)\Gamma_\calG(1-2\alpha)}\left(\prod_{i=2}^6\frac{\Gamma_\calG(2-a_1-a_i)}{\Gamma_\calG(1+a_i-a_1)}\right)\\*
&\qquad\cdot \frac{\prod_{i=1}^6\sin_\calG\pi(a_i-\alpha)-\prod_{i=1}^6\sin_\calG\pi(a_i+\alpha)}{\sin_\calG2\pi\alpha}\\*
&\qquad\cdot\GF 76{2-2a_1,2-a_1,2-a_1-a_2,\dots,2-a_1-a_6}{1-a_1,1+a_2-a_1,\dots,1+a_6-a_1}{1}.
\end{align*}
Replacing $(a_1,\dots,a_6)$ by
\[
(1-f,a,b,c,d,e)
\]
and simplifying by the reflection formula, we obtain the desired identity.
\end{proof}

\Needspace{14\baselineskip}
\subsection{A Li-type theorem}\label{subsec:eisen_li}
We first prove the following lemma, an Eisenstein analogue of~\cite[Lemma~2.31]{ma3}.
\begin{Lem}\label{lem:eisen_contiguous}
If $1+3a=b+c+d+e+f+g$, then
\begin{align*}
&a\GHp 7{1+\frac a2,b,c,d,e,f,g}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g}{1}\\
&=\frac{(e+f+g-a)(a-e)(a-f)(a-g)}{(e+f-a)(e+g-a)(f+g-a)}\\
&\qquad-\frac{\Gamma_\calG(1+a-b)\Gamma_\calG(1+a-c)\Gamma_\calG(1+a-d)\Gamma_\calG(1+a-e)\Gamma_\calG(1+a-f)\Gamma_\calG(1+a-g)}{(e+f-a)(e+g-a)(f+g-a)\Gamma_\calG(b)\Gamma_\calG(c)\Gamma_\calG(d)\Gamma_\calG(e)\Gamma_\calG(f)\Gamma_\calG(g)}\\
&\qquad+\frac{efg(1+a-b-c)(1+a-b-d)(1+a-c-d)}{(e+f-a)(e+g-a)(f+g-a)(1+a-b)(1+a-c)(1+a-d)}\\*
&\qquad\cdot(a+1)\GHp 7{1+\frac{a+1}2,b,c,d,e+1,f+1,g+1}{\frac{a+1}2,2+a-b,2+a-c,2+a-d,1+a-e,1+a-f,1+a-g}{1}.
\end{align*}
\end{Lem}

\begin{proof}
Using $E_\omega$ from the proof of Lemma~\ref{lem:ellip_contiguous} and arguing as in that proof, we obtain
\begin{align*}
&a\GHp 7{1+\frac a2,b,c,d,e,f,g}{\frac a2,1+a-b,1+a-c,1+a-d,1+a-e,1+a-f,1+a-g}{1}\\
&\qquad-\frac{efg(1+a-b-c)(1+a-b-d)(1+a-c-d)}{(e+f-a)(e+g-a)(f+g-a)(1+a-b)(1+a-c)(1+a-d)}\\*
&\qquad\cdot(a+1)\GHp 7{1+\frac{a+1}2,b,c,d,e+1,f+1,g+1}{\frac{a+1}2,2+a-b,2+a-c,2+a-d,1+a-e,1+a-f,1+a-g}{1}\\
&=\sum_{0\preceq \omega\in\ZZ(\tau)}(E_{\omega}-E_{\omega+1})\\
&=E_0-E_{\infty\tau}.
\end{align*}
A direct calculation gives
\begin{align*}
E_0&=\frac{(e+f+g-a)(a-e)(a-f)(a-g)}{(e+f-a)(e+g-a)(f+g-a)}\\
E_{\infty\tau}&=\frac{\Gamma_\calG(1+a-b)\Gamma_\calG(1+a-c)\Gamma_\calG(1+a-d)\Gamma_\calG(1+a-e)\Gamma_\calG(1+a-f)\Gamma_\calG(1+a-g)}{(e+f-a)(e+g-a)(f+g-a)\Gamma_\calG(b)\Gamma_\calG(c)\Gamma_\calG(d)\Gamma_\calG(e)\Gamma_\calG(f)\Gamma_\calG(g)}.
\end{align*}
Substituting these expressions gives the desired identity.
\end{proof}

Using this lemma and Theorem~\ref{thm:rahman-suslov}, we obtain the following result by the same argument as in the proof of~\cite[Theorem~2.34]{ma3}.
\begin{Thm}\label{thm:t-li}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad\alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
Then in the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\gamma\delta\Phi_{\calG,0}^t(u,v,w|x,y)+\frac{\alpha\beta y(y+v-\alpha)(y+v-\beta)}{(y+v)(y-\gamma)(y-\delta)}\Phi_{\calG,0}^{1-t}(-u,v,-w|1-x,x+y)\\
&=\frac{\begin{aligned}
&\Gamma_\calG(x+\gamma)\Gamma_\calG(x+\delta)\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)\\*
&\qquad\cdot \Gamma_\calG(1+\gamma)\Gamma_\calG(1+\delta)\Gamma_\calG(1-x-\alpha)\Gamma_\calG(1-x-\beta)
\end{aligned}}{\begin{aligned}
&\Gamma_\calG(x)\Gamma_\calG(1-x)\Gamma_\calG(x+\gamma+\delta)\Gamma_\calG(1+\gamma-\alpha)\\*
&\qquad\cdot \Gamma_\calG(1+\delta-\alpha)\Gamma_\calG(1+\gamma-\beta)\Gamma_\calG(1+\delta-\beta)\Gamma_\calG(1-x-\alpha-\beta)
\end{aligned}}\\*
&\qquad\cdot\frac{\Gamma_\calG(x+y+\alpha)\Gamma_\calG(x+y+\beta)\Gamma_\calG(x+y+v)\Gamma_\calG(y-\gamma)\Gamma_\calG(y-\delta)\Gamma_\calG(y+v)\Gamma_\calG(1-v)}{\Gamma_\calG(x+y)\Gamma_\calG(y)\Gamma_\calG(y+v-\alpha)\Gamma_\calG(y+v-\beta)\Gamma_\calG(x+y+v+\gamma)\Gamma_\calG(x+y+v+\delta)}\\
&\qquad{}-1-\frac{\alpha\beta y}{(y+v)(y-\gamma)(y-\delta)}.
\end{align*}
\end{Thm}
We will use the following lemma to deduce the Li-type theorem from Theorem~\ref{thm:t-li}.

\begin{Lem}\label{lem:t-li_diff}
In the ring of formal power series in $u,v,w$ we have
\begin{align*}
&u\left.\frac{\partial}{\partial t}\Phi_{\calG,0}^t(u,v,w|x,y)\right|_{t=0}-v\left.\frac{\partial}{\partial t}\Phi_{\calG,0}^t(v,u,w|y,x)\right|_{t=0}\\
&=\left((uv-w)\left(\frac{\partial}{\partial x}-\frac{\partial}{\partial y}\right)+w\left(\frac{\partial}{\partial u}-\frac{\partial}{\partial v}\right)-(u-v)w\frac{\partial}{\partial w}\right)\Phi_{\calG,0}(u,v,w|x,y).
\end{align*}
\end{Lem}

\begin{proof}
Using Theorems~\ref{thm:duality} and~\ref{thm:derivation}, we argue as in the proof of~\cite[Lemma~2.35]{ma3}.
\end{proof}

We define two functions of $a$ by
\begin{align*}
\cot_\calG(a)&:=\frac d{da}\ln\sin_\calG(a),\quad \psi_{\calG}(a):=\frac d{da}\ln\Gamma_\calG(a).
\end{align*}
The reflection formula for $\Gamma_\calG$ gives
\[
\psi_{\calG}(1-a)-\psi_\calG(a)=\pi\cot_\calG(\pi a).
\]
This is an analogue of the digamma reflection formula. In our earlier work~\cite[Theorem~2.36]{ma3}, we generalized Li's formula~\cite[Theorem~2.2]{l}. The following theorem is an Eisenstein analogue of that generalization.
\begin{Thm}\label{thm:li}
Suppose that $\alpha+\beta=u+v,\alpha\beta=w$. Then in the ring of formal power series in $u,v,w$ we have
\begin{align*}
&u\Phi_{\calG,0}^{\star}(-u,v,-w|x,y)-v\Phi_{\calG,0}^{\star}(-v,u,-w|1-x-y,y)\\
&=\frac{v-u}{uv-w}-\frac{\begin{aligned}
&\pi\Gamma_\calG(1-u)\Gamma_\calG(1-v)\Gamma_\calG(1-x+u-\alpha)\Gamma_\calG(1-x+u-\beta)\\*
&\qquad\cdot \Gamma_\calG(x+y+v-\alpha)\Gamma_\calG(x+y+v-\beta)\Gamma_\calG(y+u)\Gamma_\calG(y+v)
\end{aligned}}{\begin{aligned}
&\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)\Gamma_\calG(1-x)\Gamma_\calG(1-x+u-v)\\*
&\qquad\cdot \Gamma_\calG(x+y)\Gamma_\calG(x+y+v-u)\Gamma_\calG(y+\alpha)\Gamma_\calG(y+\beta)
\end{aligned}}\\*
&\qquad\cdot(\cot_\calG\pi(u-\alpha)+\cot_\calG\pi(u-\beta)+\cot_\calG\pi(x-u)\\
&\qquad\qquad{}-\cot_\calG\pi x+\cot_\calG\pi(x+y+v)-\cot_\calG\pi(x+y)).
\end{align*}
\end{Thm}

\begin{proof}
Using Theorem~\ref{thm:t-li}, Lemma~\ref{lem:t-li_diff}, Theorem~\ref{thm:eisen_ohno-zagier}, and Proposition~\ref{prop:xi_eisen_contiguous}, we argue as in the proof of~\cite[Theorem~2.36]{ma3}.
\end{proof}

\section{Two-variable cyclotomic analogues}\label{sec:2var_cycl}

For an index $\bk$ and a positive integer $N$, we define the two-variable cyclotomic Eisenstein series and its elliptic analogue by
\begin{align*}
\xi_{\calGC,N}(\bk|x,y)&:=\lim_{\tau\to\frac 1N}\xi_{\calG,N\tau-1}^+(\bk|x,y)(\tau)\\
\xi_{\calEC,N}(\bk|x,y)(\tau)&:=\lim_{\sigma\to\frac 1N}\xi_{\calE,N\sigma-1}^+(\bk|x,y)(\tau,\sigma).
\end{align*}
We write the corresponding families indexed by $N$ as
\begin{align*}
\xi_{\calGC}(\bk|x,y)&:=(\xi_{\calGC,N}(\bk|x,y))_N\\
\xi_{\calEC}(\bk|x,y)&:=(\xi_{\calEC,N}(\bk|x,y))_N.
\end{align*}
For $\bk=(k_1,\dots,k_r)$, we have
\begin{align*}
\xi_{\calGC,1}(\bk|x,y)&=\sum_{i=0}^r\zeta(k_1,\dots,k_i|\calX_{x,y}^+)\zeta_{-\infty,0}(k_{i+1},\dots,k_r|\calX_{x,y}^+)\\
&=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\xi^+(k_1,\dots,k_i|x,y)\xi_{\calRS}^{-}(k_r,\dots,k_{i+1}|x,y)\\
&=\xi_{\calRS}(\bk|x,y).
\end{align*}
The functions $\xi_{\calRS}^-,\xi_{\calRS}$ were defined in our earlier work~\cite[Section~3]{ma3}. For an index $\bk$, we define the two-variable symmetric multiple Eisenstein series by
\[
\xi_{\calGRS}(\bk|x,y):=\xi_{\calEC,1}(\bk|x,y)=\sum_{i=0}^r\zeta_{\calG}(k_1,\dots,k_i|\calX_{x,y}^+)\zeta_{\calG,-\infty\tau,0}(k_{i+1},\dots,k_r|\calX_{x,y}^+).
\]
For these series we also use notation such as $f^\star(\bk|x,y):=f(\bk^\star|x,y)$.

\subsection{An isomorphism conjecture}\label{subsec:cycl_isom}

For each nonnegative integer $k$, let $\bk$ range over all indices of weight $k$. Let $\calZ_{\calEC,k}^{x,y},\calZ_{\calGC,k}^{x,y},\calZ_{\calGRS,k}^{x,y},\calZ_{\calRS,k}^{x,y}$ denote the respective spans of
\begin{align*}
\xi_{\calEC}(\bk|x,y),\quad \xi_{\calGC}(\bk|x,y),\quad \xi_{\calGRS}(\bk|x,y),\quad \xi_{\calRS}(\bk|x,y)
\end{align*}
over $\QQ$. Assigning degree $k$ to the elements of these spaces, we form the formal direct sums
\begin{align*}
\calZ_{\calEC}^{x,y}&:=\bigoplus_{0\leq k}\calZ_{\calEC,k}^{x,y},\quad \calZ_{\calGC}^{x,y}:=\bigoplus_{0\leq k}\calZ_{\calGC,k}^{x,y}\\
\calZ_{\calGRS}^{x,y}&:=\bigoplus_{0\leq k}\calZ_{\calGRS,k}^{x,y},\quad\calZ_{\calRS}^{x,y}:=\bigoplus_{0\leq k}\calZ_{\calRS,k}^{x,y}.
\end{align*}
Let $\calZ_{\calEC}^{x,y,\alg},\calZ_{\calGC}^{x,y,\alg},\calZ_{\calGRS}^{x,y,\alg},\calZ_{\calRS}^{x,y,\alg}$ be the graded $\QQ$-algebras generated by these direct sums, respectively. For an integer $k$ greater than or equal to $2$, we write
\begin{align*}
\widehat{\zeta}_\calG(k|x)(\tau):=\sum_{\omega\in\ZZ(\tau)}\frac 1{(\omega+x)^k}.
\end{align*}
When $k=2$, this function is related to the Weierstrass $\wp$-function by
\[
\widehat{\zeta}_\calG(2|x)=\wp(x)+2\zeta_\calG(2).
\]

\begin{Lem}\label{lem:modular_xi}
For every integer $n$ greater than or equal to $2$ and every positive integer $N$, we have
\begin{align*}
\xi_{\calEC,N}^\star(\{2\}^n|x,y)(\tau)=2(2n-1)N^{2n}\zeta_\calG(2n)(N\tau).
\end{align*}
\end{Lem}

\begin{proof}
We use the infinite product representation of the Weierstrass $\sigma$-function~\cite[Eq.~(23.2.6)]{dlmf} and the addition formula~\cite[Eq.~(23.10.3)]{dlmf}
\[
\frac{\sigma(u+v)\sigma(u-v)}{\sigma(u)^2\sigma(v)^2}=\wp(v)-\wp(u).
\]
Taking $\ZZ(N\tau)$ as the lattice and setting $u=Nx,v=Nt$, we obtain
\begin{align*}
\sum_{0\leq n}\xi_{\calEC,N}^\star(\{2\}^n|x,y)(\tau)t^{2n}&=\frac{\prod_{\omega\in\ZZ\left(\tau,\frac 1N\right)}\left(1-\frac{t^2}{(\omega+x)^2}\right)}{\prod_{0\neq \omega\in\ZZ\left(\tau,\frac 1N\right)}\left(1-\frac{t^2}{\omega^2}\right)}\\
&=\frac{\prod_{\omega\in\ZZ\left(N\tau\right)}\left(1-\frac{(Nt)^2}{(\omega+Nx)^2}\right)}{\prod_{0\neq \omega\in\ZZ\left(N\tau\right)}\left(1-\frac{(Nt)^2}{\omega^2}\right)}\\
&=(Nt)^2(\widehat{\zeta}_\calG(2|Nt)(N\tau)-\widehat{\zeta}_{\calG}(2|Nx)(N\tau)).
\end{align*}
Comparing the coefficients of $t^{2n}$ on both sides gives the desired identity.
\end{proof}
In particular, taking $n=2,3$ gives
\begin{align*}
6N^4\zeta_\calG(4)(N\tau)&=\xi_{\calEC,N}^{\star}(2,2|x,y)(\tau)\\
10N^6\zeta_\calG(6)(N\tau)&=\xi_{\calEC,N}^{\star}(2,2,2|x,y)(\tau).
\end{align*}
With $q:=e^{2\pi i\tau}$, we define Ramanujan's delta function by
\[
\Delta(\tau):=q\prod_{0<n}(1-q^n)^{24}.
\]
For the family indexed by the positive integers $N$, we use the notation
\begin{align*}
D_{\calEC}:=((2\pi N)^{12}\Delta(N\tau))_N.
\end{align*}
For a positive integer $k$, put
\[
E_{2k}(\tau):=\frac{\zeta_\calG(2k)(\tau)}{\zeta(2k)}.
\]
The relation among modular forms
\[
1728\Delta=E_4^3-E_6^2
\]
(see Zagier~\cite[Eq.~(23)]{za2}) becomes, in our notation,
\[
(2\pi)^{12}\Delta=43200(40\zeta_\calG(4)^3-49\zeta_\calG(6)^2).
\]
Combining this with Lemma~\ref{lem:modular_xi} for $n=2,3$, we obtain
\begin{align*}
D_{\calEC}&=8000\xi_{\calEC}^{\star}(2,2|x,y)^3-21168\xi_{\calEC}^{\star}(2,2,2|x,y)^2\in\calZ_{\calEC,12}^{x,y}.
\end{align*}
Since $\xi_{\calEC}$ satisfies the harmonic relation whenever one of the indices is of maximal height, it follows that $D_{\calEC}\calZ_{\calEC}^{x,y}\subset \calZ_{\calEC}^{x,y}$. Under the specialization $\tau\to i\infty$, we have
\[
\lim_{\tau\to i\infty}\xi_{\calEC}(\bk|x,y)(\tau)=\xi_{\calGC}(\bk|x,y).
\]
Since $\Delta(\tau)$ tends to $0$ as $\tau\to i\infty$, we see that $D_{\calEC}$ lies in the kernel of this specialization.
\begin{Conj}
The following assertions hold.
\begin{enumerate}[(i)]
\item The specialization to the first component
\[
\xi_{\calEC}(\bk|x,y)\mapsto \xi_{\calGRS}(\bk|x,y)
\]
induces an isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calEC}^{x,y,\alg}\simeq\calZ_{\calGRS}^{x,y,\alg}.
\]
\item The specialization to the first component
\[
\xi_{\calGC}(\bk|x,y)\mapsto \xi_{\calRS}(\bk|x,y)
\]
induces an isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calGC}^{x,y,\alg}\simeq\calZ_{\calRS}^{x,y,\alg}.
\]
\item The specialization
\[
\xi_{\calEC}(\bk|x,y)\mapsto \xi_{\calGC}(\bk|x,y)
\]
induces an isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calEC}^{x,y,\alg}/D_{\calEC}\calZ_{\calEC}^{x,y,\alg}\simeq\calZ_{\calGC}^{x,y,\alg}.
\]
It also induces an isomorphism of $\QQ$-vector spaces
\[
\calZ_{\calEC}^{x,y}/D_{\calEC}\calZ_{\calEC}^{x,y}\simeq\calZ_{\calGC}^{x,y}.
\]
\end{enumerate}
\end{Conj}

In the rest of this section, we focus on the cyclotomic analogue $\xi_{\calEC}$. We defer the study of the symmetric analogue to later sections.

\subsection{Kawashima-type relations}\label{subsec:cycl_kawashima}

Put $\calX_{x,y}^{\vee}:=(1-x-y,1-x,2-2x-y,1)$ and denote its lattice by $\ZZ_{x,y}^{\vee}$. For $0\preceq\omega\in\ZZ_{x,y}^+(\tau,\sigma), 0\prec\nu\in\ZZ_{x,y}^{\vee}(\tau,\sigma)$, we define the connector $D_{u,v}(\omega,\nu)$ as follows. First, for $\omega,\nu\in\ZZ(\tau,\sigma),0\preceq \omega, 0\prec \nu$, set
\begin{align*}
D_{u,v}(\omega,\nu)&:=\prod_{\substack{0\preceq j\prec\omega\\j\in\ZZ(\tau,\sigma)}}\frac{(j+1+u)(j+1-y+u)(j+2x+y-\nu-1+u-v)(j+\nu+u+v)}{(j+x+u)(j+x+y+u)(j+x-\nu+u-v)(j+1-x-y+\nu+u+v)}\\
&\qquad\prod_{\substack{0\prec j\prec \nu\\j\in\ZZ(\tau,\sigma)}}\frac{(j+u+v)(j+1-x-y+v)(j+2-2x-y+v)(j+1-x-u+v)}{(j+1-x-y+u+v)(j+v)(j+1-x+v)(j+2-2x-y-u+v)}.
\end{align*}
We then set
\begin{align*}
&D_{u,v}(\omega,\nu+1-2x-y)=D_{u,v}(\omega,\nu)\\
&D_{u,v}(\omega,\nu-x-y)=D_{u,v}(\omega,\nu-x)\\
&=D_{u,v}(\omega+x,\nu-x-y)=D_{u,v}(\omega+x,\nu-x)\\
&=\frac{(\nu-x+v)(\nu-\omega+1-2x-y-u+v)}{(\nu+1-2x-y+v)(\nu-\omega-x-u+v)}D_{u,v}(\omega,\nu)\\
&D_{u,v}(\omega+x,\nu+1-2x-y)=D_{u,v}(\omega+x,\nu)\\
&=\frac{(\omega+\nu+u+v)(\nu-\omega+1-2x-y-u+v)}{(\omega+\nu+1-x-y+u+v)(\nu-\omega-x-u+v)}D_{u,v}(\omega,\nu)\\
&D_{u,v}(\omega+1-y,\nu-x-y)=D_{u,v}(\omega+x+y,\nu-x-y)\\
&=\frac{(\omega+1-y+u)(\omega-\nu+2x+y+u-v)(\nu-x+v)(\nu-\omega+1-2x-y-u+v)}{(\omega+x+u)(\omega-\nu+1+x+u-v)(\nu+1-2x-y+v)(\nu-\omega-x-u+v)}D_{u,v}(\omega,\nu)\\
&D_{u,v}(\omega+1-y,\nu-x)=D_{u,v}(\omega+x+y,\nu-x)\\
&=\frac{(\omega+1-y+u)(\omega+\nu+u+v)(\nu-x+v)(\nu-\omega+1-2x-y-u+v)}{(\omega+x+u)(\omega+\nu+1-x-y+u+v)(\nu+1-2x-y+v)(\nu-\omega-x-u+v)}D_{u,v}(\omega,\nu)\\
&D_{u,v}(\omega+1-y,\nu+1-2x-y)=D_{u,v}(\omega+x+y,\nu+1-2x-y)\\
&=D_{u,v}(\omega+1-y,\nu)=D_{u,v}(\omega+x+y,\nu)\\
&=\frac{(\omega+1-y+u)(\omega+\nu+u+v)(\nu-\omega+1-2x-y-u+v)}{(\omega+x+u)(\omega+\nu+1-x-y+u+v)(\nu-\omega-x-u+v)}D_{u,v}(\omega,\nu).
\end{align*}
For $\Omega\in\ZZ_+(\tau,\sigma)$ and nonempty indices $\bk,\bl$, we use this connector to define the connected sum by
\begin{align*}
Z_{\Omega}^{\vee}(\bk;\bl|x,y;u,v)(\tau,\sigma)&:=\sum_{\substack{0\prec\omega_1\triangleleft\cdots\triangleleft\omega_r\prec\Omega\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^+(\tau,\sigma)\\0\prec\nu_1\triangleleft\cdots\triangleleft\nu_s\prec\Omega\\\nu_1,\dots,\nu_s\in\ZZ_{x,y}^{\vee}(\tau,\sigma)}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+u)^{k_i}}\right)\left(\prod_{j=1}^s\frac{\epsilon_{l_j}(\nu_j)}{(\nu_j+v)^{l_j}}\right)D_{u,v}(\omega_r,\nu_s).
\end{align*}
For a positive integer $N$, set
\begin{align*}
Z_{\calEC,N}^{\vee}(\bk;\bl|x,y;u,v)(\tau):=\lim_{\sigma\to \frac{1-u-v}N}Z_{N\sigma-1}^{\vee}(\bk;\bl|x,y;u,v)(\tau,\sigma).
\end{align*}
When considering the order, we henceforth interpret the symbol $\ZZ\left(\tau,\frac 1N\right)$ as the formal direct sum $\ZZ\frac 1N\oplus \ZZ\tau\oplus\ZZ$. Writing its elements in the form $l\frac 1N+m\tau+n$, we denote the point with $l=m=n=0$ simply by $0$ and distinguish it from the point with $l=N,m=0,n=-1$, which we denote by $0'$. We use similar notation, such as $\ZZ_{x,y}^+\left(\tau,\frac 1N\right),\ZZ_{x,y}^\vee\left(\tau,\frac 1N\right)$, for the lattices of frames. We also write $D_{u,v,N}$ for the specialization of the connector $D_{u,v}$ at $\sigma=\frac{1-u-v}N$. The connected sum can be written as
\begin{align*}
Z_{\calEC,N}^{\vee}(\bk;\bl|x,y;u,v)(\tau)=\sum_{\substack{0\prec\omega_1\triangleleft\cdots\triangleleft\omega_r\prec -u-v\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^+\left(\tau,\frac{1-u-v}N\right)\\0\prec\nu_1\triangleleft\cdots\triangleleft\nu_s\prec -u-v\\\nu_1,\dots,\nu_s\in\ZZ_{x,y}^{\vee}\left(\tau,\frac{1-u-v}N\right)}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+u)^{k_i}}\right)\left(\prod_{j=1}^s\frac{\epsilon_{l_j}(\nu_j)}{(\nu_j+v)^{l_j}}\right)D_{u,v,N}(\omega_r,\nu_s).
\end{align*}
Here the upper endpoint $-u-v$ is represented in $\ZZ\left(\tau,\frac{1-u-v}{N}\right)$ by
\[
-u-v=N\frac{1-u-v}N+0\tau-1.
\]
The connector has the following product representation.
\begin{Lem}\label{lem:vee_nu_product}
For $\omega,\nu\in\ZZ(\tau,\sigma), 0\preceq \omega,0\prec\nu$, we have
\begin{align*}
&D_{u,v}(\omega,\nu)=D_{u,v}(\omega,1)\\*
&\qquad\cdot \prod_{\substack{0\prec j\prec\nu\\j\in\ZZ(\tau,\sigma)}}\frac{(j+\omega+u+v)(j+1-x-y+v)(j+2-2x-y+v)(j+1-\omega-x-u+v)}{(j+\omega+1-x-y+u+v)(j+v)(j+1-x+v)(j+2-\omega-2x-y-u+v)}.
\end{align*}
\end{Lem}
We omit the proof, which is similar to that of Lemma~\ref{lem:nu_diff}.

We now discuss the convergence of the connected sum. Fix a positive integer $N$ and put $\Omega=N\sigma-1$.
First take $x,y$ to be generic real numbers satisfying $x+y>3$, and take $(u,v,\sigma)$ in a sufficiently small neighborhood of $\left(0,0,\frac1N\right)$.
As in Section~\ref{subsec:kxy}, for $a,b\in\ZZ(\tau,\sigma)$ we group the possible values of $\omega_i,\nu_j$ into the respective quadruples
\[
 (a+x,a+1-y,a+x+y,a+1),\qquad
 (b-x,b+1-2x-y,b,b+1-x-y).
\]
Fix the number of summation variables taking values in each group and first sum over their possible values within the groups. With this grouping, the connected sum converges absolutely and uniformly. At the endpoints we retain only the points in the range of summation.

Put $\langle z\rangle=1+|z|$. A group based at $z$ containing at least one summation variable but neither of the two final ones contributes $O(\langle z\rangle^{-3})$, as in Section~\ref{subsec:kxy}. On the other hand, when $\omega_r,\nu_s$ belong to the groups based at $a,b$, respectively, the representation in Lemma~\ref{lem:shifted_fac} gives the uniform bound
\[
 |D_{u,v}(\omega_r,\nu_s)|\ll\min(\langle a\rangle,\langle b\rangle)^{2-2x-2y}.
\]
Suppose that $\langle a\rangle$ is sufficiently large compared with $\langle b\rangle$. Fix $\nu_s$ and write the value of the connector at each of the four points as the product of $D_{u,v}(a+1-y,\nu_s)$ and a rational function. By definition, the expansions of these rational functions in powers of $a^{-1}$ all have constant term $1$. The linear coefficients at the two middle points are both $0$, and those at the two endpoints sum to $0$. Thus, as in Section~\ref{subsec:kxy}, all terms up to and including the term of order $a^{-2}$ cancel upon summation over the group. The contribution of the group on the $a$-side, including the connector, is therefore
\[
 O(\langle a\rangle^{-3}\langle b\rangle^{4-2x-2y}).
\]
Each term on the $b$-side is $O(\langle b\rangle^{-1})$. By Lemma~\ref{lem:vee_nu_product}, the same argument applies with $a,b$ interchanged. When $\langle a\rangle,\langle b\rangle$ are of comparable size, we can use the bound for the connector directly. Since $x+y>3$, the two groups containing $\omega_r,\nu_s$, respectively, contribute a total of $O(\langle a\rangle^{-3}\langle b\rangle^{-3})$ in all cases. The assertion follows as in Section~\ref{subsec:kxy}.

Thus, after summing within each group, we may let $\sigma\to\frac{1-u-v}{N}$ term by term. This also justifies the limits in Lemma~\ref{lem:vee_transport} and the changes in the order of summation in Propositions~\ref{prop:vee_transport} and~\ref{prop:vee_boundary}. Finally, for identities that do not involve connected sums, the identity theorem allows us to remove the restrictions on $x,y$.

\begin{Lem}\label{lem:vee_transport}
Let $N$ be a positive integer. If $\omega\in\ZZ_{x,y}^+\left(\tau,\frac{1-u-v}N\right),\nu\in\ZZ_{x,y}^{\vee}\left(\tau,\frac{1-u-v}N\right)$ satisfy $0\prec\omega\prec -u-v,0\prec\nu\prec-u-v$, then
\begin{align*}
\sum_{\substack{\omega\triangleleft j\prec -u-v\\j\in\ZZ_{x,y}^+\left(\tau,\frac{1-u-v}N\right)}}\frac{\epsilon_1(j)}{j+u}D_{u,v,N}(j,\nu)&=\frac{\epsilon_2(\nu)}{\nu+v}D_{u,v,N}(\omega,\nu)\\
\sum_{\substack{\nu\triangleleft j\prec -u-v\\j\in\ZZ_{x,y}^\vee\left(\tau,\frac{1-u-v}N\right)}}\frac{\epsilon_1(j)}{j+v}D_{u,v,N}(\omega,j)&=\frac{\epsilon_2(\omega)}{\omega+u}D_{u,v,N}(\omega,\nu).
\end{align*}
\end{Lem}

\begin{proof}
We first work with the lattices before specialization. Let $\omega^+,\nu^+$ be the immediate successors of $\omega,\nu$ in the respective orders $\prec$, and put
\[
\delta(j):=\begin{cases}1,&j\triangleleft j\\
0,&\mathrm{otherwise}
\end{cases}.
\]
The definition of the connector gives
\begin{align*}
\left(\frac{\epsilon_2(\nu)}{\nu+v}-\delta(\omega)\frac{\epsilon_1(\omega)}{\omega+u}\right)D_{u,v}(\omega,\nu)&=\left(\frac{\epsilon_2(\nu)}{\nu+v}+(1-\delta(\omega^+))\frac{\epsilon_1(\omega^+)}{\omega^++u}\right)D_{u,v}(\omega^+,\nu)\\
\left(\frac{\epsilon_2(\omega)}{\omega+u}-\delta(\nu)\frac{\epsilon_1(\nu)}{\nu+v}\right)D_{u,v}(\omega,\nu)&=\left(\frac{\epsilon_2(\omega)}{\omega+u}+(1-\delta(\nu^+))\frac{\epsilon_1(\nu^+)}{\nu^++v}\right)D_{u,v}(\omega,\nu^+).
\end{align*}
Take $\Omega\in\ZZ_+(\tau,\sigma)$ such that $\omega\prec\Omega$ and $\nu\prec\Omega$ in the respective lattices. Using the above identities, the definition of the connector, and Lemma~\ref{lem:vee_nu_product}, we argue as in the proof of Lemma~\ref{lem:kxy_transport} to obtain
\begin{align*}
\sum_{\substack{\omega\triangleleft j\prec \Omega\\j\in\ZZ_{x,y}^+\left(\tau,\sigma\right)}}\frac{\epsilon_1(j)}{j+u}D_{u,v}(j,\nu)&=\frac{\epsilon_2(\nu)}{\nu+v}(D_{u,v}(\omega,\nu)-D_{u,v}(\Omega,\nu))-\frac{D_{u,v}(\Omega,\nu)}{\Omega+u}\\
\sum_{\substack{\nu\triangleleft j\prec \Omega\\j\in\ZZ_{x,y}^\vee\left(\tau,\sigma\right)}}\frac{\epsilon_1(j)}{j+v}D_{u,v}(\omega,j)&=\frac{\epsilon_2(\omega)}{\omega+u}(D_{u,v}(\omega,\nu)-D_{u,v}(\omega,\Omega)).
\end{align*}
The definition of the connector also gives
\[
\lim_{\sigma\to \frac{1-u-v}N}D_{u,v}(\omega,N\sigma-1)=\lim_{\sigma\to\frac{1-u-v}N}D_{u,v}(N\sigma-1,\nu)=0.
\]
Setting $\Omega=N\sigma-1$ and letting $\sigma\to\frac{1-u-v}N$, we obtain the desired identities.
\end{proof}
These identities give the following result.
\begin{Prop}[Transport relations]\label{prop:vee_transport}
For a positive integer $N$ and nonempty indices $\bk,\bl$, we have
\begin{align*}
Z^{\vee}_{\calEC,N}(\bk_\to;\bl|x,y;u,v)&=Z^{\vee}_{\calEC,N}(\bk;\bl_\up|x,y;u,v)\\
Z^{\vee}_{\calEC,N}(\bk_\up;\bl|x,y;u,v)&=Z^{\vee}_{\calEC,N}(\bk;\bl_\to|x,y;u,v).
\end{align*}
\end{Prop}

For an index $\bk$, define
\begin{align*}
\xi_{\calEC,N}^{\vee}(\bk|x,y)(\tau):=(-1)^{\wt(\bk)}\lim_{\sigma\to \frac 1N}\zeta_{\calE,N\sigma-1}(\overleftarrow{\bk}|\calX_{x,y}^{\vee})(\tau,\sigma).
\end{align*}
We write $D_N:=D_{0,0,N}, Z^{\vee}_{\calEC,N}(\bk;\bl|x,y):=Z^{\vee}_{\calEC,N}(\bk;\bl|x,y;0,0)$.
\begin{Prop}[Boundary conditions]\label{prop:vee_boundary}
For an index $\bk$, we have
\begin{align*}
Z_{\calEC,N}^\vee(1;\bk|x,y)&=(-1)^{\wt(\bk)+1}\xi_{\calEC,N}^{\vee}(\overleftarrow{\bk_\up}|x,y),\qquad \bk\neq\varnothing\\
Z_{\calEC,N}^\vee(\bk_\to;1|x,y)&=\xi_{\calEC,N}^{\vee}(2|x,y)\xi_{\calEC,N}(\bk|x,y).
\end{align*}
\end{Prop}

\begin{proof}
We begin with the first identity. Setting $u=v=0, \omega=x$ in the first identity of Lemma~\ref{lem:vee_transport}, we obtain, for $\nu\in\ZZ_{x,y}^{\vee}\left(\tau,\frac 1N\right),0\prec \nu\prec 0'$,
\[
\sum_{\substack{0\prec j\prec 0'\\j\in\ZZ_{x,y}^+\left(\tau,\frac 1N\right)}}\frac{\epsilon_1(j)}{j}D_{N}(j,\nu)=\frac{\epsilon_2(\nu)}{\nu}.
\]
Here we have used $\epsilon_2(\nu)D_N(x,\nu)=\epsilon_2(\nu)$. It follows that
\begin{align*}
Z_{\calEC,N}^\vee(1;\bk|x,y)&=\zeta_{\calE,0'}(\bk_{\up}|\calX_{x,y}^{\vee})\left(\tau,\frac 1N\right)=(-1)^{\wt(\bk)+1}\xi_{\calEC,N}^{\vee}(\overleftarrow{\bk_{\up}}|x,y),
\end{align*}
as desired. To prove the second identity, set $u=v=0,\nu=1-x-y$ in the second identity of Lemma~\ref{lem:vee_transport} and add the term with $j=1-x-y$ to obtain
\[
\sum_{\substack{0\prec j\prec 0'\\j\in\ZZ_{x,y}^{\vee}\left(\tau,\frac 1N\right)}}\frac{\epsilon_1(j)}{j}D_{N}(\omega,j)=\left(\frac{\epsilon_2(\omega)}{\omega}+\frac 1{1-x-y}\right)D_{N}(\omega,1-x-y).
\]
Denote the right-hand side by $B(\omega)$. Then for an index $\bk=(k_1,\dots,k_r)$ we have
\[
Z_{\calEC,N}^\vee(\bk_\to;1|x,y)=\sum_{\substack{0\prec\omega_1\triangleleft\cdots\triangleleft \omega_r\triangleleft j \prec 0'\\\omega_1,\dots,\omega_r,j\in\ZZ_{x,y}^+\left(\tau,\frac 1N\right)}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{\omega_i^{k_i}}\right)\frac{\epsilon_1(j)}{j}B(j).
\]
For $j\in\ZZ\left(\tau,\frac 1N\right)$ with $0\preceq j\prec 0'$, a direct calculation gives, whenever the denominators are nonzero,
\begin{align*}
\frac{B(j+x)}{j+x}&=\frac{B(j+1-y)}{j+1-y}\\
\frac{B(j+x+y)}{j+x+y}&=\frac{B(j+1)}{j+1},\qquad j\prec 0'-1.
\end{align*}
As $n\to\pm \infty$, we have
\[
\frac{B(j+n)}{j+n}=O\left(\frac 1{n}\right).
\]
Thus the terms cancel in pairs except for the term at the last point $0'-1+x+y$. Hence
\[
\sum_{\substack{\omega\triangleleft j\prec 0'\\j\in\ZZ_{x,y}^+\left(\tau,\frac 1N\right)}}\frac{\epsilon_1(j)}{j}B(j)=-\frac{B(0'-1+x+y)}{-1+x+y}=\frac{B(0'-1+x+y)}{1-x-y}.
\]
Substitution gives
\[
Z_{\calEC,N}^\vee(\bk_\to;1|x,y)=\frac{B(0'-1+x+y)}{1-x-y}\xi_{\calEC,N}(\bk|x,y).
\]
Taking $\bk=\varnothing$, we obtain
\[
Z_{\calEC,N}^\vee(1;1|x,y)=\frac{B(0'-1+x+y)}{1-x-y}.
\]
The first identity gives
\[
\frac{B(0'-1+x+y)}{1-x-y}=\xi_{\calEC,N}^{\vee}(2|x,y).
\]
Substituting this expression gives the desired identity.
\end{proof}

For the family indexed by the positive integers $N$, we use the notation
\[
\xi_{\calEC}^{\vee}(\bk|x,y):=(\xi_{\calEC,N}^{\vee}(\bk|x,y))_N.
\]
For a nonempty index $\bk=(k_1,\dots,k_r)$, we define
\[
\bk_{\down}:=(k_1,\dots,k_{r-1},k_r-1),\quad {}_{\down}\bk:=(k_1-1,k_2,\dots,k_r)
\]
and adopt the convention $(0)^{\vee}:=\varnothing$. The following theorem generalizes our earlier result~\cite[Theorem~3.15]{ma3}.
\begin{Thm}\label{thm:vee_duality}
For a nonempty index $\bk=(k_1,\dots,k_r)$ admissible at both ends, i.e., with $k_1,k_r\geq 2$, we have
\begin{align*}
\xi_{\calEC}^{\vee}(2|x,y)\xi_{\calEC}(({}_{\down}\bk_{\down})^{\vee}|x,y)=(-1)^{\wt(\bk)}\xi_{\calEC}^{\vee}(\bk|x,y).
\end{align*}
\end{Thm}

\begin{proof}
Applying Proposition~\ref{prop:vee_transport} a total of $\wt(\bk)-2$ times gives
\[
Z_{\calEC,N}^{\vee}((({}_{\down}\bk_{\down})^{\vee})_{\to};1|x,y)=Z^{\vee}_{\calEC,N}(1;\overleftarrow{({}_{\down}\bk)}|x,y).
\]
The desired identity follows by applying Proposition~\ref{prop:vee_boundary} to both sides.
\end{proof}

By Proposition~\ref{prop:ellip_harmonic}~(i), $\xi_\calEC^\vee$ satisfies the harmonic relation whenever one of the indices is of maximal height. We thus obtain the following result.

\begin{Cor}\label{cor:ellip_cycl_kawashima}
For a nonempty index $\bk$ admissible at both ends and a nonempty index $\bl$ of maximal height, we have
\begin{align*}
\xi_{\calEC}(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x,y)&=\xi_{\calEC}^{\vee}(2|x,y)\xi_{\calEC}(({}_{\down}\bk_{\down})^{\vee}|x,y)\xi_{\calEC}(({}_{\down}\bl_{\down})^{\vee}|x,y).
\end{align*}
\end{Cor}

\subsection{Families of relations}\label{subsec:cycl_relations}

\begin{Thm}[Duality]\label{thm:cycl_duality}
For a nonempty index $\bk$, we have
\begin{align*}
\xi_{\calEC}^\star(\bk|x,y)&=(-1)^{\wt(\bk)+1}\xi_{\calEC}^{\star}(\overleftarrow{\bk}^{\vee}|1-x-y,y).
\end{align*}
\end{Thm}

\begin{proof}
For an index $\bk$, put
\begin{align*}
\xi_{\calEC,N}^{\vee,\star}(\bk|x,y):=\xi_{\calEC,N}^{\vee}(\bk^\star|x,y),\quad\xi_{\calEC}^{\vee,\star}(\bk|x,y):=(\xi_{\calEC,N}^{\vee,\star}(\bk|x,y))_N.
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$ admissible at both ends, the substitution $\omega\mapsto 0'-\omega$ gives
\begin{align*}
\xi_{\calEC,N}^{\vee,\star}(\bk|x,y)&=(-1)^{\wt(\bk)}\sum_{\substack{0\prec \omega_r\trianglelefteq\cdots\trianglelefteq \omega_1\prec 0'\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^{\vee}\left(\tau,\frac 1N\right)}}\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{\omega_i^{k_i}}\\
&=(-1)^{\wt(\bk)+\dep(\bk)}\sum_{\substack{0\prec \omega_1\triangleleft\cdots\triangleleft \omega_r\prec 0'\\\omega_1,\dots,\omega_r\in\ZZ_{1-x-y,y}^{\vee}\left(\tau,\frac 1N\right)}}\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{\omega_i^{k_i}}\\
&=(-1)^{\dep(\bk)}\xi_{\calEC,N}^{\vee}(\overleftarrow{\bk}|1-x-y,y),
\end{align*}
and hence
\[
\xi_{\calEC}^{\vee,\star}(\bk|x,y)=(-1)^{\dep(\bk)}\xi_{\calEC}^{\vee}(\overleftarrow{\bk}|1-x-y,y).
\]
In the substitution above, the points corresponding to the third and fourth components of the new frame occur in the opposite order. Only entries equal to $1$ can contribute at these points. Thus we may interchange the points of each complete pair as in the proof of Proposition~\ref{prop:order_swap}. The boundary terms vanish by admissibility at both ends.
We now make the substitution $(\bk,x)\mapsto (\overleftarrow{\bk},1-x-y)$ and apply Theorem~\ref{thm:vee_duality}. Since
\[
\xi_\calEC^\vee(2|x,y)=-\xi_\calEC^\vee(2|1-x-y,y)\neq 0,
\]
we can divide both sides componentwise by this factor to obtain, for every nonempty index $\bk$ admissible at both ends,
\begin{align*}
\xi_{\calEC}(({}_{\down}\bk_{\down})^{\vee}|x,y)=(-1)^{\dep(\bk)-1}\xi_{\calEC}(({}_{\down}(\overleftarrow{\bk^\star})_{\down})^{\vee}|1-x-y,y).
\end{align*}
A direct calculation gives
\[
\phi(({}_{\down}\bk_{\down})^{\vee})=(-1)^{\wt(\bk)-\dep(\bk)-1}({}_{\down}(\bk^\star)_{\down})^{\vee}.
\]
Thus, relabeling $({}_{\down}\bk_{\down})^{\vee}$ as $\bk$, we obtain, for every nonempty index $\bk$,
\[
\xi_{\calEC}(\bk|x,y)=(-1)^{\wt(\bk)}\xi_\calEC(\overleftarrow{\phi(\bk)}|1-x-y,y).
\]
Making the substitution $\bk\mapsto \bk^\star$ and using $\phi(\bk^\star)=-(\bk^\vee)^\star$, we obtain the desired identity.
\end{proof}

\begin{Prop}[Harmonic relations]\label{prop:cycl_harmonic}
The following assertions hold.
\begin{enumerate}[(i)]
\item For an index $\bk$ and an index $\bl$ of maximal height, we have
\[
\xi_\calEC(\bk|x,y)\xi_\calEC(\bl|x,y)=\xi_\calEC(\bk*\bl|x,y).
\]
\item For an index $\bk$, we have
\[
\xi_\calEC(\bk|x,y)\xi_\calEC(1|x,y)=\xi_\calEC(\bk*(1)|x,y)-\frac{\partial}{\partial y}\xi_\calEC(\bk|x,y).
\]
\item For an index $\bk=(k_1,\dots,k_r)$, we have
\[
\sum_{i=0}^r(-1)^i\xi_\calEC(k_1,\dots,k_i|x,y)\xi_\calEC^\star(k_r,\dots,k_{i+1}|x,1-x-y)=\delta_{r,0}.
\]
\end{enumerate}
\end{Prop}

\begin{proof}
In Proposition~\ref{prop:ellip_harmonic}~(i)--(iii), substitute $\omega=0, \Omega=N\sigma-1, t=0,\calX=(x_1,x_2,x_3,x_4)=\calX_{x,y}^+$ and let $\sigma\to\frac 1N$. The assertions follow since
\[
\frac{\partial}{\partial x_3}-\frac{\partial}{\partial x_4}=-\frac{\partial}{\partial y}
\]
and $\calX'=\calX_{x,1-x-y}^+$.
\end{proof}

Using Theorem~\ref{thm:cycl_duality} and Proposition~\ref{prop:cycl_harmonic}, we obtain the following theorem by the same argument as in the proofs of~\cite[Theorems~3.9 and 3.10]{ma3}.
\begin{Thm}[Derivation relations]\label{thm:cycl_derivation}
Let $w\in\QQ\oplus Y\mathfrak{H}$. The following assertions hold.
\begin{enumerate}[(i)]
\item For every positive integer $n$, we have
\begin{align*}
\xi_{\calEC}(\partial_n(wX)X^{-1}|x,y)&=(-1)^{n+1}\xi_\calEC(n|1-x-y,y)\xi_\calEC(w|x,y)+\delta_{n,1}\left(\frac{\partial}{\partial y}-\frac{\partial}{\partial x}\right)\xi_{\calEC}(w|x,y).
\end{align*}
\item In the ring of formal power series in $u$ we have
\begin{align*}
\xi_{\calEC}(\Delta_u(wX)X^{-1}|x,y)&=\xi_\calEC(w|x+u,y-u)\xi_\calEC\left(\frac 1{1+Yu}\bigg|x,y\right).
\end{align*}
\end{enumerate}
\end{Thm}

Specializing Proposition~\ref{prop:ellip_coincide} gives the following result.
\begin{Prop}\label{prop:cycl_coincide}
If $\bk$ is an index with no consecutive $1$'s, then
\[
\xi_{\calEC}(\bk|x,y)=\xi_{\calEC}(\bk|x,1-x-y).
\]
\end{Prop}

\subsection{Interpolated Ohno--Zagier-type relations}\label{subsec:cycl_t-ohno-zagier}
If $b_1+\cdots+b_r-a_1-\cdots-a_r$ is an integer, then for $0\preceq\omega\in\ZZ\left(\tau,\frac 1N\right)$ we write
\[
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\omega,N}(\tau):=\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\omega}\left(\tau,\frac 1N\right).
\]
If $b_1+\cdots+b_r-a_1-\cdots-a_r$ is an integer greater than or equal to $2$, we define
\begin{align*}
\ECHN{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{1}(\tau)&:=\sum_{\substack{0\preceq \omega\prec 0'\\\omega\in\ZZ\left(\tau,\frac 1N\right)}}\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\omega,N}(\tau)\\
\ECFN{r+1}{r}{a_1,\dots,a_{r+1}}{b_1,\dots,b_r}{1}&:=\ECHN{r+1}{a_1,\dots,a_{r+1}}{b_1,\dots,b_r,1}{1}.
\end{align*}
The second line is an abbreviation. The condition on the difference of the parameter sums applies to the full lists on the right, including the last lower parameter. We write the corresponding families indexed by the positive integers $N$ as
\begin{align*}
\ECH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{1}&=\left(\ECHN{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{1}\right)_N\\
\ECF{r+1}{r}{a_1,\dots,a_{r+1}}{b_1,\dots,b_r}1&=\left(\ECFN{r+1}{r}{a_1,\dots,a_{r+1}}{b_1,\dots,b_r}1\right)_N.
\end{align*}
For a positive integer $N$ and an index $\bk$, we also define
\begin{align*}
\xi^t_{\calEC,N}(\bk|x,y)&:=\xi_{\calEC,N}(S^t(\bk)|x,y)\\
\xi^t_{\calGC,N}(\bk|x,y)&:=\xi_{\calGC,N}(S^t(\bk)|x,y).
\end{align*}
Let $I(k,r,s)$ be the set of all indices of weight $k$, depth $r$, and height $s$. We define the interpolated Ohno--Zagier-type generating functions by
\begin{align*}
\Phi^t_{\calEC,N}(u,v,w|x,y)&=\sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}\xi_{\calEC,N}^t(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s}\\
\Phi^t_{\calEC,0,N}(u,v,w|x,y)&=\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_{\calEC,N}^t(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
\Phi^t_{\calGC,N}(u,v,w|x,y)&=\sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}\xi_{\calGC,N}^t(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s}\\
\Phi^t_{\calGC,0,N}(u,v,w|x,y)&=\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_{\calGC,N}^t(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}.
\end{align*}
We write the corresponding families as
\begin{align*}
\Phi^t_{\calEC}(u,v,w|x,y)&=(\Phi^t_{\calEC,N}(u,v,w|x,y))_N,\quad \Phi^t_{\calEC,0}(u,v,w|x,y)=(\Phi^t_{\calEC,0,N}(u,v,w|x,y))_N\\
\Phi^t_{\calGC}(u,v,w|x,y)&=(\Phi^t_{\calGC,N}(u,v,w|x,y))_N,\quad \Phi^t_{\calGC,0}(u,v,w|x,y)=(\Phi^t_{\calGC,0,N}(u,v,w|x,y))_N.
\end{align*}
For a positive integer $N$, we also define
\begin{align*}
\sin_{\calEC,N}(a)(\tau)&:=\sin_\calG(Na)(N\tau),\quad \sin_\calEC(a):=(\sin_{\calEC,N}(a))_N.
\end{align*}
We need the following lemma for the proof of the next theorem.

\begin{Lem}\label{lem:cycl_sin}
If $b_1+\cdots+b_r-a_1-\cdots-a_r=k\in\ZZ$, then
\[
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{0',N}=(-1)^{Nk}\prod_{i=1}^r\frac{\sin_{\calEC,N}\pi a_i}{\sin_{\calEC,N}\pi b_i}.
\]
\end{Lem}

\begin{proof}
Put $p=e^{\frac{2\pi i}N}, q=e^{2\pi i\tau}$ and, for $1\leq j\leq r$, set $A_j=e^{2\pi ia_j}, B_j=e^{2\pi ib_j}$. Specializing the result following Lemma~\ref{lem:shifted_fac} gives
\begin{align*}
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{0',N}&=\frac{(A_1p,\dots,A_rp;p,q)_N}{(B_1p,\dots,B_rp;p,q)_N}.
\end{align*}
Now
\begin{align*}
(Ap;p,q)_N&=\prod_{j=1}^{N}\theta(Ap^j;q)=\prod_{j=1}^{N}(Ap^j,p^{-j}q/A;q)_{\infty}=(A^N,q^N/A^N;q^N)_{\infty}=\theta(A^N;q^N).
\end{align*}
Here we have used the $q$-shifted factorial identity $\prod_{j=1}^{N}(Ap^j;q)_{\infty}=(A^N;q^N)_{\infty}$ and similar identities, all consequences of $\prod_{j=1}^N(1-xp^j)=1-x^N$. Thus
\begin{align*}
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{0',N}&=\frac{\theta(A_1^N,\dots,A_r^N;q^N)}{\theta(B_1^N,\dots,B_r^N;q^N)}=(-1)^{Nk}\prod_{i=1}^r\frac{\sin_{\calG}(\pi Na_i)(N\tau)}{\sin_{\calG}(\pi Nb_i)(N\tau)}=(-1)^{Nk}\prod_{i=1}^r\frac{\sin_{\calEC,N}\pi a_i}{\sin_{\calEC,N}\pi b_i},
\end{align*}
as desired.
\end{proof}

\begin{Thm}\label{thm:cycl_t-ohno-zagier}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad\alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
Then in the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Phi_{\calEC}^t(u,v,w|x,y)\\
&=\frac{\alpha\beta\sin_{\calEC}\pi\gamma\sin_{\calEC}\pi\delta\sin_{\calEC}\pi(x+\alpha)\sin_{\calEC}\pi(x+\beta)\sin_{\calEC}\pi(y+v)\sin_{\calEC}\pi(x+y)}{\gamma\delta\sin_{\calEC}\pi\alpha\sin_{\calEC}\pi\beta\sin_{\calEC}\pi(x+\gamma)\sin_{\calEC}\pi(x+\delta)\sin_{\calEC}\pi y\sin_{\calEC}\pi(x+y+v)}\\
&\Phi_{\calEC,0}^t(u,v,w|x,y)\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\ECH7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,1-y,x+y+v}1-1\right).
\end{align*}
\end{Thm}

\begin{proof}
Using Lemma~\ref{lem:local_sum} and arguing as in the proof of~\cite[Theorem~2.26 (i)]{ma3}, we obtain
\begin{align*}
\Phi_{\calEC,N}^t(u,v,w|x,y)
&=\frac{\alpha\beta}{\gamma\delta}\left[\begin{matrix}-\gamma,-\delta,x+\alpha,x+\beta,1-y-v,x+y\\-\alpha,-\beta,x+\gamma,x+\delta,1-y,x+y+v\end{matrix}\right]_{0',N}.
\end{align*}
Applying Lemma~\ref{lem:cycl_sin} gives the first identity. For the second, we use Lemma~\ref{lem:local_sum} and argue as in the proof of~\cite[Theorem~2.26 (ii)]{ma3}.
\end{proof}

We define a function of $a$ by
\[
\sin_\calGC(a):=(N\sin(Na))_N.
\]
When considering the order, we henceforth interpret the symbol $\ZZ\left(\frac 1N\right)$ as the formal direct sum $\ZZ\frac 1N\oplus \ZZ$. Writing its elements in the form $m\frac 1N+n$, we denote the point with $m=n=0$ simply by $0$ and distinguish it from the point with $m=N,n=-1$, which we denote by $0'$. For $0\preceq\omega\in\ZZ\left(\frac 1N\right)$, we write
\[
[a]_{\omega,N}:=[a]_{\omega}\left(\frac 1N\right)
\]
and use notation such as $[a_1,\dots,a_r]_{\omega,N}:=[a_1]_{\omega,N}\cdots [a_r]_{\omega,N}$. If
\[
\Re(b_1+\cdots+b_r-a_1-\cdots-a_r)> 1,\quad |w|=1,
\]
we define
\begin{align*}
\GCHN{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{w,z}&:=\sum_{\substack{0\preceq \omega\prec 0'\\\omega\in\ZZ\left(\frac 1N\right)}}\frac{[a_1,\dots,a_r]_{\omega,N}}{[b_1,\dots,b_r]_{\omega,N}}w^nz^m\\
\GCFN{r+1}{r}{a_1,\dots,a_{r+1}}{b_1,\dots,b_r}{w,z}&:=\GCHN{r+1}{a_1,\dots,a_{r+1}}{b_1,\dots,b_r,1}{w,z}.
\end{align*}
In the second line, the condition on the real part applies to the full parameter lists on the right, including the last lower parameter. We write the corresponding families indexed by the positive integers $N$ as
\begin{align*}
\GCH{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{w,z}&=\left(\GCHN{r}{a_1,\dots,a_r}{b_1,\dots,b_r}{w,z}\right)_N\\
\GCF{r+1}{r}{a_1,\dots,a_{r+1}}{b_1,\dots,b_r}{w,z}&=\left(\GCFN{r+1}{r}{a_1,\dots,a_{r+1}}{b_1,\dots,b_r}{w,z}\right)_N.
\end{align*}
When $w=1$, we omit $w$ from the notation. Letting $\tau\to i\infty$ in Theorem~\ref{thm:cycl_t-ohno-zagier} gives the following result.
\begin{Cor}\label{cor:cycl_t-ohno-zagier}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad\alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
Then in the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Phi_{\calGC}^t(u,v,w|x,y)\\
&=\frac{\alpha\beta\sin_{\calGC}\pi\gamma\sin_{\calGC}\pi\delta\sin_{\calGC}\pi(x+\alpha)\sin_{\calGC}\pi(x+\beta)\sin_{\calGC}\pi(y+v)\sin_{\calGC}\pi(x+y)}{\gamma\delta\sin_{\calGC}\pi\alpha\sin_{\calGC}\pi\beta\sin_{\calGC}\pi(x+\gamma)\sin_{\calGC}\pi(x+\delta)\sin_{\calGC}\pi y\sin_{\calGC}\pi(x+y+v)}\\
&\Phi_{\calGC,0}^t(u,v,w|x,y)\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\GCH7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,1-y,x+y+v}1-1\right).
\end{align*}
\end{Cor}

For a positive integer $N$, define
\begin{align*}
\cot_{\calEC,N}(a)&:=\frac d{da}\ln\sin_{\calEC,N}(a)\\
\cot_\calEC(a)&:=(\cot_{\calEC,N}(a))_N=(N\cot_\calG(Na)(N\tau))_N.
\end{align*}
Put $\Phi_{\calEC}:=\Phi_{\calEC}^0, \Phi_{\calEC,0}:=\Phi_{\calEC,0}^0, \Phi_{\calEC,0}^\star:=\Phi_{\calEC,0}^1$.
\begin{Thm}\label{thm:cycl_li}
Suppose that $\alpha+\beta=u+v,\alpha\beta=w$. Then in the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\frac{u\Phi_{\calEC,0}(u,v,w|x,y)}{\Phi_\calEC(u,v,w|x,y)}-\frac{v\Phi_{\calEC,0}(v,u,w|y,x)}{\Phi_{\calEC}(v,u,w|y,x)}\\
&=\frac{v-u}{uv-w}-\pi(\cot_{\calEC}\pi(u-\alpha)+\cot_{\calEC}\pi(u-\beta)\\
&\qquad\qquad{}-\cot_{\calEC}\pi(x+u)+\cot_{\calEC}\pi x+\cot_{\calEC}\pi(y+v)-\cot_{\calEC}\pi y)\\
&u\Phi_{\calEC,0}^\star(-u,v,-w|x,y)-v\Phi_{\calEC,0}^\star(-v,u,-w|1-x-y,y)\\
&=\frac{v-u}{uv-w}-\pi(\cot_{\calEC}\pi(u-\alpha)+\cot_{\calEC}\pi(u-\beta)\\
&\qquad\qquad{}+\cot_{\calEC}\pi(x-u)-\cot_{\calEC}\pi x+\cot_{\calEC}\pi(x+y+v)-\cot_{\calEC}\pi(x+y)).
\end{align*}
\end{Thm}

\begin{proof}
The first identity follows as in the proof of~\cite[Theorem~3.24 (i)]{ma3}. For the second, we argue as in the proof of~\cite[Theorem~3.24 (ii)]{ma3} or in the proof of Theorem~4.22~(ii) of that paper.
\end{proof}

We define a function of $a$ by
\begin{align*}
\cot_\calGC(a)&:=(N\cot(Na))_N.
\end{align*}
Put $\Phi_{\calGC}:=\Phi_{\calGC}^0, \Phi_{\calGC,0}:=\Phi_{\calGC,0}^0, \Phi_{\calGC,0}^\star:=\Phi_{\calGC,0}^1$. Letting $\tau\to i\infty$ in Theorem~\ref{thm:cycl_li} gives the following result.
\begin{Cor}\label{cor:cycl_li}
Suppose that $\alpha+\beta=u+v,\alpha\beta=w$. Then in the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\frac{u\Phi_{\calGC,0}(u,v,w|x,y)}{\Phi_\calGC(u,v,w|x,y)}-\frac{v\Phi_{\calGC,0}(v,u,w|y,x)}{\Phi_{\calGC}(v,u,w|y,x)}\\
&=\frac{v-u}{uv-w}-\pi(\cot_{\calGC}\pi(u-\alpha)+\cot_{\calGC}\pi(u-\beta)\\
&\qquad\qquad{}-\cot_{\calGC}\pi(x+u)+\cot_{\calGC}\pi x+\cot_{\calGC}\pi(y+v)-\cot_{\calGC}\pi y)\\
&u\Phi_{\calGC,0}^\star(-u,v,-w|x,y)-v\Phi_{\calGC,0}^\star(-v,u,-w|1-x-y,y)\\
&=\frac{v-u}{uv-w}-\pi(\cot_{\calGC}\pi(u-\alpha)+\cot_{\calGC}\pi(u-\beta)\\
&\qquad\qquad{}+\cot_{\calGC}\pi(x-u)-\cot_{\calGC}\pi x+\cot_{\calGC}\pi(x+y+v)-\cot_{\calGC}\pi(x+y)).
\end{align*}
\end{Cor}
\subsection{Sum formula}\label{subsec:cycl_sum}
Put $\Phi_{\calEC,N}:=\Phi_{\calEC,N}^0$. For positive integers $i,r,k$ satisfying $1\leq i\leq r<k$, let $I_i(k,r)$ denote the set of all indices of weight $k$ and depth $r$ whose $i$th component is at least $2$. We also write $I(k,r)$ for the set of all indices of weight $k$ and depth $r$. In the ring of formal power series in $u,v,w$, define
\begin{align*}
\Psi_{\calEC,N}(u,v|x,y)&:=\sum_{0\leq r\leq k}u^{k-r}v^r\sum_{\bk\in I(k,r)}\xi_{\calEC,N}(\bk|x,y)\\
\Psi_{\calEC,N}(u,v,w|x,y)&:=\sum_{1\leq i\leq r<k}u^{k-r-1}v^{i-1}w^{r-i}\sum_{\bk\in I_i(k,r)}\xi_{\calEC,N}(\bk|x,y)
\end{align*}
and write the corresponding families as
\begin{align*}
\Psi_{\calEC}(u,v|x,y)&:=(\Psi_{\calEC,N}(u,v|x,y))_N\\
\Psi_{\calEC}(u,v,w|x,y)&:=(\Psi_{\calEC,N}(u,v,w|x,y))_N.
\end{align*}
\begin{Thm}\label{thm:i-adm_hyp}
Let $u,v,w$ be indeterminates.
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v$ we have
\begin{align*}
\Psi_{\calEC}(u,v|x,y)&=\frac{u\sin_{\calEC}\pi(u-v)\sin_{\calEC}\pi(x+u)\sin_{\calEC}\pi(y+v)\sin_{\calEC}\pi(x+y)}{(u-v)\sin_{\calEC}\pi u\sin_{\calEC}\pi(x+u-v)\sin_{\calEC}\pi y\sin_{\calEC}\pi(x+y+v)}.
\end{align*}
\item Let $N$ be a positive integer. Then in the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Psi_{\calEC,N}(u,v,w|x,y)\\
&=\Psi_{\calEC,N}(u,w|x,y)\Biggl(-\frac 1{x(x+u-v)}\\
&\qquad{}+\frac 1{v-u}\sum_{\substack{0\prec \omega\prec 0'\\\omega\in\ZZ\left(\tau,\frac 1N\right)}}\frac{2\omega+x}{\omega(\omega+x)}\left[\begin{matrix}v-u,1-y-v,x+u-w,x+y+w\\1+x+u-v,x+y+v,1-u+w,1-y-w\end{matrix}\right]_{\omega,N}\Biggr).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
Part (i) follows by specializing the first identity of Theorem~\ref{thm:cycl_t-ohno-zagier} at $t=0, w=uv$. To prove (ii), we use Lemma~\ref{lem:local_sum} and argue as in the proof of~\cite[Theorem~3.25 (ii)]{ma3}.
\end{proof}

Define the following functions of $a$
\begin{align*}
\psi_{\calEC,N}(a)(\tau)&:=\psi_\calG(a)-\frac{\pi}{N}\sum_{j=1}^{N-1}j\cot_\calG\left(\pi\left(a-\frac jN\right)\right)(\tau)\\
\psi_{\calEC}(a)&:=(\psi_{\calEC,N}(a))_N.
\end{align*}
We next give Eisenstein analogues of the multiplication formulas for the gamma, digamma, and trigonometric functions.
\begin{Prop}\label{prop:multiplication}
The following identities hold.
\begin{enumerate}[(i)]
\item For every positive integer $n$, we have
\begin{align*}
\prod_{j=0}^{n-1}\Gamma_\calG\left(a+\frac jn\right)&=n^{1-na}\left(\prod_{j=1}^{n-1}\Gamma_\calG\left(\frac jn\right)\right)\Gamma_\calG(na)(n\tau)\\
\sum_{j=0}^{n-1}\psi_\calG\left(a+\frac jn\right)&=n\psi_\calG(na)(n\tau)-n\ln n.
\end{align*}
\item For every positive integer $n$, we have
\begin{align*}
\prod_{j=0}^{n-1}\sin_\calG\pi\left(a+\frac jn\right)&=\frac 1n\left(\prod_{j=1}^{n-1}\sin_\calG\frac{\pi j}n\right)\sin_\calG(\pi na)(n\tau)\\
\sum_{j=0}^{n-1}\cot_\calG\pi\left(a+\frac jn\right)&=n\cot_\calG(\pi na)(n\tau).
\end{align*}
\end{enumerate}
\end{Prop}

\begin{proof}
We prove the first identity in (i). With $q=e^{2\pi i\tau}$, the definition gives
\[
\prod_{j=0}^{n-1}\Gamma_\calG\left(a+\frac jn\right)=\prod_{j=0}^{n-1}\Gamma\left(a+\frac jn\right)\frac{(q;q)_{\infty}}{(e^{2\pi i\left(a+\frac jn\right)}q;q)_{\infty}}.
\]
The classical multiplication formula for the gamma function gives
\[
\prod_{j=0}^{n-1}\Gamma\left(a+\frac jn\right)=n^{1-na}\left(\prod_{j=1}^{n-1}\Gamma\left(\frac jn\right)\right)\Gamma(na)
\]
and the properties of $q$-shifted factorials give
\[
\prod_{j=0}^{n-1}\frac{(q;q)_{\infty}}{(e^{2\pi i\left(a+\frac jn\right)}q;q)_{\infty}}=\frac{(q;q)_{\infty}^n}{(e^{2\pi ina}q^n;q^n)_{\infty}}=\left(\prod_{j=1}^{n-1}\frac{(q;q)_{\infty}}{(e^{\frac{2\pi ij}{n}}q;q)_{\infty}}\right)\frac{(q^n;q^n)_{\infty}}{(e^{2\pi ian}q^n;q^n)_{\infty}}.
\]
Combining these formulas gives
\begin{align*}
\prod_{j=0}^{n-1}\Gamma_\calG\left(a+\frac jn\right)&=n^{1-na}\left(\prod_{j=1}^{n-1}\Gamma\left(\frac jn\right)\right)\Gamma(na)\left(\prod_{j=1}^{n-1}\frac{(q;q)_{\infty}}{(e^{\frac{2\pi ij}{n}}q;q)_{\infty}}\right)\frac{(q^n;q^n)_{\infty}}{(e^{2\pi ian}q^n;q^n)_{\infty}}\\
&=n^{1-na}\left(\prod_{j=1}^{n-1}\Gamma_\calG\left(\frac jn\right)\right)\Gamma_\calG(na)(n\tau),
\end{align*}
as desired. Taking the logarithmic derivative of the first identity in (i) gives the second. To prove the first identity in (ii), multiply the first identity in (i) by the one obtained from it by the substitution $a\mapsto \frac 1n-a$ and simplify using the reflection formula
\[
\Gamma_\calG(a)\Gamma_\calG(1-a)=\frac{\pi}{\sin_\calG \pi a}.
\]
The second identity in (ii) follows by logarithmic differentiation.
\end{proof}

The family of functions defined just before the multiplication formulas satisfies the following identities.
\begin{Prop}\label{prop:cycl_digamma}
For a complex number $a$, we have
\begin{align*}
\psi_{\calEC}(a+1)-\psi_{\calEC}(a)&=\frac 1a\\
\psi_{\calEC}(1-a)-\psi_{\calEC}(a)&=\pi\cot_{\calEC}\pi a.
\end{align*}
\end{Prop}

\begin{proof}
Taking the logarithmic derivative of $\Gamma_\calG(a+1)=a\Gamma_\calG(a)$, we obtain
\[
\psi_{\calG}(a+1)=\psi_{\calG}(a)+\frac 1a.
\]
The first identity now follows since $\cot_\calG$ has period $\pi$. To prove the second identity, we use
\[
\psi_{\calG}(1-a)-\psi_{\calG}(a)=\pi\cot_{\calG}\pi a,\quad \cot_\calG\pi(1-a)=-\cot_\calG\pi a
\]
to obtain
\begin{align*}
\psi_{\calEC,N}(1-a)-\psi_{\calEC,N}(a)&=\pi\cot_{\calG}\pi a+\frac{\pi}{N}\sum_{j=1}^{N-1}j\cot_\calG\pi\left(a-\frac jN\right)+\frac{\pi}{N}\sum_{j=1}^{N-1}j\cot_\calG\pi\left(a+\frac jN\right)\\
&=\pi\sum_{j=0}^{N-1}\cot_\calG\pi\left(a+\frac jN\right).
\end{align*}
The last equality follows by reindexing the first sum via $j\mapsto N-j$. Applying the second identity in Proposition~\ref{prop:multiplication}~(ii) to the last expression gives the desired identity.
\end{proof}

For $0\preceq \Omega=l\sigma+m\tau+n\in\ZZ(\tau,\sigma)$, put $p=e^{2\pi i\sigma},q=e^{2\pi i\tau}$ and define
\[
[a]_{\Omega}:=(a)_{\Omega}\frac{(e^{2\pi ia}q;q)_{\infty}}{(e^{2\pi ia}p^lq^{m+1};q)_{\infty}}(e^{2\pi ia}p;p,q)_l.
\]
The discussion following Lemma~\ref{lem:shifted_fac} shows that if $b_1+\cdots+b_r-a_1-\cdots-a_r\in\ZZ$, then
\[
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\Omega}=\frac{[a_1]_{\Omega}\cdots[a_r]_{\Omega}}{[b_1]_{\Omega}\cdots[b_r]_{\Omega}}.
\]

\begin{Lem}\label{lem:cycl_diff}
If $\Omega=N\sigma-1$, then
\begin{align*}
\frac 1N\left.\frac{d}{d\sigma}\ln[a]_{\Omega}\right|_{\sigma=\frac 1N}&=\psi_{\calEC,N}(1-a)+\frac{N+1}2\pi i\\
\frac 1N\left.\frac{d}{d\sigma}\ln[a-\Omega]_{\Omega}\right|_{\sigma=\frac 1N}&=\psi_{\calEC,N}(a)-\frac{N-1}2\pi i.
\end{align*}
\end{Lem}

\begin{proof}
Let $\epsilon\in\{0,1\}$. By definition,
\[
[a-\epsilon\Omega]_{\Omega}=\frac{\Gamma_\calG(a+(1-\epsilon)\Omega)}{\Gamma_\calG(a-\epsilon\Omega)}\prod_{j=1}^N\theta(e^{2\pi i(a+j\sigma-\epsilon\Omega)};q).
\]
Now
\[
\frac{d}{da}\ln \theta(e^{2\pi ia};q)=\pi\cot_\calG\pi a+\pi i.
\]
Taking the logarithmic derivative of the entire product in the first display of this proof with respect to $\sigma$, using this identity, and setting $\sigma=\frac 1N$, we obtain
\[
\frac 1N\left.\frac{d}{d\sigma}\ln[a-\epsilon\Omega]_{\Omega}\right|_{\sigma=\frac 1N}=\psi_\calG(a)+\sum_{j=1}^N\left(\frac jN-\epsilon\right)\left(\pi\cot_\calG\pi\left(a+\frac jN\right)+\pi i\right).
\]
When $\epsilon=1$, reindexing the sum via $j\mapsto N-j$ shows that the right-hand side is
\[
\psi_{\calEC,N}(a)-\frac{N-1}2\pi i.
\]
When $\epsilon=0$, we again reindex via $j\mapsto N-j$. By the second identity in Proposition~\ref{prop:multiplication}~(ii) and the second identity in Proposition~\ref{prop:cycl_digamma}, we have
\begin{align*}
\sum_{j=1}^N\frac jN\left(\pi\cot_\calG\pi\left(a+\frac jN\right)+\pi i\right)&=\sum_{j=0}^{N-1}\pi\cot_\calG\pi\left(a-\frac jN\right)-\frac{\pi}{N}\sum_{j=0}^{N-1}j\cot_\calG\pi\left(a-\frac jN\right)+\frac{N+1}2\pi i\\
&=\pi N\cot_\calG\pi\left(Na\right)(N\tau)-\frac{\pi}{N}\sum_{j=1}^{N-1}j\cot_\calG\pi\left(a-\frac jN\right)+\frac{N+1}2\pi i\\
&=\psi_{\calEC,N}(1-a)-\psi_{\calEC,N}(a)-\frac{\pi}{N}\sum_{j=1}^{N-1}j\cot_\calG\pi\left(a-\frac jN\right)+\frac{N+1}2\pi i.
\end{align*}
Substituting this expression and simplifying, we obtain the desired identity.
\end{proof}

\begin{Lem}\label{lem:cycl_dougall}
Suppose that $1+2a=c+d+e+f$. Then
\begin{align*}
&\sum_{\substack{0\prec\omega\prec0'\\\omega\in\ZZ\left(\tau,\frac 1N\right)}}\frac{2\omega+a}{\omega(\omega+a)}\left[\begin{matrix}c,d,e,f\\1+a-c,1+a-d,1+a-e,1+a-f\end{matrix}\right]_{\omega,N}\\
&=\psi_{\calEC,N}(1+a-c)+\psi_{\calEC,N}(1+a-d)+\psi_{\calEC,N}(1+a-e)+\psi_{\calEC,N}(f-a)\\
&\qquad-\psi_{\calEC,N}(1+a)-\psi_{\calEC,N}(1+a-c-d)-\psi_{\calEC,N}(1+a-c-e)-\psi_{\calEC,N}(1+a-d-e)\\
&\qquad+\frac{\sin_{\calEC,N}\pi c\sin_{\calEC,N}\pi d\sin_{\calEC,N}\pi e\sin_{\calEC,N}\pi f}{\sin_{\calEC,N}\pi(c-a)\sin_{\calEC,N}\pi(d-a)\sin_{\calEC,N}\pi(e-a)\sin_{\calEC,N}\pi(f-a)}\\*
&\qquad\cdot\bigg(\psi_{\calEC,N}(1-a)-\psi_{\calEC,N}(1-c)-\psi_{\calEC,N}(1-d)-\psi_{\calEC,N}(1-e)-\psi_{\calEC,N}(f)\\
&\qquad\qquad+\psi_{\calEC,N}(1+a-c-d)+\psi_{\calEC,N}(1+a-c-e)+\psi_{\calEC,N}(1+a-d-e)\bigg).
\end{align*}
\end{Lem}

\begin{proof}
In Theorem~\ref{thm:ellip_dougall}, rename $b$ as $f$ and then make the substitutions $a\mapsto a-\Omega,f\mapsto f-\Omega$. Separating out the terms with $\omega=0,\Omega$, we obtain
\begin{align*}
&\sum_{\substack{0\prec\omega\prec \Omega\\\omega\in\ZZ(\tau,\sigma)}}\frac{2\omega+a-\Omega}{a-\Omega}\left[\begin{matrix}a-\Omega,c,d,e,f-\Omega,-\Omega\\1,1+a-c-\Omega,1+a-d-\Omega,1+a-e-\Omega,1+a-f,1+a\end{matrix}\right]_{\omega}\\
&=\left[\begin{matrix}1+a-\Omega,1+a-c-d-\Omega,1+a-c-e-\Omega,1+a-d-e-\Omega\\1+a-c-\Omega,1+a-d-\Omega,1+a-e-\Omega,f-a-\Omega\end{matrix}\right]_{\Omega}\\
&\qquad-\frac{a+\Omega}{a-\Omega}\left[\begin{matrix}a-\Omega,c,d,e,f-\Omega,-\Omega\\1,1+a-c-\Omega,1+a-d-\Omega,1+a-e-\Omega,1+a-f,1+a\end{matrix}\right]_{\Omega}-1.
\end{align*}
Divide both sides by $-\Omega$, set $\Omega=N\sigma-1$, and then let $\sigma\to \frac 1N$. This gives
\begin{align*}
&\sum_{\substack{0\prec\omega\prec 0'\\\omega\in\ZZ\left(\tau,\frac 1N\right)}}\frac{2\omega+a}{\omega(\omega+a)}\left[\begin{matrix}c,d,e,f\\1+a-c,1+a-d,1+a-e,1+a-f\end{matrix}\right]_{\omega,N}\\
&=-\frac 1N\left.\frac{d}{d\sigma}\left[\begin{matrix}1+a-\Omega,1+a-c-d-\Omega,1+a-c-e-\Omega,1+a-d-e-\Omega\\1+a-c-\Omega,1+a-d-\Omega,1+a-e-\Omega,f-a-\Omega\end{matrix}\right]_{\Omega}\right|_{\sigma=\frac 1N}\\
&\qquad+\frac 1N\left.\frac{d}{d\sigma}\frac{a+\Omega}{a-\Omega}\left[\begin{matrix}a-\Omega,c,d,e,f-\Omega,-\Omega\\1,1+a-c-\Omega,1+a-d-\Omega,1+a-e-\Omega,1+a-f,1+a\end{matrix}\right]_{\Omega}\right|_{\sigma=\frac 1N}.
\end{align*}
In the last term, we first combine the two exceptional factors. For $\Omega=N\sigma-1$, the product formula in the proof of Lemma~\ref{lem:cycl_diff}, the reflection formula and $\theta(z^{-1};q)=-z^{-1}\theta(z;q)$ give, by continuation,
\[
\frac{[-\Omega]_\Omega}{[1]_\Omega}
=(-1)^N e^{-\pi i\Omega}p^{-\frac{N(N-1)}2}
=-e^{-\pi iN\Omega},\qquad p=e^{2\pi i\sigma}.
\]
The logarithmic derivative of this ratio with respect to $\sigma$, divided by $N$, is $-N\pi i$. We apply Lemma~\ref{lem:cycl_diff} to the remaining factors and simplify using the first identity in Proposition~\ref{prop:cycl_digamma} to obtain the desired identity.
\end{proof}

Using Theorem~\ref{thm:i-adm_hyp} and Lemma~\ref{lem:cycl_dougall}, we obtain the following theorem by the same argument as in the proof of~\cite[Theorem~3.27]{ma3}.
\begin{Thm}\label{thm:i-adm}
In the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Psi_{\calEC}(u,v,w|x,y)\\
&=\frac{\Psi_{\calEC}(u,w|x,y)}{v-u}\bigg(\psi_{\calEC}(u-w)+\psi_{\calEC}(x+u-v)+\psi_{\calEC}(x+y+v)+\psi_{\calEC}(1-y-w)\\
&\qquad\qquad-\psi_{\calEC}(x)-\psi_{\calEC}(x+y+u)-\psi_{\calEC}(1-y+u-v-w)-\psi_{\calEC}(v-w)\bigg)\\
&\qquad+\frac{\Psi_{\calEC}(u,v|x,y)}{w-u}\bigg(\psi_{\calEC}(1-x)-\psi_{\calEC}(1+u-v)-\psi_{\calEC}(y+v)-\psi_{\calEC}(1-x-y-w)\\
&\qquad\qquad-\psi_{\calEC}(x+u-w)+\psi_{\calEC}(x+y+u)+\psi_{\calEC}(1-y+u-v-w)+\psi_{\calEC}(v-w)\bigg).
\end{align*}
\end{Thm}

In the ring of formal power series in $u,v,w$, define
\begin{align*}
\Psi_{\calGC,N}(u,v|x,y)&:=\sum_{0\leq r\leq k}u^{k-r}v^r\sum_{\bk\in I(k,r)}\xi_{\calGC,N}(\bk|x,y)\\
\Psi_{\calGC,N}(u,v,w|x,y)&:=\sum_{1\leq i\leq r<k}u^{k-r-1}v^{i-1}w^{r-i}\sum_{\bk\in I_i(k,r)}\xi_{\calGC,N}(\bk|x,y)
\end{align*}
and write the corresponding families as
\begin{align*}
\Psi_{\calGC}(u,v|x,y)&:=(\Psi_{\calGC,N}(u,v|x,y))_N\\
\Psi_{\calGC}(u,v,w|x,y)&:=(\Psi_{\calGC,N}(u,v,w|x,y))_N.
\end{align*}
Let $\psi$ denote the digamma function. For a positive integer $N$, set
\begin{align*}
\psi_{\calGC,N}(a):=\psi(a)-\frac{\pi}{N}\sum_{j=1}^{N-1}j\cot\pi\left(a-\frac jN\right)
\end{align*}
and write the corresponding family as
\[
\psi_{\calGC}(a):=(\psi_{\calGC,N}(a))_N.
\]
Letting $\tau\to i\infty$ in Theorem~\ref{thm:i-adm} gives the following result.
\begin{Cor}\label{cor:i-adm}
In the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Psi_{\calGC}(u,v,w|x,y)\\
&=\frac{\Psi_{\calGC}(u,w|x,y)}{v-u}\bigg(\psi_{\calGC}(u-w)+\psi_{\calGC}(x+u-v)+\psi_{\calGC}(x+y+v)+\psi_{\calGC}(1-y-w)\\
&\qquad\qquad-\psi_{\calGC}(x)-\psi_{\calGC}(x+y+u)-\psi_{\calGC}(1-y+u-v-w)-\psi_{\calGC}(v-w)\bigg)\\
&\qquad+\frac{\Psi_{\calGC}(u,v|x,y)}{w-u}\bigg(\psi_{\calGC}(1-x)-\psi_{\calGC}(1+u-v)-\psi_{\calGC}(y+v)-\psi_{\calGC}(1-x-y-w)\\
&\qquad\qquad-\psi_{\calGC}(x+u-w)+\psi_{\calGC}(x+y+u)+\psi_{\calGC}(1-y+u-v-w)+\psi_{\calGC}(v-w)\bigg).
\end{align*}
\end{Cor}
\section{Two-variable symmetric analogues}\label{sec:sym}
In this section we focus on the properties of the two-variable symmetric analogue $\xi_{\calGRS}(\bk|x,y)$.

\subsection{A Kaneko--Xu--Yamamoto-type identity}\label{subsec:sym_kxy}

For an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\xi_{\calGRS}(\bk|x,y;u,v)&=\sum_{i=0}^r\zeta_\calG(k_1,\dots,k_i|\calX_{x,y}^+;u)\zeta_{\calG,-\infty\tau,0}(k_{i+1},\dots,k_r|\calX_{x,y}^+;-v)\\
\xi_{\calGRS}^\vee(\bk|x,y;u,v)&=(-1)^{\wt(\bk)}\sum_{i=0}^r\zeta_\calG(k_r,\dots,k_{i+1}|\calX_{x,y}^\vee;v)\zeta_{\calG,-\infty\tau,0}(k_i,\dots,k_1|\calX_{x,y}^\vee;-u).
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$, the two series can be written as
\begin{align*}
\xi_{\calGRS}(\bk|x,y;u,v)&=\sum_{\substack{0\prec\omega_1\triangleleft\cdots\triangleleft\omega_r\prec-u-v\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^+(\tau,1-u-v)}}\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+u)^{k_i}}\\
\xi_{\calGRS}^\vee(\bk|x,y;u,v)&=(-1)^{\wt(\bk)}\sum_{\substack{0\prec\omega_r\triangleleft\cdots\triangleleft\omega_1\prec-u-v\\\omega_1,\dots,\omega_r\in\ZZ_{x,y}^\vee(\tau,1-u-v)}}\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+v)^{k_i}}.
\end{align*}
Put $Z_{\calGRS}^{\vee}:=Z_{\calEC,1}^{\vee}$. We have the following lemma.
\begin{Lem}\label{lem:vee_boundary}
For a nonempty index $\bk$, we have
\begin{align*}
Z_{\calGRS}^{\vee}(1;\bk|x,y;u,v)&=(-1)^{\wt(\bk)+1}D_{u,v,1}(0,-u-v)\xi_{\calGRS}^{\vee}\left(\frac 1{1+Yu}\overleftarrow{\bk_{\up}}\bigg|x,y;u,v\right).
\end{align*}
For an arbitrary index $\bk$, we also have
\begin{align*}
\sum_{0\leq j}(-v)^jZ_{\calGRS}^\vee(\bk,j+1;1|x,y;u,v)&=\frac{D_{u,v,1}(-u-v-1+x+y,1-x-y)}{(1-x-y+v)^2}\xi_{\calGRS}(\bk|x,y;u,v).
\end{align*}
\end{Lem}

\begin{proof}
We begin with the first identity. Setting $\omega=x, N=1$ in the first identity of Lemma~\ref{lem:vee_transport} gives
\begin{align*}
\sum_{\substack{0\prec j\prec -u-v\\j\in\ZZ_{x,y}^+(\tau,1-u-v)}}\frac{\epsilon_1(j)}{j+u}D_{u,v,1}(j,\nu)=\frac{\epsilon_2(\nu)}{\nu+v}D_{u,v,1}(x,\nu).
\end{align*}
If $\nu\in\ZZ^{1-x-y}(\tau,1-u-v)\sqcup\ZZ^{1-x}(\tau,1-u-v)$ in this identity, the definition of the connector and Lemma~\ref{lem:vee_nu_product} give the expansion
\begin{align*}
D_{u,v,1}(x,\nu)=D_{u,v,1}(0,-u-v)\sum_{0\leq m}u^m\sum_{\substack{\nu\triangleleft j_1\triangleleft\cdots\triangleleft j_m\prec-u-v\\j_1,\dots,j_m\in\ZZ_{x,y}^{\vee}(\tau,1-u-v)}}\prod_{i=1}^m\frac{\epsilon_1(j_i)}{j_i+v}.
\end{align*}
Thus, for $\bk=(k_1,\dots,k_r)$, we obtain
\begin{align*}
&Z_{\calGRS}^{\vee}(1;\bk|x,y;u,v)\\
&=D_{u,v,1}(0,-u-v)\sum_{0\leq m}u^m\sum_{\substack{0\prec\nu_1\triangleleft\cdots\triangleleft\nu_r\triangleleft j_1\triangleleft\cdots\triangleleft j_m\prec-u-v\\\nu_1,\dots,\nu_r,j_1,\dots,j_m\in\ZZ_{x,y}^{\vee}(\tau,1-u-v)}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i+\delta_{i,r}}(\nu_i)}{(\nu_i+v)^{k_i+\delta_{i,r}}}\right)\prod_{i=1}^m\frac{\epsilon_1(j_i)}{j_i+v}\\
&=(-1)^{\wt(\bk)+1}D_{u,v,1}(0,-u-v)\sum_{0\leq m}(-u)^m\xi_\calGRS^\vee(\{1\}^m,\overleftarrow{\bk_{\up}}|x,y;u,v)\\
&=(-1)^{\wt(\bk)+1}D_{u,v,1}(0,-u-v)\xi_{\calGRS}^{\vee}\left(\frac 1{1+Yu}\overleftarrow{\bk_{\up}}\bigg|x,y;u,v\right).
\end{align*}
To prove the second identity, set $N=1,\nu=1-x-y$ in the second identity of Lemma~\ref{lem:vee_transport} and add the term with $j=1-x-y$ to obtain
\[
\sum_{\substack{0\prec j\prec-u-v\\j\in\ZZ_{x,y}^\vee(\tau,1-u-v)}}\frac{\epsilon_1(j)}{j+v}D_{u,v,1}(\omega,j)=\left(\frac{\epsilon_2(\omega)}{\omega+u}+\frac 1{1-x-y+v}\right)D_{u,v,1}(\omega,1-x-y).
\]
Denote the right-hand side by $B(\omega)$. We also have
\[
\sum_{0\leq j}(-v)^j\frac{\epsilon_{j+1}(\omega)}{(\omega+u)^{j+1}}=\begin{cases}
\frac 1{\omega+u+v},&\omega\in\ZZ(\tau,1-u-v)\\
\frac 1{\omega+u-v},&\omega\in\ZZ^x(\tau,1-u-v)\\
-\frac 1{\omega+u},&\omega\in\ZZ^{1-y}(\tau,1-u-v)\sqcup\ZZ^{x+y}(\tau,1-u-v)
\end{cases}.
\]
Write $a(\omega)$ for the right-hand side of this identity. Then for an index $\bk=(k_1,\dots,k_r)$ we have
\begin{align*}
\sum_{0\leq j}(-v)^jZ_{\calGRS}^\vee(\bk,j+1;1|x,y;u,v)&=\sum_{\substack{0\prec\omega_1\triangleleft\cdots\triangleleft\omega_r\triangleleft j\prec-u-v\\\omega_1,\dots,\omega_r,j\in\ZZ_{x,y}^+(\tau,1-u-v)}}\left(\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+u)^{k_i}}\right)a(j)B(j).
\end{align*}
For $j\in\ZZ(\tau,1-u-v), 0\preceq j\prec -u-v$, a case-by-case calculation gives
\begin{align*}
a(j+x)B(j+x)+a(j+1-y)B(j+1-y)&=0\\
a(j+x+y)B(j+x+y)+a(j+1)B(j+1)&=0,\qquad j\prec -u-v-1.
\end{align*}
Thus these terms cancel in pairs, leaving only the term at the last point $-u-v-1+x+y$. Hence
\begin{align*}
\sum_{\substack{\omega\triangleleft j\prec -u-v\\j\in\ZZ_{x,y}^+(\tau,1-u-v)}}a(j)B(j)&=a(-u-v-1+x+y)B(-u-v-1+x+y)\\
&=\frac 1{(1-x-y+v)^2}D_{u,v,1}(-u-v-1+x+y,1-x-y).
\end{align*}
Substitution gives the desired identity.
\end{proof}

\begin{Thm}\label{thm:vee_kxy}
For a nonempty index $\bk$ admissible at both ends, we have
\begin{align*}
&\xi_{\calGRS}(({}_{\down}\bk_{\down})^{\vee}|x,y;u,v)\\
&=\frac{\Gamma_\calG(1+u)^2\Gamma_\calG(1+v)^2\Gamma_\calG(y+v)\Gamma_\calG(1-y+u)\Gamma_\calG(2-2x-y+2v)\Gamma_\calG(2x+y+2u-1)}{\Gamma_\calG(1-x+2v)\Gamma_\calG(x+2u)\Gamma_\calG(1-x-y+v)^2\Gamma_\calG(x+y+u)^2\Gamma_\calG(2-2x-y+v)\Gamma_\calG(2x+y+u-1)}\\*
&\qquad\cdot\frac{\sin_{\calG}\pi(x+u-v)}{\sin_{\calG}\pi(2x+y+u-v)}(-1)^{\wt(\bk)+1}\sum_{0\leq n,m}(-u)^nv^m\xi_{\calGRS}^{\vee}\left(\{1\}^n,\bk,\{1\}^m\bigg|x,y;u,v\right).
\end{align*}
\end{Thm}

\begin{proof}
Applying the case $N=1$ of Proposition~\ref{prop:vee_transport} a total of $\wt(\bk)-2+j$ times gives
\[
Z_{\calGRS}^{\vee}(({}_{\down}\bk_{\down})^{\vee},j+1;1|x,y;u,v)=Z_{\calGRS}^{\vee}(1;\{1\}^j,\overleftarrow{{}_{\down}\bk}|x,y;u,v).
\]
Multiplying both sides by $(-v)^j$, summing over $j\geq 0$, and applying Lemma~\ref{lem:vee_boundary}, we obtain
\begin{align*}
&\frac{D_{u,v,1}(-u-v-1+x+y,1-x-y)}{(1-x-y+v)^2}\xi_{\calGRS}(({}_{\down}\bk_{\down})^{\vee}|x,y;u,v)\\
&=(-1)^{\wt(\bk)}D_{u,v,1}(0,-u-v)\xi_{\calGRS}^{\vee}\left(\frac 1{1+Yu}\bk\frac 1{1-Yv}\bigg|x,y;u,v\right).
\end{align*}
The explicit formula for the connector gives
\begin{align*}
&D_{u,v,1}(0,-u-v)\\
&=\prod_{\substack{0\prec j\prec-u-v\\j\in\ZZ(\tau,1-u-v)}}\frac{(j+u+v)(j+1-x-y+v)(j+2-2x-y+v)(j+1-x-u+v)}{(j+1-x-y+u+v)(j+v)(j+1-x+v)(j+2-2x-y-u+v)}\\
&=\frac{\begin{aligned}
&\Gamma_\calG(2-x-y+u+v)\Gamma_\calG(1+v)\Gamma_\calG(2-x+v)\Gamma_\calG(3-2x-y-u+v)\\*
&\qquad\cdot \Gamma_\calG(x+y)\Gamma_\calG(1+u)\Gamma_\calG(x+u)\Gamma_\calG(2x+y+2u-1)
\end{aligned}}{\begin{aligned}
&\Gamma_\calG(1+u+v)\Gamma_\calG(2-x-y+v)\Gamma_\calG(3-2x-y+v)\Gamma_\calG(2-x-u+v)\\*
&\qquad\cdot \Gamma_\calG(x+y+u)\Gamma_\calG(2x+y+u-1)\Gamma_\calG(x+2u)
\end{aligned}}\\
&D_{u,v,1}(-u-v-1+x+y,1-x-y)\\
&=\frac{(y+v)(2-2x-y+2v)(3-2x-y+2v)}{(1-x+2v)(2-x+2v)(2-2x-y+v)}D_{u,v,1}(-u-v-1,1)\\
&=\frac{(y+v)(2-2x-y+2v)(3-2x-y+2v)}{(1-x+2v)(2-x+2v)(2-2x-y+v)}\\*
&\qquad\cdot \prod_{\substack{0\preceq j\prec -u-v-1\\j\in\ZZ(\tau,1-u-v)}}\frac{(j+1+u)(j+1-y+u)(j+2x+y-2+u-v)(j+1+u+v)}{(j+x+u)(j+x+y+u)(j+x-1+u-v)(j+2-x-y+u+v)}\\
&=\frac{\begin{aligned}
&\Gamma_\calG(x+u)\Gamma_\calG(x+y+u)\Gamma_\calG(x-1+u-v)\Gamma_\calG(2-x-y+u+v)\\*
&\qquad\cdot \Gamma_\calG(2-x+v)\Gamma_\calG(2-x-y+v)\Gamma_\calG(1-x+2v)\Gamma_\calG(x+y)
\end{aligned}}{\begin{aligned}
&(2-2x-y+v)\Gamma_\calG(1+u)\Gamma_\calG(1-y+u)\Gamma_\calG(2x+y-2+u-v)\\*
&\qquad\cdot \Gamma_\calG(1+u+v)\Gamma_\calG(1+v)\Gamma_\calG(y+v)\Gamma_\calG(2-2x-y+2v)
\end{aligned}}.
\end{align*}
Simplifying by the reflection formula, we obtain
\begin{align*}
&\frac{(1-x-y+v)^2D_{u,v,1}(0,-u-v)}{D_{u,v,1}(-u-v-1+x+y,1-x-y)}\\
&=-\frac{\Gamma_\calG(1+u)^2\Gamma_\calG(1+v)^2\Gamma_\calG(y+v)\Gamma_\calG(1-y+u)\Gamma_\calG(2-2x-y+2v)\Gamma_\calG(2x+y+2u-1)}{\Gamma_\calG(1-x+2v)\Gamma_\calG(x+2u)\Gamma_\calG(1-x-y+v)^2\Gamma_\calG(x+y+u)^2\Gamma_\calG(2-2x-y+v)\Gamma_\calG(2x+y+u-1)}\\*
&\qquad\cdot \frac{\sin_{\calG}\pi(x+u-v)}{\sin_{\calG}\pi(2x+y+u-v)},
\end{align*}
which gives the desired identity.
\end{proof}

\subsection{Families of relations}\label{subsec:sym_relations}

For an index $\bk$, put
\begin{align*}
\xi_{\calGRS}^{\star}(\bk|x,y;u,v)&=\xi_{\calGRS}(\bk^\star|x,y;u,v)\\
\xi_{\calGRS}^{\vee,\star}(\bk|x,y;u,v)&=\xi_{\calGRS}^{\vee}(\bk^\star|x,y;u,v).
\end{align*}
We need the following lemma for the proof of the next theorem.
\begin{Lem}\label{lem:vee_reverse}
Let $\bk$ be a nonempty index admissible at both ends. Then in the ring of formal power series in $u,v$ we have
\begin{align*}
&\xi_{\calGRS}^{\vee,\star}\left(\frac 1{1+Yu}\bk\frac 1{1-Yv}\bigg|x,y;u,v\right)\\
&=(-1)^{\dep(\bk)}\frac{(2x+y-1+2u)(2x+y-1-v)}{(2x+y-1+u)(2x+y-1-2v)}\xi_{\calGRS}^{\vee}\left(\frac 1{1+Yv}\overleftarrow{\bk}\frac 1{1-Yu}\bigg|1-x-y,y;v,u\right).
\end{align*}
\end{Lem}

\begin{proof}
Let $\bk=(k_1,\dots,k_r)$ be a nonempty index admissible at both ends, and let $n,m$ be nonnegative integers. By definition,
\begin{align*}
&\xi_{\calGRS}^{\vee,\star}\left(\{1\}^n,\bk,\{1\}^m\bigg|x,y;u,v\right)\\
&=(-1)^{n+m+\wt(\bk)}\\*
&\qquad\cdot \sum_{\substack{0\prec b_m\trianglelefteq\cdots\trianglelefteq b_1\trianglelefteq \omega_r\trianglelefteq\cdots\trianglelefteq\omega_1\trianglelefteq a_n\trianglelefteq\cdots\trianglelefteq a_1\prec -u-v\\a_1,\dots,a_n,\omega_1,\dots,\omega_r,b_1,\dots,b_m\in\ZZ_{x,y}^{\vee}(\tau,1-u-v)}}\left(\prod_{i=1}^n\frac{\epsilon_1(a_i)}{a_i+v}\right)\left(\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+v)^{k_i}}\right)\prod_{i=1}^m\frac{\epsilon_1(b_i)}{b_i+v}\\
&=(-1)^{n+m+\wt(\bk)}\sum_{j=0}^{\min(1,n)}\frac{(-1)^j}{(1-2x-y-u)^j}\\*
&\qquad\cdot\sum_{\substack{0\prec b_m\trianglelefteq\cdots\trianglelefteq b_1\trianglelefteq \omega_r\trianglelefteq\cdots\trianglelefteq\omega_1\trianglelefteq a_n\trianglelefteq\cdots\trianglelefteq a_{j+1}\prec 1-2x-y-u-v\\a_{j+1},\dots,a_n,\omega_1,\dots,\omega_r,b_1,\dots,b_m\in\ZZ_{x,y}^{\vee}(\tau,1-u-v)}}\left(\prod_{i=j+1}^n\frac{\epsilon_1(a_i)}{a_i+v}\right)\left(\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+v)^{k_i}}\right)\prod_{i=1}^m\frac{\epsilon_1(b_i)}{b_i+v}\\
&=(-1)^{\wt(\bk)+r}\sum_{j=0}^{\min(1,n)}\frac{1}{(1-2x-y-u)^j}\\*
&\qquad\cdot \sum_{\substack{0\prec a_{j+1}\triangleleft\cdots\triangleleft a_n\triangleleft \omega_1\triangleleft\cdots\triangleleft\omega_r\triangleleft b_1\triangleleft\cdots\triangleleft b_m\prec 2x+y-1-u-v\\a_{j+1},\dots,a_n,\omega_1,\dots,\omega_r,b_1,\dots,b_m\in\ZZ_{1-x-y,y}^{\vee}(\tau,1-u-v)}}\left(\prod_{i=j+1}^n\frac{\epsilon_1(a_i)}{a_i+u}\right)\left(\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+u)^{k_i}}\right)\prod_{i=1}^m\frac{\epsilon_1(b_i)}{b_i+u}.
\end{align*}
The last equality follows by applying the substitution $\omega\mapsto -u-v-\omega$ to each summation variable. The boundary term has already been separated. Within each complete pair, we may interchange the points of the third and fourth components as in the proof of Proposition~\ref{prop:order_swap}, since only entries equal to $1$ contribute there. For an index $\bk=(k_1,\dots,k_r)$, put
\begin{align*}
f(\bk)&:=\sum_{\substack{0\prec \omega_1\triangleleft\cdots\triangleleft\omega_r\prec 2x+y-1-u-v\\\omega_1,\dots,\omega_r\in\ZZ_{1-x-y,y}^{\vee}(\tau,1-u-v)}}\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+u)^{k_i}}.
\end{align*}
In this notation, the identity for the star version becomes
\[
\xi_{\calGRS}^{\vee,\star}\left(\{1\}^n,\bk,\{1\}^m|x,y;u,v\right)=(-1)^{\wt(\bk)+\dep(\bk)}\sum_{j=0}^{\min(1,n)}\frac{1}{(1-2x-y-u)^j}f(\{1\}^{n-j},\bk,\{1\}^m).
\]
Passing to generating functions, we obtain
\begin{align*}
\xi_{\calGRS}^{\vee,\star}\left(\frac 1{1+Yu}\bk\frac 1{1-Yv}\bigg|x,y;u,v\right)&=(-1)^{\wt(\bk)+\dep(\bk)}\left(1+\frac u{2x+y-1+u}\right)f\left(\frac 1{1+Yu}\bk\frac 1{1-Yv}\right)\\
&=(-1)^{\wt(\bk)+\dep(\bk)}\frac{2x+y-1+2u}{2x+y-1+u}f\left(\frac 1{1+Yu}\bk\frac 1{1-Yv}\right).
\end{align*}
On the other hand, we have
\begin{align*}
&\xi_{\calGRS}^{\vee}\left(\{1\}^m,\overleftarrow{\bk},\{1\}^n\bigg|1-x-y,y;v,u\right)\\
&=(-1)^{\wt(\bk)+n+m}\sum_{\substack{0\prec a_1\triangleleft\cdots\triangleleft a_n\triangleleft \omega_1\triangleleft\cdots\triangleleft\omega_r\triangleleft b_1\triangleleft\cdots\triangleleft b_m\prec -u-v\\a_1,\dots,a_n,\omega_1,\dots,\omega_r,b_1,\dots,b_m\in\ZZ_{1-x-y,y}^{\vee}(\tau,1-u-v)}}\left(\prod_{i=1}^n\frac{\epsilon_1(a_i)}{a_i+u}\right)\left(\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+u)^{k_i}}\right)\prod_{i=1}^m\frac{\epsilon_1(b_i)}{b_i+u}\\
&=(-1)^{\wt(\bk)+n+m}\sum_{j=0}^{\min(1,m)}\frac{(-1)^j}{(2x+y-1-v)^j}\\*
&\qquad\cdot\sum_{\substack{0\prec a_1\triangleleft\cdots\triangleleft a_n\triangleleft \omega_1\triangleleft\cdots\triangleleft\omega_r\triangleleft b_1\triangleleft\cdots\triangleleft b_{m-j}\prec 2x+y-1-u-v\\a_1,\dots,a_n,\omega_1,\dots,\omega_r,b_1,\dots,b_{m-j}\in\ZZ_{1-x-y,y}^{\vee}(\tau,1-u-v)}}\left(\prod_{i=1}^n\frac{\epsilon_1(a_i)}{a_i+u}\right)\left(\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+u)^{k_i}}\right)\prod_{i=1}^{m-j}\frac{\epsilon_1(b_i)}{b_i+u}\\
&=(-1)^{\wt(\bk)+n+m}\sum_{j=0}^{\min(1,m)}\frac{(-1)^j}{(2x+y-1-v)^j}f(\{1\}^n,\bk,\{1\}^{m-j}).
\end{align*}
Passing to generating functions gives
\begin{align*}
\xi_{\calGRS}^{\vee}\left(\frac 1{1+Yv}\overleftarrow{\bk}\frac 1{1-Yu}\bigg|1-x-y,y;v,u\right)&=(-1)^{\wt(\bk)}\left(1-\frac v{2x+y-1-v}\right)f\left(\frac 1{1+Yu}\bk\frac 1{1-Yv}\right)\\
&=(-1)^{\wt(\bk)}\frac{2x+y-1-2v}{2x+y-1-v}f\left(\frac 1{1+Yu}\bk\frac 1{1-Yv}\right).
\end{align*}
Comparing the two generating function identities proves the lemma.
\end{proof}
In our earlier work~\cite[Theorem~5.17]{ma3}, we gave a two-variable generalization of the duality of Hirose--Kawamura~\cite[Theorem~1.4]{hk} for $(s,t)$-adic symmetric multiple zeta values. The following theorem is an Eisenstein analogue of that generalization.
\begin{Thm}[Duality]\label{thm:2var_sym_duality}
Let $\bk$ be a nonempty index. Then in the ring of formal power series in $u,v$ we have
\begin{align*}
&\sum_{0\leq n,m}u^n(-v)^m\xi_\calGRS^\star(\{1\}^n,\bk,\{1\}^m|x,y;u,v)\\
&=\frac{\sin_{\calG}\pi(x+u-v)}{\sin_{\calG}\pi(x+y+u-v)}\\*
&\qquad\cdot \frac{\Gamma_\calG(1-x-y+2v)\Gamma_\calG(1-x+v)^2\Gamma_\calG(x+y+2u)\Gamma_\calG(x+u)^2\Gamma_\calG(1-y+u)\Gamma_\calG(y+v)}{\Gamma_\calG(1-x-y+v)^2\Gamma_\calG(1-x+2v)\Gamma_\calG(x+y+u)^2\Gamma_\calG(x+2u)\Gamma_\calG(1-y+v)\Gamma_\calG(y+u)}\\*
&\qquad\cdot(-1)^{\wt(\bk)+1}\sum_{0\leq n,m}v^n(-u)^m\xi_\calGRS^\star(\{1\}^n,\overleftarrow{\bk}^{\vee},\{1\}^m|1-x-y,y;v,u).
\end{align*}
\end{Thm}

\begin{proof}
Let $\overline{\iota}$ be the automorphism of $\mathfrak{H}$ that interchanges $X,Y$. Set
\begin{align*}
&A(x,y;u,v)\\
&:=\frac{\Gamma_\calG(1+u)^2\Gamma_\calG(1+v)^2\Gamma_\calG(y+v)\Gamma_\calG(1-y+u)\Gamma_\calG(2-2x-y+2v)\Gamma_\calG(2x+y+2u-1)}{\Gamma_\calG(1-x+2v)\Gamma_\calG(x+2u)\Gamma_\calG(1-x-y+v)^2\Gamma_\calG(x+y+u)^2\Gamma_\calG(2-2x-y+v)\Gamma_\calG(2x+y+u-1)}\\*
&\qquad\cdot \frac{\sin_{\calG}\pi(x+u-v)}{\sin_{\calG}\pi(2x+y+u-v)}.
\end{align*}
Let $w$ be a word in $\mathfrak{H}$. First, Theorem~\ref{thm:vee_kxy} gives
\begin{align*}
&\xi_{\calGRS}\left(Y\frac 1{1-(X+Y)u}w\frac 1{1+(X+Y)v}\bigg|x,y;u,v\right)\\
&=\xi_{\calGRS}\left(\left(Y\frac 1{1-(X+Y)u}\overline{\iota}(w)\frac 1{1+(X+Y)v}\right)^{\vee}\bigg|x,y;u,v\right)\\
&=(-1)^{\wt(w)+1}A(x,y;u,v)\xi_{\calGRS}^{\vee}\left(\frac 1{1+Yu}YX\frac 1{1+(X+Y)u}\overline{\iota}(w)\frac 1{1-(X+Y)v}X\frac 1{1-Yv}\bigg|x,y;u,v\right).
\end{align*}
Let $\overline{S}$ be the automorphism of $\mathfrak{H}$ determined by $\overline{S}(X)=X, \overline{S}(Y)=X+Y$. By Lemma~\ref{lem:vee_reverse},
\begin{align*}
&\xi_{\calGRS}^{\vee}\left(\frac 1{1+Yu}YX\frac 1{1+(X+Y)u}\overline{\iota}(w)\frac 1{1-(X+Y)v}X\frac 1{1-Yv}\bigg|x,y;u,v\right)\\
&=\xi_{\calGRS}^{\vee,\star}\left(Y\frac 1{1+(Y-X)u}X\frac 1{1+Yu}\overline{S}^{-1}(\overline{\iota}(w))\frac 1{1-Yv}X\frac 1{1-(Y-X)v}\bigg|x,y;u,v\right)\\
&=\xi_{\calGRS}^{\vee,\star}\left(\frac 1{1+Yu}YX\frac 1{1+(Y-X)u}\overline{S}^{-1}(\overline{\iota}(w))\frac 1{1-(Y-X)v}X\frac 1{1-Yv}\bigg|x,y;u,v\right)\\
&=(-1)^{\wt(w)+1}\frac{(2x+y-1+2u)(2x+y-1-v)}{(2x+y-1+u)(2x+y-1-2v)}\\*
&\qquad\cdot\xi_{\calGRS}^{\vee}\left(\frac 1{1+Yv}YX\frac 1{1+(Y+X)v}\iota(\phi(w))\frac 1{1-(Y+X)u}X\frac 1{1-Yu}\bigg| 1-x-y,y;v,u\right).
\end{align*}
Applying Theorem~\ref{thm:vee_kxy} again and substituting the result into the first identity, we obtain
\begin{align*}
&\xi_{\calGRS}\left(Y\frac 1{1-(X+Y)u}w\frac 1{1+(X+Y)v}\bigg|x,y;u,v\right)\\
&=(-1)^{\wt(w)+1}\frac{A(x,y;u,v)}{A(1-x-y,y;v,u)}\frac{(2x+y-1+2u)(2x+y-1-v)}{(2x+y-1+u)(2x+y-1-2v)}\\*
&\qquad\cdot\xi_{\calGRS}\left(\left(Y\frac 1{1-(X+Y)v}\iota(\phi(w))\frac 1{1+(X+Y)u}\right)^\vee\bigg|1-x-y,y;v,u\right)\\
&=(-1)^{\wt(w)+1}\frac{A(x,y;u,v)}{A(1-x-y,y;v,u)}\frac{(2x+y-1+2u)(2x+y-1-v)}{(2x+y-1+u)(2x+y-1-2v)}\\*
&\qquad\cdot\xi_{\calGRS}\left(Y\frac 1{1-(X+Y)v}\overline{\phi}(w)\frac 1{1+(X+Y)u}\bigg|1-x-y,y;v,u\right).
\end{align*}
Here $\overline{\phi}$ denotes the anti-automorphism of $\mathfrak{H}$ satisfying $\overline{\phi}(w)=\phi(w)$ for $w\in\{X,Y\}$. By linearity, we may apply the preceding identity to a linear combination of words of the same weight. We now take
\[
w=X^{k_1-1}(Y+X)X^{k_2-1}\cdots(Y+X)X^{k_r-1}.
\]
Since
\begin{align*}
&\frac{A(x,y;u,v)}{A(1-x-y,y;v,u)}\frac{(2x+y-1+2u)(2x+y-1-v)}{(2x+y-1+u)(2x+y-1-2v)}\\
&=-\frac{\sin_{\calG}\pi(x+u-v)}{\sin_{\calG}\pi(x+y+u-v)}\\*
&\qquad\cdot \frac{\Gamma_\calG(1-x-y+2v)\Gamma_\calG(1-x+v)^2\Gamma_\calG(x+y+2u)\Gamma_\calG(x+u)^2\Gamma_\calG(1-y+u)\Gamma_\calG(y+v)}{\Gamma_\calG(1-x-y+v)^2\Gamma_\calG(1-x+2v)\Gamma_\calG(x+y+u)^2\Gamma_\calG(x+2u)\Gamma_\calG(1-y+v)\Gamma_\calG(y+u)},
\end{align*}
expanding the formal power series gives the desired identity.
\end{proof}

In particular, setting $u=v=0$ gives the following result.
\begin{Cor}[Duality]\label{cor:sym_duality}
For a nonempty index $\bk$, we have
\begin{align*}
\xi_{\calGRS}^{\star}(\bk|x,y)&=(-1)^{\wt(\bk)+1}\xi_{\calGRS}^{\star}(\overleftarrow{\bk}^\vee|1-x-y,y).
\end{align*}
\end{Cor}

Specializing Theorem~\ref{thm:cycl_derivation} gives the following result.
\begin{Thm}[Derivation relations]
Let $w\in\QQ\oplus Y\mathfrak{H}$. The following assertions hold.
\begin{enumerate}[(i)]
\item For every positive integer $n$, we have
\begin{align*}
\xi_{\calGRS}(\partial_n(wX)X^{-1}|x,y)&=(-1)^{n+1}\xi_\calGRS(n|1-x-y,y)\xi_\calGRS(w|x,y)\\
&\qquad{}+\delta_{n,1}\left(\frac{\partial}{\partial y}-\frac{\partial}{\partial x}\right)\xi_{\calGRS}(w|x,y).
\end{align*}
\item In the ring of formal power series in $u$ we have
\begin{align*}
\xi_{\calGRS}(\Delta_u(wX)X^{-1}|x,y)&=\xi_\calGRS(w|x+u,y-u)\xi_\calGRS\left(\frac 1{1+Yu}\bigg|x,y\right).
\end{align*}
\end{enumerate}
\end{Thm}

Specializing Proposition~\ref{prop:cycl_coincide} gives the following result.
\begin{Prop}
If $\bk$ is an index with no consecutive $1$'s, then
\[
\xi_{\calGRS}(\bk|x,y)=\xi_{\calGRS}(\bk|x,1-x-y).
\]
\end{Prop}

\subsection{Interpolated Ohno--Zagier-type relations}\label{subsec:sym_t-ohno-zagier}
For an indeterminate $t$ and an index $\bk$, put $\xi_{\calGRS}^t(\bk|x,y):=\xi_{\calGRS}(S^t(\bk)|x,y)$ and define
\begin{align*}
\Phi_{\calGRS,0}^t(u,v,w|x,y)&:=\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi^t_\calGRS(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
\Phi_{\calGRS}^t(u,v,w|x,y)&:=\sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}\xi^t_\calGRS(\bk|x,y)\right)u^{k-r-s}v^{r-s}w^{s}.
\end{align*}
These generating functions are related to the cyclotomic analogues of the previous section by
\begin{align*}
\Phi_{\calGRS,0}^t(u,v,w|x,y)&=\Phi_{\calEC,0,1}^t(u,v,w|x,y)\\
\Phi_{\calGRS}^t(u,v,w|x,y)&=\Phi_{\calEC,1}^t(u,v,w|x,y).
\end{align*}
\begin{Thm}\label{thm:sym_t-ohno-zagier}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad \alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad \gamma\delta=(t-1)(uv-w).
\end{align*}
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v,w$ we have
\begin{align*}
\Phi_{\calGRS}^t(u,v,w|x,y)&=\frac{\alpha\beta\sin_\calG\pi\gamma\sin_\calG\pi\delta\sin_\calG\pi(x+\alpha)\sin_\calG\pi(x+\beta)\sin_\calG\pi(y+v)\sin_\calG\pi(x+y)}{\gamma\delta\sin_\calG\pi\alpha\sin_\calG\pi\beta\sin_\calG\pi(x+\gamma)\sin_\calG\pi(x+\delta)\sin_\calG\pi y\sin_\calG\pi(x+y+v)}.
\end{align*}
\item In the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Phi^t_{\calGRS,0}(u,v,w|x,y)\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\GHp7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,x+y+v,1-y}1-1\right)\\
&\qquad-\frac{y(2-x)(x+\gamma+\delta)(1-x-y-v)}{(1+\gamma)(1+\delta)(1-x-\alpha)(1-x-\beta)(y+v)(1-x-y)}
\Phi_{\calGRS}^t(u,v,w|x,y)\\*
&\qquad\cdot\GHp7{2-\frac x2,1+\alpha,1+\beta,1-x-\gamma,1-x-\delta,1+y,2-x-y-v}{1-\frac x2,2+\gamma,2+\delta,2-x-\alpha,2-x-\beta,1+y+v,2-x-y}1.
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
Since $\sin_\calG=\sin_{\calEC,1}$, part (i) follows by specializing the first identity of Theorem~\ref{thm:cycl_t-ohno-zagier}. To prove (ii), we specialize Theorem~\ref{thm:cycl_t-ohno-zagier} to obtain
\begin{align*}
&\Phi_{\calGRS,0}^t(u,v,w|x,y)\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\sum_{\substack{0\preceq\omega\prec 0'\\\omega\in\ZZ(\tau,1)}}\left[\begin{matrix}1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y\\\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,1-y,x+y+v\end{matrix}\right]_{\omega,1}-1\right).
\end{align*}
Suppose that $b_1+\cdots+b_r-a_1-\cdots-a_r=k$, where the common value is an integer greater than or equal to $2$. If $0\preceq \omega\in\ZZ(\tau)$, then
\begin{align*}
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\omega,1}&=\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\omega},
\end{align*}
and if $\omega=0'-1-\nu$ for some $\nu\in\ZZ(\tau)$ with $0\preceq\nu$, then
\begin{align*}
\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\omega,1}&=(-1)^k\left(\prod_{i=1}^r\frac{(b_i-1)\sin_\calG\pi a_i}{(a_i-1)\sin_\calG\pi b_i}\right)\left[\begin{matrix}2-b_1,\dots,2-b_r\\2-a_1,\dots,2-a_r\end{matrix}\right]_{0'-1-\omega}.
\end{align*}
Every point of $\ZZ(\tau,1)$ with $0\preceq\omega\prec 0'$ falls into exactly one of these two cases. Reindexing the second sum by $\nu=0'-1-\omega$, we obtain
\begin{align*}
\sum_{\substack{0\preceq\omega\prec 0'\\\omega\in\ZZ(\tau,1)}}\left[\begin{matrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{matrix}\right]_{\omega,1}&=\GHp r{a_1,\dots,a_r}{b_1,\dots,b_r}{1}\\
&\qquad{}+(-1)^k\left(\prod_{i=1}^r\frac{(b_i-1)\sin_\calG\pi a_i}{(a_i-1)\sin_\calG\pi b_i}\right)\GHp r{2-b_1,\dots,2-b_r}{2-a_1,\dots,2-a_r}{1}.
\end{align*}
Substituting this formula into the expression for the generating function above and then using (i), we obtain the desired identity.
\end{proof}

\Needspace{7\baselineskip}
Combining this theorem with Lemma~\ref{lem:eisen_contiguous} gives the following contiguous relations.
\begin{Prop}\label{prop:sym_contiguous}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad \alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad \gamma\delta=(t-1)(uv-w).
\end{align*}
Then
\begin{align*}
&1+(x+y+v+\gamma)(x+y+v+\delta)\Phi_{\calGRS,0}^t(u,v,w|x+1,y)\\
&=\frac{(x+y+v)(x+y+\alpha)(x+y+\beta)(x+\alpha+\beta)}{(x+y)(x+\alpha)(x+\beta)(x+\gamma+\delta)}(1+(x+\gamma)(x+\delta)\Phi_{\calGRS,0}^t(u,v,w|x,y))\\
&\qquad-\frac{y(x+y+v)(2x+y+\alpha+\beta)}{(x+y)(x+\alpha)(x+\beta)}\Phi_{\calGRS}^t(u,v,w|x,y)\\
&1+(x+y+v+\gamma)(x+y+v+\delta)\Phi_{\calGRS,0}^t(u,v,w|x,y+1)\\
&=\frac{(x+y+v)(x+y+\alpha)(x+y+\beta)(y+v)}{(x+y)y(y+v-\alpha)(y+v-\beta)}(1+(y-\gamma)(y-\delta)\Phi_{\calGRS,0}^t(u,v,w|x,y))\\
&\qquad-\frac{(x+y+v)(x+2y+v)(x+\gamma+\delta)}{(x+y)(y+v-\alpha)(y+v-\beta)}\Phi_{\calGRS}^t(u,v,w|x,y).
\end{align*}
\end{Prop}

We generalized a result of Hirose--Murahara--Saito~\cite{hms} in our earlier work~\cite[Theorem~3.23]{ma3}. The following theorem is an Eisenstein analogue of that generalization.
\begin{Thm}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad \alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad \gamma\delta=(t-1)(uv-w).
\end{align*}
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Phi_{\calGRS,0}^t(u,v,w|x,y)=\Phi_{\calG,0}^t(u,v,w|x,y)\\
&\qquad{}+\frac{y\Phi_{\calGRS}^t(u,v,w|x,y)}{(y+v)(y-\gamma)(y-\delta)}(1+(y+v-\alpha)(y+v-\beta)\Phi_{\calG,0}^{1-t}(-u,v,-w|1-x,x+y)).
\end{align*}
\item In the ring of formal power series in $u,v,w$ we have
\begin{align*}
&(y-\gamma)(y-\delta)\Phi_{\calGRS,0}^t(u,v,w|x,y)\\
&\qquad{}-\frac{y(y+v-\alpha)(y+v-\beta)}{y+v}\Phi_{\calGRS}^t(u,v,w|x,y)\Phi_{\calGRS,0}^{1-t}(-u,v,-w|1-x,x+y)\\
&=\frac{y}{y+v}\Phi^t_{\calGRS}(u,v,w|x,y)-1.
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
Using Theorem~\ref{thm:eisen_t-ohno-zagier}, Theorem~\ref{thm:sym_t-ohno-zagier}~(ii), and Lemma~\ref{lem:eisen_contiguous}, we prove (i) as in the proof of~\cite[Theorem~3.23]{ma3}. For (ii), Theorem~\ref{thm:sym_t-ohno-zagier}~(i) gives
\[
\Phi^{1-t}_{\calGRS}(-u,v,-w|1-x,x+y)=\frac 1{\Phi_\calGRS^t(u,v,w|x,y)}.
\]
Combining this identity with (i) and the second identity in Proposition~\ref{prop:xi_eisen_contiguous}, we obtain (ii) as in the proof of~\cite[Theorem~3.23]{ma3}.
\end{proof}

Put $\Phi_{\calGRS}:=\Phi_{\calGRS}^0, \Phi_{\calGRS,0}:=\Phi_{\calGRS,0}^0, \Phi_{\calGRS,0}^\star:=\Phi_{\calGRS,0}^1$. Specializing Theorem~\ref{thm:cycl_li} gives the following result.
\begin{Thm}
Suppose that $\alpha+\beta=u+v,\alpha\beta=w$. Then in the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\frac{u\Phi_{\calGRS,0}(u,v,w|x,y)}{\Phi_\calGRS(u,v,w|x,y)}-\frac{v\Phi_{\calGRS,0}(v,u,w|y,x)}{\Phi_{\calGRS}(v,u,w|y,x)}\\
&=\frac{v-u}{uv-w}-\pi(\cot_{\calG}\pi(u-\alpha)+\cot_{\calG}\pi(u-\beta)\\
&\qquad\qquad{}-\cot_{\calG}\pi(x+u)+\cot_{\calG}\pi x+\cot_{\calG}\pi(y+v)-\cot_{\calG}\pi y)\\
&u\Phi_{\calGRS,0}^\star(-u,v,-w|x,y)-v\Phi_{\calGRS,0}^\star(-v,u,-w|1-x-y,y)\\
&=\frac{v-u}{uv-w}-\pi(\cot_{\calG}\pi(u-\alpha)+\cot_{\calG}\pi(u-\beta)\\
&\qquad\qquad{}+\cot_{\calG}\pi(x-u)-\cot_{\calG}\pi x+\cot_{\calG}\pi(x+y+v)-\cot_{\calG}\pi(x+y)).
\end{align*}
\end{Thm}
Sakurada~\cite{sa} proved a Li-type theorem for symmetric multiple zeta values. We generalized this theorem in our earlier work~\cite[Theorem~3.24]{ma3}. The preceding theorem is an Eisenstein analogue of that generalization.

\subsection{Sum formula}\label{subsec:sym_sum}

In the ring of formal power series in $u,v,w$, put
\begin{align*}
\Psi_{\calGRS}(u,v|x,y)&:=\sum_{0\leq r\leq k}u^{k-r}v^r\sum_{\bk\in I(k,r)}\xi_{\calGRS}(\bk|x,y)\\
\Psi_{\calGRS}(u,v,w|x,y)&:=\sum_{1\leq i\leq r< k}u^{k-r-1}v^{i-1}w^{r-i}\sum_{\bk\in I_i(k,r)}\xi_{\calGRS}(\bk|x,y).
\end{align*}
These generating functions are related to the cyclotomic analogues of the previous section by
\begin{align*}
\Psi_{\calGRS}(u,v|x,y)&=\Psi_{\calEC,1}(u,v|x,y)\\
\Psi_{\calGRS}(u,v,w|x,y)&=\Psi_{\calEC,1}(u,v,w|x,y).
\end{align*}
Specializing Theorems~\ref{thm:i-adm_hyp} and~\ref{thm:i-adm} gives the following result.
\begin{Thm}\label{thm:sym_i-adm}
Let $u,v,w$ be indeterminates.
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v$ we have
\begin{align*}
\Psi_{\calGRS}(u,v|x,y)&=\frac{u\sin_{\calG}\pi(u-v)\sin_{\calG}\pi(x+u)\sin_{\calG}\pi(y+v)\sin_{\calG}\pi(x+y)}{(u-v)\sin_{\calG}\pi u\sin_{\calG}\pi(x+u-v)\sin_{\calG}\pi y\sin_{\calG}\pi(x+y+v)}.
\end{align*}
\item In the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Psi_{\calGRS}(u,v,w|x,y)\\
&=\Psi_{\calGRS}(u,w|x,y)\Biggl(-\frac 1{x(x+u-v)}\\
&\qquad{}+\frac 1{v-u}\sum_{\substack{0\prec \omega\prec 0'\\\omega\in\ZZ\left(\tau,1\right)}}\frac{2\omega+x}{\omega(\omega+x)}\left[\begin{matrix}v-u,1-y-v,x+u-w,x+y+w\\1+x+u-v,x+y+v,1-u+w,1-y-w\end{matrix}\right]_{\omega,1}\Biggr).
\end{align*}
\item In the ring of formal power series in $u,v,w$ we have
\begin{align*}
&\Psi_{\calGRS}(u,v,w|x,y)\\
&=\frac{\Psi_{\calGRS}(u,w|x,y)}{v-u}\bigg(\psi_{\calG}(u-w)+\psi_{\calG}(x+u-v)+\psi_{\calG}(x+y+v)+\psi_{\calG}(1-y-w)\\
&\qquad\qquad-\psi_{\calG}(x)-\psi_{\calG}(x+y+u)-\psi_{\calG}(1-y+u-v-w)-\psi_{\calG}(v-w)\bigg)\\
&\qquad+\frac{\Psi_{\calGRS}(u,v|x,y)}{w-u}\bigg(\psi_{\calG}(1-x)-\psi_{\calG}(1+u-v)-\psi_{\calG}(y+v)-\psi_{\calG}(1-x-y-w)\\
&\qquad\qquad-\psi_{\calG}(x+u-w)+\psi_{\calG}(x+y+u)+\psi_{\calG}(1-y+u-v-w)+\psi_{\calG}(v-w)\bigg).
\end{align*}
\end{enumerate}
\end{Thm}
Murahara~\cite{mu2} proved the $i$-admissible sum formula for symmetric multiple zeta values. We generalized this formula in our earlier work~\cite[Theorem~3.27]{ma3}. Part (iii) is an Eisenstein analogue of that generalization.

\section[One-variable multiple Eisenstein series and their specializations]{One-variable multiple Eisenstein series\\and their specializations}\label{sec:1var_eisen}

In our earlier work~\cite[Section~2]{ma3}, we introduced the following one-variable multiple zeta values as specializations of $\xi(\bk|x,y)$ for an admissible index $\bk$
\[
\xi(\bk|x),\quad\lambda(\bk|x),\quad\chi(\bk|x).
\]
More precisely, taking limits of two-variable multiple zeta values gives
\begin{align*}
\lim_{y\to i\infty}\xi(\bk|x,y)&=\xi(\bk|x)\\
\lim_{y\to i\infty}\xi(\bk|y,x)&=\lambda(\bk|x)\\
\lim_{y\to i\infty}\xi(\bk|x-y,y)&=\chi(\bk|x).
\end{align*}
In this section we first introduce the Eisenstein analogues $\xi_\calG(\bk|x),\lambda_\calG(\bk|x)$ and study their properties. We next recall that $\zeta^{\diamondsuit}$, introduced by Hirose--Maesaka--Seki--Watanabe~\cite{hmsw}, is a specialization of $\xi^\diamondsuit$ given by
\[
\zeta^\diamondsuit(\bk)=\lim_{x\to i\infty}\xi^\diamondsuit(\bk|x).
\]
We also introduce its Eisenstein analogue $\zeta_\calG^\diamondsuit$ and study its properties.

\subsection{Definitions}\label{subsec:1var_def}

In the notation of Section~\ref{subsec:algebraic}, consider the tuple $\calX=(x_1,\dots,x_R)$ and the associated algebra $\mathfrak{X}$ in the case $R=2, \calX=(0,x)$. We write $\ZZ_x,\mathfrak{I}_x$ for $\ZZ_\calX,\mathfrak{X}$, respectively, and set
\[
\ZZ_x(\tau):=\bigsqcup_{n\in\ZZ}(\ZZ_{x}+n\tau)=\cdots\sqcup(\ZZ_{x}-2\tau)\sqcup(\ZZ_{x}-\tau)\sqcup\ZZ_{x}\sqcup(\ZZ_{x}+\tau)\sqcup(\ZZ_{x}+2\tau)\sqcup\cdots.
\]
We equip $\ZZ_x(\tau)$ with an order $\prec$ analogous to that for sequences of Eisenstein frames. For every $\omega\in\ZZ(\tau)$, this order satisfies
\[
\omega\prec \omega+x\prec\omega+1.
\]
For $\omega,\Omega\in\ZZ_x(\tau)$, we write $\omega\triangleleft \Omega$ if either $\omega\prec\Omega$ or both $\omega=\Omega$ and $\omega\in\ZZ^x(\tau)$. For a positive integer $k$ and $\omega\in\ZZ_x(\tau)$, set
\[
\epsilon_k^\xi(\omega):=\begin{cases}
1,&\omega\in\ZZ(\tau)\\
(-1)^{k-1},&\omega\in\ZZ^x(\tau)
\end{cases},\quad\epsilon_k^\lambda(\omega):=\begin{cases}
1,&\omega\in\ZZ(\tau)\\
-\delta_{k,1},&\omega\in\ZZ^x(\tau)
\end{cases}.
\]
Given $\omega,\Omega\in\ZZ_x(\tau)$ and $z_{k_1,y_1}\cdots z_{k_r,y_r}\in\mathfrak{I}_x$, choose $m,n$ such that $\omega\in\ZZ_x+m\tau,\Omega\in\ZZ_x+n\tau$. If $m<n$, define
\begin{align*}
&\zeta_{\calG,\omega,\Omega}(z_{k_1,y_1}\cdots z_{k_r,y_r};t)(\tau)\\
&:=\sum_{\substack{0\leq j\\w_0\cdots w_{j+1}=z_{k_1,y_1}\cdots z_{k_r,y_r}\\w_0,\dots,w_{j+1}:\mathrm{word}\\w_1,\dots,w_j\neq 1}}\sum_{m<n_1<\cdots<n_j<n}\zeta_{\omega-m\tau,\infty}(w_0;m\tau+t)\\*
&\qquad\cdot \widehat{\zeta}(w_1;n_1\tau+t)\cdots\widehat{\zeta}(w_j;n_j\tau+t)\zeta_{-\infty,\Omega-n\tau}(w_{j+1};n\tau+t).
\end{align*}
If $m\geq n$, define
\[
\zeta_{\calG,\omega,\Omega}(z_{k_1,y_1}\cdots z_{k_r,y_r};t)(\tau):=\begin{cases}
\zeta_{\omega-n\tau,\Omega-n\tau}(z_{k_1,y_1}\cdots z_{k_r,y_r};n\tau+t),&m=n\\
\delta_{r,0},&m>n
\end{cases}.
\]
We write $\zeta_{\calG,\Omega}:=\zeta_{\calG,0,\Omega}$. To define $\zeta_{\calG,\omega,\infty\tau}$, we use the formula for $m<n$ above, retain only the terms with $w_{j+1}=1$, and omit the last factor $\zeta_{-\infty,\Omega-n\tau}(w_{j+1};n\tau+t)$. We then let $n\to\infty$, forming the indicated linear combinations of words before taking the limit. Thus only complete rows are added after the initial row. Similarly, for $\zeta_{\calG,-\infty\tau,\Omega}$ we retain only the terms with $w_0=1$, omit the initial factor and let $m\to-\infty$. We use this notation whenever the limit exists and put $\zeta_{\calG}:=\zeta_{\calG,0,\infty\tau}$. For an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\xi_\calG(\bk|x;t)&:=\zeta_{\calG}(S_{x}((z_{k_1}+(-1)^{k_1-1}z_{k_1,x})\cdots(z_{k_r}+(-1)^{k_r-1}z_{k_r,x}));t),\qquad k_r\geq 2\\
\lambda_{\calG}^+(\bk|x;t)&:=\zeta_\calG((z_{k_1}-\delta_{k_1,1}z_{1,1-x})\cdots (z_{k_r}-\delta_{k_r,1}z_{1,1-x});t)\\
\lambda^-_\calG(\bk|x;t)&:=\zeta^\star_\calG((z_{k_1,x}-\delta_{k_1,1}z_{1})\cdots (z_{k_r,x}-\delta_{k_r,1}z_{1});t),\qquad k_1\geq 2\\
\chi_{\calG}^+(\bk|x;t)&:=\zeta_\calG(S_x((z_{k_1}-\delta_{k_1,1}z_{1,x})\cdots (z_{k_r}-\delta_{k_r,1}z_{1,x}));t).
\end{align*}
On the right-hand side of the second definition we use $\calX=(0,1-x)$. Here $\zeta_\calG^\star=\zeta_\calG\circ S$. At the empty index $\varnothing$, we define each of these functions to have the value $1$. When $t=0$, we omit $;t$ from the notation introduced so far and adopt the same convention for the objects defined below. For an admissible index $\bk=(k_1,\dots,k_r)$, put
\[
\lambda_\calG(\bk|x):=\sum_{i=0}^r(-1)^{r-i}\lambda_\calG^+(k_1,\dots,k_i|x)\lambda^-_\calG(k_r,\dots,k_{i+1}|x).
\]
For an index $\bk$, set
\begin{align*}
\xi(\bk|x;t)&:=\zeta(S_{x}((z_{k_1}+(-1)^{k_1-1}z_{k_1,x})\cdots(z_{k_r}+(-1)^{k_r-1}z_{k_r,x}));t)\\
\widehat{\xi}(\bk|x;t)&:=\widehat{\zeta}(S_{x}((z_{k_1}+(-1)^{k_1-1}z_{k_1,x})\cdots(z_{k_r}+(-1)^{k_r-1}z_{k_r,x}));t)\\
\lambda^+(\bk|x;t)&:=\zeta((z_{k_1}-\delta_{k_1,1}z_{1,1-x})\cdots (z_{k_r}-\delta_{k_r,1}z_{1,1-x});t)\\
\lambda^-(\bk|x;t)&:=\zeta^\star((z_{k_1,x}-\delta_{k_1,1}z_{1})\cdots (z_{k_r,x}-\delta_{k_r,1}z_{1});t),\qquad k_1\geq 2\\
\widehat{\lambda}^+(\bk|x;t)&:=\widehat{\zeta}((z_{k_1}-\delta_{k_1,1}z_{1,1-x})\cdots (z_{k_r}-\delta_{k_r,1}z_{1,1-x});t)\\
\widehat{\lambda}^-(\bk|x;t)&:=\widehat{\zeta}^\star((z_{k_1,x}-\delta_{k_1,1}z_{1})\cdots (z_{k_r,x}-\delta_{k_r,1}z_{1});t),
\end{align*}
where $\zeta^\star:=\zeta\circ S, \widehat{\zeta}^\star:=\widehat{\zeta}\circ S$. The definitions give, for every admissible index $\bk$,
\begin{align*}
\xi_{\calG}(\bk|x;t)&=\sum_{\substack{0\leq j\\(\bk_0,\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots\bk_j\neq\varnothing}}\sum_{0<n_1<\dots<n_j}\xi(\bk_0|x;t)\widehat{\xi}(\bk_1|x;t+n_1\tau)\cdots\widehat{\xi}(\bk_j|x;t+n_j\tau)
\end{align*}
and, for every index $\bk=(k_1,\dots,k_r)$,
\begin{align*}
\lambda_{\calG}^+(\bk|x;t)&=\sum_{\substack{0\leq j\\(\bk_0,\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots\bk_j\neq\varnothing}}\sum_{0<n_1<\dots<n_j}\lambda^+(\bk_0|x;t)\widehat{\lambda}^+(\bk_1|x;t+n_1\tau)\cdots\widehat{\lambda}^+(\bk_j|x;t+n_j\tau)\\
\lambda_{\calG}^-(\bk|x;t)&=\sum_{\substack{0\leq j\\(\bk_0,\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots\bk_j\neq\varnothing}}\sum_{0<n_1<\dots<n_j}\lambda^-(\bk_0|x;t)\widehat{\lambda}^-(\bk_1|x;t+n_1\tau)\cdots\widehat{\lambda}^-(\bk_j|x;t+n_j\tau),\qquad k_1\geq 2.
\end{align*}
Next, for $\Omega\in\ZZ_+(\tau)$ and an admissible index $\bk$, define
\begin{align*}
\zeta_{\calG,\Omega}^\diamondsuit(\bk)&:=\left.\zeta_{\calG,\Omega}(S_x((z_{k_1}-\delta_{k_1,1}z_{1,x})\cdots (z_{k_r}-\delta_{k_r,1}z_{1,x})))\right|_{x=1-\Omega}
\end{align*}
and denote the resulting family by
\[
\zeta_{\calG}^\diamondsuit(\bk):=(\zeta_{\calG,\Omega}^\diamondsuit(\bk))_{\Omega}.
\]
For a positive integer $N$, we have
\[
\zeta_{\calG,N}^\diamondsuit(\bk)=\zeta_N^\diamondsuit(\bk).
\]
For a positive integer $N$ and an index $\bk=(k_1,\dots,k_r)$, define the finite multiple harmonic sum by
\[
\zeta_N(k_1,\dots,k_r):=\sum_{0<n_1<\cdots<n_r<N}\frac 1{n_1^{k_1}\cdots n_r^{k_r}}.
\]
For real $x$, we use $\lfloor x\rfloor,\lceil x\rceil$ to denote the greatest integer less than or equal to $x$ and the least integer greater than or equal to $x$, respectively. For an admissible index $\bk$, the convergence of $\xi_\calG(\bk|x;t)$ follows from the next lemma.
\begin{Lem}\label{lem:xi_asymp}
Let $\bk=(k_1,\dots,k_r)$ be an index. The following assertions hold.
\begin{enumerate}[(i)]
\item Let $N$ be a positive integer. As $N\to\infty$, we have
\begin{align*}
\sum_{\substack{0\prec n_1\triangleleft\cdots \triangleleft n_r\prec N\\n_1,\dots,n_r\in\ZZ_x}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\xi}(n_i)}{(n_i+t)^{k_i}}&=\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk}}\frac{(2\zeta_N(1))^n}{n!}\xi(\bl|x;t)+O\left(\frac{\ln^{r-1} N}{N}\right)\\
\sum_{\substack{-N\prec n_1\triangleleft\cdots \triangleleft n_r\prec N\\n_1,\dots,n_r\in\ZZ_x}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\xi}(n_i)}{(n_i+t)^{k_i}}&=\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{(-2\zeta_N(1))^m(2\zeta_N(1))^n}{m!n!}\widehat{\xi}(\bl|x;t)+O\left(\frac{|t|\ln^{r-1} N}{N}\right).
\end{align*}
For each fixed $x$ and each $\delta>0$, the conditions
\[
N\geq 2(1+|x|+|t|),\quad \dist(t,\ZZ\sqcup(\ZZ-x))\geq \delta
\]
ensure that the second estimate holds uniformly in $N,t$. Here $\dist$ denotes the usual Euclidean distance.
\item As $\Im(t)\to\pm\infty$, we have
\begin{align*}
\widehat{\xi}(\bk|x;t)=\delta_{\bk,\{1\}^r}\frac{(\mp 2\pi i)^r}{r!}+O(e^{-2\pi|\Im(t)|}).
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
The assertion is clear for the empty index, so let $\bk=(k_1,\dots,k_r)$ be a nonempty index. We first prove the second identity in (i). For a positive integer $N$, put
\begin{align*}
\widehat{\xi}_N(\bk;t):=\sum_{\substack{-N\prec n_1\triangleleft\cdots \triangleleft n_r\prec N\\n_1,\dots,n_r\in\ZZ_x}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\xi}(n_i)}{(n_i+t)^{k_i}}.
\end{align*}
Fix $x$, choose $\delta>0$, and suppose that
\[
N\geq 2(1+|x|+|t|),\quad \dist(t,\ZZ\sqcup(\ZZ-x))\geq \delta.
\]
Since
\begin{align*}
\sum_{\substack{-N\prec n\prec N\\n\in\ZZ_x}}\frac 1{|n+t|}=O(\ln N),
\end{align*}
we have the uniform bound
\[
\widehat{\xi}_N(\bk;t)=O(\ln^r N).
\]
Replacing $N$ by $N+1$ adds the points $-N-1+x,-N,N,N+x$ to the range of summation in $\widehat{\xi}_N(\bk;t)$. At these points we have
\begin{align*}
\frac 1{-N-1+x+t}+\frac 1{-N+t}&=-\frac 2N+O\left(\frac{|t|}{N^2}\right)\\
\frac 1{N+t}+\frac 1{N+x+t}&=\frac 2N+O\left(\frac{|t|}{N^2}\right),
\end{align*}
which gives
\begin{align*}
\widehat{\xi}_{N+1}(\bk;t)-\widehat{\xi}_N(\bk;t)&=-\frac{2\delta_{k_1,1}}{N}\widehat{\xi}_N(k_2,\dots,k_r;t)+\frac{2\delta_{k_r,1}}{N}\widehat{\xi}_N(k_1,\dots,k_{r-1};t)+O\left(\frac{|t|\ln^{r-1}N}{N^2}\right).
\end{align*}
For a positive integer $N$, put $h_N:=2\zeta_N(1)$ and set
\[
f_N(\bk;t):=\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{h_N^m(-h_N)^n}{m!n!}\widehat{\xi}_N(\bl;t).
\]
Since
\[
h_{N+1}-h_N=\frac 2N,
\]
we have, for $m\geq 0$,
\begin{align*}
\frac{h_{N+1}^m}{m!}=\frac{h_N^m}{m!}+\frac 2N\frac{h_N^{m-1}}{(m-1)!}+O\left(\frac{\ln^{m-2}N}{N^2}\right),
\end{align*}
where we interpret the second term on the right as $0$ when $m=0$. Combining this with the preceding difference formula, we obtain
\[
f_{N+1}(\bk;t)-f_N(\bk;t)=O\left(\frac{|t|\ln^{r-1}N}{N^2}\right).
\]
Hence $\lim_{N\to\infty} f_N(\bk;t)$ exists. On the other hand, by the definition of harmonic regularization, there is a polynomial $P$ with coefficients in $\CC$ such that
\[
\widehat{\xi}_N(\bk;t)=P(\ln N+\gamma)+O\left(\frac{\ln^rN}{N}\right)
\]
and $P(0)=\widehat{\xi}(\bk|x;t)$. Since
\[
h_N=2(\ln N+\gamma)+O(N^{-1}),
\]
the asymptotic expansion of $f_N(\bk;t)$ also has a polynomial in $\ln N+\gamma$ as its main term, with constant term $\widehat{\xi}(\bk|x;t)$. As $f_N(\bk;t)$ converges when $N\to\infty$, we have
\begin{align*}
\lim_{N\to\infty}f_N(\bk;t)=\widehat{\xi}(\bk|x;t)
\end{align*}
and hence
\begin{align*}
|f_N(\bk;t)-\widehat{\xi}(\bk|x;t)|&\leq \sum_{N\leq n}|f_{n+1}(\bk;t)-f_n(\bk;t)|\\
&\ll|t|\sum_{N\leq n}\frac{\ln^{r-1}n}{n^2}\\
&\ll\frac{|t|\ln^{r-1}N}{N}.
\end{align*}
In particular, we have the uniform estimate
\[
f_N(\bk;t)=\widehat{\xi}(\bk|x;t)+O\left(\frac{|t|\ln^{r-1}N}{N}\right).
\]
Inverting the definition of $f_N$ gives
\[
\widehat{\xi}_N(\bk;t)=\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{(-h_N)^mh_N^n}{m!n!}f_N(\bl;t).
\]
Substituting the preceding estimate into this identity gives the desired result. To prove the first identity in (i), put
\[
\xi_N^+(\bk;t):=\sum_{\substack{0\prec n_1\triangleleft\cdots \triangleleft n_r\prec N\\n_1,\dots,n_r\in\ZZ_x}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\xi}(n_i)}{(n_i+t)^{k_i}},\quad f_N^+(\bk;t):=\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk}}\frac{(-h_N)^n}{n!}\xi_N^+(\bl;t).
\]
The same argument gives
\[
f_N^+(\bk;t)={\xi}(\bk|x;t)+O\left(\frac{\ln^{r-1}N}{N}\right),
\]
from which the first identity follows. We now prove (ii). Put $v:=|\Im(t)|, N:=\lceil v^2\rceil$. Since $\widehat{\xi}(\bk|x;t)$ is periodic in $t$ with period $1$, we may assume that $0\leq \Re(t)\leq 1$. First, as $v\to \infty$, we have
\begin{align*}
\sum_{\substack{-N\prec n\prec N\\n\in\ZZ_x}}\frac 1{|n+t|}&=O(\ln v)\\
\sum_{\substack{-N\prec n\prec N\\n\in\ZZ_x}}\frac 1{|n+t|^2}&=O(v^{-1}).
\end{align*}
Thus, if $\bk$ has a component greater than or equal to $2$, then
\[
\widehat{\xi}_N(\bk;t)=O\left(\frac{\ln^{r-1}v}{v}\right).
\]
Since every index $\bl$ satisfying $(\{1\}^m,\bl,\{1\}^n)=\bk$ also has a component greater than or equal to $2$, we obtain
\[
f_N(\bk;t)=O\left(\frac{\ln^{r-1}v}{v}\right).
\]
The uniform estimate for $f_N(\bk;t)$ obtained in the proof of (i) therefore gives
\[
\widehat{\xi}(\bk|x;t)=O\left(\frac{\ln^{r-1}v}{v}\right)
\]
and hence
\[
\lim_{\Im(t)\to\pm\infty}\widehat{\xi}(\bk|x;t)=0.
\]
Next, if $\bk=(\{1\}^r)$, we have
\[
f_N(\{1\}^r;t)=\sum_{j=0}^r\widehat{\xi}_N(\{1\}^{r-j};t)\sum_{\substack{0\leq m,n\\m+n=j}}\frac{h_N^m(-h_N)^n}{m!n!}=\widehat{\xi}_N(\{1\}^r;t)=\frac 1{r!}\widehat{\xi}_N(1;t)^r+O\left(\frac{\ln^{r-1}v}{v}\right).
\]
The last equality follows from the harmonic relation for $\widehat{\xi}_N$ and the fact that
\[
(\{1\}^r)-\frac 1{r!}\underbrace{(1)*\cdots*(1)}_r
\]
is a linear combination of indices each having a component greater than or equal to $2$. Now
\begin{align*}
\widehat{\xi}_N(1;t)&=\sum_{-N<n<N}\frac 1{n+t}+\sum_{-N\leq n<N}\frac 1{n+x+t}\\
&=\pi\cot\pi t+\pi\cot\pi(x+t)+O\left(\frac{|t|}{N}\right)\\
&=\mp 2\pi i+O(v^{-1}),
\end{align*}
so
\[
\lim_{\Im(t)\to \pm\infty}\widehat{\xi}(\{1\}^r|x;t)=\frac{(\mp 2\pi i)^r}{r!}.
\]
Combining the two cases, we obtain
\[
\lim_{\Im(t)\to \pm\infty}\widehat{\xi}(\bk|x;t)=\delta_{\bk,\{1\}^r}\frac{(\mp 2\pi i)^r}{r!}.
\]
Thus, by considering the Fourier expansion as in the proof of Lemma~\ref{lem:asymp}, we obtain
\[
\widehat{\xi}(\bk|x;t)=\delta_{\bk,\{1\}^r}\frac{(\mp 2\pi i)^r}{r!}+O(e^{-2\pi|\Im(t)|}),
\]
as desired.
\end{proof}

For $\calX=(x_1,x_2,x_3,x_4)$ and an index $\bk=(k_1,\dots,k_r)$, put
\[
\bk|\calX:=S_{x_2,x_4}(z_{k_1,\calX}\cdots z_{k_r,\calX}).
\]
This agrees with our earlier notation
\[
\zeta_{\calG,\omega,\Omega}(\bk|\calX;t).
\]
For distinct $i,j\in\{1,2,3,4\}$, let $(\bk|\calX)_{i,j}$ be the sum of the terms of $\bk|\calX$ involving only the letters $z_{k,x_i},z_{k,x_j},\quad k\geq 1$. More precisely, let the projection $\pi_{i,j}$ be the algebra homomorphism determined by
\[
\pi_{i,j}(z_{k,x_l}):=\begin{cases}
z_{k,x_l},&l\in\{i,j\}\\
0,&l\notin \{i,j\}
\end{cases}
\]
and define
\[
(\bk|\calX)_{i,j}:=\pi_{i,j}(\bk|\calX).
\]
For example,
\[
(\bk|\calX)_{1,2}=S_{x_2}((z_{k_1,x_1}+(-1)^{k_1-1}z_{k_1,x_2})\cdots (z_{k_r,x_1}+(-1)^{k_r-1}z_{k_r,x_2})).
\]
\begin{Lem}\label{lem:frame_limit}
Let $\calX=(x_1,x_2,x_3,x_4)$, choose the labels so that $\{a,c\}=\{1,2\}, \{b,d\}=\{3,4\}$, and set $\calX_{a,b}^{(y)}:=(x_j+(\delta_{j,a}+\delta_{j,b})y)_{j=1}^4$. For an index $\bk$, we have the following limits.
\begin{enumerate}[(i)]
\item For $\omega,\Omega\in\ZZ^{x_c}(\tau)\sqcup\ZZ^{x_d}(\tau)$, we have
\begin{align*}
\lim_{y\to\pm i\infty}\zeta_{\calG,\omega,\Omega}(\bk|\calX_{a,b}^{(y)};t)=\zeta_{\calG,\omega,\Omega}((\bk|\calX)_{c,d};t).
\end{align*}
\item For $\omega\in\ZZ^{x_c}(\tau)\sqcup\ZZ^{x_d}(\tau)$, we have
\begin{align*}
\lim_{y\to i\infty}\zeta_{\calG,\omega,\infty\tau}(\bk|\calX_{a,b}^{(y)};t)&=\zeta_{\calG,\omega,\infty\tau}((\bk|\calX)_{c,d};t)\\
\lim_{y\to -i\infty}\zeta_{\calG,-\infty\tau,\omega}(\bk|\calX_{a,b}^{(y)};t)&=\zeta_{\calG,-\infty\tau,\omega}((\bk|\calX)_{c,d};t).
\end{align*}
\end{enumerate}
Provided that no denominator in the relevant sums vanishes at $t=0$, the convergence in each case is locally uniform in $t$ in a sufficiently small neighborhood of $0$ and uniform in $\Re(y)$.
\end{Lem}

\begin{proof}
We first prove (i). For a nonempty index $\bk=(k_1,\dots,k_r)$ and distinct $c,d\in\{1,2,3,4\}$, set
\begin{align*}
f_n(\bk|\calX;t)&:=\sum_{\substack{\omega_1\triangleleft\cdots\triangleleft\omega_r\\\omega_1,\dots,\omega_r\in\{n+x_1,\dots,n+x_4\}}}\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+t)^{k_i}}\\
f_n((\bk|\calX)_{c,d};t)&:=\sum_{\substack{\omega_1\triangleleft\cdots\triangleleft\omega_r\\\omega_1,\dots,\omega_r\in\{n+x_c,n+x_d\}}}\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+t)^{k_i}}.
\end{align*}
Both expressions are rational functions of $n$. In this notation we have
\begin{align*}
\widehat{\zeta}(\bk|\calX_{a,b}^{(y)};t)&=\sum_{\substack{1\leq j\leq r\\(\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq \varnothing}}\sum_{\substack{n_1<\cdots<n_j\\n_1,\dots,n_j\in\ZZ}}\prod_{i=1}^jf_{n_i}(\bk_i|\calX_{a,b}^{(y)};t)\\
\widehat{\zeta}((\bk|\calX)_{c,d};t)&=\sum_{\substack{1\leq j\leq r\\(\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq \varnothing}}\sum_{\substack{n_1<\cdots<n_j\\n_1,\dots,n_j\in\ZZ}}\prod_{i=1}^jf_{n_i}((\bk_i|\calX)_{c,d};t).
\end{align*}
Using the identity
\[
\prod_{i=1}^ja_i-\prod_{i=1}^jb_i=\sum_{i=1}^j\left(\prod_{l=1}^{i-1}a_l\right)(a_i-b_i)\prod_{l=i+1}^jb_l,
\]
we obtain
\begin{align*}
&\widehat{\zeta}(\bk|\calX_{a,b}^{(y)};t)-\widehat{\zeta}((\bk|\calX)_{c,d};t)\\
&=\sum_{\substack{1\leq j\leq r\\(\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq \varnothing}}\sum_{\substack{n_1<\cdots<n_j\\n_1,\dots,n_j\in\ZZ}}\sum_{i=1}^j\left(\prod_{l=1}^{i-1}f_{n_l}(\bk_l|\calX_{a,b}^{(y)};t)\right)\\*
&\qquad\cdot \left(f_{n_i}(\bk_i|\calX_{a,b}^{(y)};t)-f_{n_i}((\bk_i|\calX)_{c,d};t)\right)\prod_{l=i+1}^jf_{n_l}((\bk_l|\calX)_{c,d};t).
\end{align*}
For every nonempty index $\bk$ and for $t$ ranging over a compact set on which no denominator vanishes, the following estimates hold uniformly in the two variables $t$ and $\Re(y)$.
\begin{align*}
\sum_{n\in\ZZ}|f_n(\bk|\calX_{a,b}^{(y)};t)-f_n((\bk|\calX)_{c,d};t)|&=O(|\Im(y)|^{-\frac 12})\\
\sum_{n\in\ZZ}|f_n(\bk|\calX_{a,b}^{(y)};t)|&=O(1)\\
\sum_{n\in\ZZ}|f_n((\bk|\calX)_{c,d};t)|&=O(1).
\end{align*}
For the third estimate, the definition gives $f_n((\bk|\calX)_{c,d};t)=O(n^{-2})$ as $n\to\pm\infty$, so the sum on the left converges and is independent of $y$. To prove the first estimate, put
\[
A_n:=\frac 1{|n+x_a+y+t|}+\frac 1{|n+x_b+y+t|},\quad B_n:=\frac 1{|n+x_c+t|}+\frac 1{|n+x_d+t|}.
\]
If $\bk=(1)$, then
\begin{align*}
f_n(1|\calX_{a,b}^{(y)};t)-f_n((1|\calX)_{c,d};t)&=\frac{x_b-x_a}{(n+x_a+y+t)(n+x_b+y+t)}=O(A_n^2),
\end{align*}
whereas if $\wt(\bk)\geq 2$, then
\[
f_n(\bk|\calX_{a,b}^{(y)};t)-f_n((\bk|\calX)_{c,d};t)=O(A_n^2+A_nB_n).
\]
The bounds
\[
\sum_{n\in\ZZ}A_n^2=O(|\Im(y)|^{-1}),\quad \sum_{n\in\ZZ}B_n^2=O(1)
\]
and the Cauchy--Schwarz inequality now give the first estimate. The second follows from the first and the third. Applying these estimates, we obtain
\begin{align*}
&|\widehat{\zeta}(\bk|\calX_{a,b}^{(y)};t)-\widehat{\zeta}((\bk|\calX)_{c,d};t)|\\
&\leq \sum_{\substack{1\leq j\leq r\\(\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq \varnothing}}\sum_{\substack{n_1,\dots,n_j\in\ZZ}}\sum_{i=1}^j\left(\prod_{l=1}^{i-1}|f_{n_l}(\bk_l|\calX_{a,b}^{(y)};t)|\right)\\*
&\qquad\cdot |f_{n_i}(\bk_i|\calX_{a,b}^{(y)};t)-f_{n_i}((\bk_i|\calX)_{c,d};t)|\prod_{l=i+1}^j|f_{n_l}((\bk_l|\calX)_{c,d};t)|\\
&=O(|\Im(y)|^{-\frac 12}).
\end{align*}
The same estimate holds if we replace $\widehat{\zeta}$ by any of $\zeta_{M,\infty},\zeta_{-\infty,N},\zeta_{M,N}$ for $M,N\in\ZZ^{x_c}\sqcup\ZZ^{x_d}$. For a finite sequence of frames, applying the same product identity to each summand expresses the difference as a finite sum of terms of this form. This proves (i). We now prove the first identity in (ii). Set
\begin{align*}
f^{(y)}(t):=\widehat{\zeta}(\bk|\calX_{a,b}^{(y)};t)-\widehat{\zeta}((\bk|\calX)_{c,d};t).
\end{align*}
There is a constant $A$ independent of $y$ such that, for all sufficiently large $\Im(y)$, the function $f^{(y)}(t)$ is holomorphic on $\Im(t)\geq A$ and satisfies
\[
f^{(y)}(t+1)=f^{(y)}(t).
\]
Moreover, the estimate proved above gives
\[
\sup_{\Im(z)=A}|f^{(y)}(z)|=O(|\Im(y)|^{-\frac 12}).
\]
On the other hand, arguing as in Lemma~\ref{lem:asymp}, we obtain
\begin{align*}
\lim_{\Im(t)\to \infty}\widehat{\zeta}(\bk|\calX_{a,b}^{(y)};t)&=\lim_{\Im(t)\to \infty}\widehat{\zeta}((\bk|\calX)_{c,d};t)=0.
\end{align*}
By periodicity, we may therefore regard $f^{(y)}(t)$ as a holomorphic function of $e^{2\pi it}$. Since its constant term is $0$, the maximum modulus principle gives
\[
f^{(y)}(t)=O(|\Im(y)|^{-\frac 12}e^{-2\pi\Im(t)}),\qquad \Im(t)\geq A.
\]
If $\omega\in\ZZ_{\calX}+m\tau$, then for every nonempty index $\bk$ we obtain
\begin{align*}
\sum_{m<n}|\widehat{\zeta}(\bk|\calX_{a,b}^{(y)};t+n\tau)-\widehat{\zeta}((\bk|\calX)_{c,d};t+n\tau)|&=O(|\Im(y)|^{-\frac 12})\\
\sum_{m<n}|\widehat{\zeta}((\bk|\calX)_{c,d};t+n\tau)|&=O(1)\\
\sum_{m<n}|\widehat{\zeta}(\bk|\calX_{a,b}^{(y)};t+n\tau)|&=O(1),
\end{align*}
where the last estimate follows from the first two. We have
\begin{align*}
\zeta_{\calG,\omega,\infty\tau}(\bk|\calX_{a,b}^{(y)};t)&=\sum_{\substack{0\leq j\\(\bk_0,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq\varnothing}}\sum_{m<n_1<\cdots<n_j}\zeta_{\omega-m\tau,\infty}(\bk_0|\calX_{a,b}^{(y)};t+m\tau)\prod_{i=1}^j\widehat{\zeta}(\bk_i|\calX_{a,b}^{(y)};t+n_i\tau)\\
\zeta_{\calG,\omega,\infty\tau}((\bk|\calX)_{c,d};t)&=\sum_{\substack{0\leq j\\(\bk_0,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq\varnothing}}\sum_{m<n_1<\cdots<n_j}\zeta_{\omega-m\tau,\infty}((\bk_0|\calX)_{c,d};t+m\tau)\prod_{i=1}^j\widehat{\zeta}((\bk_i|\calX)_{c,d};t+n_i\tau).
\end{align*}
Thus, using the identity
\[
\prod_{i=1}^ja_i-\prod_{i=1}^jb_i=\sum_{i=1}^j\left(\prod_{l=1}^{i-1}a_l\right)(a_i-b_i)\prod_{l=i+1}^jb_l
\]
and arguing as before, we obtain
\begin{align*}
\zeta_{\calG,\omega,\infty\tau}(\bk|\calX_{a,b}^{(y)};t)-\zeta_{\calG,\omega,\infty\tau}((\bk|\calX)_{c,d};t)=O(|\Im(y)|^{-\frac 12}),
\end{align*}
proving the first identity in (ii). The same argument proves the second identity in (ii).
\end{proof}

\begin{Prop}\label{prop:limit}
For every admissible index $\bk$, we have
\begin{align*}
\lim_{y\to i\infty}\xi_{\calG}(\bk|x,y)&=\xi_{\calG}(\bk|x)\\
\lim_{y\to i\infty}\xi_{\calG}(\bk|y,x)&=\lambda_{\calG}(\bk|x)\\
\lim_{x\to \pm i\infty}\xi_{\calG}^\diamondsuit(\bk|x)&=\zeta_{\calG}^\diamondsuit(\bk).
\end{align*}
\end{Prop}

\begin{proof}
The first two identities are special cases of Proposition~\ref{prop:reg_limit} below. The third is a special case of part~(i) of Lemma~\ref{lem:frame_limit}.
\end{proof}

\begin{Prop}[Harmonic relations]\label{prop:1var_harmonic}
The following assertions hold.
\begin{enumerate}[(i)]
\item For admissible indices $\bk,\bl$, we have
\[
\xi_\calG(\bk|x)\xi_\calG(\bl|x)=\xi_\calG(\bk*\bl|x).
\]
\item For every admissible index $\bk$ and every index $\bl$ of maximal height, we have
\begin{align*}
\lambda_\calG(\bk|x)\lambda_\calG(\bl|x)&=\lambda_\calG(\bk*\bl|x)\\
\zeta_\calG^\diamondsuit(\bk)\zeta_\calG^\diamondsuit(\bl)&=\zeta_\calG^\diamondsuit(\bk*\bl).
\end{align*}
\end{enumerate}
\end{Prop}

\begin{proof}
To prove (i), we first allow a general shift. The functions $\xi(\cdot|x;t)$ and $\widehat{\xi}(\cdot|x;t)$ satisfy the harmonic relation for arbitrary indices. It follows from this and the bialgebra structure of the harmonic algebra that
\begin{align*}
\sum_{\substack{0\leq j\\(\bk_0,\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots\bk_j\neq\varnothing}}\sum_{0<n_1<\dots<n_j<N}\xi(\bk_0|x;t)\widehat{\xi}(\bk_1|x;t+n_1\tau)\cdots\widehat{\xi}(\bk_j|x;t+n_j\tau)
\end{align*}
satisfies the harmonic relation for arbitrary indices. In particular, for admissible indices $\bk$ and $\bl$, we obtain the desired result by taking the shift to be zero and letting $N\to\infty$. For (ii), the functions $\xi_\calG(\cdot|x,y)$ and $\xi_\calG^\diamondsuit(\cdot|x)$ satisfy the harmonic relation when one of the indices has maximal height, so the assertion follows by taking limits.
\end{proof}

For a positive integer $N$ and an admissible index $\bk$, set
\begin{align*}
\xi_\calG(\bk)&:=\xi_\calG\left(\bk\bigg|\frac 12\right),\quad\lambda_\calG(\bk):=\lambda_\calG\left(\bk\bigg|\frac 12\right)\\
\zeta_{\calGC,N}^\diamondsuit(\bk)&:=\lim_{\tau\to \frac 1{2N}}\zeta_{\calG,N\tau}^\diamondsuit(\bk),\quad \zeta_{\calGC}^\diamondsuit(\bk):=(\zeta_{\calGC,N}^\diamondsuit(\bk))_N.
\end{align*}
Explicitly, $\zeta_{\calGC,N}^\diamondsuit$ is given by
\[
\zeta_{\calGC,N}^\diamondsuit(\bk)=\sum_{\substack{0\prec \omega_1\triangleleft\cdots\triangleleft \omega_r\prec \frac 12\\\omega_1,\dots,\omega_r\in\ZZ_{\frac 12}\left(\frac 1{2N}\right)}}\prod_{i=1}^r\frac{\epsilon_{k_i}^\lambda(\omega_i)}{\omega_i^{k_i}}.
\]
Here the upper endpoint $\frac 12$ is the point obtained from $N\tau$ in the unshifted lattice by setting $\tau=\frac 1{2N}$. We use the order of the lattice before specialization.
\subsection{Regularization and a Kaneko--Xu--Yamamoto-type identity}\label{subsec:1var_reg_kxy}

We now extend the one-variable functions $\xi_\calG,\lambda_\calG$ introduced in the preceding subsection to arbitrary words in $\mathfrak{H}$. First, for an index $\bk$, we define $\xi^*_\calG(\bk|x;t)$ by harmonic regularization, prescribing the value
\[
\xi^*_\calG(1|x;t)=\sum_{0\prec\omega\in\ZZ(\tau)}\left(\frac 1{\omega+t}+\frac 1{\omega+x-1+t}-\frac 1{\omega}-\frac 1{\omega+x-1}\right).
\]
In this sum we first sum over the integer translates in each row and then over the rows in increasing order.
More precisely, we require the harmonic regularization of $\xi_\calG(\cdot|x;t)$ to satisfy the above identity and, for arbitrary indices $\bk,\bl$, the relation
\[
\xi^*_\calG(\bk|x;t)\xi^*_\calG(\bl|x;t)=\xi^*_\calG(\bk*\bl|x;t).
\]
We also require $\xi^*_\calG(\bk|x;t)=\xi_\calG(\bk|x;t)$ for every admissible index $\bk$. For a nonnegative integer $n$ and an index $\bk=(k_1,\dots,k_r)$, define
\[
\xi^*_\calG(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x):=\xi^*_{\calG,n}(\bk|x):=[t^n]\xi^*_\calG(\bk|x;t).
\]
For each nonnegative integer $n$ and each admissible index $\bk=(k_1,\dots,k_r)$, we now impose the identity of formal power series in $t$
\begin{align*}
&\sum_{0\leq m}\xi^{\sh}_\calG(X^nYX^{k_1-1}\cdots YX^{k_r-1}Y^m|x)t^m\\
&:=\left(\sum_{0\leq m}\xi^*_\calG(X^nYX^{k_1-1}\cdots YX^{k_r-1}Y^m|x)t^m\right)\left(\sum_{0\leq m}\xi^*_\calG(Y^m|x)t^m\right)^{-1},
\end{align*}
which defines $\xi^{\sh}_\calG(w|x)$ for all $w\in\mathfrak{H}$. Next, for an index $\bk=(k_1,\dots,k_r)$ and a nonnegative integer $n$, set
\begin{align*}
\lambda^+_\calG(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x)&:=[s^n]\lambda^+_\calG(\bk|x;s)\\
\widetilde{\lambda}^-_\calG(\bk|x;s)&:=\zeta^\star_\calG((z_{k_1,x}-\delta_{k_1,1}z_1)\cdots (z_{k_r,x}-\delta_{k_r,1}z_1);s).
\end{align*}
For a nonnegative integer $n$ and an index $\bk=(k_1,\dots,k_r)$ that is empty or satisfies $k_1\geq 2$, define
\begin{align*}
\lambda^-_\calG(\{1\}^n,\bk|x)&:=[s^n]\sum_{0\leq j}s^j\widetilde{\lambda}^-_\calG(\{1\}^j,\bk|x;-s).
\end{align*}
Identifying indices with words gives a map on $\QQ\oplus Y\mathfrak{H}$. For an index $\bk=(k_1,\dots,k_r)$ and a nonnegative integer $n$, define
\begin{align*}
\widetilde{\lambda}_\calG(X^nYX^{k_1-1}\cdots YX^{k_r-1}|x):=\sum_{i=0}^r(-1)^{r-i}\lambda^+_\calG(X^nYX^{k_1-1}\cdots YX^{k_i-1}|x)\lambda^-_\calG(YX^{k_r-1}\cdots YX^{k_{i+1}-1}|x).
\end{align*}
For each $w\in\QQ\oplus Y\mathfrak{H}X$, we impose the identity of formal power series in $u,v$
\begin{align*}
&\sum_{0\leq n,m}\lambda_\calG^{\sh}(X^nwY^m|x)u^nv^m\\
&:=\frac{\sin_\calG\pi(x-u)\sin_\calG\pi(x+v)}{\sin_\calG\pi x\sin_\calG\pi(x-u+v)}\left(\sum_{0\leq n,m}\widetilde{\lambda}_\calG(X^nwY^m|x)u^nv^m\right)\left(\sum_{0\leq m}\widetilde{\lambda}_\calG(Y^m|x)v^m\right)^{-1},
\end{align*}
which defines $\lambda_\calG^{\sh}(w|x)$ for every element $w$ of $\mathfrak{H}$. In particular, we write the values at $x=\frac 12$ as
\[
\xi_\calG^{\sh}(w):=\xi_\calG^{\sh}\left(w\bigg|\frac 12\right),\quad\lambda_\calG^{\sh}(w):=\lambda_\calG^{\sh}\left(w\bigg|\frac 12\right).
\]

\begin{Lem}\label{lem:frame_bound}
For $\calX=(x_1,x_2,x_3,x_4)$, put
\[
d(\calX):=\max_{1\leq i,j\leq 4}|x_i-x_j|.
\]
For a nonempty index $\bk=(k_1,\dots,k_r)$ and an integer $n$, set
\[
f_n(\bk|\calX;t):=\sum_{\substack{\omega_1\triangleleft\cdots\triangleleft\omega_r\\\omega_1,\dots,\omega_r\in\{n+x_1,\dots,n+x_4\}}}\prod_{i=1}^r\frac{\epsilon_{k_i}(\omega_i)}{(\omega_i+t)^{k_i}}.
\]
The following assertions hold as $d(\calX)\to \infty$.
\begin{enumerate}[(i)]
\item For every nonempty index $\bk=(k_1,\dots,k_r)$ and every fixed $\delta>0$, we have
\[
\sum_{n\in\ZZ}|f_n(\bk|\calX;t)|=\begin{cases}
O(\ln d(\calX)),&\bk=(1)\\
O(1),&\wt(\bk)\geq 2
\end{cases}
\]
under the condition
\[
\min_{1\leq j\leq 4}\dist(x_j+t,\ZZ)\geq\delta,
\]
with the estimate uniform in $\calX,t$.
\item Let $\bk=(k_1,\dots,k_r)$ be an index, and let $M,N\in\{-\infty,\infty\}\cup\ZZ_{\calX}$ satisfy $M\prec N$. For any fixed $\delta>0$, we have
\[
\zeta_{M,N}(\bk|\calX;t)=O(\ln^rd(\calX))
\]
under the condition
\[
|\omega+t|\geq \delta,\qquad M\prec \omega\prec N, \omega\in\ZZ_\calX,
\]
with the estimate uniform in $M,N,\calX,t$.
\end{enumerate}
\end{Lem}

\begin{proof}
We first prove (i). For $t$ satisfying $\dist(t,\ZZ)\geq \delta$, as $M\to\infty$ we have
\[
\sum_{|n|\leq M}\frac 1{|n+t|}=O(\ln M),\quad\sum_{n\in\ZZ}\frac 1{|n+t|^2}=O(1)
\]
uniformly in $t$. Put
\[
A_n:=\sum_{j=1}^4\frac 1{|n+x_j+t|}.
\]
Since
\[
\sum_{n\in\ZZ}A_n^2\leq 4\sum_{j=1}^4\sum_{n\in\ZZ}\frac 1{|n+x_j+t|^2}=O(1),
\]
for $\wt(\bk)\geq 2$ we obtain
\[
\sum_{n\in\ZZ}|f_n(\bk|\calX;t)|\leq \sum_{n\in\ZZ}A_n^{\wt(\bk)}=O(1).
\]
Now suppose that $\bk=(1)$. Adding an integer to $t$ leaves the left-hand side of the desired estimate unchanged, so we may assume that $|\Re(x_1+t)|\leq \frac 12$. Taking $M=2(1+d(\calX))$, we have
\begin{align*}
\sum_{|n|\leq M}|f_n(1|\calX;t)|\leq \sum_{|n|\leq M}A_n=O(\ln M).
\end{align*}
On the other hand, if $|n|>M$, then
\begin{align*}
|n+x_j+t|\geq |n|-|\Re(x_j+t)|\geq \frac{|n|}2,
\end{align*}
where the last inequality follows from
\[
|\Re(x_j+t)|\leq |\Re(x_1+t)|+|x_j-x_1|\leq \frac 12+d(\calX)\leq \frac{M}2.
\]
This gives
\[
f_n(1|\calX;t)=\frac{x_3-x_1}{(n+x_1+t)(n+x_3+t)}+\frac{x_4-x_2}{(n+x_2+t)(n+x_4+t)}=O\left(\frac{d(\calX)}{n^2}\right).
\]
Hence
\[
\sum_{M<|n|}|f_n(1|\calX;t)|\ll d(\calX)\sum_{M<|n|}\frac 1{n^2}=O(1),
\]
which yields the desired estimate. To prove (ii), we argue as in the proof of Lemma~\ref{lem:frame_limit}, using the estimates obtained in the proof of (i).
\end{proof}

\begin{Lem}\label{lem:xi_bound}
Let $x,a,b$ be complex numbers. For a positive integer $N$, put
\[
L:=2^N,\quad y_N:=4^N+\left(N+\frac 12\right)\tau.
\]
Also set
\[
\calX_N:=(x_1,x_2,x_3,x_4):=(0,x,a-y_N,b+y_N)
\]
and
\[
\omega:=-L-1+b+y_N,\quad\Omega:=L-1+b+y_N.
\]
Let $\omega^+,\Omega^+$ be the immediate successors of $\omega,\Omega$ in $\ZZ_{\calX_N}$, respectively. For any fixed $A,\delta>0$, impose the conditions
\begin{align*}
|t|\leq AN,\quad \min_{1\leq j\leq 4}\dist(x_j+t,\ZZ)\geq\delta.
\end{align*}
Under these conditions the following assertions hold uniformly in $t$.
\begin{enumerate}[(i)]
\item Put $h_L:=2\zeta_L(1)$. For every index $\bk$, we have
\begin{align*}
\zeta_{\omega,\Omega^+}(\bk|\calX_N;t)=\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{(-h_L)^mh_L^n}{m!n!}\widehat{\xi}(\bl|x;t)+O(N^C2^{-N}).
\end{align*}
\item For every index $\bk$ having a component greater than or equal to $2$, we have
\begin{align*}
\zeta_{-\infty,\omega^+}(\bk|\calX_N;t)&=O(N^C2^{-N})\\
\zeta_{\Omega,\infty}(\bk|\calX_N;t)&=O(N^C2^{-N})\\
\widehat{\zeta}(\bk|\calX_N;t)&=O(N^C(e^{-2\pi|\Im(t)|}+2^{-N})).
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
In the estimates that follow, $C$ denotes a positive constant depending on the index and may vary from one formula to another. We first prove (i). The assertion is clear for the empty index, so let $\bk=(k_1,\dots,k_r)$ be a nonempty index. By definition, $\omega^+=-L,\Omega^+=L$. Since $|t|\leq AN$, we have, uniformly for $-L\leq n\leq L$,
\[
\frac 1{|n+a-y_N+t|}+\frac 1{|n+b+y_N+t|}=O(L^{-2}).
\]
Hence
\[
\frac 1{|-L+t|}+\sum_{-L\leq n<L}\left(\frac 1{|n+a-y_N+t|}+\frac 1{|n+b+y_N+t|}\right)=O(L^{-1}).
\]
Moreover, as in the proof of part~(i) of Lemma~\ref{lem:frame_bound}, we have
\[
\sum_{-L\leq n<L}\left(\frac 1{|n+t|}+\frac 1{|n+x+t|}\right)=O(\ln L),
\]
so
\[
\sum_{\substack{\omega\prec j\prec\Omega^+\\j\in\ZZ_{\calX_N}}}\frac 1{|j+t|}=O(\ln L).
\]
Thus we obtain
\begin{align*}
&\left|\zeta_{\omega,\Omega^+}(\bk|\calX_N;t)-\sum_{\substack{-L\prec n_1\triangleleft\cdots\triangleleft n_r\prec L\\n_1,\dots,n_r\in\ZZ_x}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\xi}(n_i)}{(n_i+t)^{k_i}}\right|\\
&\ll\left(\frac 1{|-L+t|}+\sum_{-L\leq n<L}\left(\frac 1{|n+a-y_N+t|}+\frac 1{|n+b+y_N+t|}\right)\right)\left(\sum_{\substack{\omega\prec j\prec\Omega^+\\j\in\ZZ_{\calX_N}}}\frac 1{|j+t|}\right)^{r-1}\\
&=O\left(\frac{\ln^{r-1}L}{L}\right).
\end{align*}
Here we used the fact that each term in the difference on the left involves at least one point that is either equal to $-L$ or in $\ZZ^{x_3}\sqcup\ZZ^{x_4}$. On the other hand, for all sufficiently large $N$ we have
\begin{align*}
L\geq 2(1+|x|+|t|),\quad \dist(t,\ZZ\sqcup(\ZZ-x))\geq \delta,
\end{align*}
so part~(i) of Lemma~\ref{lem:xi_asymp} gives the uniform estimate
\[
\sum_{\substack{-L\prec n_1\triangleleft\cdots\triangleleft n_r\prec L\\n_1,\dots,n_r\in\ZZ_x}}\prod_{i=1}^r\frac{\epsilon_{k_i}^{\xi}(n_i)}{(n_i+t)^{k_i}}=\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{(-h_L)^mh_L^n}{m!n!}\widehat{\xi}(\bl|x;t)+O\left(\frac{|t|\ln^{r-1}L}{L}\right).
\]
Combining these estimates, we obtain
\begin{align*}
\zeta_{\omega,\Omega^+}(\bk|\calX_N;t)=\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{(-h_L)^mh_L^n}{m!n!}\widehat{\xi}(\bl|x;t)+O(N^C2^{-N}),
\end{align*}
proving (i). We now prove (ii). Since $d(\calX_N)=O(L^2)$, part~(ii) of Lemma~\ref{lem:frame_bound} gives, for every index $\bl$,
\begin{align*}
\zeta_{M,M'}(\bl|\calX_N;t)=O(N^C)
\end{align*}
uniformly for $M,M'\in\{-\infty,\infty\}\cup\ZZ_{\calX_N},M\prec M'$. Fix $1\leq i\leq r$ such that $k_i\geq 2$. Since
\[
\epsilon_{k_i}^{\calX_N}(j)=0,\quad j\in\ZZ^{x_3}\sqcup\ZZ^{x_4},
\]
we can fix the point corresponding to the $i$th component and apply the preceding estimate to the sums on either side of that point to obtain
\begin{align*}
|\zeta_{-\infty,\omega^+}(\bk|\calX_N;t)|+|\zeta_{\Omega,\infty}(\bk|\calX_N;t)|
&\ll N^C\sum_{L\leq |n|}\left(\frac 1{|n+t|^{k_i}}+\frac 1{|n+x+t|^{k_i}}\right)\\
&\ll N^C\sum_{L\leq |n|}\frac 1{n^2}\\
&=O(N^C2^{-N}).
\end{align*}
Here we used the fact that, for all sufficiently large $N$,
\[
L\geq 2(1+|x|+|t|).
\]
Next, the definition gives
\begin{align*}
\widehat{\zeta}(\bk|\calX_N;t)=\sum_{(\bk_1,\bk_2,\bk_3)=\bk}\zeta_{-\infty,\omega^+}(\bk_1|\calX_N;t)\zeta_{\omega,\Omega^+}(\bk_2|\calX_N;t)\zeta_{\Omega,\infty}(\bk_3|\calX_N;t).
\end{align*}
If at least one of $\bk_1$ and $\bk_3$ has a component greater than or equal to $2$, then the corresponding term is $O(N^C2^{-N})$ by the preceding estimates. On the other hand, if $\bk_2$ has a component greater than or equal to $2$, the relation
\[
(\{1\}^m,\bl,\{1\}^n)=\bk_2
\]
implies that the index $\bl$ also has a component greater than or equal to $2$. Thus part~(ii) of Lemma~\ref{lem:xi_asymp} and the periodicity of $\widehat{\xi}(\bl|x;t)$ in $t$ give
\[
\widehat{\xi}(\bl|x;t)=O(e^{-2\pi|\Im(t)|})
\]
uniformly for $t$ satisfying $\dist(t,\ZZ\sqcup(\ZZ-x))\geq\delta$. Since $h_L=O(N)$, part~(i) now gives
\[
\zeta_{\omega,\Omega^+}(\bk_2|\calX_N;t)=O(N^C(e^{-2\pi|\Im(t)|}+2^{-N})).
\]
It follows that
\[
\widehat{\zeta}(\bk|\calX_N;t)=O(N^C(e^{-2\pi|\Im(t)|}+2^{-N})),
\]
proving (ii).
\end{proof}

\begin{Lem}\label{lem:xi_bound2}
Define $L,y_N,\calX_N,\omega,\Omega$ as in Lemma~\ref{lem:xi_bound}. For every nonempty index $\bk$, we have
\begin{align*}
\zeta_{\calG,\Omega,\omega^++\tau}(\bk|\calX_N;t+m\tau)&=\begin{cases}
O(N^{-1}),&\bk=(\{1\}^r)\\
O(N^C2^{-N}),&\mathrm{otherwise}
\end{cases}
\end{align*}
uniformly for $0\leq m\leq\frac N2$ and locally uniformly in $t$ in a sufficiently small neighborhood of $0$.
\end{Lem}

\begin{proof}
In the estimates that follow, $C$ denotes a positive constant depending on the index and may vary from one formula to another. Let $t$ range over a compact subset of a sufficiently small neighborhood of $0$. First, by definition,
\begin{align*}
\zeta_{\calG,\Omega,\omega^++\tau}(\bk|\calX_N;t+m\tau)=\sum_{(\bk_1,\bk_2)=\bk}\zeta_{\Omega,\infty}(\bk_1|\calX_N;t+m\tau)\zeta_{-\infty,\omega^+}(\bk_2|\calX_N;t+(m+1)\tau).
\end{align*}
For either choice of $u$, namely $t+m\tau$ or $t+(m+1)\tau$, we have
\[
|u|=O(N),\quad -\Im(a-y_N+u),\Im(b+y_N+u)\gg N
\]
uniformly for $0\leq m\leq \frac N2$. Thus part~(ii) of Lemma~\ref{lem:frame_bound} and the argument in the proof of part~(ii) of Lemma~\ref{lem:xi_bound} give, for every index $\bl$,
\begin{align*}
|\zeta_{\Omega,\infty}(\bl|\calX_N;t+m\tau)|+|\zeta_{-\infty,\omega^+}(\bl|\calX_N;t+(m+1)\tau)|=\begin{cases}
O(N^C),&\wt(\bl)=\dep(\bl)\\
O(N^C2^{-N}),&\mathrm{otherwise}
\end{cases}.
\end{align*}
This proves the desired estimate when $\bk$ has a component greater than or equal to $2$. We now consider the case $\bk=(\{1\}^r)$. First, for either choice of $u$, namely $t+m\tau$ or $t+(m+1)\tau$, we have
\begin{align*}
\sum_{\substack{n<-L\ \mathrm{or}\ L\leq n}}\sum_{j=1}^4\frac 1{|n+x_j+u|^2}
&\ll\sum_{L\leq |n|}\frac 1{n^2}+\sum_{j=3}^4\sum_{n\in\ZZ}\frac 1{|n+x_j+u|^2}\\
&=O(L^{-1}+N^{-1})\\
&=O(N^{-1}).
\end{align*}
Here we used the estimate
\[
\sum_{n\in\ZZ}\frac 1{|n+z|^2}=O(|\Im(z)|^{-1}),\qquad |\Im(z)|\to\infty.
\]
We first treat the case $r=1$. The preceding tail estimate and the identity
\[
\frac 1{n+x_j+t+(m+1)\tau}-\frac 1{n+x_j+t+m\tau}=-\frac{\tau}{(n+x_j+t+m\tau)(n+x_j+t+(m+1)\tau)}
\]
give
\begin{align*}
&\zeta_{\calG,\Omega,\omega^++\tau}(1|\calX_N;t+m\tau)\\
&=\zeta_{\Omega,\infty}(1|\calX_N;t+m\tau)+\zeta_{-\infty,\omega^+}(1|\calX_N;t+m\tau)+O(N^{-1})\\
&=\sum_{\substack{n<-L\ \mathrm{or}\ L\leq n}}\Biggl(\frac 1{n+t+m\tau}+\frac 1{n+x+t+m\tau}\\
&\qquad\qquad{}-\frac 1{n+a-y_N+t+m\tau}-\frac 1{n+b+y_N+t+m\tau}\Biggr)+O(N^{-1}).
\end{align*}
On the other hand, since $|t+m\tau|=O(N)$, we have, for $j=1,2$,
\begin{align*}
\lim_{M\to\infty}\sum_{\substack{-M\leq n<M\\n<-L\ \mathrm{or}\ L\leq n}}\frac 1{n+x_j+t+m\tau}
&=\sum_{L\leq n}\left(\frac 1{n+x_j+t+m\tau}+\frac 1{-n-1+x_j+t+m\tau}\right)\\
&=O\left(N\sum_{L\leq n}\frac 1{n^2}\right)\\
&=O(NL^{-1}).
\end{align*}
Also, for $j=3,4$, we have
\[
\sum_{-L\leq n<L}\frac 1{|n+x_j+t+m\tau|}=O(L^{-1}).
\]
Thus the partial fraction expansion of the cotangent function gives
\begin{align*}
\zeta_{\calG,\Omega,\omega^++\tau}(1|\calX_N;t+m\tau)
&=-\pi\cot\pi(a-y_N+t+m\tau)-\pi\cot\pi(b+y_N+t+m\tau)+O(N^{-1})\\
&=O(N^{-1}),
\end{align*}
where the last equality follows from
\[
\pi\cot\pi z=\mp\pi i+O(e^{-2\pi|\Im(z)|}),\qquad \Im(z)\to\pm\infty.
\]
Next, in the ring of formal power series in $v$, the definition gives
\begin{align*}
&\sum_{0\leq r}\zeta_{\calG,\Omega,\omega^++\tau}(\{1\}^r|\calX_N;t+m\tau)v^r\\
&=\prod_{L\leq n}
\frac{\displaystyle\left(1+\frac v{n+t+m\tau}\right)\left(1-\frac v{n+a-y_N+t+m\tau}\right)}
{\displaystyle\left(1-\frac v{n+x+t+m\tau}\right)\left(1+\frac v{n+b+y_N+t+m\tau}\right)}\\*
&\quad\cdot\prod_{n<-L}
\frac{\displaystyle\left(1+\frac v{n+t+(m+1)\tau}\right)\left(1-\frac v{n+a-y_N+t+(m+1)\tau}\right)}
{\displaystyle\left(1-\frac v{n+x+t+(m+1)\tau}\right)\left(1+\frac v{n+b+y_N+t+(m+1)\tau}\right)}.
\end{align*}
Take logarithms on both sides. The coefficient of $v$ on the right is $O(N^{-1})$, as shown above. For $k\geq 2$, the absolute value of the coefficient of $v^k$ is bounded above by
\begin{align*}
&\frac 1k\sum_{j=1}^4\left(\sum_{L\leq n}\frac 1{|n+x_j+t+m\tau|^k}+\sum_{n<-L}\frac 1{|n+x_j+t+(m+1)\tau|^k}\right)\\
&\ll\sum_{j=1}^4\left(\sum_{L\leq n}\frac 1{|n+x_j+t+m\tau|^2}+\sum_{n<-L}\frac 1{|n+x_j+t+(m+1)\tau|^2}\right)\\
&=O(N^{-1}).
\end{align*}
Thus, for every positive integer $r$, we have
\[
\zeta_{\calG,\Omega,\omega^++\tau}(\{1\}^r|\calX_N;t+m\tau)=O(N^{-1}),
\]
as desired.
\end{proof}

\begin{Lem}\label{lem:xi_limit}
Let $x,a,b$ be complex numbers. For a positive integer $N$, put
\[
y_N:=4^N+\left(N+\frac 12\right)\tau.
\]
\begin{enumerate}[(i)]
\item Suppose that $a\notin \frac{\tau}2+\ZZ(\tau)$ and set $\calX_N:=(0,x,a-y_N,b+y_N)$. For every admissible index $\bk$, we have
\begin{align*}
\lim_{N\to\infty}\zeta_\calG(\bk|\calX_N ;t)=\xi_\calG(\bk|x;t).
\end{align*}
Moreover, in the ring of formal power series in $v$, we have
\begin{align*}
\lim_{N\to \infty}\frac{\sum_{0\leq j}\zeta_\calG(\bk,\{1\}^j|\calX_N ;t)v^j}{\sum_{0\leq j}\zeta_\calG(\{1\}^j|\calX_N ;t)v^j}=\frac{\sum_{0\leq j}\xi_\calG^*(\bk,\{1\}^j|x;t)v^j}{\sum_{0\leq j}\xi_\calG^*(\{1\}^j|x;t)v^j}.
\end{align*}
\item Set $\calX_N:=(a-y_N,b-y_N,x-2y_N,0)$. For every index $\bk$ having a component greater than or equal to $2$, there exists a constant $0<c<1$ such that
\[
\zeta_{\calG,-\infty\tau,0}(\bk|\calX_N ;t)=O(c^N).
\]
\end{enumerate}
The convergence in (i) and the estimate in (ii) are locally uniform in a sufficiently small neighborhood of $t=0$.
\end{Lem}
\begin{proof}
In the estimates that follow, $C$ denotes a positive constant depending on the index and may vary from one formula to another. Let $t$ range over a compact subset of a sufficiently small neighborhood of $0$. Put
\[
L:=2^N,\quad M:=\lceil \ln^2 N\rceil,\quad q:=e^{2\pi i\tau}.
\]
We first prove (i). Define $\calX_N,\omega,\Omega,h_L$ as in Lemma~\ref{lem:xi_bound}. By assumption,
\begin{align*}
\dist(a-y_N,\ZZ(\tau))=\dist\left(a-\frac{\tau}2,\ZZ(\tau)\right)>0
\end{align*}
and $\Im(b+y_N)\to\infty$. Since $d(\calX_N )=O(L^2)$, applying part~(ii) of Lemma~\ref{lem:frame_bound} to each $\ZZ_{\calX_N }+m\tau$ gives, for every index $\bl$,
\begin{align*}
\zeta_{\calG,\omega',\Omega'}(\bl|\calX_N ;t)=O(N^C)
\end{align*}
uniformly for $0\preceq \omega'\prec\Omega'\preceq (2N+1)\tau$. Moreover, for a sufficiently large constant $A>0$, part~(ii) of Lemma~\ref{lem:frame_bound} gives
\begin{align*}
\sup_{\Im(z)=\Im(y_N)+A}|\widehat{\zeta}(\bl|\calX_N ;z)|=O(N^C).
\end{align*}
Thus, for every nonempty index $\bl$, periodicity and the maximum modulus principle give, as in the proof of Lemma~\ref{lem:asymp},
\[
\widehat{\zeta}(\bl|\calX_N ;z)=O(N^Ce^{-2\pi \Im(z-y_N)}),\qquad\Im(z)\geq \Im(y_N)+A
\]
and hence
\[
\sum_{2N<m}|\widehat{\zeta}(\bl|\calX_N ;t+m\tau)|=O(N^C|q|^N).
\]
Combining these estimates, we find that, for every index $\bl$,
\[
\zeta_{\calG}(\bl|\calX_N ;t)=O(N^C).
\]
Next, for an index $\bl$, put
\[
\xi_{\calG,M}(\bl|x;t):=\sum_{(\bl_0,\dots,\bl_M)=\bl}\xi(\bl_0|x;t)\prod_{m=1}^M\widehat{\xi}(\bl_m|x;t+m\tau).
\]
We can write
\begin{align*}
\zeta_{\calG,\Omega^++M\tau}(\bl|\calX_N;t)&=\sum_{(\bl_0,\bh_1,\bl_1,\dots,\bh_M,\bl_M)=\bl}\zeta_{\Omega^+}(\bl_0|\calX_N;t)\\*
&\qquad\cdot \prod_{m=1}^M\zeta_{\calG,\Omega,\omega^++\tau}(\bh_m|\calX_N;t+(m-1)\tau)\zeta_{\omega,\Omega^+}(\bl_m|\calX_N;t+m\tau).
\end{align*}
As in the proof of part~(i) of Lemma~\ref{lem:xi_bound}, part~(i) of Lemma~\ref{lem:xi_asymp} gives
\begin{align*}
\zeta_{\Omega^+}(\bl|\calX_N;t)=\sum_{\substack{0\leq j\\(\bh,\{1\}^j)=\bl}}\frac{h_L^j}{j!}\xi(\bh|x;t)+O(N^C2^{-N}).
\end{align*}
Substituting this estimate and that of part~(i) of Lemma~\ref{lem:xi_bound} into the preceding decomposition and applying Lemma~\ref{lem:xi_bound2}, we obtain
\begin{align*}
&\sum_{\substack{0\leq j\\(\bh,\{1\}^j)=\bl}}\frac{(-h_L)^j}{j!}\zeta_{\calG,\Omega^++M\tau}(\bh|\calX_N;t)\\
&=\sum_{\substack{(\bl_0,\bh_1,\bl_1,\dots,\bh_M,\bl_M)=\bl\\\wt(\bh_1)=\dep(\bh_1),\dots,\wt(\bh_M)=\dep(\bh_M)}}\xi(\bl_0|x;t)\\*
&\qquad\cdot \prod_{m=1}^M\zeta_{\calG,\Omega,\omega^++\tau}(\bh_m|\calX_N;t+(m-1)\tau)\widehat{\xi}(\bl_m|x;t+m\tau)+O(N^C2^{-N}).
\end{align*}
Here we used the identity
\[
\sum_{\substack{0\leq i,j\\i+j=l}}\frac{h_L^i(-h_L)^j}{i!j!}=\delta_{l,0}.
\]
For each $\bh_m$ satisfying $\wt(\bh_m)=\dep(\bh_m)$, Lemma~\ref{lem:xi_bound2} gives
\begin{align*}
\zeta_{\calG,\Omega,\omega^++\tau}(\bh_m|\calX_N;t+(m-1)\tau)=\begin{cases}1,&\bh_m=\varnothing\\
O(N^{-1}),&\bh_m\neq\varnothing
\end{cases}.
\end{align*}
The sum of the terms in which all of $\bh_1,\dots,\bh_M$ are $\varnothing$ is $\xi_{\calG,M}(\bl|x;t)$. Moreover, part~(ii) of Lemma~\ref{lem:xi_asymp} gives
\[
\widehat{\xi}(\bl_m|x;t+m\tau)=O(1)
\]
uniformly for $m\geq 1$. We therefore obtain
\begin{align*}
\sum_{\substack{0\leq j\\(\bh,\{1\}^j)=\bl}}\frac{(-h_L)^j}{j!}\zeta_{\calG,\Omega^++M\tau}(\bh|\calX_N;t)&={\xi}_{\calG,M}(\bl|x;t)+O\left(\sum_{(\bl_0,\bh_1,\bl_1,\dots,\bh_M,\bl_M)=\bl}N^{-1}\right)\\
&={\xi}_{\calG,M}(\bl|x;t)+O\left(\frac{M^C}{N}\right).
\end{align*}
Here we used the fact that the number of tuples satisfying $(\bl_0,\bh_1,\bl_1,\dots,\bh_M,\bl_M)=\bl$ is
\[
\binom{2M+\dep(\bl)}{\dep(\bl)}=O(M^C).
\]
On the other hand, if $\bl$ has a component greater than or equal to $2$, then part~(ii) of Lemma~\ref{lem:xi_bound} gives
\begin{align*}
\zeta_{\Omega,\infty}(\bl|\calX_N;t+M\tau)&=O(N^C2^{-N})\\
\widehat{\zeta}(\bl|\calX_N;t+m\tau)&=O(N^C(|q|^m+2^{-N}))
\end{align*}
uniformly for $M<m\leq 2N$. Combining these bounds with the estimate
\[
\sum_{2N<m}|\widehat{\zeta}(\bl|\calX_N;t+m\tau)|=O(N^C|q|^N)
\]
proved above, we obtain, for every positive integer $n$,
\[
\zeta_{\calG,\Omega+M\tau,\infty\tau}(\bl|\calX_N;t)=O(N^{-n}).
\]
For each admissible index $\bk$, we combine this with the polynomial bounds at the beginning of the proof to obtain
\begin{align*}
\sum_{0\leq j}\zeta_\calG(\bk,\{1\}^j|\calX_N;t)v^j&=\left(\sum_{0\leq j}\zeta_{\calG,\Omega^++M\tau}(\bk,\{1\}^j|\calX_N;t)v^j\right)\sum_{0\leq j}\zeta_{\calG,\Omega+M\tau,\infty\tau}(\{1\}^j|\calX_N;t)v^j+O(N^{-n}).
\end{align*}
The preceding argument also gives the coefficientwise estimate
\[
e^{-h_Lv}\sum_{0\leq j}\zeta_{\calG,\Omega^++M\tau}(\bk,\{1\}^j|\calX_N;t)v^j=\sum_{0\leq j}\xi_{\calG,M}(\bk,\{1\}^j|x;t)v^j+O\left(\frac{M^C}{N}\right).
\]
Thus, for every admissible index $\bk$, we have, as $N\to\infty$,
\begin{align*}
\frac{\sum_{0\leq j}\zeta_\calG(\bk,\{1\}^j|\calX_N;t)v^j}{\sum_{0\leq j}\zeta_\calG(\{1\}^j|\calX_N;t)v^j}&=\frac{\sum_{0\leq j}\zeta_{\calG,\Omega^++M\tau}(\bk,\{1\}^j|\calX_N;t)v^j}{\sum_{0\leq j}\zeta_{\calG,\Omega^++M\tau}(\{1\}^j|\calX_N;t)v^j}+o(1)\\
&=\frac{\sum_{0\leq j}\xi_{\calG,M}(\bk,\{1\}^j|x;t)v^j}{\sum_{0\leq j}\xi_{\calG,M}(\{1\}^j|x;t)v^j}+o(1).
\end{align*}
By the proof of part~(i) of Proposition~\ref{prop:1var_harmonic}, the function $\xi_{\calG,M}(\cdot|x;t)$ satisfies the harmonic relation, and for every admissible index $\bl$ we have
\[
\lim_{M\to\infty}\xi_{\calG,M}(\bl|x;t)=\xi_\calG(\bl|x;t).
\]
It follows that
\[
\lim_{N\to\infty}\frac{\sum_{0\leq j}\zeta_{\calG}(\bk,\{1\}^j|\calX_N;t)v^j}{\sum_{0\leq j}\zeta_\calG(\{1\}^j|\calX_N;t)v^j}=\frac{\sum_{0\leq j}\xi_{\calG}^*(\bk,\{1\}^j|x;t)v^j}{\sum_{0\leq j}\xi_{\calG}^*(\{1\}^j|x;t)v^j}.
\]
This proves (i). We now prove (ii). Set
\[
\calX_N:=(a-y_N,b-y_N,x-2y_N,0),\quad \calY_N:=(0,b-a,x-a-y_N,-a+y_N).
\]
For each index $\bl$, the definition and periodicity give
\begin{align*}
\widehat{\zeta}(\bl|\calX_N;z)
&=\widehat{\zeta}(\bl|\calY_N;z+a-y_N)=\widehat{\zeta}\left(\bl\bigg|\calY_N;z+a-\left(N+\frac 12\right)\tau\right).
\end{align*}
Thus, for
\[
\Im(z)=-\frac{\Im(\tau)}2,\quad 0\leq\Re(z)\leq 1,
\]
we have
\[
\left|z+a-\left(N+\frac 12\right)\tau\right|=O(N)
\]
and, for all sufficiently large $N$,
\begin{align*}
\min\{&\dist(a-y_N+z,\ZZ),\dist(b-y_N+z,\ZZ),\dist(x-2y_N+z,\ZZ),\dist(z,\ZZ)\}\geq\frac{\Im(\tau)}2.
\end{align*}
Hence, by part~(ii) of Lemma~\ref{lem:frame_bound}, part~(ii) of Lemma~\ref{lem:xi_bound}, and periodicity, we have, for every nonempty index $\bl$,
\begin{align*}
\sup_{\Im(z)=-\frac{\Im(\tau)}2}|\widehat{\zeta}(\bl|\calX_N;z)|
=\begin{cases}
O(N^C),&\wt(\bl)=\dep(\bl)\\
O(N^C(|q|^N+2^{-N})),&\mathrm{otherwise}
\end{cases}.
\end{align*}
For all sufficiently large $N$, the function $\widehat{\zeta}(\bl|\calX_N;z)$ is holomorphic on $\Im(z)\leq-\frac{\Im(\tau)}2$ and satisfies
\[
\lim_{\Im(z)\to-\infty}\widehat{\zeta}(\bl|\calX_N;z)=0.
\]
Thus, as in the proof of (i), periodicity and the maximum modulus principle give
\begin{align*}
\widehat{\zeta}(\bl|\calX_N;z)
=\begin{cases}
O(N^Ce^{2\pi\Im(z)}),&\wt(\bl)=\dep(\bl)\\
O(N^C(|q|^N+2^{-N})e^{2\pi\Im(z)}),&\mathrm{otherwise}
\end{cases}
\end{align*}
uniformly for $\Im(z)\leq-\frac{\Im(\tau)}2$. It follows that
\begin{align*}
\sum_{m<0}|\widehat{\zeta}(\bl|\calX_N;t+m\tau)|
=\begin{cases}
O(N^C),&\wt(\bl)=\dep(\bl)\\
O(N^C(|q|^N+2^{-N})),&\mathrm{otherwise}
\end{cases}.
\end{align*}
On the other hand, since $d(\calX_N)=O(L^2)$, part~(ii) of Lemma~\ref{lem:frame_bound} gives, for every index $\bl$,
\[
\zeta_{-\infty,0}(\bl|\calX_N;t)=O(N^C).
\]
Furthermore, if $\bl$ has a component greater than or equal to $2$, then, arguing as in the proof of part~(ii) of Lemma~\ref{lem:xi_bound}, we obtain
\begin{align*}
|\zeta_{-\infty,0}(\bl|\calX_N;t)|
&\ll N^C\sum_{n\leq 0}\left(\frac 1{|n+a-y_N+t|^2}+\frac 1{|n+b-y_N+t|^2}\right)\\
&\ll N^C\sum_{n\leq 0}\frac 1{(L^2-n)^2}\\
&=O(N^C4^{-N}).
\end{align*}
Applying these estimates to the identity
\begin{align*}
&\zeta_{\calG,-\infty\tau,0}(\bl|\calX_N;t)\\
&=\sum_{\substack{0\leq j\\(\bl_1,\dots,\bl_j,\bl_{j+1})=\bl\\\bl_1,\dots,\bl_j\neq\varnothing}}
\sum_{m_1<\cdots<m_j<0}
\left(\prod_{i=1}^j\widehat{\zeta}(\bl_i|\calX_N;t+m_i\tau)\right)
\zeta_{-\infty,0}(\bl_{j+1}|\calX_N;t),
\end{align*}
we obtain, for every index $\bl$,
\begin{align*}
\zeta_{\calG,-\infty\tau,0}(\bl|\calX_N;t)
=\begin{cases}
O(N^C),&\wt(\bl)=\dep(\bl)\\
O(N^C(|q|^N+2^{-N})),&\mathrm{otherwise}
\end{cases}.
\end{align*}
Here we used the fact that if $\bl$ has a component greater than or equal to $2$, then at least one of $\bl_1,\dots,\bl_{j+1}$ has a component greater than or equal to $2$. It now suffices to impose the condition
\[
\max\left\{|q|,\frac 12\right\}<c<1
\]
on the constant $c$ to prove (ii).
\end{proof}

\begin{Prop}\label{prop:reg_limit}
For every $w\in\mathfrak{H}$, we have
\begin{align*}
\lim_{y\to i\infty}\xi_{\calG}^{\sh}(w|x,y)&=\xi_{\calG}^{\sh}(w|x)\\
\lim_{y\to i\infty}\xi_{\calG}^{\sh}(w|y,x)&=\lambda_{\calG}^{\sh}(w|x).
\end{align*}
\end{Prop}

\begin{proof}
We first prove the second identity. By Lemma~\ref{lem:frame_limit}, for every index $\bk$ we have
\begin{align*}
\lim_{y\to i\infty}\xi^+_\calG(\bk|y,x;t)&=\lambda_\calG^+(\bk|x;t)\\
\lim_{y\to i\infty}\widetilde{\xi}^-_\calG(\bk|y,x;t)&=\widetilde{\lambda}_\calG^-(\bk|x;t).
\end{align*}
Indeed, the first of these identities follows by applying the lemma to
\[
\calX_{y,x}^+=(0,y,1-x,x+y).
\]
For the second, we take
\[
\calX_{y,x}^-=(-y-x,-x,1-y-2x,0)
\]
and apply the second identity in part~(ii) of Lemma~\ref{lem:frame_limit}, then reverse the order by means of $\omega\mapsto -\omega$. Both limits are locally uniform in a neighborhood of $t=0$, so for every $w\in\mathfrak{H}$ we have
\[
\lim_{y\to i\infty}\widetilde{\xi}_\calG(w|y,x)=\widetilde{\lambda}_\calG(w|x).
\]
Hence, by definition,
\[
\lim_{y\to i\infty}{\xi}_\calG^{\sh}(w|y,x)={\lambda}_\calG^{\sh}(w|x).
\]
We now prove the first identity. Theorem~\ref{thm:reg_duality} and the second identity give
\[
\lim_{\Im(y)\to \infty}\xi_\calG^{\sh}(w|x,y)=\lim_{\Im(y)\to\infty}\xi_\calG^{\sh}(\iota(w)|y,x)=\lambda_\calG^{\sh}(\iota(w)|x),
\]
so the limit exists. Thus, for the sequence $y_N$ of Lemma~\ref{lem:xi_limit}, it suffices to prove that
\[
\lim_{N\to\infty}\xi_\calG^{\sh}(w|x,y_N)=\xi_\calG^{\sh}(w|x).
\]
For an admissible index $\bk$, put
\[
w:=YX^{k_1-1}\cdots YX^{k_r-1}.
\]
The estimates in the proof of Lemma~\ref{lem:xi_limit} give, for every index $\bl$,
\begin{align*}
\xi_\calG^+(\bl|x,y_N;t)=O(N^C),\quad \widetilde{\xi}_\calG^-(\bl|x,y_N;t)=O(N^C).
\end{align*}
If $\bl$ has a component greater than or equal to $2$, part~(ii) of Lemma~\ref{lem:xi_limit} gives the stronger estimate
\[
\widetilde{\xi}_{\calG}^-(\bl|x,y_N;t)=O(c^N).
\]
Since these estimates are locally uniform in a neighborhood of $t=0$, the definition gives
\[
\xi_\calG^-(\bl|x,y_N)=O(c^N)
\]
for every index $\bl$ having a component greater than or equal to $2$. Hence we have the coefficientwise estimate
\begin{align*}
&\sum_{0\leq n,m}\widetilde{\xi}_\calG(X^nwY^m|x,y_N)u^nv^m\\
&=\left(\sum_{0\leq m}\xi_\calG^+(\bk,\{1\}^m|x,y_N;u)v^m\right)\sum_{0\leq m}\xi_\calG^-(\{1\}^m|x,y_N)(-v)^m+O(N^Cc^N).
\end{align*}
When $\bk=\varnothing$, the error term vanishes and we have
\[
\sum_{0\leq n,m}\widetilde{\xi}_\calG(X^nY^m|x,y_N)u^nv^m=\left(\sum_{0\leq m}\xi_\calG^+(\{1\}^m|x,y_N;u)v^m\right)\sum_{0\leq m}\xi_\calG^-(\{1\}^m|x,y_N)(-v)^m.
\]
It follows that
\begin{align*}
&\sum_{0\leq n,m}\xi_\calG^{\sh}(X^nwY^m|x,y_N)u^nv^m\\
&=\left(\sum_{0\leq n,m}\xi_\calG^{\sh}(X^nY^m|x,y_N)u^nv^m\right)\frac{\sum_{0\leq m}\xi_\calG^+(\bk,\{1\}^m|x,y_N;u)v^m}{\sum_{0\leq m}\xi_\calG^+(\{1\}^m|x,y_N;u)v^m}+o(1).
\end{align*}
Here the regularization involves the factor
\[
\frac{\sin_\calG \pi(y_N-u)\sin_\calG\pi(y_N+v)}{\sin_\calG\pi y_N\sin_\calG\pi(y_N-u+v)}.
\]
By the quasiperiodicity of $\sin_\calG$, this factor equals
\[
\frac{\sin_\calG \pi\left(\frac{\tau}2-u\right)\sin_\calG\pi\left(\frac{\tau}2+v\right)}{\sin_\calG\frac{\pi\tau}2\sin_\calG\pi\left(\frac{\tau}2-u+v\right)}
\]
and hence is independent of $N$. By part~(i) of Lemma~\ref{lem:xi_limit}, we have
\begin{align*}
\lim_{N\to\infty}\frac{\sum_{0\leq m}\xi_\calG^+(\bk,\{1\}^m|x,y_N;u)v^m}{\sum_{0\leq m}\xi_\calG^+(\{1\}^m|x,y_N;u)v^m}=\frac{\sum_{0\leq m}\xi_\calG^*(\bk,\{1\}^m|x;u)v^m}{\sum_{0\leq m}\xi_\calG^*(\{1\}^m|x;u)v^m},
\end{align*}
and by Lemma~\ref{lem:xy_gen} and part~(i) of Lemma~\ref{lem:shifted_fac_limit}, we have
\begin{align*}
\lim_{N\to\infty}\left(\sum_{0\leq n,m}\xi_\calG^{\sh}(X^nY^m|x,y_N)u^nv^m\right)=\frac{\Gamma_\calG(1+u)\Gamma_\calG(1+v)}{\Gamma_\calG(1+u+v)}\frac{\Gamma_\calG(x)\Gamma_\calG(x+u-v)}{\Gamma_\calG(x+u)\Gamma_\calG(x-v)}.
\end{align*}
Moreover, the harmonic relation gives
\begin{align*}
\sum_{0\leq m}\xi_\calG^*(\{1\}^m|x;u)v^m&=\exp\left(\sum_{0<n}\frac{(-1)^{n-1}}{n}\xi_\calG^*(n|x;u)v^n\right),
\end{align*}
whence
\begin{align*}
\frac{\sum_{0\leq m}\xi_\calG^*(\{1\}^m|x;u)v^m}{\sum_{0\leq m}\xi_\calG^*(\{1\}^m|x)v^m}&=\prod_{0\prec \omega\in\ZZ(\tau)}\frac{\omega(\omega+u+v)}{(\omega+u)(\omega+v)}\frac{(\omega+x-1+u)(\omega+x-1-v)}{(\omega+x-1)(\omega+x-1+u-v)}\\
&=\frac{\Gamma_\calG(1+u)\Gamma_\calG(1+v)}{\Gamma_\calG(1+u+v)}\frac{\Gamma_\calG(x)\Gamma_\calG(x+u-v)}{\Gamma_\calG(x+u)\Gamma_\calG(x-v)}.
\end{align*}
Combining these identities, we obtain
\begin{align*}
&\lim_{N\to\infty}\sum_{0\leq n,m}\xi_\calG^{\sh}(X^nwY^m|x,y_N)u^nv^m\\
&=\frac{\Gamma_\calG(1+u)\Gamma_\calG(1+v)}{\Gamma_\calG(1+u+v)}\frac{\Gamma_\calG(x)\Gamma_\calG(x+u-v)}{\Gamma_\calG(x+u)\Gamma_\calG(x-v)}\frac{\sum_{0\leq m}\xi_\calG^*(\bk,\{1\}^m|x;u)v^m}{\sum_{0\leq m}\xi_\calG^*(\{1\}^m|x;u)v^m}\\
&=\frac{\sum_{0\leq m}\xi_\calG^*(\bk,\{1\}^m|x;u)v^m}{\sum_{0\leq m}\xi_\calG^*(\{1\}^m|x)v^m}\\
&=\sum_{0\leq n,m}\xi_\calG^{\sh}(X^nwY^m|x)u^nv^m.
\end{align*}
Comparing the coefficients of $u^nv^m$ gives the desired identity, since every word is obtained in this way from an admissible index, possibly empty.
\end{proof}

For an index $\bk=(k_1,\dots,k_r)$, put $\lambda^{+,\star}_\calG(\bk|x;t):=\lambda^{+}_\calG(\bk^\star|x;t),\quad\chi^{+,\star}_\calG(\bk|x;t):=\chi^{+}_\calG(\bk^\star|x;t)$ and define
\begin{align*}
\lambda_{\calGK}(\bk|x;u,v)&:=\sum_{i=0}^r(-1)^{r-i}\lambda_\calG^+(k_1,\dots,k_i|x;u)\chi^{+,\star}_\calG(k_r,\dots,k_{i+1}|1-x;v)\\
\chi_{\calGK}(\bk|x;u,v)&:=\sum_{i=0}^r(-1)^{r-i}\chi_\calG^+(k_1,\dots,k_i|x;u)\lambda^{+,\star}_\calG(k_r,\dots,k_{i+1}|1-x;v).
\end{align*}
Also set
\[
\lambda_{\calGK}^\star(\bk|x;u,v):=\lambda_{\calGK}(\bk^\star|x;u,v),\quad \chi_{\calGK}^\star(\bk|x;u,v):=\chi_{\calGK}(\bk^\star|x;u,v).
\]
In this notation, when $u=0$ we omit $u$. For example, $\lambda_{\calGK}(\bk|x;v):=\lambda_{\calGK}(\bk|x;0,v)$. Next, for an index $\bk=(k_1,\dots,k_r)$ and $\Omega\in\ZZ_+(\tau)$, define
\begin{align*}
\xi_{\calGK,\Omega}^\diamondsuit(\bk;t):=\zeta_{\calG,\Omega-1+x}(S_x((z_{k_1}+(-1)^{k_1-1}z_{k_1,x})\cdots(z_{k_r}+(-1)^{k_r-1}z_{k_r,x})))|_{x=1-\Omega-t}.
\end{align*}
Set
\[
\xi_{\calGK,\Omega}^{\diamondsuit,\star}(\bk;t):=\xi_{\calGK,\Omega}^{\diamondsuit}(\bk^\star;t)
\]
and write the corresponding families indexed by $\Omega\in\ZZ_+(\tau)$ as
\begin{align*}
\xi_{\calGK}^{\diamondsuit}(\bk;t)&:=(\xi_{\calGK,\Omega}^{\diamondsuit}(\bk;t))_{\Omega}\\
\xi_{\calGK}^{\diamondsuit,\star}(\bk;t)&:=(\xi_{\calGK,\Omega}^{\diamondsuit,\star}(\bk;t))_{\Omega}.
\end{align*}
For $\Omega\in\ZZ_+(\tau)$, we write
\[
\xi_{\calGK,\Omega}^\diamondsuit(\bk|x;t):=\xi_{\calEK,\Omega}^\diamondsuit(\bk|x;t),\quad\xi_{\calGK,\Omega}^{\diamondsuit,\star}(\bk|x;t):=\xi_{\calEK,\Omega}^{\diamondsuit,\star}(\bk|x;t).
\]

\begin{Lem}\label{lem:frame_limit2}
For $\calX=(x_1,x_2,x_3,x_4)$, put $\calX^{(x)}:=(x_1,x_2,x_3+x,x_4-x)$. Also set
\[
h(x):=\sum_{0<n}\left(\frac 2n-\frac 1{n+x}-\frac 1{n-x}\right).
\]
\begin{enumerate}[(i)]
\item For every index $\bk$ and all $M,N\in\ZZ^{x_1}\sqcup\ZZ^{x_2}$, we have
\begin{align*}
\lim_{x\to\pm i\infty}\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk}}\frac{(-h(x))^n}{n!}\zeta_{M,\infty}(\bl|\calX^{(x)};t)&=\zeta_{M,\infty}((\bk|\calX)_{1,2};t)\\
\lim_{x\to\pm i\infty}\sum_{\substack{0\leq m\\(\{1\}^m,\bl)=\bk}}\frac{h(x)^m}{m!}\zeta_{-\infty,N}(\bl|\calX^{(x)};t)&=\zeta_{-\infty,N}((\bk|\calX)_{1,2};t)\\
\lim_{x\to\pm i\infty}\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{h(x)^m(-h(x))^n}{m!n!}\zeta_{-\infty,\infty}(\bl|\calX^{(x)};t)&=\zeta_{-\infty,\infty}((\bk|\calX)_{1,2};t).
\end{align*}
The convergence is locally uniform in $t$ wherever the denominators do not vanish and uniform in the real part of $x$.
\item For every index $\bk$ and all $\omega,\Omega\in\ZZ^{x_1}(\tau)\sqcup\ZZ^{x_2}(\tau)$, we have
\begin{align*}
\lim_{x\to\pm i\infty}\zeta_{\calG,\omega,\Omega}(\bk|\calX^{(x)};t)=\zeta_{\calG,\omega,\Omega}((\bk|\calX)_{1,2};t).
\end{align*}
The convergence is locally uniform in $t$ wherever the denominators do not vanish and uniform in the real part of $x$.
\end{enumerate}
\end{Lem}

\begin{proof}
In what follows, $C$ denotes a positive integer depending on the index and may vary from one formula to another. Put
\[
L:=\lfloor|x|^{\frac 12}\rfloor,\quad h_L:=2\zeta_L(1).
\]
We prove (i). First, arguing as in the proof of part~(i) of Lemma~\ref{lem:xi_asymp}, we obtain
\begin{align*}
\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk}}\frac{(-h_L)^n}{n!}\zeta_{M,L+x_1}((\bl|\calX)_{1,2};t)&=\zeta_{M,\infty}((\bk|\calX)_{1,2};t)+O\left(\frac{\ln^CL}{L}\right).
\end{align*}
Moreover, since
\begin{align*}
\sum_{-L\leq n<L}\left(\frac 1{|n+x_3+x+t|}+\frac 1{|n+x_4-x+t|}\right)=O\left(\frac{L}{|x|}\right)=O(L^{-1}),
\end{align*}
the argument in the proof of part~(i) of Lemma~\ref{lem:xi_bound} gives
\[
\zeta_{M,L+x_1}(\bk|\calX^{(x)};t)=\zeta_{M,L+x_1}((\bk|\calX)_{1,2};t)+O\left(\frac{\ln^CL}{L}\right).
\]
Hence
\begin{align*}
\sum_{\substack{0\leq m\\(\bl,\{1\}^m)=\bk}}\frac{(-h_L)^m}{m!}\zeta_{M,L+x_1}(\bl|\calX^{(x)};t)&=\zeta_{M,\infty}((\bk|\calX)_{1,2};t)+O\left(\frac{\ln^CL}{L}\right).
\end{align*}
Next, put $\Omega:=L-1+x_4-x$. By part~(ii) of Lemma~\ref{lem:frame_bound} and the argument in the proof of part~(ii) of Lemma~\ref{lem:xi_bound}, for every index $\bl$ having a component greater than or equal to $2$ we have
\begin{align*}
\zeta_{\Omega,\infty}(\bl|\calX^{(x)};t)&=O\left(\frac{\ln^CL}{L}\right).
\end{align*}
On the other hand,
\begin{align*}
\zeta_{\Omega,\infty}(1|\calX^{(x)};t)&=\sum_{L\leq n}\left(\frac 1{n+x_1+t}+\frac 1{n+x_2+t}-\frac 1{n+x_3+x+t}-\frac 1{n+x_4-x+t}\right)\\
&=\sum_{L\leq n}\left(\frac 2n-\frac 1{n+x}-\frac 1{n-x}\right)+O\left(\frac 1L+\frac 1{|\Im(x)|}\right)\\
&=h(x)-h_L+O\left(|\Im(x)|^{-\frac 12}\right).
\end{align*}
Thus, as in the proof of Lemma~\ref{lem:xi_bound2}, we take the logarithm of the generating function. In the ring of formal power series in $v$, this gives the coefficientwise estimate
\[
e^{-(h(x)-h_L)v}\sum_{0\leq j}\zeta_{\Omega,\infty}(\{1\}^j|\calX^{(x)};t)v^j=1+O\left(|\Im(x)|^{-\frac 12}\right).
\]
Now
\[
\zeta_{M,\infty}(\bk|\calX^{(x)};t)=\sum_{(\bk_1,\bk_2)=\bk}\zeta_{M,L+x_1}(\bk_1|\calX^{(x)};t)\zeta_{\Omega,\infty}(\bk_2|\calX^{(x)};t),
\]
so combining the bound $h(x)=O(\ln |x|)$ with the preceding estimates gives
\[
\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk}}\frac{(-h(x))^n}{n!}\zeta_{M,\infty}(\bl|\calX^{(x)};t)=\zeta_{M,\infty}((\bk|\calX)_{1,2};t)+O\left(\frac{\ln^C L}{L}+\frac 1{|\Im(x)|^{\frac 12}}\right),
\]
proving the first identity. For the second, we use
\[
\sum_{n<-L}\left(\frac 1{n+x_1+t}+\frac 1{n+x_2+t}-\frac 1{n+x_3+x+t}-\frac 1{n+x_4-x+t}\right)=-h(x)+h_L+O\left(|\Im(x)|^{-\frac 12}\right)
\]
and argue in the same way. The third identity follows by splitting the sum at a fixed point and applying the first two identities. We now prove (ii). Choose integers $m,n$ such that $\omega\in\ZZ_\calX+m\tau,\Omega\in\ZZ_\calX+n\tau$. The case $m\geq n$ is clear, so suppose that $m<n$. By definition,
\begin{align*}
\zeta_{\calG,\omega,\Omega}(\bk|\calX^{(x)};t)
&=\sum_{(\bk_m,\dots,\bk_n)=\bk}
\zeta_{\omega-m\tau,\infty}(\bk_m|\calX^{(x)};t+m\tau)\\*
&\qquad\cdot \left(\prod_{j=m+1}^{n-1}\widehat{\zeta}(\bk_j|\calX^{(x)};t+j\tau)\right)
\zeta_{-\infty,\Omega-n\tau}(\bk_n|\calX^{(x)};t+n\tau).
\end{align*}
Since
\[
\sum_{\substack{0\leq a,b\\a+b=l}}\frac{(-h(x))^ah(x)^b}{a!b!}=\delta_{l,0},
\]
the sum over decompositions in the preceding formula is unchanged if we replace each factor by the sum inside the limit in the corresponding identity in (i). Thus (i) gives
\begin{align*}
&\lim_{x\to\pm i\infty}\zeta_{\calG,\omega,\Omega}(\bk|\calX^{(x)};t)\\
&=\sum_{(\bk_m,\dots,\bk_n)=\bk}
\zeta_{\omega-m\tau,\infty}((\bk_m|\calX)_{1,2};t+m\tau)
\left(\prod_{j=m+1}^{n-1}\widehat{\zeta}((\bk_j|\calX)_{1,2};t+j\tau)\right)
\zeta_{-\infty,\Omega-n\tau}((\bk_n|\calX)_{1,2};t+n\tau)\\
&=\zeta_{\calG,\omega,\Omega}((\bk|\calX)_{1,2};t).
\end{align*}
The uniformity of the convergence also follows from (i).
\end{proof}

\Needspace{6\baselineskip}
\begin{Lem}\label{lem:gk_limit}
Let $\bk$ be an index. The following assertions hold.
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v$, we have
\begin{align*}
\lim_{y\to i\infty}\xi_\calGK(\bk|x,y;u,v)&=\chi_{\calGK}(\bk|x;u,v)\\
\lim_{y\to i\infty}\xi_\calGK(\bk|y,x;u,v)&=\lambda_{\calGK}(\bk|1-x;u,v).
\end{align*}
\item For $\Omega\in\ZZ_+(\tau)$, we have, in the ring of formal power series in $t$,
\begin{align*}
\lim_{x\to \pm i\infty}\xi_{\calGK,\Omega}^{\diamondsuit}(\bk|x;t)=\xi_{\calGK,\Omega}^{\diamondsuit}(\bk;t).
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
We first prove (i). By definition,
\begin{align*}
\calX_{1-x-y,y}^+&=(0,1-x-y,1-y,1-x),\quad \calX_{1-x-y,x}^+=(0,1-x-y,1-x,1-y).
\end{align*}
Thus, applying the second identity in part~(ii) of Lemma~\ref{lem:frame_limit} and reversing the order by means of $\omega\mapsto -\omega$, we obtain
\begin{align*}
\lim_{y\to i\infty}\xi_{\calGK}^+(\bk|x,y;t)&=\chi_\calG^+(\bk|x;t)\\
\lim_{y\to i\infty}\xi_{\calGK}^+(\bk|y,x;t)&=\lambda_\calG^+(\bk|1-x;t).
\end{align*}
On the other hand, the proof of Theorem~\ref{thm:reg_duality} gives the identity
\begin{align*}
\xi_\calGK^-(\bk|x,y;t)&=\xi_\calGK^+(\bk^\star|y,x;t),
\end{align*}
from which we also obtain
\begin{align*}
\lim_{y\to i\infty}\xi_{\calGK}^-(\bk|x,y;t)&=\lambda_\calG^{+,\star}(\bk|1-x;t)\\
\lim_{y\to i\infty}\xi_{\calGK}^-(\bk|y,x;t)&=\chi_\calG^{+,\star}(\bk|x;t).
\end{align*}
All these limits are locally uniform in a sufficiently small neighborhood of $t=0$, proving (i). We now prove (ii). Set
\[
\calX^{(x)}=(0,\Omega+t,\Omega+t+x,1-x)=\calX_{\Omega+t,1-x-\Omega-t}^+.
\]
By part~(ii) of Lemma~\ref{lem:frame_limit2}, we have
\begin{align*}
\lim_{x\to\pm i\infty}\xi_{\calGK,\Omega}^{\diamondsuit}(\bk|x;t)
&=(-1)^{\wt(\bk)}\lim_{x\to\pm i\infty}\zeta_{\calG,t,0}(\overleftarrow{\bk}|\calX^{(x)})
=(-1)^{\wt(\bk)}\zeta_{\calG,t,0}((\overleftarrow{\bk}|\calX^{(x)})_{1,2}).
\end{align*}
Reversing the order by means of $\omega\mapsto-\omega$ gives
\begin{align*}
(-1)^{\wt(\bk)}\zeta_{\calG,t,0}((\overleftarrow{\bk}|\calX^{(x)})_{1,2})
&=\left.\zeta_{\calG,\Omega-1+y}(S_y((z_{k_1}+(-1)^{k_1-1}z_{k_1,y})\cdots(z_{k_r}+(-1)^{k_r-1}z_{k_r,y})))\right|_{y=1-\Omega-t}\\
&=\xi_{\calGK,\Omega}^{\diamondsuit}(\bk;t).
\end{align*}
The estimates in the proof of Lemma~\ref{lem:frame_limit2} are also locally uniform in each component of the frame wherever the denominators do not vanish. Thus the convergence above is locally uniform in a sufficiently small neighborhood of $t=0$, giving the desired identity.
\end{proof}

\begin{Thm}[Kaneko--Xu--Yamamoto-type identity]\label{thm:1var_kxy}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every $w\in Y\mathfrak{H}$, we have, in the ring of formal power series in $u,v$,
\begin{align*}
&\xi^{\sh}_\calG\left(\phi\left(\frac 1{1-Xu}w(X+Y)\frac 1{1-Xv}\right)\bigg|x\right)\\
&=\frac{\Gamma_\calG(x)\Gamma_\calG(x+u)^2}{\Gamma_\calG(x-v)\Gamma_\calG(x+v)\Gamma_\calG(x+2u)}\frac{\pi}{\sin_\calG\pi(u-v)}\chi_\calGK(w|x;u,v)\\
&\lambda^{\sh}_\calG\left(\phi\left(\frac 1{1-Xu}w(X+Y)\frac 1{1-Xv}\right)\bigg|x\right)\\
&=\frac{\Gamma_\calG(x)\Gamma_\calG(x+v)^2}{\Gamma_\calG(x-u)\Gamma_\calG(x+u)\Gamma_\calG(x+2v)}\frac{\pi}{\sin_\calG\pi(u-v)}\lambda_\calGK(w|1-x;u,v).
\end{align*}
\item For every nonempty index $\bk$, we have, in the ring of formal power series in $t$,
\begin{align*}
\sum_{0\leq j}(-1)^j\xi_\calG((\bk^\vee)^\star\circledast\{1\}^{j+1}|x)t^{j+1}&=\chi_\calGK^{\star}(\bk|x;t)\\
\sum_{0\leq j}(-1)^j\lambda_\calG((\bk^\vee)^\star\circledast\{1\}^{j+1}|x)t^{j+1}&=\lambda_\calGK^{\star}(\bk|1-x+t;t)\\
\sum_{0\leq j}(-1)^j\zeta_\calG^\diamondsuit((\bk^\vee)^\star\circledast\{1\}^{j+1})t^{j+1}&=\xi_\calGK^{\diamondsuit,\star}(\bk;t).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
To prove (i), take the limits $y\to i\infty$ and $x\to i\infty$ separately in Theorem~\ref{thm:reg_kxy} and apply part~(i) of Lemma~\ref{lem:shifted_fac_limit}, Proposition~\ref{prop:reg_limit}, and part~(i) of Lemma~\ref{lem:gk_limit}. The first two identities in (ii) follow by taking the same limits in Corollary~\ref{cor:kxy} and applying Proposition~\ref{prop:limit} and part~(i) of Lemma~\ref{lem:gk_limit}. For the last identity, take $\Omega\in\ZZ_+(\tau)$ in Theorem~\ref{thm:kxy}, let $x\to i\infty$, and apply Proposition~\ref{prop:limit} and part~(ii) of Lemma~\ref{lem:gk_limit}.
\end{proof}

In what follows, for an admissible index $\bk$ we use $\zeta_\calG(\bk)$ as defined in Section~\ref{subsec:def_zeta} below and put $\zeta^\star_\calG(\bk):=\zeta_\calG(\bk^\star)$. For a nonempty index $\bk$ and a nonnegative integer $n$, define
\begin{align*}
\xi_\calG^{\star,\sh}(\bk_\up,\{1\}^n|x)&:=[t^{n+1}]\chi_\calGK^\star(\bk^\vee|x;t)\\
\lambda_\calG^{\star,\sh}(\bk_\up,\{1\}^n|x)&:=[t^{n+1}]\lambda_\calGK^\star(\bk^\vee|1-x;t)\\
\zeta_\calG^{\star,\sh}(\bk_\up,\{1\}^n)&:=(-1)^n\zeta_\calG(\bk^\star\circledast\{1\}^{n+1}).
\end{align*}
Also set
\[
\xi_\calG^{\star,\sh}(\{1\}^n|x):=\lambda_\calG^{\star,\sh}(\{1\}^n|x):=\zeta_\calG^{\star,\sh}(\{1\}^n):=\delta_{n,0}.
\]
For $f\in\{\xi,\lambda\}$ and an admissible index $\bk$, put
\[
f_\calG^\star(\bk|x):=f_\calG(\bk^\star|x).
\]
We now give the Eisenstein analogue of our earlier result~\cite[Corollary~2.9 (ii), (iii), (iv)]{ma3}.

\begin{Cor}\label{cor:1var_kxy}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every nonempty index $\bk$ and every nonnegative integer $n$, we have
\begin{align*}
\xi_\calG^{\star,\sh}(\bk_\up,\{1\}^n|x)&=(-1)^n\xi_\calG(\bk^\star\circledast\{1\}^{n+1}|x)\\
\lambda_\calG^{\star,\sh}(\bk_\up,\{1\}^n|x)&=\sum_{j=0}^n\frac{(-1)^{n-j}}{j!}\left(\frac d{dx}\right)^j\lambda_\calG(\bk^\star\circledast\{1\}^{n-j+1}|x).
\end{align*}
\item Let $\bk=(k_1,\dots,k_r)$ be a nonempty admissible index with all components at most $3$ and with $k_1\leq 2$. For every nonnegative integer $n$, we have
\begin{align*}
\xi_\calG^{\star,\sh}(\bk,\{1\}^n|x)=\lambda_\calG^{\star,\sh}(\bk,\{1\}^n|x).
\end{align*}
In particular, taking $n=0$ gives
\[
\xi_\calG^\star(\bk|x)=\lambda_\calG^\star(\bk|x).
\]
\item Let $\bk=(k_1,\dots,k_r)$ be a nonempty admissible index with all components at most $2$ and with $k_1=1$. For every nonnegative integer $n$, we have
\begin{align*}
\xi_\calG^{\star,\sh}(\bk,\{1\}^n|x)=\lambda_\calG^{\star,\sh}(\bk,\{1\}^n|x)=\zeta_\calG^{\star,\sh}(\bk,\{1\}^n).
\end{align*}
In particular, taking $n=0$ gives
\[
\xi_\calG^\star(\bk|x)=\lambda_\calG^\star(\bk|x)=\zeta_\calG^\star(\bk).
\]
\end{enumerate}
\end{Cor}

\begin{proof}
The first identity in (i) follows from the first identity in part~(ii) of Theorem~\ref{thm:1var_kxy} by replacing $\bk$ with $\bk^\vee$ and comparing the coefficients of $t^{n+1}$. For the second identity, use the second identity in part~(ii) of Theorem~\ref{thm:1var_kxy}, replace $\bk,x$ with $\bk^\vee,x+t$, respectively, and compare the coefficients of $t^{n+1}$.

We prove (ii). For every nonempty index $\bl$ with no two consecutive components equal to $1$, the definitions give
\[
\lambda_\calG^+(\bl|1-x;t)=\chi_\calG^+(\bl|x;t).
\]
Indeed, in this case the letter $z_{1,x}$ never occurs twice in succession, so $S_x$ acts trivially. Moreover, no coarsening of $\bl$ has two consecutive components equal to $1$. Hence
\[
\lambda_\calGK^\star(\bl|1-x;t)=\chi_\calGK^\star(\bl|x;t).
\]
As $\bl$ ranges over all nonempty indices with no two consecutive components equal to $1$, the index $(\bl^\vee)_\up$ ranges over all nonempty admissible indices with all components at most $3$ and the first at most $2$. This proves (ii).

To prove (iii), note that for every nonempty index $\bl$ of maximal height, the definitions give
\[
\lambda_\calG^+(\bl|1-x;t)=\chi_\calG^+(\bl|x;t)=\zeta_\calG(\bl;t).
\]
Thus, for each such index, the common value of $\lambda_\calGK^\star(\bl|1-x;t)$ and $\chi_\calGK^\star(\bl|x;t)$ in the proof of (ii) is independent of $x$. Letting $x\to i\infty$ in the first identity of (i) and applying Proposition~\ref{prop:zeta_limit} below, we obtain
\begin{align*}
\xi_\calG^{\star,\sh}((\bl^\vee)_\up,\{1\}^n|x)=\lambda_\calG^{\star,\sh}((\bl^\vee)_\up,\{1\}^n|x)=\zeta_\calG^{\star,\sh}((\bl^\vee)_\up,\{1\}^n).
\end{align*}
As $\bl$ ranges over all nonempty indices of maximal height, the index $(\bl^\vee)_\up$ ranges over all nonempty admissible indices with all components at most $2$ and the first equal to $1$. This proves (iii).
\end{proof}

Taking limits in Proposition~\ref{prop:shuffle_reg} gives the next result.
\begin{Prop}\label{prop:1var_reg}
For every $w\in\QQ\oplus Y\mathfrak{H}X$, we have
\begin{align*}
\sum_{0\leq m,n}\xi_\calG^{\sh}(w\sh X^m\sh Y^n|x)u^mv^n&=\frac{\Gamma_\calG(x)\Gamma_\calG(x+2u-v)}{\Gamma_\calG(x-v)\Gamma_\calG(x+2u)}\xi_\calG(w|x+2u-v)\\
\sum_{0\leq m,n}\lambda_\calG^{\sh}(w\sh X^m\sh Y^n|x)u^mv^n&=\frac{\Gamma_\calG(x)\Gamma_\calG(x-u+2v)}{\Gamma_\calG(x-u)\Gamma_\calG(x+2v)}\lambda_\calG(w|x-u+2v).
\end{align*}
\end{Prop}

\subsection{Families of relations}\label{subsec:1var_relations}

\begin{Thm}[Duality]\label{thm:1var_duality}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every $w\in\mathfrak{H}$, we have
\[
\xi^{\sh}_\calG(w|x)=\lambda^{\sh}_\calG(\iota(w)|x).
\]
\item For every admissible index $\bk$, we have
\[
\zeta^{\diamondsuit}_\calG(\bk)=\zeta_{\calG}^{\diamondsuit}(\bk^\dagger).
\]
\end{enumerate}
\end{Thm}

\begin{proof}
Part~(i) follows by taking a limit in Theorem~\ref{thm:reg_duality}. To prove (ii), specialize Theorem~\ref{thm:duality} to obtain
\[
\xi_{\calG,\Omega}^\diamondsuit(\bk|x)=\xi_{\calG,\Omega}^\diamondsuit(\bk^\dagger|1-x-\Omega)
\]
and let $x\to i\infty$.
\end{proof}

\Needspace{6\baselineskip}
\begin{Thm}[Kawashima-type relations]\label{thm:1var_kawashima}
Let $n$ be a positive integer. The following assertions hold.
\begin{enumerate}[(i)]
\item For every nonempty index $\bk$ and every nonempty index $\bl$ of maximal height, we have
\begin{align*}
\sum_{\substack{1\leq i,j\\i+j=n}}\xi_\calG((\bk^\vee)^\star\circledast\{1\}^{i}|x)\xi_\calG((\bl^\vee)^\star\circledast\{1\}^{j}|x)&=-\xi_\calG(((\bk\star\bl)^\vee)^\star\circledast\{1\}^{n}|x)\\
\sum_{\substack{1\leq i,j\\i+j=n}}\lambda_\calG((\bk^\vee)^\star\circledast\{1\}^{i}|x)\lambda_\calG((\bl^\vee)^\star\circledast\{1\}^{j}|x)&=-\lambda_\calG(((\bk\star\bl)^\vee)^\star\circledast\{1\}^{n}|x).
\end{align*}
\item For nonempty indices $\bk,\bl$, we have
\begin{align*}
\sum_{\substack{1\leq i,j\\i+j=n}}\zeta_\calG^\diamondsuit((\bk^\vee)^\star\circledast\{1\}^{i})\zeta_\calG^\diamondsuit((\bl^\vee)^\star\circledast\{1\}^{j})&=-\zeta_\calG^\diamondsuit(((\bk\star\bl)^\vee)^\star\circledast\{1\}^{n}).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
Part~(i) follows by taking limits in Theorem~\ref{thm:eisen_kawashima}. We prove (ii). As in the proof of part~(i) of Proposition~\ref{prop:1var_harmonic}, the function $\xi_\calGK^\diamondsuit(\cdot;t)$ satisfies the harmonic relation. Hence, for indices $\bk,\bl$, we have
\[
\xi_{\calGK}^{\diamondsuit,\star}(\bk;t)\xi_{\calGK}^{\diamondsuit,\star}(\bl;t)=\xi_{\calGK}^{\diamondsuit,\star}(\bk\star\bl;t).
\]
Applying the last identity in part~(ii) of Theorem~\ref{thm:1var_kxy} and comparing the coefficients of $t^n$ on both sides, we obtain the desired identity.
\end{proof}

\begin{Thm}[Derivation relations]\label{thm:1var_derivation}
Let $w\in\QQ\oplus Y\mathfrak{H}X$. The following assertions hold.
\begin{enumerate}[(i)]
\item For every positive integer $n$, we have
\begin{align*}
\xi_\calG(\partial_n(w)|x)&=-\delta_{n,1}\frac d{dx}\xi_\calG(w|x)\\
\lambda_\calG(\partial_n(w)|x)&=\delta_{n,1}\frac d{dx}\lambda_\calG(w|x)\\
\zeta_\calG^{\diamondsuit}(\partial_n(w))&=0.
\end{align*}
\item In the ring of formal power series in $u$, we have
\begin{align*}
\xi_\calG(\Delta_u(w)|x)&=\xi_\calG(w|x+u)\\
\lambda_\calG(\Delta_u(w)|x)&=\lambda_\calG(w|x-u)\\
\zeta_\calG^\diamondsuit(\Delta_u(w))&=\zeta_\calG^\diamondsuit(w).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
The first two identities in each of (i) and (ii) follow by taking limits in Theorem~\ref{thm:eisen_derivation}. The third identity in each part follows by first restricting $\Omega$ to $\ZZ_+(\tau)$ in Theorem~\ref{thm:derivation} and then taking the limit.
\end{proof}
Let $N$ be a positive integer. For every integer $k\geq 2$, the definition gives
\begin{align*}
\zeta_{\calGC,N}^\diamondsuit(k)=(2N)^k\sum_{0<n}\frac{(-1)^{k\lfloor\frac nN\rfloor}}{n^k}.
\end{align*}
By analogy, we define
\begin{align*}
\widetilde{\zeta}_{\calGC,N}^\diamondsuit(k):=\begin{cases}
\displaystyle(2N)^k\sum_{0<n}\frac{1-2\left\{\frac n{2N}\right\}}{n^k},&k:\mathrm{odd}\\
0,&k:\mathrm{even}
\end{cases}
\end{align*}
and denote the resulting family by
\[
\widetilde{\zeta}_{\calGC}^\diamondsuit(k):=(\widetilde{\zeta}_{\calGC,N}^\diamondsuit(k))_N.
\]
Here $\{x\}:=x-\lfloor x\rfloor$ denotes the fractional part of $x$. For a nonnegative integer $k$, set
\begin{align*}
\calR_{\calG,k}&:=\mathrm{span}_\QQ\{\zeta_{\calG}(k_1)\cdots\zeta_{\calG}(k_r);r\geq 0,k_1,\dots,k_r\geq 2,k_1+\cdots+k_r=k\}\\
\calR_{\calG,k}^{(2)}&:=\mathrm{span}_\QQ\{\zeta_\calG(k_1)\cdots\zeta_\calG(k_r)\xi_{\calG}(l_1)\cdots\xi_{\calG}(l_s);\\
&\qquad\qquad r,s\geq 0,k_1,\dots,k_r,l_1,\dots,l_s\geq 2,k_1+\cdots+k_r+l_1+\cdots+l_s=k\}\\
\calM_k&:=\sum_{\substack{0\leq a,b\\4a+6b=k}}\QQ \zeta_\calG(4)^a\zeta_\calG(6)^b,\quad\calM_{k}^{(2)}:=\sum_{\substack{0\leq a,b,2a+4b=k}}\QQ \xi_\calG(2)^a\xi_\calG(4)^b\\
\calR_{\calGC,k}&:=\mathrm{span}_\QQ\{\zeta_\calGC^\diamondsuit(k_1)\cdots\zeta_\calGC^\diamondsuit(k_r);r\geq0,k_1,\dots,k_r\geq 2,k_1+\cdots+k_r=k\}\\
\calR_{\calGC,k}^{(2)}&:=\mathrm{span}_\QQ\{\zeta_\calGC^\diamondsuit(k_1)\cdots\zeta_\calGC^\diamondsuit(k_r)\widetilde{\zeta}_{\calGC}^\diamondsuit(l_1)\cdots\widetilde{\zeta}_{\calGC}^\diamondsuit(l_s);\\
&\qquad\qquad r,s\geq0,k_1,\dots,k_r,l_1,\dots,l_s\geq 2,k_1+\cdots+k_r+l_1+\cdots+l_s=k\}.
\end{align*}
For every positive integer $k$, we have
\begin{align*}
\xi_\calG(2k)(\tau)&=2\zeta_\calG(2k)(\tau)-2^{2k}\zeta_\calG(2k)(2\tau).
\end{align*}
We also have
\[
\xi_\calG(4)=6\zeta_\calG(4)-2\xi_\calG(2)^2.
\]
Thus, after extension of scalars to $\CC$, the spaces $\calM_k$ and $\calM_k^{(2)}$ coincide with the spaces of modular forms of weight $k$ for $\mathrm{SL}_2(\ZZ)$ and $\Gamma_0(2)$, respectively (see Zagier~\cite[Proposition~4]{za2} and Choie--Park--Zagier~\cite[Section~6]{cpz}). The spaces $\calR_{\calG,k},\calR_{\calG,k}^{(2)},\calR_{\calGC,k},\calR_{\calGC,k}^{(2)}$ are Eisenstein analogues of the space of values expressible as polynomials in Riemann zeta values, and $\calM_k$ and $\calM_k^{(2)}$ are Eisenstein analogues of the space spanned by powers of $\pi^2$. We use the following lemma to prove results on values in these spaces.

\begin{Lem}\label{lem:gamma_expansion}
The following are identities of formal power series, with $z$ as the variable in parts~(i)--(v).
\begin{enumerate}[(i)]
\item For a complex number $x$, we have
\begin{align*}
\frac{\Gamma_\calG(x-z)}{\Gamma_\calG(x)}&=\exp\left(-\psi_\calG(x)z+\sum_{k=2}^\infty\frac{\zeta_\calG(k|x)}kz^k\right).
\end{align*}
In particular,
\begin{align*}
\Gamma_\calG(1-z)&=\exp\left(-\psi_\calG(1)z+\sum_{k=2}^\infty\frac{\zeta_\calG(k)}kz^k\right),\\
\frac{\Gamma_\calG(\frac 12-z)}{\Gamma_\calG(\frac 12)}&=\exp\left(-\psi_\calG\left(\frac 12\right)z+\sum_{k=2}^\infty\frac{(-1)^k(\zeta_\calG(k)-\xi_\calG(k))}kz^k\right).
\end{align*}
\item For $\Omega\in\ZZ_+(\tau)$, we have
\begin{align*}
\frac{[1-z]_{\Omega-1}}{[1]_{\Omega-1}}&=\exp\left((\psi_\calG(1)-\psi_\calG(\Omega))z-\sum_{k=2}^\infty\frac{\zeta_{\calG,\Omega}^\diamondsuit(k)}kz^k\right).
\end{align*}
\item We have
\begin{align*}
\frac{\sin_\calG\pi z}{\pi z}&=\exp\left(-\sum_{k=1}^\infty\frac{\zeta_\calG(2k)}kz^{2k}\right),\\
\frac{\sin_\calG\pi(\frac 12+z)}{\sin_\calG\frac\pi2}&=\exp\left(\sum_{k=1}^\infty\frac{\xi_\calG(2k)-\zeta_\calG(2k)}kz^{2k}\right).
\end{align*}
\item For every positive integer $N$, we have
\begin{align*}
\psi_{\calGC,2N}(1-z)-\psi_{\calGC,2N}(1)&=-\sum_{k=1}^\infty\zeta_{\calGC,N}^\diamondsuit(2k)z^{2k-1}-\sum_{k=1}^\infty\widetilde{\zeta}_{\calGC,N}^\diamondsuit(2k+1)z^{2k}.
\end{align*}
\item For every positive integer $N$, we have
\begin{align*}
\frac{\sin N\pi z}{N\pi z}&=\exp\left(-\sum_{k=1}^\infty\frac{\zeta_{\calGC,N}^\diamondsuit(2k)}{2^{2k}k}z^{2k}\right),\\
\cos N\pi z&=\exp\left(-\sum_{k=1}^\infty\frac{(1-2^{-2k})\zeta_{\calGC,N}^\diamondsuit(2k)}kz^{2k}\right).
\end{align*}
\item Let $r$ be a positive integer and let $a_1,\dots,a_r,b_1,\dots,b_r$ be formal variables subject to the relation $a_1+\cdots+a_r=b_1+\cdots+b_r$. For a complex number $x$ and $\Omega\in\ZZ_+(\tau)$, we have
\begin{align*}
\prod_{i=1}^r\frac{\Gamma_\calG(x-a_i)}{\Gamma_\calG(x-b_i)}&=\exp\left(\sum_{k=2}^\infty\frac{\zeta_\calG(k|x)}k\sum_{i=1}^r(a_i^k-b_i^k)\right),\\
\left[\begin{matrix}1-a_1,\dots,1-a_r\\1-b_1,\dots,1-b_r\end{matrix}\right]_{\Omega-1}&=\exp\left(\sum_{k=2}^\infty\frac{\zeta_{\calG,\Omega}^\diamondsuit(k)}k\sum_{i=1}^r(b_i^k-a_i^k)\right).
\end{align*}
\end{enumerate}
In (i) and (vi) we assume that $x$ is not a pole of $\Gamma_\calG$.
\end{Lem}

\begin{proof}
To prove (i), we use the definition of $\Gamma_\calG$ and the Lipschitz formula (see Bachmann--Tasaka~\cite[Eq.~(4)]{bt}). For every integer $k\geq 2$, these give
\begin{align*}
\frac{d^k}{dx^k}\ln\Gamma_\calG(x)&=(-1)^k(k-1)!\sum_{n=0}^\infty\frac 1{(n+x)^k}+(2\pi i)^k\sum_{m,n>0}n^{k-1}e^{2\pi inx}q^{mn}\\
&=(-1)^k(k-1)!\zeta_\calG(k|x)
\end{align*}
when $\Im(x+\tau)>0$. Analytic continuation and Taylor expansion yield the first identity. The remaining identities follow from the defining relations
\[
\zeta_\calG(k|1)=\zeta_\calG(k),\quad \xi_\calG(k)=\zeta_\calG(k)+(-1)^{k-1}\zeta_\calG\left(k\bigg|\frac 12\right).
\]

For (ii), we have
\[
\frac{[1-z]_{\Omega-1}}{[1]_{\Omega-1}}=\frac{\Gamma_\calG(\Omega-z)}{\Gamma_\calG(\Omega)\Gamma_\calG(1-z)}.
\]
Since $\zeta_\calG(k)-\zeta_\calG(k|\Omega)=\zeta_{\calG,\Omega}^\diamondsuit(k)$ for every integer $k\geq 2$, the assertion follows from (i).

For (iii), the reflection formula for $\Gamma_\calG$ gives
\begin{align*}
\frac{\sin_\calG\pi z}{\pi z}&=\frac 1{\Gamma_\calG(1+z)\Gamma_\calG(1-z)},\quad
\frac{\sin_\calG\pi(\frac 12+z)}{\sin_\calG\frac\pi2}=\frac{\Gamma_\calG(\frac 12)^2}{\Gamma_\calG(\frac 12+z)\Gamma_\calG(\frac 12-z)},
\end{align*}
so the assertion follows from (i).

For (iv), we have by definition
\[
\psi_{\calGC,2N}(1-z)=\psi(1-z)+\frac{\pi}{2N}\sum_{j=1}^{2N-1}j\cot\pi\left(z+\frac j{2N}\right).
\]
Thus the partial fraction expansion of the cotangent function gives, for every integer $k\geq 2$,
\begin{align*}
[z^{k-1}]\psi_{\calGC,2N}(1-z)&=-\zeta(k)+\frac{(-1)^{k-1}}{2N}\sum_{j=1}^{2N-1}j\sum_{n\in\ZZ}\frac 1{(n+\frac j{2N})^k}\\
&=-\zeta(k)-(2N)^k\sum_{\substack{0<n\\2N\nmid n}}\frac{1+((-1)^k-1)\left\{\frac n{2N}\right\}}{n^k}\\
&=\begin{cases}
-\zeta_{\calGC,N}^\diamondsuit(k),&k:\mathrm{even}\\
-\widetilde{\zeta}_{\calGC,N}^\diamondsuit(k),&k:\mathrm{odd}
\end{cases},
\end{align*}
proving (iv).

The first identity in (v) follows from Euler's infinite product for the sine function and the equality $\zeta_{\calGC,N}^\diamondsuit(2k)=(2N)^{2k}\zeta(2k)$. The second follows from the double-angle formula.

Part~(vi) follows from (i), (ii), and the condition $a_1+\cdots+a_r=b_1+\cdots+b_r$.
\end{proof}

\begin{Thm}[Ohno--Zagier-type relation]\label{thm:1var_ohno-zagier}
The following assertions hold.
\begin{enumerate}[(i)]
\item Suppose that $\Omega\in\ZZ_+(\tau), \alpha+\beta=u+v,\alpha\beta=w$. Then, in the ring of formal power series in $u,v,w$, we have
\begin{align*}
&\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\xi_\calG(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\frac 1{uv-w}\left(1-\frac{\Gamma_\calG(1-u)\Gamma_\calG(1-v)\Gamma_\calG(x-\alpha+u)\Gamma_\calG(x-\beta+u)}{\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)\Gamma_\calG(x)\Gamma_\calG(x+u-v)}\right)\\
&\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\lambda_\calG(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\frac 1{uv-w}\left(1-\frac{\Gamma_\calG(1-u)\Gamma_\calG(1-v)\Gamma_\calG(x-\alpha+v)\Gamma_\calG(x-\beta+v)}{\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)\Gamma_\calG(x)\Gamma_\calG(x+v-u)}\right)\\
&\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\zeta_{\calG,\Omega}^\diamondsuit(\bk)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
&=\frac 1{uv-w}\left(1-\left[\begin{matrix}1-\alpha,1-\beta\\1-u,1-v\end{matrix}\right]_{\Omega-1}\right).
\end{align*}
\item For all positive integers $k,r,s$, we have
\begin{align*}
\sum_{\bk\in I_0(k,r,s)}\xi_\calG(\bk),\quad \sum_{\bk\in I_0(k,r,s)}\lambda_\calG(\bk)&\in\calR_{\calG,k}^{(2)},\quad\sum_{\bk\in I_0(k,r,s)}\zeta_\calGC^\diamondsuit(\bk)\in\calR_{\calGC,k}.
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
By part~(i) of Lemma~\ref{lem:shifted_fac_limit}, the first two identities in (i) follow by taking limits in Theorem~\ref{thm:eisen_ohno-zagier}. To obtain the third identity in (i), first restrict $\Omega$ to $\ZZ_+(\tau)$ in Theorem~\ref{thm:ohno-zagier} and then take the limit. Part~(ii) follows by comparing coefficients in (i) and using parts~(i) and (vi) of Lemma~\ref{lem:gamma_expansion}, since symmetric polynomials in $\alpha,\beta$ can be expressed as polynomials in $u+v,w$. For the last sum in (ii), we take $\Omega=N\tau$ and let $\tau\to\frac 1{2N}$.
\end{proof}

\Needspace{8\baselineskip}
Specializing Corollaries~\ref{cor:sum_formula} and~\ref{cor:eisen_sum} gives the following result.
\begin{Cor}[Sum formula]\label{cor:1var_sum}
For positive integers $k>r\geq 1$, we have
\begin{align*}
\sum_{\bk\in I_0(k,r)}\xi_\calG(\bk|x)&=\zeta_\calG(k)+(-1)^{k-r}\binom{k-2}{r-1}\zeta_\calG(k|x)\\
\sum_{\bk\in I_0(k,r)}\lambda_\calG(\bk|x)&=\zeta_\calG(k)+(-1)^{r}\binom{k-2}{r-1}\zeta_\calG(k|x)\\
\sum_{\bk\in I_0(k,r)}\zeta_\calG^\diamondsuit(\bk)&=\zeta_\calG^\diamondsuit(k).
\end{align*}
\end{Cor}
For an admissible index $\bk$, put
\begin{align*}
\xi_\calG^\star(\bk|x):=\xi_\calG(\bk^\star|x),\quad \lambda_\calG^\star(\bk|x):=\lambda_\calG(\bk^\star|x),\quad \zeta_\calG^{\diamondsuit,\star}(\bk):=\zeta_\calG^{\diamondsuit}(\bk^\star).
\end{align*}
Specializing Theorems~\ref{thm:cyclic} and~\ref{thm:eisen_cyclic} gives the following result.
\begin{Thm}[Cyclic sum formula]\label{thm:1var_cyclic}
Let $\bk=(k_1,\dots,k_r)$ be an index with at least one component greater than or equal to $2$. The following assertions hold.
\begin{enumerate}[(i)]
\item With $k=\wt(\bk)$, we have
\begin{align*}
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi_{\calG}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x)\\
&=\sum_{i=1}^r\xi_{\calG}(k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i+1|x)+(-1)^{k-r}k\zeta_\calG(k+1|x)\\
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\lambda_{\calG}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x)\\
&=\sum_{i=1}^r\lambda_{\calG}(k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i+1|x)+(-1)^{r-1}k\zeta_\calG(k+1|x)\\
&\sum_{i=1}^r\sum_{j=0}^{k_i-2}\zeta_{\calG}^\diamondsuit(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j)\\
&=\sum_{i=1}^r\zeta_{\calG}^\diamondsuit(k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i+1).
\end{align*}
\item With $k=\wt(\bk)$, we have
\begin{align*}
\sum_{i=1}^r\sum_{j=0}^{k_i-2}\xi_\calG^\star(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x)&=k\zeta_{\calG}(k+1)\\
\sum_{i=1}^r\sum_{j=0}^{k_i-2}\lambda_\calG^\star(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j|x)&=k\zeta_{\calG}(k+1)\\
\sum_{i=1}^r\sum_{j=0}^{k_i-2}\zeta_\calG^{\diamondsuit,\star}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j)&=k\zeta_{\calG}^\diamondsuit(k+1).
\end{align*}
\end{enumerate}
\end{Thm}
Let $f\in\{\xi,\lambda\}$. For each admissible index $\bk$, put
\begin{align*}
f_\calG^t(\bk|x)&:=f_\calG(S^t(\bk)|x)\\
f_\calG^t(\bk)&:=f_\calG(S^t(\bk))\\
\zeta_{\calGC}^{\diamondsuit,t}(\bk)&:=\zeta_\calGC^{\diamondsuit}(S^t(\bk)).
\end{align*}
When $t=1$, we replace $t$ by $\star$ in this notation. The following conjecture generalizes the cases of $\xi$ and $\lambda$ in our earlier work~\cite[Conjecture~8.20]{ma3}.
\begin{Conj}
Let $t$ be an indeterminate.
\begin{enumerate}[(i)]
\item For all positive integers $k,r$, we have
\begin{align*}
&\sum_{(k_1,\dots,k_r)\in I(k,r)}\xi_\calG^t(2k_1-1,1,\dots,2k_{r-1}-1,1,2k_r)\\
&=\sum_{(k_1,\dots,k_r)\in I(k,r)}\lambda_\calG^t(2k_1-1,1,\dots,2k_{r-1}-1,1,2k_r)\in \calM_{2k}^{(2)}[t].
\end{align*}
\item For all positive integers $k,r$, we have
\begin{align*}
\sum_{(k_1,\dots,k_r)\in I(k,r)}\zeta_\calGC^{\diamondsuit,t}(2k_1-1,1,\dots,2k_{r-1}-1,1,2k_r)&\in\QQ[t]\zeta_\calGC^{\diamondsuit}(2k).
\end{align*}
\end{enumerate}
\end{Conj}
The following conjecture generalizes the cases of $\xi$ and $\lambda$ in our earlier work~\cite[Conjecture~8.21]{ma3}.
\begin{Conj}
Let $f\in\{\xi,\lambda\}$.
\begin{enumerate}[(i)]
\item For all nonnegative integers $n,m$ and every positive integer $r$, we have
\begin{align*}
\sum_{\substack{0\leq a_1,\dots,a_r,b_1,\dots,b_r\\a_1+\cdots+a_r=n\\b_1+\cdots+b_r=m}}f_\calG^{\sh}(\{2\}^{a_1},1,\{2\}^{b_1},1,\{2\}^{a_2},1,\{2\}^{b_2},\dots,1,\{2\}^{a_r},1,\{2\}^{b_r})&\in\calR_{\calG,2n+2m+2r-1}^{(2)}\\
\sum_{\substack{0\leq a_1,\dots,a_{r+1},b_1,\dots,b_r\\a_1+\cdots+a_{r+1}=n\\b_1+\cdots+b_r=m}}f_\calG^{\sh}(\{2\}^{a_1},1,\{2\}^{b_1},1,\{2\}^{a_2},\dots,1,\{2\}^{b_r},1,\{2\}^{a_{r+1}})&\in\calR_{\calG,2n+2m+2r}^{(2)}.
\end{align*}
\item For all positive integers $k,r$ satisfying $k\geq r$, we have
\begin{align*}
\sum_{(k_1,\dots,k_r)\in I(k,r)}f_\calG(1,2k_1+1,\dots,1,2k_r+1)&\in\calR_{\calG,2k+2r}^{(2)}\\
\sum_{(k_1,\dots,k_r)\in I(k,r)}f_\calG(2k_1+1,1,2k_2+1,\dots,1,2k_r+1)&\in\calR_{\calG,2k+2r-1}^{(2)}.
\end{align*}
\item For all positive integers $k,r$ satisfying $k\geq r$, we have
\begin{align*}
\sum_{(k_1,\dots,k_r)\in I(k,r)}\zeta_\calGC^\diamondsuit(1,2k_1+1,\dots,1,2k_r+1)&\in\calR_{\calGC,2k+2r}\\
\sum_{(k_1,\dots,k_r)\in I(k,r)}\zeta_\calGC^\diamondsuit(2k_1+1,1,2k_2+1,\dots,1,2k_r+1)&\in\calR_{\calGC,2k+2r-1}.
\end{align*}
\end{enumerate}
\end{Conj}

\subsection{An interpolated Ohno--Zagier-type relation}\label{subsec:1var_t-ohno-zagier}

Let $f\in\{\xi,\lambda\}$. For an admissible index $\bk$, define
\begin{align*}
f^t_\calG(\bk|x):=f_\calG(S^t(\bk)|x),\quad f^t_\calG(\bk):=f^t_\calG\left(\bk\bigg|\frac 12\right),\quad \zeta_{\calG}^{\diamondsuit,t}(\bk):=\zeta^\diamondsuit_\calG(S^t(\bk)).
\end{align*}
In the ring of formal power series in $u,v,w$, set
\begin{align*}
\Phi_{\calG,f,0}^t(u,v,w|x)&:=\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}f_\calG^t(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}\\
\Phi_{\calG,f,0}^t(u,v,w)&:=\Phi_{\calG,f,0}^t\left(u,v,w\bigg|\frac 12\right)\\
\Phi_{\calG,0}^{\diamondsuit,t}(u,v,w)&:=\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\zeta_{\calG}^{\diamondsuit,t}(\bk)\right)u^{k-r-s}v^{r-s}w^{s-1}.
\end{align*}

\begin{Thm}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad \alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad \gamma\delta=(t-1)(uv-w).
\end{align*}
Then, in the ring of formal power series in $u,v,w$, we have
\begin{align*}
&\Phi_{\calG,\xi,0}^t(u,v,w|x)\\
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\GHp5{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta}{1,e^{-2\pi iv}}-1\right)\\
&\Phi_{\calG,\lambda,0}^t(u,v,w|x)\\
&=\frac{1-x-v}{(1-x)(1-\alpha)(1-\beta)}\GHp3{1-\gamma,1-\delta,2-x-v}{2-\alpha,2-\beta,2-x}{1}\\
&\qquad{}-\frac{\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)\Gamma_\calG(1-x)\Gamma_\calG(x-\gamma)\Gamma_\calG(x-\delta)\Gamma_\calG(1-v)}{\Gamma_\calG(1-\gamma)\Gamma_\calG(1-\delta)\Gamma_\calG(1-x-v)\Gamma_\calG(1+x-\alpha)\Gamma_\calG(1+x-\beta)}\GF32{x-\gamma,x-\delta,1-v}{1+x-\alpha,1+x-\beta}1\\
&\Phi_{\calG,0}^{\diamondsuit,t}(u,v,w)\\
&=\left(\frac{1-\Omega}{(1-\Omega+v)(1-\alpha)(1-\beta)}\GHp3{1-\gamma,1-\delta,2-\Omega}{2-\alpha,2-\beta,2-\Omega+v}{1}\right)_{\Omega}.
\end{align*}
\end{Thm}

\begin{proof}
To prove the first identity, we initially assume that $\Re(x)>0$ and $\Im(x)>0$. Set $y=y_0+N\tau$ and let $N\to\infty$. For the first hypergeometric series in part~(i) of Theorem~\ref{thm:eisen_t-ohno-zagier}, the parameters $A,B,d-c$ in part~(ii) of Lemma~\ref{lem:eisen_hyp_limit} are $3-2v,v,v$, respectively. Thus, for $u,v,w$ sufficiently close to $0$ with $\Im(v)<0$, we have $\Re(3-2v)>1$ and $|e^{-2\pi iv}|<1$, so
\begin{align*}
&\GHp7{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta,1-y-v,x+y}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta,x+y+v,1-y}1\\
&\qquad\to\GHp5{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta}{1,e^{-2\pi iv}}.
\end{align*}
For the second hypergeometric series, append the same fixed parameter to the lists of upper and lower parameters and apply Lemma~\ref{lem:eisen_hyp_limit}~(iii). Since $A=v,B=3-v$, we obtain
\begin{align*}
\GF76{x+2y,1+\frac{x+2y}2,y-\gamma,y-\delta,x+y+\alpha,x+y+\beta,1-v}{\frac{x+2y}2,1+x+y+\gamma,1+x+y+\delta,1+y-\alpha,1+y-\beta,x+2y+v}1&=O(N^{1-\Re(v)}).
\end{align*}
On the other hand, part~(iii) of Lemma~\ref{lem:shifted_fac_limit} gives
\[
\frac{\Gamma_\calG(1-y)}{\Gamma_\calG(1-y-v)}=O(N^{\Re(v)}|e^{-2\pi iv}|^N).
\]
The remaining ratio of products of $\Gamma_\calG$ in the coefficient of the second hypergeometric series grows at most polynomially in $N$. Thus the term involving this series tends to $0$.

We now justify passing to the limit in the full identity in the ring of formal power series in $u,v,w$. For the first hypergeometric series in part~(ii) of Theorem~\ref{thm:eisen_t-ohno-zagier}, the parameters $A,B,d-c$ in part~(ii) of Lemma~\ref{lem:eisen_hyp_limit} are $3+2(x+\gamma+\delta),-x-\gamma-\delta,-x-\gamma-\delta$, respectively. Since $\Im(x)>0$, we have $|e^{2\pi i(x+\gamma+\delta)}|<1$ in a sufficiently small neighborhood of $(u,v,w)=(0,0,0)$. As before, part~(iii) of Lemma~\ref{lem:eisen_hyp_limit} shows that the second hypergeometric series grows at most polynomially in $N$, and part~(iii) of Lemma~\ref{lem:shifted_fac_limit} gives
\[
\frac{\Gamma_\calG(1-x-y-\alpha-\beta)}{\Gamma_\calG(1-y-v)}=O(N^{-\Re(x+\gamma+\delta)}|e^{2\pi i(x+\gamma+\delta)}|^N).
\]
Thus, by parts~(i) and (iii) of Lemma~\ref{lem:shifted_fac_limit} and parts~(ii) and (iii) of Lemma~\ref{lem:eisen_hyp_limit}, both sides of the identity in part~(ii) of Theorem~\ref{thm:eisen_t-ohno-zagier}, after multiplication by $\gamma\delta$, converge locally uniformly in a sufficiently small neighborhood of the origin. Indeed, it suffices to apply Cauchy's integral formula on a product of sufficiently small circles chosen so that the parameters are in general position. Combining this with the limit obtained above and using Proposition~\ref{prop:limit} and analytic continuation, we obtain the first identity.

We prove the second identity. In part~(i) of Theorem~\ref{thm:eisen_t-ohno-zagier}, put $x=x_0+N\tau$. For both hypergeometric series, the parameters $A,B$ in part~(i) of Lemma~\ref{lem:eisen_hyp_limit} are $2,1$, respectively. Thus, letting $N\to\infty$ and applying part~(i) of Lemma~\ref{lem:shifted_fac_limit}, part~(i) of Lemma~\ref{lem:eisen_hyp_limit}, and Proposition~\ref{prop:limit}, we obtain
\begin{align*}
&\Phi_{\calG,\lambda,0}^t(u,v,w|y)\\
&=\frac 1{\gamma\delta}\left(\GHp3{-\gamma,-\delta,1-y-v}{1-\alpha,1-\beta,1-y}1-1\right)\\
&\qquad{}-\frac{\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)\Gamma_\calG(1-y)\Gamma_\calG(y-\gamma)\Gamma_\calG(y-\delta)\Gamma_\calG(1-v)}{\Gamma_\calG(1-\gamma)\Gamma_\calG(1-\delta)\Gamma_\calG(1-y-v)\Gamma_\calG(1+y-\alpha)\Gamma_\calG(1+y-\beta)}\GF32{y-\gamma,y-\delta,1-v}{1+y-\alpha,1+y-\beta}1.
\end{align*}
The term with $\omega=0$ in the first hypergeometric series on the right cancels the constant term subtracted in parentheses. Reindex the remaining sum by replacing $\omega$ with $\omega+1$. Replacing $y$ by $x$ gives the second identity.

We prove the third identity. In Theorem~\ref{thm:t-ohno-zagier}, take $\Omega\in\ZZ_+(\tau)$ and put $x=x_0+N\tau$. The parameters $A,B$ in part~(i) of Lemma~\ref{lem:eisen_hyp_limit} are $2,1$, respectively. Here $1-\Omega$ occurs as an upper parameter. Writing $\omega=m\tau+n$, we see that the sum over $m$ is finite. Thus we can take the limit as before, using the estimate from the proof of Lemma~\ref{lem:eisen_hyp_limit} for the sum over $n$ at each fixed $m$. Letting $N\to\infty$ and applying Proposition~\ref{prop:limit}, we obtain
\begin{align*}
\Phi_{\calG,0}^{\diamondsuit,t}(u,v,w)&=\left(\frac 1{\gamma\delta}\left(\GHp3{-\gamma,-\delta,1-\Omega}{1-\alpha,1-\beta,1+v-\Omega}1-1\right)\right)_\Omega.
\end{align*}
The same argument as for the second identity now gives the third.
\end{proof}

\subsection{Le--Murakami-type and Aoki--Ohno-type relations}\label{subsec:1var_aoki-ohno}

Let $I_0(k,*,s)$ denote the set of all admissible indices of weight $k$ and height $s$.

\begin{Thm}[Le--Murakami-type relation]
For every positive integer $N$ and all positive integers $k,s$ satisfying $k\geq 2s$, we have
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\zeta_{\calGC,N}^\diamondsuit(\bk)&=\begin{cases}
\displaystyle 2(2N)^k\sum_{j=0}^{\frac k2-s}\frac{(-1)^{\frac k2+j}(1-2^{1-2j})}{(k-2j+1)!}\pi^{k-2j}\zeta(2j),&k:\mathrm{even}\\
0,&k:\mathrm{odd}
\end{cases}.
\end{align*}
\end{Thm}

\begin{proof}
In the third identity in part~(i) of Theorem~\ref{thm:1var_ohno-zagier}, make the substitutions $v=-u,w\mapsto-w^2$ and apply part~(vi) of Lemma~\ref{lem:gamma_expansion}. Then set $\Omega=N\tau$ and let $\tau\to\frac 1{2N}$ to obtain
\begin{align*}
&-\sum_{0<k,s}\left(\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\zeta_{\calGC,N}^\diamondsuit(\bk)\right)u^{k-2s}w^{2s-2}\\
&=\frac 1{w^2-u^2}\left(1-\exp\left(\sum_{k=1}^\infty\frac{\zeta_{\calGC,N}^\diamondsuit(2k)}k(u^{2k}-w^{2k})\right)\right)\\
&=\frac 1{w^2-u^2}\left(1-\frac{\Gamma(1-2Nu)\Gamma(1+2Nu)}{\Gamma(1-2Nw)\Gamma(1+2Nw)}\right)\\
&=-\sum_{0<k,s}\left(\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}(2N)^k\zeta(\bk)\right)u^{k-2s}w^{2s-2}.
\end{align*}
Here the second equality follows from $\zeta_{\calGC,N}^\diamondsuit(2k)=(2N)^{2k}\zeta(2k)$ and the last from the Ohno--Zagier-type relation for multiple zeta values~\cite{oza}. Comparing coefficients gives
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\zeta_{\calGC,N}^\diamondsuit(\bk)&=(2N)^k\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\zeta(\bk),
\end{align*}
and the Le--Murakami relation for multiple zeta values~\cite{lm} yields the assertion.
\end{proof}
For a nonnegative integer $k$, set
\begin{align*}
\calZ_{\calGC,k}^{\diamondsuit}:=\mathrm{span}_\QQ\{\zeta_\calGC^\diamondsuit(\bk);\bk\in I_0(k)\}
\end{align*}
and, for an admissible index $\bk$ of weight $k$, put
\begin{align*}
\zeta_{\calGA}^\diamondsuit(\bk):=(\zeta_\calGC^\diamondsuit(\bk)\bmod \zeta_\calGC^\diamondsuit(2)\calZ_{\calGC,k-2}^{\diamondsuit})\in \calZ_{\calGC,k}^\diamondsuit/\zeta^\diamondsuit_\calGC(2)\calZ_{\calGC,k-2}^\diamondsuit.
\end{align*}
For negative integers $k$, we set $\calZ_{\calGC,k}^\diamondsuit:=0$. We obtain the following corollary.
\begin{Cor}
For all positive integers $k,s$ satisfying $k\geq 2s$, we have
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\zeta_{\calGA}^\diamondsuit(\bk)=0.
\end{align*}
\end{Cor}

Put $\Phi_{\calG,\xi,0}^\star:=\Phi_{\calG,\xi,0}^1,\Phi_{\calG,\lambda,0}^\star:=\Phi_{\calG,\lambda,0}^1,\Phi_{\calG,0}^{\diamondsuit,\star}:=\Phi_{\calG,0}^{\diamondsuit,1}$.
For these generating functions we omit the superscript $t$ when $t=0$.
\begin{Thm}\label{thm:1var_aoki-ohno}
Suppose that $0<\Re(x)<1, \Im(x+\tau)>0$. Then, in the ring of formal power series in $u,v,w$, we have
\begin{align*}
\Phi_{\calG,\xi,0}^\star(u,v,w|x)&=-\sum_{\substack{0\prec \omega\\\omega=m\tau+n\in\ZZ(\tau)}}\frac{(2\omega-u-v)[1-u]_{\omega-1}[1-x-u-v]_{\omega}}{[1-v,x]_\omega}\frac{e^{2\pi im(x+u)}}{(\omega-u)(\omega-v)-w}\\
\Phi_{\calG,\lambda,0}^\star(u,v,w|x)&=-\sum_{\substack{0\prec \omega\\\omega=m\tau+n\in\ZZ(\tau)}}\frac{(2\omega-u-v)[1-u]_{\omega-1}[1-x-v]_{\omega}}{[1-v,x-u]_\omega}\frac{e^{2\pi imx}}{(\omega-u)(\omega-v)-w}\\
\Phi_{\calG,0}^{\diamondsuit,\star}(u,v,w)&=\left(-\sum_{\substack{0\prec \omega\prec\Omega\\\omega=m\tau+n\in\ZZ(\tau)}}\frac{(2\omega-u-v)[1-u]_{\omega-1}[1-\Omega]_{\omega}}{[1-v,\Omega-u-v]_{\omega}}\frac{e^{2\pi im(\Omega-v)}}{(\omega-u)(\omega-v)-w}\right)_{\Omega}.
\end{align*}
For $\Re(\Omega)>0$, the displayed sum defines the corresponding component of the right-hand side of the third identity. In general, we define this component by analytic continuation in $\tau$.
\end{Thm}

\begin{proof}
First suppose that $\Im(x)>0$. Set $y=y_0+N\tau$ in Corollary~\ref{cor:xi_aoki-ohno}. For the first sum on the right-hand side of that corollary, the identity
\[
\frac 1{\omega+a}=\frac{[a]_\omega}{a[1+a]_\omega}
\]
allows us to apply part~(ii) of Lemma~\ref{lem:eisen_hyp_limit}. Here $A,B,d-c$ are $3+2x+2u,-x-u,-x-u$, respectively. By part~(iii) of Lemma~\ref{lem:eisen_hyp_limit}, the second sum grows at most polynomially in $N$. Moreover, part~(iii) of Lemma~\ref{lem:shifted_fac_limit} gives
\[
\frac{\Gamma_\calG(1-x-y-u-v)}{\Gamma_\calG(1-y-v)}=O(N^{-\Re(x+u)}|e^{2\pi i(x+u)}|^N).
\]
Thus, letting $N\to\infty$ and applying Proposition~\ref{prop:limit}, we obtain
\begin{align*}
&\Phi_{\calG,\xi,0}^\star(u,v,w|x)-\Phi_{\calG,\xi,0}^\star(u,v,uv|x)\\
&=-\sum_{\substack{0\prec\omega\\\omega=m\tau+n\in\ZZ(\tau)}}\frac{(2\omega-u-v)[1-u]_{\omega-1}[1-x-u-v]_\omega}{[1-v,x]_\omega}e^{2\pi im(x+u)}\\*
&\qquad\cdot \left(\frac 1{(\omega-u)(\omega-v)-w}-\frac 1{\omega(\omega-u-v)}\right).
\end{align*}
Similarly, in Corollaries~\ref{cor:xi_aoki-ohno} and~\ref{cor:aoki-ohno}, set $x=x_0+N\tau$ and let $N\to\infty$ to obtain the corresponding formulas for the second and third identities, respectively. For the third identity, we first assume that $\Re(\Omega)>0$ and use the finiteness of the sum over $m$ as before. For each of the three identities in the theorem, the difference between the two sides is therefore independent of $w$, so it suffices to consider the case $w=uv$.

For the first, second, and third identities, put $X=x+u,x,\Omega-v$, respectively. By the definition of interpolation,
\begin{align*}
\Phi_{\calG,f,0}^\star(u,v,uv|x)&=\Phi_{\calG,f,0}(u+v,v,(u+v)v|x)\qquad(f\in\{\xi,\lambda\}),\\
\Phi_{\calG,0}^{\diamondsuit,\star}(u,v,uv)&=\Phi_{\calG,0}^{\diamondsuit}(u+v,v,(u+v)v).
\end{align*}
Hence, by part~(i) of Theorem~\ref{thm:1var_ohno-zagier}, when $w=uv$ the left-hand side of each identity is
\[
\frac 1u\left(\psi_\calG(1-v)-\psi_\calG(1-u-v)+\psi_\calG(X-u)-\psi_\calG(X)\right).
\]
On the other hand, taking $a=-u-v,b=-u,c=1-X-v$ in part~(ii) of Corollary~\ref{cor:eisen_dougall} gives
\begin{align*}
&\GF54{-u-v,1-\frac{u+v}2,-u,1-X-v,d}{-\frac{u+v}2,1-v,X-u,1-u-v-d}{1,e^{2\pi i(X-d)}}\\
&=\frac{\Gamma_\calG(1-v)\Gamma_\calG(X-u)\Gamma_\calG(1-u-v-d)\Gamma_\calG(X-d)}{\Gamma_\calG(1-u-v)\Gamma_\calG(X)\Gamma_\calG(1-v-d)\Gamma_\calG(X-u-d)}.
\end{align*}
For $0\prec\omega\in\ZZ(\tau)$, we have
\[
\left.\frac{\partial}{\partial d}[d]_\omega\right|_{d=0}=[1]_{\omega-1}.
\]
Thus, differentiating both sides of the hypergeometric identity with respect to $d$ and then setting $d=0$, we obtain
\begin{align*}
&-\sum_{\substack{0\prec\omega\\\omega=m\tau+n\in\ZZ(\tau)}}\frac{(2\omega-u-v)[1-u]_{\omega-1}[1-X-v]_\omega}{[1-v,X-u]_\omega}\frac{e^{2\pi imX}}{\omega(\omega-u-v)}\\
&=\frac 1u\left(\psi_\calG(1-v)-\psi_\calG(1-u-v)+\psi_\calG(X-u)-\psi_\calG(X)\right).
\end{align*}
This proves the desired identities when $w=uv$. The assertion now follows by analytic continuation.
\end{proof}

In particular, setting $v=u, x=\frac 12$ in the second identity gives
\begin{align*}
\Phi_{\calG,\lambda,0}^\star(u,u,w)&=-2\sum_{\substack{0\prec \omega\\\omega=m\tau+n\in\ZZ(\tau)}}\frac{(-1)^m}{(\omega-u)^2-w}.
\end{align*}
For an integer $k\geq 2$, put
\[
\zeta_{\sgn,\calG}(k)(\tau):=\sum_{\substack{0\prec \omega\\\omega=m\tau+n\in\ZZ(\tau)}}\frac{(-1)^m}{\omega^k}.
\]
As $\tau\to i\infty$, this series tends to $\zeta(k)$. Comparing coefficients gives the following corollary.
\begin{Cor}[Aoki--Ohno-type relation]\label{cor:lambda_aoki-ohno}
For all positive integers $k,s$ satisfying $k\geq 2s$, we have
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\lambda_\calG^\star(\bk)&=-2\binom{k-1}{2s-1}\zeta_{\sgn,\calG}(k).
\end{align*}
\end{Cor}
This is an analogue of the relation that Aoki--Ohno~\cite[Theorem~1]{ao} proved for multiple zeta-star values. We prove several lemmas in preparation for the next theorem.
\begin{Lem}\label{lem:general_aoki-ohno_gen}
Let $\varepsilon\in\{0,1\}$. For a nonempty admissible index $\bk=(k_1,\dots,k_r)$, put
\[
\bk_{\up^\varepsilon}:=(k_1,\dots,k_{r-1},k_r+\varepsilon).
\]
Also set
\[
F_\varepsilon(u,v,t):=\sum_{\substack{0\leq n\\k\geq 2s\geq 2}}\left(\sum_{\bk\in I_0(k,*,s)}\lambda_\calG^\star(\bk_{\up^\varepsilon},\{2\}^n)\right)u^{k-2s}v^{2s-2}t^{2n}.
\]
Then, in the ring of formal power series in $u,v,t$, we have
\begin{align*}
F_\varepsilon(u,v,t)
&=\frac{\Gamma_\calG(1+t)\Gamma_\calG(1-t)\Gamma_\calG(\frac12)^2}{\Gamma_\calG(\frac12+t)\Gamma_\calG(\frac12-t)}\frac{1-2u}{(1-u)^2-v^2}\sum_{\substack{0\preceq\omega\\\omega\in\ZZ(\tau)}}\frac{[1-u,\frac32-u,1+t,1-t]_\omega}{[1,\frac32,2-u+v,2-u-v]_\omega}\frac1{(\omega+1)^\varepsilon}\\
&\qquad-\frac{\Gamma_\calG(1-u+v)\Gamma_\calG(1-u-v)\Gamma_\calG(\frac12)^2}{\Gamma_\calG(\frac32-u+v)\Gamma_\calG(\frac32-u-v)}\sum_{\substack{0\preceq\omega\\\omega\in\ZZ(\tau)}}\frac{[\frac12-u,1-u,\frac12+t,\frac12-t]_\omega}{[1,\frac12,\frac32-u+v,\frac32-u-v]_\omega}\frac1{\left(\omega+\frac12\right)^\varepsilon}.
\end{align*}
\end{Lem}

\begin{proof}
For a positive integer $k$ and an index $\bk=(k_1,\dots,k_r)$, put
\[
c_k:=\begin{cases}
u,&k=1\\
v^2u^{k-2},&k\geq 2
\end{cases},\qquad c_{\bk}:=c_{k_1}\cdots c_{k_r}.
\]
Let $I_+$ denote the set of all nonempty indices and $I_{+,0}$ the set of all nonempty admissible indices. Then, for $\varepsilon\in\{0,1\}$, we have
\begin{align*}
\sum_{\substack{0\leq n\\k\geq 2s\geq 2}}u^{k-2s}v^{2s-2}t^{2n}\sum_{\bk\in I_0(k,*,s)}\lambda_\calG^\star(\bk_{\up^\varepsilon},\{2\}^n)
&=\frac 1{v^2}\sum_{0\leq n}\sum_{\bk\in I_{+,0}}c_{\bk}t^{2n}\lambda_\calG^\star(\bk_{\up^\varepsilon},\{2\}^n).
\end{align*}
For $0\prec\omega\in\ZZ_{\frac12}(\tau)$, we have
\begin{align*}
\sum_{\bk\in I_+}c_{\bk}\frac{\epsilon_{\wt(\bk)}^\lambda(\omega)}{\omega^{\wt(\bk)}}
&=\sum_{1\leq r}\sum_{1\leq k_1,\dots,k_r}c_{k_1}\cdots c_{k_r}\frac{\epsilon_{k_1+\cdots+k_r}^\lambda(\omega)}{\omega^{k_1+\cdots+k_r}}\\
&=\begin{cases}
\displaystyle\sum_{1\leq r}\left(\frac u\omega+\sum_{2\leq k}\frac{v^2u^{k-2}}{\omega^k}\right)^r,&\omega\in\ZZ(\tau)\\
\displaystyle-\frac u\omega,&\omega\in\ZZ^{\frac12}(\tau)
\end{cases}\\
&=\begin{cases}
\displaystyle\frac{u\omega-u^2+v^2}{(\omega-u)^2-v^2},&\omega\in\ZZ(\tau)\\
\displaystyle-\frac u\omega,&\omega\in\ZZ^{\frac12}(\tau)
\end{cases}.
\end{align*}
We also have
\begin{align*}
\frac1{v^2}\sum_{\bk\in I_{+,0}}\frac{c_{\bk}}{\omega^{\wt(\bk)}}
&=\sum_{1\leq r}\left(\frac u\omega+\sum_{2\leq k}\frac{v^2u^{k-2}}{\omega^k}\right)^{r-1}\sum_{2\leq k}\frac{u^{k-2}}{\omega^k}=\frac1{(\omega-u)^2-v^2}.
\end{align*}
Now
\[
1+\frac{u\omega-u^2+v^2}{(\omega-u)^2-v^2}=\frac{\omega(\omega-u)}{(\omega-u)^2-v^2},\qquad
1-\frac u\omega=\frac{\omega-u}{\omega},\qquad
1+\sum_{1\leq n}\frac{t^{2n}}{\omega^{2n}}=\frac{\omega^2}{\omega^2-t^2}.
\]
In the definition of $\lambda_\calG^\star(\bk_{\up^\varepsilon},\{2\}^n)$, let $\omega$ be the lattice point corresponding to the last component of $\bk_{\up^\varepsilon}$. The preceding identities give
\begin{align*}
&\frac1{v^2}\sum_{0\leq n}\sum_{\bk\in I_{+,0}}c_{\bk}t^{2n}\lambda_\calG^\star(\bk_{\up^\varepsilon},\{2\}^n)\\
&=\sum_{\substack{0\prec\omega\\\omega\in\ZZ(\tau)}}\frac1{\omega^\varepsilon((\omega-u)^2-v^2)}
\left(\prod_{\substack{0\prec\nu\prec\omega\\\nu\in\ZZ(\tau)}}\frac{\nu(\nu-u)}{(\nu-u)^2-v^2}\right)
\left(\prod_{\substack{0\prec\nu\prec\omega\\\nu\in\ZZ^{\frac12}(\tau)}}\frac{\nu-u}{\nu}\right)\left(\prod_{\substack{\omega\preceq\nu\\\nu\in\ZZ(\tau)}}\frac{\nu^2}{\nu^2-t^2}\right)
\prod_{\substack{0\prec\nu\\\nu\in\ZZ^{\frac12}(\tau)}}\frac{\nu^2-t^2}{\nu^2}\\
&\quad-\sum_{\substack{0\prec\omega\\\omega\in\ZZ^{\frac12}(\tau)}}\frac1{\omega^\varepsilon((\omega-u)^2-v^2)}
\left(\prod_{\substack{0\prec\nu\\\nu\in\ZZ(\tau)}}\frac{\nu(\nu-u)}{(\nu-u)^2-v^2}\right)
\left(\prod_{\substack{0\prec\nu\\\nu\in\ZZ^{\frac12}(\tau)}}\frac{\nu-u}{\nu}\right)\\*
&\qquad\cdot\left(\prod_{\substack{\omega\prec\nu\\\nu\in\ZZ(\tau)}}\frac{\nu}{\nu-u}\right)
\left(\prod_{\substack{\omega\preceq\nu\\\nu\in\ZZ^{\frac12}(\tau)}}\frac{(\nu-u)^2-v^2}{\nu(\nu-u)}\right)
\prod_{\substack{0\prec\nu\prec\omega\\\nu\in\ZZ^{\frac12}(\tau)}}\frac{\nu^2-t^2}{\nu^2}.
\end{align*}
For the infinite products we take the limit using a common cutoff. In deriving the second sum, we canceled two factors. One comes from the components of $\{2\}^n$ added to the last component of $\bk_{\up^\varepsilon}$, and the other comes from the remaining components of $\{2\}^n$ that correspond to $\omega$. The product of these two factors is
\[
\left(\sum_{0\leq n}\frac{t^{2n}}{\omega^{2n}}\right)
\sum_{0\leq r}(-1)^r\left(\sum_{1\leq n}\frac{t^{2n}}{\omega^{2n}}\right)^r
=\frac{\omega^2}{\omega^2-t^2}\cdot\frac{\omega^2-t^2}{\omega^2}=1.
\]
Replacing $\omega$ by $\omega+1$ in the first sum and $\omega$ by $\omega+\frac12$ in the second, we obtain, by Lemma~\ref{lem:shifted_fac} and part~(i) of Lemma~\ref{lem:shifted_fac_limit},
\begin{align*}
&\frac1{v^2}\sum_{0\leq n}\sum_{\bk\in I_{+,0}}c_{\bk}t^{2n}\lambda_\calG^\star(\bk_{\up^\varepsilon},\{2\}^n)\\
&=\left(\prod_{\substack{0\preceq\nu\\\nu\in\ZZ(\tau)}}\frac{(\nu+1)^2((\nu+\frac12)^2-t^2)}{((\nu+1)^2-t^2)(\nu+\frac12)^2}\right)\\*
&\qquad\cdot \sum_{\substack{0\preceq\omega\\\omega\in\ZZ(\tau)}}\frac{\omega+\frac12-u}{(\omega+1)^\varepsilon(\omega+\frac12)((\omega+1-u)^2-v^2)}\prod_{\substack{0\preceq\nu\prec\omega\\\nu\in\ZZ(\tau)}}\frac{(\nu+1-u)(\nu+\frac12-u)((\nu+1)^2-t^2)}{(\nu+1)(\nu+\frac12)((\nu+1-u)^2-v^2)}\\
&\quad{}-\left(\prod_{\substack{0\preceq\nu\\\nu\in\ZZ(\tau)}}\frac{(\nu+1)^2((\nu+\frac12-u)^2-v^2)}{((\nu+1-u)^2-v^2)(\nu+\frac12)^2}\right)\\*
&\qquad\cdot \sum_{\substack{0\preceq\omega\\\omega\in\ZZ(\tau)}}\frac1{(\omega+\frac12)^\varepsilon((\omega+\frac12-u)^2-v^2)}\prod_{\substack{0\preceq\nu\prec\omega\\\nu\in\ZZ(\tau)}}\frac{(\nu+\frac12-u)(\nu+1-u)((\nu+\frac12)^2-t^2)}{(\nu+\frac12)(\nu+1)((\nu+\frac12-u)^2-v^2)}\\
&=\frac{\Gamma_\calG(1+t)\Gamma_\calG(1-t)\Gamma_\calG(\frac12)^2}{\Gamma_\calG(\frac12+t)\Gamma_\calG(\frac12-t)}\\*
&\qquad\cdot \sum_{\substack{0\preceq\omega\\\omega\in\ZZ(\tau)}}\frac{\omega+\frac12-u}{(\omega+1)^\varepsilon(\omega+\frac12)((\omega+1-u)^2-v^2)}
\left[\begin{matrix}1-u,\frac12-u,1+t,1-t\\1,\frac12,1-u+v,1-u-v\end{matrix}\right]_\omega\\
&\quad{}-\frac{\Gamma_\calG(1-u+v)\Gamma_\calG(1-u-v)\Gamma_\calG(\frac12)^2}{\Gamma_\calG(\frac12-u+v)\Gamma_\calG(\frac12-u-v)}\\*
&\qquad\cdot \sum_{\substack{0\preceq\omega\\\omega\in\ZZ(\tau)}}\frac1{(\omega+\frac12)^\varepsilon((\omega+\frac12-u)^2-v^2)}
\left[\begin{matrix}\frac12-u,1-u,\frac12+t,\frac12-t\\1,\frac12,\frac12-u+v,\frac12-u-v\end{matrix}\right]_\omega.
\end{align*}
Thus, using
\[
\frac{[a+1]_\omega}{[a]_\omega}=\frac{\omega+a}{a}
\]
to rewrite each sum on the right, we obtain the desired identity.
\end{proof}

\begin{Lem}\label{lem:4f3_sum}
Put $w=\frac{1+a}2-b-c$. If $\Re(w)>0,|e^{2\pi iw}q|<1$, then
\begingroup
\medmuskip=2mu
\begin{align*}
&\GF43{a,1+\frac a2,b,c}{\frac a2,1+a-b,1+a-c}{-1,e^{2\pi iw}}(2\tau)\\
&=\frac{\Gamma_\calG(1+a-b)(2\tau)\Gamma_\calG(1+a-c)(2\tau)\Gamma_\calG\left(\frac{1+a}2-b\right)(2\tau)\Gamma_\calG\left(\frac{1+a}2-c\right)(2\tau)\Gamma_\calG\left(\frac{1+a}2\right)(\tau)\Gamma_\calG\left(\frac{1+a}2-b-c\right)(\tau)}
{\Gamma_\calG(1+a)(2\tau)\Gamma_\calG(1+a-b-c)(2\tau)\Gamma_\calG\left(\frac{1+a}2\right)(2\tau)\Gamma_\calG\left(\frac{1+a}2-b-c\right)(2\tau)\Gamma_\calG\left(\frac{1+a}2-b\right)(\tau)\Gamma_\calG\left(\frac{1+a}2-c\right)(\tau)},
\end{align*}
\endgroup
where $q=e^{2\pi i\tau}$.
\end{Lem}

\begin{proof}
In part~(ii) of Theorem~\ref{thm:eisen_reduction}, take $r=2$, replace $\tau$ by $2\tau$, and set
\[
\alpha=\frac a2,\quad a_1=1-\frac a2,\quad a_2=1+\frac a2-b,\quad a_3=1+\frac a2-c.
\]
Then $a_1+a_2+a_3=\frac52+w$. Also put
\[
A=e^{2\pi ia},\quad B=e^{2\pi ib},\quad C=e^{2\pi ic},\quad D=e^{\pi i(1+a)}.
\]
We obtain
\begin{align*}
&\GF43{a,1+\frac a2,b,c}{\frac a2,1+a-b,1+a-c}{-1,e^{2\pi iw}}(2\tau)\\
&=\F43{a,1+\frac a2,b,c}{\frac a2,1+a-b,1+a-c}{-1}
\Q54{A,e^{\pi ia}q^2,-e^{\pi ia}q^2,B,C}{e^{\pi ia},-e^{\pi ia},Aq^2/B,Aq^2/C}{q^2,\frac{Dq}{BC}}\\
&=\F43{a,1+\frac a2,b,c}{\frac a2,1+a-b,1+a-c}{-1}
\Q65{A,e^{\pi ia}q^2,-e^{\pi ia}q^2,B,C,Dq}{e^{\pi ia},-e^{\pi ia},Aq^2/B,Aq^2/C,Dq}{q^2,\frac{Dq}{BC}}.
\end{align*}
A corollary of Dougall's ${}_5F_4$ summation formula gives
\begin{align*}
\F43{a,1+\frac a2,b,c}{\frac a2,1+a-b,1+a-c}{-1}
&=\frac{\Gamma(1+a-b)\Gamma(1+a-c)}{\Gamma(1+a)\Gamma(1+a-b-c)}.
\end{align*}
Moreover, Rogers's ${}_6\phi_5$ summation formula~\cite{gr_basic} gives
\begin{align*}
\Q65{A,e^{\pi ia}q^2,-e^{\pi ia}q^2,B,C,Dq}{e^{\pi ia},-e^{\pi ia},Aq^2/B,Aq^2/C,Dq}{q^2,\frac{Dq}{BC}}
&=\frac{(Aq^2,Aq^2/BC,Dq/B,Dq/C;q^2)_\infty}{(Aq^2/B,Aq^2/C,Dq,Dq/BC;q^2)_\infty}.
\end{align*}
Hence
\begin{align*}
&\GF43{a,1+\frac a2,b,c}{\frac a2,1+a-b,1+a-c}{-1,e^{2\pi iw}}(2\tau)\\
&=\frac{\Gamma(1+a-b)\Gamma(1+a-c)}{\Gamma(1+a)\Gamma(1+a-b-c)}
\frac{(Aq^2,Aq^2/BC,Dq/B,Dq/C;q^2)_\infty}{(Aq^2/B,Aq^2/C,Dq,Dq/BC;q^2)_\infty}\\
&=\frac{\Gamma_\calG(1+a-b)(2\tau)\Gamma_\calG(1+a-c)(2\tau)}
{\Gamma_\calG(1+a)(2\tau)\Gamma_\calG(1+a-b-c)(2\tau)}
\frac{(Dq/B,Dq/C;q^2)_\infty}{(Dq,Dq/BC;q^2)_\infty}.
\end{align*}
By the definition of $\Gamma_\calG$, we have
\[
\frac{\Gamma_\calG(x)(2\tau)}{\Gamma_\calG(x)(\tau)}
=\frac{(e^{2\pi ix}q;q^2)_\infty}{(q;q^2)_\infty}.
\]
Substituting this identity and simplifying, we obtain the desired result.
\end{proof}

\begin{Lem}\label{lem:general_aoki-ohno_hyp}
For complex numbers $u,v,t$, put
\begin{align*}
P(u,v,t)&:=\frac{\Gamma_\calG(1+t)(\tau)\Gamma_\calG(1-t)(\tau)\Gamma_\calG(1-u+v)(\tau)\Gamma_\calG(1-u-v)(\tau)}
{\Gamma_\calG(1-u+v-t)(\tau)\Gamma_\calG(1-u-v+t)(\tau)}\\*
&\qquad\cdot\frac{\Gamma_\calG(1-u+v-t)(2\tau)\Gamma_\calG(1-u-v+t)(2\tau)}
{\Gamma_\calG(1-u+v+t)(2\tau)\Gamma_\calG(1-u-v-t)(2\tau)}.
\end{align*}
The following assertions hold.
\begin{enumerate}[(i)]
\item We have
\begin{align*}
&\frac{(1-2u)\Gamma_\calG(1+t)\Gamma_\calG(1-t)\Gamma_\calG(\frac12)^2}
{((1-u)^2-v^2)\Gamma_\calG(\frac12+t)\Gamma_\calG(\frac12-t)}
\GF43{1-u,\frac32-u,1+t,1-t}{\frac32,2-u+v,2-u-v}1\\
&\quad-\frac{\Gamma_\calG(1-u+v)\Gamma_\calG(1-u-v)\Gamma_\calG(\frac12)^2}
{\Gamma_\calG(\frac32-u+v)\Gamma_\calG(\frac32-u-v)}
\GF43{\frac12-u,1-u,\frac12+t,\frac12-t}{\frac12,\frac32-u+v,\frac32-u-v}1\\
&=\frac{P(u,v,t)-P(u,v,-t)}{2vt}.
\end{align*}
\item We have
\begin{align*}
&\frac{(1-2u)\Gamma_\calG(1+t)\Gamma_\calG(1-t)\Gamma_\calG(\frac12)^2}
{((1-u)^2-v^2)\Gamma_\calG(\frac12+t)\Gamma_\calG(\frac12-t)}
\GF54{1-u,\frac32-u,1+t,1-t,1}{\frac32,2-u+v,2-u-v,2}1\\
&\quad-\frac{2\Gamma_\calG(1-u+v)\Gamma_\calG(1-u-v)\Gamma_\calG(\frac12)^2}
{\Gamma_\calG(\frac32-u+v)\Gamma_\calG(\frac32-u-v)}
\GF43{\frac12-u,1-u,\frac12+t,\frac12-t}{\frac32,\frac32-u+v,\frac32-u-v}1\\
&=\frac{(v+t)P(u,v,t)+(v-t)P(u,v,-t)}{2uvt^2}
-\frac1{ut^2}\frac{\Gamma_\calG(1+t)\Gamma_\calG(1-t)\Gamma_\calG(\frac12)^2}
{\Gamma_\calG(\frac12+t)\Gamma_\calG(\frac12-t)}.
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
Denote the left-hand sides of (i) and (ii) by $F_0(u,v,t),F_1(u,v,t)$, respectively. We first prove (i). Suppose that $\Re(1-u-v-t)>0,|e^{2\pi i(1-u-v-t)}q|<1$ and set
\[
w=\frac32-u+v+t,\quad x=1-2u+2v+2t.
\]
In Corollary~\ref{cor:eisen_whipple}, replace $a,b,c,d,e,f,g$ by
\[
\frac12-u,1-u,\frac12-t,\frac12+t,\frac12,\frac32-u-v,\frac32-u+v,
\]
respectively, to obtain
\begin{align*}
F_0(u,v,t)
&=-\frac{2\Gamma_\calG(1-u-v)\Gamma_\calG(1-u)\Gamma_\calG(\frac32-u)
\Gamma_\calG(1+t)\Gamma_\calG(1-t)\Gamma_\calG(1+w)}
{(1-u+v)\Gamma_\calG(\frac32-u+v)\Gamma_\calG(1-u-v-t)
\Gamma_\calG(\frac32-u+t)\Gamma_\calG(2-u+t)}\\*
&\quad\cdot\GF76{w,1+\frac w2,w-\frac12,\frac12+t,1+t,\frac12+v,1+v}
{\frac w2,\frac32,2-u+v,\frac32-u+v,2-u+t,\frac32-u+t}
{1,e^{2\pi i(1-u-v-t)}}.
\end{align*}
Put
\[
D_{\pm}
:=\GF43{x,1+\frac x2,2t,2v}{\frac x2,1+x-2t,1+x-2v}
{\pm 1,e^{2\pi i(1-u-v-t)}}(2\tau).
\]
By part~(i) of Proposition~\ref{prop:multiplication},
for every $\omega\in\ZZ(\tau)$ we have
\[
[2a]_{2\omega}(2\tau)=2^{2\omega}[a,a+\tfrac12]_\omega,
\]
so
\begin{align*}
&D_+-D_{-}\\
&=2\sum_{\substack{0\preceq\omega=m\tau+n\\\omega\in\ZZ(\tau)}}
\frac{x+4\omega+2}{x}
\left[\begin{matrix}
x,2t,2v\\
1,1+x-2t,1+x-2v
\end{matrix}\right]_{2\omega+1}(2\tau)e^{2\pi im(1-u-v-t)}\\
&=\frac{4wvt}{(1-u+v)(1-u+t)}\GF76{w,1+\frac w2,w-\frac12,\frac12+t,1+t,\frac12+v,1+v}
{\frac w2,\frac32,2-u+v,\frac32-u+v,2-u+t,\frac32-u+t}
{1,e^{2\pi i(1-u-v-t)}}.
\end{align*}
Hence
\begin{align*}
F_0(u,v,t)
&=-\frac{\Gamma_\calG(1-u-v)\Gamma_\calG(1-u)\Gamma_\calG(\frac32-u)
\Gamma_\calG(1+t)\Gamma_\calG(1-t)\Gamma_\calG(w)}
{2vt\Gamma_\calG(\frac32-u+v)\Gamma_\calG(1-u-v-t)
\Gamma_\calG(\frac32-u+t)\Gamma_\calG(1-u+t)}
(D_+-D_{-}).
\end{align*}
On the other hand, in part~(ii) of Corollary~\ref{cor:eisen_dougall},
replace $\tau$ by $2\tau$ and set $a=x,b=2t,c=2v,d=\frac{1+x}2$ to obtain
\begin{align*}
D_+
&=\frac{\Gamma_\calG(2-2u+2v)(2\tau)\Gamma_\calG(2-2u+2t)(2\tau)\Gamma_\calG(1-u+v+t)(2\tau)\Gamma_\calG(1-u-v-t)(2\tau)}
{\Gamma_\calG(2-2u+2v+2t)(2\tau)\Gamma_\calG(2-2u)(2\tau)\Gamma_\calG(1-u+v-t)(2\tau)\Gamma_\calG(1-u-v+t)(2\tau)}.
\end{align*}
Also, taking $a=x,b=2t,c=2v$ in Lemma~\ref{lem:4f3_sum} gives
\begin{align*}
D_{-}
&=\frac{\begin{aligned}
&\Gamma_\calG(2-2u+2v)(2\tau)\Gamma_\calG(2-2u+2t)(2\tau)\Gamma_\calG(1-u+v-t)(2\tau)\\*
&\qquad\cdot \Gamma_\calG(1-u-v+t)(2\tau)\Gamma_\calG(1-u+v+t)\Gamma_\calG(1-u-v-t)
\end{aligned}}
{\begin{aligned}
&\Gamma_\calG(2-2u+2v+2t)(2\tau)\Gamma_\calG(2-2u)(2\tau)\Gamma_\calG(1-u+v+t)(2\tau)\\*
&\qquad\cdot \Gamma_\calG(1-u-v-t)(2\tau)\Gamma_\calG(1-u+v-t)\Gamma_\calG(1-u-v+t)
\end{aligned}}.
\end{align*}
Now part~(i) of Proposition~\ref{prop:multiplication} gives
\begin{align*}
\frac{\Gamma_\calG(2-2u+2v)(2\tau)\Gamma_\calG(2-2u+2t)(2\tau)}
{\Gamma_\calG(2-2u+2v+2t)(2\tau)\Gamma_\calG(2-2u)(2\tau)}
&=\frac{\Gamma_\calG(1-u+v)\Gamma_\calG(\frac32-u+v)
\Gamma_\calG(1-u+t)\Gamma_\calG(\frac32-u+t)}
{\Gamma_\calG(1-u+v+t)\Gamma_\calG(\frac32-u+v+t)
\Gamma_\calG(1-u)\Gamma_\calG(\frac32-u)},
\end{align*}
whence
\[
F_0(u,v,t)=\frac{P(u,v,t)-P(u,v,-t)}{2vt}.
\]
The desired identity follows by analytic continuation.

We next prove (ii). For $\omega\in\CC$, put
\begin{align*}
R(u,v,t;\omega)
&:=\frac{\Gamma_\calG(1-u+v)\Gamma_\calG(1-u-v)\Gamma_\calG(\frac12)^3}
{\Gamma_\calG(1-u)\Gamma_\calG(\frac12-u)
\Gamma_\calG(\frac12+t)\Gamma_\calG(\frac12-t)}\\*
&\qquad\cdot\frac{\Gamma_\calG(\omega-u)\Gamma_\calG(\omega+\frac12-u)
\Gamma_\calG(\omega+t)\Gamma_\calG(\omega-t)}
{\Gamma_\calG(\omega)\Gamma_\calG(\omega+\frac12)
\Gamma_\calG(\omega+1-u+v)\Gamma_\calG(\omega+1-u-v)}.
\end{align*}
Then, for $\varepsilon\in\{0,1\}$,
the equality $[a]_\omega=\frac{\Gamma_\calG(a+\omega)}{\Gamma_\calG(a)}$ gives
\begin{align*}
F_\varepsilon(u,v,t)
&=\sum_{\substack{0\preceq\omega\\\omega\in\ZZ(\tau)}}
\left(\frac{R(u,v,t;\omega+1)}{(\omega+1)^\varepsilon}
-\frac{R(u,v,t;\omega+\frac12)}{(\omega+\frac12)^\varepsilon}\right).
\end{align*}
Put
\[
C(u,v,t):=\frac{\Gamma_\calG(1-u+v)\Gamma_\calG(1-u-v)
\Gamma_\calG(-u)\Gamma_\calG(1+t)\Gamma_\calG(-t)}
{\Gamma_\calG(\frac12-u+v)\Gamma_\calG(\frac12-u-v)
\Gamma_\calG(1-u)\Gamma_\calG(\frac12+t)\Gamma_\calG(\frac12-t)}.
\]
Since $\Gamma_\calG(a+1)=a\Gamma_\calG(a)$, we have
\begin{align*}
C(u,v,t)R\left(u+\frac12,v,t+\frac12;\omega+\frac12\right)
&=\frac{\omega+t}{\omega}R(u,v,t;\omega).
\end{align*}
Hence
\begin{align*}
C(u,v,t)F_0\left(u+\frac12,v,t+\frac12\right)
&=\sum_{\substack{0\preceq\omega\\\omega\in\ZZ(\tau)}}
\frac{\omega+\frac12+t}{\omega+\frac12}R\left(u,v,t;\omega+\frac12\right)
-\sum_{\substack{0\prec\omega\\\omega\in\ZZ(\tau)}}
\frac{\omega+t}{\omega}R(u,v,t;\omega)\\
&\qquad-C(u,v,t)R\left(u+\frac12,v,t+\frac12;\frac12\right)\\
&=-F_0(u,v,t)-tF_1(u,v,t)
-\frac1{ut}\frac{\Gamma_\calG(1+t)\Gamma_\calG(1-t)\Gamma_\calG(\frac12)^2}
{\Gamma_\calG(\frac12+t)\Gamma_\calG(\frac12-t)}.
\end{align*}
On the other hand, the definition of $P(u,v,t)$ gives
\begin{align*}
C(u,v,t)P\left(u+\frac12,v,t+\frac12\right)
&=-\frac{(u+v+t)(\frac12+t)}{ut}P(u,v,t)\\
C(u,v,t)P\left(u+\frac12,v,-t-\frac12\right)
&=\frac{(v-u-t)(\frac12+t)}{ut}P(u,v,-t),
\end{align*}
so by (i) we have
\begin{align*}
C(u,v,t)F_0\left(u+\frac12,v,t+\frac12\right)
&=-\frac{(u+v+t)P(u,v,t)+(v-u-t)P(u,v,-t)}{2uvt}.
\end{align*}
Applying (i) again, we obtain
\begin{align*}
F_1(u,v,t)
&=\frac{(u+v+t)P(u,v,t)+(v-u-t)P(u,v,-t)}{2uvt^2}
-\frac{P(u,v,t)-P(u,v,-t)}{2vt^2}\\
&\qquad{}-\frac1{ut^2}\frac{\Gamma_\calG(1+t)\Gamma_\calG(1-t)\Gamma_\calG(\frac12)^2}
{\Gamma_\calG(\frac12+t)\Gamma_\calG(\frac12-t)}\\
&=\frac{(v+t)P(u,v,t)+(v-t)P(u,v,-t)}{2uvt^2}
-\frac1{ut^2}\frac{\Gamma_\calG(1+t)\Gamma_\calG(1-t)\Gamma_\calG(\frac12)^2}
{\Gamma_\calG(\frac12+t)\Gamma_\calG(\frac12-t)},
\end{align*}
as desired.
\end{proof}

Part~(ii) of the next theorem generalizes the $\lambda$-case of our earlier conjecture~\cite[Conjecture~8.15]{ma3}.
\begin{Thm}\label{thm:general_aoki-ohno}
Let $u,v,t$ be indeterminates and put
\begin{align*}
P(u,v,t)&:=\exp\Bigg(
\sum_{m=2}^\infty\frac{\zeta_\calG(m)}m
\Big(t^m+(-t)^m+(u+v)^m+(u-v)^m-(u+v-t)^m-(u-v+t)^m\Big)\\
&\qquad\qquad+\sum_{m=2}^\infty\frac{\zeta_\calG(m)(2\tau)}m
\Big((u+v-t)^m+(u-v+t)^m-(u+v+t)^m-(u-v-t)^m\Big)\Bigg).
\end{align*}
The following assertions hold.
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v,t$, we have
\begin{align*}
&\sum_{\substack{0\leq n\\0<2s\leq k}}
\left(\sum_{\bk\in I_0(k,*,s)}\lambda_\calG^\star(\bk,\{2\}^n)\right)u^{k-2s}v^{2s-2}t^{2n}\\
&=\frac{P(u,v,t)-P(u,v,-t)}{2vt},\\
&\sum_{\substack{0\leq n\\0<2s\leq k}}
\left(\sum_{\bk\in I_0(k,*,s)}\lambda_\calG^\star(\bk_{\up},\{2\}^n)\right)u^{k-2s}v^{2s-2}t^{2n}\\
&=\frac{(v+t)P(u,v,t)+(v-t)P(u,v,-t)}{2uvt^2}
-\frac1{ut^2}\exp\left(\sum_{m=1}^\infty\frac{\xi_\calG(2m)}m t^{2m}\right).
\end{align*}
\item For every nonnegative integer $n$ and all positive integers $k,s$ satisfying $k\geq 2s$, we have
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\lambda_\calG^\star(\bk,\{2\}^n)&\in\calR_{\calG,k+2n}^{(2)}\\
\sum_{\bk\in I_0(k,*,s)}\lambda_\calG^\star(\bk_{\up},\{2\}^n)&\in\calR_{\calG,k+2n+1}^{(2)}.
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
We first prove (i). Part~(i) of Lemma~\ref{lem:gamma_expansion} gives
\begin{align*}
P(u,v,t)&=\frac{\Gamma_\calG(1+t)(\tau)\Gamma_\calG(1-t)(\tau)
\Gamma_\calG(1-u+v)(\tau)\Gamma_\calG(1-u-v)(\tau)}
{\Gamma_\calG(1-u+v-t)(\tau)\Gamma_\calG(1-u-v+t)(\tau)}\\*
&\qquad\cdot\frac{\Gamma_\calG(1-u+v-t)(2\tau)\Gamma_\calG(1-u-v+t)(2\tau)}
{\Gamma_\calG(1-u+v+t)(2\tau)\Gamma_\calG(1-u-v-t)(2\tau)},\\
\exp\left(\sum_{m=1}^\infty\frac{\xi_\calG(2m)}m t^{2m}\right)
&=\frac{\Gamma_\calG(1+t)\Gamma_\calG(1-t)\Gamma_\calG(\frac12)^2}
{\Gamma_\calG(\frac12+t)\Gamma_\calG(\frac12-t)}.
\end{align*}
The desired identities now follow from Lemmas~\ref{lem:general_aoki-ohno_gen} and~\ref{lem:general_aoki-ohno_hyp}.

We now prove (ii). By part~(i) of Proposition~\ref{prop:multiplication},
\[
\Gamma_\calG(1-z)\frac{\Gamma_\calG(\frac12-z)}{\Gamma_\calG(\frac12)}
=2^{2z}\Gamma_\calG(1-2z)(2\tau).
\]
Taking logarithms on both sides, applying part~(i) of Lemma~\ref{lem:gamma_expansion}, and comparing
the coefficients of $z^m$, we obtain, for every integer $m\geq 2$,
\[
2^m\zeta_\calG(m)(2\tau)
=(1+(-1)^m)\zeta_\calG(m)-(-1)^m\xi_\calG(m)
\in\calR_{\calG,m}^{(2)}.
\]
Hence the coefficients of all terms of total degree $m$ in $P(u,v,t)$ belong to
$\calR_{\calG,m}^{(2)}$. The assertion follows by comparing the coefficients of
$u^{k-2s}v^{2s-2}t^{2n}$ on both sides of the identities in (i).
\end{proof}

The following conjecture generalizes the cases of $\lambda$ and $\chi$ in our earlier work~\cite[Conjecture~8.18 (i), (ii)]{ma3}.
\begin{Conj}\label{conj:le-murakami_analog}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every positive integer $N$, we have, in the ring of formal power series in $u,v$,
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}(-1)^{a_1+\cdots+a_n}\zeta_{\calGC,N}^{\diamondsuit}(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\
&=\prod_{0<n}\left(1+\frac{4N^4u}{n^2(n^2-N^2v^2)}\right).
\end{align*}
\item In the ring of formal power series in $u,v$, we have
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}\lambda_\calG^\star(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\
&=\frac{\displaystyle\prod_{\omega\in\ZZ_+(2\tau)}\left(1+\frac{4u}{\omega(\omega-2v)(\omega-v)^2}\right)}{\displaystyle\prod_{\omega\in\ZZ_+(\tau)}\left(1-\frac{u}{\omega^2(\omega-v)^2}\right)}.
\end{align*}
\end{enumerate}
\end{Conj}

\Needspace{13\baselineskip}
\subsection{Li-type theorems}\label{subsec:1var_li}
\begin{Thm}\label{thm:1var_t-li}
The following assertions hold.
\begin{enumerate}[(i)]
\item Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad \alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
Then, in the ring of formal power series in $u,v,w$, we have
\begin{align*}
&\gamma\delta\Phi^t_{\calG,\xi,0}(u,v,w|x)+\alpha\beta\Phi_{\calG,\xi,0}^{1-t}(-u,v,-w|1-x)\\
&=\frac{\begin{aligned}
&\Gamma_\calG(1-v)\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)\Gamma_\calG(1+\gamma)\Gamma_\calG(1+\delta)\\*
&\qquad\cdot \Gamma_\calG(x+\gamma)\Gamma_\calG(x+\delta)\Gamma_\calG(1-x-\alpha)\Gamma_\calG(1-x-\beta)
\end{aligned}}{\begin{aligned}
&\Gamma_\calG(1+\gamma-\alpha)\Gamma_\calG(1+\gamma-\beta)\Gamma_\calG(1+\delta-\alpha)\Gamma_\calG(1+\delta-\beta)\\*
&\qquad\cdot \Gamma_\calG(x)\Gamma_\calG(1-x)\Gamma_\calG(x+\gamma+\delta)\Gamma_\calG(1-x-\alpha-\beta)
\end{aligned}}-1.
\end{align*}
\item For all positive integers $k,r,s$, we have
\begin{align*}
(1-t)\sum_{\bk\in I_0(k,r,s)}\xi^t_\calG(\bk)+(-1)^{k-r}t\sum_{\bk\in I_0(k,r,s)}\xi^{1-t}_\calG(\bk)\in\calR_{\calG,k}^{(2)}[t].
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
To prove (i), let $y\to i\infty$ in Theorem~\ref{thm:t-li} and apply part~(i) of Lemma~\ref{lem:shifted_fac_limit} and Proposition~\ref{prop:limit}. To prove (ii), set $x=\frac 12$ in (i), apply parts~(i) and (vi) of Lemma~\ref{lem:gamma_expansion}, and compare coefficients.
\end{proof}

\begin{Thm}\label{thm:1var_li}
The following assertions hold.
\begin{enumerate}[(i)]
\item Suppose that $\alpha+\beta=u+v,\alpha\beta=w$. In the ring of formal power series in $u,v,w$, we have
\begin{align*}
&u\Phi_{\calG,\lambda,0}^\star(-u,v,-w|x)-v\Phi_{\calG,\lambda,0}^\star(-v,u,-w|x)\\
&=\frac{v-u}{uv-w}-\frac{\pi\Gamma_\calG(1-u)\Gamma_\calG(1-v)\Gamma_\calG(x+u)\Gamma_\calG(x+v)}{\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)\Gamma_\calG(x+\alpha)\Gamma_\calG(x+\beta)}\frac{\sin_\calG\pi(u-v)}{\sin_\calG\pi(u-\alpha)\sin_\calG\pi(u-\beta)}.
\end{align*}
\item For all positive integers $m,n,s$, we have
\begin{align*}
(-1)^m\sum_{\bk\in I_0(m+n+1,n+1,s)}\lambda^\star_\calG(\bk)-(-1)^n\sum_{\bk\in I_0(m+n+1,m+1,s)}\lambda^\star_\calG(\bk)\in\calR_{\calG,m+n+1}^{(2)}.
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
Suppose that $0<\Re(x)<1,\Im(x+\tau)>0$. Put $a:=u-\alpha,b:=u-\beta$. Then $a+b=u-v$ and $ab=w-uv$. For $\omega=m\tau+n\in\ZZ(\tau)$, we have
\[
\frac{[c]_{-\omega}}{[d]_{-\omega}}=e^{2\pi im(d-c)}\frac{[1-d]_\omega}{[1-c]_\omega}.
\]
Thus the second identity in Theorem~\ref{thm:1var_aoki-ohno} gives
\begin{align*}
&u\Phi_{\calG,\lambda,0}^\star(-u,v,-w|x)-v\Phi_{\calG,\lambda,0}^\star(-v,u,-w|x)\\
&=-\sum_{\substack{\omega=m\tau+n\in\ZZ(\tau)\\\omega\neq 0}}\frac{(2\omega+u-v)[u,1-x-v]_\omega}{[1-v,x+u]_\omega}\frac{e^{2\pi imx}}{(\omega+a)(\omega+b)}\\
&=\frac{u-v}{ab}\left(1-\GH5{1+\frac{u-v}2,u,1-x-v,a,b}{\frac{u-v}2,1-v,x+u,1+b,1+a}{1,e^{2\pi ix}}\right).
\end{align*}
By Theorem~\ref{thm:dougall5h5} and the reflection formula,
\begin{align*}
&\frac{u-v}{ab}\GH5{1+\frac{u-v}2,u,1-x-v,a,b}{\frac{u-v}2,1-v,x+u,1+b,1+a}{1,e^{2\pi ix}}\\
&=\frac{u-v}{ab}\frac{\Gamma_\calG(1+a)\Gamma_\calG(1-a)\Gamma_\calG(1+b)\Gamma_\calG(1-b)\Gamma_\calG(1-u)\Gamma_\calG(1-v)\Gamma_\calG(x+u)\Gamma_\calG(x+v)}{\Gamma_\calG(1+u-v)\Gamma_\calG(1-u+v)\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)\Gamma_\calG(x+\alpha)\Gamma_\calG(x+\beta)}\\
&=\frac{\pi\Gamma_\calG(1-u)\Gamma_\calG(1-v)\Gamma_\calG(x+u)\Gamma_\calG(x+v)}{\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)\Gamma_\calG(x+\alpha)\Gamma_\calG(x+\beta)}\frac{\sin_\calG\pi(u-v)}{\sin_\calG\pi(u-\alpha)\sin_\calG\pi(u-\beta)}.
\end{align*}
Substituting this evaluation into the preceding identity and using analytic continuation in $x$, we obtain (i). To prove (ii), set $x=\frac 12$ in (i), apply parts~(i), (iii), and (vi) of Lemma~\ref{lem:gamma_expansion}, and compare coefficients.
\end{proof}
Taking $s=1$ in part~(ii) of Theorem~\ref{thm:1var_li} gives the following corollary, an analogue of a result of Kaneko--Ohno~\cite{kano}.
\begin{Cor}
For all positive integers $m,n$, we have
\[
(-1)^m\lambda_\calG^\star(\{1\}^n,m+1)-(-1)^n\lambda_\calG^\star(\{1\}^m,n+1)\in\calR_{\calG,m+n+1}^{(2)}.
\]
\end{Cor}

\subsection{The two-one formula and the block shuffle identity}\label{subsec:1var_two-one_block_shuffle}
For an index $\bk$, put
\begin{align*}
\bk^\sharp:=2^{\dep(\bk)}S^{\frac 12}(\bk)=\sum_{\bl\preceq \bk}2^{\dep(\bl)}\bl
\end{align*}
and set $\zeta^\sharp(\bk):=\zeta(\bk^\sharp),\widehat{\zeta}^\sharp(\bk;t)=\widehat{\zeta}(\bk^\sharp;t)$. For an admissible index $\bk$, define
\begin{align*}
\xi_{\rot,\calG}^{\sharp}(\bk):=\sum_{\substack{0\leq j\\(\bk_0,\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq \varnothing}}\sum_{0<n_1<\cdots<n_j}\zeta^\sharp(\bk_0)\prod_{l=1}^j(-1)^{n_l(\wt(\bk_l)-\dep(\bk_l))}\widehat{\zeta}^\sharp(\bk_l;n_l\tau).
\end{align*}
In our earlier work~\cite[Theorem~8.32]{ma3}, we proved an analogue of the two-one formula of Zhao~\cite{z}. We conjecture the following Eisenstein analogue of our result.
\begin{Conj}[Two-one formula]\label{conj:lambda_two-one}
For every admissible index $\bk$, we have
\[
(-1)^{\wt(\bk)-\dep(\bk)}\xi_{\rot,\calG}^{\sharp}(\bk)=\lambda_\calG^\star(\mu(\bk)).
\]
\end{Conj}

For admissible indices $\bk,\bl$, the definition of $\xi^{\sharp}_{\rot,\calG}$ gives
\[
\xi_{\rot,\calG}^{\sharp}(\bk)\xi_{\rot,\calG}^{\sharp}(\bl)=\xi_{\rot,\calG}^{\sharp}(\bk\bsh\bl).
\]
Indeed, the difference between weight and depth has the same parity for all terms of $\bk\bsh \bl$, and the identity follows from the bialgebra structure of the quasi-shuffle algebra. Thus the preceding conjecture implies the next one.
\begin{Conj}
For admissible indices $\bk,\bl$, we have
\[
\lambda_\calG^\star(\mu(\bk\bsh \bl))=\lambda_\calG^\star(\mu(\bk))\lambda_\calG^\star(\mu(\bl)).
\]
\end{Conj}

For the version with a parameter, we make the following conjecture.
\begin{Conj}
For every admissible index $\bk$ and every admissible index $\bl$ all of whose components are odd, we have
\[
\lambda_\calG^\star(\mu(\bk\bsh \bl)|x)=\lambda_\calG^\star(\mu(\bk)|x)\lambda_\calG^\star(\mu(\bl)|x).
\]
\end{Conj}
This generalizes our earlier conjecture~\cite[Conjecture~2.25 (ii)]{ma3}. For an admissible index $\bk$, put $\xi_{\rot,\calG}(\bk):=2^{-\dep(\bk)}\xi_{\rot,\calG}^{\sharp}(S^{-1}(\bk))$. This definition ensures that $\xi_{\rot,\calG}^\sharp(\bk)=\xi_{\rot,\calG}(\bk^\sharp)$. Thus, for admissible indices $\bk,\bl$, we have the harmonic relation
\[
\xi_{\rot,\calG}(\bk)\xi_{\rot,\calG}(\bl)=\xi_{\rot,\calG}(\bk*\bl).
\]
For an admissible index $\bk$, define the dual function by
\[
\lambda_{\rot,\calG}(\bk):=\xi_{\rot,\calG}(\bk^\dagger).
\]
For an index $\bk=(k_1,\dots,k_r)$, set
\begin{align*}
\lambda_{\alt,\calG}^+(\bk|x)&:=\zeta_\calG((z_{k_1,x}-\delta_{k_1,1}z_1)\cdots(z_{k_r,x}-\delta_{k_r,1}z_1)),\quad\lambda_{\alt,\calG}^{+,\star}(\bk|x):=\lambda_{\alt,\calG}^+(\bk^\star|x)\\
\lambda_{\alt,\calG}(\bk|x)&:=\sum_{i=0}^r(-1)^{r-i}\chi_\calG^+(k_1,\dots,k_i|1-x)\lambda_{\alt,\calG}^{+,\star}(k_r,\dots,k_{i+1}|x).
\end{align*}
Replacing $\zeta_\calG$ by $\zeta$ throughout these definitions, we define $\lambda_{\alt}^+(\bk|x),\lambda_{\alt}^{+,\star}(\bk|x),\lambda_{\alt}(\bk|x)$ in the same way. Also set
\[
\lambda_{\alt}(\bk):=\lambda_{\alt}\left(\bk\bigg|\frac 12\right).
\]
For an admissible index $\bk=(k_1,\dots,k_r)$, put
\begin{align*}
\zeta_{\od}(\bk)&:=\sum_{0\leq n_1<\cdots<n_r}\prod_{i=1}^r\frac 1{\left(n_i+\frac 12\right)^{k_i}}.
\end{align*}
Up to normalization and reversal of the order of the components, these values agree with the multiple $t$-values introduced by Hoffman~\cite{ho4}. Explicitly, for every admissible index $\bk$, we have
\[
\zeta_{\od}(\bk)=2^{\wt(\bk)}t(\overleftarrow{\bk}).
\]
We extend $\zeta_{\od}$ to arbitrary indices by harmonic regularization with $\zeta_{\od}(1):=2\ln 2$. For an index $\bk$, put $\zeta_{\od}^\sharp(\bk):=\zeta_{\od}(\bk^{\sharp})$. For an admissible index $\bk$, define
\begin{align*}
\xi_{\rod,\calG}^{\sharp}(\bk)&:=\sum_{\substack{0\leq j\\(\bk_0,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq\varnothing}}\zeta_{\od}^{\sharp}(\bk_0)\sum_{0<n_1<\cdots<n_j}\prod_{l=1}^j(-1)^{n_l(\wt(\bk_l)-\dep(\bk_l))}\widehat{\zeta}^{\sharp}\left(\bk_l;n_l\tau+\frac 12\right).
\end{align*}
For an index $\bk$, also set $\lambda_{\alt,\calG}(\bk):=\lambda_{\alt,\calG}\left(\bk\big|\frac 12\right)$. We now introduce the block notation used in our earlier work~\cite{ma3}. Consider a nonempty index $\bk=(k_1,\dots,k_r)$ with $k_1\geq 2$. If $\wt(\bk)$ and $\dep(\bk)$ have opposite parity, there is a unique choice of a nonnegative integer $s$ and positive integers $a_1,\dots,a_{s+1},b_1,\dots,b_s$ such that
\[
YX^{k_1-1}\cdots YX^{k_r-1}=YXY^{a_1-1}XY^{b_1-1}X\cdots Y^{a_s-1}XY^{b_s-1}XY^{a_{s+1}-1}.
\]
In this case, define
\[
\block(\bk):=(-1)^{a_1+\cdots+a_{s+1}-1}(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}).
\]
If $\wt(\bk)$ and $\dep(\bk)$ have the same parity, set $\block(\bk):=0$. Note that this definition differs from the block notation of Charlton~\cite{c}. We conjecture the following generalization of our earlier result~\cite[Theorem~8.37 (i)]{ma3}.
\begin{Conj}\label{conj:alt_two-one}
For every admissible index $\bk$ whose weight and depth have opposite parity, we have
\begin{align*}
\frac{\sin^2_\calG\frac{\pi}2}{\pi^2}\xi_{\rod,\calG}^\sharp(\bk)=\lambda_{\alt,\calG}(\block(\overleftarrow{\bk})).
\end{align*}
\end{Conj}
For an admissible index $\bk$, put $\xi_{\rod,\calG}(\bk):=2^{-\dep(\bk)}\xi_{\rod,\calG}^{\sharp}(S^{-1}(\bk))$. This definition ensures that $\xi_{\rod,\calG}^\sharp(\bk)=\xi_{\rod,\calG}(\bk^\sharp)$. Next, for an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\lambda_{\od,\calG}^+(\bk)&:=\lambda_{\alt,\calG}^{+}\left(\bk\bigg|\frac 12\right),\quad \lambda_{\od,\calG}^{+,\star}(\bk):=\lambda_{\od,\calG}^{+}(\bk^\star)\\
\chi_{\od,\calG}^+(\bk;t)&:=\zeta_{\calG}(S_0((z_{k_1,\frac 12}-\delta_{k_1,1}z_{k_1})\cdots (z_{k_r,\frac 12}-\delta_{k_r,1}z_{k_r}));t),\quad \chi_{\od,\calG}^{+,\star}(\bk;t):=\chi_{\od,\calG}^+(\bk^\star;t)\\
\lambda_{\od,\calGK}(\bk;t)&:=\sum_{i=0}^r(-1)^{r-i}\lambda_{\od,\calG}^{+}(k_1,\dots,k_i)\chi_{\od,\calG}^{+,\star}(k_r,\dots,k_{i+1};t),\quad \lambda_{\od,\calGK}^\star(\bk;t):=\lambda_{\od,\calGK}(\bk^\star;t)\\
\lambda_{\od,\calGK,1}(\bk)&:=[t]\lambda_{\od,\calGK}(\bk;t),\quad \lambda_{\od,\calGK,1}^\star(\bk):=\lambda_{\od,\calGK,1}(\bk^\star).
\end{align*}
Write $\sblock$ for the map obtained by omitting the sign in the definition of $\block$. Let $\sblock^{-1}$ be the inverse of the restriction of $\sblock$ to the space spanned by all indices $\bk=(k_1,\dots,k_r)$ such that $k_1\geq 2$ and $\wt(\bk)-\dep(\bk)$ is odd. We conjecture the following generalization of our earlier result~\cite[Theorem~8.47]{ma3}.
\begin{Conj}
For every nonempty admissible index $\bk$, we have
\begin{align*}
\xi_{\rod,\calG}^{\sharp}({}_{\down}\sblock^{-1}(\bk))=\lambda_{\od,\calGK,1}^\star(\bk).
\end{align*}
\end{Conj}

We conjecture the following generalization of our earlier result~\cite[Theorem~8.54]{ma3}.
\begin{Conj}
For nonempty indices $\bk,\bl$ admissible at both ends, we have
\[
\zeta_{\calGC}^{\diamondsuit}(\block(\bk\bsh \bl))=0.
\]
\end{Conj}

\subsection{The twisted cyclic sum formula}\label{subsec:1var_twisted_cyclic}
For $W,u_1,\dots,u_r\in\{X,Y\}$, define the linear map $\cyc:\mathfrak{H}\to\mathfrak{H}$ by
\[
\cyc(u_1\cdots u_r):=\sum_{i=1}^ru_{i+1}\cdots u_ru_1\cdots u_i.
\]
Define the linear map $\alpha_W$ on $\mathfrak{H}$ by setting, for $w\in\mathfrak{H},u\in\{X,Y\}$,
\[
\alpha_W(wu):=\delta_{W,u}wX,\quad \alpha_W(1_{\mathfrak{H}}):=0
\]
and put $C_W(w):=Y\alpha_W(\cyc(w))$. Next, define the linear maps $\widetilde{c},c^\dagger$ on $\mathfrak{H}$ by
\begin{align*}
\widetilde{c}(wX)&:=-Xw,\quad \widetilde{c}(wY):=(X+Y)w,\quad \widetilde{c}(1_{\mathfrak{H}}):=1_{\mathfrak{H}}\\
c^\dagger(wX)&:=Yw,\quad c^\dagger(wY):=Xw,\quad c^\dagger(1_\mathfrak{H}):=1_{\mathfrak{H}}
\end{align*}
and, for a word $w\in\mathfrak{H}$ and $W\in\{X,Y\}$, set
\begin{align*}
\widetilde{C}_W(w)&:=Y\alpha_W\left(\sum_{j=0}^{2\wt(w)-1}\widetilde{c}^j(w)\right),\quad C_W^\dagger(w):=Y\alpha_W\left(\sum_{j=0}^{2\wt(w)-1}(c^\dagger)^j(w)\right).
\end{align*}
For a word $w\in\mathfrak{H}$, write $\dep(w)$ for the degree of $w$ in $Y$. We conjecture the following generalization of the formulas for $\xi,\lambda$ proved in our earlier work~\cite[Theorems~10.7 and 10.9]{ma3}.
\begin{Conj}
Let $k$ be a positive integer. For every word $w\in\mathfrak{H}$ of weight $k$, we have
\begin{align*}
\xi_\calG(\widetilde{C}_X(w))&=-2\delta_{\dep(w),k}k\zeta_{\sgn,\calG}(k+1)\\
\lambda_\calG^\star({C}_X^\dagger(w))&=-2k\zeta_{\sgn,\calG}(k+1).
\end{align*}
\end{Conj}
This conjecture is an analogue of a special case of the twisted sandwiched cyclic sum formula proved by Hirose--Sato~\cite{hs2}.

\subsection{Special value formulas}\label{subsec:1var_special_values}
For $\Omega\in\ZZ_+(\tau)$ and an admissible index $\bk$, put $\zeta_{\calG,\Omega}^{\diamondsuit,\star}(\bk):=\zeta_{\calG,\Omega}^\diamondsuit(\bk^\star)$.
\begin{Prop}\label{prop:diamond_one_two_star}
Let $\Omega\in\ZZ_+(\tau)$. Then, in the ring of formal power series in $u,v$, we have
\begin{align*}
\sum_{\substack{0\leq n\\0<m}}\zeta_{\calG,\Omega}^{\diamondsuit,\star}(\{1\}^n,\{2\}^m)u^nv^{2m}
&=\left[\begin{matrix}1,1\\1-v,1+v\end{matrix}\right]_{\Omega-1}\left(1-\left[\begin{matrix}1-u-v,1-u+v\\1-u,1-u\end{matrix}\right]_{\Omega-1}\right)\\
\sum_{0<n,m}\zeta_{\calG,\Omega}^{\diamondsuit,\star}(\{1\}^n,\{2\}^m)u^nv^{2m}
&=1-\exp\left(-\sum_{0<n,m}\frac 2{n+2m}\binom{n+2m}n\zeta_{\calG,\Omega}^\diamondsuit(n+2m)u^nv^{2m}\right).
\end{align*}
\end{Prop}

\begin{proof}
We prove the first identity. In the definition of $\zeta_{\calG,\Omega}^{\diamondsuit,\star}(\{1\}^n,\{2\}^m)$, let $\omega$ be the lattice point corresponding to the first $2$. By Lemma~\ref{lem:shifted_fac}, we have
\begin{align*}
\sum_{\substack{0\leq n\\0<m}}\zeta_{\calG,\Omega}^{\diamondsuit,\star}(\{1\}^n,\{2\}^m)u^nv^{2m}
&=\sum_{\substack{0\prec\omega\prec\Omega\\\omega\in\ZZ(\tau)}}\frac{v^2}{\omega^2}\prod_{\substack{0\preceq\nu\prec\omega\\\nu\in\ZZ(\tau)}}\frac{(\nu+1)(\nu+1-\Omega)}{(\nu+1-u)(\nu+1-\Omega+u)}
\prod_{\substack{\omega\preceq\nu\prec\Omega\\\nu\in\ZZ(\tau)}}\frac{\nu^2}{\nu^2-v^2}\\
&=\left[\begin{matrix}1,1\\1-v,1+v\end{matrix}\right]_{\Omega-1}
\sum_{\substack{0\prec\omega\prec\Omega\\\omega\in\ZZ(\tau)}}\frac{v^2}{\omega^2}
\left[\begin{matrix}1,1-\Omega\\1-u,1-\Omega+u\end{matrix}\right]_\omega
\left[\begin{matrix}1-v,1+v\\1,1\end{matrix}\right]_{\omega-1}\\
&=\left[\begin{matrix}1,1\\1-v,1+v\end{matrix}\right]_{\Omega-1}
\left(1-\GF32{-v,v,1-\Omega}{1-u,1-\Omega+u}1\right),
\end{align*}
where the last equality follows from
\[
\frac{v^2}{\omega^2}\left[\begin{matrix}1-v,1+v\\1,1\end{matrix}\right]_{\omega-1}
=-\left[\begin{matrix}-v,v\\1,1\end{matrix}\right]_\omega.
\]
Now apply part~(iv) of Corollary~\ref{cor:eisen_dougall} with $(a,b,c,\Omega)$ replaced by $(-v,v,1-u,\Omega-1)$ to obtain the first identity.

Next, subtracting the specialization at $u=0$ from the first identity and applying part~(vi) of Lemma~\ref{lem:gamma_expansion}, we obtain
\begin{align*}
\sum_{0<n,m}\zeta_{\calG,\Omega}^{\diamondsuit,\star}(\{1\}^n,\{2\}^m)u^nv^{2m}
&=1-\left[\begin{matrix}1,1,1-u-v,1-u+v\\1-v,1+v,1-u,1-u\end{matrix}\right]_{\Omega-1}\\
&=1-\exp\left(-\sum_{k=2}^\infty\frac{\zeta_{\calG,\Omega}^\diamondsuit(k)}k
\left((u+v)^k+(u-v)^k-2u^k-v^k-(-v)^k\right)\right)\\
&=1-\exp\left(-\sum_{0<n,m}\frac 2{n+2m}\binom{n+2m}n\zeta_{\calG,\Omega}^\diamondsuit(n+2m)u^nv^{2m}\right),
\end{align*}
proving the second identity.
\end{proof}

\begin{Cor}\label{cor:one_two_star}
The following assertions hold.
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v$, we have
\begin{align*}
\sum_{0<n,m}\zeta_\calG^\star(\{1\}^n,\{2\}^m)u^nv^{2m}
&=1-\exp\left(-\sum_{0<n,m}\frac 2{n+2m}\binom{n+2m}n\zeta_\calG(n+2m)u^nv^{2m}\right)\\
\sum_{0<n,m}\zeta_\calGC^{\diamondsuit,\star}(\{1\}^n,\{2\}^m)u^nv^{2m}
&=1-\exp\left(-\sum_{0<n,m}\frac 2{n+2m}\binom{n+2m}n\zeta_\calGC^\diamondsuit(n+2m)u^nv^{2m}\right).
\end{align*}
\item For all positive integers $n,m$, we have
\begin{align*}
\xi_\calG^\star(\{1\}^n,\{2\}^m|x)=\lambda_\calG^\star(\{1\}^n,\{2\}^m|x)=\zeta_\calG^\star(\{1\}^n,\{2\}^m)&\in\calR_{\calG,n+2m}\\
\zeta_\calGC^{\diamondsuit,\star}(\{1\}^n,\{2\}^m)&\in\calR_{\calGC,n+2m}.
\end{align*}
\end{enumerate}
\end{Cor}

\begin{proof}
In the second identity of Proposition~\ref{prop:diamond_one_two_star}, set $\Omega=N\tau$. For the two identities in (i), take the limits $N\to\infty$ and $\tau\to\frac 1{2N}$ separately, keeping the other parameter fixed in each case. The first follows from Proposition~\ref{prop:zeta_limit} and the second from the definition. Part~(ii) follows by comparing coefficients in (i) and applying part~(iii) of Corollary~\ref{cor:1var_kxy}.
\end{proof}

For nonnegative integers $n,m$, put $k:=4mn+4n+2m$. It is known that
\[
\zeta(\{\{2\}^m,1,\{2\}^m,3\}^n,\{2\}^m)=\frac{\pi^k}{(k+1)!(2n+1)}.
\]
Charlton~\cite[Corollary~3.19]{c5} showed that the left-hand side belongs to $\QQ\pi^k$. The equality itself is a special case of the cyclic insertion conjecture proved by Hirose--Sato~\cite[Theorem~11]{hs1}. We conjecture the following analogue.
\begin{Conj}
For every positive integer $N$ and all nonnegative integers $n,m$, we have
\begin{align*}
\xi_\calG(\{\{2\}^m,1,\{2\}^m,3\}^n,\{2\}^m)=\lambda_\calG(\{\{2\}^m,1,\{2\}^m,3\}^n,\{2\}^m)&\in\calM_k^{(2)}\\
\zeta_{\calGC,N}^\diamondsuit(\{\{2\}^m,1,\{2\}^m,3\}^n,\{2\}^m)&=\frac{(2N\pi)^k}{(2n+1)(k+1)!},
\end{align*}
where $k:=4mn+4n+2m$.
\end{Conj}

For an integer $k$ greater than or equal to $2$, put
\[
\zeta_{\od,\calG}(k):=\zeta_\calG\left(k\bigg|\frac12\right).
\]
Also put $\zeta_{\sgn,\calG}(0):=-\frac12$.
\begin{Lem}\label{lem:zagier_gen}
In the ring of formal power series in $z$, put
\begin{align*}
G^\star(z)&:=\sum_{j=0}^\infty\xi_\calG^\star(\{2\}^j)z^{2j},\quad
A(z):=\sum_{j=1}^\infty\zeta_\calG(2j+1)z^{2j},\quad
B(z):=\sum_{j=1}^\infty\zeta_{\sgn,\calG}(2j+1)z^{2j}.
\end{align*}
Then the following identities hold in the ring of formal power series in $v,t$.
\begin{enumerate}[(i)]
\item We have
\begin{align*}
&\sum_{0\leq n,m}\lambda_\calG^\star(\{2\}^n,3,\{2\}^m)v^{2n}t^{2m}\\
&=\frac{G^\star(t)}{t^2}\Big(2A(v)-A(v+t)-A(v-t)\Big)
+\frac{G^\star(v)}{vt}\Big(B(v-t)-B(v+t)\Big).
\end{align*}
\item We have
\begin{align*}
&\sum_{\substack{0\leq n\\1\leq m}}\lambda_\calG^\star(\{2\}^n,1,\{2\}^m)v^{2n}t^{2m}\\
&=G^\star(v)\Big(A(v+t)+A(v-t)-2A(v)\Big)
+\frac vtG^\star(t)\Big(B(v+t)-B(v-t)\Big)-2vB'(v).
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
Let $F_\varepsilon(u,v,t),P(u,v,t)$ be as defined in Lemma~\ref{lem:general_aoki-ohno_gen} and
Theorem~\ref{thm:general_aoki-ohno}, respectively.
By Proposition~\ref{prop:1var_harmonic}, part~(ii) of Corollary~\ref{cor:1var_kxy}, and Corollary~\ref{cor:lambda_aoki-ohno}, we have
\begin{align*}
G^\star(z)
&=\sum_{j=0}^\infty\lambda_\calG^\star(\{2\}^j)z^{2j}
=\exp\left(\sum_{j=1}^\infty\frac{\xi_\calG(2j)}jz^{2j}\right)
=-2\sum_{j=0}^\infty\zeta_{\sgn,\calG}(2j)z^{2j}.
\end{align*}
Moreover, part~(i) of Theorem~\ref{thm:general_aoki-ohno} gives
\[
P(u,v,t)=G^\star(t)+(v-t)tF_0(u,v,t)+ut^2F_1(u,v,t).
\]
Since
\begin{align*}
F_0(0,v,t)
&=\sum_{0\leq n,m}\lambda_\calG^\star(\{2\}^{n+m+1})v^{2n}t^{2m}
=\frac{G^\star(v)-G^\star(t)}{v^2-t^2},
\end{align*}
we obtain
\[
P(0,v,t)=\frac{vG^\star(t)+tG^\star(v)}{v+t}.
\]
On the other hand, the definition of $P(u,v,t)$ and the identity
$\zeta_{\sgn,\calG}(k)=2\zeta_\calG(k)(2\tau)-\zeta_\calG(k)$ give
\begin{align*}
\left.\frac{\partial}{\partial u}\ln P(u,v,t)\right|_{u=0}
&=2A(v)-A(v+t)-A(v-t)+B(v-t)-B(v+t).
\end{align*}
Hence
\begin{align*}
&(v^2-t^2)t[u]F_0(u,v,t)+(v+t)t^2F_1(0,v,t)\\
&=(vG^\star(t)+tG^\star(v))\Big(2A(v)-A(v+t)-A(v-t)+B(v-t)-B(v+t)\Big).
\end{align*}
Comparing the terms of even degree in $t$ on both sides gives
\begin{align*}
F_1(0,v,t)
&=\frac{G^\star(t)}{t^2}\Big(2A(v)-A(v+t)-A(v-t)\Big)
+\frac{G^\star(v)}{vt}\Big(B(v-t)-B(v+t)\Big),
\end{align*}
proving (i).

Next, comparing the terms of odd degree in $t$ gives
\begin{align*}
&(t^2-v^2)[u]F_0(u,v,t)-t^2F_1(0,v,t)\\
&=G^\star(v)\Big(A(v+t)+A(v-t)-2A(v)\Big)
+\frac vtG^\star(t)\Big(B(v+t)-B(v-t)\Big).
\end{align*}
For every positive integer $s$, we have
\begin{align*}
I_0(2s+1,*,s)
&=\{(\{2\}^a,3,\{2\}^{s-a-1});0\leq a<s\}
\sqcup\{(\{2\}^a,1,\{2\}^{s-a});0\leq a<s\},
\end{align*}
so
\begin{align*}
(t^2-v^2)[u]F_0(u,v,t)-t^2F_1(0,v,t)
&=\sum_{\substack{0\leq n\\1\leq m}}
\lambda_\calG^\star(\{2\}^n,1,\{2\}^m)v^{2n}t^{2m}
-v^2[u]F_0(u,v,0).
\end{align*}
Equating the two expressions and subtracting the constant term in $t$ from each side, we obtain (ii).
\end{proof}

\begin{Lem}\label{lem:zagier_antipode}
We use the notation of Lemma~\ref{lem:zagier_gen}. Let $f\in\{\xi,\lambda\}$. The following identities hold in the ring of formal power series in $v,t$.
\begin{enumerate}[(i)]
\item We have
\begin{align*}
G^\star(v)
&=\sum_{n=0}^\infty f_\calG^\star(\{2\}^n)v^{2n}
=-2\sum_{n=0}^\infty\zeta_{\sgn,\calG}(2n)v^{2n}\\
\frac1{G^\star(v)}
&=\sum_{n=0}^\infty(-1)^nf_\calG(\{2\}^n)v^{2n}.
\end{align*}
\item We have
\begin{align*}
\sum_{0\leq n,m}(-1)^{n+m}f_\calG(\{2\}^n,3,\{2\}^m)v^{2n}t^{2m}
&=\frac 1{G^\star(v)G^\star(t)}\sum_{0\leq n,m}f_\calG^\star(\{2\}^n,3,\{2\}^m)t^{2n}v^{2m}.
\end{align*}
\item We have
\begin{align*}
\sum_{m=0}^\infty
\Big(\xi_\calG^\star(3,\{2\}^m)-\lambda_\calG^\star(3,\{2\}^m)\Big)t^{2m}
&=2G^\star(t)\sum_{m=0}^\infty\zeta_{\od,\calG}(2m+3)t^{2m}.
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
For every nonempty index $\bk=(k_1,\dots,k_r)$ of maximal height,
Proposition~\ref{prop:1var_harmonic} gives the antipode relation
\[
\sum_{i=0}^r(-1)^if_\calG(k_1,\dots,k_i)f_\calG^\star(k_r,\dots,k_{i+1})=0.
\]
Applying this relation to the nonempty indices $\bk=(\{2\}^n)$ and using the expansion
at the beginning of the proof of Lemma~\ref{lem:zagier_gen}, we obtain (i).

Next, applying the antipode relation to $\bk=(\{2\}^n,3,\{2\}^m)$ gives
\begin{align*}
\sum_{i=0}^n(-1)^if_\calG(\{2\}^i)f_\calG^\star(\{2\}^m,3,\{2\}^{n-i})
&=\sum_{j=0}^m(-1)^{n+j}f_\calG(\{2\}^n,3,\{2\}^j)
f_\calG^\star(\{2\}^{m-j}).
\end{align*}
Multiplying both sides by $v^{2n}t^{2m}$, summing over $n,m$,
and using (i), we obtain
\begin{align*}
\frac1{G^\star(v)}
\sum_{0\leq n,m}f_\calG^\star(\{2\}^n,3,\{2\}^m)t^{2n}v^{2m}
&=G^\star(t)\sum_{0\leq n,m}(-1)^{n+m}f_\calG(\{2\}^n,3,\{2\}^m)v^{2n}t^{2m},
\end{align*}
proving (ii).

Finally, we prove (iii). By part~(ii) of Corollary~\ref{cor:1var_kxy},
for $n\geq 1$ we have
\[
\xi_\calG^\star(\{2\}^n,3,\{2\}^m)
=\lambda_\calG^\star(\{2\}^n,3,\{2\}^m).
\]
Thus, setting $v=t$ in (ii) and taking the difference of the two cases, we obtain
\begin{align*}
&\sum_{m=0}^\infty
\Big(\xi_\calG^\star(3,\{2\}^m)-\lambda_\calG^\star(3,\{2\}^m)\Big)t^{2m}\\
&=G^\star(t)^2\sum_{0\leq n,m}(-1)^{n+m}
\Big(\xi_\calG(\{2\}^n,3,\{2\}^m)-\lambda_\calG(\{2\}^n,3,\{2\}^m)\Big)t^{2n+2m}.
\end{align*}
On the other hand, by part~(i) of Theorem~\ref{thm:1var_duality} and
part~(i) of Theorem~\ref{thm:1var_derivation}, for every nonnegative integer $r$ we have
\begin{align*}
&\sum_{\substack{0\leq n,m\\n+m=r}}
\Big(\xi_\calG(\{2\}^n,3,\{2\}^m|x)
-\lambda_\calG(\{2\}^n,3,\{2\}^m|x)\Big)\\
&=\sum_{\substack{0\leq n,m\\n+m=r}}
\Big(\xi_\calG(\{2\}^n,3,\{2\}^m|x)
-\xi_\calG(\{2\}^n,1,\{2\}^{m+1}|x)\Big)\\
&=-\xi_\calG(\partial_1((YX)^{r+1})|x)
=\frac d{dx}\xi_\calG(\{2\}^{r+1}|x).
\end{align*}
Moreover, part~(i) of Proposition~\ref{prop:1var_harmonic} gives
\begin{align*}
\sum_{r=0}^\infty(-1)^r\xi_\calG(\{2\}^r|x)t^{2r}
&=\exp\left(-\sum_{j=1}^\infty\frac{\xi_\calG(2j|x)}jt^{2j}\right)
=\exp\left(\sum_{j=1}^\infty
\frac{\zeta_\calG(2j|x)-\zeta_\calG(2j)}jt^{2j}\right).
\end{align*}
Differentiating both sides with respect to $x$, setting $x=\frac12$,
and applying (i), we obtain
\begin{align*}
\sum_{r=0}^\infty(-1)^r
\left.\frac d{dx}\xi_\calG(\{2\}^{r+1}|x)\right|_{x=\frac12}t^{2r}
&=\frac2{G^\star(t)}
\sum_{r=0}^\infty\zeta_{\od,\calG}(2r+3)t^{2r}.
\end{align*}
Combining these identities proves (iii).
\end{proof}

In our earlier work~\cite[Theorem~8.75]{ma3}, we proved an analogue of the formula of Zagier~\cite{za}. The next theorem generalizes the cases of our result involving $\xi$ and $\lambda$.

\begin{Thm}[Zagier-type formulas]
The following assertions hold.
\begin{enumerate}[(i)]
\item For all nonnegative integers $n,m$, we have
\begin{align*}
&\xi_\calG(\{2\}^n,3,\{2\}^m)\\
&=2(-1)^n\zeta_{\od,\calG}(2n+3)\xi_\calG(\{2\}^m)\\
&\qquad{}+2\sum_{j=1}^{n+m+1}(-1)^j\xi_\calG(\{2\}^{n+m+1-j})
\left(\binom{2j}{2n+2}\zeta_\calG(2j+1)
+\binom{2j}{2m+1}\zeta_{\sgn,\calG}(2j+1)\right)\\
&\lambda_\calG(\{2\}^n,3,\{2\}^m)\\
&=2\sum_{j=1}^{n+m+1}(-1)^j\lambda_\calG(\{2\}^{n+m+1-j})
\left(\binom{2j}{2n+2}\zeta_\calG(2j+1)
+\binom{2j}{2m+1}\zeta_{\sgn,\calG}(2j+1)\right).
\end{align*}
\item For nonnegative integers $n,m$, with $n\geq1$ in the first identity, we have
\begin{align*}
\xi_\calG^\star(\{2\}^n,3,\{2\}^m)
&=\lambda_\calG^\star(\{2\}^n,3,\{2\}^m),\qquad n\geq 1\\
\lambda_\calG^\star(\{2\}^n,3,\{2\}^m)
&=4\sum_{j=1}^{n+m+1}\zeta_{\sgn,\calG}(2n+2m+2-2j)\\*
&\qquad\cdot \left(\left(\binom{2j}{2n}-\delta_{j,n}\right)\zeta_\calG(2j+1)
+\binom{2j}{2m+1}\zeta_{\sgn,\calG}(2j+1)\right).
\end{align*}
Moreover, for $k=2m+3$ we have
\begin{align*}
\xi_\calG^\star(3,\{2\}^m)
&=2\zeta_{\od,\calG}(k)-2\zeta_\calG(k)-2(k-1)\zeta_{\sgn,\calG}(k)\\
&\qquad{}+4\sum_{j=1}^m\zeta_{\sgn,\calG}(2j)
\Big(\zeta_\calG(k-2j)-\zeta_{\od,\calG}(k-2j)\Big).
\end{align*}
\item For all positive integers $n,m$, we have
\begin{align*}
\xi_\calG^\star(\{2\}^n,1,\{2\}^m)
&=\lambda_\calG^\star(\{2\}^n,1,\{2\}^m)\\
\lambda_\calG^\star(\{2\}^n,1,\{2\}^m)
&=-4\sum_{j=1}^{n+m}\zeta_{\sgn,\calG}(2n+2m-2j)
\left(\binom{2j}{2n-1}\zeta_{\sgn,\calG}(2j+1)
+\binom{2j}{2m}\zeta_\calG(2j+1)\right).
\end{align*}
Moreover, for every positive integer $m$, we have
\begin{align*}
\xi_\calG^\star(1,\{2\}^m)
=\lambda_\calG^\star(1,\{2\}^m)=2\zeta_\calG(2m+1).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
We use the notation of Lemma~\ref{lem:zagier_gen}. We first prove (ii) and (iii). By the binomial theorem,
\begin{align*}
A(v+t)+A(v-t)-2A(v)
&=2\sum_{j=1}^\infty\sum_{a=1}^j
\binom{2j}{2a}\zeta_\calG(2j+1)v^{2j-2a}t^{2a}\\
B(v+t)-B(v-t)
&=2\sum_{j=1}^\infty\sum_{a=0}^{j-1}
\binom{2j}{2a+1}\zeta_{\sgn,\calG}(2j+1)v^{2j-2a-1}t^{2a+1}.
\end{align*}
Moreover, part~(i) of Lemma~\ref{lem:zagier_antipode} gives
\[
G^\star(v)=-2\sum_{j=0}^\infty\zeta_{\sgn,\calG}(2j)v^{2j}.
\]
In parts~(i) and (ii) of Lemma~\ref{lem:zagier_gen}, compare the coefficients of
$v^{2n}t^{2m}$ on both sides to obtain the second identities in (ii) and (iii), respectively.
The first identity in each part follows from part~(ii) of Corollary~\ref{cor:1var_kxy}.
To obtain the last identity in (iii), set $v=0$ in part~(ii) of Lemma~\ref{lem:zagier_gen}
and compare the coefficients of $t^{2m}$.

Next, for $k=2m+3$, parts~(i) and (iii) of Lemma~\ref{lem:zagier_antipode} give
\begin{align*}
\xi_\calG^\star(3,\{2\}^m)-\lambda_\calG^\star(3,\{2\}^m)
&=-4\sum_{j=0}^m\zeta_{\sgn,\calG}(2j)\zeta_{\od,\calG}(k-2j).
\end{align*}
On the other hand, setting $n=0$ in the second identity in (ii) gives
\begin{align*}
\lambda_\calG^\star(3,\{2\}^m)
&=4\sum_{j=0}^m\zeta_{\sgn,\calG}(2j)
\Big(\zeta_\calG(k-2j)+\delta_{j,0}(k-2j-1)\zeta_{\sgn,\calG}(k-2j)\Big).
\end{align*}
Combining these identities and separating the term with $j=0$, we obtain the last identity in (ii).

Finally, we prove (i). Part~(i) of Lemma~\ref{lem:zagier_gen} and part~(ii) of Lemma~\ref{lem:zagier_antipode} give
\begin{align*}
\sum_{0\leq n,m}(-1)^{n+m}\lambda_\calG(\{2\}^n,3,\{2\}^m)v^{2n}t^{2m}
&=\frac{2A(t)-A(t+v)-A(t-v)}{v^2G^\star(t)}
+\frac{B(t-v)-B(t+v)}{vtG^\star(v)}.
\end{align*}
By part~(i) of Lemma~\ref{lem:zagier_antipode}, we have
\[
\frac1{G^\star(v)}=\sum_{j=0}^\infty(-1)^j\lambda_\calG(\{2\}^j)v^{2j}.
\]
Substituting this expansion into the preceding two-variable identity and comparing the coefficients of $v^{2n}t^{2m}$ as before, we obtain
the second identity in (i). Moreover, by part~(ii) of Corollary~\ref{cor:1var_kxy} and
parts~(ii) and (iii) of Lemma~\ref{lem:zagier_antipode}, we have
\begin{align*}
&\sum_{0\leq n,m}(-1)^{n+m}
\Big(\xi_\calG(\{2\}^n,3,\{2\}^m)-\lambda_\calG(\{2\}^n,3,\{2\}^m)\Big)v^{2n}t^{2m}\\
&=\frac1{G^\star(v)G^\star(t)}
\sum_{n=0}^\infty\Big(\xi_\calG^\star(3,\{2\}^n)-\lambda_\calG^\star(3,\{2\}^n)\Big)v^{2n}\\
&=\frac2{G^\star(t)}\sum_{n=0}^\infty\zeta_{\od,\calG}(2n+3)v^{2n}.
\end{align*}
Hence, using part~(i) of Lemma~\ref{lem:zagier_antipode} and comparing coefficients, we obtain
\begin{align*}
\xi_\calG(\{2\}^n,3,\{2\}^m)-\lambda_\calG(\{2\}^n,3,\{2\}^m)
&=2(-1)^n\zeta_{\od,\calG}(2n+3)\xi_\calG(\{2\}^m).
\end{align*}
Since $\xi_\calG(\{2\}^j)=\lambda_\calG(\{2\}^j)$, combining this
with the second identity in (i) gives the first.
\end{proof}

For a positive integer $N$ and an integer $k\geq2$, define
\[
\widetilde{\zeta}_{\sgn,\calGC,N}^\diamondsuit(k):=\begin{cases}
\displaystyle(2N)^k\sum_{0<n}\frac{(-1)^n\left(1-2\left\{\frac n{2N}\right\}\right)}{n^k},&k:\mathrm{odd}\\
0,&k:\mathrm{even}
\end{cases}
\]
and denote the resulting family by
\[
\widetilde{\zeta}_{\sgn,\calGC}^\diamondsuit(k):=(\widetilde{\zeta}_{\sgn,\calGC,N}^\diamondsuit(k))_N.
\]
For an odd integer $k$ greater than or equal to $3$, the identity
\[
2\left(1-2\left\{\frac n{2N}\right\}\right)-(-1)^{\lfloor\frac nN\rfloor}=1-2\left\{\frac nN\right\}
\]
gives
\begin{align*}
\widetilde{\zeta}_{\sgn,\calGC,N}^\diamondsuit(k)
&=2N^k\sum_{0<n}\frac{1-2\left\{\frac nN\right\}}{n^k}-\widetilde{\zeta}_{\calGC,N}^\diamondsuit(k)\\
&=(2^{2-k}-1)\widetilde{\zeta}_{\calGC,N}^\diamondsuit(k)-2^{1-k}\zeta_{\calGC,N}^\diamondsuit(k).
\end{align*}
We conjecture the following cyclotomic analogue of the Zagier-type formula for $\chi$ proved in our earlier work~\cite[Theorem~8.75]{ma3}.

\begin{Conj}[Zagier-type formulas]\label{conj:diamond_zagier}
The following assertions hold.
\begin{enumerate}[(i)]
\item For nonnegative integers $n,m$, put $k:=n+m+1$. Then
\begin{align*}
\zeta_\calGC^\diamondsuit(\{2\}^n,3,\{2\}^m)
&=2\sum_{j=1}^k(-1)^j\zeta_\calGC^\diamondsuit(\{2\}^{k-j})
\left(\binom{2j}{2n+2}\widetilde{\zeta}_\calGC^\diamondsuit(2j+1)
+\binom{2j}{2m+1}\widetilde{\zeta}_{\sgn,\calGC}^\diamondsuit(2j+1)\right).
\end{align*}
\item For nonnegative integers $n,m$, put $k:=n+m+1$. Then
\begin{align*}
&\zeta_\calGC^{\diamondsuit,\star}(\{2\}^n,3,\{2\}^m)\\
&=-2\sum_{j=1}^k\zeta_\calGC^{\diamondsuit,\star}(\{2\}^{k-j})
\left(\left(\binom{2j}{2n}-\delta_{j,n}\right)\widetilde{\zeta}_\calGC^\diamondsuit(2j+1)
+\binom{2j}{2m+1}\widetilde{\zeta}_{\sgn,\calGC}^\diamondsuit(2j+1)\right).
\end{align*}
\item For a nonnegative integer $n$ and a positive integer $m$, put $k:=n+m$. Then
\begin{align*}
&\zeta_\calGC^{\diamondsuit,\star}(\{2\}^n,1,\{2\}^m)\\
&=2\zeta_\calGC^{\diamondsuit,\star}(\{2\}^n)\zeta_\calGC^\diamondsuit(2m+1)\\
&\qquad{}+2\sum_{j=1}^k\zeta_\calGC^{\diamondsuit,\star}(\{2\}^{k-j})
\left(\left(\binom{2j}{2m}-\delta_{j,m}\right)\widetilde{\zeta}_\calGC^\diamondsuit(2j+1)
+\binom{2j}{2n-1}\widetilde{\zeta}_{\sgn,\calGC}^\diamondsuit(2j+1)\right).
\end{align*}
\end{enumerate}
\end{Conj}

\begin{Conj}
Let $a$ be a positive integer and $b$ an integer greater than or equal to $2$ such that $a+b$ is odd. Then
\[
\xi_\calG(a,b),\quad\lambda_\calG(a,b)\in\calR_{\calG,a+b}^{(2)},\quad\zeta_{\calGC}^{\diamondsuit}(a,b)\in\calR_{\calGC,a+b}^{(2)}.
\]
\end{Conj}

Define $\ish$ recursively by setting, for indices $\bk,\bl$ and positive integers $k,l$,
\begin{align*}
\varnothing\ish\bk&=\bk\ish\varnothing=\bk\\
(\bk,k)\ish(\bl,l)&=(\bk\ish(\bl,l),k)+((\bk,k)\ish\bl,l).
\end{align*}
The following conjecture generalizes the cases of $\xi$ and $\lambda$ in our earlier work~\cite[Conjecture~8.83]{ma3}.
\begin{Conj}
The following assertions hold.
\begin{enumerate}[(i)]
\item Let $f\in\{\zeta,\xi,\lambda\}$. For all nonnegative integers $n,a,b$, we have
\begin{align*}
f_\calG^\star((((\{3,5\}^n,3)\ish\{2\}^a\ish\{4\}^b)^{\vee})_{\up})&\in\calM_{8n+2a+4b+4}\\
f_\calG^\star(((\{3,5\}^n\ish\{2\}^a\ish\{4\}^b)^{\vee})_{\up})&\in\sum_{\substack{3\leq j\leq k\\j:\mathrm{odd}}}\zeta_\calG(j)\calM_{k-j},\qquad a+b+n>0,
\end{align*}
where $k:=8n+2a+4b+1$.
\item For all nonnegative integers $n,a,b$, we have
\begin{align*}
\zeta_\calGC^{\diamondsuit,\star}((((\{3,5\}^n,3)\ish\{2\}^a\ish\{4\}^b)^{\vee})_{\up})&\in\QQ\zeta_{\calGC}^{\diamondsuit}(8n+2a+4b+4)\\
\zeta_\calGC^{\diamondsuit,\star}(((\{3,5\}^n\ish\{2\}^a\ish\{4\}^b)^{\vee})_{\up})&\in\calR_{\calGC,8n+2a+4b+1}^{(2)},\qquad a+b+n>0.
\end{align*}
\end{enumerate}
\end{Conj}

\subsection{Properties of regularization}\label{subsec:1var_regularization}

For an index $\bk=(k_1,\dots,k_r)$, set
\begin{align*}
\xi_{\calGK}(\bk|x;u,v):=\sum_{i=0}^r(-1)^{r-i}\xi_{\calG}^*(k_1,\dots,k_i|x;u)\xi_{\calG}^{*,\star}(k_r,\dots,k_{i+1}|x;v).
\end{align*}
Guided by our earlier work~\cite[Corollary~5.13]{ma3}, we impose two identities of formal power series in $u,v$. The first is to hold for every $w\in Y\mathfrak{H}$.
\begin{align*}
\chi^{\sh}_\calG\left(\phi\left(\frac 1{1-Xu}w(X+Y)\frac 1{1-Xv}\right)\bigg|x\right)&:=\frac{\Gamma_{\calG}(x)^2\Gamma_\calG(x+2u)\Gamma_\calG(x+2v)}{\Gamma_\calG(x+u)^2\Gamma_\calG(x+v)^2}\frac{\pi}{\sin_{\calG}\pi(u-v)}\xi_{\calGK}(w|x;u,v)\\
\sum_{0\leq n,m}\chi_{\calG}^{\sh}(X^nY^m|x)u^nv^m&:=\frac{\Gamma_\calG(1+u)\Gamma_\calG(1+v)}{\Gamma_\calG(1+u+v)}\frac{\Gamma_\calG(x)\Gamma_\calG(x+u+v)}{\Gamma_{\calG}(x+u)\Gamma_\calG(x+v)}.
\end{align*}
These identities define $\chi^{\sh}_\calG$ on $\mathfrak{H}$. For $w\in\mathfrak{H}$, put $\chi^{\sh}_\calG(w):=\chi^{\sh}_\calG\left(w\big|\frac 12\right)$. We define a $\QQ$-form of the ring of quasimodular forms of level~$2$ by
\[
\widetilde{\calM}^{(2)}:=\QQ[\zeta_\calG(2),\xi_\calG(2),\xi_\calG(4)]
\]
(see Zagier~\cite[Proposition~20 (ii)]{za2}). For a nonnegative integer $k$, write $\widetilde{\calM}^{(2)}_k$ for its component of weight $k$. Define the positive-weight parts by
\begin{align*}
\calM^{(2)}_+&:=\bigoplus_{0<k}{\calM}_k^{(2)},\quad\widetilde{\calM}^{(2)}_+:=\bigoplus_{0<k}\widetilde{\calM}_k^{(2)}.
\end{align*}
In what follows we use the notation $\calZ_{\calG}^\xi$ introduced in the next subsection.

\begin{Conj}
The following assertions hold.
\begin{enumerate}[(i)]
\item Let $n$ be a positive integer. If $u_1,\dots,u_n\in\{X,Y\}$ and $u_1=u_n=X$, then
\begin{align*}
\sum_{i=0}^n(-1)^i\xi_\calG^{\sh}(u_i\cdots u_1)\xi_\calG^{\sh}(u_{i+1}\cdots u_n)&\in\calM^{(2)}_+\calZ_{\calG}^{\xi}\\
\sum_{i=0}^n(-1)^i\lambda_\calG^{\sh}(u_i\cdots u_1)\lambda_\calG^{\sh}(u_{i+1}\cdots u_n)&=0.
\end{align*}
\item Let $f\in\{\xi,\lambda,\chi\}$. For every positive integer $n$ and all $u_1,\dots,u_n\in\{X,Y\}$, we have
\begin{align*}
\sum_{i=0}^n(-1)^if_\calG^{\sh}(u_i\cdots u_1)f_\calG^{\sh}(u_{i+1}\cdots u_n)\in \widetilde{\calM}^{(2)}_+\calZ_{\calG}^{\xi}.
\end{align*}
\end{enumerate}
\end{Conj}

For $f\in\{\xi,\lambda,\chi\}$, define a noncommutative formal power series in $X,Y$ by
\[
\Phi_{\calG,f}^{\sh}(X,Y):=\sum_{w\in\{X,Y\}^{\times}}f^{\sh}_{\calG}(w)w,
\]
where $\{X,Y\}^\times$ denotes the set of all words in $X,Y$. Also put
\[
\widetilde{\Phi}_{\calG,\chi}^{\sh}(X,Y):=\frac{\Gamma_\calG\left(\frac 12+X\right)^2}{\Gamma_\calG\left(\frac 12\right)\Gamma_\calG\left(\frac 12+2X\right)}{\Phi}_{\calG,\chi}^{\sh}(X,Y)\frac{\Gamma_\calG\left(\frac 12+Y\right)^2}{\Gamma_\calG\left(\frac 12\right)\Gamma_\calG\left(\frac 12+2Y\right)}.
\]
We conjecture the following analogue of Drinfeld's $3$-cycle relation for the KZ associator~\cite[Eq.~(5.3)]{dr2} (see also Furusho~\cite[Section~3.3, Property~II (II)]{fu1}).
\begin{Conj}
Suppose that $X+Y+Z=0$. Then, in the ring of noncommutative formal power series in $X,Y$ with coefficients in $\widetilde{\calM}^{(2)}\calZ_{\calG}^{\xi}/\widetilde{\calM}_{+}^{(2)}\calZ_\calG^{\xi}$, we have
\begin{align*}
\Phi_{\calG,\xi}^{\sh}(X,-Y)\Phi_{\calG,\lambda}^{\sh}(Y,-Z)\widetilde{\Phi}_{\calG,\chi}^{\sh}(Z,-X)=1.
\end{align*}
\end{Conj}

\subsection{The Drop1 relation}\label{subsec:drop1}
For a positive integer $n$, write
\[
[n]:=\{1,2,\dots,n\}
\]
and put $[0]:=\varnothing$. For an index $\bl=(l_1,\dots,l_{2s})$ of even depth, set
\[
\bl_{=1}:=\{i\in [2s];l_i=1\},\quad \bl_{>1}:=\{i\in [2s];l_i>1\}.
\]
For a subset $S$ of $\ZZ$, define
\begin{align*}
\eo(S)&:=\{A\subset S;i\in A_{\ev}\Longleftrightarrow i+1\in A_{\od}\}\\
\oe(S)&:=\{A\subset S;i\in A_{\od}\Longleftrightarrow i+1\in A_{\ev}\}\\
\eo_\times(S)&:=\{A\subset S;i\in A_{\ev}\Longrightarrow i+1\notin A_{\od}\}\\
\oe_\times(S)&:=\{A\subset S;i\in A_{\od}\Longrightarrow i+1\notin A_{\ev}\},
\end{align*}
where the running index in each condition ranges over all integers and $A_{\ev}$ and $A_{\od}$ denote the sets of even and odd elements of $A$, respectively. For subsets $A,B$ of $[2s]$, write $[2s]\setminus A=\{i_1,\dots,i_r\}, i_1<\cdots<i_r$ and set
\[
\bl_{A,B}:=(l_{i_1}',\dots,l_{i_r}'),\quad l_i':=\begin{cases}
l_i-1,&i\in B\\
l_i,&i\notin B
\end{cases},\qquad i\in [2s].
\]
We define a map $\mathfrak{D}$ from the set of indices of even depth to $\mathfrak{H}$ recursively by setting $\mathfrak{D}(\varnothing):=1$ and, for each nonempty index $\bl$ of even depth,
\begin{align*}
\mathfrak{D}(\bl)&:=\sum_{\substack{A\in\eo(\bl_{=1})\\B\in\eo_\times(\bl_{>1})\\\#A+\#B\geq 1}}(-1)^{\#B-1}\mathfrak{D}(\bl_{A,B})(X+(1-\delta_{\#A+\#B,1})Y)X^{\#A+\#B-1}\\
&\qquad{}+\sum_{\substack{A\in\oe(\bl_{=1})\\B\in\oe_\times(\bl_{>1})\\\#A+\#B\geq 2}}(-1)^{\#B}\mathfrak{D}(\bl_{A,B})YX^{\#A+\#B-1}.
\end{align*}
Given an admissible index $\bk$, choose positive integers $a_1,\dots,a_s,b_1,\dots,b_s$ such that
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1)
\]
and set $\mathcal{D}(\bk):=\mathfrak{D}(a_1,b_1,\dots,a_s,b_s)$. This gives the Drop1 operator introduced by
Hirose--Maesaka--Seki--Watanabe~\cite{hmsw}. A non-recursive formula for this operator was recently given by van Ittersum~\cite[Corollary~1.6]{vi}. For an admissible index $\bk$ of weight $k$ and depth $d$,
$\mathcal{D}(\bk)$ is a $\ZZ$-linear combination of indices of maximal height, weight $k$, and depth at most $\min\{d,k-d\}$ (see~\cite[Corollary~2.5]{vi}). Next, for a positive integer $N$ and an admissible index $\bk=(k_1,\dots,k_r)$, put
\begin{align*}
\zeta_{\calQ,N}^{\diamondsuit}(\bk)(q):=\sum_{\substack{0\prec n_1\triangleleft\cdots\triangleleft n_r\preceq N-1\\n_1,\dots,n_r\in\ZZ_{1-N}}}\prod_{i=1}^r\frac{\epsilon^{\lambda}_{k_i}(n_i)q^{n_i(k_i-1)}}{(1-q^{n_i})^{k_i}}.
\end{align*}
This is the quantity denoted by $\zeta_{q,N}^{\diamondsuit,\mathrm{BZ}}$ in Hirose--Maesaka--Watanabe~\cite{hmw}. Collecting these quantities for all positive integers $N$, we write
\[
\zeta_{\calQ}^{\diamondsuit}(\bk):=(\zeta_{\calQ,N}^\diamondsuit(\bk))_N.
\]
Let $I_0$ be the set of all admissible indices. For a nonnegative integer $k$, define
\begin{align*}
\calZ_{\calQ,<k}^{\diamondsuit}:=\mathrm{span}_{\QQ}\{\zeta_{\calQ}^{\diamondsuit}(\bk);\wt(\bk)<k, \bk\in I_0\}.
\end{align*}
Taking the part of maximal weight in the theorem of Hirose--Maesaka--Watanabe gives the following result.
\begin{Thm}[Hirose--Maesaka--Watanabe~\cite{hmw}]
For every admissible index $\bk$ of weight $k$, we have
\[
\zeta_{\calQ}^\diamondsuit(\bk)-\zeta_{\calQ}^{\diamondsuit}(\mathcal{D}(\bk))\in\calZ_{\calQ,<k}^\diamondsuit.
\]
\end{Thm}

The following formula relates the $q$-analogue of $\zeta^\diamondsuit$ to its Eisenstein analogue.
\begin{Thm}
Suppose that $\Im(\tau)>0$ and let $\Omega=m\tau+n\in\ZZ_+(\tau)$. For a positive integer $N$, put $q_N:=\exp\left(\frac{2\pi i}{N-\tau}\right)$. Then, for every admissible index $\bk$, we have
\[
\lim_{N\to\infty}(1-q_N)^{\wt(\bk)}\zeta_{\calQ,mN+n}^{\diamondsuit}(\bk)(q_N)=\zeta_{\calG,m\tau+n}^\diamondsuit(\bk)(\tau).
\]
\end{Thm}

\begin{proof}
The assertion is clear for the empty index, so let $\bk$ be a nonempty admissible index. Put $M=mN+n$. Writing $\bk=(k_1,\dots,k_r)$, we have by definition
\begin{align*}
(1-q_N)^{\wt(\bk)}\zeta_{\calQ,M}^{\diamondsuit}(\bk)(q_N)=\sum_{\substack{0\prec n_1\triangleleft\cdots\triangleleft n_r\preceq M-1\\n_1,\dots,n_r\in\ZZ_{1-M}}}\prod_{i=1}^r\frac{\epsilon^{\lambda}_{k_i}(n_i)(1-q_N)^{k_i}q_N^{n_i(k_i-1)}}{(1-q_N^{n_i})^{k_i}}.
\end{align*}
In $\ZZ_{1-M}$, we have $j-1\prec j-M\prec j$ for $0<j<M$, so each $n_i$ belongs to exactly one pair $\{j-M,j\}$.

Choose a term in the sum above for which the product is different from $0$. Fix $j$ such that $n_i\in\{j-M,j\}$ for some $i$. Since the points $j-M,j$ are adjacent and $n_1\triangleleft\cdots\triangleleft n_r$, the corresponding values of $i$ are consecutive. Write
\[
\{i\in [r];n_i\in\{j-M,j\}\}=\{h,h+1,\dots,h+a\},\quad b:=k_{h+a}.
\]
By the definition of $\triangleleft$, equality is allowed at $j-M$ and excluded at $j$. Thus
\begin{align*}
n_i&=j-M,\qquad h\leq i<h+a\\
n_{h+a}&\in\{j-M,j\}.
\end{align*}
Since $\epsilon_k^\lambda(j-M)=-\delta_{k,1}$, a necessary condition for the product to be different from $0$ is
\[
(k_h,\dots,k_{h+a})=(\{1\}^a,b).
\]
Hence
\begin{align*}
&\sum_{\substack{n_h\triangleleft\cdots\triangleleft n_{h+a}\\n_h,\dots,n_{h+a}\in\{j-M,j\}}}\prod_{i=h}^{h+a}\frac{\epsilon_{k_i}^{\lambda}(n_i)(1-q_N)^{k_i}q_N^{n_i(k_i-1)}}{(1-q_N^{n_i})^{k_i}}\\
&=\left(-\frac{1-q_N}{1-q_N^{j-M}}\right)^a\left(\frac{(1-q_N)^bq_N^{j(b-1)}}{(1-q_N^j)^b}-\delta_{b,1}\frac{1-q_N}{1-q_N^{j-M}}\right).
\end{align*}
List these values of $j$ in increasing order as $j_1,\dots,j_s$. For each $j_l$, denote the corresponding $a,b$ by $a_l,b_l$. Thus $(n_1,\dots,n_r)$ uniquely determines a decomposition $\bk=(\{1\}^{a_1},b_1,\dots,\{1\}^{a_s},b_s)$. Conversely, fix such a decomposition and $0<j_1<\cdots<j_s<M$. Since $j_l\prec j_{l+1}-M$, the last $n_i$ in each group can be chosen independently of the other groups. Evaluating the right-hand side of the preceding identity at each $j_l$, multiplying the resulting expressions, and summing over all decompositions and all choices of $j_1,\dots,j_s$, we obtain
\begin{align*}
&(1-q_N)^{\wt(\bk)}\zeta_{\calQ,M}^{\diamondsuit}(\bk)(q_N)\\
&=\sum_{\substack{1\leq s\\(\{1\}^{a_1},b_1,\dots,\{1\}^{a_s},b_s)=\bk\\0\leq a_1,\dots,a_s\\1\leq b_1,\dots,b_s}}\sum_{0<j_1<\cdots<j_s<M}\prod_{l=1}^s\left(-\frac{1-q_N}{1-q_N^{j_l-M}}\right)^{a_l}\left(\frac{(1-q_N)^{b_l}q_N^{j_l(b_l-1)}}{(1-q_N^{j_l})^{b_l}}-\delta_{b_l,1}\frac{1-q_N}{1-q_N^{j_l-M}}\right).
\end{align*}
Similarly, in the definition of $\zeta_{\calG,\Omega}^\diamondsuit$, for each $0\prec\omega\prec\Omega$ we group together the components corresponding to the adjacent points $\omega-\Omega,\omega$. This gives
\begin{align*}
\zeta_{\calG,\Omega}^\diamondsuit(\bk)(\tau)&=\sum_{\substack{1\leq s\\(\{1\}^{a_1},b_1,\dots,\{1\}^{a_s},b_s)=\bk\\0\leq a_1,\dots,a_s\\1\leq b_1,\dots,b_s}}\sum_{\substack{0\prec \omega_1\prec\dots\prec\omega_s\prec\Omega\\\omega_1,\dots,\omega_s\in\ZZ(\tau)}}\prod_{l=1}^s\left(\frac 1{\Omega-\omega_l}\right)^{a_l}\left(\frac 1{\omega_l^{b_l}}+\frac{\delta_{b_l,1}}{\Omega-\omega_l}\right).
\end{align*}
Since
\[
\frac 1{\omega}+\frac 1{\Omega-\omega}=\frac{\Omega}{\omega(\Omega-\omega)},
\]
the series on the right converges absolutely. For $0<j<M$, use the unique representation
\[
j=cN+d,\qquad-\frac N2<d\leq \frac N2
\]
and set $\omega=c\tau+d$. For the rest of the proof assume that $N>2|n|$. This correspondence is then an order-preserving bijection between $\{j\in\ZZ;0<j<M\}$ and
\[
\left\{\omega=c\tau+d\in\ZZ(\tau);0\prec\omega\prec\Omega,-\frac N2<d\leq \frac N2\right\}.
\]
Under this correspondence we have
\[
q_N^j=\exp\left(\frac{2\pi i\omega}{N-\tau}\right),\quad q_N^{j-M}=\exp\left(\frac{2\pi i(\omega-\Omega)}{N-\tau}\right).
\]
Thus, for a nonnegative integer $a$, a positive integer $b$, and fixed $\omega$, we have
\[
\lim_{N\to\infty}\left(-\frac{1-q_N}{1-q_N^{j-M}}\right)^a\left(\frac{(1-q_N)^bq_N^{j(b-1)}}{(1-q_N^j)^b}-\delta_{b,1}\frac{1-q_N}{1-q_N^{j-M}}\right)=\left(\frac 1{\Omega-\omega}\right)^a\left(\frac 1{\omega^b}+\frac{\delta_{b,1}}{\Omega-\omega}\right).
\]
On the other hand, since $0\leq c\leq m$ and $\omega\neq 0,\Omega$, we have, uniformly for $0<j<M$,
\[
\frac 1{|\omega|}+\frac 1{|\omega-\Omega|}
=O\left(\frac 1{1+|d|}\right).
\]
Moreover, for all sufficiently large $N$ we have
\[
\max\left\{\left|\frac{\omega}{N-\tau}\right|,
\left|\frac{\omega-\Omega}{N-\tau}\right|\right\}
\leq\frac 34.
\]
For $0<|z|\leq \frac 34$ we have
\[
\frac{z}{1-e^{2\pi iz}}=O(1).
\]
Combining these bounds, we obtain
\[
\frac 1{|1-q_N^j|}+\frac 1{|1-q_N^{j-M}|}
=O\left(\frac N{1+|d|}\right).
\]
Now
\[
1-q_N=O(N^{-1}),\quad
1-q_N^M=1-\exp\left(\frac{2\pi i\Omega}{N-\tau}\right)
=O(N^{-1})
\]
and $q_N^j,q_N^{j-M}=O(1)$, so
\begin{align*}
\frac{1-q_N}{1-q_N^j}-\frac{1-q_N}{1-q_N^{j-M}}
&=\frac{(1-q_N)q_N^{j-M}(q_N^M-1)}
{(1-q_N^j)(1-q_N^{j-M})}
=O\left(\frac 1{(1+|d|)^2}\right).
\end{align*}
Thus, even in the case $b=1$, we have, uniformly for $0<j<M$,
\begin{align*}
&\left(-\frac{1-q_N}{1-q_N^{j-M}}\right)^a
\left(\frac{(1-q_N)^bq_N^{j(b-1)}}{(1-q_N^j)^b}
-\delta_{b,1}\frac{1-q_N}{1-q_N^{j-M}}\right)
=O\left(\frac 1{(1+|d|)^{a+2}}\right).
\end{align*}
Since $0\leq c\leq m$ and the bound is summable, we may apply the dominated convergence theorem to interchange the limit and the sum. This proves the assertion.
\end{proof}

Combining these results proves the following corollary, conjectured by Hirose~\cite{hi3}.
\begin{Cor}\label{cor:drop1}
For every admissible index $\bk$, we have
\begin{align*}
\zeta_{\calG}^\diamondsuit(\mathcal{D}(\bk))=\zeta_{\calG}^{\diamondsuit}(\bk).
\end{align*}
\end{Cor}

For an admissible index $\bk$, we write simply
\[
\chi_\calG(\bk|x):=\chi^{\sh}_\calG(\bk|x),\quad \chi_\calG(\bk):=\chi^{\sh}_\calG(\bk).
\]
For $f\in\{\xi,\lambda,\chi\}$ and a nonnegative integer $k$, set
\begin{align*}
\calZ_{k}^{\diamondsuit}&:=\mathrm{span}_\QQ\{\zeta^\diamondsuit(\bk);\bk\in I_0(k)\},\\
\calZ_{\calG,k}^{\diamondsuit}&:=\mathrm{span}_\QQ\{\zeta_\calG^\diamondsuit(\bk);\bk\in I_0(k)\}\\
\calZ_{k}^{f,x}&:=\mathrm{span}_\QQ\{f(\bk|x);\bk\in I_0(k)\},\\
\calZ_{\calG,k}^{f,x}&:=\mathrm{span}_\QQ\{f_\calG(\bk|x);\bk\in I_0(k)\},\\
\calZ_{\calG,k}^{f}&:=\mathrm{span}_\QQ\{f_\calG(\bk);\bk\in I_0(k)\}.
\end{align*}

We now take the formal direct sums
\begin{align*}
\calZ^{\diamondsuit}&:=\bigoplus_{0\leq k}\calZ_{k}^\diamondsuit,\quad \calZ_{\calG}^{\diamondsuit}:=\bigoplus_{0\leq k}\calZ_{\calG,k}^\diamondsuit,\quad\calZ_{\calGC}^{\diamondsuit}:=\bigoplus_{0\leq k}\calZ_{\calGC,k}^\diamondsuit\\
\calZ^{f,x}&:=\bigoplus_{0\leq k}\calZ_{k}^{f,x},\quad\calZ_{\calG}^{f,x}:=\bigoplus_{0\leq k}\calZ_{\calG,k}^{f,x},\quad \calZ_{\calG}^f:=\bigoplus_{0\leq k}\calZ_{\calG,k}^f,\quad f\in\{\xi,\lambda,\chi\}.
\end{align*}
\begin{Cor}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every admissible index $\bk$, we have
\begin{align*}
\zeta_{\calGC}^\diamondsuit(\mathcal{D}(\bk))&=\zeta_{\calGC}^\diamondsuit(\bk)\\
\chi(\mathcal{D}(\bk)|x)&=\chi(\bk|x).
\end{align*}
\item The specializations defined for admissible indices $\bk$ by
\begin{align*}
\zeta_{\calG}^\diamondsuit(\bk)&\mapsto \zeta^\diamondsuit(\bk),\quad\zeta_{\calG}^\diamondsuit(\bk)\mapsto \chi(\bk|x)
\end{align*}
induce the respective isomorphisms of graded $\QQ$-algebras
\begin{align*}
\calZ_{\calG}^\diamondsuit&\simeq\calZ^\diamondsuit,\quad\calZ_{\calG}^\diamondsuit\simeq\calZ^{\chi,x}.
\end{align*}
\end{enumerate}
\end{Cor}

\begin{proof}
We first prove (i). For the first identity, set $\Omega=N\tau$ in Corollary~\ref{cor:drop1} and let $\tau\to\frac 1{2N}$. For the second, the definitions give
\[
\zeta_{\calG,\tau}^{\diamondsuit}(\bk)(\tau)=\chi(\bk|1-\tau),
\]
so the identity follows from Corollary~\ref{cor:drop1}. We next prove (ii). By Corollary~\ref{cor:drop1} and its specializations, each space is spanned by the values at indices of maximal height. It thus suffices to show that, as $\bk$ ranges over the indices of maximal height, the two families $\zeta^\diamondsuit(\bk),\chi(\bk|x)$ are each linearly independent over $\QQ$. The linear independence of the values $\zeta^\diamondsuit(\bk)$ at indices of maximal height is due to Hirose--Maesaka--Seki--Watanabe~\cite[Theorem~2.4]{hmsw}. Next, for an index $\bk=(k_1,\dots,k_r)$ of maximal height, we can write
\[
\chi(\bk|x)=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\zeta(k_1,\dots,k_i)\zeta(k_r,\dots,k_{i+1}|x),
\]
where
\[
\zeta(\bk|x):=\sum_{0\leq n_1<\cdots<n_r}\frac 1{(n_1+x)^{k_1}\cdots(n_r+x)^{k_r}}.
\]
Thus
\[
\chi(\bk|x)-(-1)^{\wt(\bk)}\zeta(\overleftarrow{\bk}|x)
\]
is a $\CC$-linear combination of functions $\zeta(\bl|x)$ of weight less than $\wt(\bk)$. By Bouillot's theorem~\cite[Theorem~1.1]{bo2}, the functions $\chi(\bk|x)$ for $\bk$ of maximal height are therefore linearly independent.
\end{proof}

Put $D:=2\pi i\frac{d}{d\tau}$. We conjecture the following analogue of Corollary~\ref{cor:drop1}.
\begin{Conj}
For every admissible index $\bk$, we have
\begin{align*}
\chi_\calG(\mathcal{D}(\bk))-\chi_\calG(\bk)\in D\zeta_\calG(4)\calZ_{\calG}^{\xi}+D\zeta_\calG(6)\calZ_{\calG}^{\xi}.
\end{align*}
\end{Conj}

\subsection{Algebraic structure}\label{subsec:1var_alg}
For a nonnegative integer $k$, set
\begin{align*}
\calZ_{\rot,\calG,k}&:=\mathrm{span}_\QQ\{\xi_{\rot,\calG}(\bk);\bk\in I_0(k)\},\\
\calZ_{\alt,\calG,k}^{\lambda,x}&:=\mathrm{span}_\QQ\{\lambda_{\alt,\calG}(\bk|x);\bk\in I(k)\},\\
\calZ_{\alt,k}^{\lambda,x}&:=\mathrm{span}_\QQ\{\lambda_{\alt}(\bk|x);\bk\in I(k)\}\\
\calZ_{\alt,\calG,k}^\lambda&:=\mathrm{span}_\QQ\{\lambda_{\alt,\calG}(\bk);\bk\in I(k)\},\\
\calZ_{\alt,k}^\lambda&:=\mathrm{span}_\QQ\{\lambda_{\alt}(\bk);\bk\in I(k)\},\\
\calZ_{\rod,\calG,k}&:=\mathrm{span}_\QQ\{\xi_{\rod,\calG}(\bk);\bk\in I_0(k)\}\\
\calZ_{\calGA,k}^{\diamondsuit}&:=\mathrm{span}_\QQ\{\zeta_\calGA^\diamondsuit(\bk);\bk\in I_0(k)\}
\end{align*}
and take the formal direct sums
\begin{align*}
\calZ_{\rot,\calG}^{\xi}&:=\bigoplus_{0\leq k}\calZ_{\rot,\calG,k},\quad\calZ_{\alt,\calG}^{\lambda,x}:=\bigoplus_{0\leq k}\calZ_{\alt,\calG,k}^{\lambda,x}\\
\calZ_{\alt}^{\lambda,x}&:=\bigoplus_{0\leq k}\calZ_{\alt,k}^{\lambda,x},\quad\calZ_{\calGA}^{\diamondsuit}:=\bigoplus_{0\leq k}\calZ_{\calGA,k}^\diamondsuit.
\end{align*}
In terms of Ramanujan's delta function, set $D_\calG:=(2\pi)^{12}\Delta$.
\begin{Prop}
We have
\begin{align*}
\frac 1{80}D_\calG&=136185\xi_\calG(12|x)-45360\frac{d}{dx}\xi_\calG(11|x)\\
&\qquad-691(84\xi_\calG(4|x)\xi_\calG(8|x)+95\xi_\calG(6|x)^2+28\xi_\calG(3,9|x)+150\xi_\calG(5,7|x)+168\xi_\calG(7,5|x))\in\calZ_{\calG,12}^{\xi,x}.
\end{align*}
\end{Prop}

\begin{proof} Set
\[
 P^*(a,b):=\frac{28}{a^3b^9}+\frac{84}{a^4b^8}+\frac{150}{a^5b^7}
 +\frac{190}{a^6b^6}+\frac{168}{a^7b^5}+\frac{84}{a^8b^4}.
\]
In the notation of Gangl--Kaneko--Zagier~\cite[Section~2]{gkz}, this expression corresponds to $P(X,Y)=1260p(X+Y,X)$, defined in terms of the period polynomial $p(X,Y)=X^2Y^2(X^2-Y^2)^3$. A direct calculation gives
\begin{align*}
 P^*(a,-b)&=P^*(a,a+b)+P^*(b,a+b)-P^*(a+b,b),\\
 P^*(a,-b)-P^*(b,-a)&=P^*(b,a)-P^*(a,b).
\end{align*}
For $\omega,\nu\in\ZZ(\tau)$ with $0\preceq\omega$ and $0\prec\nu$, put $a=\omega+x$ and $b=\nu$.
Using the definitions, expand the expression in parentheses on the right-hand side of the identity to be proved. Each term corresponds to a pair of lattice points. Consider the terms involving $x$.
If only one of the two points involves $x$, the terms corresponding to $a,b$ sum to $-P^*(a,-b)$ when $\omega\prec\nu$ and to $-P^*(b,-a)$ when $\nu\preceq\omega$.
Now suppose that both points involve $x$. If they are distinct, write them in increasing order as $a,a+b$. The corresponding terms then sum to $P^*(a,a+b)$. If both points are equal to $a$, the corresponding terms sum to
\[
 \frac{84+95+28+150+168}{a^{12}}=\frac{525}{a^{12}}.
\]
Thus, subtracting the terms independent of $x$, we obtain
\begin{align*}
&84\xi_\calG(4|x)\xi_\calG(8|x)+95\xi_\calG(6|x)^2+28\xi_\calG(3,9|x)+150\xi_\calG(5,7|x)+168\xi_\calG(7,5|x)\\
&\qquad-84\zeta_\calG(4)\zeta_\calG(8)-95\zeta_\calG(6)^2-28\zeta_\calG(3,9)-150\zeta_\calG(5,7)-168\zeta_\calG(7,5)\\
&=525\sum_{0\preceq\omega}\frac1{a^{12}}+\sum_{\substack{0\preceq\omega\\0\prec\nu}}P^*(a,a+b)-\sum_{0\preceq\omega\prec\nu}P^*(a,-b)-\sum_{0\prec\nu\preceq\omega}P^*(b,-a)\\
&=525\sum_{0\preceq\omega}\frac1{a^{12}}+\sum_{\substack{0\preceq\omega\\0\prec\nu}}\left(P^*(a,a+b)-P^*(a,-b)\right)+\sum_{0\prec\nu\preceq\omega}\left(P^*(b,a)-P^*(a,b)\right)\\
&=525\sum_{0\preceq\omega}\frac1{a^{12}}+\sum_{\substack{0\preceq\omega\\0\prec\nu}}\left(P^*(a,a+b)-P^*(a,-b)+P^*(b,a+b)-P^*(a+b,b)\right)\\
&=525\sum_{0\preceq\omega}\frac1{(\omega+x)^{12}}.
\end{align*}
In the second equality we used the second identity for $P^*$. In the third we replaced $\omega$ by $\omega+\nu$ in the sum over $0\prec\nu\preceq\omega$, and in the last we used the first identity for $P^*$. All these sums converge absolutely.
On the other hand, the definitions give
\[
 \sum_{0\preceq\omega}\frac1{(\omega+x)^{12}}
 =\zeta_\calG(12)-\xi_\calG(12|x)
 =-\frac1{11}\frac{d}{dx}\xi_\calG(11|x).
\]
Since $136185+691\cdot525=11\cdot45360$, the right-hand side of the identity to be proved is independent of $x$ and, by~\cite[Eq.~(9) and Section~7]{gkz}, equals
\[
 \frac{523952}{3}\zeta_\calG(12)-77392\zeta_\calG(4)\zeta_\calG(8)
 -\frac{262580}{3}\zeta_\calG(6)^2.
\]
This is a modular form of weight $12$. Using the expansions for $k=4,6,8,12$ given by
$\zeta_\calG(k)=\zeta(k)+\frac{(2\pi i)^k}{(k-1)!}q+O(q^2)$, we find that the constant term is $0$ and the coefficient of $q$ is $\frac{(2\pi)^{12}}{80}$. Since the space of cusp forms of weight $12$ is one-dimensional, the desired identity follows. Membership in $\calZ_{\calG,12}^{\xi,x}$ follows from Proposition~\ref{prop:1var_harmonic}~(i) and Theorem~\ref{thm:1var_derivation}~(i).
\end{proof}

By the harmonic relation, the spaces $\calZ^{\xi,x}, \calZ^{\xi,x}_\calG$ are graded $\QQ$-algebras. The case $n=2$ of the Kawashima-type relation shows that the spaces $\calZ^\diamondsuit,\calZ_{\calG}^\diamondsuit$ are also graded $\QQ$-algebras. We conjecture the following relation between these algebras.

\begin{Conj}\label{conj:xi_isom}
The specialization
\[
\xi_\calG(\bk|x)\mapsto \xi(\bk|x)
\]
induces an isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calG}^{\xi,x}/D_\calG\calZ_{\calG}^{\xi,x}\simeq \calZ^{\xi,x}.
\]
\end{Conj}
By duality, we expect a similar correspondence between $\calZ^{\lambda,x}$ and $\calZ^{\lambda,x}_\calG$. For $\lambda_{\alt,\calG}$ we make the following conjecture.
\begin{Conj}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every nonnegative integer $k$, we have
\begin{align*}
D_\calG\calZ_{\alt,\calG,k}^{\lambda,x}\subset \calZ_{\alt,\calG,k+12}^{\lambda,x}.
\end{align*}
\item The specialization
\[
\lambda_{\alt,\calG}(\bk|x)\mapsto \lambda_{\alt}(\bk|x)
\]
induces an isomorphism of graded $\QQ$-vector spaces
\[
\calZ_{\alt,\calG}^{\lambda,x}/D_\calG\calZ_{\alt,\calG}^{\lambda,x}\simeq \calZ_{\alt}^{\lambda,x}.
\]
\end{enumerate}
\end{Conj}

Next, for an index $\bk$, write
\[
2^{\dep}(\bk):=2^{\dep(\bk)}\bk,\quad(-1)^{\wt-\dep}(\bk):=(-1)^{\wt(\bk)-\dep(\bk)}\bk
\]
and define
\[
\rho:=2^{\dep}\circ S\circ (-1)^{\wt-\dep}\circ\mu^{-1}\circ S^{-1}.
\]
We introduced this map in our earlier work~\cite[Section~8.5]{ma3}. Put $\rho^\dagger:=\rho\circ\iota$. As in the reformulation in~\cite[Section~8.5]{ma3}, Conjecture~\ref{conj:lambda_two-one} is equivalent to the assertion that, for every admissible index $\bk$, we have
\begin{align*}
\xi_\calG(\bk)\overset{\text{?}}=\xi_{\rot,\calG}(\rho^\dagger(\bk)).
\end{align*}
\begin{Conj}
The following assertions hold.
\begin{enumerate}[(i)]
\item Put $\tau_N:=\frac 1{2(N-\tau)}$. Then, for every admissible index $\bk$, we have
\begin{align*}
\lim_{N\to \infty}\tau_N^{\wt(\bk)}\xi_\calG(\bk)(\tau_N)&=\xi_{\rot,\calG}(\bk)\\
\lim_{N\to \infty}\tau_N^{\wt(\bk)}\xi_{\rot,\calG}(\bk)(\tau_N)&=2^{-\wt(\bk)}\xi_{\calG}(\bk).
\end{align*}
In particular, the resulting assignment
\[
\xi_\calG(\bk)\mapsto \xi_{\rot,\calG}(\bk)
\]
induces an isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calG}^{\xi}\simeq \calZ_{\rot,\calG}^{\xi}.
\]
\item The map $\rho^\dagger$ preserves the relations among the values of $\xi_\calG$. More precisely, for $w\in Y\mathfrak{H}X$, we have $\xi_\calG(w)=0$ if and only if $\xi_\calG(\rho^\dagger(w))=0$.
\end{enumerate}
\end{Conj}

Part~(i) is an analogue of a formula proved by Bachmann--Kanno~\cite[Corollary~3.4]{bka} for multiple Eisenstein series. The following conjecture describes all the relations among the values $\xi_\calG(\bk|x)$.
\begin{Conj}\label{conj:xi_all_relations}
Let $\calI_0$ be the $\QQ$-algebra of formal $\QQ$-linear combinations of admissible indices equipped with the harmonic product, and let
\begin{align*}
\calT_0:=\mathrm{Sym}_\QQ(\calI_0)
\end{align*}
be the symmetric algebra of its underlying vector space. For admissible indices $\bk_1,\dots,\bk_r$, set
\begin{align*}
\partial_1(\bk_1\otimes\cdots\otimes \bk_r)=\sum_{i=1}^r\bk_1\otimes\cdots\otimes \partial_1(\bk_i)\otimes\cdots\otimes\bk_r.
\end{align*}
The derivation $\partial_1$ so defined makes $\calT_0$ a differential algebra. Here the action of $\partial_1$ on indices is defined via the identification of indices with words.
\begin{enumerate}[(i)]
\item In $\calT_0$, consider the elements given, for admissible indices $\bk,\bl$, by
\[
\bk\otimes \bl-\bk*\bl
\]
and the elements $(((\bk\star\bl)^{\vee})_{\up})^\star$ for nonempty indices $\bk$ and nonempty indices $\bl$ of maximal height. Let $\frakR_\xi$ denote the differential ideal generated by these elements. Then
\[
\ker\xi_\calG(\cdot|x)=\frakR_{\xi}\cap \calI_0,
\]
where we take $\xi_\calG(\cdot|x)$ as a map with domain $\calI_0$.
\item Taking $\xi_\calG(\cdot)$ as a map with domain $\calI_0$, we have
\[
\ker\xi_\calG(\cdot)=(\frakR_{\xi}\cap \calI_0)+\rho^\dagger(\frakR_{\xi}\cap \calI_0).
\]
\end{enumerate}
\end{Conj}
By duality, we can also reformulate this conjecture to describe all the relations among the values $\lambda_\calG(\bk|x)$. Combining it with Conjecture~\ref{conj:xi_isom} gives a conjectural description of all the relations among the values $\xi(\bk|x)$.

As a consequence of Conjecture~\ref{conj:alt_two-one}, we obtain the following Eisenstein analogue of Murakami's theorem~\cite{murak}.

\begin{Cor}
Assume Conjecture~\ref{conj:alt_two-one}. For every nonempty index $\bk$ of maximal height, we have
\begin{align*}
(-1)^{\wt(\bk)}\xi_{\rod,\calG}^{\sharp}(\bk)
&=\begin{cases}
\xi_\calG(\block((2)\bsh\bk)),&\wt(\bk)\equiv\dep(\bk)\pmod 2\\
2\xi_{\rod,\calG}(2)\xi_\calG(\block(\bk)),&\wt(\bk)\not\equiv\dep(\bk)\pmod 2
\end{cases}.
\end{align*}
In particular,
\begin{align*}
\xi_{\rod,\calG}(\bk)\in\calZ_{\calG,\wt(\bk)}^\xi+\xi_{\rod,\calG}(2)\calZ_{\calG,\wt(\bk)-2}^\xi.
\end{align*}
\end{Cor}

\begin{proof}
First suppose that $\wt(\bk)$ and $\dep(\bk)$ have opposite parity. Since $\bk$ has maximal height, there exist positive integers $a_1,\dots,a_s,b_1,\dots,b_s\in\{1,2\}$ such that
\[
\bk=YXY^{a_1-1}XY^{b_1-1}X\cdots Y^{a_s-1}XY^{b_s-1}X.
\]
Thus, by the definition of $\block$,
\begin{align*}
\block(\bk)&=(-1)^{a_1+\cdots+a_s}Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s}\\
\block(\overleftarrow{\bk})&=(-1)^{b_1+\cdots+b_s}Y^{b_s}X^{a_s}\cdots Y^{b_1}X^{a_1}
=(-1)^{\wt(\bk)}\block(\bk)^\dagger.
\end{align*}
In particular, the index occurring in $\block(\overleftarrow{\bk})$ is admissible and has no two consecutive components equal to $1$. Conjecture~\ref{conj:alt_two-one} and duality therefore give
\begin{align*}
\frac{\sin^2_\calG\frac{\pi}2}{\pi^2}\xi_{\rod,\calG}^\sharp(\bk)
&=\lambda_{\alt,\calG}(\block(\overleftarrow{\bk}))
=\lambda_\calG(\block(\overleftarrow{\bk}))=(-1)^{\wt(\bk)}\lambda_\calG(\block(\bk)^\dagger)
=(-1)^{\wt(\bk)}\xi_\calG(\block(\bk)).
\end{align*}
In particular, taking $\bk=(2)$ gives
\[
2\xi_{\rod,\calG}(2)=\frac{\pi^2}{\sin^2_\calG\frac{\pi}2},
\]
which yields the desired identity.

Now suppose that $\wt(\bk)$ and $\dep(\bk)$ have the same parity. As in the case of $\xi_{\rot,\calG}^\sharp$, for admissible indices $\bk,\bl$ we have
\[
\xi_{\rod,\calG}^\sharp(\bk)\xi_{\rod,\calG}^\sharp(\bl)
=\xi_{\rod,\calG}^\sharp(\bk\bsh\bl).
\]
Every index occurring in $(2)\bsh\bk$ has maximal height, and its weight and depth have opposite parity. Applying the identity already proved, we obtain
\begin{align*}
2\xi_{\rod,\calG}(2)\xi_{\rod,\calG}^\sharp(\bk)
&=\xi_{\rod,\calG}^\sharp((2)\bsh\bk)=2(-1)^{\wt(\bk)}\xi_{\rod,\calG}(2)\xi_\calG(\block((2)\bsh\bk)).
\end{align*}
The desired identity follows.
\end{proof}

Let $f\in\{\xi,\lambda\}$. For nonnegative integers $k,d$, let $\bk$ range over the admissible indices of weight $k$ and depth at most $d$.
Denote the $\QQ$-vector space spanned by the values $f_{\mathcal G}(\bk)$
by $\calF_d\calZ_{\mathcal G,k}^f$. Set
\[
\gr_d\calZ_{\calG,k}^f\coloneqq
\calF_d\calZ_{\calG,k}^f/\calF_{d-1}\calZ_{\calG,k}^f,
\quad
\calF_{-1}\calZ_{\calG,k}^f\coloneqq 0.
\]
We define $\gr_d\calZ_{\calGC,k}^\diamondsuit, \gr_d\calZ_{\calGA,k}^\diamondsuit$ similarly. For nonnegative integers $k,d$, let $\calZ_{\rod,\calG,k}^{\max}$ denote the $\QQ$-vector space spanned by the values $\xi_{\rod,\calG}(\bk)$ at indices of maximal height and weight $k$. Let $\calF_d\calZ_{\rod,\calG,k}^{\max}$ denote the $\QQ$-vector space spanned by the values $\xi_{\rod,\calG}(\bk)$ at indices $\bk$ of maximal height, weight $k$, and depth at most $d$, and set
\[
\gr_d\calZ_{\rod,\calG,k}^{\max}:=\calF_d\calZ_{\rod,\calG,k}^{\max}/\calF_{d-1}\calZ_{\rod,\calG,k}^{\max},\qquad \calF_{-1}\calZ_{\rod,\calG,k}^{\max}:=0.
\]
Also put
\[
\EE(u)\coloneqq\frac{u^2}{1-u^2},\quad\OO(u)\coloneqq\frac{u^3}{1-u^2},\quad\SS(u)\coloneqq\frac{u^{12}}{(1-u^4)(1-u^6)},\quad\SS_2(u)\coloneqq\frac{u^8}{(1-u^2)(1-u^4)}
\]
and
\begin{align*}
\MM_2(u):=\frac 1{(1-u^2)(1-u^4)},\quad \MM_2(u,v)\coloneqq 1+\EE(u)v+u^4\MM_2(u)v^2.
\end{align*}
The generating functions $\EE(u),\OO(u),\SS(u)$ occur in the Broadhurst--Kreimer conjecture~\cite{bk} on the dimensions of the depth-graded spaces of multiple zeta values (see Ihara--Kaneko--Zagier~\cite[Appendix]{ikz} and Brown~\cite[Eqs.~(1.2) and (1.3)]{bro}). In particular, $\SS(u)$ is the generating function for the dimensions of the spaces of cusp forms of level~$1$, and $\MM_2(u),\SS_2(u)$ are the generating functions for the dimensions of the spaces of modular forms and cusp forms of level~$2$, respectively (see Choie--Park--Zagier~\cite[Section~6]{cpz}).

\begin{Conj}
The following assertions hold.
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v$, we have
\begin{align*}
&\sum_{0\leq k,d}
(\dim_\QQ\gr_d\calZ_{\mathcal G,k}^\xi)u^kv^d\\*
&=\frac{\MM_2(u,v)-\OO(u)v(1-v)}{1-2\OO(u)v+\SS_2(u)v^2+\SS(u)v^2(1-v^2)}\\
&\sum_{0\leq k,d}
(\dim_\QQ\gr_d\calZ_{\mathcal G,k}^\lambda)u^kv^d\\*
&=
\frac{\MM_2(u,v)-\OO(u)v(1-v)
-\SS(u)v^2(1-v)(u^{-1}+u-1+(1+u^2)v+uv^2)}
{1-2\OO(u)v+\SS_2(u)v^2+\SS(u)v^2(1-v^2)}.
\end{align*}
In particular,
\begin{align*}
\sum_{0\leq k}(\dim_\QQ\calZ_{\calG,k}^{\xi})u^k=\sum_{0\leq k}(\dim_\QQ\calZ_{\calG,k}^{\lambda})u^k=\frac{\MM_2(u)}{1-2\OO(u)+\SS_2(u)}.
\end{align*}
\item In the ring of formal power series in $u,v$, we have
\begin{align*}
\sum_{0\leq k,d}
(\dim_\QQ\gr_d\calZ_{\calGC,k}^\diamondsuit)u^kv^d&=\frac{1+(\EE(u)-\OO(u))v+(1-u-u^{-1})\SS(u)v^2(1-v)}{1-2\OO(u)v+\SS_2(u)v^2+\SS(u)v^2(1-v^2)}\\
\sum_{0\leq k,d}
(\dim_\QQ\gr_d\calZ_{\calGA,k}^\diamondsuit)u^kv^d&=\frac{1-\OO(u)v(1-u^2v)+\SS(u)v^2(1-v)}{1-2\OO(u)v+\SS_2(u)v^2+\SS(u)v^2(1-v^2)}.
\end{align*}
In particular,
\begin{align*}
\sum_{0\leq k}(\dim_\QQ\calZ_{\calGC,k}^{\diamondsuit})u^k&=\frac 1{1-u^2}\sum_{0\leq k}(\dim_\QQ\calZ_{\calGA,k}^{\diamondsuit})u^k=\frac{1+\EE(u)-\OO(u)}{1-2\OO(u)+\SS_2(u)}.
\end{align*}
\item In the ring of formal power series in $u,v$, we have
\begin{align*}
\sum_{0\leq k,d}(\dim_\QQ\gr_d\calZ_{\rod,\calG,k}^{\max})u^kv^d&=\frac{\MM_2(u,v)-\OO(u)v+u^6\MM_2(u)v^3}{1-2\OO(u)v+\SS_2(u)v^2}.
\end{align*}
In particular,
\begin{align*}
\sum_{0\leq k}(\dim_\QQ\calZ_{\rod,\calG,k}^{\max})u^k&=\frac{(1+u^6)\MM_2(u)-\OO(u)}{1-2\OO(u)+\SS_2(u)}.
\end{align*}
\item In the ring of formal power series in $u$, we have
\begin{align*}
\sum_{0\leq k}(\dim_\QQ\calZ_{\alt,\calG,k}^\lambda)u^k=\frac{\MM_2(u)}{1-u-2\OO(u)+u^4\MM_2(u)}=\frac 1{1-u-u^2-u^3+u^5+u^6+u^7}.
\end{align*}
\end{enumerate}
\end{Conj}

The first two identities in part~(i) of this conjecture are consistent with the numerical data in Tables~\ref{tab:xi-eisenstein-half-bk-to30} and~\ref{tab:lambda-eisenstein-half-bk-to30}, respectively.
The first two identities in part~(ii) are consistent with the numerical data in Tables~\ref{tab:gcd-computed-dimensions} and~\ref{tab:gad-computed-dimensions}, respectively.
Part~(iv) is also consistent with the sum of the dimensions at each weight in Table~\ref{tab:lambda-alt-eisenstein-half-bk-to30}.

\section{One-variable cyclotomic analogues}\label{sec:1var_cycl}

In this section we study the one-variable cyclotomic analogues $\xi_\calGC(\bk|x),\lambda_\calGC(\bk|x),\chi_\calGC(\bk|x)$, obtained as limits of the two-variable cyclotomic analogue $\xi_\calGC(\bk|x,y)$, and their values at $x=\frac 12$.

\subsection{Definitions}\label{subsec:1var_cycl_def}

For $\Omega\in\ZZ_+(\tau)$ and an index $\bk=(k_1,\dots,k_r)$, set
\begin{align*}
\xi_{\calG,\Omega}^+(\bk|x)&:=\zeta_{\calG,\Omega}(S_x((z_{k_1}+(-1)^{k_1-1}z_{k_1,x})\cdots (z_{k_r}+(-1)^{k_r-1}z_{k_r,x})))\\
\lambda_{\calG,\Omega}^+(\bk|x)&:=\zeta_{\calG,\Omega}((z_{k_1}-\delta_{k_1,1}z_{1,1-x})\cdots (z_{k_r}-\delta_{k_r,1}z_{1,1-x}))\\
\chi_{\calG,\Omega}^+(\bk|x)&:=\zeta_{\calG,\Omega}(S_x((z_{k_1}-\delta_{k_1,1}z_{1,x})\cdots (z_{k_r}-\delta_{k_r,1}z_{1,x})))
\end{align*}
and, for each positive integer $N$, define
\begin{align*}
f_{\calGC,N}(\bk|x)&:=\lim_{\tau\to \frac 1N}f_{\calG,N\tau-1}^+(\bk|x),\qquad f\in\{\xi,\lambda,\chi\}.
\end{align*}
We then put
\[
f_{\calGC}(\bk|x):=(f_{\calGC,N}(\bk|x))_N,\qquad f\in\{\xi,\lambda,\chi\}.
\]

\begin{Lem}\label{lem:1var_cycl_limit}
Let $a,b,x$ be complex numbers and $N$ a positive integer. Set
\begin{align*}
\calX^{(y)}:=(0,x,a-y,b+y).
\end{align*}
For every index $\bk$, we have
\[
\lim_{y\to\pm i\infty}\zeta_{0,0'}\left(\bk\bigg|\calX^{(y)}\left(\frac 1N\right)\right)=\xi_{\calGC,N}(\bk|x).
\]
The convergence is locally uniform in $x$ away from the poles and uniform in the real part of $y$.
\end{Lem}

\begin{proof}
Put $L:=\lfloor |y|^{1/2}\rfloor$ and, as in Lemma~\ref{lem:xi_bound}, set
\[
\omega:=-L-1+b+y,\quad \Omega:=L-1+b+y,\quad h_L:=2\zeta_L(1).
\]
Throughout the proof, we take $\tau=\frac 1N$ and let $C$ denote a positive constant depending on the index. Its value may vary from one formula to the next.
For $0\leq m\leq N$ we have, uniformly for $-L\leq n\leq L$,
\[
\frac 1{|n+a-y+m\tau|}+\frac 1{|n+b+y+m\tau|}=O(L^{-2})
\]
and $d(\calX^{(y)})=O(L^2)$. Thus, as in the proof of Lemma~\ref{lem:xi_bound}~(i), for $0<m<N$ we obtain
\begin{align*}
\zeta_{\omega,\Omega^+}(\bl|\calX^{(y)};m\tau)
&=\sum_{\substack{0\leq i,j\\(\{1\}^i,\bh,\{1\}^j)=\bl}}
\frac{(-h_L)^ih_L^j}{i!j!}\widehat{\xi}(\bh|x;m\tau)
+O\left(\frac{\ln^C L}{L}\right).
\end{align*}
Similarly, we have
\begin{align*}
\zeta_{0,\Omega^+}(\bl|\calX^{(y)})
&=\sum_{\substack{0\leq j\\(\bh,\{1\}^j)=\bl}}
\frac{h_L^j}{j!}\xi(\bh|x)
+O\left(\frac{\ln^C L}{L}\right)\\
\zeta_{\omega,-1}(\bl|\calX^{(y)};1)
&=\sum_{\substack{0\leq i\\(\{1\}^i,\bh)=\bl}}
\frac{(-h_L)^i}{i!}\zeta_{-\infty,0}((\bh|\calX^{(y)})_{1,2})
+O\left(\frac{\ln^C L}{L}\right).
\end{align*}
To obtain the second identity, we apply the argument in the proof of Lemma~\ref{lem:xi_asymp}~(i) to the sum in the negative integer direction.

On the other hand, writing $\calX^{(y)}=(x_1,x_2,x_3,x_4)$, we have for $0\leq m\leq N$
\begin{align*}
\sum_{\substack{n<-L\ \mathrm{or}\ L\leq n}}\sum_{j=1}^4
\frac 1{|n+x_j+m\tau|^2}
&=O\left(L^{-1}+|\Im(y)|^{-1}\right).
\end{align*}
Arguing as in the proof of Lemma~\ref{lem:xi_bound2}, we deduce that,
for every nonempty index $\bh$ and every $0\leq m<N$,
\begin{align*}
\zeta_{\calG,\Omega,\omega^++\tau}(\bh|\calX^{(y)};m\tau)
&=\begin{cases}
O\left(L^{-1}+|\Im(y)|^{-1}\right),
&\wt(\bh)=\dep(\bh)\\
O\left(\dfrac{\ln^C L}{L}\right),
&\mathrm{otherwise}
\end{cases}.
\end{align*}

We now split the lattice sum as in the proof of Lemma~\ref{lem:xi_limit}~(i)
and apply the estimate above for the case where $\bh$ has a component at least $2$. We then use the identity
\[
\sum_{\substack{0\leq i,j\\i+j=l}}
\frac{h_L^i(-h_L)^j}{i!j!}=\delta_{l,0}
\]
to cancel the terms involving $h_L$ between adjacent frames.
Applying also the estimate above for the case where all the components of $\bh$ are equal to $1$, we obtain
\begin{align*}
&\zeta_{0,0'}\left(\bk\bigg|\calX^{(y)}\left(\frac 1N\right)\right)\\*
&=\sum_{(\bk_0,\dots,\bk_N)=\bk}
\xi(\bk_0|x)
\left(\prod_{m=1}^{N-1}\widehat{\xi}\left(\bk_m\bigg|x;\frac mN\right)\right)
\zeta_{-\infty,0}((\bk_N|\calX^{(y)})_{1,2})
+O\left(\frac{\ln^C L}{L}+\frac 1{|\Im(y)|}\right)\\
&=\xi_{\calGC,N}(\bk|x)
+O\left(\frac{\ln^C L}{L}+\frac 1{|\Im(y)|}\right),
\end{align*}
which proves the desired identity.
\end{proof}

\begin{Prop}\label{prop:cycl_limit}
For every index $\bk$, we have
\begin{align*}
\lim_{y\to \pm i\infty}\xi_{\calGC}(\bk|x,y)&=\xi_{\calGC}(\bk|x)\\
\lim_{y\to \pm i\infty}\xi_{\calGC}(\bk|y,x)&=\lambda_{\calGC}(\bk|x)\\
\lim_{y\to \pm i\infty}\xi_{\calGC}(\bk|x-y,y)&=\chi_{\calGC}(\bk|x).
\end{align*}
\end{Prop}

\begin{proof}
By definition,
\begin{align*}
\calX_{x,y}^+&=(0,x,1-y,x+y),\\
\calX_{y,x}^+&=(0,y,1-x,x+y),\\
\calX_{x-y,y}^+&=(0,x-y,1-y,x).
\end{align*}
The first identity thus follows from Lemma~\ref{lem:1var_cycl_limit} with
$a=1,b=x$.
For each fixed positive integer $N$, the proof of Lemma~\ref{lem:frame_limit}~(i)
applies without change to the formal lattice with $\tau=\frac 1N$.
This gives the second and third identities.
\end{proof}

\begin{Prop}[Harmonic relations]\label{prop:1var_cycl_harmonic}
The following assertions hold.
\begin{enumerate}[(i)]
\item For all indices $\bk,\bl$, we have
\[
\xi_\calGC(\bk|x)\xi_\calGC(\bl|x)=\xi_\calGC(\bk*\bl|x).
\]
\item For every index $\bk$ and every index $\bl$ of maximal height, we have
\begin{align*}
\lambda_\calGC(\bk|x)\lambda_\calGC(\bl|x)&=\lambda_\calGC(\bk*\bl|x)\\
\chi_\calGC(\bk|x)\chi_\calGC(\bl|x)&=\chi_\calGC(\bk*\bl|x).
\end{align*}
\end{enumerate}
\end{Prop}

\begin{proof}
The argument in the proof of Proposition~\ref{prop:1var_harmonic}~(i) shows that $\xi_{\calG,\Omega}^+(\cdot|x)$ satisfies the harmonic relation for arbitrary indices, which proves (i). Part~(ii) follows by taking limits in the harmonic relation for the two-variable function $\xi_{\calGC}$.
\end{proof}

Let $f\in\{\xi,\lambda,\chi\}$. When $N$ is odd, the definition shows that $f_{\calGC,N}(\bk|x)$ has no pole at $x=\frac 12$. We therefore put
\begin{align*}
f_{\calGC,N}(\bk):=f_{\calGC,N}\left(\bk\bigg|\frac 12\right)
\end{align*}
and collect these values for all odd $N$ into the family
\[
f_{\calGC}(\bk):=(f_{\calGC,N}(\bk))_N.
\]

\begin{Prop}[Reversal formula]\label{prop:1var_cycl_reverse}
Let $f\in\{\xi,\lambda,\chi\}$. For every index $\bk$, we have
\begin{align*}
f_\calGC(\bk|x)&=(-1)^{\wt(\bk)}f_\calGC(\overleftarrow{\bk}|1-x).
\end{align*}
In particular,
\begin{align*}
f_\calGC(\bk)&=(-1)^{\wt(\bk)}f_\calGC(\overleftarrow{\bk}).
\end{align*}
\end{Prop}

\begin{proof}
Fix a positive integer $N$. On the formal lattice, the map
$\omega\mapsto 0'-\omega$ acts by
\begin{align*}
\frac mN+n&\mapsto\frac{N-m}N-n-1,\\
\frac mN+n+x&\mapsto\frac{N-m}N-n-2+(1-x).
\end{align*}
It therefore gives an order-reversing bijection between $\ZZ_x\left(\frac 1N\right)$ and
$\ZZ_{1-x}\left(\frac 1N\right)$
that preserves both the conditions under which equality is allowed and the coefficient at each lattice point. This map shifts the cutoffs in the integer direction by finite amounts, which do not affect the harmonically regularized values.
Thus, making the substitution $\omega_i\mapsto 0'-\omega_{r+1-i}$ in the definition, we obtain
\[
f_{\calGC,N}(\bk|x)=(-1)^{\wt(\bk)}f_{\calGC,N}(\overleftarrow{\bk}|1-x).
\]
Collecting these identities over $N$ gives the desired identity.
\end{proof}

\subsection{A Kaneko--Zagier-type conjecture}\label{subsec:1var_cycl_kz}
Let $f\in\{\xi,\lambda,\chi\}$. For a nonnegative integer $k$, define
\begin{align*}
\calZ_{\calGC,k}^{f,x}&:=\mathrm{span}_\QQ\{f_{\calGC}(\bk|x);\bk\in I(k)\},\quad \calZ_{\calGC,k}^{f}:=\mathrm{span}_\QQ\{f_{\calGC}(\bk);\bk\in I(k)\}\\
\calZ_{\calGA,k}^{f}&:=\calZ_{\calGC,k}^{f}/f_{\calGC}(2)\calZ_{\calGC,k-2}^f,
\end{align*}
where we set $\calZ_{\calGC,k}^{f}:=0$ for negative integers $k$. We then form the formal direct sums
\begin{align*}
\calZ_{\calGC}^f:=\bigoplus_{0\leq k}\calZ_{\calGC,k}^f,\quad \calZ_{\calGA}^f:=\bigoplus_{0\leq k}\calZ_{\calGA,k}^f.
\end{align*}
For an index $\bk$ of weight $k$, put
\begin{align*}
f_\calGA(\bk):=(f_\calGC(\bk)\bmod f_{\calGC}(2)\calZ_{\calGC,k-2}^f)\in\calZ_{\calGA,k}^{f}.
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$, set
\begin{align*}
f_\calGS^{\sh}(\bk)&:=\sum_{i=0}^r(-1)^{k_{i+1}+\dots+k_r}f^{\sh}_\calG(k_1,\dots,k_i)f^{\sh}_{\calG}(k_r,\dots,k_{i+1})
\end{align*}
and, for a nonnegative integer $k$, define
\begin{align*}
\calZ_{\calGS,k}^{f,\sh}&:=\mathrm{span}_{\QQ}\{f_{\calGS}^{\sh}(\bk);\bk\in I(k)\},\quad \calZ_{\calGS}^{f,\sh}:=\bigoplus_{0\leq k}\calZ_{\calGS,k}^{f,\sh}\\
\calZ_{\calGS}^f&:=\calZ_{\calGS}^{f,\sh}/(\calZ_{\calGS}^{f,\sh}\cap \widetilde{\calM}^{(2)}_+\calZ_{\calG}^{\xi}).
\end{align*}
Write $\calZ_{\calGS,k}^f$ for the degree-$k$ component of $\calZ_{\calGS}^f$. For an index $\bk$ of weight $k$, define
\begin{align*}
f_\calGS(\bk):=(f_{\calGS}^{\sh}(\bk)\bmod{\widetilde{\calM}_+^{(2)}\calZ_{\calG}^{\xi}})\in\calZ_{\calGS,k}^f.
\end{align*}
Kaneko--Zagier~\cite{kz} conjectured that the correspondence between finite and symmetric multiple zeta values induces an isomorphism of $\QQ$-algebras. We propose the following analogue of their conjecture.
\begin{Conj}
Let $f\in\{\xi,\lambda,\chi\}$.
\begin{enumerate}[(i)]
\item The spaces $\calZ_{\calGS}^f,\calZ_{\calGA}^f$ are graded $\QQ$-algebras.
\item The assignment given for each index $\bk$ by
\begin{align*}
f_{\calGS}(\bk)\mapsto f_{\calGA}(\bk)
\end{align*}
induces a well-defined isomorphism of graded $\QQ$-algebras
\begin{align*}
\calZ_{\calGS}^f\simeq \calZ_{\calGA}^f.
\end{align*}
\end{enumerate}
\end{Conj}

\subsection{Families of relations}\label{subsec:1var_cycl_relations}

\begin{Thm}[Duality]\label{thm:1var_cycl_duality}
For every nonempty index $\bk$, we have
\begin{align*}
\xi_\calGC^\star(\bk|x)&=-\chi_\calGC^\star(\bk^\vee|x)\\
\lambda_\calGC^\star(\bk|x)&=-\lambda_\calGC^\star(\bk^\vee|1-x).
\end{align*}
In particular,
\begin{align*}
\xi_\calGC^\star(\bk)&=-\chi_\calGC^\star(\bk^\vee)\\
\lambda_\calGC^\star(\bk)&=-\lambda_\calGC^\star(\bk^\vee).
\end{align*}
\end{Thm}

\begin{proof}
Taking limits in Theorem~\ref{thm:cycl_duality} gives
\begin{align*}
\xi_\calGC^\star(\bk|x)&=(-1)^{\wt(\bk)+1}\chi_\calGC^\star(\overleftarrow{\bk}^\vee|1-x)\\
\lambda_\calGC^\star(\bk|x)&=(-1)^{\wt(\bk)+1}\lambda_\calGC^\star(\overleftarrow{\bk}^\vee|x).
\end{align*}
Applying Proposition~\ref{prop:1var_cycl_reverse} to these identities gives the desired result.
\end{proof}
For the derivation relation for finite and symmetric multiple zeta values, see Murahara~\cite{mu1} and Horikawa--Murahara--Oyama~\cite[Theorem~3.1]{homo}. Taking limits in Theorem~\ref{thm:cycl_derivation} gives the following theorem.
\begin{Thm}[Derivation relations]\label{thm:1var_cycl_derivation}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every positive integer $n$ and every $w\in\QQ\oplus Y\mathfrak{H}$, we have
\begin{align*}
\xi_\calGC(\partial_n(wX)X^{-1}|x)&=(-1)^{n+1}\chi_\calGC(n|1-x)\xi_\calGC(w|x)-\delta_{n,1}\frac d{dx}\xi_\calGC(w|x)\\
\lambda_\calGC(\partial_n(wX)X^{-1}|x)&=(-1)^{n+1}\lambda_\calGC(n|x)\lambda_\calGC(w|x)+\delta_{n,1}\frac d{dx}\lambda_\calGC(w|x)\\\chi_\calGC(\partial_n(wX)X^{-1}|x)&=(-1)^{n+1}\xi_\calGC(n|1-x)\chi_\calGC(w|x).
\end{align*}
\item For $w\in \QQ\oplus Y\mathfrak{H}$, we have, as identities of formal power series in $u$,
\begin{align*}
\xi_\calGC(\Delta_u(wX)X^{-1}|x)&=\xi_\calGC(w|x+u)\xi_\calGC\left(\frac 1{1+Yu}\bigg|x\right)\\
\lambda_\calGC(\Delta_u(wX)X^{-1}|x)&=\lambda_\calGC(w|x-u)\lambda_\calGC\left(\frac 1{1+Yu}\bigg|x\right)\\
\chi_\calGC(\Delta_u(wX)X^{-1}|x)&=\chi_\calGC(w|x)\chi_\calGC\left(\frac 1{1+Yu}\bigg|x\right).
\end{align*}
\end{enumerate}
\end{Thm}

For each integer $k$ greater than or equal to $2$, set
\[
\zeta_{\sgn,\calGC,N}(k):=\sum_{\substack{0\prec\omega\prec 0'\\\omega=m\frac 1N+n\in\ZZ\left(\frac 1N\right)}}\frac{(-1)^m}{\omega^k}.
\]
We write the corresponding family indexed by the positive integers $N$ as
\[
\zeta_{\sgn,\calGC}(k):=(\zeta_{\sgn,\calGC,N}(k))_N.
\]
We also write the family of values $N\pi$ indexed by the positive integers $N$ as
\[
\varpi:=(N\pi)_N.
\]
For a nonnegative integer $k$, define
\begin{align*}
\calR_{\sgn,\calGC,k}:=\mathrm{span}_\QQ\left\{\varpi^{2n}\prod_{j=1}^r\zeta_{\sgn,\calGC}(2k_j+1);n,r\geq 0,k_1,\dots,k_r\geq 1,2n+\sum_{j=1}^r(2k_j+1)=k\right\}.
\end{align*}
Whenever an equality or a membership relation involves both a family indexed by all positive integers $N$ and a family indexed by positive odd integers $N$, we restrict the former to positive odd $N$.
\begin{Conj}
Let $f\in\{\xi,\lambda,\chi\}$. For all nonnegative integers $n,m$ and every positive integer $r$, we have
\begin{align*}
\sum_{\substack{0\leq a_1,\dots,a_r,b_1,\dots,b_r\\a_1+\cdots+a_r=n\\b_1+\cdots+b_r=m}}f_\calGC(\{2\}^{a_1},1,\{2\}^{b_1},1,\{2\}^{a_2},1,\{2\}^{b_2},\dots,1,\{2\}^{a_r},1,\{2\}^{b_r})&\in\calR_{\sgn,\calGC,2n+2m+2r-1}\\
\sum_{\substack{0\leq a_1,\dots,a_{r+1},b_1,\dots,b_r\\a_1+\cdots+a_{r+1}=n\\b_1+\cdots+b_r=m}}f_\calGC(\{2\}^{a_1},1,\{2\}^{b_1},1,\{2\}^{a_2},\dots,1,\{2\}^{b_r},1,\{2\}^{a_{r+1}})&\in\calR_{\sgn,\calGC,2n+2m+2r}.
\end{align*}
\end{Conj}

\subsection{Kawashima-type relations}\label{subsec:1var_cycl_kawashima}

For a positive integer $N$, an integer $k$ greater than or equal to $2$, and an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\zeta_{\calGC,N}(k|x)
&:=\sum_{\substack{0\preceq\omega\prec 0'\\\omega\in\ZZ(\frac 1N)}}
\frac1{(\omega+x)^k}\\
\chi_{\calGC,N}^\vee(\bk|x)
&:=\lim_{\tau\to\frac1N}
\zeta_{\calG,N\tau-1}
(S_0((z_{k_1,x}-\delta_{k_1,1}z_1)\cdots
(z_{k_r,x}-\delta_{k_r,1}z_1)))
\end{align*}
and put
\begin{align*}
\zeta_\calGC(k|x)&:=(\zeta_{\calGC,N}(k|x))_N,\\
\chi_\calGC^\vee(\bk|x)&:=(\chi_{\calGC,N}^\vee(\bk|x))_N,\quad
\chi_\calGC^{\vee,\star}(\bk|x):=\chi_\calGC^\vee(\bk^\star|x).
\end{align*}
Taking limits in Theorem~\ref{thm:vee_duality} gives the following theorem.
\begin{Thm}\label{thm:1var_vee_duality}
For every nonempty index $\bk$ admissible at both ends, we have
\begin{align*}
-\zeta_\calGC(2|x)\xi_\calGC(({}_{\down}\bk_{\down})^{\vee}|x)&=(-1)^{\dep(\bk)}\chi_\calGC^{\vee,\star}(\bk|x)\\
\zeta_\calGC(2|x)\chi_\calGC(({}_{\down}\bk_{\down})^{\vee}|x)&=(-1)^{\wt(\bk)}\chi_\calGC^{\vee}(\bk|x).
\end{align*}
\end{Thm}

\begin{proof}
For a positive integer $N$ and an index $\bk$, put
\begin{align*}
\xi_{\calGC,N}^\vee(\bk|x,y)
&:=(-1)^{\wt(\bk)}
\zeta_{0,0'}\left(\overleftarrow{\bk}\bigg|
\calX_{x,y}^\vee\left(\frac1N\right)\right),\quad
\xi_\calGC^\vee(\bk|x,y):=(\xi_{\calGC,N}^\vee(\bk|x,y))_N.
\end{align*}
Observe that
\begin{align*}
\calX_{x,y}^\vee&=(1-x-y,1-x,2-2x-y,1),\\
\calX_{x-y,y}^\vee&=(1-x,1-x+y,2-2x+y,1).
\end{align*}
We can therefore argue as in the proof of Lemma~\ref{lem:frame_limit}~(i)
and then, as in the proof of Proposition~\ref{prop:1var_cycl_reverse},
make the substitution $\omega\mapsto 0'-\omega$. This gives
\begin{align*}
\lim_{y\to i\infty}\xi_\calGC^\vee(\bk|x,y)
&=(-1)^{\wt(\bk)+\dep(\bk)}
\chi_\calGC^{\vee,\star}(\bk|x)\\
\lim_{y\to i\infty}\xi_\calGC^\vee(\bk|x-y,y)
&=\chi_\calGC^\vee(\bk|x).
\end{align*}
In particular,
\begin{align*}
\lim_{y\to i\infty}\xi_\calGC^\vee(2|x,y)
&=-\zeta_\calGC(2|x)\\
\lim_{y\to i\infty}\xi_\calGC^\vee(2|x-y,y)
&=\zeta_\calGC(2|x).
\end{align*}
Now take the limit in Theorem~\ref{thm:vee_duality}
as $\tau\to i\infty$. This gives
\begin{align*}
\xi_\calGC^\vee(2|x,y)
\xi_\calGC(({}_{\down}\bk_{\down})^\vee|x,y)
=(-1)^{\wt(\bk)}\xi_\calGC^\vee(\bk|x,y).
\end{align*}
Evaluating this identity at the two pairs $(x,y),(x-y,y)$
in turn and letting $y\to i\infty$,
we obtain the desired identities by Proposition~\ref{prop:cycl_limit} and the preceding limits.
\end{proof}

\begin{Thm}\label{thm:1var_cycl_kawashima}
For every nonempty index $\bk$ admissible at both ends and every nonempty index $\bl$ of maximal height, we have
\begin{align*}
\xi_\calGC(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)&=-\zeta_\calGC(2|x)\xi_\calGC(({}_{\down}\bk_{\down})^{\vee}|x)\xi_\calGC(({}_{\down}\bl_{\down})^{\vee}|x)\\
\lambda_\calGC(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)&=0\\
\chi_\calGC(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)&=\zeta_\calGC(2|x)\chi_\calGC(({}_{\down}\bk_{\down})^{\vee}|x)\chi_\calGC(({}_{\down}\bl_{\down})^{\vee}|x).
\end{align*}
\end{Thm}

\begin{proof}
Taking the limit in Corollary~\ref{cor:ellip_cycl_kawashima}
as $\tau\to i\infty$, we obtain
\begin{align*}
\xi_\calGC(({}_{\down}(\bk*\bl)_{\down})^\vee|x,y)
&=\xi_\calGC^\vee(2|x,y)
\xi_\calGC(({}_{\down}\bk_{\down})^\vee|x,y)
\xi_\calGC(({}_{\down}\bl_{\down})^\vee|x,y).
\end{align*}
By definition,
\[
\xi_\calGC^\vee(2|x,y)
=\zeta_\calGC(2|x+y)-\zeta_\calGC(2|x)
\]
and for every positive integer $N$ we have
\[
\zeta_{\calGC,N}(2|x)
=\sum_{n\in\ZZ}\frac{1}{(\frac nN+x)^2}
=\frac{N^2\pi^2}{\sin^2 N\pi x}.
\]
Hence
\begin{align*}
\lim_{y\to i\infty}\xi_\calGC^\vee(2|x,y)
&=-\zeta_\calGC(2|x)\\
\lim_{y\to i\infty}\xi_\calGC^\vee(2|y,x)
&=0\\
\lim_{y\to i\infty}\xi_\calGC^\vee(2|x-y,y)
&=\zeta_\calGC(2|x).
\end{align*}
In the first identity of this proof, take the pairs of arguments $(x,y),(y,x),(x-y,y)$ in turn and let $y\to i\infty$.
Combining these limits with Proposition~\ref{prop:cycl_limit} gives the desired identities.
\end{proof}

We now set $x=\frac 12$. For odd $N$ we have
\[
\zeta_{\calGC,N}\left(2\big|\frac12\right)=(N\pi)^2,\qquad
\xi_{\calGC,N}(2)=-\frac23(N\pi)^2,\qquad
\chi_{\calGC,N}(2)=\frac13(N\pi)^2.
\]
By Theorem~\ref{thm:1var_cycl_duality}, the spaces $\calZ_{\calGC}^\xi$ and $\calZ_{\calGC}^\chi$ coincide, since the star transformation and duality are invertible in each weight. This common space is closed under multiplication by Proposition~\ref{prop:1var_cycl_harmonic}~(i). Thus the first and third right-hand sides in Theorem~\ref{thm:1var_cycl_kawashima} vanish in the respective quotients. The second is already zero. We obtain the following corollary.
\begin{Cor}\label{cor:special_cycl_kawashima}
Let $f\in\{\xi,\lambda,\chi\}$. For every nonempty index $\bk$ admissible at both ends and every nonempty index $\bl$ of maximal height, we have
\begin{align*}
f_\calGA(({}_{\down}(\bk*\bl)_{\down})^{\vee})&=0.
\end{align*}
\end{Cor}

We conjecture the following extension of the second identity of Theorem~\ref{thm:1var_cycl_kawashima}.
\begin{Conj}
For all nonempty indices $\bk,\bl$ admissible at both ends, we have
\begin{align*}
\lambda_\calGC(({}_{\down}(\bk*\bl)_{\down})^{\vee}|x)&=0.
\end{align*}
\end{Conj}

Applying the argument of our earlier work~\cite[Corollary~3.17]{ma3} to the second identity of Theorem~\ref{thm:1var_cycl_kawashima} and to Corollary~\ref{cor:special_cycl_kawashima}, we obtain the following result.
\begin{Cor}\label{cor:cycl_cyclic_analog}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every nonempty index $\bk=(k_1,\dots,k_r)$ of maximal height, we have
\begin{align*}
\sum_{i=1}^r\lambda_{\calGC}(({}_{\down}(k_{i+1},\dots,k_r,k_1,\dots,k_i)_{\down})^{\vee}|x)=(-1)^{r-1}\lambda_{\calGC}(\{1\}^{k-2}|x),
\end{align*}
where $k:=\wt(\bk)$.
\item Let $f\in\{\xi,\lambda,\chi\}$. For every nonempty index $\bk=(k_1,\dots,k_r)\neq (2)$ of maximal height, we have
\begin{align*}
\sum_{i=1}^rf_{\calGA}(({}_{\down}(k_{i+1},\dots,k_r,k_1,\dots,k_i)_{\down})^{\vee})=0.
\end{align*}
\end{enumerate}
\end{Cor}

The following conjecture generalizes both our earlier conjecture~\cite[Conjecture~8.65]{ma3} and the first identity of Theorem~8.62 in the same paper.
\begin{Conj}
Let $\bk,\bl$ be nonempty indices admissible at both ends. Then the following assertions hold.
\begin{enumerate}[(i)]
\item We have
\[
\chi_\calGC(\block((\bk\bsh\bl)_{\down}))=0.
\]
\item If $\bk,\bl$ both have maximal height, then
\[
\xi_{\calGC}(\block((\bk\bsh\bl)_{\down}))=\lambda_{\calGC}(\block((\bk\bsh\bl)_{\down}))=0.
\]
\item If all the components of $\bk$ are odd and at least $3$, then
\[
\xi_{\calGC}(\block((\bk\bsh\bl)_{\down}))=\lambda_{\calGC}(\block((\bk\bsh\bl)_{\down}))=0.
\]
\item If all the components of $\bk,\bl$ are odd, then
\[
\lambda_{\calGC}(\block((\bk\bsh\bl)_{\down}))=0.
\]
If, in addition, the number of occurrences of $1$ in each of $\bk$ and $\bl$ is at most one, then
\[
\xi_{\calGC}(\block((\bk\bsh\bl)_{\down}))=0.
\]
\end{enumerate}
\end{Conj}

The following conjecture generalizes the first identity of Corollary~8.42 in our earlier work~\cite{ma3}.
\begin{Conj}
For all nonempty indices $\bk,\bl$, we have
\begin{align*}
\lambda_\calGC^\star(\mu((\bk\bsh \bl)_{\up}))=\lambda_\calGC^\star(\mu(\bk\bsh \bl),1)=0.
\end{align*}
\end{Conj}

\subsection{An interpolated Ohno--Zagier-type relation}\label{subsec:1var_cycl_t-ohno-zagier}

For $f\in\{\xi,\lambda,\chi\}$, set
\begin{align*}
f_\calGC^t(\bk|x)&:=f_{\calGC}(S^t(\bk)|x),\quad f_\calGC^t(\bk):=f_{\calGC}^t\left(\bk\bigg|\frac 12\right),\quad f_\calGA^t(\bk):=f_{\calGA}(S^t(\bk))
\end{align*}
and define two formal power series in $u,v,w$ by
\begin{align*}
\Phi_{\calGC,f}^t(u,v,w|x)&:=\sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}f_\calGC^t(\bk|x)\right)u^{k-r-s}v^{r-s}w^s\\
\Phi_{\calGC,f,0}^t(u,v,w|x)&:=\sum_{0< k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}f_\calGC^t(\bk|x)\right)u^{k-r-s}v^{r-s}w^{s-1}.
\end{align*}
When $x=\frac 12$, we omit $|x$ from this notation. For related Ohno--Zagier-type relations for refined symmetric multiple
zeta values and interpolated finite multiple harmonic $q$-series at
roots of unity, see Bachmann--Takeyama--Tasaka~\cite[Proposition~4.2]{btt2}
and Li--Pan~\cite[Theorem~1.3]{lp}, respectively.

\begin{Thm}\label{thm:1var_cycl_t-ohno-zagier}
Let $t,u,v,w$ be indeterminates and let $\alpha,\beta,\gamma,\delta$ satisfy
\begin{align*}
\alpha+\beta&=u+tv,\quad \alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad\gamma\delta=(t-1)(uv-w).
\end{align*}
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v,w$, we have
\begin{align*}
\Phi_{\calGC,\xi}^t(u,v,w|x)&=\frac{\alpha\beta\sin_\calGC\pi\gamma\sin_\calGC\pi\delta\sin_\calGC\pi(x+\alpha)\sin_\calGC\pi(x+\beta)}{\gamma\delta\sin_\calGC\pi\alpha\sin_\calGC\pi\beta\sin_\calGC\pi(x+\gamma)\sin_\calGC\pi(x+\delta)}\\
\Phi_{\calGC,\lambda}^t(u,v,w|x)&=\frac{\alpha\beta\sin_\calGC\pi\gamma\sin_\calGC\pi\delta\sin_\calGC\pi(x+v)}{\gamma\delta\sin_\calGC\pi\alpha\sin_\calGC\pi\beta\sin_\calGC\pi x}\\
\Phi_{\calGC,\chi}^t(u,v,w|x)&=\frac{\alpha\beta\sin_\calGC\pi\gamma\sin_\calGC\pi\delta\sin_\calGC\pi x}{\gamma\delta\sin_\calGC\pi\alpha\sin_\calGC\pi\beta\sin_\calGC\pi(x+v)}.
\end{align*}
\item In the ring of formal power series in $u,v,w$, we have
\begin{align*}
\Phi^t_{\calGC,\xi,0}(u,v,w|x)
&=\frac 1{\gamma\delta}\left(\frac{x(x+\gamma+\delta)}{(x+\gamma)(x+\delta)}\!\GCH5{1+\frac x2,x+\alpha,x+\beta,-\gamma,-\delta}{\frac x2,1-\alpha,1-\beta,1+x+\gamma,1+x+\delta}{1,e^{-2\pi iv}}-1\right)\\
\Phi^t_{\calGC,\lambda,0}(u,v,w|x)
&=\frac 1{\gamma\delta}\left(\GCH3{-\gamma,-\delta,1-x-v}{1-\alpha,1-\beta,1-x}{1}-1\right)\\
\Phi^t_{\calGC,\chi,0}(u,v,w|x)
&=\frac 1{\gamma\delta}\left(\GCH3{-\gamma,-\delta,x}{1-\alpha,1-\beta,x+v}{1}-1\right).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
Evaluate $\Phi_{\calGC}^t(u,v,w|x,y)$ at the three pairs $(x,y),(y,x),(x-y,y)$. By Proposition~\ref{prop:cycl_limit}, as $y\to i\infty$, the resulting formal power series in $u,v,w$ converge coefficientwise to $\Phi_{\calGC,\xi}^t(u,v,w|x),\allowbreak\Phi_{\calGC,\lambda}^t(u,v,w|x),\allowbreak\Phi_{\calGC,\chi}^t(u,v,w|x)$, respectively. The same holds for $\Phi_{\calGC,0}^t(u,v,w|x,y)$.

To prove (i), note that for every positive integer $N$ we have
\[
\lim_{y\to\pm i\infty}\frac{\sin N\pi(y+a)}{\sin N\pi(y+b)}=e^{\mp N\pi i(a-b)}.
\]
Using this formula and $\alpha+\beta-\gamma-\delta=v$, we obtain (i) by taking the above limits in the first identity of Corollary~\ref{cor:cycl_t-ohno-zagier}.

We now prove (ii). Fix a positive integer $N$ and put $q=e^{2\pi i/N}$. For $0\preceq\omega\prec 0',\omega=m\frac1N+n\in\ZZ(\frac1N)$ we have
\[
[a]_{\omega,N}=\frac{\Gamma(a+\omega)}{\Gamma(a)}(e^{2\pi ia}q;q)_m.
\]
Hence, as in Lemma~\ref{lem:shifted_fac_limit}~(ii), we obtain
\[
\lim_{y\to i\infty}\frac{[a+y]_{\omega,N}}{[b+y]_{\omega,N}}=1,\quad
\lim_{y\to i\infty}\frac{[a-y]_{\omega,N}}{[b-y]_{\omega,N}}=e^{2\pi im(a-b)}.
\]
Since $\alpha+\beta-\gamma-\delta=v$, it follows that
\begin{align*}
\lim_{y\to i\infty}\frac{[1-y-v,x+y]_{\omega,N}}{[1-y,x+y+v]_{\omega,N}}&=e^{-2\pi imv}\\
\lim_{y\to i\infty}\frac{[1+\frac y2,y+\alpha,y+\beta,x+y]_{\omega,N}}{[\frac y2,1+y+\gamma,1+y+\delta,x+y+v]_{\omega,N}}&=1\\
\lim_{y\to i\infty}\frac{[1+\frac{x-y}2,x-y+\alpha,x-y+\beta,1-y-v]_{\omega,N}}{[\frac{x-y}2,1+x-y+\gamma,1+x-y+\delta,1-y]_{\omega,N}}&=1.
\end{align*}
Since $0\leq m\leq N$, the argument for fixed $m$ in the proof of Lemma~\ref{lem:eisen_hyp_limit} justifies interchanging the limit and the sum. Taking the above limits in the second identity of Corollary~\ref{cor:cycl_t-ohno-zagier} now gives the desired identities.
\end{proof}

\begin{Prop}\label{prop:1var_cycl_t-ohno-zagier}
In the ring of formal power series in $u,v,w$, we have
\begin{align*}
\Phi_{\calGC,\xi,0}^t(u,v,w|x)&=\Phi_{\calGC,\xi}^t(u,v,w|x)\Phi_{\calGC,\xi,0}^{1-t}(-u,v,-w|1-x)\\
\Phi_{\calGC,\lambda,0}^t(u,v,w|x)&=\Phi_{\calGC,\lambda}^t(u,v,w|x)\Phi_{\calGC,\chi,0}^{1-t}(-u,v,-w|x)\\
\Phi_{\calGC,\chi,0}^t(u,v,w|x)&=\Phi_{\calGC,\chi}^t(u,v,w|x)\Phi_{\calGC,\lambda,0}^{1-t}(-u,v,-w|x).
\end{align*}
\end{Prop}

\begin{proof}
Fix $(f,g,x')\in\{(\xi,\xi,1-x),(\lambda,\chi,x),(\chi,\lambda,x)\}$. For every index $\bk=(k_1,\dots,k_r)$, we first show that
\begin{align*}
\sum_{i=0}^r(-1)^{r-i}f_\calGC(k_1,\dots,k_i|x)g_\calGC^\star(k_r,\dots,k_{i+1}|1-x')=\delta_{r,0}.
\end{align*}
When $f=\xi$, this follows from the usual antipode relation by Proposition~\ref{prop:1var_cycl_harmonic}~(i). When $f=\lambda$, the definitions show that $\lambda_\calGC(\bk|x)$ and $\chi_\calGC^\star(\bk|1-x)$ are the lattice sums corresponding to
\[
(z_{k_1}-\delta_{k_1,1}z_{1,1-x})\cdots(z_{k_r}-\delta_{k_r,1}z_{1,1-x}),
\]
taken with strict and weak inequalities, respectively. The usual antipode relation therefore gives the result. The case $f=\chi$ is similar.

Applying the preceding identity to $S^t(\bk)$ and using $S\circ S^{-t}=S^{1-t}$, we obtain
\begin{align*}
\sum_{i=0}^r(-1)^{r-i}f_\calGC^t(k_1,\dots,k_i|x)g_\calGC^{1-t}(k_r,\dots,k_{i+1}|1-x')=\delta_{r,0}.
\end{align*}
Hence, by Proposition~\ref{prop:1var_cycl_reverse}, for every nonempty admissible index $\bk$ we have
\begin{align*}
f_\calGC^t(\bk|x)
&=\sum_{i=0}^{r-1}(-1)^{k_{i+1}+\cdots+k_r-r+i+1}f_\calGC^t(k_1,\dots,k_i|x)g_\calGC^{1-t}(k_{i+1},\dots,k_r|x').
\end{align*}
Multiply the identity for each $\bk\in I_0(k,r,s)$ by $u^{k-r-s}v^{r-s}w^{s-1}$. Summing over all nonempty admissible indices gives
\begin{align*}
\Phi_{\calGC,f,0}^t(u,v,w|x)=\Phi_{\calGC,f}^t(u,v,w|x)\Phi_{\calGC,g,0}^{1-t}(-u,v,-w|x'),
\end{align*}
as required.
\end{proof}

\subsection{A Li-type theorem}\label{subsec:1var_cycl_li}

Set $\Phi_{\calGC,f}:=\Phi_{\calGC,f}^0,\Phi_{\calGC,f,0}:=\Phi_{\calGC,f,0}^0,\Phi_{\calGC,f,0}^\star:=\Phi_{\calGC,f,0}^1$. Part~(ii) of the following theorem is related to Sakurada's
duality for finite and symmetric multiple zeta-star values
of fixed weight, depth, and height~\cite{sa}.
\begin{Thm}\label{thm:1var_cycl_li}
Suppose that $\alpha+\beta=u+v, \alpha\beta=w$. Then the following assertions hold.
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v,w$, we have
\begin{align*}
&\frac{u\Phi_{\calGC,\xi,0}(u,v,w|x)}{\Phi_{\calGC,\xi}(u,v,w|x)}-\frac{v\Phi_{\calGC,\lambda,0}(v,u,w|x)}{\Phi_{\calGC,\lambda}(v,u,w|x)}\\*
&=\frac{v-u}{uv-w}-\pi(\cot_\calGC\pi(u-\alpha)+\cot_\calGC\pi(u-\beta)-\cot_\calGC\pi(x+u)+\cot_\calGC\pi x)\\
&\frac{u\Phi_{\calGC,\chi,0}(u,v,w|x)}{\Phi_{\calGC,\chi}(u,v,w|x)}-\frac{v\Phi_{\calGC,\chi,0}(v,u,w|x)}{\Phi_{\calGC,\chi}(v,u,w|x)}\\*
&=\frac{v-u}{uv-w}-\pi(\cot_\calGC\pi(u-\alpha)+\cot_\calGC\pi(u-\beta)).
\end{align*}
\item In the ring of formal power series in $u,v,w$, we have
\begin{align*}
&u\Phi_{\calGC,\xi,0}^\star(-u,v,-w|x)-v\Phi_{\calGC,\chi,0}^\star(-v,u,-w|1-x)\\*
&=\frac{v-u}{uv-w}-\pi(\cot_\calGC\pi(u-\alpha)+\cot_\calGC\pi(u-\beta)+\cot_\calGC\pi(x-u)-\cot_\calGC\pi x)\\
&u\Phi_{\calGC,\lambda,0}^\star(-u,v,-w|x)-v\Phi_{\calGC,\lambda,0}^\star(-v,u,-w|x)\\*
&=\frac{v-u}{uv-w}-\pi(\cot_\calGC\pi(u-\alpha)+\cot_\calGC\pi(u-\beta)).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
(i) For every positive integer $N$, we have
\[
\lim_{y\to\pm i\infty}N\cot N\pi(y+a)=\mp Ni.
\]
In the first identity of Corollary~\ref{cor:cycl_li}, take the pairs of arguments $(x,y),(x-y,y)$ in turn and let $y\to i\infty$. Using this limit and Proposition~\ref{prop:cycl_limit}, we obtain the desired identities.

(ii) To obtain the first identity, replace $x$ by $1-x$ in the first identity of (i) and use
\[
\cot_\calGC\pi(1-x)=-\cot_\calGC\pi x
\]
together with Proposition~\ref{prop:1var_cycl_t-ohno-zagier} in the case $t=0$. The second identity follows from the second identity of (i) and Proposition~\ref{prop:1var_cycl_t-ohno-zagier} in the case $t=0$.
\end{proof}

\subsection{Le--Murakami-type and Aoki--Ohno-type relations}\label{subsec:1var_cycl_aoki-ohno}

Kaneko--Oyama--Saito~\cite[Theorem~1.1]{kos} and Fujita--Komori~\cite[Corollary~1.1]{fk} established Le--Murakami-type and Aoki--Ohno-type relations for finite and symmetric multiple zeta values, respectively. In this subsection we prove some analogues of these relations and conjecture others. For $f\in\{\xi,\lambda,\chi\}$ and a positive integer $N$, we write $\Phi_{\calGC,f,N}^t(u,v,w|x),\Phi_{\calGC,f,0,N}^t(u,v,w|x)$ for the $N$th components of $\Phi_{\calGC,f}^t(u,v,w|x),\Phi_{\calGC,f,0}^t(u,v,w|x)$, respectively. We use analogous notation when $t=0,1$ or $x=\frac12$. For a positive even integer $k$, set
\[
\zeta_{\calGC,N}(k):=2N^k\zeta(k),\quad \zeta_{\calGC}(k):=(\zeta_{\calGC,N}(k))_N.
\]
This is consistent with the notation introduced in Section~\ref{subsec:cycl_def}.
\begin{Thm}[Aoki--Ohno-type relation]\label{thm:1var_cycl_aoki-ohno}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every positive even integer $k$ and every positive integer $s$ with $k\geq 2s$, we have
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\lambda_{\calGC}^\star(\bk|x)
&=\binom{k-1}{2s-2}\zeta_\calGC(k).
\end{align*}
\item For all positive integers $k,s$ with $k\geq 2s$, we have
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\left(\xi_{\calGC}^\star(\bk)+(-1)^k\chi_{\calGC}^\star(\bk)\right)
&=\begin{cases}
\displaystyle\left(2\binom{k-1}{2s-2}-\delta_{s,1}(2^k-1)\right)\zeta_{\calGC}(k),&k:\mathrm{even}\\
0,&k:\mathrm{odd}
\end{cases}.
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
(i) In the second identity of Theorem~\ref{thm:1var_cycl_li}~(ii), make the substitution $(u,v,w)\mapsto(-u,u,-v^2)$. We may then take $\alpha=v,\beta=-v$, which gives
\begin{align*}
\frac12\left(\Phi_{\calGC,\lambda,0,N}^\star(u,u,v^2|x)+\Phi_{\calGC,\lambda,0,N}^\star(-u,-u,v^2|x)\right)
&=\frac1{u^2-v^2}-\frac{N\pi}{2u}\left(\cot N\pi(u+v)+\cot N\pi(u-v)\right)\\
&=\sum_{j=1}^\infty N^{2j}\zeta(2j)\frac{(u+v)^{2j-1}+(u-v)^{2j-1}}{u}\\
&=2\sum_{0<s\leq j}\binom{2j-1}{2s-2}N^{2j}\zeta(2j)u^{2j-2s}v^{2s-2}.
\end{align*}
Comparing coefficients on both sides gives the desired identity.

(ii) In the first identity of Theorem~\ref{thm:1var_cycl_li}~(ii), set $x=\frac12$ and make the substitution $(u,v,w)\mapsto(-u,u,-v^2)$. Since $N$ is odd, we obtain
\begin{align*}
&\Phi_{\calGC,\xi,0,N}^\star(u,u,v^2)+\Phi_{\calGC,\chi,0,N}^\star(-u,-u,v^2)\\
&=\frac2{u^2-v^2}-\frac{N\pi}u\left(\cot N\pi(u+v)+\cot N\pi(u-v)+\tan N\pi u\right)\\
&=4\sum_{0<s\leq j}\binom{2j-1}{2s-2}N^{2j}\zeta(2j)u^{2j-2s}v^{2s-2}
-2\sum_{j=1}^\infty(2^{2j}-1)N^{2j}\zeta(2j)u^{2j-2}\\
&=\sum_{0<s\leq j}\left(4\binom{2j-1}{2s-2}-2\delta_{s,1}(2^{2j}-1)\right)N^{2j}\zeta(2j)u^{2j-2s}v^{2s-2}.
\end{align*}
In the second equality we used the expansion in the proof of (i) and the identity $\tan z=\cot z-2\cot 2z$. Comparing coefficients on both sides gives the desired identity.
\end{proof}

We next give a cyclotomic analogue of the second identity in Theorem~\ref{thm:1var_aoki-ohno}.
\begin{Thm}\label{thm:cycl_lambda_aoki-ohno_gen}
Let $N$ be a positive integer and suppose that $0<\Re(x)<1, Nx\notin\ZZ$. Then, in the ring of formal power series in $u,v,w$, we have
\begin{align*}
&\Phi_{\calGC,\lambda,0,N}^\star(u,v,w|x)\\*
&=\frac{\sin N\pi u\sin N\pi(x+v)}{u\sin N\pi x\sin N\pi(u+v)}\sum_{\substack{0\prec\omega\prec0'\\\omega=m\frac1N+n\in\ZZ(\frac1N)}}\frac{2\omega+u+v}{(\omega+u)(\omega+v)-w}\left(\frac{[v,1+u-x]_{\omega,N}}{[1+u,x+v]_{\omega,N}}e^{2\pi imx}-1\right).
\end{align*}
Here and in the proof, sums with a $\frac{1}\omega$ term at infinity are understood in the symmetric principal value sense. Writing $\omega=\frac mN+n$, we restrict all rows, including the two boundary rows, to $|n|\leq L$ and let $L\to\infty$ only after adding the rows.
\end{Thm}

\begin{proof}
Suppose that $\alpha+\beta=u+v,\alpha\beta=uv-w$. The second identity of Proposition~\ref{prop:1var_cycl_t-ohno-zagier} and parts~(i) and (ii) of Theorem~\ref{thm:1var_cycl_t-ohno-zagier} give
\begin{align*}
\Phi_{\calGC,\lambda,0,N}^\star(u,v,w|x)
&=\Phi_{\calGC,\lambda,N}^\star(u,v,w|x)\Phi_{\calGC,\chi,0,N}(-u,v,-w|x)\\
&=\frac{N\pi\sin N\pi u\sin N\pi(x+v)}{u\sin N\pi\alpha\sin N\pi\beta\sin N\pi x}\left(\GCHN3{\alpha,\beta,x}{1,1+u,x+v}1-1\right).
\end{align*}
In Corollary~\ref{cor:eisen_bailey}~(ii), set
\[
(a,b,c,d,e,\Omega)=(u+v,v,1+u-x,\alpha,\beta,N\tau-2).
\]
Then $1+a-b-c=x,d+e-a-\Omega=-\Omega,2+2a-b-c-d-e+\Omega=1+x+\Omega$. For $0\preceq\omega\preceq\Omega$, we can cancel the factors corresponding to $-\Omega$ in the numerator and denominator on the right-hand side, obtaining
\begin{align*}
&\sum_{\substack{0\preceq\omega\preceq\Omega\\\omega=m\tau+n\in\ZZ(\tau)}}\frac{2\omega+u+v}{u+v}\frac{\alpha\beta}{(\omega+\alpha)(\omega+\beta)}\frac{[u+v,v,1+u-x,-\Omega]_\omega}{[1,1+u,x+v,1+u+v+\Omega]_\omega}e^{2\pi im(x+\Omega)}\\
&=\frac{[1+u+v,1]_\Omega}{[1+\alpha,1+\beta]_\Omega}\sum_{\substack{0\preceq\omega\preceq\Omega\\\omega\in\ZZ(\tau)}}\frac{[\alpha,\beta,x]_\omega}{[1,1+u,x+v]_\omega}.
\end{align*}

Now let $\tau\to\frac1N$. Since the formal lattice point $\Omega=N\tau-2$ corresponds to $0'-1$, for $0\preceq\omega=m\tau+n\preceq\Omega$ we have
\[
\frac{[u+v,-\Omega]_\omega}{[1+u+v+\Omega,1]_\omega}\to1,\qquad e^{2\pi im(x+\Omega)}\to e^{2\pi imx}.
\]
Moreover, with $q=e^{2\pi i\tau}$, we have
\[
[1+z]_{N\tau-2}=\frac{\Gamma(z+N\tau-1)}{\Gamma(1+z)}(e^{2\pi iz}q;q)_N\to\frac{1-e^{2\pi iNz}}z.
\]
Interpreting the right-hand side at $z=0$ by continuity, we obtain
\[
\frac{[1+u+v,1]_\Omega}{[1+\alpha,1+\beta]_\Omega}\to\frac{N\pi\alpha\beta\sin N\pi(u+v)}{(u+v)\sin N\pi\alpha\sin N\pi\beta}.
\]
The sum over $m$ is finite. By the asymptotic formula for ratios of gamma functions, the summands on the two sides of the identity obtained by cancellation are uniformly $O((1+|n|)^{-1-\Re(x)}),O((1+|n|)^{-2})$, respectively, in a sufficiently small neighborhood of $\tau=\frac1N$. This justifies interchanging the limit and the sum. We thus obtain
\begin{align*}
\GCHN3{\alpha,\beta,x}{1,1+u,x+v}1
&=\frac{\sin N\pi\alpha\sin N\pi\beta}{N\pi\sin N\pi(u+v)}\sum_{\substack{0\preceq\omega\prec0'\\\omega=m\frac1N+n\in\ZZ(\frac1N)}}\frac{2\omega+u+v}{(\omega+\alpha)(\omega+\beta)}\frac{[v,1+u-x]_{\omega,N}}{[1+u,x+v]_{\omega,N}}e^{2\pi imx}.
\end{align*}
On the other hand,
\begin{align*}
\sum_{\substack{0\preceq\omega\prec0'\\\omega\in\ZZ(\frac1N)}}\frac{2\omega+u+v}{(\omega+\alpha)(\omega+\beta)}
&=\sum_{\substack{0\preceq\omega\prec0'\\\omega\in\ZZ(\frac1N)}}\left(\frac1{\omega+\alpha}+\frac1{\omega+\beta}\right)\\
&=N\pi(\cot N\pi\alpha+\cot N\pi\beta)
=\frac{N\pi\sin N\pi(u+v)}{\sin N\pi\alpha\sin N\pi\beta}.
\end{align*}
Combining these formulas and noting that $(\omega+\alpha)(\omega+\beta)=(\omega+u)(\omega+v)-w$ and that the terms with $\omega=0$ cancel, we obtain the desired identity.
\end{proof}

In particular, setting $x=\frac12$ gives the following corollary, which extends Theorem~\ref{thm:1var_cycl_aoki-ohno}~(i) to odd weights.
\begin{Cor}[Aoki--Ohno-type relation]\label{cor:cycl_lambda_aoki-ohno}
For all positive integers $k,s$ with $k\geq 2s$, we have
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\lambda_{\calGC}^\star(\bk)&=\begin{cases}
\displaystyle \binom{k-1}{2s-2}\zeta_{\calGC}(k),&k:\mathrm{even}\\
\displaystyle -\binom{k-1}{2s-1}\zeta_{\sgn,\calGC}(k),&k:\mathrm{odd}
\end{cases}.
\end{align*}
\end{Cor}

\begin{proof}
Let $N$ be a positive odd integer. Taking $x=\frac12,v=u$ in Theorem~\ref{thm:cycl_lambda_aoki-ohno_gen}, we have
\[
\frac{\sin N\pi u\sin N\pi(\frac12+u)}{u\sin\frac{N\pi}2\sin 2N\pi u}=\frac1{2u},\qquad
\frac{[u,\frac12+u]_{\omega,N}}{[1+u,\frac12+u]_{\omega,N}}=\frac u{\omega+u}
\]
and hence
\begin{align*}
\Phi_{\calGC,\lambda,0,N}^\star(u,u,w)
&=\frac1{2u}\sum_{\substack{0\prec\omega\prec0'\\\omega=m\frac1N+n\in\ZZ(\frac1N)}}\frac{2(\omega+u)}{(\omega+u)^2-w}\left((-1)^m\frac u{\omega+u}-1\right)\\
&=\sum_{\substack{0\prec\omega\prec0'\\\omega=m\frac1N+n\in\ZZ(\frac1N)}}\frac{(-1)^m}{(\omega+u)^2-w}-\frac1u\sum_{\substack{0\prec\omega\prec0'\\\omega\in\ZZ(\frac1N)}}\frac{\omega+u}{(\omega+u)^2-w}\\
&=\frac1u\sum_{\substack{0\prec\omega\prec0'\\\omega\in\ZZ(\frac1N)}}\frac{\omega-u}{(\omega-u)^2-w}-\sum_{\substack{0\prec\omega\prec0'\\\omega=m\frac1N+n\in\ZZ(\frac1N)}}\frac{(-1)^m}{(\omega-u)^2-w}.
\end{align*}
In the last equality we made the substitution $\omega\mapsto0'-\omega$ and used the fact that $N$ is odd. Comparing the coefficients of $u^{k-2s}w^{s-1}$ on both sides, we obtain
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\lambda_{\calGC,N}^\star(\bk)
&=\binom{k-1}{2s-2}\sum_{\substack{0\prec\omega\prec0'\\\omega\in\ZZ(\frac1N)}}\frac1{\omega^k}
-\binom{k-1}{2s-1}\sum_{\substack{0\prec\omega\prec0'\\\omega=m\frac1N+n\in\ZZ(\frac1N)}}\frac{(-1)^m}{\omega^k}\\
&=\begin{cases}
\displaystyle \binom{k-1}{2s-2}\zeta_{\calGC,N}(k),&k:\mathrm{even}\\
\displaystyle -\binom{k-1}{2s-1}\zeta_{\sgn,\calGC,N}(k),&k:\mathrm{odd}
\end{cases}.
\end{align*}
Collecting these identities over $N$ proves the assertion.
\end{proof}

\begin{Thm}[Le--Murakami-type relation]\label{thm:1var_cycl_le-murakami}
For a positive odd integer $N$, define a formal power series in $z$ by
\[
B_N(z):=\sum_{0<j}\zeta_{\sgn,\calGC,N}(2j+1)z^{2j}.
\]
Then, in the ring of formal power series in $u,v$, we have
\begin{align*}
&\sum_{0<2s\leq k}\left(\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\chi_{\calGC,N}(\bk)\right)u^{k-2s}v^{2s-2}\\
&=\frac1{u^2-v^2}-\frac{2u\sin N\pi(u+v)\sin N\pi(u-v)}{N\pi(u^2-v^2)\sin 2N\pi u}
\left(\frac1{u^2-v^2}+\frac{B_N(u+v)-B_N(u-v)}{2v}\right).
\end{align*}
In particular, for all positive integers $k,s$ with $k\geq 2s$, we have
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\chi_{\calGC}(\bk)
&\in\begin{cases}
\displaystyle\QQ\varpi^k,&k:\mathrm{even}\\
\displaystyle\sum_{j=0}^{\frac{k-3}2}\QQ\varpi^{2j}\zeta_{\sgn,\calGC}(k-2j),&k:\mathrm{odd}
\end{cases}.
\end{align*}
\end{Thm}

\begin{proof}
In the third identity of Theorem~\ref{thm:1var_cycl_t-ohno-zagier}~(i), set $t=0$ and $x=\frac12$ and make the substitution $(v,w)\mapsto(-u,-v^2)$. We may then choose $\alpha=u,\beta=0,\gamma=u+v,\delta=u-v$, which gives
\[
\Phi_{\calGC,\chi,N}(u,-u,-v^2)=\frac{2u\sin N\pi(u+v)\sin N\pi(u-v)}{N\pi(u^2-v^2)\sin 2N\pi u}.
\]
On the other hand, Corollary~\ref{cor:cycl_lambda_aoki-ohno} and the identity in the proof of Theorem~\ref{thm:1var_cycl_aoki-ohno}~(i) give
\begin{align*}
\Phi_{\calGC,\lambda,0,N}^\star(-u,-u,v^2)
&=\sum_{\substack{0<2s\leq k\\k:\mathrm{even}}}\binom{k-1}{2s-2}\zeta_{\calGC,N}(k)u^{k-2s}v^{2s-2}
+\sum_{\substack{0<2s\leq k\\k:\mathrm{odd}}}\binom{k-1}{2s-1}\zeta_{\sgn,\calGC,N}(k)u^{k-2s}v^{2s-2}\\
&=\frac1{u^2-v^2}-\frac{N\pi}{2u}\left(\cot N\pi(u+v)+\cot N\pi(u-v)\right)+\frac{B_N(u+v)-B_N(u-v)}{2v}.
\end{align*}
Thus, by the third identity of Proposition~\ref{prop:1var_cycl_t-ohno-zagier}, we obtain
\begin{align*}
&\sum_{0<2s\leq k}\left(\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\chi_{\calGC,N}(\bk)\right)u^{k-2s}v^{2s-2}\\
&=-\Phi_{\calGC,\chi,0,N}(u,-u,-v^2)
=-\Phi_{\calGC,\chi,N}(u,-u,-v^2)\Phi_{\calGC,\lambda,0,N}^\star(-u,-u,v^2)\\
&=\frac1{u^2-v^2}-\frac{2u\sin N\pi(u+v)\sin N\pi(u-v)}{N\pi(u^2-v^2)\sin 2N\pi u}
\left(\frac1{u^2-v^2}+\frac{B_N(u+v)-B_N(u-v)}{2v}\right).
\end{align*}
The last assertion follows from $\Phi_{\calGC,\chi,N}(u,-u,-v^2)\in\QQ[[(N\pi u)^2,(N\pi v)^2]]$.
\end{proof}

In what follows we use the notation of Section~\ref{subsec:cycl_special_value}. Corollary~\ref{cor:cycl_lambda_aoki-ohno} and Theorem~\ref{thm:1var_cycl_le-murakami} give the following finite analogues.
\begin{Cor}[Le--Murakami-type and Aoki--Ohno-type relations]\label{cor:ga_le-murakami_aoki-ohno}
For all positive integers $k,s$ with $k\geq 2s$, we have
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\chi_{\calGA}(\bk)
&=\begin{cases}
0,&k:\mathrm{even}\\
\displaystyle-\binom{k-1}{2s-1}\zeta_{\sgn,\calGA}(k),&k:\mathrm{odd}
\end{cases}\\
\sum_{\bk\in I_0(k,*,s)}\lambda_{\calGA}^\star(\bk)
&=\begin{cases}
0,&k:\mathrm{even}\\
\displaystyle-\binom{k-1}{2s-1}\zeta_{\sgn,\calGA}(k),&k:\mathrm{odd}
\end{cases}.
\end{align*}
\end{Cor}

\begin{proof}
For even $k$, the result follows from Corollary~\ref{cor:cycl_lambda_aoki-ohno} and Theorem~\ref{thm:1var_cycl_le-murakami}. For odd $k$, we use the fact that the constant term of $\Phi_{\calGC,\chi,N}(u,-u,-v^2)$ is $1$. Thus, after passing to the quotient, the only contribution to the odd-weight coefficients on the right-hand side of the generating function identity in Theorem~\ref{thm:1var_cycl_le-murakami} comes from
\[
-\frac{B_N(u+v)-B_N(u-v)}{2v}.
\]
The assertion now follows from the binomial theorem and Corollary~\ref{cor:cycl_lambda_aoki-ohno}.
\end{proof}

For each integer $k$ greater than or equal to $2$, we use the notation of the next subsection to define
\[
Z_{\calGA}^{(2)}(k):=Z_{\calGA}(k)+Z_{\od,\calGA}(k).
\]
The following is an analogue of Conjecture~\ref{conj:le-murakami_analog}.

\begin{Conj}
In the ring of formal power series in $u,v$, we have
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}(-1)^{a_1+\cdots+a_n}\chi_{\calGA}(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\
&=\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}\lambda_{\calGA}^\star(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\
&=\exp\Biggl(\sum_{0<n,m}\frac{u^nv^m}{n}\Biggl(\binom{2n+m-1}mZ_{\calGA}(4n+m)\\
&\qquad\qquad{}+\frac{(-1)^{n-1}}{4^n}\sum_{j=0}^m\frac 1{2^j}\binom{2n+j-1}{j}\binom{n+m-j-1}{n-1}Z_{\calGA}^{(2)}(4n+m)\Biggr)\Biggr).
\end{align*}
\end{Conj}

\subsection{Sum formula}\label{subsec:1var_cycl_sum}

For $f\in\{\xi,\lambda,\chi\}$, define the following formal power series in $u,v$ and in $u,v,w$, respectively.
\begin{align*}
\Psi_{\calGC,f}(u,v|x)&:=\sum_{0\leq r\leq k}u^{k-r}v^r\sum_{\bk\in I(k,r)}f_{\calGC}(\bk|x)\\
\Psi_{\calGC,f}(u,v,w|x)&:=\sum_{1\leq i\leq r<k}u^{k-r-1}v^{i-1}w^{r-i}\sum_{\bk\in I_i(k,r)}f_{\calGC}(\bk|x).
\end{align*}
Taking limits in Corollary~\ref{cor:i-adm} gives the following theorem.
\begin{Thm}\label{thm:1var_cycl_i-adm}
In the ring of formal power series in $u,v,w$, we have
\begin{align*}
&\Psi_{\calGC,\xi}(u,v,w|x)\\*
&=\frac{\Psi_{\calGC,\xi}(u,w|x)}{v-u}(\psi_\calGC(u-w)+\psi_\calGC(x+u-v)-\psi_\calGC(x)-\psi_\calGC(v-w))\\
&\qquad+\frac{\Psi_{\calGC,\xi}(u,v|x)}{w-u}(\psi_\calGC(1-x)-\psi_\calGC(1+u-v)-\psi_\calGC(x+u-w)+\psi_\calGC(v-w))\\
&\Psi_{\calGC,\lambda}(u,v,w|x)\\*
&=\frac{\Psi_{\calGC,\lambda}(u,w|x)}{v-u}(\psi_\calGC(u-w)+\psi_\calGC(1-x-w)-\psi_\calGC(1-x+u-v-w)-\psi_\calGC(v-w))\\
&\qquad+\frac{\Psi_{\calGC,\lambda}(u,v|x)}{w-u}(-\psi_\calGC(1+u-v)-\psi_\calGC(x+v)+\psi_\calGC(1-x+u-v-w)+\psi_\calGC(v-w))\\
&\Psi_{\calGC,\chi}(u,v,w|x)\\*
&=\frac{\Psi_{\calGC,\chi}(u,w|x)}{v-u}(\psi_\calGC(u-w)+\psi_\calGC(x+v)-\psi_\calGC(x+u)-\psi_\calGC(v-w))\\
&\qquad+\frac{\Psi_{\calGC,\chi}(u,v|x)}{w-u}(-\psi_\calGC(1+u-v)-\psi_\calGC(1-x-w)+\psi_\calGC(x+u)+\psi_\calGC(v-w)).
\end{align*}
\end{Thm}
For each integer $k$ greater than or equal to $2$, define
\begin{align*}
Z_{\calGC}(k)&:=-[z^{k-1}]\psi_{\calGC}(1-z)\\
Z_{\od,\calGC}(k)&:=-[z^{k-1}]\psi_{\calGC}\left(\frac 12-z\right).
\end{align*}
Denote their respective $N$th components by
\[
Z_{\calGC,N}(k),\quad Z_{\od,\calGC,N}(k).
\]
Since $Z_{\od,\calGC,N}(k)$ is undefined for even $N$, we take $Z_{\od,\calGC}(k)$ to be the family of values $Z_{\od,\calGC,N}(k)$ indexed only by positive odd integers $N$. For each positive odd integer $N$, put
\[
c_N:=\frac{Z_{\calGC,N}(3)}{\zeta_{\calGC,N}(2)}
\]
and define
\begin{align*}
\psi_{\calGC,N}^{(0)}(z)&:=\psi_{\calGC,N}(1+z)+c_N(1-N\pi z\cot N\pi z)\\
\psi_{\calGC,N}^{(1)}(z)&:=\psi_{\calGC,N}\left(\frac12+z\right)+c_NN\pi z\tan N\pi z.
\end{align*}
We denote the corresponding families by
\[
\psi_{\calGC}^{(0)}(z):=(\psi_{\calGC,N}^{(0)}(z))_N,\qquad
\psi_{\calGC}^{(1)}(z):=(\psi_{\calGC,N}^{(1)}(z))_N.
\]
For each integer $k$ greater than or equal to $2$, define
\begin{align*}
\widetilde{Z}_{\calGC}(k)&:=-[z^{k-1}]\psi_{\calGC}^{(0)}(-z)\\
\widetilde{Z}_{\od,\calGC}(k)&:=-[z^{k-1}]\psi_{\calGC}^{(1)}(-z).
\end{align*}
It follows from the definitions that for even $k$ we have
\begin{align*}
\widetilde{Z}_{\calGC}(k)&=Z_{\calGC}(k)\\
\widetilde{Z}_{\od,\calGC}(k)&=Z_{\od,\calGC}(k)
\end{align*}
and for odd $k$ we have
\begin{align*}
\widetilde{Z}_{\calGC}(k)&=Z_{\calGC}(k)-\frac{\zeta_{\calGC}(k-1)}{\zeta_\calGC(2)}Z_{\calGC}(3)\\
\widetilde{Z}_{\od,\calGC}(k)&=Z_{\od,\calGC}(k)-(2^{k-1}-1)\frac{\zeta_{\calGC}(k-1)}{\zeta_\calGC(2)}Z_{\calGC}(3).
\end{align*}

\begin{Prop}\label{prop:ga_z}
Let $f\in\{\xi,\lambda,\chi\}$. The following assertions hold.
\begin{enumerate}[(i)]
\item The identities in Theorem~\ref{thm:1var_cycl_i-adm} with $x=\frac12$ remain valid if, on the right-hand sides, we replace
\[
\psi_\calGC(z),\quad \psi_\calGC(1+z),\quad \psi_\calGC\left(\frac12+z\right)
\]
by
\[
\psi_{\calGC}^{(0)}(z)-\frac1z,\quad \psi_{\calGC}^{(0)}(z),\quad \psi_{\calGC}^{(1)}(z),
\]
respectively.
\item For every positive even integer $k$, we have
\begin{align*}
Z_{\calGC}(k)&=\frac 12\zeta_\calGC(k)\\
Z_{\od,\calGC}(k)&=\frac{2^k-1}2\zeta_\calGC(k).
\end{align*}
\item For every integer $k\geq 2$, we have
\[
\widetilde{Z}_{\calGC}(k),\quad \widetilde{Z}_{\od,\calGC}(k)\in\calZ_{\calGC,k}^f.
\]
\end{enumerate}
\end{Prop}

\begin{proof}
We first prove (i). Taking $t=0,w=uv,x=\frac12$ in Theorem~\ref{thm:1var_cycl_t-ohno-zagier}~(i), we obtain
\begin{align*}
\Psi_{\calGC,\xi}\left(u,v\bigg|\frac12\right)&=\frac{u\tan \varpi (u-v)}{(u-v)\tan \varpi u}\\
\Psi_{\calGC,\lambda}\left(u,v\bigg|\frac12\right)&=\frac{u\sin \varpi (u-v)\cos \varpi v}{(u-v)\sin \varpi u}\\
\Psi_{\calGC,\chi}\left(u,v\bigg|\frac12\right)&=\frac{u\sin \varpi (u-v)}{(u-v)\sin \varpi u\cos \varpi v}.
\end{align*}
For $f=\xi$, the trigonometric addition formulas give
\begin{align*}
&\tan \varpi (u-w)\big((u-w)\cot \varpi (u-w)-(v-w)\cot \varpi (v-w)-(u-v)\tan \varpi (u-v)\big)\\
&=\frac{(2u-v-w)\cos \varpi (2u-v-w)-(v-w)\cot \varpi (v-w)\sin \varpi (2u-v-w)}{2\cos \varpi (u-v)\cos \varpi (u-w)}.
\end{align*}
The right-hand side is symmetric in $v,w$. Hence the corrections to the two terms on the right-hand side of the first identity in Theorem~\ref{thm:1var_cycl_i-adm} cancel. Next, for $f=\lambda$, the addition formulas give
\begin{align*}
&\sin \varpi (u-w)\cos \varpi w\big((u-w)\cot \varpi (u-w)-(v-w)\cot \varpi (v-w)\\
&\qquad{}+(u-v-w)\tan \varpi (u-v-w)-w\tan \varpi w\big)\\
&=\frac{(u-v-w)\cos \varpi v\cos \varpi w}{\cos \varpi (u-v-w)}+\frac{v+w}2\cos \varpi u\\
&\qquad{}-\frac{v-w}2\cot \varpi (v-w)\sin \varpi u-\frac{(v-w)\sin \varpi (u-v-w)}{2\sin \varpi (v-w)}.
\end{align*}
Again the right-hand side is symmetric in $v,w$, so the same argument applies. Finally, for $f=\chi$, the addition formulas give
\begin{align*}
&\sin \varpi (u-w)\cos \varpi v\big((u-w)\cot \varpi (u-w)-(v-w)\cot \varpi (v-w)+u\tan \varpi u-v\tan \varpi v\big)\\
&=\frac{u\cos \varpi v\cos \varpi w}{\cos \varpi u}-\frac{v+w}2\cos \varpi (u-v-w)-\frac{v-w}2\cot \varpi (v-w)\sin \varpi (u-v-w)-\frac{(v-w)\sin \varpi u}{2\sin \varpi (v-w)}.
\end{align*}
The same argument applies since the right-hand side is symmetric in $v,w$.

We next prove (ii). Since both correction terms are even functions, taking the limit in Proposition~\ref{prop:cycl_digamma} as $\tau\to i\infty$ gives
\begin{align*}
\psi_{\calGC}^{(0)}(z)-\psi_{\calGC}^{(0)}(-z)&=\psi_{\calGC}(1+z)-\psi_{\calGC}(1-z)=\frac1z-\varpi\cot\varpi z\\
\psi_{\calGC}^{(1)}(z)-\psi_{\calGC}^{(1)}(-z)&=\psi_{\calGC}\left(\frac12+z\right)-\psi_{\calGC}\left(\frac12-z\right)=\varpi\tan\varpi z.
\end{align*}
Thus
\begin{align*}
2\sum_{m=1}^\infty \widetilde{Z}_{\calGC}(2m)z^{2m-1}
&=\frac1z-\varpi\cot\varpi z=\sum_{m=1}^\infty\zeta_{\calGC}(2m)z^{2m-1}\\
2\sum_{m=1}^\infty \widetilde{Z}_{\od,\calGC}(2m)z^{2m-1}
&=\varpi\tan\varpi z=\sum_{m=1}^\infty(2^{2m}-1)\zeta_{\calGC}(2m)z^{2m-1}.
\end{align*}
Comparing coefficients on both sides gives the desired identities.

Finally, we prove (iii). The proof of (i) gives
\[
\xi_{\calGC}(2)=-\frac23\varpi^2,\qquad \lambda_{\calGC}(2)=\chi_{\calGC}(2)=\frac13\varpi^2
\]
and, for every nonnegative integer $m$,
\[
[v^{2m}]\Psi_{\calGC,f}\left(0,v\bigg|\frac12\right)\in\QQ f_{\calGC}(2)^m,\qquad [v^{2m+1}]\Psi_{\calGC,f}\left(0,v\bigg|\frac12\right)=0.
\]
For even $k$, the assertion follows from (ii) and Proposition~\ref{prop:1var_cycl_harmonic}, which give
\[
\widetilde{Z}_{\calGC}(k),\widetilde{Z}_{\od,\calGC}(k)\in\QQ f_{\calGC}(2)^{\frac k2}\subset\calZ_{\calGC,k}^f.
\]
For odd $k\geq3$ we argue by induction on $k$. When $k=3$, we have $\widetilde{Z}_{\calGC}(3)=0$ by definition. Using (i), we set $u=v=0,x=\frac12$ in Theorem~\ref{thm:1var_cycl_i-adm} and compare the coefficients of $w$ on both sides to obtain
\[
\widetilde{Z}_{\od,\calGC}(3)=f_{\calGC}(2,1).
\]

Suppose that $k\geq5$ and that the assertion holds for all weights less than $k$. Using (i), we set $u=0,x=\frac12$ in Theorem~\ref{thm:1var_cycl_i-adm}. In the homogeneous part of degree $k-2$ on the right-hand side, consider the terms arising from the positive-degree components of the two-variable generating functions. By the induction hypothesis and Proposition~\ref{prop:1var_cycl_harmonic}, all coefficients of these terms belong to $f_{\calGC}(2)\calZ_{\calGC,k-2}^f$. In what follows we work modulo $f_{\calGC}(2)\calZ_{\calGC,k-2}^f$.

First suppose that $f\in\{\xi,\chi\}$. The contribution of the constant terms of the two-variable generating functions to the homogeneous part of degree $k-2$ is
\begin{align*}
&\left(\frac{(v-w)^{k-1}-w^{k-1}}v+\frac{v^{k-1}-(v-w)^{k-1}}w\right)\widetilde{Z}_{\calGC}(k)+(w^{k-2}-v^{k-2})\widetilde{Z}_{\od,\calGC}(k).
\end{align*}
Comparing the coefficients of $w^{k-2},vw^{k-3}$ on both sides, we obtain
\begin{align*}
f_{\calGC}(2,\{1\}^{k-2})&\equiv-k\widetilde{Z}_{\calGC}(k)+\widetilde{Z}_{\od,\calGC}(k)\\
f_{\calGC}(1,2,\{1\}^{k-3})&\equiv\binom{k}{2}\widetilde{Z}_{\calGC}(k).
\end{align*}
Thus $\widetilde{Z}_{\calGC}(k),\widetilde{Z}_{\od,\calGC}(k)\in\calZ_{\calGC,k}^f$.

Now suppose that $f=\lambda$. The contribution of the constant terms of the two-variable generating functions to the homogeneous part of degree $k-2$ is
\begin{align*}
&\left(\frac{(v-w)^{k-1}-w^{k-1}}v+\frac{v^{k-1}-(v-w)^{k-1}}w\right)\widetilde{Z}_{\calGC}(k)\\
&\qquad{}+\left(\frac{(v+w)^{k-1}-w^{k-1}}v+\frac{v^{k-1}-(v+w)^{k-1}}w\right)\widetilde{Z}_{\od,\calGC}(k).
\end{align*}
Again comparing the coefficients of $w^{k-2},vw^{k-3}$ on both sides, we obtain
\begin{align*}
\lambda_{\calGC}(2,\{1\}^{k-2})&\equiv-k\widetilde{Z}_{\calGC}(k)+(k-2)\widetilde{Z}_{\od,\calGC}(k)\\
\lambda_{\calGC}(1,2,\{1\}^{k-3})&\equiv\binom{k}{2}\widetilde{Z}_{\calGC}(k)+\frac{(k-1)(k-4)}2\widetilde{Z}_{\od,\calGC}(k).
\end{align*}
Combining these congruences gives
\[
\frac{k-1}2\lambda_{\calGC}(2,\{1\}^{k-2})+\lambda_{\calGC}(1,2,\{1\}^{k-3})\equiv(k-1)(k-3)\widetilde{Z}_{\od,\calGC}(k),
\]
from which we deduce $\widetilde{Z}_{\calGC}(k),\widetilde{Z}_{\od,\calGC}(k)\in\calZ_{\calGC,k}^\lambda$. This completes the induction.
\end{proof}

Let $f\in\{\xi,\lambda,\chi\}$. For an integer $k\geq 2$, define
\begin{align*}
Z_{\calGA}(k)&:=\widetilde{Z}_{\calGC}(k)\pmod{f_{\calGC}(2)\calZ_{\calGC,k-2}^f}\\
Z_{\od,\calGA}(k)&:=\widetilde{Z}_{\od,\calGC}(k)\pmod{f_{\calGC}(2)\calZ_{\calGC,k-2}^f}.
\end{align*}
By Proposition~\ref{prop:ga_z}~(ii), for every positive even integer $k$ we have
\[
Z_{\calGA}(k)=Z_{\od,\calGA}(k)=0.
\]
The coefficient of $Z_{\calGA}(k)$ in each of the following identities
agrees with the corresponding coefficient in the sum formulas of
Saito--Wakabayashi~\cite[Theorem~1.4]{sw} for finite multiple zeta values
and Murahara~\cite[Theorem~1.2]{mu2} for symmetric multiple zeta values.
\begin{Thm}[$i$-admissible sum formula]\label{thm:ga_i-adm}
For all positive integers $1\leq i\leq r<k$, we have
\begin{align*}
\sum_{\bk\in I_i(k,r)}\xi_{\calGA}(\bk)&=\left((-1)^{r-i}\binom{k-1}{r-i}-(-1)^{i-1}\binom{k-1}{i-1}\right)Z_{\calGA}(k)\\
&\qquad{}+(-1)^r\binom{k-2}{r-1}(\delta_{i,1}-\delta_{i,r})Z_{\od,\calGA}(k),\\
\sum_{\bk\in I_i(k,r)}\lambda_{\calGA}(\bk)&=\left((-1)^{r-i}\binom{k-1}{r-i}-(-1)^{i-1}\binom{k-1}{i-1}\right)Z_{\calGA}(k)\\
&\qquad+(-1)^{r-1}\left(\binom{k-1}{i-1}\binom{k-i-1}{r-i}-\binom{k-1}{r-i}\binom{k-r+i-2}{i-1}\right)Z_{\od,\calGA}(k),\\
\sum_{\bk\in I_i(k,r)}\chi_{\calGA}(\bk)&=\left((-1)^{r-i}\binom{k-1}{r-i}-(-1)^{i-1}\binom{k-1}{i-1}\right)Z_{\calGA}(k)+(\delta_{i,1}-\delta_{i,r})Z_{\od,\calGA}(k).
\end{align*}
\end{Thm}

\begin{proof}
Set $x=\frac12$ in Theorem~\ref{thm:1var_cycl_i-adm}. By Theorem~\ref{thm:1var_cycl_t-ohno-zagier}~(i), for $f\in\{\xi,\lambda,\chi\}$ we have
\[
\Psi_{\calGC,f}\left(u,v\bigg|\frac12\right)\equiv1.
\]
Moreover, the definitions and Proposition~\ref{prop:ga_z}~(ii) give
\begin{align*}
\psi_{\calGC}^{(0)}(z)-\psi_{\calGC}^{(0)}(0)&\equiv-\sum_{k=2}^\infty Z_{\calGA}(k)z^{k-1}\\
\psi_{\calGC}^{(1)}(z)-\psi_{\calGC}^{(1)}(0)&\equiv-\sum_{k=2}^\infty Z_{\od,\calGA}(k)z^{k-1}.
\end{align*}
Applying Proposition~\ref{prop:ga_z}~(i) and comparing the coefficients of $u^{k-r-1}v^{i-1}w^{r-i}$ on both sides, we obtain the desired identities by the same argument as in our earlier work~\cite[Theorem~8.19]{ma3}.
\end{proof}

\subsection{Symmetric block transform}\label{subsec:1var_cycl_sym_block_transform}

For $A_1,\dots,A_n$, which need not commute, we use the convention
\[
\prod_{i=1}^nA_i:=A_1\cdots A_n.
\]
Given an admissible index $\bk$ of the form
\[
\bk=(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1),\qquad a_1,\dots,a_s,b_1,\dots,b_s\geq 1,
\]
we define its symmetric block transform by
\begin{align*}
\widehat{\rho}(\bk):=(-1)^{a_1+\cdots+a_s}\prod_{i=1}^sY(2X+Y)^{a_i-1}Y(2X+Y)^{b_i-1}.
\end{align*}
We introduced this transform in our earlier work~\cite[Section~8.6]{ma3}. An admissible mould is a map whose domain is the set of all admissible indices. For an admissible mould $f$ and an index $\bk$, define
\[
\sym(f)(\bk):=\frac 12f(\widehat{\rho}^{-1}((1+\phi)(\bk))).
\]
This is well defined since $\widehat{\rho}$ induces a linear isomorphism from $\QQ\oplus Y\mathfrak{H}X$ onto $(1+\phi)(\QQ+Y\mathfrak{H})$.

Using this transform, for an admissible index $\bk$ we define
\begin{align*}
\zeta_{\rot,\calGC}^\diamondsuit(\bk):=\lambda_{\calGC}(\widehat{\rho}(\bk)).
\end{align*}
We also set $\lambda_{\rot,\calGC}:=\sym(\zeta_{\calGC}^{\diamondsuit})$. For a nonnegative integer $k$, define
\begin{align*}
\calZ_{\rot,\calGC,k}^{\diamondsuit}&:=\mathrm{span}_\QQ\{\zeta_{\rot,\calGC}^{\diamondsuit}(\bk);\bk\in I_0(k)\}\\
\calZ_{\rot,\calGC,k}^{\lambda}&:=\mathrm{span}_\QQ\{\lambda_{\rot,\calGC}(\bk);\bk\in I(k)\}
\end{align*}
and form the formal direct sums
\begin{align*}
\calZ_{\rot,\calGC}^{\diamondsuit}:=\bigoplus_{0\leq k}\calZ_{\rot,\calGC,k}^{\diamondsuit},\quad \calZ_{\rot,\calGC}^{\lambda}:=\bigoplus_{0\leq k}\calZ_{\rot,\calGC,k}^{\lambda}.
\end{align*}

\begin{Conj}
We conjecture the following.
\begin{enumerate}[(i)]
\item The assignment given for each admissible index $\bk$ by
\[
\zeta_{\calGC}^\diamondsuit(\bk)\mapsto \zeta_{\rot,\calGC}^\diamondsuit(\bk)
\]
induces a well-defined isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calGC}^\diamondsuit\simeq \calZ_{\rot,\calGC}^\diamondsuit.
\]
\item The assignment given for each index $\bk$ by
\[
\lambda_{\calGC}(\bk)\mapsto \lambda_{\rot,\calGC}(\bk)
\]
induces a well-defined isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calGC}^\lambda\simeq\calZ_{\rot, \calGC}^\lambda.
\]
\end{enumerate}
\end{Conj}

\subsection{Special value formulas}\label{subsec:cycl_special_value}

\begin{Prop}\label{prop:cycl_sgn_z}
For every odd integer $k$ greater than or equal to $3$, we have
\begin{align*}
Z_{\od,\calGC}(k)&=(2^{k-1}-1)Z_{\calGC}(k)+2^{k-2}\zeta_{\sgn,\calGC}(k).
\end{align*}
In particular, for $f\in\{\xi,\lambda,\chi\}$ we have
\[
\zeta_{\sgn,\calGC}(k)\in\calZ_{\calGC,k}^f.
\]
\end{Prop}

\begin{proof}
Fix a positive odd integer $N$. The duplication formula for the digamma function and the identity $\cot x-\tan x=2\cot 2x$ give
\begin{align*}
\psi_{\calGC,N}(1-z)+\psi_{\calGC,N}\left(\frac12-z\right)
&=2\psi(1-2z)-2\ln 2-\frac{2\pi}{N}\sum_{j=1}^{N-1}j\cot\pi\left(1-2z-\frac{2j}{N}\right)\\
&=\psi_{\calGC,N}(1-2z)+\psi(1-2z)-2\ln 2
-\pi\sum_{\substack{1\leq j<N\\j:\mathrm{odd}}}\cot\pi\left(1-2z-\frac jN\right).
\end{align*}
In the last equality we used the fact that $N$ is odd. Indeed, for $j,l$ satisfying $2j\equiv l\pmod N$ and $1\leq j,l<N$, we have $2j=l$ if $l$ is even and $2j=l+N$ if it is odd. For an odd integer $k$ greater than or equal to $3$, comparing the coefficients of $z^{k-1}$ on both sides gives
\begin{align*}
Z_{\calGC,N}(k)+Z_{\od,\calGC,N}(k)
&=2^{k-1}Z_{\calGC,N}(k)+2^{k-1}\left(\zeta(k)+\sum_{\substack{1\leq j<N\\j:\mathrm{odd}}}\sum_{n\in\ZZ}\frac1{(n-\frac jN)^k}\right).
\end{align*}
On the other hand, since $N,k$ are both odd, we have
\begin{align*}
\zeta_{\sgn,\calGC,N}(k)
&=2\zeta(k)+\sum_{m=1}^{N-1}(-1)^m\sum_{n\in\ZZ}\frac1{(n+\frac mN)^k}\\
&=2\zeta(k)+2\sum_{\substack{1\leq m<N\\m:\mathrm{even}}}\sum_{n\in\ZZ}\frac1{(n+\frac mN)^k}\\
&=2\left(\zeta(k)+\sum_{\substack{1\leq j<N\\j:\mathrm{odd}}}\sum_{n\in\ZZ}\frac1{(n-\frac jN)^k}\right).
\end{align*}
Combining these identities for each $N$ and collecting the results, we obtain the desired identity. By definition, the identity remains valid when we replace $Z_{\calGC},Z_{\od,\calGC}$ by $\widetilde{Z}_{\calGC},\widetilde{Z}_{\od,\calGC}$, respectively. The last assertion therefore follows from Proposition~\ref{prop:ga_z}~(iii).
\end{proof}

For $f\in\{\xi,\lambda,\chi\}$ and an integer $k$ greater than or equal to $2$, put
\[
\zeta_{\sgn,\calGA}(k):=(\zeta_{\sgn,\calGC}(k)\bmod f_{\calGC}(2)\calZ_{\calGC,k-2}^f).
\]

For the index $(\{1\}^n,2,\{1\}^m)$,
Hessami Pilehrood--Hessami Pilehrood--Tauraso~\cite[Theorem~4.5]{hphpt}
and Ono--Sakurada--Seki~\cite[Theorem~3.8]{oss} gave explicit formulas for
finite and symmetric multiple zeta values, respectively.
In the last two formulas below, the coefficient of $Z_{\calGA}(k)$
is the same signed binomial coefficient as in their formulas.
\begin{Thm}\label{thm:cycl_1-2-1}
For nonnegative integers $n,m$, put $k:=n+m+2$. Then
\begin{align*}
&\xi_{\calGC}(\{1\}^n,2,\{1\}^m)\\*
&=\xi_{\calGC}(\{1\}^n)Z_{\od,\calGC}(m+2)-\xi_{\calGC}(\{1\}^m)Z_{\od,\calGC}(n+2)-\xi_{\calGC}(\{1\}^k)\\
&\qquad-(-1)^n\sum_{j=0}^{\lfloor\frac k2\rfloor-1}\xi_{\calGC}(\{1\}^{2j})
\left(\binom{k-2j-1}{n+1}+\binom{k-2j-1}{m+1}\right)Z_{\calGC}(k-2j)\\
&\lambda_{\calGC}(\{1\}^n,2,\{1\}^m)\\*
&=\sum_{j=0}^{\lfloor\frac k2\rfloor-1}\lambda_{\calGC}(\{1\}^{2j})
\left(\binom{k-2j-1}{n+1}-\binom{k-2j-1}{m+1}\right)Z_{\od,\calGC}(k-2j)\\
&\qquad-(-1)^n\sum_{j=0}^{\lfloor\frac k2\rfloor-1}\lambda_{\calGC}(\{1\}^{2j})
\left(\binom{k-2j-1}{n+1}+\binom{k-2j-1}{m+1}\right)Z_{\calGC}(k-2j)-\lambda_{\calGC}(\{1\}^k)\\
&\chi_{\calGC}(\{1\}^n,2,\{1\}^m)\\*
&=\chi_{\calGC}(\{1\}^n)Z_{\od,\calGC}(m+2)+(-1)^n\chi_{\calGC}(\{1\}^m)Z_{\od,\calGC}(n+2)-\chi_{\calGC}(\{1\}^k)\\
&\qquad-(-1)^n\sum_{j=0}^{\lfloor\frac k2\rfloor-1}\chi_{\calGC}(\{1\}^{2j})
\left(\binom{k-2j-1}{n+1}+\binom{k-2j-1}{m+1}\right)Z_{\calGC}(k-2j).
\end{align*}
In particular,
\begin{align*}
\xi_{\calGA}(\{1\}^n,2,\{1\}^m)
&=\chi_{\calGA}(\{1\}^n,2,\{1\}^m)\\
&=(-1)^m\binom{k}{n+1}Z_{\calGA}(k)+(\delta_{n,0}-\delta_{m,0})Z_{\od,\calGA}(k)\\
\lambda_{\calGA}(\{1\}^n,2,\{1\}^m)
&=(-1)^m\binom{k}{n+1}Z_{\calGA}(k)+\left(\binom{k-1}{n+1}-\binom{k-1}n\right)Z_{\od,\calGA}(k).
\end{align*}
\end{Thm}

\begin{proof}
For $f\in\{\xi,\lambda,\chi\}$, set
\[
F_f(v):=\Psi_{\calGC,f}\left(0,v\bigg|\frac12\right)=\sum_{n=0}^\infty f_{\calGC}(\{1\}^n)v^n.
\]
By the reversal formula, $F_f(v)$ is an even function. Also put
\[
A(v):=\sum_{l=2}^\infty Z_{\calGC}(l)v^{l-1},\qquad B(v):=\sum_{l=2}^\infty Z_{\od,\calGC}(l)v^{l-1}.
\]
Taking $u=0,x=\frac12$ in Theorem~\ref{thm:1var_cycl_i-adm}, we obtain
\begin{align*}
&\sum_{n,m\geq0}f_{\calGC}(\{1\}^n,2,\{1\}^m)v^nw^m\\*
&=\frac{F_f(w)-F_f(v)}{w(v-w)}+\frac{F_f(w)}v\big(A(w-v)-A(w)\big)+\frac{F_f(v)}w\big(A(v)-A(w-v)\big)+R_f(v,w),
\end{align*}
where
\begin{align*}
R_\xi(v,w)&:=\frac{F_\xi(v)}wB(w)-\frac{F_\xi(w)}vB(v)\\
R_\lambda(v,w)&:=\frac{F_\lambda(w)}v\big(B(v+w)-B(w)\big)+\frac{F_\lambda(v)}w\big(B(-v)-B(v+w)\big)\\
R_\chi(v,w)&:=\frac{F_\chi(v)}wB(w)-\frac{F_\chi(w)}vB(-v).
\end{align*}
For $k=n+m+2$, we have
\[
[v^nw^m]\frac{F_f(w)-F_f(v)}{w(v-w)}=-f_{\calGC}(\{1\}^k)
\]
and, by the binomial theorem,
\begin{align*}
&[v^nw^m]\left(\frac{F_f(w)}v\big(A(w-v)-A(w)\big)+\frac{F_f(v)}w\big(A(v)-A(w-v)\big)\right)\\
&=-(-1)^n\sum_{j=0}^{\lfloor\frac k2\rfloor-1}f_{\calGC}(\{1\}^{2j})
\left(\binom{k-2j-1}{n+1}+\binom{k-2j-1}{m+1}\right)Z_{\calGC}(k-2j).
\end{align*}
Similarly,
\begin{align*}
[v^nw^m]R_\xi(v,w)
&=\xi_{\calGC}(\{1\}^n)Z_{\od,\calGC}(m+2)-\xi_{\calGC}(\{1\}^m)Z_{\od,\calGC}(n+2)\\
[v^nw^m]R_\lambda(v,w)
&=\sum_{j=0}^{\lfloor\frac k2\rfloor-1}\lambda_{\calGC}(\{1\}^{2j})
\left(\binom{k-2j-1}{n+1}-\binom{k-2j-1}{m+1}\right)Z_{\od,\calGC}(k-2j)\\
[v^nw^m]R_\chi(v,w)
&=\chi_{\calGC}(\{1\}^n)Z_{\od,\calGC}(m+2)+(-1)^n\chi_{\calGC}(\{1\}^m)Z_{\od,\calGC}(n+2).
\end{align*}
Combining these identities gives the first three formulas. The last two follow by taking $r=k-1,i=n+1$ in Theorem~\ref{thm:ga_i-adm}.
\end{proof}

Hessami Pilehrood--Hessami Pilehrood--Tauraso~\cite[Theorems~4.1 and 4.2]{hphpt} gave explicit formulas in terms of Bernoulli numbers for the finite multiple zeta values at the indices
\[
(\{2\}^n,3,\{2\}^m),\quad(\{2\}^n,1,\{2\}^m).
\]
Ono--Sakurada--Seki~\cite[Theorems~3.10 and~3.11]{oss} proved the
corresponding formulas for symmetric multiple zeta values.
\Needspace{10\baselineskip}
We conjecture the following analogues.
\begin{Conj}[Zagier-type formulas]\label{conj:cycl_zagier}
The following assertions hold.
\begin{enumerate}[(i)]
\item For nonnegative integers $n,m$, put $k:=n+m+1$. Then
\begin{align*}
&\xi_{\calGC}(\{2\}^n,3,\{2\}^m)\\*
&=2\sum_{j=1}^k(-1)^j\xi_{\calGC}(\{2\}^{k-j})
\Bigg(\left(\binom{2j}{2n+2}-\binom{2j}{2m+2}\right)Z_{\calGC}(2j+1)\\
&\qquad\qquad\qquad{}+(\delta_{j,m+1}-\delta_{j,n+1})Z_{\od,\calGC}(2j+1)\Bigg)\\
&\lambda_{\calGC}(\{2\}^n,3,\{2\}^m)\\*
&=\chi_{\calGC}(\{2\}^n,3,\{2\}^m)\\
&=2\sum_{j=1}^k(-1)^j\lambda_{\calGC}(\{2\}^{k-j})
\left(\binom{2j}{2n+2}-\binom{2j}{2m+2}\right)Z_{\calGC}(2j+1).
\end{align*}
In particular,
\begin{align*}
&\xi_{\calGA}(\{2\}^n,3,\{2\}^m)\\*
&=2(-1)^k\left(\binom{2k}{2n+2}-\binom{2k}{2m+2}\right)Z_{\calGA}(2k+1)+2(-1)^k(\delta_{n,0}-\delta_{m,0})Z_{\od,\calGA}(2k+1)\\
&\lambda_{\calGA}(\{2\}^n,3,\{2\}^m)\\*
&=\chi_{\calGA}(\{2\}^n,3,\{2\}^m)\\
&=2(-1)^k\left(\binom{2k}{2n+2}-\binom{2k}{2m+2}\right)Z_{\calGA}(2k+1).
\end{align*}
\item Let $f\in\{\xi,\lambda,\chi\}$. For nonnegative integers $n,m$ with $n+m\geq1$, put $k:=n+m$. Then
\begin{align*}
f_{\calGC}(\{2\}^n,1,\{2\}^m)&=\sum_{j=1}^k(-1)^jf_{\calGC}(\{2\}^{k-j})
\left(\binom{2j}{2n+1}-\binom{2j}{2m+1}\right)\zeta_{\sgn,\calGC}(2j+1).
\end{align*}
In particular,
\begin{align*}
f_{\calGA}(\{2\}^n,1,\{2\}^m)&=(-1)^k\left(\binom{2k}{2n+1}-\binom{2k}{2m+1}\right)\zeta_{\sgn,\calGA}(2k+1).
\end{align*}
\end{enumerate}
\end{Conj}
For repeated arguments, Hoffman~\cite[Eq.~(15)]{ho3} proved that finite
multiple zeta values and their star versions vanish. For evaluations
of refined symmetric multiple zeta values at the same indices, see
Bachmann--Takeyama--Tasaka~\cite[Corollary~4.1]{btt2}.
\begin{Prop}\label{prop:cycl_same}
Let $N$ be a positive odd integer and let $k,n$ be positive integers. The following assertions hold.
\begin{enumerate}[(i)]
\item If $k$ is even, then
\begin{align*}
\xi_{\calGC,N}(\{k\}^n)&=N^{kn}\sum_{j=0}^n\xi(\{k\}^j)\xi(\{k\}^{n-j})\\
\lambda_{\calGC,N}(\{k\}^n)=\chi_{\calGC,N}(\{k\}^n)&=N^{kn}\sum_{j=0}^n\zeta(\{k\}^j)\zeta(\{k\}^{n-j}).
\end{align*}
These identities remain valid when every mould on both sides is replaced by its star version.
\item If $k$ is odd, then
\begin{align*}
\xi_{\calGC,N}(\{k\}^{2n})&=(-1)^nN^{2kn}\xi(\{2k\}^n)\\
\xi_{\calGC,N}^\star(\{k\}^{2n})&=N^{2kn}\xi^\star(\{2k\}^n).
\end{align*}
Moreover, if $k$ is odd and at least $3$, then
\begin{align*}
\lambda_{\calGC,N}(\{k\}^{2n})=\chi_{\calGC,N}(\{k\}^{2n})&=(-1)^nN^{2kn}\zeta(\{2k\}^n)\\
\lambda_{\calGC,N}^\star(\{k\}^{2n})=\chi_{\calGC,N}^\star(\{k\}^{2n})&=N^{2kn}\zeta^\star(\{2k\}^n),
\end{align*}
whereas for $k=1$ we have
\begin{align*}
\lambda_{\calGC,N}(\{1\}^{2n})&=\frac{(-1)^n(2N\pi)^{2n}}{(2n+1)!}\\
\chi_{\calGC,N}(\{1\}^{2n})&=(-1)^nN^{2n}\xi(\{2\}^n)\\
\lambda_{\calGC,N}^\star(\{1\}^{2n})&=N^{2n}\xi^\star(\{2\}^n)\\
\chi_{\calGC,N}^\star(\{1\}^{2n})&=(2N)^{2n}\zeta^\star(\{2\}^n).
\end{align*}
Furthermore, for every positive odd integer $k$ and every $f\in\{\xi,\lambda,\chi\}$, we have
\[
f_{\calGC,N}(\{k\}^{2n-1})=f_{\calGC,N}^\star(\{k\}^{2n-1})=0.
\]
\end{enumerate}
\end{Prop}

\begin{proof}
Let $(f,g)\in\{(\xi,\xi),(\lambda,\zeta),(\chi,\zeta)\}$. For every positive integer $m$, the definitions and Proposition~\ref{prop:1var_cycl_reverse} give
\begin{align*}
f_{\calGC,N}(m)=\begin{cases}
2N^mg(m),&m:\mathrm{even}\\
0,&m:\mathrm{odd}
\end{cases}.
\end{align*}
Moreover, if $k\geq2$ or $f=\xi$, the identity of Ihara--Kaneko--Zagier~\cite[Eq.~(4.6)]{ikz} and Proposition~\ref{prop:1var_cycl_harmonic} give
\begin{align*}
\sum_{n=0}^\infty f_{\calGC,N}(\{k\}^n)t^n
&=\exp\left(\sum_{m=1}^\infty\frac{(-1)^{m-1}}m f_{\calGC,N}(km)t^m\right)\\
\sum_{n=0}^\infty f_{\calGC,N}^\star(\{k\}^n)t^n
&=\exp\left(\sum_{m=1}^\infty\frac1m f_{\calGC,N}(km)t^m\right).
\end{align*}

First suppose that $k$ is even. Then
\begin{align*}
\sum_{n=0}^\infty f_{\calGC,N}(\{k\}^n)t^n
&=\exp\left(2\sum_{m=1}^\infty\frac{(-1)^{m-1}}m g(km)(N^kt)^m\right)
=\left(\sum_{n=0}^\infty g(\{k\}^n)(N^kt)^n\right)^2\\
\sum_{n=0}^\infty f_{\calGC,N}^\star(\{k\}^n)t^n
&=\exp\left(2\sum_{m=1}^\infty\frac1m g(km)(N^kt)^m\right)
=\left(\sum_{n=0}^\infty g^\star(\{k\}^n)(N^kt)^n\right)^2.
\end{align*}
Comparing the coefficients of $t^n$ on both sides proves (i).

Now suppose that $k$ is odd and that either $k\geq3$ or $f=\xi$. Then
\begin{align*}
\sum_{n=0}^\infty f_{\calGC,N}(\{k\}^n)t^n
&=\exp\left(-\sum_{m=1}^\infty\frac1m g(2km)(N^kt)^{2m}\right)
=\sum_{n=0}^\infty(-1)^ng(\{2k\}^n)(N^kt)^{2n}\\
\sum_{n=0}^\infty f_{\calGC,N}^\star(\{k\}^n)t^n
&=\exp\left(\sum_{m=1}^\infty\frac1m g(2km)(N^kt)^{2m}\right)
=\sum_{n=0}^\infty g^\star(\{2k\}^n)(N^kt)^{2n}.
\end{align*}
Comparing the coefficients of $t^{2n}$ on both sides gives the desired identities. For the remaining case of repeated ones, the identities in the proof of Proposition~\ref{prop:ga_z} and the antipode relation give
\begin{align*}
\sum_{n=0}^\infty\lambda_{\calGC,N}(\{1\}^n)t^n
&=\left(\sum_{n=0}^\infty\chi_{\calGC,N}^\star(\{1\}^n)(-t)^n\right)^{-1}
=\frac{\sin 2N\pi t}{2N\pi t}\\
\sum_{n=0}^\infty\chi_{\calGC,N}(\{1\}^n)t^n
&=\left(\sum_{n=0}^\infty\lambda_{\calGC,N}^\star(\{1\}^n)(-t)^n\right)^{-1}
=\sum_{n=0}^\infty\xi_{\calGC,N}(\{1\}^n)t^n
=\frac{\tan N\pi t}{N\pi t}.
\end{align*}
Combining these identities with
\[
\sum_{n=0}^\infty\zeta^\star(\{2\}^n)t^{2n}=\frac{\pi t}{\sin\pi t}
\]
gives the formulas for $k=1$. The case of odd weight follows from Proposition~\ref{prop:1var_cycl_reverse}.
\end{proof}
For positive odd integers $a,b$ and a positive integer $n$,
Zhao~\cite[Theorem~3.18~(ii)]{zh2} proved that the finite multiple
zeta value at $\{a,b\}^n$ vanishes. For the corresponding evaluation
on the symmetric side, see Charlton~\cite[Corollary~3.1, $m=0$]{c4}.
\begin{Thm}\label{thm:cycl_ab}
Let $N$ be a positive odd integer. For a positive integer $n$ and positive odd integers $a,b$ with $\max\{a,b\}\geq3$, put $k:=(a+b)n$. Then
\begin{align*}
\xi_{\calGC,N}(\{a,b\}^n)&=(-1)^nN^k\xi(\{a+b\}^n)\\
\lambda_{\calGC,N}(\{a,b\}^n)=\chi_{\calGC,N}(\{a,b\}^n)&=(-1)^nN^k\zeta(\{a+b\}^n).
\end{align*}
In particular, for $f\in\{\xi,\lambda,\chi\}$ we have
\[
f_{\calGA}(\{a,b\}^n)=0.
\]
\end{Thm}

\begin{proof}
By Proposition~\ref{prop:cycl_same}~(i), for $f\in\{\xi,\lambda,\chi\}$ we have, as an identity of formal power series in $t$,
\[
\sum_{0\leq n}f_{\calGC,N}(\{a+b\}^n)t^n=\begin{cases}
\left(\sum_{0\leq n}\xi(\{a+b\}^n)(N^{a+b}t)^n\right)^2,&f=\xi\\
\left(\sum_{0\leq n}\zeta(\{a+b\}^n)(N^{a+b}t)^n\right)^2,&f\in\{\lambda,\chi\}
\end{cases}.
\]
With this identity, the argument of~\cite[Theorem~8.79]{ma3} gives the result.
\end{proof}

\begin{Thm}\label{thm:cycl_1-2-block}
Let $a,b,n$ be nonnegative integers and suppose that $k:=(a+b+4)n+a+b+2$ is even. Then
\begin{align*}
\lambda_{\calGC}(\{\{1\}^a,2,\{1\}^b,2\}^n,\{1\}^a,2,\{1\}^b)
&=\frac{(-1)^{\frac k2+1}(2\varpi)^k}{2(k+1)!(n+1)}.
\end{align*}
Moreover, for $f\in\{\xi,\lambda,\chi\}$ we have
\begin{align*}
f_{\calGA}(\{\{1\}^a,2,\{1\}^b,2\}^n,\{1\}^a,2,\{1\}^b)&=0.
\end{align*}
\end{Thm}

\begin{proof}
Combining Proposition~\ref{prop:cycl_same}~(ii) with the convention for the empty index, we obtain, for every nonnegative integer $n$,
\[
\lambda_{\calGC}(\{1\}^{2n})=\frac{(-1)^n(2\varpi)^{2n}}{(2n+1)!}.
\]
Using this identity and parts~(i) and (ii) of Corollary~\ref{cor:cycl_cyclic_analog}, we obtain the result by the same argument as in our earlier work~\cite[Theorem~8.80]{ma3}.
\end{proof}
For $r=0$ and $n+m>0$, the first inclusion below involves the same
shuffles as in the Bowman--Bradley theorem~\cite[Theorem~5.1]{bb2}.
For the finite and symmetric counterparts, see
Saito--Wakabayashi~\cite[Theorem~1.4]{sw2} and
Charlton~\cite[Corollary~3.1]{c4}, respectively.
See also Ono--Sakurada--Seki~\cite[Theorem~4.1]{oss} for a refinement.
The following conjecture generalizes the cases corresponding to $\xi,\lambda,\chi$ in our earlier conjecture~\cite[Conjecture~8.82]{ma3}.
\begin{Conj}\label{conj:cycl_bowman-bradley}
Let $f\in\{\xi,\lambda,\chi\}$. For all nonnegative integers $n,m,r$, we have
\begin{align*}
f_{\calGC}(\{1,3\}^n\ish\{2\}^m,\{2\}^r)&\in\calR_{\sgn,\calGC,4n+2m+2r}\\
f_{\calGC}((\{1,3\}^n,1)\ish\{2\}^m,\{2\}^r)&\in\calR_{\sgn,\calGC,4n+2m+2r+1}.
\end{align*}
\end{Conj}

\subsection{Algebraic structure}\label{subsec:1var_cycl_alg}

Let $f\in\{\xi,\lambda,\chi\}$. For nonnegative integers $k,d$, denote by $\calF_d\calZ_{\calGC,k}^{f,x},\calF_d\calZ_{\calGC,k}^f$ the $\QQ$-vector spaces spanned by the respective values $f_{\calGC}(\bk|x), f_\calGC(\bk)$ at indices of weight $k$ and depth at most $d$. Define
\begin{align*}
\gr_d\calZ_{\calGC,k}^{f,x}:=\calF_d\calZ_{\calGC,k}^{f,x}/\calF_{d-1}\calZ_{\calGC,k}^{f,x},\quad \gr_d\calZ_{\calGC,k}^{f}:=\calF_d\calZ_{\calGC,k}^f/\calF_{d-1}\calZ_{\calGC,k}^f,
\end{align*}
where $\calF_{-1}\calZ_{\calGC,k}^{f,x}:=\calF_{-1}\calZ_{\calGC,k}^f:=0$. We define $\gr_d\calZ_{\calGA,k}^f$ similarly. Put
\[
\OO_1(u):=\frac{u}{1-u^2}.
\]

\begin{Conj}
Define a formal power series in $u,v$ by
\[
F(u,v):=1-v+\frac{(1+\EE(u)-\OO(u))v+v(1-v)(\OO(u)(1-\EE(u)v)-u^2\SS_2(u)v^2)}{1-2\OO(u)v+\SS_2(u)v^2+\SS(u)v^2(1-v^2)}.
\]
Then the following assertions hold.
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v$, we have
\begin{align*}
\sum_{0\leq k,d}(\dim_\QQ \gr_d\calZ_{\calGC,k}^\xi)u^kv^d\\
&=F(u,v)-\frac{(1+2u^4+u^6)\OO_1(u)\SS(u)v^4(1-v)}{1-2\OO(u)v+\SS_2(u)v^2+\SS(u)v^2(1-v^2)}\\
\sum_{0\leq k,d}(\dim_\QQ \gr_d\calZ_{\calGA,k}^\xi)u^kv^d&=1-v+\frac{v(1-u^3v)-u(1-u^4)\SS(u)v^4(1-v)}{1-2\OO(u)v+\SS_2(u)v^2+\SS(u)v^2(1-v^2)}.
\end{align*}
\item For $f\in\{\lambda,\chi\}$, we have, as identities of formal power series in $u,v$,
\begin{align*}
&\sum_{0\leq k,d}(\dim_\QQ \gr_d\calZ_{\calGC,k}^f)u^kv^d\\*
&=F(u,v)-\frac{\SS(u)v^2(1-v)(u^{-1}+u+u^{-1}\OO_1(u)v(1+(1-u^2+u^4)\OO_1(u)v))}{1-2\OO(u)v+\SS_2(u)v^2+\SS(u)v^2(1-v^2)}\\
&\sum_{0\leq k,d}(\dim_\QQ \gr_d\calZ_{\calGA,k}^f)u^kv^d\\*
&=1-v+\frac{v(1-u^3v)-uv^3(1-v)(u\SS_2(u)+\SS(u)v)}{1-2\OO(u)v+\SS_2(u)v^2+\SS(u)v^2(1-v^2)}.
\end{align*}
\item For $f\in\{\xi,\lambda,\chi\}$, we have, as identities of formal power series in $u$,
\begin{align*}
\sum_{0\leq k}(\dim_\QQ \calZ_{\calGC,k}^f)u^k&=\frac 1{1-u^2}\sum_{0\leq k}(\dim_\QQ \calZ_{\calGA,k}^f)u^k=\frac{1+\EE(u)-\OO(u)}{1-2\OO(u)+\SS_2(u)}.
\end{align*}
\end{enumerate}
\end{Conj}
Part~(i) of this conjecture is consistent with the numerical data in Tables~\ref{tab:xi-gc-half-odd-dimensions-1-25} and~\ref{tab:xi-ga-computed-dimensions},
and the case $f=\lambda$ of part~(ii) is consistent with the data in Tables~\ref{tab:lambda-gc-half-odd-dimensions-1-25} and~\ref{tab:lambda-ga-computed-dimensions}. One prediction of part~(iii) is that, in each weight $k$, the dimension of $\calZ_{\calGC,k}^f$ is independent of $f\in\{\xi,\lambda,\chi\}$. We further conjecture that these three spaces coincide.
\begin{Conj}
For every nonnegative integer $k$, we have
\begin{align*}
\calZ_{\calGC,k}^{\xi}=\calZ_{\calGC,k}^{\lambda}=\calZ_{\calGC,k}^{\chi}.
\end{align*}
\end{Conj}
For the corresponding graded spaces, duality gives $\calZ_{\calGC}^{\xi}=\calZ_{\calGC}^{\chi}$. Since $\calZ_{\calGC}^{\chi}$ is closed under multiplication, the antipode relation also gives $\calZ_{\calGC}^{\lambda}\subset \calZ_{\calGC}^{\chi}$. The reverse inclusion would follow if $\calZ_{\calGC}^{\lambda}$ were closed under multiplication, but this remains open.

\section{Multiple Eisenstein series}\label{sec:eisen}

In this section we study extensions of multiple Eisenstein series to arbitrary admissible indices and to words. We first derive several relations by taking limits in the formulas of Section~\ref{sec:1var_eisen}. We then obtain the Fourier expansion and use it to derive a differentiation formula. Finally, we study the structure of the algebra of multiple Eisenstein series by means of derivations on this algebra.

\subsection{Definitions}\label{subsec:def_zeta}

For an index $\bk=(k_1,\dots,k_r)$, as $N\to\infty$ we have
\[
\zeta_N(\bk;t)=P_{\bk;t}(\ln N+\gamma)+O\left(\frac{\ln^rN}{N}\right).
\]
We denote the polynomial $P_{\bk;t}(T)$ in this expansion by $\zeta^*(\bk;t;T)$ and write
\[
\zeta^*(\bk;T):=\zeta^*(\bk;0;T),\quad\zeta(\bk;t):=\zeta^*(\bk;t;0),\quad\zeta(\bk):=\zeta^*(\bk;0).
\]
For an index $\bk=(k_1,\dots,k_r)$, we use this notation to define the regularized multitangent function by
\[
\widehat{\zeta}^*(\bk;t;T):=\sum_{i=0}^r(-1)^{k_1+\cdots+k_i}\zeta^*(k_i,\dots,k_1;-t-1;-T)\zeta(k_{i+1},\dots,k_r;t).
\]
At $T=0$ this gives the function $\widehat{\zeta}(\bk;t)$ introduced earlier, which agrees with the regularization of the multitangent function studied by Bouillot~\cite{bo}. We also write
\[
\widehat{\zeta}^{\pm}(\bk;t):=\widehat{\zeta}^*(\bk;t;\pm\pi i).
\]
For an admissible index $\bk$, define
\begin{align*}
\zeta_{\calG}(\bk;t)(\tau)&:=\sum_{\substack{0\leq j\\(\bk_0,\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq \varnothing}}\sum_{0<n_1<\cdots<n_j}\zeta(\bk_0;t)\widehat{\zeta}^-(\bk_1;t+n_1\tau)\cdots\widehat{\zeta}^-(\bk_j;t+n_j\tau)\\
\zeta_{\calG}^\natural(\bk;t)(\tau)&:=\sum_{\substack{0\leq j\\(\bk_0,\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq \varnothing}}\sum_{0<n_1<\cdots<n_j}\zeta(\bk_0;t)\widehat{\zeta}(\bk_1;t+n_1\tau)\cdots\widehat{\zeta}(\bk_j;t+n_j\tau).
\end{align*}
For an arbitrary index $\bk$, define
\begin{align*}
\zeta_{\calG}^+(\bk;t)(\tau)&:=\sum_{\substack{0\leq j\\(\bk_0,\bk_1,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq \varnothing}}\sum_{0<n_1<\cdots<n_j}\zeta(\bk_0;t)\widehat{\zeta}^+(\bk_1;t+n_1\tau)\cdots\widehat{\zeta}^+(\bk_j;t+n_j\tau).
\end{align*}
In all three cases we omit $;t$ when $t=0$. The series $\zeta_\calG^+(\bk)$ agrees with the series $G(\overleftarrow{\bk})$ of Bachmann--Kanno--Maesaka~\cite{bkm} on their common domain. Likewise, $\zeta_\calG^\natural$ agrees with the harmonically regularized multiple Eisenstein series of Bachmann~\cite{bac,bac5} on their common domain. For an admissible index $\bk=(k_1,\dots,k_r)$, the relation to the notation of Section~\ref{sec:1var_eisen} is
\begin{align*}
\zeta_{\calG}^\natural(\bk;t)&=\zeta_{\calG}(z_{k_1}\cdots z_{k_r};t).
\end{align*}
In general the left-hand side differs from $\zeta_\calG(\bk;t)$. Thus care is needed, since the two conventions are incompatible if we identify the index $\bk=(k_1,\dots,k_r)$ with $z_{k_1}\cdots z_{k_r}$. From now on, for admissible indices $\bk$ we always use $\zeta_\calG$ as redefined above.

For an index $\bk=(k_1,\dots,k_r)$, set
\begin{align*}
\chi^+(\bk|x;t)&:=\zeta(S_x((z_{k_1}-\delta_{k_1,1}z_{1,x})\cdots(z_{k_r}-\delta_{k_r,1}z_{1,x}));t)\\
\widehat{\chi}^+(\bk|x;t)&:=\widehat{\zeta}(S_x((z_{k_1}-\delta_{k_1,1}z_{1,x})\cdots(z_{k_r}-\delta_{k_r,1}z_{1,x}));t).
\end{align*}
Throughout this subsection, we also set
\[
h(x):=\sum_{0<n}\left(\frac1{n+x-1}-\frac1n\right).
\]
\begin{Lem}\label{lem:zeta_limit1}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every index $\bk$, we have
\begin{align*}
\lim_{x\to \pm i\infty}\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk}}\frac{(-h(x))^n}{n!}\xi(\bl|x;t)&=\zeta(\bk;t)\\
\lim_{x\to \pm i\infty}\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{h(x)^m(-h(x))^n}{m!n!}\widehat{\xi}(\bl|x;t)&=\widehat{\zeta}^{\mp}(\bk;t).
\end{align*}
\item For every index $\bk$, we have
\begin{align*}
\lim_{x\to\pm i\infty}\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk}}\frac{h(x)^n}{n!}\lambda^+(\bl|1-x;t)&=\zeta(\bk;t)\\
\lim_{x\to\pm i\infty}\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{(-h(x))^mh(x)^n}{m!n!}\widehat{\lambda}^{+}(\bl|1-x;t)&=\widehat{\zeta}^{\pm}(\bk;t).
\end{align*}
\item For every index $\bk$, we have
\begin{align*}
\lim_{x\to\pm i\infty}\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk}}\frac{h(x)^n}{n!}\chi^+(\bl|x;t)&=\zeta(\bk;t)\\
\lim_{x\to\pm i\infty}\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{(-h(x))^mh(x)^n}{m!n!}\widehat{\chi}^{+}(\bl|x;t)&=\widehat{\zeta}^{\pm}(\bk;t).
\end{align*}
\end{enumerate}
For any fixed $A>0$, these limits are taken in the region $|\Re(x)|\leq A|\Im(x)|$. The convergence is locally uniform in $t$ away from the zeros of the denominators.
\end{Lem}

\begin{proof}
We prove (i). First, for an admissible index $\bk$, we have
\[
\lim_{x\to\pm i\infty}\xi(\bk|x;t)=\zeta(\bk;t).
\]
For the index $(1)$, we have
\[
\xi(1|x;t)-h(x)=\zeta(1;t)+\sum_{0\leq n}\left(\frac 1{n+x+t}-\frac 1{n+x}\right)=\zeta(1;t)+O(|\Im(x)|^{-1}).
\]
By the uniqueness of harmonic regularization, it follows that
\[
\lim_{x\to\pm i\infty}\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk}}\frac{(-h(x))^n}{n!}\xi(\bl|x;t)=\zeta(\bk;t).
\]
This proves the first identity. To prove the second, we split the lattice sum at $0$ and obtain
\begin{align*}
\widehat{\xi}(\bk|x;t)&=\sum_{i=0}^r(-1)^{k_1+\cdots+k_i}\xi(k_i,\dots,k_1|1-x;-t)\xi(k_{i+1},\dots,k_r|x;t)\\
&\qquad+\sum_{i=1}^r(-1)^{k_1+\cdots+k_{i-1}}\xi(k_{i-1},\dots,k_1|1-x;-t)\frac 1{t^{k_i}}\xi(k_{i+1},\dots,k_r|x;t).
\end{align*}
Since
\[
h(x)-h(1-x)=\pi\cot\pi x,
\]
we have
\[
\lim_{x\to \pm i\infty}(h(x)-h(1-x))=\mp \pi i.
\]
Applying the first identity now gives
\begin{align*}
\lim_{x\to\pm i\infty}\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{h(x)^m(-h(x))^n}{m!n!}\widehat{\xi}(\bl|x;t)&=\sum_{\substack{0\leq m\\(\{1\}^m,\bl)=\bk}}\frac{(\mp \pi i)^m}{m!}\widehat{\zeta}(\bl;t)\\
&=\widehat{\zeta}^{\mp}(\bk;t),
\end{align*}
as desired.

We next prove (ii). For $\lambda^+$, when both indices contain $1$, the discrepancy in the harmonic relation can be described using the identity
\[
(z_1-z_{1,x})\circ (z_1-z_{1,x})-z_2=z_{2,x}.
\]
Indeed, the discrepancy is a linear combination of terms corresponding to words containing $z_{2,x}$. Since
\[
\sum_{n\in\ZZ}\frac 1{|n+x+t|^2}=O(|\Im(x)|^{-1}),
\]
the argument in the proof of Lemma~\ref{lem:frame_limit} shows that for any indices $\bk,\bl$ there is a constant $C$ such that
\[
\lambda^+(\bk|1-x;t)\lambda^+(\bl|1-x;t)-\lambda^+(\bk*\bl|1-x;t)=O\left(\frac{\ln^C|x|}{|\Im(x)|}\right).
\]
Now
\begin{align*}
\lambda^+(1|1-x;t)+h(x)&=\zeta(1;t)-\sum_{0\leq n}\left(\frac 1{n+x+t}-\frac 1{n+x}\right)=\zeta(1;t)+O(|\Im(x)|^{-1}),
\end{align*}
so the rest of the proof proceeds as in (i). The proof of (iii) is similar to that of (ii).
\end{proof}

In the remainder of this section and in Section~\ref{sec:cycl}, we take limits as $x\to \pm i\infty$ under the condition $\Re(x)=O(\Im(x))$, as in the preceding lemma.

\begin{Lem}\label{lem:digamma_bound}
Fix any $\epsilon>0$. Suppose that
\[
\min\{\dist(a,\ZZ_{\leq 0}),\dist(b,\ZZ_{\leq 0})\}\geq \epsilon.
\]
Then, uniformly in $a,b$, we have
\[
\sum_{0\leq m}\left|\frac 1{m+a}-\frac 1{m+b}\right|=O(\ln(2+|a-b|)).
\]
\end{Lem}

\begin{proof}
For each nonnegative integer $m$, put $D=|a-b|, d_m=\min\{|m+a|,|m+b|\}$. Then
\[
\left|\frac1{m+a}-\frac 1{m+b}\right|\leq \min\left\{\frac{2}{d_m},\frac{D}{d_m^2}\right\},
\]
and for $R\geq 1$ we have
\[
\#\{0\leq m\in\ZZ;d_m\leq R\}=O(R).
\]
Hence
\[
\sum_{0\leq m}\left|\frac 1{m+a}-\frac 1{m+b}\right|\leq \sum_{\substack{0\leq m\\d_m\leq 1+D}}\frac{2}{d_m}+D\sum_{\substack{0\leq m\\1+D<d_m}}\frac 1{d_m^2}=O(\ln(2+D))+O(1)=O(\ln(2+D)),
\]
as required.
\end{proof}

For $M,N\in\ZZ_x\cup\{\pm\infty\}$ and an index $\bk=(k_1,\dots,k_r)$, we henceforth write
\[
\chi_{M,N}^+(\bk|x;t):=\zeta_{M,N}(S_x((z_{k_1}-\delta_{k_1,1}z_{1,x})\cdots (z_{k_r}-\delta_{k_r,1}z_{1,x}));t).
\]

\begin{Lem}\label{lem:bilateral_bound}
Let $\bk=(k_1,\dots,k_r)$ be a nonempty index. The following assertions hold.
\begin{enumerate}[(i)]
\item For any fixed $\delta,A>0$, we have
\begin{align*}
\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{h(x)^m(-h(x))^n}{m!n!}\widehat{\xi}(\bl|x;t)&=\delta_{\bk,\{1\}^r}\frac{(-2\pi i)^r}{r!}+O(e^{-2\pi\Im(t)})\\
\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{(-h(x))^mh(x)^n}{m!n!}\widehat{\lambda}^+(\bl|1-x;t)&=O(e^{-2\pi\Im(t)})\\
\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{(-h(x))^mh(x)^n}{m!n!}\widehat{\chi}^+(\bl|x;t)&=O(e^{-2\pi\Im(t)})
\end{align*}
uniformly for $x,t$ with $\Im(t)\geq \delta,|\Re(x)|\leq A\Im(x)$ and $\Im(x)$ sufficiently large.
\item For any fixed $\delta>0$, we have
\begin{align*}
\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{(-h(1-x))^m(h(1-x))^n}{m!n!}\widehat{\chi}^+(\bl|1-x;t)&=O(1)
\end{align*}
uniformly in $x,t$ satisfying $\delta\leq \Im(t)\leq \Im(x)-\delta$.
\item If $\bk$ is admissible, then for any fixed $\delta>0$ we have
\[
\sum_{\substack{0\leq n\\(\{1\}^n,\bl)=\bk}}\frac{(-h(1-x))^n}{n!}\chi_{-\infty,0}^+(\bl|1-x;x)=O(1)
\]
uniformly in $x$ satisfying $\Im(x)\geq \delta$.
\end{enumerate}
\end{Lem}

\begin{proof}
We prove (i). First fix $x$. By Lemma~\ref{lem:xi_asymp}~(ii), as $\Im(t)\to\infty$ we have
\[
\widehat{\xi}(\bk|x;t)=\delta_{\bk,\{1\}^r}\frac{(-2\pi i)^r}{r!}+O(e^{-2\pi\Im(t)}).
\]
Moreover, the estimates
\begin{align*}
\sum_{n\in\ZZ}\left|\frac1{n+t}-\frac1{n+x+t}\right|&=O(\Im(t)^{-1})\\
\sum_{n\in\ZZ}\left(\frac1{|n+t|^2}+\frac1{|n+x+t|^2}\right)&=O(\Im(t)^{-1})
\end{align*}
imply that
\[
\lim_{\Im(t)\to\infty}\widehat{\lambda}^+(\bk|1-x;t)=\lim_{\Im(t)\to\infty}\widehat{\chi}^+(\bk|x;t)=0.
\]
Since for every nonnegative integer $l$ we have
\[
\sum_{\substack{0\leq m,n\\m+n=l}}\frac{h(x)^m(-h(x))^n}{m!n!}=\delta_{l,0},
\]
the three left-hand sides in (i) tend as $\Im(t)\to\infty$ to the respective limits
\[
\delta_{\bk,\{1\}^r}\frac{(-2\pi i)^r}{r!},\quad 0,\quad 0.
\]
On the other hand, for $\Im(x)>0$, these left-hand sides are holomorphic functions of $t$ in the upper half-plane with period $1$. By Lemma~\ref{lem:zeta_limit1}, they are uniformly bounded on the segment
\[
0\leq\Re(t)\leq1,\quad\Im(t)=\delta
\]
for all $x$ satisfying $|\Re(x)|\leq A\Im(x)$ with $\Im(x)$ sufficiently large. As in the proof of Lemma~\ref{lem:xi_asymp}~(ii), the desired estimates now follow from periodicity and the maximum modulus principle.

We next prove (ii). Suppose that $\delta\leq \Im(t)\leq \Im(x)-\delta$. By Lemma~\ref{lem:digamma_bound}, for any integer $n$ we have
\begin{align*}
&\chi^+_{n,\infty}(1|1-x;t)+h(1-x)\\*
&=\sum_{0\leq m}\left(\frac 1{m+1+n+t}-\frac 1{m+1}\right)-\sum_{0\leq m}\left(\frac 1{m+1-x+n+t}-\frac 1{m+1-x}\right)\\
&=O(\ln(2+|n+t|)).
\end{align*}
Moreover, since
\[
\widehat{\chi}^+(1|1-x;t)=\pi\cot\pi t-\pi\cot\pi(t-x)=O(1),
\]
we also obtain, for integers $m<n$,
\begin{align*}
\chi_{-\infty,n}^+(1|1-x;t)-h(1-x)&=O(\ln(2+|n+t|))\\
\chi_{m,n}^+(1|1-x;t)&=O(\ln(2+|m+t|)+\ln(2+|n+t|)).
\end{align*}
For $m,n\in\ZZ\cup\{\pm\infty\}$, we have
\begin{align*}
&\ln\left(\sum_{0\leq j}\chi_{m,n}^+(\{1\}^j|1-x;t)u^j\right)\\*
&=u\chi_{m,n}^+(1|1-x;t)+\sum_{2\leq k}\frac{(-1)^{k-1}u^k}{k}\left(\sum_{m<j<n}\frac 1{(j+t)^k}-\sum_{m\leq j<n}\frac 1{(j+1-x+t)^k}\right).
\end{align*}
Since
\[
\sum_{j\in\ZZ}\left(\frac 1{|j+t|^2}+\frac 1{|j+1-x+t|^2}\right)=O(1),
\]
in the formal power series in $u$ above, each coefficient of degree at least $2$ is uniformly bounded. In other words,
\begin{align*}
\ln\left(\sum_{0\leq j}\chi_{m,n}^+(\{1\}^j|1-x;t)u^j\right)-u\chi_{m,n}^+(1|1-x;t)&=O(1)
\end{align*}
holds coefficientwise in $u$, uniformly in $m,n,x,t$. Combining this with the preceding estimates and exponentiating both sides, we obtain, for integers $m<n$,
\begin{align*}
\sum_{j=0}^r\frac{(-h(1-x))^j}{j!}\chi_{-\infty,n}^+(\{1\}^{r-j}|1-x;t)&=O(\ln^r(2+|n+t|))\\
\sum_{j=0}^r\frac{h(1-x)^j}{j!}\chi_{m,\infty}^+(\{1\}^{r-j}|1-x;t)&=O(\ln^r(2+|m+t|))\\
\chi_{m,n}^+(\{1\}^r|1-x;t)&=O((\ln(2+|n+t|)+\ln(2+|m+t|))^r).
\end{align*}
A similar argument gives
\[
\widehat{\chi}^+(\{1\}^r|1-x;t)=O(1),
\]
which proves the case $\bk=\{1\}^r$. If $\bk$ has a component greater than or equal to $2$, put $r:=\dep(\bk)$ and write
\[
\bk=(\{1\}^{a_1},b_1,\dots,\{1\}^{a_s},b_s,\{1\}^{a_{s+1}}),\qquad a_1,\dots,a_{s+1}\geq 0,b_1,\dots,b_s\geq 2.
\]
Denote the lattice points corresponding to $b_1,\dots,b_s$ by $n_1<\cdots<n_s$. Applying the preceding estimates, we obtain
\begin{align*}
\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{(-h(1-x))^m(h(1-x))^n}{m!n!}\widehat{\chi}^+(\bl|1-x;t)&\ll\sum_{\substack{n_1<\cdots<n_s\\n_1,\dots,n_s\in\ZZ}}\prod_{i=1}^s\frac{\ln^r(2+|n_i+t|)}{|n_i+t|^{b_i}}\\
&\leq  \prod_{i=1}^s\sum_{n\in\ZZ}\frac{\ln^r(2+|n+t|)}{|n+t|^{b_i}}\\
&=O(1),
\end{align*}
as required. Finally, we prove (iii). For a negative integer $n$, Lemma~\ref{lem:digamma_bound} gives
\begin{align*}
\chi_{-\infty,n}^+(1|1-x;x)-h(1-x)&=h(-n)-h(1-n-x)-h(1-x)\\
&=h(-n)-h(x)-h(1-n-x)+\pi\cot\pi x\\
&=O(\ln(2+|n+x|)).
\end{align*}
We also have
\[
\sum_{j<-1}\left(\frac 1{|j+x|^2}+\frac 1{|j+1|^2}\right)=O(1).
\]
Since $\bk$ is admissible, the argument in (ii) gives the desired estimate.
\end{proof}

For an index $\bk=(k_1,\dots,k_r)$ and $M,N\in\ZZ_{1-x}\cup\{\pm\infty\}$, set
\begin{align*}
\lambda_{M,N}^+(\bk|x;t)&:=\zeta_{M,N}((z_{k_1}-\delta_{k_1,1}z_{1,1-x})\cdots(z_{k_r}-\delta_{k_r,1}z_{1,1-x});t)\\
\lambda_{M,N}^{+,\star}(\bk|x;t)&:=\lambda_{M,N}^{+}(\bk^\star|x;t).
\end{align*}
We also write $\widehat{\lambda}^{+,\star}(\bk|x;t):=\widehat{\lambda}^{+}(\bk^\star|x;t)$.

\begin{Lem}\label{lem:chi_bound}
For any nonempty admissible index $\bk$ and any fixed $\delta>0$, we have
\[
\sum_{\substack{0\leq n\\(\{1\}^n,\bl,\bh)=\bk\\\bl\neq \varnothing}}\frac{(-h(1-x))^n}{n!}\widehat{\chi}^+(\bl|1-x;t)\chi_{-\infty,0}^+(\bh|1-x;x)=O(e^{-2\pi \Im(t)})
\]
uniformly in $x,t$ satisfying $\delta\leq\Im(t)\leq \Im(x)-\delta$.
\end{Lem}

\begin{proof}
First, the antipode relation for mixed multiple harmonic sums gives, for every index $\bk$ and all $M,N\in\ZZ_{1-x}\cup\{\pm\infty\}$,
\[
\sum_{(\bl,\bh)=\bk}(-1)^{\dep(\bl)}\lambda_{M,N}^{+,\star}(\overleftarrow{\bl}|x;t)\chi_{M,N}^+(\bh|1-x;t)=\delta_{\bk,\varnothing}.
\]
For a nonempty admissible index $\bk$, the function
\[
\sum_{(\bl,\bh)=\bk}(-1)^{\dep(\bl)}\widehat{\lambda}^{+,\star}(\overleftarrow{\bl}|x;t)\chi_{-\infty,0}^+(\bh|1-x;x)
\]
is holomorphic at $t=x$. Indeed, $\widehat{\lambda}^{+,\star}(\overleftarrow{\bl}|x;t)$ has at most a simple pole at $t=x$, and by our earlier work~\cite[Proposition~5.30]{ma3} we have
\[
\Res_{t=x}\widehat{\lambda}^{+,\star}(\overleftarrow{\bl}|x;t)=-\sum_{(\bl_1,1,\bl_2)=\bl}\lambda^{+,\star}_{-\infty,-x}(\overleftarrow{\bl_2}|x;x)\lambda_{-x,\infty}^{+,\star}(\overleftarrow{\bl_1}|x;x).
\]
Moreover, for an admissible index $\bh$ we have
\[
\chi_{-\infty,0}^+(\bh|1-x;x)=\chi_{-\infty,-x}^+(\bh|1-x;x).
\]
The asserted holomorphy therefore follows from the antipode relation. By Lemma~\ref{lem:bilateral_bound}~(ii) and induction on the depth, for every index $\bk$ we have
\[
\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk}}\frac{(-h(1-x))^mh(1-x)^n}{m!n!}(-1)^{\dep(\bl)}\widehat{\lambda}^{+,\star}(\overleftarrow{\bl}|x;t)=O(1)
\]
uniformly in $x,t$ satisfying $\delta\leq \Im(t)\leq \Im(x)-\delta$. Returning to the nonempty admissible index in the statement, we may regroup the terms to obtain
\begin{align*}
&\sum_{\substack{0\leq n\\(\{1\}^n,\bl,\bh)=\bk\\\bl\neq\varnothing}}\frac{(-h(1-x))^n}{n!}(-1)^{\dep(\bl)}\widehat{\lambda}^{+,\star}(\overleftarrow{\bl}|x;t)\chi_{-\infty,0}^+(\bh|1-x;x)\\
&=\sum_{\substack{(\bk_1,\bk_2)=\bk\\\bk_1\neq \varnothing}}\left(\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk_1}}\frac{(-h(1-x))^mh(1-x)^n}{m!n!}(-1)^{\dep(\bl)}\widehat{\lambda}^{+,\star}(\overleftarrow{\bl}|x;t)\right)\\*
&\qquad\cdot \sum_{\substack{0\leq n\\(\{1\}^n,\bh)=\bk_2}}\frac{(-h(1-x))^n}{n!}\chi_{-\infty,0}^+(\bh|1-x;x).
\end{align*}
By the preceding estimate and Lemma~\ref{lem:bilateral_bound}~(iii), the left-hand side is uniformly bounded for $\Im(t)=\delta,\Im(x)\geq 2\delta$. On the other hand, for fixed $x$ and every nonempty index $\bl$ we have
\[
\lim_{\Im(t)\to\infty}\widehat{\lambda}^{+,\star}(\overleftarrow{\bl}|x;t)=0.
\]
Using periodicity in $t$ and the holomorphy argument above, we apply the maximum modulus principle to obtain
\[
\sum_{\substack{0\leq n\\(\{1\}^n,\bl,\bh)=\bk\\\bl\neq\varnothing}}\frac{(-h(1-x))^n}{n!}(-1)^{\dep(\bl)}\widehat{\lambda}^{+,\star}(\overleftarrow{\bl}|x;t)\chi_{-\infty,0}^+(\bh|1-x;x)=O(e^{-2\pi\Im(t)})
\]
uniformly in $x,t$ satisfying $\Im(t)\geq \delta,\Im(x)\geq 2\delta$. By the antipode relation we have
\begin{align*}
&\sum_{\substack{0\leq n\\(\{1\}^n,\bl,\bh)=\bk\\\bl\neq \varnothing}}\frac{(-h(1-x))^n}{n!}\widehat{\chi}^+(\bl|1-x;t)\chi_{-\infty,0}^+(\bh|1-x;x)\\
&=-\sum_{\substack{(\bk_1,\bk_2)=\bk\\\bk_2\neq \varnothing}}\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk_1}}\frac{(-h(1-x))^mh(1-x)^n}{m!n!}\widehat{\chi}^+(\bl|1-x;t)\\*
&\qquad\cdot\sum_{\substack{0\leq n\\(\{1\}^n,\bl,\bh)=\bk_2\\\bl\neq\varnothing}}\frac{(-h(1-x))^n}{n!}(-1)^{\dep(\bl)}\widehat{\lambda}^{+,\star}(\overleftarrow{\bl}|x;t)\chi_{-\infty,0}^+(\bh|1-x;x).
\end{align*}
Combining this identity with the preceding estimate and Lemma~\ref{lem:bilateral_bound}~(ii) gives the desired bound.
\end{proof}

\begin{Prop}\label{prop:zeta_limit}
For every admissible index $\bk$, we have
\begin{align*}
\lim_{x\to i\infty}\xi_\calG(\bk|x)&=\lim_{x\to i\infty}\lambda_\calG(\bk|x)=\lim_{N\to\infty}\zeta_{\calG,N\tau}^{\diamondsuit}(\bk)=\zeta_\calG(\bk).
\end{align*}
\end{Prop}

\begin{proof}
We first consider the limit of $\xi_\calG(\bk|x)$ as $x\to i\infty$. For every nonnegative integer $l$ we have
\[
\sum_{\substack{0\leq m,n\\m+n=l}}\frac{h(x)^m(-h(x))^n}{m!n!}=\delta_{l,0}.
\]
Using this identity and the admissibility of $\bk$, we obtain
\begin{align*}
\xi_\calG(\bk|x)
&=\sum_{\substack{0\leq j\\(\bk_0,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq\varnothing}}\sum_{0<n_1<\cdots<n_j}
\left(\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk_0}}\frac{(-h(x))^n}{n!}\xi(\bl|x)\right)\\*
&\qquad\cdot\prod_{i=1}^j\left(\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk_i}}\frac{h(x)^m(-h(x))^n}{m!n!}\widehat{\xi}(\bl|x;n_i\tau)\right).
\end{align*}
When $j\geq 1$, the index $\bk_j$ is nonempty and admissible. Hence Lemmas~\ref{lem:zeta_limit1}~(i) and~\ref{lem:bilateral_bound}~(i) give the uniform bound $O(e^{-2\pi n_j\Im(\tau)})$ for the summand on the right-hand side. Thus, by Lemma~\ref{lem:zeta_limit1}~(i),
\begin{align*}
\lim_{x\to i\infty}\xi_\calG(\bk|x)
&=\sum_{\substack{0\leq j\\(\bk_0,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq\varnothing}}\sum_{0<n_1<\cdots<n_j}\zeta(\bk_0)\prod_{i=1}^j\widehat{\zeta}^-(\bk_i;n_i\tau)=\zeta_\calG(\bk).
\end{align*}

We next consider the limit of $\zeta_{\calG,N\tau}^\diamondsuit(\bk)$ as $N\to\infty$. Set $x=N\tau$. First let $\bl=(l_1,\dots,l_s)$ be a nonempty admissible index. Fixing the lattice point corresponding to the last component, as in the proof of Lemma~\ref{lem:frame_bound}~(ii), we obtain
\begin{align*}
\chi_{-\infty,0}^+(\bl|1-x;x)&=\sum_{n<0}\frac 1{(n+x)^{l_s}}\chi_{-\infty,n}^+(l_1,\dots,l_{s-1}|1-x;x)\\
&\ll \ln^{s-1}N\sum_{n<0}\frac 1{|n+x|^{l_s}}=O\left(\frac{\ln^{s-1}N}{N}\right).
\end{align*}
Since $h(1-x)=O(\ln N)$, it follows that for every admissible index $\bl$ we have
\[
\lim_{N\to\infty}\sum_{\substack{0\leq n\\(\{1\}^n,\bh)=\bl}}\frac{(-h(1-x))^n}{n!}\chi_{-\infty,0}^+(\bh|1-x;x)=\delta_{\bl,\varnothing}.
\]
As before, the definition gives
\begin{align*}
\zeta_{\calG,N\tau}^\diamondsuit(\bk)
&=\sum_{(\bk_0,\bk_1)=\bk}
\left(\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk_0}}\frac{h(1-x)^n}{n!}\chi^+(\bl|1-x)\right)
\sum_{\substack{0\leq n\\(\{1\}^n,\bh)=\bk_1}}\frac{(-h(1-x))^n}{n!}\chi_{-\infty,0}^+(\bh|1-x;x)\\
&\quad+\sum_{\substack{1\leq j\\(\bk_0,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq\varnothing}}\sum_{0<n_1<\cdots<n_j<N}
\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk_0}}\frac{h(1-x)^n}{n!}\chi^+(\bl|1-x)\\*
&\qquad\cdot\prod_{i=1}^{j-1}\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk_i}}\frac{(-h(1-x))^mh(1-x)^n}{m!n!}\widehat{\chi}^+(\bl|1-x;n_i\tau)\\*
&\qquad\cdot\sum_{\substack{0\leq n\\(\{1\}^n,\bl,\bh)=\bk_j\\\bl\neq\varnothing}}\frac{(-h(1-x))^n}{n!}\widehat{\chi}^+(\bl|1-x;n_j\tau)\chi_{-\infty,0}^+(\bh|1-x;x).
\end{align*}
By Lemma~\ref{lem:zeta_limit1}~(iii) and the limit just obtained, the first term on the right-hand side converges to $\zeta(\bk)$ and the last factor in the second term converges to $\widehat{\zeta}^-(\bk_j;n_j\tau)$. Moreover, Lemma~\ref{lem:zeta_limit1}~(iii), Lemma~\ref{lem:bilateral_bound}~(ii), and Lemma~\ref{lem:chi_bound} give the uniform bound $O(e^{-2\pi n_j\Im(\tau)})$ for the summand in the second term. Applying Lemma~\ref{lem:zeta_limit1}~(iii) again, we obtain
\begin{align*}
\lim_{N\to\infty}\zeta_{\calG,N\tau}^\diamondsuit(\bk)&=\sum_{\substack{0\leq j\\(\bk_0,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq\varnothing}}\sum_{0<n_1<\cdots<n_j}\zeta(\bk_0)\prod_{i=1}^j\widehat{\zeta}^-(\bk_i;n_i\tau)=\zeta_\calG(\bk).
\end{align*}

Finally, parts (i) and (ii) of Theorem~\ref{thm:1var_duality} and the identities proved above give
\begin{align*}
\lim_{x\to i\infty}\lambda_\calG(\bk|x)
&=\lim_{x\to i\infty}\xi_\calG(\bk^\dagger|x)=\zeta_\calG(\bk^\dagger)=\lim_{N\to\infty}\zeta_{\calG,N\tau}^\diamondsuit(\bk^\dagger)
=\lim_{N\to\infty}\zeta_{\calG,N\tau}^\diamondsuit(\bk)=\zeta_\calG(\bk),
\end{align*}
as desired.
\end{proof}

\begin{Prop}[Harmonic relation]\label{prop:zeta_g_harmonic}
For all admissible indices $\bk,\bl$, we have
\begin{align*}
\zeta_\calG(\bk;t)\zeta_\calG(\bl;t)=\zeta_\calG(\bk*\bl;t).
\end{align*}
\end{Prop}

\begin{proof}
This follows from the definition and the bialgebra structure of the harmonic algebra by the same argument as in the proof of Proposition~\ref{prop:1var_harmonic}.
\end{proof}

\subsection{Regularization and a Kaneko--Xu--Yamamoto-type identity}\label{subsec:zeta_g_reg_kxy}

We next extend $\zeta_\calG$, defined for admissible indices in the preceding subsection, to arbitrary words in $\mathfrak{H}$. For an index $\bk$, we first define $\zeta^*_\calG(\bk;t)$ by harmonic regularization with the condition
\[
\zeta_{\calG}^*(1;t)=\sum_{0\prec\omega\in\ZZ(\tau)}\left(\frac 1{\omega+t}-\frac 1{\omega}\right).
\]
More precisely, we require the extension of $\zeta_\calG(\cdot;t)$ to satisfy the preceding identity and, for all indices $\bk,\bl$, the harmonic relation
\[
\zeta^*_\calG(\bk;t)\zeta^*_\calG(\bl;t)=\zeta^*_\calG(\bk*\bl;t).
\]
We also require $\zeta_\calG^*(\bk;t)=\zeta_\calG(\bk;t)$ for every admissible index $\bk$. For a nonnegative integer $n$ and an index $\bk$, we then define
\[
\zeta_\calG^*(X^nYX^{k_1-1}\cdots YX^{k_r-1}):=\zeta_{\calG,n}^*(\bk):=[t^n]\zeta_\calG^*(\bk;t).
\]
For each nonnegative integer $n$ and each $w\in\QQ\oplus Y\mathfrak{H}X$, define a formal power series in $t$ by
\[
\sum_{0\leq m}\zeta_\calG^{\sh}(X^nwY^m)t^m:=\left(\sum_{0\leq m}\zeta_\calG^*(X^nwY^m)t^m\right)\left(\sum_{0\leq m}\zeta_\calG^*(Y^m)t^m\right)^{-1}.
\]
This identity defines $\zeta_\calG^{\sh}(w)$ for every $w\in\mathfrak{H}$. Note that in general this regularization differs from the shuffle regularization of multiple Eisenstein series introduced by Bachmann--Tasaka~\cite[Definition~4.8]{bt}.

\begin{Prop}\label{prop:reg_zeta_limit}
For every $w\in\mathfrak{H}$, we have
\begin{align*}
\lim_{x\to i\infty}\xi_\calG^{\sh}(w|x)&=\lim_{x\to i\infty}\lambda_\calG^{\sh}(w|x)=\zeta_\calG^{\sh}(w).
\end{align*}
\end{Prop}

\begin{proof}
First, for an admissible index $\bk$, the argument in the proof of Proposition~\ref{prop:zeta_limit} gives
\[
\lim_{x\to i\infty}\xi_\calG(\bk|x;t)=\zeta_\calG(\bk;t)
\]
locally uniformly in a sufficiently small neighborhood of $t=0$. Moreover, we have
\begin{align*}
\xi_\calG^*(1|x;t)-\zeta_\calG^*(1;t)
&=\sum_{0\prec\omega\in\ZZ(\tau)}\left(\frac 1{\omega+x-1+t}-\frac 1{\omega+x-1}\right)\\
&=\sum_{0<n}(-1)^n\zeta_\calG(n+1|x)t^n
\end{align*}
and, for every integer $k\geq 2$,
\[
\lim_{x\to i\infty}\zeta_\calG(k|x)=0.
\]
Hence the uniqueness of harmonic regularization implies that, for every index $\bk$,
\[
\lim_{x\to i\infty}\xi_\calG^*(\bk|x;t)=\zeta_\calG^*(\bk;t)
\]
holds coefficientwise as an identity of formal power series in $t$. Thus, by definition, for every $w\in\mathfrak{H}$ we obtain
\[
\lim_{x\to i\infty}\xi_\calG^{\sh}(w|x)=\zeta_\calG^{\sh}(w).
\]

On the other hand, for $w\in\QQ\oplus Y\mathfrak{H}X$, Proposition~\ref{prop:1var_reg}, Lemma~\ref{lem:shifted_fac_limit}~(i), and Proposition~\ref{prop:zeta_limit} give, as an identity of formal power series in $u,v$,
\begin{align*}
\lim_{x\to i\infty}\sum_{0\leq m,n}\xi_\calG^{\sh}(w\sh X^m\sh Y^n|x)u^mv^n
&=\lim_{x\to i\infty}\frac{\Gamma_\calG(x)\Gamma_\calG(x+2u-v)}{\Gamma_\calG(x-v)\Gamma_\calG(x+2u)}\xi_\calG(w|x+2u-v)\\
&=\zeta_\calG(w)\\
&=\lim_{x\to i\infty}\frac{\Gamma_\calG(x)\Gamma_\calG(x-u+2v)}{\Gamma_\calG(x-u)\Gamma_\calG(x+2v)}\lambda_\calG(w|x-u+2v)\\
&=\lim_{x\to i\infty}\sum_{0\leq m,n}\lambda_\calG^{\sh}(w\sh X^m\sh Y^n|x)u^mv^n.
\end{align*}
Here we have used the local uniformity of the convergence in a sufficiently small neighborhood of $u=v=0$. Comparing the coefficients of $u^mv^n$ on both sides, we obtain
\begin{align*}
\lim_{x\to i\infty}\lambda_\calG^{\sh}(w\sh X^m\sh Y^n|x)
&=\lim_{x\to i\infty}\xi_\calG^{\sh}(w\sh X^m\sh Y^n|x)\\
&=\zeta_\calG^{\sh}(w\sh X^m\sh Y^n).
\end{align*}
Since
\[
\mathfrak{H}=\bigoplus_{0\leq m,n}(\QQ\oplus Y\mathfrak{H}X)\sh X^m\sh Y^n,
\]
the desired identity follows.
\end{proof}

The proof also gives the following corollary.

\begin{Cor}\label{cor:reg}
For $w\in\QQ\oplus Y\mathfrak{H}X$ and nonnegative integers $m,n$, we have
\begin{align*}
\zeta_\calG^{\sh}(w\sh X^m\sh Y^n)=\delta_{m,0}\delta_{n,0}\zeta_{\calG}^{\sh}(w).
\end{align*}
\end{Cor}

For an index $\bk=(k_1,\dots,k_r)$, set $\zeta_\calG^{+,\star}(\bk;t):=\zeta_\calG^+(\bk^\star;t)$ and define
\begin{align*}
\zeta_\calGK(\bk;u,v)&:=\sum_{i=0}^r(-1)^{r-i}\zeta_{\calG}^+(k_1,\dots,k_i;u)\zeta_\calG^{+,\star}(k_r,\dots,k_{i+1};v)\\
\zeta_\calGK^\star(\bk;u,v)&:=\zeta_\calGK(\bk^\star;u,v).
\end{align*}
In this notation we omit $u$ when $u=0$.

Taking limits in Theorem~\ref{thm:1var_kxy} gives the following result.
\begin{Thm}[Kaneko--Xu--Yamamoto-type identity]\label{thm:zeta_kxy}
The following assertions hold.
\begin{enumerate}[(i)]
\item For $w\in Y\mathfrak{H}$, we have, as an identity of formal power series in $u,v$,
\begin{align*}
\zeta^{\sh}_\calG\left(\phi\left(\frac 1{1-Xu}w(X+Y)\frac 1{1-Xv}\right)\right)&=\frac{\pi}{\sin_\calG\pi(u-v)}\zeta_\calGK(w;u,v).
\end{align*}
\item For every nonempty index $\bk$, we have, as an identity of formal power series in $t$,
\begin{align*}
\sum_{0\leq j}(-1)^j\zeta_\calG((\bk^\vee)^\star\circledast\{1\}^{j+1})t^{j+1}=\zeta_\calGK^\star(\bk;t).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
Let $h(x)$ be as in the preceding subsection. As in the proof of Proposition~\ref{prop:zeta_limit}, Lemmas~\ref{lem:zeta_limit1}~(iii) and~\ref{lem:bilateral_bound}~(i) give, for every index $\bk$,
\[
\lim_{x\to i\infty}\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk}}\frac{h(x)^n}{n!}\chi_\calG^+(\bl|x;t)=\zeta_\calG^+(\bk;t)
\]
locally uniformly in a sufficiently small neighborhood of $t=0$. On the other hand, the antipode relation for mixed multiple harmonic sums and the definitions yield
\begin{align*}
\sum_{(\bl,\bh)=\bk}\chi_\calGK(\bl|x;u,v)\chi_\calG^+(\bh|x;v)&=\chi_\calG^+(\bk|x;u)\\
\sum_{(\bl,\bh)=\bk}\zeta_\calGK(\bl;u,v)\zeta_\calG^+(\bh;v)&=\zeta_\calG^+(\bk;u).
\end{align*}
The first identity gives
\begin{align*}
\sum_{\substack{0\leq n\\(\bl,\bh,\{1\}^n)=\bk}}\frac{h(x)^n}{n!}\chi_\calGK(\bl|x;u,v)\chi_\calG^+(\bh|x;v)
&=\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk}}\frac{h(x)^n}{n!}\chi_\calG^+(\bl|x;u).
\end{align*}
Using the limit obtained above and the second identity, we deduce by induction on the depth that
\[
\lim_{x\to i\infty}\chi_\calGK(\bk|x;u,v)=\zeta_\calGK(\bk;u,v)
\]
holds coefficientwise as an identity of formal power series in $u,v$. We now let $x\to i\infty$ in the first identity of each of parts (i) and (ii) of Theorem~\ref{thm:1var_kxy}. Lemma~\ref{lem:shifted_fac_limit}~(i) and Propositions~\ref{prop:zeta_limit} and~\ref{prop:reg_zeta_limit} then give the desired identities.
\end{proof}

\subsection{Families of relations}\label{subsec:zeta_g_relations}

Taking limits in Theorem~\ref{thm:1var_duality} gives the following result.
\begin{Thm}[Duality]\label{thm:zeta_reg_duality}
For every $w\in\mathfrak{H}$, we have
\begin{align*}
\zeta^{\sh}_\calG(w)&=\zeta^{\sh}_\calG(\iota(w)).
\end{align*}
\end{Thm}

We obtain the next theorem by taking limits in Theorem~\ref{thm:1var_kawashima}~(ii).
\begin{Thm}[Kawashima-type relation]
Let $n$ be a positive integer. For all nonempty indices $\bk,\bl$, we have
\begin{align*}
\sum_{\substack{1\leq i,j\\i+j=n}}\zeta_\calG((\bk^\vee)^\star\circledast\{1\}^i)\zeta_\calG((\bl^\vee)^\star\circledast\{1\}^j)&=-\zeta_\calG(((\bk\star\bl)^\vee)^\star\circledast\{1\}^n).
\end{align*}
\end{Thm}

Taking limits in Corollary~\ref{cor:drop1} gives the following result.
\begin{Thm}[Drop1 relation]\label{thm:eisen_drop1}
For every admissible index $\bk$, we have
\begin{align*}
\zeta_{\calG}(\bk)=\zeta_{\calG}(\calD(\bk)).
\end{align*}
\end{Thm}
Bachmann--Kanno--Maesaka~\cite[Definition~5.4]{bkm} introduced the multiple Eisenstein diamond series, which we denote by $G^\diamondsuit$. Since $\zeta_{\calG}(\bk)=G^\diamondsuit(\overleftarrow{\bk})$ for indices of maximal height, Theorem~\ref{thm:eisen_drop1} implies that, for every admissible index $\bk$,
\[
\zeta_{\calG}(\bk)=G^\diamondsuit(\overleftarrow{\bk}).
\]
In view of this identity, Proposition~\ref{prop:zeta_g_harmonic} proves the first part of the conjecture of Bachmann--Kanno--Maesaka~\cite[Conjecture~5.5 (i)]{bkm}. Combining the identity with Proposition~\ref{prop:zeta_limit}, we also obtain, for every admissible index $\bk$,
\[
\lim_{N\to \infty}\zeta_{\calG,N\tau}^\diamondsuit(\bk)=G^{\diamondsuit}(\overleftarrow{\bk}).
\]
This identity was conjectured by Hirose~\cite{hi3}.

We also obtain the following Eisenstein analogue of van Ittersum~\cite[Corollary~2.7]{vi}.
\begin{Cor}\label{cor:eisen_drop1_depth}
For every admissible index $\bk$ of weight $k$ and depth $d$,
the multiple Eisenstein series $\zeta_\calG(\bk)$ is a
$\ZZ$-linear combination of multiple Eisenstein series
$\zeta_\calG(\bl)$, where $\bl$ ranges over indices of
maximal height, weight $k$, and depth at most $\min\{d,k-d\}$.
\end{Cor}

\begin{proof}
This follows from Theorem~\ref{thm:eisen_drop1} and
van Ittersum~\cite[Corollary~2.5]{vi}.
\end{proof}

We obtain the following result by taking limits in the identities for $\zeta^\diamondsuit_\calG$ in Theorem~\ref{thm:1var_derivation}.
\begin{Thm}[Derivation relations]
The following assertions hold.
\begin{enumerate}[(i)]
\item For every positive integer $n$ and every $w\in\QQ\oplus Y\mathfrak{H}X$, we have
\begin{align*}
\zeta_\calG(\partial_n(w))=0.
\end{align*}
\item For $w\in\QQ\oplus Y\mathfrak{H}X$, we have, as an identity of formal power series in $u$,
\begin{align*}
\zeta_\calG(\Delta_u(w))=\zeta_\calG(w).
\end{align*}
\end{enumerate}
\end{Thm}

We denote the space of quasimodular forms of level~$1$ by
\[
\widetilde{\calM}:=\QQ[\zeta_\calG(2),\zeta_\calG(4),\zeta_\calG(6)].
\]
Write $\widetilde{\calM}_k$ for its weight-$k$ component.

\begin{Thm}[Ohno--Zagier-type and Le--Murakami-type relations]\label{thm:zeta_ohno-zagier}
The following assertions hold.
\begin{enumerate}[(i)]
\item Suppose that $\alpha+\beta=u+v,\alpha\beta=w$. Then, in the ring of formal power series in $u,v,w$, we have
\begin{align*}
\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\zeta_\calG(\bk)\right)u^{k-r-s}v^{r-s}w^{s-1}&=\frac 1{uv-w}\left(1-\frac{\Gamma_\calG(1-u)\Gamma_\calG(1-v)}{\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)}\right).
\end{align*}
\item For positive integers $k,r,s$, we have
\[
\sum_{\bk\in I_0(k,r,s)}\zeta_\calG(\bk)\in\calR_{\calG,k}.
\]
\item For positive integers $k,s$, we have
\[
\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\zeta_\calG(\bk)\in\widetilde{\calM}_k.
\]
\end{enumerate}
\end{Thm}

\begin{proof}
To prove (i), let $x\to i\infty$ in the first identity of Theorem~\ref{thm:1var_ohno-zagier}~(i) and apply Lemma~\ref{lem:shifted_fac_limit}~(i) and Proposition~\ref{prop:zeta_limit}.

Next, by Lemma~\ref{lem:gamma_expansion}~(i), we have
\begin{align*}
\frac{\Gamma_\calG(1-u)\Gamma_\calG(1-v)}{\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)}
&=\exp\left(\sum_{k=2}^\infty\frac{\zeta_\calG(k)}k(u^k+v^k-\alpha^k-\beta^k)\right).
\end{align*}
Since $u^k+v^k-\alpha^k-\beta^k$ is a polynomial in $u,v,w$ divisible by $uv-w$, comparing coefficients on both sides of (i) gives (ii).

Finally, replacing $(v,w)$ by $(-u,-w)$ in (i), we have $\alpha+\beta=0,\alpha\beta=-w$ and hence obtain
\begin{align*}
\sum_{0<k,s}\left(\sum_{\bk\in I_0(k,*,s)}(-1)^{\dep(\bk)}\zeta_\calG(\bk)\right)u^{k-2s}w^{s-1}
&=\frac 1{u^2-w}\left(1-\exp\left(\sum_{n=1}^\infty\frac{\zeta_\calG(2n)}n(u^{2n}-w^n)\right)\right).
\end{align*}
Since $\zeta_\calG(2n)\in\widetilde{\calM}_{2n}$, comparison of coefficients on both sides gives (iii).
\end{proof}

Taking limits in Theorem~\ref{thm:1var_cyclic} gives the following result.
\begin{Thm}[Cyclic sum formula]
For every index $\bk=(k_1,\dots,k_r)$ with at least one component greater than or equal to $2$, we have
\begin{align*}
\sum_{i=1}^r\sum_{j=0}^{k_i-2}\zeta_{\calG}(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j)
&=\sum_{i=1}^r\zeta_{\calG}(k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i+1)\\
\sum_{i=1}^r\sum_{j=0}^{k_i-2}\zeta_\calG^\star(j+1,k_{i+1},\dots,k_r,k_1,\dots,k_{i-1},k_i-j)&=k\zeta_{\calG}(k+1),
\end{align*}
where $k:=\wt(\bk)$.
\end{Thm}

For an admissible index $\bk$, put $\zeta^t_\calG(\bk):=\zeta_\calG(S^t(\bk))$. Define a formal power series in $u,v,w$ by
\begin{align*}
\Phi^t_{\calG,0}(u,v,w):=\sum_{0<k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\zeta_\calG^t(\bk)\right)u^{k-r-s}v^{r-s}w^{s-1}.
\end{align*}
Set $\Phi_{\calG,0}^{\star}:=\Phi_{\calG,0}^1$.

\begin{Thm}[Li-type theorem]
The following assertions hold.
\begin{enumerate}[(i)]
\item Suppose that $\alpha+\beta=u+v,\alpha\beta=w$. In the ring of formal power series in $u,v,w$, we have
\begin{align*}
&u\Phi_{\calG,0}^\star(-u,v,-w)-v\Phi_{\calG,0}^\star(-v,u,-w)\\*
&=\frac{v-u}{uv-w}-\frac{\pi\Gamma_\calG(1-u)\Gamma_\calG(1-v)}{\Gamma_\calG(1-\alpha)\Gamma_\calG(1-\beta)}\frac{\sin_\calG \pi(u-v)}{\sin_\calG\pi(u-\alpha)\sin_\calG\pi(u-\beta)}.
\end{align*}
\item For positive integers $m,n,s$, we have
\begin{align*}
(-1)^m\sum_{\bk\in I_0(m+n+1,n+1,s)}\zeta_\calG^\star(\bk)-(-1)^n\sum_{\bk\in I_0(m+n+1,m+1,s)}\zeta_\calG^\star(\bk)\in\calR_{\calG,m+n+1}.
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
To prove (i), let $x\to i\infty$ in Theorem~\ref{thm:1var_li}~(i) and apply Lemma~\ref{lem:shifted_fac_limit}~(i) and Proposition~\ref{prop:zeta_limit}.

Next, put $a:=u-\alpha,b:=u-\beta$. Then $a+b=u-v$ and $ab=w-uv$, so parts (i) and (iii) of Lemma~\ref{lem:gamma_expansion} give
\begin{align*}
&u\Phi_{\calG,0}^\star(-u,v,-w)-v\Phi_{\calG,0}^\star(-v,u,-w)\\
&=\frac{v-u}{uv-w}\left(1-\exp\left(\sum_{k=2}^\infty\frac{\zeta_\calG(k)}k(u^k+v^k-\alpha^k-\beta^k)
-\sum_{k=1}^\infty\frac{\zeta_\calG(2k)}k((u-v)^{2k}-a^{2k}-b^{2k})\right)\right).
\end{align*}
The two expressions $u^k+v^k-\alpha^k-\beta^k$ and $(u-v)^{2k}-a^{2k}-b^{2k}$ are polynomials in $u,v,w$, each divisible by $uv-w$. Comparing the coefficients of $u^{m+1-s}v^{n+1-s}w^{s-1}$ on both sides gives (ii).
\end{proof}

In what follows we use the differential operator $D:=2\pi i\frac{d}{d\tau}$.

\begin{Thm}[Aoki--Ohno-type relation]
The following assertions hold.
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,w$, we have
\begin{align*}
\sum_{0<2s\leq k}\left(\sum_{\bk\in I_0(k,*,s)}\zeta_\calG^\star(\bk)\right)u^{k-2s}w^{s-1}&=-2\sum_{\substack{0\prec\omega\\\omega=m\tau+n\in\ZZ(\tau)}}\frac{(-1)^{m+n}e^{\pi im^2\tau-2\pi imu}}{(\omega-u)^2-w}.
\end{align*}
\item For positive integers $k,s$ satisfying $k\geq 2s$, we have
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\zeta_\calG^\star(\bk)=2\sum_{\substack{0\leq l\leq j<\lfloor\frac k2\rfloor}}\frac{(-1)^l(k-2j-1)!}{2^jj!(k-j-1)!}\binom{j}{l}\binom{k-2j-1}{2s-2l-1}(1-2^{1-k+2j})D^j\zeta_\calG(k-2j).
\end{align*}
In particular,
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\zeta_\calG^\star(\bk)&\in\begin{cases}
\displaystyle\sum_{j=0}^{\lfloor\frac k2\rfloor-1}\QQ D^j\zeta_\calG(k-2j),&k:\mathrm{odd}\\
\widetilde{\calM}_k,&k:\mathrm{even}
\end{cases}.
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
We first prove (i). Setting $v=u$ in the second identity of Theorem~\ref{thm:1var_aoki-ohno} gives
\begin{align*}
\Phi_{\calG,\lambda,0}^\star(u,u,w|x)&=-2\sum_{\substack{0\prec\omega\\\omega=m\tau+n\in\ZZ(\tau)}}\frac{[1-x-u]_\omega}{[x-u]_\omega}\frac{e^{2\pi imx}}{(\omega-u)^2-w}.
\end{align*}
Put $x=\frac12+i(N+\frac12)\Im(\tau)$. By the asymptotic formula for the gamma function, as $N\to\infty$ we have
\begin{align*}
\frac{[1-x-u]_\omega}{[x-u]_\omega}e^{2\pi imx}
&=(-1)^m\frac{(1-x-u)_\omega}{(x-u)_\omega}\prod_{j=1}^m\frac{\sin\pi(1-x-u+j\tau)}{\sin\pi(x-u+j\tau)}\\
&\longrightarrow(-1)^me^{-\pi i\omega}\prod_{j=1}^me^{2\pi i(j\tau-u)}=(-1)^{m+n}e^{\pi im^2\tau-2\pi imu}.
\end{align*}
Moreover, for $m\geq1$ and for $u$ in a sufficiently small neighborhood of the origin, the quantity
\[
\left|\frac{(1-x-u)_{m\tau+n}}{(x-u)_{m\tau+n}}\right|
\]
is nonincreasing in $n$. Thus, taking the limit as $n\to-\infty$ and using the reflection and asymptotic formulas for the gamma function, we obtain
\begin{align*}
\left|\frac{[1-x-u]_\omega}{[x-u]_\omega}e^{2\pi imx}\right|
&\leq\left|\frac{\Gamma(x-u)}{\Gamma(1-x-u)}\right|\prod_{j=1}^{m-1}\left|\frac{\sin\pi(1-x-u+j\tau)}{\sin\pi(x-u+j\tau)}\right|
\ll e^{-cm}
\end{align*}
uniformly for all sufficiently large $N$, with some $c>0$. In the last estimate we used
\[
\left|\frac{\sin\pi(1-x-u+j\tau)}{\sin\pi(x-u+j\tau)}\right|\ll e^{-2\pi\min\{\Im(x),j\Im(\tau)\}}.
\]
For $m=0$, monotonicity in $n$ and the estimates at $n=0$ and as $n\to\infty$ similarly give the bound $O(1)$. Thus (i) follows from the dominated convergence theorem and Proposition~\ref{prop:zeta_limit}.

We next prove (ii). For $\Im(z)>0$, the Lipschitz formula gives
\begin{align*}
\sum_{n\in\ZZ}\frac{(-1)^n}{(z+n)^{2s}}&=\frac{(-2\pi i)^{2s}}{(2s-1)!}\sum_{n=0}^\infty\left(n+\frac12\right)^{2s-1}e^{2\pi i\left(n+\frac 12\right)z}.
\end{align*}
Hence, setting $q=e^{2\pi i\tau}$ and comparing the coefficients of $u^{k-2s}w^{s-1}$ on both sides of (i), we obtain
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\zeta_\calG^\star(\bk)
&=2\binom{k-1}{2s-1}(1-2^{1-k})\zeta(k)\\
&\qquad{}-\frac{2(-2\pi i)^k}{(2s-1)!(k-2s)!}\sum_{\substack{m>0\\n\geq0}}(-1)^m\left(n+\frac12\right)^{2s-1}\left(m+n+\frac12\right)^{k-2s}q^{\frac 12m(m+2n+1)}.
\end{align*}
In the last sum put $a=m,b=m+2n+1$. Then
\begin{align*}
\sum_{\substack{m>0\\n\geq0}}(-1)^m\left(n+\frac12\right)^{2s-1}\left(m+n+\frac12\right)^{k-2s}q^{\frac 12m(m+2n+1)}
&=2^{1-k}\sum_{\substack{0<a<b\\a+b:\mathrm{odd}}}(-1)^a(b-a)^{2s-1}(b+a)^{k-2s}q^{\frac 12ab}\\
&=2^{1-k}\sum_{\substack{m,n>0\\n:\mathrm{odd}}}(n-2m)^{2s-1}(n+2m)^{k-2s}q^{mn}\\
&=2^{1-k}\sum_{m,n>0}(n-2m)^{2s-1}(n+2m)^{k-2s}q^{mn}.
\end{align*}
The second equality follows by splitting the sum according to the parity of $a$. The last equality holds because the terms with $n=2l$ cancel when the indices $m$ and $l$ are interchanged.

Now put $c_j:=[X^j](1-X)^{2s-1}(1+X)^{k-2s}$. The identity
\[
X^{k-1}(1-X^{-1})^{2s-1}(1+X^{-1})^{k-2s}=-(1-X)^{2s-1}(1+X)^{k-2s}
\]
gives $c_{k-j-1}=-c_j$. Hence, by symmetry in $m,n$,
\begin{align*}
2^{1-k}\sum_{m,n>0}(n-2m)^{2s-1}(n+2m)^{k-2s}q^{mn}
&=\sum_{j=0}^{k-1}2^{1-k+j}c_j\sum_{m,n>0}m^jn^{k-j-1}q^{mn}\\
&=-\sum_{0\leq j<\lfloor\frac k2\rfloor}\frac{c_j}{2^j}(1-2^{1-k+2j})\sum_{m,n>0}m^jn^{k-j-1}q^{mn}.
\end{align*}
Moreover, by the Lipschitz formula,
\begin{align*}
D^j\zeta_\calG(k-2j)&=\delta_{j,0}\zeta(k)+\frac{(-2\pi i)^k}{(k-2j-1)!}\sum_{m,n>0}m^jn^{k-j-1}q^{mn}.
\end{align*}
It follows that
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\zeta_\calG^\star(\bk)
&=2\sum_{0\leq j<\lfloor\frac k2\rfloor}\frac{(k-2j-1)!c_j}{2^j(2s-1)!(k-2s)!}(1-2^{1-k+2j})D^j\zeta_\calG(k-2j).
\end{align*}
For $0\leq j<\lfloor\frac k2\rfloor$, the binomial theorem gives
\begin{align*}
\binom{k-1}{2s-1}c_j
&=\binom{k-1}{j}[X^{2s-1}](1-X)^j(1+X)^{k-j-1}\\
&=\binom{k-1}{j}[X^{2s-1}](1-X^2)^j(1+X)^{k-2j-1}\\
&=\binom{k-1}{j}\sum_{l=0}^j(-1)^l\binom jl\binom{k-2j-1}{2s-2l-1},
\end{align*}
which proves the desired identity. For every positive integer $n$ we have $\zeta_\calG(2n)\in\widetilde{\calM}_{2n}$, and Ramanujan's differentiation formulas (see~\cite[Proposition~15]{za2}) give $D\widetilde{\calM}_{2n}\subset\widetilde{\calM}_{2n+2}$. The remaining assertion follows.
\end{proof}

For an admissible index $\bk$, we henceforth write $\zeta_\calG^{\natural,\star}(\bk):=\zeta_\calG^{\natural}(\bk^\star)$.
\begin{Conj}
Let $u,v$ be indeterminates.
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v$, we have
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}(-1)^{a_1+\cdots+a_n}
\zeta_\calG^\natural(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\*
&=\prod_{\omega\in\ZZ_+(\tau)}\left(1+\frac{u}{\omega^2(4\omega^2-v^2)}\right).
\end{align*}
\item In the ring of formal power series in $u,v$, we have
\begin{align*}
&\sum_{0\leq n,m}u^nv^m\sum_{\substack{0\leq a_1,\dots,a_n,b_1,\dots,b_n\\a_1+\cdots+a_n+b_1+\cdots+b_n=m}}
\zeta_\calG^{\natural,\star}(\{1\}^{a_1+1},b_1+3,\dots,\{1\}^{a_n+1},b_n+3)\\*
&=\frac{\displaystyle\prod_{\omega\in\ZZ_+(\tau)}\left(1+\frac{u}{\omega(\omega-v)(2\omega-v)^2}\right)}{\displaystyle\prod_{\omega\in\ZZ_+(\tau)}\left(1-\frac{u}{\omega^2(\omega-v)^2}\right)}.
\end{align*}
\end{enumerate}
\end{Conj}

\begin{Conj}
For positive integers $k,r$ satisfying $k\geq r$, we have
\begin{align*}
\sum_{(k_1,\dots,k_r)\in I(k,r)}\zeta_\calG^{\natural}(1,2k_1+1,\dots,1,2k_r+1)&\in\calR_{\calG,2k+2r}\\
\sum_{(k_1,\dots,k_r)\in I(k,r)}\zeta_\calG^{\natural}(2k_1+1,1,2k_2+1,\dots,1,2k_r+1)&\in\calR_{\calG,2k+2r-1}.
\end{align*}
\end{Conj}
For an admissible index $\bk$, put $\zeta_\calG^{\natural,\sharp}(\bk):=\zeta_\calG^{\natural}(\bk^\sharp)$. Ohno--Zudilin~\cite{ozu} conjectured the two-one formula, which Zhao~\cite[Theorem~1.1]{z} proved. We conjecture the following Eisenstein analogue.
\begin{Conj}\label{conj:zeta_two-one}
For nonnegative integers $n_1,\dots,n_r$ satisfying $n_r\geq 1$, we have
\[
\zeta_\calG^\star(1,\{2\}^{n_1},\dots,1,\{2\}^{n_r})=\zeta^{\natural,\sharp}_\calG(2n_1+1,\dots,2n_r+1).
\]
\end{Conj}

For every admissible index $\bk$ with all components odd, we have $\zeta^{\natural,\sharp}_\calG(\bk)=\xi_{\rot,\calG}^{\sharp}(\bk)$ by definition. Together with Corollary~\ref{cor:1var_kxy}~(iii), this identity shows that the preceding conjecture is a special case of Conjecture~\ref{conj:lambda_two-one}.

\subsection{Fourier expansion}\label{subsec:zeta_g_fourier}
Suppose that $|q|<1$. For an admissible index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\zeta_\calQ(\bk)(q)&:=\sum_{0<n_1<\cdots<n_r}\prod_{i=1}^r\frac{q^{n_i(k_i-1)}}{(1-q^{n_i})^{k_i}}.
\end{align*}
This is obtained by removing the factor $(1-q)^{\wt(\bk)}$ from the multiple $q$-zeta value studied by Bradley~\cite{brad} and Zhao~\cite{zh3}. For an arbitrary index $\bk=(k_1,\dots,k_r)$, set
\begin{align*}
\zeta_\calQ^+(\bk)(q)&:=\sum_{0<n_1<\cdots<n_r}\prod_{i=1}^r\frac{q^{n_i}}{(1-q^{n_i})^{k_i}}.
\end{align*}
In both cases we suppress $q$ when it is clear from the context. We write $\stir nk$ for the Stirling number of the second kind. For each positive integer $k$, define the polynomial $P_k(X)$ and its variant by
\begin{align*}
P_k(X)&:=\sum_{j=1}^k\stir kj\frac{j!}{k!}X^j\\
P_k^+(X)&:=(-1)^kP_k(-X)
\end{align*}
and set $P_0^+(X):=1$. For an admissible index $\bk$ written in the form
\[
(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1),\qquad a_1,\dots,a_s,b_1,\dots,b_s\geq 1,
\]
define
\begin{align*}
\zeta_{\calGQ}(\bk)&:=(-2\pi i)^{\wt(\bk)}\zeta_\calQ(P_{a_1}(Y)P_{b_1}(X)\cdots P_{a_s}(Y)P_{b_s}(X)).
\end{align*}
For an arbitrary index $\bk$ written in the form
\[
(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}),\qquad a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1,
\]
define
\begin{align*}
\zeta_{\calGQ}^+(\bk)&:=(-2\pi i)^{\wt(\bk)}\zeta_\calQ^+(P^+_{a_1}(Y)P^+_{b_1}(X)\cdots P^+_{a_s}(Y)P^+_{b_s}(X)P^+_{a_{s+1}-1}(Y)).
\end{align*}
For an index $\bk=(k_1,\dots,k_r)$, put
\[
g(\bk):=\frac{(-2\pi i)^{k_1+\cdots+k_r}}{(k_1-1)!\cdots(k_r-1)!}\sum_{\substack{0<n_1<\cdots<n_r\\0<m_1,\cdots,m_r}}m_1^{k_1-1}\cdots m_r^{k_r-1}q^{n_1m_1+\cdots+n_rm_r}.
\]
This $q$-series occurs in the Fourier expansion of multiple Eisenstein series and agrees, up to normalization, with the generating function of multiple divisor sums studied by Bachmann--Kühn~\cite{bku3} (see also Bachmann--Tasaka~\cite[Section~2]{bt}). For a positive integer $k$, we have
\[
\frac 1{k!}\sum_{0<n}n^kx^n=\sum_{j=1}^k\stir kj\frac{j!}{k!}\frac{x^{j}}{(1-x)^{j+1}}=\sum_{j=1}^k(-1)^{j+k}\stir kj\frac{j!}{k!}\frac{x}{(1-x)^{j+1}}.
\]
It follows that if $\bk$ has maximal height, then
\[
g(\bk)=\zeta_\calGQ(\bk)=\zeta_\calGQ^+(\bk).
\]
Henceforth, we reserve $g$ for arbitrary functions. We next introduce Goncharov's coproduct, following Goncharov~\cite[Section~2]{gon} and Bachmann--Tasaka~\cite[Sections~3.2--3.3]{bt}. For a nonnegative integer $N$ and $a_0,\dots,a_{N+1}\in\{0,1\}$, consider the formal symbol
\[
I(a_0;a_1,\dots,a_N;a_{N+1}).
\]
Let $\widehat{\calI}$ be the commutative graded $\QQ$-algebra generated by these symbols subject to the following relations, with each such symbol assigned degree $N$.
\begin{enumerate}[(i)]
\item For $a,b\in\{0,1\}$, we have
\[
I(a;\varnothing;b)=1.
\]
\item For nonnegative integers $N,M$ and $a,b,a_1,\dots,a_{N+M}\in\{0,1\}$, we have
\[
I(a;a_1,\dots,a_N;b)I(a;a_{N+1},\dots,a_{N+M};b)=\sum_{\sigma\in\mathfrak{S}_{N,M}}I(a;a_{\sigma^{-1}(1)},\dots,a_{\sigma^{-1}(N+M)};b),
\]
where
\[
\mathfrak{S}_{N,M}:=\left\{\sigma\in\mathfrak{S}_{N+M}\bigg|\sigma(1)<\cdots<\sigma(N),\quad \sigma(N+1)<\cdots<\sigma(N+M)\right\}.
\]
\item For a nonnegative integer $N$ and $a_0,\dots,a_{N+1},b\in\{0,1\}$, we have
\begin{align*}
I(a_0;a_1,\dots,a_N;a_{N+1})=\sum_{j=0}^NI(a_0;a_1,\dots,a_j;b)I(b;a_{j+1},\dots,a_N;a_{N+1}).
\end{align*}
\item For a positive integer $N$ and $a_0,\dots,a_N\in\{0,1\}$, we have
\[
I(a_0;a_1,\dots,a_N;a_0)=0.
\]
\end{enumerate}

It follows that
\[
I(a_0;a_1,\dots,a_N;a_{N+1})=(-1)^NI(a_{N+1};a_N,\dots,a_1;a_0).
\]
We define Goncharov's coproduct $\Delta:\widehat{\calI}\to\widehat{\calI}\otimes\widehat{\calI}$ by
\begin{align*}
&\Delta(I(a_0;a_1,\dots,a_N;a_{N+1}))\\*
&:=\sum_{\substack{0\leq k\leq N\\0=i_0<i_1<\cdots<i_k<i_{k+1}=N+1}}\prod_{j=0}^kI(a_{i_j};a_{i_j+1},\dots,a_{i_{j+1}-1};a_{i_{j+1}})\otimes I(a_0;a_{i_1},\dots,a_{i_k};a_{N+1})
\end{align*}
and extend it by $\QQ$-linearity. Following Bachmann--Tasaka~\cite[Eq.~(15)]{bt}, we reverse the order of the tensor factors in Goncharov's formula~\cite[Eq.~(27)]{gon}. By Goncharov~\cite[Proposition~2.2]{gon}, the map $\Delta$ is an algebra homomorphism. Put $\widehat{\calI}^1:=\widehat{\calI}/I(0;0;1)\widehat{\calI}$. Since
\[
\Delta(I(0;0;1))=I(0;0;1)\otimes 1+1\otimes I(0;0;1),
\]
the map $\Delta$ induces a map $\Delta:\widehat{\calI}^1\to\widehat{\calI}^1\otimes \widehat{\calI}^1$. We use the same notation for $I(a_0;a_1,\dots,a_N;a_{N+1})$ and its image in $\widehat{\calI}^1$. As $\bk$ ranges over all indices, the elements
\[
I(0;1,\{0\}^{k_1-1},\dots,1,\{0\}^{k_r-1};1)
\]
form a $\QQ$-basis of $\widehat{\calI}^1$ by~\cite[Proposition~3.5]{bt}. Thus the correspondence
\[
YX^{k_1-1}\cdots YX^{k_r-1}\longleftrightarrow I(0;1,\{0\}^{k_1-1},\dots,1,\{0\}^{k_r-1};1)
\]
identifies $\widehat{\calI}^1$ with the shuffle algebra $(\mathfrak{H}^1,\sh)$, where $\mathfrak{H}^1:=\QQ\oplus Y\mathfrak{H}$. Setting $\mathfrak{H}^0:=\QQ\oplus Y\mathfrak{H}X$, we see from the definition that
\[
\Delta(\mathfrak{H}^0)\subset \mathfrak{H}^1\otimes \mathfrak{H}^0.
\]
For a commutative $\QQ$-algebra $A$ and $\QQ$-linear maps
\[
f:\mathfrak{H}^1\to A,\quad g:\mathfrak{H}^0\to A,
\]
define their convolution by
\[
(f\circledast g)(w):=\nabla((f\otimes g)(\Delta(w))),\qquad w\in\mathfrak{H}^0,
\]
where $\nabla: A\otimes A\to A$ is multiplication in $A$. If $g$ is defined on $\mathfrak{H}^1$, we define $f\circledast g$ on $\mathfrak{H}^1$ in the same way. Next, for arbitrary nonnegative integers $n,m$ and $w\in\mathfrak{H}^0$, we require that
\begin{align*}
\zeta^{\sh}(w\sh X^n\sh Y^m)&=\delta_{n,0}\delta_{m,0}\zeta(w).
\end{align*}
This defines $\zeta^{\sh}$ on all of $\mathfrak{H}$. It is known that for any $w_1,w_2\in\mathfrak{H}$ we have
\[
\zeta^{\sh}(w_1)\zeta^{\sh}(w_2)=\zeta^{\sh}(w_1\sh w_2)
\]
(see Ihara--Kaneko--Zagier~\cite[Proposition~1]{ikz} and Bachmann--Tasaka~\cite[Proposition~3.7]{bt}). It follows that for any nonnegative integer $n$ and any index $(k_1,\dots,k_r)$ we have
\[
\zeta^{\sh}(I(0;\{0\}^n,1,\{0\}^{k_1-1},\dots,1,\{0\}^{k_r-1};1))=\zeta^{\sh}(X^nYX^{k_1-1}\cdots YX^{k_r-1}).
\]
Henceforth, set $q=e^{2\pi i\tau}$. For a nonnegative integer $n$ and an index $\bk=(k_1,\dots,k_r)$, define
\begin{align*}
\zeta_n^*(\bk;T)&:=[t^n]\zeta^*(\bk;t;T)=(-1)^n\sum_{\substack{0\leq e_1,\dots,e_r\\e_1+\cdots+e_r=n}}\left(\prod_{j=1}^r\binom{k_j+e_j-1}{e_j}\right)\zeta^*(k_1+e_1,\dots,k_r+e_r;T)\\
\zeta_n^*(\bk)&:=\zeta_n^*(\bk;0),\quad \zeta^*(\bk):=\zeta^*(\bk;0).
\end{align*}

\begin{Lem}[Bouillot~\cite{bo}, Bachmann--Kanno--Maesaka~{\cite[Lemma~3.12]{bkm}}]\label{lem:pm_bouillot}
For every nonempty index $\bk=(k_1,\dots,k_r)$ and every $t\in\CC\setminus\ZZ$, we have
\[
\widehat{\zeta}^{\pm}(\bk;t)=\sum_{i=1}^r\sum_{l=1}^{k_i}\widehat{\zeta}^{\pm}(l;t)\sum_{\substack{0\leq a,b\\a+b=k_i-l}}(-1)^{k_1+\cdots+k_{i-1}+a}\zeta_a^*(k_{i-1},\dots,k_1;\mp \pi i)\zeta_b^*(k_{i+1},\dots,k_r).
\]
\end{Lem}

\begin{proof}
The $+$ case follows by reversing the order of the components of the indices in Bachmann--Kanno--Maesaka~\cite[Lemma~3.12]{bkm} and comparing coefficients. For the $-$ case, the identity
\[
\widehat{\zeta}^-(\bk;t)=\overline{\widehat{\zeta}^+(\bk;\overline{t})}
\]
reduces the assertion to the $+$ case.
\end{proof}

For a nonnegative integer $n$ and an index $\bk=(k_1,\dots,k_r)$, write
\begin{align*}
\zeta_n^{\sh}(\bk):=\zeta^{\sh}(X^nYX^{k_1-1}\cdots YX^{k_r-1}).
\end{align*}
For a commutative $\CC$-algebra $A$ and a $\QQ$-linear map $f:\mathfrak{H}^1\to A$, define the noncommutative formal power series in $X,Y$ given by
\[
\Phi_f(X,Y):=\sum_{0\leq r}\sum_{1\leq k_1,\dots,k_r}f(k_1,\dots,k_r)YX^{k_1-1}\cdots YX^{k_r-1}.
\]
Let $\{X,Y\}^\times$ denote the set of all words in $X,Y$. Write Drinfeld's KZ associator~\cite{dr1,dr2} and the correction factor arising in its regularization as
\begin{align*}
\Phi_{\KZ}(X,Y)&:=\sum_{w\in\{X,Y\}^\times}\zeta^{\sh}(w)w\\
\Phi_{\corr}(Y)&:=\exp\left(\sum_{2\leq n}\frac{(-1)^{n-1}}{n}\zeta(n)Y^n\right)=\sum_{0\leq n}\zeta^*(\{1\}^n)Y^n.
\end{align*}
For the expression of the KZ associator in terms of multiple zeta values, see Le--Murakami~\cite[Appendix]{lm2} and Furusho~\cite[Proposition~3.2.3]{fu1}. Our convention differs from that of Furusho~\cite{fu1} in that we change the sign of the second variable and reverse each word. By the regularization theorem of Ihara--Kaneko--Zagier~\cite[Theorem~1]{ikz}, for every nonnegative integer $n$ and every admissible index $\bk$ we have
\[
\sum_{0\leq m}\zeta^{*}_n(\bk,\{1\}^m)t^m=\left(\sum_{0\leq m}\zeta^*(\{1\}^m)t^m\right)\sum_{0\leq m}\zeta^{\sh}_n(\bk,\{1\}^m)t^m.
\]
Taking $n=0$ and collecting the constant term and the coefficients of the words beginning with $Y$, we obtain
\[
\Phi_{\zeta^*}(X,Y)=\Phi_{\zeta^{\sh}}(X,Y)\Phi_{\corr}(Y).
\]
For this formulation of the regularization theorem in terms of noncommutative power series, see also Racinet~\cite[Corollaire 2.4.15]{rac} and Furusho~\cite[Eq.~(1.4)]{fu2}. Moreover, the definition gives
\[
\Phi_{\corr}(Y)\Phi_{\corr}(-Y)=\frac{\sin\pi Y}{\pi Y}.
\]
We henceforth write
\[
\widehat{\Phi}^{\pm}(X,Y;t):=\Phi_{\widehat{\zeta}^{\pm}(\cdot;t)}(X,Y).
\]
For a word $w$, we denote its reversal by $\rev(w)$.

\begin{Lem}\label{lem:phi_bouillot}
For $t\in\CC\setminus \ZZ$, we have
\begin{align*}
\Phi_{\corr}(Y)\widehat{\Phi}^{\pm}(X,Y;t)\Phi_{\corr}(Y)^{-1}=1+\frac{e^{\pm 2\pi iY}-1}{\pm 2\pi i}\sum_{1\leq k}\widehat{\zeta}^{\pm}(k;t)(\Phi_{\KZ}^{-1}(X,Y)X\Phi_{\KZ}(X,Y))^{k-1}.
\end{align*}
\end{Lem}

\begin{proof}
We follow the argument in the proof by Kawamura--Maesaka~\cite[Lemma~2.5]{km}. By the regularization theorem, for every nonnegative integer $n$ and every admissible index $\bk$ we have
\begin{align*}
\sum_{0\leq m}\zeta_n^*(\bk,\{1\}^m;T)u^m=e^{Tu}\Phi_{\corr}(u)\sum_{0\leq m}\zeta_n^{\sh}(\bk,\{1\}^m)u^m.
\end{align*}
The shuffle antipode relation gives
\[
\Phi_{\KZ}(X,Y)^{-1}=\sum_{w\in\{X,Y\}^\times}(-1)^{\wt(w)}\zeta^{\sh}(\rev(w))w.
\]
Using these identities and Lemma~\ref{lem:pm_bouillot}, we obtain
\begin{align*}
\widehat{\Phi}^{\pm}(X,Y;t)-1&=e^{\pm \pi iY}\Phi_{\corr}(-Y)Y\Phi_{\KZ}(X,Y)^{-1}\left(\sum_{1\leq k}\widehat{\zeta}^{\pm}(k;t)X^{k-1}\right)\Phi_{\KZ}(X,Y)\Phi_{\corr}(Y).
\end{align*}
Simplifying by means of the identity
\[
e^{\pm \pi i Y}\Phi_{\corr}(Y)\Phi_{\corr}(-Y)Y=e^{\pm \pi iY}\frac{\sin\pi Y}{\pi}=\frac{e^{\pm 2\pi iY}-1}{\pm 2\pi i}
\]
gives the desired formula.
\end{proof}
For a positive integer $k$, we henceforth write
\begin{align*}
P_k^-(X):=P_k(X),\quad P_0^-(X):=1,\quad \zeta_{\calQ}^-:=\zeta_\calQ.
\end{align*}
For a positive integer $N$ and an index $\bk=(k_1,\dots,k_r)$, set
\begin{align*}
\zeta_{\calQ,N}^{-}(\bk)&:=\sum_{0<n_1<\cdots<n_r<N}\prod_{i=1}^r\frac{q^{n_i(k_i-1)}}{(1-q^{n_i})^{k_i}}\\
\zeta_{\calQ,N}^{+}(\bk)&:=\sum_{0<n_1<\cdots<n_r<N}\prod_{i=1}^r\frac{q^{n_i}}{(1-q^{n_i})^{k_i}}.
\end{align*}
For an index $\bk$ written in the form
\[
(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}),\qquad a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1,
\]
we then define
\[
\zeta_{\calGQ,N}^{\pm}(\bk):=(-2\pi i)^{\wt(\bk)}\zeta_{\calQ,N}^{\pm}(P_{a_1}^{\pm}(Y)P_{b_1}^{\pm}(X)\cdots P_{a_s}^{\pm}(Y)P_{b_s}^{\pm}(X)P_{a_{s+1}-1}^{\pm}(Y)).
\]
We write $\Phi^{\pm}_{\calGQ,N}:=\Phi_{\zeta^{\pm}_{\calGQ,N}}$.
\begin{Lem}\label{lem:phi_gq}
For every positive integer $N$, we have
\begin{align*}
\Phi_{\calGQ,N}^{\pm}(X,Y)=\prod_{n=1}^{N-1}\left(1+\frac{e^{\pm 2\pi iY}-1}{\pm 2\pi i}\sum_{1\leq k}\widehat{\zeta}^{\pm}(k;n\tau)X^{k-1}\right).
\end{align*}
\end{Lem}

\begin{proof}
The generating function for the Stirling numbers of the second kind gives
\[
\sum_{0\leq j}(-2\pi i)^jP_j^{\pm}(Y)u^j=\frac 1{1\pm Y(e^{\pm 2\pi iu}-1)}=\sum_{0\leq j}(-2\pi i)^j\left(\frac{e^{\pm 2\pi iu}-1}{\pm 2\pi i}\right)^jY^j.
\]
We can therefore write
\begin{align*}
\Phi_{\calGQ,N}^{\pm}(X,Y)&=\sum_{0\leq s}\sum_{\substack{1\leq a_1,\dots,a_s\\1\leq b_1,\dots,b_s\\0\leq c}}(-2\pi i)^{a_1+\cdots+a_s+b_1+\cdots+b_s+c}\zeta_{\calQ,N}^{\pm}(P_{a_1}^{\pm}(Y)P_{b_1}^{\pm}(X)\cdots P_{a_s}^{\pm}(Y)P_{b_s}^{\pm}(X)P_c^{\pm}(Y))\\*
&\qquad\cdot Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s}Y^c\\
&=\sum_{0\leq s}\sum_{\substack{1\leq j_1,\dots,j_{s}, 0\leq j_{s+1}\\1\leq b_1,\dots,b_s}}(-2\pi i)^{j_1+\cdots+j_{s+1}+b_1+\cdots+b_s}\zeta_{\calQ,N}^{\pm}(Y^{j_1}P_{b_1}^{\pm}(X)\cdots Y^{j_s}P_{b_s}^{\pm}(X)Y^{j_{s+1}})\\*
&\qquad\cdot\left(\frac{e^{\pm 2\pi iY}-1}{\pm 2\pi i}\right)^{j_1}X^{b_1}\cdots \left(\frac{e^{\pm 2\pi iY}-1}{\pm 2\pi i}\right)^{j_s}X^{b_s}\left(\frac{e^{\pm 2\pi iY}-1}{\pm 2\pi i}\right)^{j_{s+1}}\\
&=\sum_{0\leq r}\sum_{1\leq k_1,\dots,k_r}(-2\pi i)^{k_1+\cdots+k_r}\zeta_{\calQ,N}^{\pm}(YP_{k_1-1}^{\pm}(X)\cdots YP_{k_r-1}^{\pm}(X))\prod_{j=1}^r\left(\frac{e^{\pm 2\pi iY}-1}{\pm 2\pi i}X^{k_j-1}\right),
\end{align*}
where the last equality uses $P_0^{\pm}(X)=1$. On the other hand, the Lipschitz formula gives
\begin{align*}
\widehat{\zeta}^+(1;n\tau)&=-2\pi i\frac{q^n}{1-q^n}\\
\widehat{\zeta}^-(1;n\tau)&=-2\pi i\frac{1}{1-q^n}\\
\widehat{\zeta}^{\pm}(k;n\tau)&=\frac{(-2\pi i)^k}{(k-1)!}\sum_{1\leq m}m^{k-1}q^{nm},\qquad k\geq 2.
\end{align*}
These identities can be rewritten as
\begin{align*}
\widehat{\zeta}^-(k;n\tau)&=\frac{(-2\pi i)^k}{1-q^n}P_{k-1}^-\left(\frac{q^n}{1-q^n}\right)\\
\widehat{\zeta}^+(k;n\tau)&=\frac{(-2\pi i)^kq^n}{1-q^n}P_{k-1}^+\left(\frac{1}{1-q^n}\right).
\end{align*}
Hence
\[
(-2\pi i)^{k_1+\cdots+k_r}\zeta_{\calQ,N}^{\pm}(YP_{k_1-1}^{\pm}(X)\cdots YP_{k_r-1}^{\pm}(X))=\sum_{0<n_1<\cdots<n_r<N}\prod_{j=1}^r\widehat{\zeta}^{\pm}(k_j;n_j\tau).
\]
Substituting this into the expression for the generating function above and rearranging gives the desired identity.
\end{proof}
For an index $\bk$, set
\begin{align*}
\zeta^{\pm}_{\calG,N}(\bk)(\tau):=\sum_{\substack{0\leq j\\(\bk_0,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq\varnothing}}\zeta^*(\bk_0)\sum_{0<n_1<\cdots<n_j<N}\prod_{i=1}^j\widehat{\zeta}^{\pm}(\bk_i;n_i\tau).
\end{align*}
We use this notation only in this section. For an index $\bk$ of maximal height, Bachmann~\cite{bac4} gave the Fourier expansion of the multiple Eisenstein series, and Bachmann--Tasaka~\cite[Theorem~1.1]{bt} expressed it in terms of Goncharov's coproduct as
\[
\zeta_\calG(\bk)=(\zeta^{\sh}\circledast \zeta_\calGQ)(\bk).
\]
The following theorem generalizes this representation.
\begin{Thm}\label{thm:zeta_g_fourier}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every admissible index $\bk$, we have
\begin{align*}
\zeta_\calG(\bk)&=(\zeta^{\sh}\circledast \zeta_\calGQ)(\bk).
\end{align*}
\item For every index $\bk$, we have
\begin{align*}
\zeta_\calG^+(\bk)&=\sum_{\substack{0\leq m\\(\bl,\{1\}^m)=\bk}}(\zeta^{\sh}\circledast \zeta_\calGQ^+)(\bl)\zeta^*(\{1\}^m).
\end{align*}
In particular, for an admissible index $\bk$, we have
\begin{align*}
\zeta_\calG^+(\bk)&=(\zeta^{\sh}\circledast \zeta_\calGQ^+)(\bk).
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
For a positive integer $N$, we have
\begin{align*}
\Phi_{\zeta_{\calG,N}^{\pm}}(X,Y)&=\Phi_{\zeta^*}(X,Y)\prod_{n=1}^{N-1}\widehat{\Phi}^{\pm}(X,Y;n\tau)\\
&=\Phi_{\zeta^{\sh}}(X,Y)\left(\prod_{n=1}^{N-1}\Phi_{\corr}(Y)\widehat{\Phi}^{\pm}(X,Y;n\tau)\Phi_{\corr}(Y)^{-1}\right)\Phi_{\corr}(Y)\\
&=\Phi_{\zeta^{\sh}}(X,Y)\Phi^{\pm}_{\calGQ,N}(\Phi_{\KZ}(X,Y)^{-1}X\Phi_{\KZ}(X,Y),Y)\Phi_{\corr}(Y)\\
&=\Phi_{\zeta^{\sh}\circledast\zeta_{\calGQ,N}^{\pm}}(X,Y)\Phi_{\corr}(Y).
\end{align*}
The penultimate equality follows by combining Lemmas~\ref{lem:phi_bouillot} and~\ref{lem:phi_gq}. For the last equality, set $x_0=Y,x_1=X$ in Burmester--Confurius--Kühn~\cite[Remark~3.21, Lemma~3.25]{bck} and retain the constant term and the terms corresponding to words beginning with $Y$. This gives, for every $\QQ$-linear map $f:\mathfrak{H}^1\to A$,
\[
\Phi_{\zeta^{\sh}\circledast f}(X,Y)=\Phi_{\zeta^{\sh}}(X,Y)\Phi_f(\Phi_{\KZ}(X,Y)^{-1}X\Phi_{\KZ}(X,Y),Y).
\]
For the Ihara product used here, see also Racinet~\cite[Section~3.1]{rac}. Comparing coefficients in the expansion of $\Phi_{\zeta_{\calG,N}^{\pm}}(X,Y)$ obtained above, we find, for every index $\bk$,
\begin{align*}
\zeta_{\calG,N}^{\pm}(\bk)&=\sum_{\substack{0\leq m\\(\bl,\{1\}^m)=\bk}}(\zeta^{\sh}\circledast \zeta_{\calGQ,N}^{\pm})(\bl)\zeta^*(\{1\}^m).
\end{align*}
Letting $N\to\infty$ in the $+$ case gives (ii). In the $-$ case, for admissible $\bk$, letting $N\to\infty$ gives (i).
\end{proof}

We next extend $\zeta_{\calGQ}$ to arbitrary words and rewrite Theorem~\ref{thm:zeta_g_fourier}~(i) as an identity of noncommutative formal power series. For $w\in\mathfrak{H}^0$ and nonnegative integers $m,n$, set
\[
\zeta_{\calGQ}^{\sh}(w\sh X^m\sh Y^n):=\delta_{m,0}\delta_{n,0}\zeta_{\calGQ}(w).
\]
This defines $\zeta_{\calGQ}^{\sh}$ on $\mathfrak{H}$. We use it to define the noncommutative formal power series in $X,Y$ given by
\[
\Phi_{\calGQ}^{\sh}(X,Y):=\sum_{w\in\{X,Y\}^{\times}}\zeta_{\calGQ}^{\sh}(w)w.
\]
We use the analogous notation $\Phi_{\calG}^{\sh}(X,Y)$ for the generating series of $\zeta_\calG^{\sh}$ over all words. For a noncommutative formal power series $\Phi$ in $X,Y$ and a word $w\in\mathfrak{H}$, we write $[w]\Phi$ for the coefficient of $w$ in $\Phi$.
We extend this notation by linearity in $w$. For a word $u\in\mathfrak{H}$, define a linear operator $\partial_u$ on noncommutative formal power series in $X,Y$ by
\[
[w]\partial_u\Phi:=[w\sh u]\Phi.
\]
In particular, $\partial_X$ and $\partial_Y$ are derivations satisfying
\begin{align*}
\partial_X(X)&=1,\quad \partial_X(Y)=0\\
\partial_Y(X)&=0,\quad \partial_Y(Y)=1.
\end{align*}
\begin{Thm}\label{thm:phi_fourier}
In the ring of noncommutative power series in $X,Y$, we have
\begin{align*}
\Phi_{\calG}^{\sh}(X,Y)&=\Phi_{\KZ}(X,Y)\Phi_{\calGQ}^{\sh}(\Phi_{\KZ}(X,Y)^{-1}X\Phi_{\KZ}(X,Y),Y).
\end{align*}
\end{Thm}

\begin{proof}
First, for every $w\in\frakH$ we have
\begin{align*}
\zeta^{\sh}(w\sh X)=\zeta^{\sh}(w\sh Y)=0.
\end{align*}
Hence
\[
\partial_X\Phi_{\KZ}(X,Y)=\partial_Y\Phi_{\KZ}(X,Y)=0.
\]
By Corollary~\ref{cor:reg} and the definitions, $\Phi_{\calG}^{\sh}$ and $\Phi_{\calGQ}^{\sh}$ have the same property. The preceding identities give
\[
\partial_X(\Phi_{\KZ}(X,Y)^{-1}X\Phi_{\KZ}(X,Y))=1,\quad\partial_Y(\Phi_{\KZ}(X,Y)^{-1}X\Phi_{\KZ}(X,Y))=0.
\]
Thus both sides of the identity to be proved are annihilated by $\partial_X$ and $\partial_Y$. Since both have constant term $1$, it suffices to compare the coefficients of words beginning with $Y$ and ending with $X$. For an admissible index $\bk=(k_1,\dots,k_r)$, the expression for the Ihara product shows that the coefficient of $YX^{k_1-1}\cdots YX^{k_r-1}$ on the right-hand side is $(\zeta^{\sh}\circledast \zeta_{\calGQ})(\bk)$. By Theorem~\ref{thm:zeta_g_fourier}~(i), this equals $\zeta_{\calG}(\bk)$, as required.
\end{proof}

\subsection{Differentiation formula}\label{subsec:diff}

We restate, in our notation, a formula proved in joint work with Bachmann and Kanno.
\begin{Thm}[Bachmann--Kanno--Maesaka~\cite{bkm}]\label{thm:plus_diff}
For every index $\bk$, we have
\begin{align*}
D\zeta_\calG^+(\bk)&=\zeta_\calG^+(\bk* (2)-\bk\sh(2)).
\end{align*}
\end{Thm}

On $\frakH$, define the product $\hsh$ recursively for words $w_1,w_2$ and letters $u_1,u_2\in\{X,Y\}$ by
\begin{align*}
w_1\hsh 1&=1\hsh w_1=w_1\\
w_1u_1\hsh w_2u_2&=(w_1\hsh w_2u_2)u_1+(w_1u_1\hsh w_2)u_2+\delta_{u_1,u_2} (w_1\hsh w_2)u_1.
\end{align*}
This is a special case of the quasi-shuffle product. The product of two elements of $\frakH^1$ again belongs to $\frakH^1$. We henceforth write $\zeta_{\calQ,N}$ for the function denoted by $\zeta_{\calQ,N}^-$ in the preceding subsection.

\begin{Lem}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every positive integer $N$ and every index $\bk$, we have
\[
\zeta_{\calQ,N}(\bk\hsh (1))=(N-1)\zeta_{\calQ,N}(\bk)+\sum_{n=1}^{N-1}\frac{q^n}{1-q^n}\zeta_{\calQ,N-n}(\bk).
\]
\item For every positive integer $N$ and every index $\bk$, we have
\[
\zeta_{\calQ,N}(\bk\hsh (2))=q\frac{d}{dq}\zeta_{\calQ,N}(\bk)+\sum_{n=1}^{N-1}\frac{q^n}{(1-q^n)^2}\zeta_{\calQ,N-n}(\bk).
\]
\end{enumerate}
\end{Lem}

\begin{proof}
We first prove (i). For the empty index $\bk$, the assertion follows from the identity
\begin{align*}
\sum_{n=1}^{N-1}\frac1{1-q^n}=N-1+\sum_{n=1}^{N-1}\frac{q^n}{1-q^n}.
\end{align*}
It suffices to show that if (i) holds for an index $\bk$, then it also holds for the indices $\bk_{\up},\bk_{\to}$ whenever they are defined. Iterating these steps proves (i) for every index. When considering $\bk_{\up}$, we assume that $\bk$ is nonempty. First, for $\bk_{\up}$, the definition gives
\begin{align*}
\zeta_{\calQ,N}(\bk_{\up}\hsh (1))&=\zeta_{\calQ,N}(\bk_{\up},1)+\zeta_{\calQ,N}((\bk\hsh (1))_{\up})\\
&=\sum_{l=1}^{N-1}\left(\frac 1{1-q^l}\zeta_{\calQ,l}(\bk_{\up})+\frac{q^l}{1-q^l}(\zeta_{\calQ,l+1}(\bk\hsh (1))-\zeta_{\calQ,l}(\bk\hsh (1)))\right).
\end{align*}
On the other hand,
\begin{align*}
&\sum_{n=1}^{N-1}\frac{q^n}{1-q^n}\zeta_{\calQ,N-n}(\bk_{\up})\\*
&=\sum_{\substack{0<n,m\\n+m<N}}\frac{q^n}{1-q^n}\frac{q^m}{1-q^m}(\zeta_{\calQ,m+1}(\bk)-\zeta_{\calQ,m}(\bk))\\
&=\sum_{\substack{0<n,m\\n+m<N}}\frac{q^{n+m}}{1-q^{n+m}}\left(\frac{q^n}{1-q^n}+\frac{q^m}{1-q^m}+1\right)(\zeta_{\calQ,m+1}(\bk)-\zeta_{\calQ,m}(\bk))\\
&=\sum_{l=1}^{N-1}\frac{q^l}{1-q^l}\left(\sum_{n=1}^{l-1}\frac{q^n}{1-q^n}(\zeta_{\calQ,l-n+1}(\bk)-\zeta_{\calQ,l-n}(\bk))+\zeta_{\calQ,l}(\bk_{\up})+\zeta_{\calQ,l}(\bk)\right),\qquad l:=n+m.
\end{align*}
Thus, using (i) for $\bk$, we obtain
\begin{align*}
&\zeta_{\calQ,N}(\bk_{\up}\hsh (1))-\sum_{n=1}^{N-1}\frac{q^n}{1-q^n}\zeta_{\calQ,N-n}(\bk_{\up})\\*
&=\sum_{l=1}^{N-1}\left(\zeta_{\calQ,l}(\bk_{\up})+\frac{q^l}{1-q^l}(l\zeta_{\calQ,l+1}(\bk)-(l-1)\zeta_{\calQ,l}(\bk)-\zeta_{\calQ,l}(\bk))\right)\\
&=\sum_{l=1}^{N-1}\left(\zeta_{\calQ,l}(\bk_{\up})+l(\zeta_{\calQ,l+1}(\bk_{\up})-\zeta_{\calQ,l}(\bk_{\up}))\right)\\
&=(N-1)\zeta_{\calQ,N}(\bk_{\up}),
\end{align*}
as desired. Next, for $\bk_{\to}$, the definition gives
\begin{align*}
\zeta_{\calQ,N}(\bk_{\to}\hsh (1))&=\zeta_{\calQ,N}(\bk_{\to},1)+\zeta_{\calQ,N}(\bk\hsh (1), 1)+\zeta_{\calQ,N}(\bk, 1).
\end{align*}
On the other hand,
\begin{align*}
&\sum_{n=1}^{N-1}\frac{q^n}{1-q^n}\zeta_{\calQ,N-n}(\bk_{\to})\\*
&=\sum_{\substack{0<n,m\\n+m<N}}\frac{q^n}{1-q^n}\frac{1}{1-q^m}\zeta_{\calQ,m}(\bk)\\
&=\sum_{\substack{0<n,m\\n+m<N}}\left(\frac 1{1-q^{n+m}}\left(\frac{q^n}{1-q^n}+\frac{1}{1-q^m}\right)-\frac 1{1-q^m}\right)\zeta_{\calQ,m}(\bk)\\
&=\sum_{l=1}^{N-1}\frac{1}{1-q^l}\sum_{n=1}^{l-1}\frac{q^n}{1-q^n}\zeta_{\calQ,l-n}(\bk)-\sum_{m=1}^{N-1}\frac{N-m-1}{1-q^m}\zeta_{\calQ,m}(\bk)+\zeta_{\calQ,N}(\bk_{\to},1),\qquad l:=n+m.
\end{align*}
Thus, using (i) for $\bk$, we obtain
\begin{align*}
&\zeta_{\calQ,N}(\bk_{\to}\hsh (1))-\sum_{n=1}^{N-1}\frac{q^n}{1-q^n}\zeta_{\calQ,N-n}(\bk_{\to})\\*
&=\sum_{l=1}^{N-1}\frac{1}{1-q^l}\left((l-1)\zeta_{\calQ,l}(\bk)+(N-l-1)\zeta_{\calQ,l}(\bk)\right)+\zeta_{\calQ,N}(\bk_{\to})\\
&=(N-1)\zeta_{\calQ,N}(\bk_{\to}),
\end{align*}
as desired. This proves (i).

We next prove (ii). For the empty index $\bk$, the assertion is immediate from the definition. As in (i), we show that if (ii) holds for an index $\bk$, then it also holds for the indices $\bk_{\up},\bk_{\to}$ whenever they are defined. When considering $\bk_{\up}$, we assume that $\bk$ is nonempty. First, for $\bk_{\up}$, the definition gives
\begin{align*}
\zeta_{\calQ,N}(\bk_{\up}\hsh (2))&=\zeta_{\calQ,N}((\bk\hsh (2))_{\up})+\zeta_{\calQ,N}((\bk_{\up}\hsh (1))_{\up})+\zeta_{\calQ,N}((\bk\hsh (1))_{\up})\\
&=\sum_{l=1}^{N-1}\frac{q^l}{1-q^l}(\zeta_{\calQ,l+1}(\bk\hsh (2))-\zeta_{\calQ,l}(\bk\hsh (2)))\\
&\qquad{}+\sum_{l=1}^{N-1}\frac{q^l}{(1-q^l)^2}\left(\zeta_{\calQ,l+1}(\bk\hsh (1))-\zeta_{\calQ,l}(\bk\hsh (1))+\zeta_{\calQ,l}(\bk_{\up})\right).
\end{align*}
On the other hand, by (i),
\begin{align*}
&\sum_{n=1}^{N-1}\frac{q^n}{(1-q^n)^2}\zeta_{\calQ,N-n}(\bk_{\up})\\*
&=\sum_{\substack{0<n,m\\n+m<N}}\frac{q^n}{(1-q^n)^2}\frac{q^m}{1-q^m}(\zeta_{\calQ,m+1}(\bk)-\zeta_{\calQ,m}(\bk))\\
&=\sum_{\substack{0<n,m\\n+m<N}}\left(\frac{q^{n+m}}{1-q^{n+m}}\frac{q^n}{(1-q^n)^2}+\frac{q^{n+m}}{(1-q^{n+m})^2}\left(\frac{q^n}{1-q^n}+\frac1{1-q^m}\right)\right)(\zeta_{\calQ,m+1}(\bk)-\zeta_{\calQ,m}(\bk))\\
&=\sum_{l=1}^{N-1}\frac{q^l}{1-q^l}\sum_{n=1}^{l-1}\frac{q^n}{(1-q^n)^2}(\zeta_{\calQ,l-n+1}(\bk)-\zeta_{\calQ,l-n}(\bk))\\
&\quad+\sum_{l=1}^{N-1}\frac{q^l}{(1-q^l)^2}\left(\sum_{n=1}^{l-1}\frac{q^n}{1-q^n}(\zeta_{\calQ,l-n+1}(\bk)-\zeta_{\calQ,l-n}(\bk))+\zeta_{\calQ,l}(\bk_{\up})+\zeta_{\calQ,l}(\bk)\right),\qquad l:=n+m\\
&=\sum_{l=1}^{N-1}\frac{q^l}{1-q^l}\sum_{n=1}^{l-1}\frac{q^n}{(1-q^n)^2}(\zeta_{\calQ,l-n+1}(\bk)-\zeta_{\calQ,l-n}(\bk))\\
&\quad+\sum_{l=1}^{N-1}\frac{q^l}{(1-q^l)^2}\left(\zeta_{\calQ,l+1}(\bk\hsh (1))-\zeta_{\calQ,l}(\bk\hsh (1))-l(\zeta_{\calQ,l+1}(\bk)-\zeta_{\calQ,l}(\bk))+\zeta_{\calQ,l}(\bk_{\up})\right).
\end{align*}
Thus, using (ii) for $\bk$, we obtain
\begin{align*}
&\zeta_{\calQ,N}(\bk_{\up}\hsh (2))-\sum_{n=1}^{N-1}\frac{q^n}{(1-q^n)^2}\zeta_{\calQ,N-n}(\bk_{\up})\\*
&=\sum_{l=1}^{N-1}\left(\frac{q^l}{1-q^l}q\frac{d}{dq}(\zeta_{\calQ,l+1}(\bk)-\zeta_{\calQ,l}(\bk))+\frac{lq^l}{(1-q^l)^2}(\zeta_{\calQ,l+1}(\bk)-\zeta_{\calQ,l}(\bk))\right)\\
&=q\frac{d}{dq}\sum_{l=1}^{N-1}\frac{q^l}{1-q^l}(\zeta_{\calQ,l+1}(\bk)-\zeta_{\calQ,l}(\bk))\\
&=q\frac{d}{dq}\zeta_{\calQ,N}(\bk_{\up}),
\end{align*}
as desired. Next, for $\bk_{\to}$, the definition gives
\begin{align*}
\zeta_{\calQ,N}(\bk_{\to}\hsh (2))&=\zeta_{\calQ,N}(\bk\hsh (2),1)+\zeta_{\calQ,N}((\bk_{\to}\hsh (1))_{\up})\\
&=\sum_{l=1}^{N-1}\frac1{1-q^l}\zeta_{\calQ,l}(\bk\hsh (2))\\
&\quad+\sum_{l=1}^{N-1}\frac{q^l}{(1-q^l)^2}\left(\zeta_{\calQ,l}(\bk_{\to})+\zeta_{\calQ,l}(\bk\hsh (1))+\zeta_{\calQ,l}(\bk)\right).
\end{align*}
On the other hand, by (i),
\begin{align*}
&\sum_{n=1}^{N-1}\frac{q^n}{(1-q^n)^2}\zeta_{\calQ,N-n}(\bk_{\to})\\
&=\sum_{\substack{0<n,m\\n+m<N}}\frac{q^n}{(1-q^n)^2}\frac1{1-q^m}\zeta_{\calQ,m}(\bk)\\
&=\sum_{\substack{0<n,m\\n+m<N}}\left(\frac1{1-q^{n+m}}\frac{q^n}{(1-q^n)^2}+\frac{q^{n+m}}{(1-q^{n+m})^2}\left(\frac{q^n}{1-q^n}+\frac1{1-q^m}\right)\right)\zeta_{\calQ,m}(\bk)\\
&=\sum_{l=1}^{N-1}\frac1{1-q^l}\sum_{n=1}^{l-1}\frac{q^n}{(1-q^n)^2}\zeta_{\calQ,l-n}(\bk)\\
&\qquad{}+\sum_{l=1}^{N-1}\frac{q^l}{(1-q^l)^2}\left(\sum_{n=1}^{l-1}\frac{q^n}{1-q^n}\zeta_{\calQ,l-n}(\bk)+\zeta_{\calQ,l}(\bk_{\to})\right),\qquad l:=n+m\\
&=\sum_{l=1}^{N-1}\frac1{1-q^l}\sum_{n=1}^{l-1}\frac{q^n}{(1-q^n)^2}\zeta_{\calQ,l-n}(\bk)\\
&\qquad{}+\sum_{l=1}^{N-1}\frac{q^l}{(1-q^l)^2}\left(\zeta_{\calQ,l}(\bk\hsh (1))-(l-1)\zeta_{\calQ,l}(\bk)+\zeta_{\calQ,l}(\bk_{\to})\right).
\end{align*}
Thus, using (ii) for $\bk$, we obtain
\begin{align*}
\zeta_{\calQ,N}(\bk_{\to}\hsh (2))-\sum_{n=1}^{N-1}\frac{q^n}{(1-q^n)^2}\zeta_{\calQ,N-n}(\bk_{\to})&=\sum_{l=1}^{N-1}\left(\frac1{1-q^l}q\frac{d}{dq}\zeta_{\calQ,l}(\bk)+\frac{lq^l}{(1-q^l)^2}\zeta_{\calQ,l}(\bk)\right)\\
&=q\frac{d}{dq}\sum_{l=1}^{N-1}\frac1{1-q^l}\zeta_{\calQ,l}(\bk)\\
&=q\frac{d}{dq}\zeta_{\calQ,N}(\bk_{\to}),
\end{align*}
as desired. This proves (ii).
\end{proof}

In part (ii) of the preceding lemma, take $\bk$ to be admissible and let $N\to\infty$. Since
\[
\lim_{N\to\infty}\sum_{n=1}^{N-1}\frac{q^n}{(1-q^n)^2}\zeta_{\calQ,N-n}(\bk)=\zeta_{\calQ}(\bk)\zeta_{\calQ}(2),
\]
we obtain the following corollary.
\begin{Cor}\label{cor:q_diff}
For every admissible index $\bk$, we have
\[
q\frac{d}{dq}\zeta_{\calQ}(\bk)=\zeta_{\calQ}(\bk\hsh (2))-\zeta_{\calQ}(\bk)\zeta_{\calQ}(2).
\]
\end{Cor}

\begin{Prop}\label{prop:zeta_gq_diff}
For every admissible index $\bk$, we have
\begin{align*}
D\zeta_{\calGQ}(\bk)=\zeta_\calGQ(\bk\sh (2))-\zeta_\calGQ(\bk)\zeta_\calGQ(2).
\end{align*}
\end{Prop}

\begin{proof}
Denote the Hoffman exponential corresponding to the product $\hsh$ by
\[
\exp_H:(\frakH,\sh)\to(\frakH,\hsh)
\]
(see~\cite[Theorem~2.5]{ho2} and~\cite[Section~3]{hi}). For a positive integer $k$ and $u\in\{X,Y\}$, we have
\begin{align*}
\exp_H(u^k)&=\sum_{j=1}^k\sum_{\substack{n_1+\cdots+n_j=k\\n_1,\dots,n_j\geq 1}}\frac{u^j}{n_1!\cdots n_j!}=\sum_{j=1}^k\stir kj\frac{j!}{k!}u^j=P_k(u).
\end{align*}
Since the product on the alphabet sends each pair of distinct letters to $0$, it follows that
\[
\exp_H(Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s})=P_{a_1}(Y)P_{b_1}(X)\cdots P_{a_s}(Y)P_{b_s}(X).
\]
Thus for every admissible index $\bk$ we have
\[
\zeta_\calGQ(\bk)=(-2\pi i)^{\wt(\bk)}\zeta_\calQ(\exp_H(\bk)).
\]
Since $\exp_H$ is an algebra homomorphism and $\exp_H(YX)=YX$, Corollary~\ref{cor:q_diff} gives
\begin{align*}
D\zeta_\calGQ(\bk)&=(-2\pi i)^{\wt(\bk)+2}q\frac{d}{dq}\zeta_\calQ(\exp_H(\bk))\\
&=(-2\pi i)^{\wt(\bk)+2}\left(\zeta_\calQ(\exp_H(\bk)\hsh (2))-\zeta_\calQ(\exp_H(\bk))\zeta_\calQ(2)\right)\\
&=\zeta_\calGQ(\bk\sh (2))-\zeta_\calGQ(\bk)\zeta_\calGQ(2),
\end{align*}
as desired.
\end{proof}

We now prove an analogue of Theorem~\ref{thm:plus_diff}.
\begin{Thm}\label{thm:diff}
For every admissible index $\bk$, we have
\begin{align*}
D\zeta_\calG(\bk)&=\zeta_\calG(\bk\sh (2)-\bk*(2)).
\end{align*}
\end{Thm}

\begin{proof}
Goncharov's coproduct $\Delta$ is an algebra homomorphism, and
\[
\Delta(2)=(2)\otimes 1+1\otimes (2).
\]
Using Theorem~\ref{thm:zeta_g_fourier}~(i) and the fact that $\zeta^{\sh}$ is an algebra homomorphism with respect to the shuffle product, we obtain
\begin{align*}
\zeta_\calG(\bk\sh (2))&=(\zeta^{\sh}\circledast\zeta_\calGQ)(\bk\sh (2))\\
&=\zeta(2)\zeta_\calG(\bk)+(\zeta^{\sh}\circledast\zeta_\calGQ(-\sh (2)))(\bk).
\end{align*}
Hence Proposition~\ref{prop:zeta_gq_diff} gives
\begin{align*}
D\zeta_\calG(\bk)&=(\zeta^{\sh}\circledast D\zeta_\calGQ)(\bk)\\
&=(\zeta^{\sh}\circledast\zeta_\calGQ(-\sh (2)))(\bk)-\zeta_\calG(\bk)\zeta_\calGQ(2)\\
&=\zeta_\calG(\bk\sh (2))-\zeta_\calG(\bk)(\zeta(2)+\zeta_\calGQ(2))\\
&=\zeta_\calG(\bk\sh (2))-\zeta_\calG(\bk)\zeta_\calG(2)\\
&=\zeta_\calG(\bk\sh (2)-\bk*(2)),
\end{align*}
as desired. In the last equality we used Proposition~\ref{prop:zeta_g_harmonic}.
\end{proof}

Combining Theorems~\ref{thm:eisen_drop1} and~\ref{thm:diff}, we obtain, for every admissible index $\bk$,
\begin{align*}
D\zeta_\calG(\bk)&=\zeta_\calG(\calD(\bk\sh (2)-\bk*(2))).
\end{align*}
This extends Bachmann--Kanno--Maesaka's result~\cite[Main Theorem~D (ii)]{bkm} to all admissible indices. Theorem~\ref{thm:diff} proves the second part of their conjecture~\cite[Conjecture~5.5 (ii)]{bkm}.

We now reformulate Theorem~\ref{thm:diff} as an identity of noncommutative formal power series.
\begin{Thm}\label{thm:reg_diff}
In the ring of noncommutative power series in $X,Y$, we have
\begin{align*}
D\Phi_\calG^{\sh}(X,Y)&=\partial_{YX}\Phi^{\sh}_\calG(X,Y)-\zeta_\calG(2)\Phi^{\sh}_\calG(X,Y).
\end{align*}
\end{Thm}

\begin{proof}
By Theorem~\ref{thm:diff} and Proposition~\ref{prop:zeta_g_harmonic}, for every $w\in\QQ\oplus Y\mathfrak{H}X$ we have
\[
D\zeta_\calG^{\sh}(w)
=\zeta_\calG^{\sh}(w\sh YX)-\zeta_\calG(2)\zeta_\calG^{\sh}(w).
\]
Thus Corollary~\ref{cor:reg} and the associativity and commutativity of the shuffle product give, for nonnegative integers $m,n$,
\begin{align*}
D\zeta_\calG^{\sh}(w\sh X^m\sh Y^n)
&=\delta_{m,0}\delta_{n,0}D\zeta_\calG^{\sh}(w)\\
&=\delta_{m,0}\delta_{n,0}
\left(\zeta_\calG^{\sh}(w\sh YX)-\zeta_\calG(2)\zeta_\calG^{\sh}(w)\right)\\
&=\zeta_\calG^{\sh}(w\sh X^m\sh Y^n\sh YX)
-\zeta_\calG(2)\zeta_\calG^{\sh}(w\sh X^m\sh Y^n).
\end{align*}
Here we have used the fact that $w\sh YX\in Y\mathfrak{H}X$. Since
\[
\mathfrak{H}=\bigoplus_{0\leq m,n}(\QQ\oplus Y\mathfrak{H}X)\sh X^m\sh Y^n,
\]
it follows that, for every $w\in\mathfrak{H}$,
\[
D\zeta_\calG^{\sh}(w)
=\zeta_\calG^{\sh}(w\sh YX)-\zeta_\calG(2)\zeta_\calG^{\sh}(w).
\]
Rewriting this as an identity of noncommutative formal power series gives the desired formula.
\end{proof}

\subsection{Algebraic structure}\label{subsec:zeta_g_alg}

For a nonnegative integer $k$, set
\begin{align*}
\calZ_{\calG,k}&:=\mathrm{span}_\QQ\{\zeta_{\calG}(\bk);\bk\in I_0(k)\},\quad\calZ_{\calG,k}^+:=\mathrm{span}_\QQ\{\zeta_{\calG}^+(\bk);\bk\in I(k)\},\quad\calZ_{\calG,k}^\natural:=\mathrm{span}_\QQ\{\zeta^\natural_{\calG}(\bk);\bk\in I_0(k)\}.
\end{align*}
We now form the formal direct sums
\begin{align*}
\calZ_{\calG}&:=\bigoplus_{0\leq k}\calZ_{\calG,k},\quad\calZ_{\calG}^+:=\bigoplus_{0\leq k}\calZ_{\calG,k}^+,\quad\calZ_{\calG}^{\natural}:=\bigoplus_{0\leq k}\calZ_{\calG,k}^{\natural}.
\end{align*}
By Proposition~\ref{prop:zeta_g_harmonic}, Theorem~\ref{thm:eisen_drop1}, and Bachmann--Kanno~\cite[Main Theorem~B (i)]{bka}, we may identify $\calZ_{\calG}$ with a subalgebra of $\CC[[q]]$, and this subalgebra is graded by weight. By Main Theorem~A of the same paper, the rule given on indices $\bk=(k_1,\dots,k_r)$ of maximal height by
\[
\delta_2\zeta_\calG(\bk)=\delta_{k_r,2}\zeta_{\calG}(k_1,\dots,k_{r-1}),\qquad r\geq 1
\]
defines a derivation on $\calZ_{\calG}$ that lowers the weight by $2$. Our convention for the order of the components of an index is the reverse of that in Bachmann--Kanno~\cite{bka}, and our $\delta_2$ is $-2$ times their $\delta$. For $w\in\frakH$ with zero constant term, define derivations $d_w,\overline{d}_w$ on $\frakH$ by
\begin{align*}
d_w(X)&=[X,w],\quad d_w(Y)=0\\
\overline{d}_w(X)&=0,\quad\overline{d}_w(Y)=[w,Y],
\end{align*}
where $[\cdot,\cdot]$ denotes the commutator
\[
[w_1,w_2]:=w_1w_2-w_2w_1,\qquad w_1,w_2\in\frakH.
\]
For $w_1,w_2\in\frakH$, write
\[
\ad_{w_1}w_2:=[w_1,w_2].
\]
Likewise, for linear operators $D_1,D_2$, put $(\ad D_1)D_2:=[D_1,D_2]=D_1\circ D_2-D_2\circ D_1$. Then $\overline{d}_w=d_w+\ad_w$. We define a linear operator on noncommutative formal power series $\Phi$ by
\[
\frakd_w(\Phi):=w\Phi+d_w(\Phi)=\overline{d}_w(\Phi)+\Phi w.
\]
Set $\sigma_2:=XY+YX$ and abbreviate $d_{\sigma_2},\overline{d}_{\sigma_2},\frakd_{\sigma_2}$ to $d_2,\overline{d}_2,\frakd_2$, respectively. Then
\[
\overline{d}_2(X)=0,\quad \overline{d}_2(Y)=[X,Y^2].
\]

\begin{Thm}\label{thm:delta2}
In the ring of noncommutative formal power series in $X,Y$, we have
\[
\delta_2\Phi^{\sh}_\calG(X,Y)=\frakd_2\Phi_\calG^{\sh}(X,Y)-2X\Phi_{\calG}^{\sh}(X,Y)Y.
\]
\end{Thm}

\begin{proof}
For $a_1,\dots,a_s,b_1,\dots,b_s\geq 1$, let
\[
w=Y^{a_1}X^{b_1}\cdots Y^{a_s}X^{b_s}.
\]
Put $\bl=(a_1,b_1,\dots,a_s,b_s)$. The coefficient of $w$ on the left-hand side of the asserted identity is
\begin{align*}
\delta_2\zeta_\calG(w)&=\delta_2\zeta_\calG(\calD(w))=\delta_2\zeta_\calG(\mathfrak{D}(\bl)).
\end{align*}
Let $\bl^{(j)}$ denote the index obtained from $\bl$ by deleting the components in positions $j,j+1$, and let $\bl_{(j)}$ denote the tuple obtained from $\bl$ by subtracting $1$ from each of the components in positions $j,j+1$. By the definition of the Drop1 operator, the linear combination obtained by taking the terms of $\mathfrak{D}(\bl)$ ending in $YX$ and removing the final $YX$ from each is
\begin{align*}
&\sum_{\substack{1\leq i\leq s\\a_i=b_i=1}}\mathfrak{D}(\bl^{(2i-1)})-\sum_{\substack{1\leq i< s\\b_i=a_{i+1}=1}}\mathfrak{D}(\bl^{(2i)})+\sum_{\substack{1\leq i<s\\b_i,a_{i+1}\geq 2}}\mathfrak{D}(\bl_{(2i)})-\sum_{\substack{1\leq i\leq s\\a_i,b_i\geq 2}}\mathfrak{D}(\bl_{(2i-1)})\\
&=\calD\left(\sum_{\substack{1\leq i\leq s\\a_i=b_i=1}}w_i^--\sum_{\substack{1\leq i< s\\b_i=a_{i+1}=1}}w^+_i+\sum_{\substack{1\leq i<s\\b_i,a_{i+1}\geq 2}}w_i^+-\sum_{\substack{1\leq i\leq s\\a_i,b_i\geq 2}}w_i^-\right).
\end{align*}
Here $w_i^-$ is the word obtained from $w$ by decreasing $a_i,b_i$ by $1$ each, and $w_i^+$ is the word obtained from $w$ by decreasing $b_i,a_{i+1}$ by $1$ each. We have
\begin{align*}
\sum_{\substack{1\leq i\leq s\\a_i=b_i=1}}w_i^--\sum_{\substack{1\leq i< s\\b_i=a_{i+1}=1}}w^+_i+\sum_{\substack{1\leq i<s\\b_i,a_{i+1}\geq 2}}w_i^+-\sum_{\substack{1\leq i\leq s\\a_i,b_i\geq 2}}w_i^-
&=\sum_{\substack{1\leq i\leq s\\b_i=1}}w_i^--\sum_{\substack{1\leq i< s\\b_i=1}}w^+_i+\sum_{\substack{1\leq i<s\\a_{i+1}\geq 2}}w_i^+-\sum_{\substack{1\leq i\leq s\\a_i\geq 2}}w_i^-\\
&=\delta_{b_s,1}w_s^-+\sum_{\substack{1\leq i<s\\a_{i+1}\geq 2}}w_i^+-\sum_{\substack{1\leq i\leq s\\a_i\geq 2}}w_i^-.
\end{align*}
Here we have used the fact that for $1\leq i<s$ with $b_i=1$ we have $w_i^+=w_i^-$. On the other hand, we can rewrite the right-hand side of the asserted identity as
\[
\frakd_2\Phi_\calG^{\sh}(X,Y)-2X\Phi_{\calG}^{\sh}(X,Y)Y=\overline{d}_2\Phi_{\calG}^{\sh}(X,Y)+\Phi_{\calG}^{\sh}(X,Y)(XY+YX)-2X\Phi_{\calG}^{\sh}(X,Y)Y.
\]
Thus the coefficient of $w$ on this side is
\begin{align*}
&\zeta^{\sh}_\calG\left(\delta_{b_s,1}w_s^-+\sum_{\substack{1\leq i<s\\a_{i+1}\geq 2}}w_i^+-\sum_{\substack{1\leq i\leq s\\a_i\geq 2}}w_i^-\right).
\end{align*}
By Theorem~\ref{thm:eisen_drop1}, the coefficients of $w$ on the two sides therefore agree. By definition,
\begin{align*}
[\partial_X,\overline{d}_2]&=0,\quad [\partial_Y,\overline{d}_2]=2[X,\cdot]\\
\partial_X\sigma_2&=2Y,\quad \partial_Y\sigma_2=2X.
\end{align*}
Hence for every noncommutative formal power series $\Phi$ we have
\begin{align*}
[\partial_X,\frakd_2](\Phi)&=2\Phi Y,\quad [\partial_Y,\frakd_2](\Phi)=2X\Phi.
\end{align*}
Thus both sides of the asserted identity are annihilated by $\partial_X$ and $\partial_Y$. Their constant terms are both $0$, and we have already shown that the coefficients of words beginning with $Y$ and ending with $X$ agree. This proves the identity.
\end{proof}

Next, for every odd integer $s$ greater than or equal to $3$, we introduce a derivation on $\calZ_{\calG}$ that lowers the weight by $s$. To do so, we use Brown's motivic multiple zeta values. We recall the basic facts that we need and refer to Brown~\cite{bro2} and~\cite[Sections~3--4]{bro3} for the details of the definition.

The commutative $\QQ$-algebra of motivic multiple zeta values is graded by weight. We write
\[
\mathcal H=\bigoplus_{0\leq k}\mathcal H_k.
\]
For a word $w$, denote the shuffle-regularized motivic multiple zeta value by $\zeta^{\mathfrak m}(w)\in\mathcal H_{\wt(w)}$. Then $\zeta^{\mathfrak m}$ defines a homomorphism of $\QQ$-algebras
\[
\zeta^{\mathfrak m}:(\frakH,\sh)\to\mathcal H
\]
satisfying $\zeta^{\mathfrak m}(\varnothing)=1$ and $\zeta^{\mathfrak m}(X)=\zeta^{\mathfrak m}(Y)=0$, where $\varnothing$ denotes the empty word. There is also a homomorphism of $\QQ$-algebras, called the period map,
\[
\operatorname{per}:\mathcal H\to\mathbb R,\qquad
\zeta^{\mathfrak m}(w)\mapsto\zeta^{\sh}(w).
\]
We do not assume that the period map is injective.

By Brown~\cite{bro2,bro3}, there exists an isomorphism of graded $\QQ$-algebras
\[
\phi_f:\mathcal H\xrightarrow{\sim}\QQ\langle f_3,f_5,\dots\rangle_{\sh}\otimes_{\QQ}\QQ[f_2]
\]
compatible with the coaction and satisfying $\phi_f(\zeta^{\mathfrak m}(s))=f_s$ for $s=2$ and for all odd integers at least $3$. Here $\zeta^{\mathfrak m}(s)=\zeta^{\mathfrak m}(YX^{s-1})$. We assign weight $s$ to $f_s$ and write $\{f_3,f_5,\dots\}^\times$ for the set of all words in $f_3,f_5,\dots$, including the empty word. Multiplication on the linear span of these words is given by the shuffle product $\sh$. For $u=f_{s_1}\cdots f_{s_r}\in\{f_3,f_5,\dots\}^\times$, set $|u|:=s_1+\cdots+s_r$, with the convention that $|\varnothing|:=0$. We fix one such isomorphism $\phi_f$ throughout.

For an odd integer $s$ at least $3$, define a $\QQ[f_2]$-linear map $\partial_s$ on the span of the words in the $f$-alphabet by setting, for $f_{s_1}\cdots f_{s_r}\in\{f_3,f_5,\dots\}^\times$,
\[
\partial_s(1)=0,\quad\partial_s(f_{s_1}\cdots f_{s_r})=\delta_{s,s_1}f_{s_2}\cdots f_{s_r},\qquad r\geq 1.
\]
For $u=f_{s_1}\cdots f_{s_r}\in\{f_3,f_5,\dots\}^\times$, set
\[
\partial_u:=\partial_{s_r}\cdots\partial_{s_1},
\]
with the convention $\partial_{\varnothing}:=\mathrm{id}$. By the definition of the shuffle product, $\partial_s$ is a derivation lowering the weight by $s$. We use the same notation for the derivation on $\mathcal H$ obtained via $\phi_f$. This derivation differs from the derivation $\partial_n$ on $\frakH$ used in the derivation relations. We distinguish them by the algebras on which they act. For each odd integer $k$ greater than or equal to $3$, we have
\[
\partial_s\zeta^{\mathfrak m}(2)=0,\quad\partial_s\zeta^{\mathfrak m}(k)=\delta_{s,k}.
\]
Set
\[
\Phi_{\KZ}^{\frakm}(X,Y):=\sum_{w\in\{X,Y\}^\times}\zeta^{\frakm}(w)w
\]
and, for every odd integer $s$ greater than or equal to $3$, put
\[
\sigma_s:=\sum_{\substack{w\in\{X,Y\}^\times\\\wt(w)=s}}(\partial_s\zeta^{\frakm}(w))w.
\]
Then
\[
\per(\Phi_{\KZ}^\frakm(X,Y))=\Phi_{\KZ}(X,Y)
\]
and $\sigma_s\in\frakH$. We abbreviate $d_{\sigma_s},\overline{d}_{\sigma_s},\frakd_{\sigma_s}$ to $d_s,\overline{d}_s,\frakd_s$, respectively.

Brown's description of the infinitesimal Ihara action in~\cite[Eqs.~(2.5) and (2.6), Proposition~2.2, Section~3.1]{bro} and~\cite[Eq.~(4.9)]{bro3} gives
\[
\partial_s\Phi_{\KZ}^{\frakm}(X,Y)=\frakd_s\Phi_{\KZ}^{\frakm}(X,Y).
\]
Indeed, for noncommutative formal power series $\Phi,\Psi$ with $\Phi$ invertible, the Ihara action is given by
\[
\Phi\circ\Psi=\Psi(X,\Phi Y\Phi^{-1})\Phi.
\]
Taking $\epsilon$ to be the square-zero parameter of the dual numbers and setting $\Phi=1+\epsilon\sigma_s$, we obtain
\begin{align*}
\Phi\circ\Psi=\Psi(X,Y+\epsilon [\sigma_s,Y])(1+\epsilon \sigma_s)=\Psi+\epsilon(\overline{d}_s(\Psi)+\Psi\sigma_s)=\Psi+\epsilon\frakd_s(\Psi).
\end{align*}

Following Bachmann~\cite[Section~2]{bac2}, let $\mathcal H_{\mathbb L}$ be the algebra obtained from $\mathcal H$ by adjoining an element $\mathbb L^{\mathfrak m}$ of weight $1$ satisfying $(\mathbb L^{\mathfrak m})^2=-24\zeta^{\mathfrak m}(2)$. Set
\[
\operatorname{per}(\mathbb L^{\mathfrak m})=2\pi i,\qquad
\partial_s(\mathbb L^{\mathfrak m})=0.
\]
This extends the period map to a $\QQ$-algebra homomorphism from $\mathcal H_{\mathbb L}$ to $\CC$ and $\partial_s$ to a derivation on $\mathcal H_{\mathbb L}$. On elements of $\mathcal H_{\mathbb L}[[q]]$, we apply $\operatorname{per},\partial_s$ coefficientwise.

As in Bachmann~\cite[Lemma~5.1]{bac2}, for $u\in\{f_3,f_5,\dots\}^\times$ we define $\rel(u)$ by the relation
\[
\sum_{vw=u}\rel(v)\per(\phi_f^{-1}(w))
=(-1)^{|u|}\per(\phi_f^{-1}(u)),
\]
where the sum runs over all decompositions of $u$ into two consecutive words $v,w$. Our $\rel(u)$ corresponds to $c(s_1,\dots,s_r)$ in that paper. On the left-hand side the coefficient of $\rel(u)$ is $1$, and all remaining terms involve $\rel(v)$ for words $v$ of weight less than $|u|$. Thus the relation determines these values recursively. In particular, $\rel(\varnothing)=1, \rel(f_s)=-2\zeta(s)$.
Let $\calZ_{\calG}^{\mathfrak m}\subset\mathcal H_{\mathbb L}[[q]]$ be the algebra of motivic multiple Eisenstein series defined by Bachmann~\cite[Definition~2.2]{bac2} for indices of maximal height. Since the period of each motivic multiple Eisenstein series is the corresponding multiple Eisenstein series, Theorem~\ref{thm:eisen_drop1} gives $\operatorname{per}(\calZ_{\calG}^{\mathfrak m})=\calZ_{\calG}$. By Bachmann~\cite[Section~2, Proposition~5.2]{bac2}, the derivation $\partial_s$ preserves $\calZ_{\calG}^{\mathfrak m}$, and the rule
\[
\partial_s\operatorname{per}(a)=\operatorname{per}(\partial_s a),\qquad a\in\calZ_{\calG}^{\mathfrak m}
\]
induces a derivation on $\calZ_{\calG}$ that lowers the weight by $s$. We also denote this derivation by $\partial_s$. By Corollary~\ref{cor:reg}, each coefficient of $\Phi^{\sh}_\calG(X,Y)$ belongs to $\calZ_{\calG}$, so we can define $\partial_s\Phi^{\sh}_\calG(X,Y)$ by applying $\partial_s$ to each coefficient. We now use Theorem~\ref{thm:phi_fourier} to lift each coefficient of $\Phi_{\calG}^{\sh}(X,Y)$ to $\calH_{\LL}[[q]]$. To show that the period map and the derivations commute on these lifted coefficients as well, we use the argument of Bachmann~\cite[Lemma~5.1 and Proposition~5.2]{bac2} in the following form.

\begin{Lem}\label{lem:per}
The following assertions hold.

\begin{enumerate}[(i)]
\item For every homogeneous element $a\in\calH_{\LL}$ of weight $k$, we have
\[
(-1)^k\overline{\per(a)}=\sum_{u\in\{f_3,f_5,\dots\}^\times}\rel(u)\per(\partial_u a).
\]
\item Let $A=\bigoplus_{0\leq k}A_k\subset \calH_{\LL}[[q]]$ be a graded $\QQ$-algebra containing $\calZ_{\calG}^{\frakm}$. Suppose that for each nonnegative integer $k$, all coefficients in the $q$-expansion of each element of $A_k$ are homogeneous of weight $k$. Suppose also that for every odd integer $s$ greater than or equal to $3$ and every nonnegative integer $k$ we have
\[
\partial_sA\subset A,\quad \per(A_k)\subset \calZ_{\calG,k}.
\]
Then for every odd integer $s$ greater than or equal to $3$ and every $a\in A$ we have
\[
\partial_s\per(a)=\per(\partial_s a).
\]
\end{enumerate}
\end{Lem}

\begin{proof}
Part (i) follows from the proof given by Bachmann~\cite[Lemma~5.1]{bac2}. For (ii), we follow Bachmann's argument in~\cite[Proposition~5.2]{bac2}.
We prove by induction on the odd integers $s$ greater than or equal to $3$ that $\per(\partial_s a)=0$ whenever $k$ is a nonnegative integer and $a\in A_k$ satisfies $\per(a)=0$.
The case $k<s$ is clear. Suppose that $k\geq s$ and $\per(a)=0$.
Applying (i) to each coefficient in the $q$-expansion of $a$, we obtain
\[
0=\sum_{|u|\leq k}\rel(u)\per(\partial_u a).
\]
By assumption, $\per(\partial_u a)\in\calZ_{\calG,k-|u|}$. Thus, by Bachmann--Kanno~\cite[Main Theorem~B (i)]{bka},
taking the component of weight $k-s$ gives
\[
0=\sum_{|u|=s}\rel(u)\per(\partial_u a)
=-2\zeta(s)\per(\partial_s a).
\]
In the last equality we applied the induction hypothesis successively. Indeed, if a word $u$ satisfies $|u|=s$ and has length at least $2$, then each of its letters has weight less than $s$.
Since $\zeta(s)\neq 0$, we obtain $\per(\partial_s a)=0$. This argument includes the case $s=3$.
Since the sum of the weight spaces is direct, $\partial_s$ induces a derivation on $\per(A)$. As $\per(\calZ_\calG^{\frakm})=\calZ_\calG$, this induced derivation coincides with the derivation $\partial_s$ previously defined on $\calZ_\calG$.
\end{proof}

\begin{Thm}\label{thm:eisen_partial}
For every odd integer $s$ at least $3$, we have
\[
\partial_s\Phi_{\calG}^{\sh}(X,Y)=\mathfrak{d}_s\Phi_{\calG}^{\sh}(X,Y).
\]
\end{Thm}

\begin{proof}
By the definition of regularization, for every word $w$ we have
\[
\zeta_{\calGQ}^{\sh}(w)\in (2\pi i)^{\wt(w)}\QQ[[q]].
\]
Set
\[
\Phi_{\calGQ}^{\frakm}(X,Y):=\sum_{w\in\{X,Y\}^\times}(\LL^\frakm)^{\wt(w)}\frac{\zeta^{\sh}_{\calGQ}(w)}{(2\pi i)^{\wt(w)}}w.
\]
Then by definition
\begin{align*}
\per(\Phi_{\calGQ}^{\frakm}(X,Y))&=\Phi_{\calGQ}^{\sh}(X,Y)\\
\partial_s\Phi_{\calGQ}^{\frakm}(X,Y)&=0.
\end{align*}
Further, set
\[
\Phi_\calG^{\frakm}(X,Y):=\Phi_{\KZ}^{\frakm}(X,Y)\Phi_\calGQ^{\frakm}(\Phi_\KZ^{\frakm}(X,Y)^{-1}X\Phi_\KZ^{\frakm}(X,Y),Y).
\]
By Theorem~\ref{thm:phi_fourier},
\[
\per(\Phi_\calG^\frakm(X,Y))=\Phi_\calG^{\sh}(X,Y).
\]
Brown's formula recalled above gives
\[
(\partial_s-d_s)\Phi_{\KZ}^{\frakm}(X,Y)=\sigma_s\Phi_{\KZ}^{\frakm}(X,Y).
\]
It follows that
\[
(\partial_s-d_s)(\Phi_{\KZ}^{\frakm}(X,Y)^{-1}X\Phi_{\KZ}^{\frakm}(X,Y))=\Phi_{\KZ}^{\frakm}(X,Y)^{-1}(-\sigma_sX-[X,\sigma_s]+X\sigma_s)\Phi_{\KZ}^{\frakm}(X,Y)=0.
\]
Since $(\partial_s-d_s)Y=0$ as well, combining these identities gives
\[
(\partial_s-d_s)\Phi_{\calG}^{\frakm}(X,Y)=\sigma_s\Phi_{\calG}^{\frakm}(X,Y).
\]
In other words,
\[
\partial_s\Phi_{\calG}^{\frakm}(X,Y)=\frakd_s\Phi_{\calG}^{\frakm}(X,Y).
\]
Thus the algebra obtained by adjoining all the coefficients of $\Phi_{\calG}^{\frakm}(X,Y)$ to $\calZ_{\calG}^{\frakm}$ is stable under every $\partial_s$. Moreover, $[w]\Phi_{\calG}^{\frakm}(X,Y)$ is homogeneous of weight $\wt(w)$, and by Corollary~\ref{cor:reg} its period belongs to $\calZ_{\calG,\wt(w)}$. Applying the period map to both sides and using Lemma~\ref{lem:per}~(ii) now gives the desired identity.
\end{proof}

For $f,g\in\frakH$ with zero constant terms, define the Ihara bracket by
\[
\{f,g\}:=[f,g]+d_f(g)-d_g(f).
\]
In Racinet~\cite[(3.1.9.2), (3.1.10.2), (3.1.12.1), (3.1.12.2)]{rac}, take $\Gamma=\{1\}, x_0=Y,x_1=X$. Then $s_f$ corresponds to $\frakd_f$, so
\[
[\frakd_f,\frakd_g]=\frakd_{\{f,g\}}.
\]
Moreover, for every noncommutative power series $\Phi$, we have by definition
\[
[\frakd_f,\frakd_g](\Phi)=[\overline{d}_f,\overline{d}_g](\Phi)+\Phi\{f,g\}.
\]
Hence $[\overline{d}_f,\overline{d}_g]=\overline{d}_{\{f,g\}}$. Similarly, $[d_f,d_g]=d_{\{f,g\}}$. For an odd integer $s$ at least $3$ and a nonnegative integer $j$, put
\[
\partial_{s,j}:=(\ad\delta_2)^j\partial_s,\quad \sigma_{s,0}:=\sigma_s,\quad \sigma_{s,j+1}:=\{\sigma_{s,j},\sigma_2\}
\]
and abbreviate $d_{\sigma_{s,j}},\overline{d}_{\sigma_{s,j}},\frakd_{\sigma_{s,j}}$ to $d_{s,j},\overline{d}_{s,j},\frakd_{s,j}$, respectively. The identities above give, in particular,
\[
[d_{s,j},d_2]=d_{s,j+1},\quad [\overline{d}_{s,j},\overline{d}_2]=\overline{d}_{s,j+1},\quad [\frakd_{s,j},\frakd_2]=\frakd_{s,j+1}.
\]

\begin{Lem}\label{lem:partial_sj}
For every odd integer $s$ at least $3$ and every nonnegative integer $j$, we have
\[
\partial_{s,j}\Phi_\calG^{\sh}(X,Y)=\frakd_{s,j}\Phi_{\calG}^{\sh}(X,Y).
\]
Moreover, $\partial_{s,j}$ annihilates $\widetilde{\calM}$.
\end{Lem}

\begin{proof}
We prove the first assertion by induction on $j$. The case $j=0$ is Theorem~\ref{thm:eisen_partial}. Suppose the assertion holds for $j$. Since
\[
\overline{d}_{s,j}(X)=d_{s,j}(Y)=0,
\]
we have, for every noncommutative formal power series $\Phi$,
\[
\frakd_{s,j}(X\Phi Y)=X\frakd_{s,j}(\Phi Y)=X\frakd_{s,j}(\Phi)Y.
\]
The operators $\delta_2,\partial_{s,j}$ act only on the coefficients and therefore commute with $\frakd_2,\frakd_{s,j}$. Set $\Phi=\Phi_{\calG}^{\sh}(X,Y)$. By Theorem~\ref{thm:delta2} and the induction hypothesis, we then obtain
\begin{align*}
\partial_{s,j+1}\Phi&=[\delta_2,\partial_{s,j}]\Phi\\
&=\frakd_{s,j}(\frakd_2\Phi-2X\Phi Y)-\frakd_2\frakd_{s,j}\Phi+2X(\frakd_{s,j}\Phi)Y\\
&=[\frakd_{s,j},\frakd_2]\Phi\\
&=\frakd_{s,j+1}\Phi.
\end{align*}
This proves the first assertion. Next, since $\zeta^{\frakm}(X^s)=0$, each term of $\sigma_s$ contains at least one occurrence of $Y$. Since $\sigma_2=XY+YX$, the definition of the Ihara bracket shows that each term of $\sigma_{s,j}$ also contains at least one occurrence of $Y$. By Corollary~\ref{cor:reg}, we have $\Phi_{\calG}^{\sh}(X,0)=1$. In view of $d_{s,j}(X)=[X,\sigma_{s,j}], d_{s,j}(Y)=0$, each term of $d_{s,j}(\Phi)$ therefore contains at least two occurrences of $Y$. Hence, for $k\geq 2$,
\[
\partial_{s,j}\zeta_\calG(k)=[YX^{k-1}](\sigma_{s,j}\Phi+d_{s,j}\Phi)=[YX^{k-1}]\sigma_{s,j}.
\]
Since $\sigma_{s,j}$ is a homogeneous polynomial of degree $s+2j$ and $s+2j$ is odd, the right-hand side is $0$ when $k$ is even. In particular, $\partial_{s,j}$ is a derivation that annihilates $\zeta_{\calG}(2),\zeta_{\calG}(4),\zeta_{\calG}(6)$, so it annihilates $\widetilde{\calM}$.
\end{proof}

The second assertion of this lemma also follows from Bachmann~\cite[Proposition~5.2]{bac2} and the inclusion $\delta_2\widetilde{\calM}\subset\widetilde{\calM}$. By Lemma~\ref{lem:partial_sj}, for every commutative $\widetilde{\calM}$-algebra $A$, the derivation $\partial_{s,j}$ induces an $A$-linear derivation on $\calZ_{\calG}\otimes_{\widetilde{\calM}}A$. We denote this derivation by the same symbol.

\begin{Thm}\label{thm:eisen_polynomial}
The algebra $\calZ_{\calG}$ is a polynomial ring over $\widetilde{\calM}$, and for every commutative $\widetilde{\calM}$-algebra $A$ we have
\[
\bigcap_{\substack{3\leq s:\mathrm{odd}\\0\leq j}}\ker(\partial_{s,j}:\calZ_{\calG}\otimes_{\widetilde{\calM}} A\longrightarrow \calZ_{\calG}\otimes_{\widetilde{\calM}} A)=1\otimes A\simeq A.
\]
\end{Thm}

\begin{proof}
First, for every odd integer $s$ at least $3$ and every nonnegative integer $j$, we have by definition
\[
\partial_{s,j}=\sum_{l=0}^j(-1)^l\binom jl\delta_2^{j-l}\partial_s\delta_2^l.
\]
Hence induction on $j$ gives
\[
\bigcap_{\substack{3\leq s:\mathrm{odd}\\0\leq j}}\ker\partial_{s,j}=\bigcap_{\substack{3\leq s:\mathrm{odd}\\0\leq j}}\ker(\partial_{s}\delta_2^j)=\widetilde{\calM},
\]
where the last equality is the second identity in Bachmann~\cite[Theorem~B]{bac2}.

Let $\mathfrak l$ be the Lie algebra over $\QQ$ generated by the derivations $\partial_{s,j}$ on $\calZ_{\calG}$, and let
$\mathfrak l_m$ be its homogeneous component consisting of derivations that lower the weight by $m$.
Since $\partial_{s,j}$ lowers the weight by $s+2j$, we have
\[
\mathfrak l=\bigoplus_{1\leq m}\mathfrak l_m,\qquad
[\mathfrak l_m,\mathfrak l_n]\subset\mathfrak l_{m+n}.
\]
Put $\Phi=\Phi_{\calG}^{\sh}(X,Y)$.
Let $f,g\in\frakH$ have zero constant terms, and let $\theta,\theta'\in\mathfrak l$.
Suppose that $\theta\Phi=\frakd_f\Phi$ and $\theta'\Phi=\frakd_g\Phi$.
Since $\theta,\theta'$ act only on the coefficients, we have
\[
[\theta,\theta']\Phi=[\frakd_g,\frakd_f]\Phi=\frakd_{\{g,f\}}\Phi.
\]
Thus, by Lemma~\ref{lem:partial_sj} and the homogeneity of the Ihara bracket,
for every $\theta\in\mathfrak l_m$ there is a homogeneous polynomial $f\in\frakH$ of degree $m$
such that $\theta\Phi=\frakd_f\Phi$.
Since $\Phi$ has constant term $1$ and $d_f$ increases word length by $m$,
for a word $w$ of weight $m$ we have
\[
\theta(\zeta_{\calG}^{\sh}(w))=[w](f\Phi+d_f\Phi)=[w]f.
\]
By Corollary~\ref{cor:reg}, we have $\zeta_{\calG}^{\sh}(w)\in\calZ_{\calG,m}$.
Hence if $\theta$ annihilates $\calZ_{\calG,m}$, then $f=0$ and thus $\theta\Phi=0$.
Since the coefficients of $\Phi$ generate $\calZ_{\calG}$, we have $\theta=0$.
Consequently, the restriction map
\[
\mathfrak l_m\longrightarrow\operatorname{Hom}_{\QQ}(\calZ_{\calG,m},\QQ)
\]
is injective, so its dual
\[
\calZ_{\calG,m}\longrightarrow
\operatorname{Hom}_{\QQ}(\mathfrak l_m,\QQ),\qquad
a\mapsto(\theta\mapsto\theta(a))
\]
is surjective. In particular, $r_m:=\dim_{\QQ}\mathfrak l_m$ is finite, and
for any basis $\theta_{m,1},\dots,\theta_{m,r_m}$ of $\mathfrak l_m$ the equations
\[
\theta_{m,i}(x_{m,h})=\delta_{i,h}\qquad(1\leq i,h\leq r_m)
\]
admit a solution $x_{m,1},\dots,x_{m,r_m}\in\calZ_{\calG,m}$.

For a nonnegative integer $m$, set
\[
\calZ_{\calG}^{(m)}:=\{a\in\calZ_{\calG}\mid
\theta(a)=0\quad(\theta\in\mathfrak l_n,\ n>m)\}.
\]
By the first step of the proof, $\calZ_{\calG}^{(0)}=\widetilde{\calM}$.
Let $m\geq 1$. Since $[\mathfrak l_n,\mathfrak l_m]\subset\mathfrak l_{n+m}$,
the elements of $\mathfrak l_m$ preserve $\calZ_{\calG}^{(m)}$ and commute with one another on this subalgebra. Indeed, for $\theta\in\mathfrak l_m$,
$\eta\in\mathfrak l_n$ with $n>m$, and
$a\in\calZ_{\calG}^{(m)}$, we have
\[
\eta\theta(a)=\theta\eta(a)+[\eta,\theta](a)=0,
\]
and the inclusion
$[\mathfrak l_m,\mathfrak l_m]\subset\mathfrak l_{2m}$
gives commutativity on this subalgebra. These derivations are locally nilpotent since they lower the weight by $m$, and by definition their common kernel is $\calZ_{\calG}^{(m-1)}$.
Since $x_{m,h}\in\calZ_{\calG,m}\subset\calZ_{\calG}^{(m)}$ and
$\theta_{m,i}(x_{m,h})=\delta_{i,h}$, Bavula's theorem~\cite[Theorem~2.3]{bav} implies that
the monomials in $x_{m,1},\dots,x_{m,r_m}$ form a basis of $\calZ_{\calG}^{(m)}$
as a free module over $\calZ_{\calG}^{(m-1)}$. Since $\calZ_{\calG}^{(m)}$ is commutative, we obtain the polynomial ring
\[
\calZ_{\calG}^{(m)}=\calZ_{\calG}^{(m-1)}[x_{m,1},\dots,x_{m,r_m}].
\]
If $r_m=0$, then $\calZ_{\calG}^{(m)}=\calZ_{\calG}^{(m-1)}$ by definition.
Moreover, since $\theta_{m,i}$ annihilates $\calZ_{\calG}^{(m-1)}$ and satisfies $\theta_{m,i}(x_{m,h})=\delta_{i,h}$, we have
\[
\left.\theta_{m,i}\right|_{\calZ_{\calG}^{(m)}}=\frac{\partial}{\partial x_{m,i}}
\qquad(1\leq i\leq r_m).
\]
Since $\calZ_{\calG,k}\subset\calZ_{\calG}^{(k)}$, we have $\calZ_{\calG}=\bigcup_{0\leq m}\calZ_{\calG}^{(m)}$.
Thus $\calZ_{\calG}$ is a polynomial ring over $\widetilde{\calM}$ in the variables $x_{m,i}$. In particular, for every commutative $\widetilde{\calM}$-algebra $A$ we have
\[
\calZ_{\calG}^{(m)}\otimes_{\widetilde{\calM}}A
\simeq A[x_{h,i};1\leq h\leq m,\ 1\leq i\leq r_h].
\]
Hence
$\calZ_{\calG}\otimes_{\widetilde{\calM}}A$
contains this algebra as a subalgebra. Writing $x_{m,i}$ for $x_{m,i}\otimes 1$, we have
\[
\calZ_{\calG}^{(m)}\otimes_{\widetilde{\calM}}A
=\left(\calZ_{\calG}^{(m-1)}\otimes_{\widetilde{\calM}}A\right)[x_{m,1},\dots,x_{m,r_m}].
\]
On this ring as well, $\theta_{m,i}$ acts by partial differentiation with respect to $x_{m,i}$.
Since $A$ is a $\QQ$-algebra, the common kernel of these partial derivatives is $\calZ_{\calG}^{(m-1)}\otimes_{\widetilde{\calM}}A$.
Suppose now that an element of $\calZ_{\calG}\otimes_{\widetilde{\calM}}A$ is annihilated by every $\partial_{s,j}$.
It is then annihilated by every element of $\mathfrak l$ as well. For some nonnegative integer $m$, it
belongs to $\calZ_{\calG}^{(m)}\otimes_{\widetilde{\calM}}A$. Repeated application of the preceding argument shows that it belongs to
$\calZ_{\calG}^{(0)}\otimes_{\widetilde{\calM}}A=1\otimes A$. The reverse inclusion is clear.
\end{proof}

Analogous results for formal multiple Eisenstein series were obtained by Bachmann--Burmester~\cite[Theorems~A, B and C]{bbu}.
They constructed a coaction on the algebra of formal multiple Eisenstein series and showed that the common kernel of the induced derivations is the algebra of formal quasimodular forms.
Their results also imply that the algebra of formal multiple Eisenstein series is a polynomial ring over the algebra of formal quasimodular forms.

For nonnegative integers $k,d$, let $\calF_d\calZ_{\calG,k},\calF_d\calZ_{\calG,k}^\natural$ be the $\QQ$-vector spaces spanned, respectively, by the values $\zeta_\calG(\bk),\zeta^\natural_\calG(\bk)$ as $\bk$ ranges over admissible indices of weight $k$ and depth at most $d$. By Corollary~\ref{cor:eisen_drop1_depth}, the space $\calF_d\calZ_{\calG,k}$ is unchanged if we restrict $\bk$ to indices of maximal height. Define
\[
\gr_d\calZ_{\calG,k}:=\calF_d\calZ_{\calG,k}/\calF_{d-1}\calZ_{\calG,k},\quad\gr_d\calZ_{\calG,k}^\natural:=\calF_d\calZ_{\calG,k}^\natural/\calF_{d-1}\calZ_{\calG,k}^\natural,
\]
with the convention $\calF_{-1}\calZ_{\calG,k}:=\calF_{-1}\calZ_{\calG,k}^{\natural}:=0$. Similarly, let $\calF_d\calZ_{\calG,k}^+$ be the $\QQ$-vector space spanned by the values $\zeta_\calG^+(\bk)$ as $\bk$ ranges over all indices of weight $k$ and depth at most $d$. Set
\[
\gr_d\calZ_{\calG,k}^+:=\calF_d\calZ_{\calG,k}^+/\calF_{d-1}\calZ_{\calG,k}^+,\quad\calF_{-1}\calZ_{\calG,k}^{+}:=0.
\]
We also set
\[
\MM(u,v):=1+u^2\EE(u)v+\SS(u)v^2,\quad \MM(u):=\MM(u,1).
\]
The generating function in part (i) of the following conjecture coincides with the one conjectured by Bachmann--Kühn~\cite[Proposition~2.7, Conjecture~3.2]{bku2} for Okounkov's multiple $q$-zeta values~\cite{o}.
Multiplying the right-hand side of the first identity in (ii) by $1-uv$ gives a candidate for the generating function of the dimensions of $\mathrm{qMZ}$ by weight and length, as discussed by Bachmann--Kühn~\cite[Remark~5.7]{bku3}. It agrees with the numerical data in~\cite[Table~3]{bku3}. For more general multiple $q$-zeta values, see also the conjecture of Bachmann--Kühn~\cite[Conjecture~1.3]{bku} on dimensions by weight and depth. In particular, at $v=1$ the generating functions in (i) and (ii) coincide, respectively, with those in the dimension conjectures of Bachmann--Kanno--Maesaka~\cite[Conjecture~1.2]{bkm} for multiple Eisenstein series and of Bachmann--van Ittersum~\cite[Remark~2.8]{bi} for formal multiple Eisenstein series. Bachmann~\cite[Theorem~A]{bac2} gave a Hoffman-type basis for the free module of multiple Eisenstein series and, in~\cite[Corollary~6.2]{bac2}, obtained an upper bound for the dimensions. Using Yu's modular transformation formula for multiple Eisenstein series~\cite[Theorem~1.5]{yu}, Kina~\cite[Corollary~3.11]{ki} improved this bound by proving the coefficientwise inequality
\[
\sum_{0\leq k}(\dim_\QQ\calZ_{\calG,k})u^k\leq\frac{\MM(u)-\SS(u)}{1-u^2-\OO(u)}.
\]

\begin{Conj}\label{conj:dim}
The following assertions hold.
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v$, we have
\begin{align*}
\sum_{0\leq k,d}(\dim_\QQ\gr_d\calZ_{\calG,k})u^kv^d=\frac{\MM(u,v)}{1-(u^2+\OO(u))v+\SS(u)v^2(1+v)}.
\end{align*}
In particular,
\begin{align*}
\sum_{0\leq k}(\dim_\QQ\calZ_{\calG,k})u^k=\frac{\MM(u)}{1-u^2-\OO(u)+2\SS(u)}.
\end{align*}
\item In the ring of formal power series in $u,v$, we have
\begin{align*}
\sum_{0\leq k,d}(\dim_\QQ\gr_d\calZ_{\calG,k}^+)u^kv^d=\frac{\MM(u,v)}{1-(u^2+\OO_1(u))v+u^2\EE(u)v^2+\SS(u)v^2(1+v)(1-uv(1-v))}.
\end{align*}
In particular,
\begin{align*}
\sum_{0\leq k}(\dim_\QQ\calZ_{\calG,k}^+)u^k=\frac{\MM(u)}{1-u^2-\OO_1(u)+u^2\EE(u)+2\SS(u)}.
\end{align*}
\end{enumerate}
\end{Conj}

For $\zeta_{\calG}^{\natural}$, however, we have no explicit conjecture even about the generating function of the dimensions by weight alone.
Table~\ref{tab:zeta-natural-eisenstein-dimensions} lists the estimated dimensions of $\gr_d\calZ_{\calG,k}^{\natural}$.

\subsection{Special value formulas}\label{subsec:zeta_g_special_values}

We now extend $\zeta^{\natural}_\calG$ to arbitrary indices by harmonic regularization with $\zeta^{\natural}_\calG(1)=0$ and retain the same notation. For an index $\bk$, set
\[
\zeta^{\natural,\star}_\calG(\bk):=\zeta^{\natural}_\calG(\bk^\star).
\]
We also put
\begin{align*}
\calR_\calG&:=\QQ[\zeta_\calG(k);k\geq 2]\\
\widehat{\calR}_\calG&:=\QQ[D^j\zeta_\calG(k);k\geq 2,j\geq 0]\\
\widehat{\calR}_\calG^+&:=\QQ[D^j\zeta_\calG^+(k);k\geq 1,j\geq 0].
\end{align*}
The following is an explicit version of Bachmann's analogue of Zagier's formula.
\begin{Thm}[Bachmann~\cite{Ba232}]\label{thm:bachmann_232}
For nonnegative integers $n,m$, we have
\begin{align*}
&\zeta_\calG(\{2\}^n,3,\{2\}^m)\\*
&=2\sum_{\substack{1\leq i,\ 0\leq j\\i+j\leq n+m+1}}\frac{(-1)^i(2i)!}{2^jj!(2i+j)!}\left(\delta_{j,0}\binom{2i}{2n+2}-(1-2^{-2i})\sum_{l=0}^j(-1)^l\binom jl\binom{2i}{2m-2l+1}\right)\\*
&\qquad\cdot\zeta_\calG(\{2\}^{n+m+1-i-j})D^j\zeta_\calG(2i+1).
\end{align*}
\end{Thm}

\begin{proof}
Reversing the order of the components of the indices in Bachmann~\cite[Eqs.~(1.3) and (1.4)]{Ba232} gives
\begin{align*}
\zeta_\calG(\{2\}^n,3,\{2\}^m)
&=\sum_{\substack{i\geq1,\ j\geq0\\i+j\leq n+m+1}}
c_{n,m}^{i,j}\zeta_\calG(\{2\}^{n+m+1-i-j})D^j\zeta_\calG(2i+1),
\end{align*}
where
\begin{align*}
c_{n,m}^{i,0}
&=2(-1)^i\left(\binom{2i}{2n+2}
-(1-2^{-2i})\binom{2i}{2m+1}\right),\\
c_{n,m}^{i,j+1}
&=\frac{c_{n,m}^{i,j}-c_{n,m-1}^{i,j}}{2(j+1)(2i+j+1)}
\end{align*}
and we set $c_{n,m}^{i,j}=0$ for $m<0$.
Iterating the recurrence, we obtain
\begin{align*}
c_{n,m}^{i,j}
&=\frac{(2i)!}{2^jj!(2i+j)!}
\sum_{l=0}^{\min\{j,m\}}(-1)^l\binom{j}{l}c_{n,m-l}^{i,0}.
\end{align*}
Under the condition $i+j\leq n+m+1$, we have $j\leq m$ whenever $i\geq n+1$. Hence
\begin{align*}
\binom{2i}{2n+2}\sum_{l=0}^{\min\{j,m\}}(-1)^l\binom{j}{l}
&=\delta_{j,0}\binom{2i}{2n+2}.
\end{align*}
Moreover, since $\binom{2i}{2m-2l+1}=0$ for $l>m$, we obtain
\begin{align*}
c_{n,m}^{i,j}
&=\frac{2(-1)^i(2i)!}{2^jj!(2i+j)!}
\left(\delta_{j,0}\binom{2i}{2n+2}
-(1-2^{-2i})\sum_{l=0}^j(-1)^l\binom{j}{l}
\binom{2i}{2m-2l+1}\right),
\end{align*}
which proves the assertion.
\end{proof}

We need two lemmas to prove an analogous formula.

\begin{Lem}\label{lem:zagier_212}
Define formal power series in $u$ by
\begin{align*}
A(u)&:=\sum_{0<j}\zeta(2j+1)u^{2j}\\
B(u)&:=\sum_{0<j}(1-2^{-2j})\zeta(2j+1)u^{2j}.
\end{align*}
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v$, we have
\begin{align*}
&\sum_{0\leq n,m}(-1)^{n+m}\zeta(\{2\}^n,1,\{2\}^m)u^{2n}v^{2m}\\*
&=\frac{\sin\pi u}{\pi u}(A(u+v)+A(u-v))-\frac{\sin\pi v}{\pi u}(B(u+v)-B(u-v)).
\end{align*}
\item For $t\in\CC\setminus\ZZ$, we have, as an identity of formal power series in $u,v$,
\begin{align*}
&\sum_{0\leq n,m}(-1)^{n+m}\widehat{\zeta}^+(\{2\}^n,1,\{2\}^m;t)u^{2n}v^{2m}\\*
&=\widehat{\zeta}^+(1;t)+\frac{\sin^2\pi v-\sin^2\pi u}{\pi^2}(A(u+v)+A(u-v))\widehat{\zeta}(2;t)-i\frac{\sin^2\pi v}{\pi}\widehat{\zeta}(2;t).
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
(i) For $m>0$, duality gives
\[
\zeta(\{2\}^n,1,\{2\}^m)=\zeta(\{2\}^{m-1},3,\{2\}^n).
\]
Thus, by Zagier~\cite[Theorem~1, Eqs.~(8), (13)]{za},
\begin{align*}
&\sum_{\substack{0\leq n\\0<m}}(-1)^{n+m}
\zeta(\{2\}^n,1,\{2\}^m)u^{2n}v^{2m}\\*
&=\frac{\sin\pi u}{\pi u}
(A(u+v)+A(u-v)-2A(u))
-\frac{\sin\pi v}{\pi u}(B(u+v)-B(u-v)).
\end{align*}
On the other hand, the harmonic relation and duality give, for every positive integer $n$,
\begin{align*}
\zeta(\{2\}^n,1)
&=-\sum_{j=0}^{n-1}\zeta(\{2\}^j,1,\{2\}^{n-j})
-\sum_{j=0}^{n-1}\zeta(\{2\}^j,3,\{2\}^{n-1-j})=-2\sum_{j=0}^{n-1}\zeta(\{2\}^j,3,\{2\}^{n-1-j}).
\end{align*}
Hence, by~\cite[Proposition~4]{za},
\[
\sum_{0\leq n}(-1)^n\zeta(\{2\}^n,1)u^{2n}=2\frac{\sin\pi u}{\pi u}A(u).
\]
Combining these identities gives (i).

(ii) Let $f(u,v)$ denote the left-hand side of (i).
By Lemma~\ref{lem:pm_bouillot}, the left-hand side of the identity to be proved is
a linear combination of $\widehat{\zeta}^+(1;t)$ and $\widehat{\zeta}(2;t)$.
In the expansion given by Lemma~\ref{lem:phi_bouillot},
the coefficient of $\widehat{\zeta}^+(1;t)$ is
\[
\Phi_{\corr}(Y)^{-1}\frac{e^{2\pi iY}-1}{2\pi i}
\Phi_{\corr}(Y)=\frac{e^{2\pi iY}-1}{2\pi i}.
\]
Comparing the coefficients of $(YX)^nY(YX)^m$, we find that
the coefficient of $\widehat{\zeta}^+(1;t)$ on the left-hand side of the desired identity is $1$.

Moreover, we have
\[
\zeta^*(\{2\}^n,1,\{2\}^m;-\pi i)
=\zeta(\{2\}^n,1,\{2\}^m)
-\delta_{m,0}\pi i\zeta(\{2\}^n).
\]
Combining this with Lemma~\ref{lem:pm_bouillot} and the identity
\[
\sum_{0\leq n}(-1)^n\zeta(\{2\}^n)u^{2n}
=\frac{\sin\pi u}{\pi u},
\]
we use (i) to evaluate the coefficient of $\widehat{\zeta}(2;t)$ as
\begin{align*}
&-u^2\frac{\sin\pi u}{\pi u}f(u,v)
+v^2\frac{\sin\pi v}{\pi v}
\left(f(v,u)-\pi i\frac{\sin\pi v}{\pi v}\right)\\*
&=\frac{\sin^2\pi v-\sin^2\pi u}{\pi^2}
(A(u+v)+A(u-v))-i\frac{\sin^2\pi v}{\pi}.\qedhere
\end{align*}
\end{proof}

\begin{Lem}\label{lem:zagier_q}
Suppose that $|q|<1$ and put
\[
f(u,v):=\sum_{0<m,n}u^mv^nq^{mn}.
\]
If $a,b$ lie in a sufficiently small neighborhood of $1$, then
\[
\sum_{0<n}bq^n\frac{(bq^{n+1},q^n/b;q)_{\infty}}{(aq^n,q^n/a;q)_{\infty}}=f(ab,b/a)-\sqrt{\frac ab}\frac{\theta(b;q)}{\theta(a;q)}\left(f\left(ab,\sqrt{\frac ba}\right)-f\left(\frac ba,\sqrt{ab}\right)\right),
\]
where the square roots are chosen to take the value $1$ at $a=b=1$. At $a=1$ the right-hand side is understood by continuity.
\end{Lem}

\begin{proof}
The case $q=0$ is clear, so suppose that $q\neq 0$. Let $g(a,b)$ denote the left-hand side of the asserted identity. Assume that $|b|=1, 1<|a|<|q|^{-1}$. First, by definition,
\[
g(aq,b)-a^2qg(a,b)=b(1-a^2q)\sum_{0<n}q^n\frac{(bq^{n+1},q^n/b;q)_{\infty}}{(aq^n,q^{n-1}/a;q)_{\infty}}.
\]
We also have
\begin{align*}
&\frac{(bq^{n+1},q^n/b;q)_{\infty}}{(aq^{n+1},q^n/a;q)_{\infty}}-\frac{(bq^n,q^{n-1}/b;q)_{\infty}}{(aq^n,q^{n-1}/a;q)_{\infty}}\\*
&=((1-aq^n)(1-q^{n-1}/a)-(1-bq^n)(1-q^{n-1}/b))\frac{(bq^{n+1},q^n/b;q)_{\infty}}{(aq^n,q^{n-1}/a;q)_{\infty}}\\
&=\frac{(a-b)(1-abq)}{abq}q^n\frac{(bq^{n+1},q^n/b;q)_{\infty}}{(aq^n,q^{n-1}/a;q)_{\infty}}.
\end{align*}
Summing this telescoping identity gives
\[
g(aq,b)-a^2qg(a,b)=\frac{ab^2q(1-a^2q)}{(a-b)(1-abq)}\left(1-\frac{(bq,1/b;q)_{\infty}}{(aq,1/a;q)_{\infty}}\right)=\frac{abq(1-a^2q)}{(1-a/b)(1-abq)}\left(\frac ab\frac{\theta(b;q)}{\theta(a;q)}-1\right).
\]
We next show that the right-hand side of the asserted identity satisfies the same difference equation. Set
\[
\widetilde{f}(u,v):=f(u,\sqrt v)-f(v,\sqrt u).
\]
Then by definition
\[
\widetilde{f}(u,v)=\sum_{\substack{0<m,n\\m+n\equiv 1\pmod 2}}(-1)^mu^{\frac m2}v^{\frac n2}q^{\frac{mn}2}.
\]
Hence
\begin{align*}
f(uq,v/q)&=\frac{uq}{v}\sum_{\substack{0\leq m,\ 2\leq n}}u^mv^nq^{mn}=\frac{uq}{v}\left(f(u,v)+\frac{v^2}{1-v}-\frac{uvq}{1-uq}\right)\\
\widetilde{f}(uq,v/q)&=-\sqrt{\frac{uq}{v}}\sum_{\substack{0\leq m,\ 2\leq n\\m+n\equiv 1\pmod 2}}(-1)^mu^{\frac m2}v^{\frac n2}q^{\frac{mn}2}=-\sqrt{\frac{uq}{v}}\left(\widetilde{f}(u,v)+\frac{v^{\frac 32}}{1-v}-\frac{u\sqrt v q}{1-uq}\right).
\end{align*}
Combining these relations with $\theta(aq;q)=-a^{-1}\theta(a;q)$ and denoting the right-hand side of the asserted identity by $h(a,b)$, we obtain
\[
h(aq,b)-a^2qh(a,b)=\frac{abq(1-a^2q)}{(1-a/b)(1-abq)}\left(\frac ab\frac{\theta(b;q)}{\theta(a;q)}-1\right).
\]
Thus, setting $F(a):=g(a,b)-h(a,b)$, we have
\[
F(aq)=a^2qF(a).
\]
The expression for $F$ shows that the singularity at $a=1$ is removable and that $F$ is holomorphic in $a$ on the annulus $|q|<|a|<|q|^{-1}$. The difference equation therefore extends $F$ holomorphically to all $a\neq 0$. Thus we have a Laurent expansion
\[
F(a)=\sum_{n\in\ZZ}c_n a^n
\]
for $a\in\CC\setminus \{0\}$. Comparing coefficients in the difference equation gives
\[
c_{n+2}=q^{-n-1}c_n,\qquad n\in\ZZ.
\]
Iteration yields, for $j=0,1$ and every nonnegative integer $n$,
\[
c_{j+2n}=q^{-n^2-jn}c_j.
\]
Convergence of the Laurent series forces $c_0=c_1=0$, and hence $c_n=0$ for all $n\in\ZZ$. This proves the case $|b|=1$. The general case follows by analytic continuation in $b$.
\end{proof}

We use these lemmas to prove the following analogue of Theorem~\ref{thm:bachmann_232}.
\begin{Thm}
For nonnegative integers $n,m$, we have
\begin{align*}
&\zeta_\calG^+(\{2\}^n,1,\{2\}^m)\\*
&=\sum_{\substack{0\leq i,j\\i+j\leq n+m}}
\frac{(-1)^i(2-\delta_{i,0})(2i)!}{j!(2i+j)!}
\sum_{l=0}^j(-1)^l\binom{j}{l}
\left(\binom{2i}{2m-2l}
-\frac{1-2^{-2i}}{2^j}\binom{2i}{2n-2j+2l+1}\right)\\
&\hspace{30mm}\cdot
\zeta_\calG(\{2\}^{n+m-i-j})D^j\zeta_\calG^+(2i+1).
\end{align*}
\end{Thm}

\begin{proof}
Set $q=e^{2\pi i\tau}, a=e^{2\pi iu}, b=e^{2\pi iv}$. For each positive integer $j$, put
\[
c_j(u):=\frac{(1-aq^j)(1-q^j/a)}{(1-q^j)^2}.
\]
By Bachmann~\cite[Lemma~4.1, Eq.~(4.2)]{bac7}, we have
\begin{align*}
\sum_{0\leq n}(-1)^n\widehat{\zeta}(\{2\}^n;j\tau)u^{2n}
&=1-\frac{\sin^2\pi u}{\pi^2}\widehat{\zeta}(2;j\tau)=c_j(u),\\
\sum_{0\leq n}(-1)^n\zeta_\calG(\{2\}^n)u^{2n}
&=\frac{\sin\pi u}{\pi u}\prod_{0<j}c_j(u)
=\frac{\sin_\calG(\pi u)}{\pi u}.
\end{align*}
Combining Lemma~\ref{lem:zagier_212}~(ii) with
\[
\widehat{\zeta}^+(1;j\tau)=-2\pi i\frac{q^j}{1-q^j},\qquad
\widehat{\zeta}(2;j\tau)=(-2\pi i)^2\frac{q^j}{(1-q^j)^2}
\]
gives
\begin{align*}
&\sum_{0\leq n,m}(-1)^{n+m}
\widehat{\zeta}^+(\{2\}^n,1,\{2\}^m;j\tau)u^{2n}v^{2m}\\
&=(c_j(u)-c_j(v))(A(u+v)+A(u-v))
-\pi ic_j(v)\left(\frac{bq^j}{1-bq^j}+\frac{q^j/b}{1-q^j/b}\right).
\end{align*}
Moreover, telescoping gives
\[
\sum_{0<j}\left(\prod_{0<k<j}c_k(u)\right)
(c_j(u)-c_j(v))\left(\prod_{j<k}c_k(v)\right)
=\prod_{0<k}c_k(u)-\prod_{0<k}c_k(v).
\]
Thus, by considering the block containing the component $1$ in the definition of $\zeta_\calG^+$
and using Lemma~\ref{lem:zagier_212}~(i), we obtain
\begin{align*}
&\sum_{0\leq n,m}(-1)^{n+m}
\zeta_\calG^+(\{2\}^n,1,\{2\}^m)u^{2n}v^{2m}\\
&=\frac{\sin_\calG(\pi u)}{\pi u}(A(u+v)+A(u-v))
-\frac{\sin_\calG(\pi v)}{\pi u}(B(u+v)-B(u-v))\\
&\qquad-\pi i\frac{\sin_\calG(\pi u)}{\pi u}
\sum_{0<j}\left(\frac{bq^j}{1-bq^j}+\frac{q^j/b}{1-q^j/b}\right)
\frac{(bq^j,q^j/b;q)_\infty}{(aq^j,q^j/a;q)_\infty}.
\end{align*}
In view of the identity
\[
\sqrt{\frac ab}\frac{\theta(b;q)}{\theta(a;q)}
=\frac{\sin_\calG(\pi v)}{\sin_\calG(\pi u)},
\]
Lemma~\ref{lem:zagier_q} gives
\begin{align*}
&\sum_{0\leq n,m}(-1)^{n+m}
\zeta_\calG^+(\{2\}^n,1,\{2\}^m)u^{2n}v^{2m}\\
&=\frac{\sin_\calG(\pi u)}{\pi u}\left(A(u+v)+A(u-v)-\pi i\left(f\left(ab,\frac ba\right)+f\left(\frac ab,\frac1{ab}\right)\right)\right)\\
&\qquad-\frac{\sin_\calG(\pi v)}{\pi u}
\biggl(B(u+v)-B(u-v)\\
&\qquad\qquad\qquad{}-\pi i\left(f\left(ab,\sqrt{\frac ba}\right)-f\left(\frac ba,\sqrt{ab}\right)-f\left(\frac ab,\frac1{\sqrt{ab}}\right)+f\left(\frac1{ab},\sqrt{\frac ab}\right)\right)\biggr).
\end{align*}

Next, put $x=2\pi i(u+v), y=2\pi i(u-v)$.
By the definition of $f$ and symmetry in $m,n$, we have
\begin{align*}
f\left(ab,\frac ba\right)+f\left(\frac ab,\frac1{ab}\right)
&=\sum_{0<m,n}(e^{mx-ny}+e^{-mx+ny})q^{mn}\\
&=2\sum_{\substack{0\leq k,l\\k+l\equiv 0\pmod 2}}
\frac{x^k(-y)^l}{k!l!}\sum_{0<m,n}m^kn^lq^{mn}\\
&=\sum_{0\leq k,l}
\frac{(2-\delta_{k,0})(-xy)^l}{l!(2k+l)!}
(x^{2k}+y^{2k})\sum_{0<m,n}m^{2k}(mn)^lq^{mn}.
\end{align*}
Similarly,
\begin{align*}
&f\left(ab,\sqrt{\frac ba}\right)-f\left(\frac ba,\sqrt{ab}\right)-f\left(\frac ab,\frac1{\sqrt{ab}}\right)+f\left(\frac1{ab},\sqrt{\frac ab}\right)\\
&=\sum_{0<m,n}\left(e^{mx-ny/2}+e^{-mx+ny/2}
-e^{-my+nx/2}-e^{my-nx/2}\right)q^{mn}\\
&=2\sum_{0\leq k,l}\frac{(-xy)^l}{2^ll!(2k+l)!}
(x^{2k}-y^{2k})\sum_{0<m,n}
\left(m^{2k}-\frac{n^{2k}}{2^{2k}}\right)(mn)^lq^{mn}\\
&=2\sum_{0\leq k,l}
\frac{(1-2^{-2k})(-xy)^l}{2^ll!(2k+l)!}
(x^{2k}-y^{2k})\sum_{0<m,n}m^{2k}(mn)^lq^{mn}.
\end{align*}
On the other hand, by the Lipschitz formula, for nonnegative integers $k,l$ we have
\[
D^l\zeta_\calG^+(2k+1)
=\delta_{l,0}\zeta(2k+1)
+\frac{(-2\pi i)^{2k+2l+1}}{(2k)!}
\sum_{0<m,n}m^{2k}(mn)^lq^{mn},
\]
with the convention $\zeta(1)=0$.
Combining these identities and using the definitions of $A,B$, we obtain
\begin{align*}
&\sum_{0\leq n,m}(-1)^{n+m}
\zeta_\calG^+(\{2\}^n,1,\{2\}^m)u^{2n}v^{2m}\\
&=\sum_{0\leq k,l}\frac{(2k)!(v^2-u^2)^l}{l!(2k+l)!}
\biggl(\frac{2-\delta_{k,0}}2
\frac{\sin_\calG(\pi u)}{\pi u}
((u+v)^{2k}+(u-v)^{2k})\\
&\hspace{48mm}
-\frac{1-2^{-2k}}{2^l}
\frac{\sin_\calG(\pi v)}{\pi u}
((u+v)^{2k}-(u-v)^{2k})\biggr)
D^l\zeta_\calG^+(2k+1).
\end{align*}
Using
\[
\frac{\sin_\calG(\pi u)}{\pi u}
=\sum_{0\leq n}(-1)^n\zeta_\calG(\{2\}^n)u^{2n},
\]
we compare the coefficients of $u^{2n}v^{2m}$ on both sides to obtain the assertion.
\end{proof}

Bowman--Bradley~\cite[Theorem~1]{bb} proved that for every nonnegative integer $n$,
\[
\zeta(3,\{1,3\}^n)=\sum_{j=0}^n\frac{(-1)^j}{4^j}\zeta(\{1,3\}^{n-j})\zeta(4j+3).
\]
In Theorem~2 of the same paper they also expressed $\zeta(\{3,1\}^n,2)$ in terms of values of the Riemann zeta function. We conjecture the following special value formulas, which include analogues of these results.
\Needspace{6\baselineskip}
\begin{Conj}
The following assertions hold.
\begin{enumerate}[(i)]
\item For every nonnegative integer $n$, we have
\begin{align*}
\zeta_\calG^\natural(3,\{1,3\}^n)&=\sum_{j=0}^n\frac{(-1)^j}{4^j}\zeta_\calG^\natural(\{1,3\}^{n-j})\zeta_\calG(4j+3)\\
\zeta_\calG^{\natural}(\{1,3\}^n,1)&=-\frac 12\sum_{j=0}^{n-1}\frac{(-1)^j}{4^j}\zeta_\calG^\natural(\{1,3\}^{n-1-j})\zeta_\calG(4j+5).
\end{align*}
\item For every nonnegative integer $n$, we have
\begin{align*}
\zeta_\calG^{\natural}(\{3,1\}^n)&\in\calR_{\calG}\\
\zeta_\calG^{\natural,\star}(1,\{1,3\}^n),\quad\zeta_\calG^{\natural,\star}(2,3,\{1,3\}^{n})&\in\widehat{\calR}_{\calG}\\
\zeta_{\calG}^{\natural}(\{3,1\}^n,2),\quad\zeta_{\calG}^{\natural}(\{1,3\}^n,1,2),\quad\zeta_\calG^{\natural,\star}(1,2,\{1,3\}^n)&\in\widehat{\calR}_{\calG}^{+}\\
\zeta_\calG^{\natural,\star}(\{1,3\}^n,1,2),\quad \zeta_\calG^{\natural,\star}(2,\{1,3\}^n,1),\quad\zeta^{\natural,\star}_\calG(2,\{1,3\}^n,1,2)&\in\widehat{\calR}_{\calG}^{+}.
\end{align*}
\end{enumerate}
\end{Conj}

\section{Cyclotomic multiple Eisenstein series}\label{sec:cycl}

In this section we introduce a cyclotomic analogue of multiple Eisenstein series. We first show that it is a specialization of the one-variable cyclotomic analogue of Section~\ref{sec:1var_cycl}. We then introduce the corresponding symmetric analogue and study its properties.

\subsection{Definitions}\label{subsec:cycl_def}
For an index $\bk$ and an integer $n$, set
\[
\zeta_{-\infty,n}^-(\bk;t):=(-1)^{\wt(\bk)}\zeta^*(\overleftarrow{\bk};-n-t;\pi i).
\]
For $\Omega=m\tau+n\in\ZZ_+(\tau)$ and an index $\bk$, define
\begin{align*}
\zeta_{\calG,\Omega}^-(\bk)&:=\begin{cases}
\displaystyle\sum_{\substack{0\leq j\\(\bk_0,\dots,\bk_{j+1})=\bk\\\bk_1,\dots,\bk_j\neq\varnothing}}\zeta(\bk_0)\sum_{0<n_1<\dots<n_j<m}\left(\prod_{l=1}^j\widehat{\zeta}^-(\bk_l;n_l\tau)\right)\zeta_{-\infty,n}^-(\bk_{j+1};m\tau),& m>0\\
\zeta_{n}(\bk),&m=0
\end{cases}.
\end{align*}
For a positive integer $N$ and an index $\bk$, we then define
\begin{align*}
\zeta_{\calGC,N}(\bk)&:=\lim_{\tau\to \frac 1N}\zeta_{\calG,N\tau-1}^-(\bk)
\end{align*}
and write
\[
\zeta_{\calGC}(\bk):=(\zeta_{\calGC,N}(\bk))_N
\]
for the resulting family. By definition,
\begin{align*}
\zeta_{\calGC,N}(\bk)=\sum_{\substack{0\leq j\\(\bk_0,\dots,\bk_{j+1})=\bk\\\bk_1,\dots,\bk_j\neq\varnothing}}\zeta(\bk_0)\sum_{0<n_1<\dots<n_j<N}\left(\prod_{l=1}^j\widehat{\zeta}^-\left(\bk_l;\frac{n_l}{N}\right)\right)(-1)^{\wt(\bk_{j+1})}\zeta^*(\overleftarrow{\bk_{j+1}};\pi i).
\end{align*}
In particular, when $N=1$, for $\bk=(k_1,\dots,k_r)$ we have
\begin{align*}
\zeta_{\calGC,1}(\bk)=\zeta_{\calRS}(\bk):=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\zeta(k_1,\dots,k_i)\zeta^*(k_r,\dots,k_{i+1};\pi i).
\end{align*}
Here $\zeta_{\calRS}$ denotes the refined symmetric multiple zeta value introduced by Bachmann--Takeyama--Tasaka~\cite{btt} and Hirose~\cite{hi1}. Up to normalization, it also agrees with the case $N=1,l=0$ of Jarossay's exponential adjoint cyclotomic multiple zeta values~\cite[Definition~2.3.2]{j2} (see Hirose~\cite[Remark~3]{hi1}).

\begin{Prop}\label{prop:gc_limit}
For every index $\bk$, we have
\begin{align*}
\lim_{x\to i\infty}\xi_\calGC(\bk|x)&=\lim_{x\to i\infty}\lambda_\calGC(\bk|x)=\lim_{x\to -i\infty}\chi_\calGC(\bk|x)=\zeta_\calGC(\bk)\\
\lim_{x\to -i\infty}\xi_\calGC(\bk|x)&=\lim_{x\to -i\infty}\lambda_\calGC(\bk|x)=\lim_{x\to i\infty}\chi_\calGC(\bk|x)=\overline{\zeta_\calGC(\bk)}.
\end{align*}
\end{Prop}

\begin{proof}
Let $h(x)$ be as in Lemma~\ref{lem:zeta_limit1}. Fix a positive integer $N$. First, by definition,
\begin{align*}
\xi_{\calGC,N}(\bk|x)&=\sum_{(\bk_0,\dots,\bk_N)=\bk}\xi(\bk_0|x)\left(\prod_{j=1}^{N-1}\widehat{\xi}\left(\bk_j\bigg|x;\frac jN\right)\right)(-1)^{\wt(\bk_N)}\xi(\overleftarrow{\bk_N}|1-x).
\end{align*}
As in the proof of Proposition~\ref{prop:zeta_limit}, we obtain
\begin{align*}
&\xi_{\calGC,N}(\bk|x)\\*
&=\sum_{(\bk_0,\dots,\bk_N)=\bk}
\left(\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\bk_0}}\frac{(-h(x))^n}{n!}\xi(\bl|x)\right)\prod_{j=1}^{N-1}\left(\sum_{\substack{0\leq m,n\\(\{1\}^m,\bl,\{1\}^n)=\bk_j}}\frac{h(x)^m(-h(x))^n}{m!n!}\widehat{\xi}\left(\bl\bigg|x;\frac jN\right)\right)\\*
&\quad\cdot(-1)^{\wt(\bk_N)}\sum_{\substack{0\leq n\\(\bl,\{1\}^n)=\overleftarrow{\bk_N}}}\frac{(-h(x))^n}{n!}\xi(\bl|1-x).
\end{align*}
Since
\[
\lim_{x\to\pm i\infty}(h(1-x)-h(x))=\pm\pi i,
\]
Lemma~\ref{lem:zeta_limit1}~(i) gives, for every index $\bl$,
\begin{align*}
\lim_{x\to\pm i\infty}\sum_{\substack{0\leq n\\(\bh,\{1\}^n)=\bl}}\frac{(-h(x))^n}{n!}\xi(\bh|1-x)
&=\sum_{\substack{0\leq n\\(\bh,\{1\}^n)=\bl}}\frac{(\pm\pi i)^n}{n!}\zeta(\bh)
=\zeta^*(\bl;\pm\pi i).
\end{align*}
Applying Lemma~\ref{lem:zeta_limit1}~(i) again, we obtain
\begin{align*}
\lim_{x\to\pm i\infty}\xi_{\calGC,N}(\bk|x)
&=\sum_{(\bk_0,\dots,\bk_N)=\bk}\zeta(\bk_0)\left(\prod_{j=1}^{N-1}\widehat{\zeta}^{\mp}\left(\bk_j;\frac jN\right)\right)(-1)^{\wt(\bk_N)}\zeta^*(\overleftarrow{\bk_N};\pm\pi i),
\end{align*}
which proves the assertion for $\xi_{\calGC}$.

To prove the assertion for $\lambda_{\calGC}$, replace $\xi,\widehat{\xi},h(x)$ by $\lambda^+,\widehat{\lambda}^+,-h(1-x)$, respectively, in the preceding argument and apply Lemma~\ref{lem:zeta_limit1}~(ii). For $\chi_{\calGC}$, replace the original three quantities by $\chi^+,\widehat{\chi}^+,-h(x)$, respectively, and apply Lemma~\ref{lem:zeta_limit1}~(iii).
\end{proof}

Taking limits in Proposition~\ref{prop:1var_cycl_harmonic}~(i) gives the following result.
\begin{Prop}[Harmonic relation]\label{prop:gc_harmonic}
For all indices $\bk,\bl$, we have
\begin{align*}
\zeta_\calGC(\bk)\zeta_\calGC(\bl)&=\zeta_\calGC(\bk*\bl).
\end{align*}
\end{Prop}

For a nonnegative integer $k$, set
\begin{align*}
\calZ_{\calGC,k}&:=\mathrm{span}_\QQ\{\zeta_\calGC(\bk);\bk\in I(k)\},\quad\calZ_{\calGA,k}:=
\calZ_{\calGC,k}/\zeta_\calGC(1)\calZ_{\calGC,k-1},
\end{align*}
with the convention $\calZ_{\calGC,-1}:=0$. We now take the formal direct sums
\begin{align*}
\calZ_{\calGC}&:=\bigoplus_{0\leq k}\calZ_{\calGC,k},\quad\calZ_{\calGA}:=\bigoplus_{0\leq k}\calZ_{\calGA,k}.
\end{align*}
For an index $\bk$ of weight $k$, define
\begin{align*}
\zeta_{\calGA}(\bk):=(\zeta_{\calGC}(\bk)\bmod \zeta_{\calGC}(1)\calZ_{\calGC,k-1})\in\calZ_{\calGA,k}.
\end{align*}
By the first identity in the next proposition, complex conjugation acts on $\calZ_{\calGC}$. In particular,
\[
\overline{\zeta_\calGC(1)}=-\zeta_{\calGC}(1),
\]
so complex conjugation descends to $\calZ_{\calGA}$. We denote the image of $\overline{\zeta_\calGC(\bk)}$ in $\calZ_{\calGA}$ by $\overline{\zeta_\calGA(\bk)}$. Taking limits in Proposition~\ref{prop:1var_cycl_reverse} gives the following result.
\begin{Prop}[Reversal formula]\label{prop:gc_reverse}
For every index $\bk$, we have
\begin{align*}
\zeta_\calGC(\bk)&=(-1)^{\wt(\bk)}\overline{\zeta_\calGC(\overleftarrow{\bk})}\\
\zeta_\calGA(\bk)&=(-1)^{\wt(\bk)}\overline{\zeta_\calGA(\overleftarrow{\bk})}.
\end{align*}
\end{Prop}

\subsection{Definition and properties of the symmetric analogue}\label{subsec:gc_sym}
Let $k$ be a nonnegative integer. Write $\calZ_k$ for the $\QQ$-vector space spanned by the values $\zeta(\bk)$ at admissible indices of weight $k$, and form the formal direct sum
\[
\calZ:=\bigoplus_{0\leq k}\calZ_k.
\]
Denote the space of quasimodular forms of positive weight by
\[
\widetilde{\calM}_+:=\bigoplus_{0< k}\widetilde{\calM}_k.
\]
We use the constant term map
\begin{align*}
\CT:\widetilde{\calM}&\to\QQ[\pi i]\\
f&\mapsto \lim_{\tau\to i\infty}f(\tau)
\end{align*}
to regard $\QQ[\pi i]$ as a $\widetilde{\calM}$-algebra. That is, we define the action of $f\in\widetilde{\calM}$ on $c\in\QQ[\pi i]$ by
\[
f\cdot c:=\CT(f)c.
\]
We then set
\[
\calZ_{\calGRS}:=\calZ_{\calG}\otimes_{\widetilde{\calM}}\QQ[\pi i].
\]
For $f\in\calZ_{\calG}$, we denote the elements
\[
f\otimes 1,\quad 1\otimes \pi i\in\calZ_{\calGRS}
\]
by $f$ and $\pi i$, respectively. Assigning degree $1$ to $\pi i$ in $\QQ[\pi i]$, we form the graded quotient $\QQ$-algebra
\[
\calZ_{\calGS}:=\calZ_\calGRS/\pi i\calZ_{\calGRS}.
\]
Define the noncommutative power series in $X,Y$ given by
\[
\Phi_{\calG}^*(X,Y):=\sum_{w\in\{X,Y\}^\times}\zeta_\calG^*(w)w
\]
and, for an index $\bk=(k_1,\dots,k_r)$, put
\begin{align*}
\zeta_{\calG}^\flat(\bk)&:=[X^{k_r-1}Y\cdots X^{k_1-1}Y]\left(\frac{e^{2\pi iY}-1}{2\pi iY}\Phi_{\calG}^*(-X,-Y)^{-1}\right)\in\calZ_{\calGRS}\\
\zeta_{\calGRS}(\bk)&:=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\zeta_\calG^*(k_1,\dots,k_i)\zeta_{\calG}^{\flat}(k_r,\dots,k_{i+1})\\
\zeta_{\calGS}(\bk)&:=(\zeta_{\calGRS}(\bk)\bmod \pi i\calZ_{\calGRS}).
\end{align*}
Hara--Sakugawa--Tasaka~\cite{hst} also studied a symmetric analogue of multiple Eisenstein series. Our definition differs from theirs. We also put
\begin{align*}
\zeta_{\calS}^*(\bk)&:=\sum_{i=0}^r(-1)^{k_{i+1}+\cdots+k_r}\zeta^*(k_1,\dots,k_i)\zeta^*(k_r,\dots,k_{i+1})\\
\zeta_{\calS}(\bk)&:=(\zeta_{\calRS}(\bk)\bmod \pi i\calZ[\pi i])\in\calZ[\pi i]/\pi i\calZ[\pi i]\simeq\calZ/\pi^2\calZ.
\end{align*}
The latter is the symmetric multiple zeta value introduced by Kaneko--Zagier~\cite{kz}.

\begin{Prop}\label{prop:sym_specialization}
Under the specialization defined separately in each weight by
\begin{align*}
\calZ_{\calGRS}&\to\calZ[\pi i]\\
f\otimes c&\mapsto c\lim_{\tau\to i\infty}f(\tau),
\end{align*}
we have
\[
\zeta_{\calGRS}(\bk)\mapsto \zeta_{\calRS}(\bk).
\]
In particular, there is a well-defined specialization
\[
\zeta_{\calGS}(\bk)\mapsto \zeta_{\calS}(\bk).
\]
\end{Prop}

\begin{proof}
Set
\[
\Phi^*(X,Y):=\Phi_{\KZ}(X,Y)\Phi_{\corr}(Y).
\]
Then the regularization theorem gives
\[
\lim_{\tau\to i\infty}\Phi_{\calG}^*(X,Y)=\Phi^*(X,Y).
\]
Since
\[
\frac{e^{2\pi iY}-1}{2\pi iY}=e^{\pi iY}\Phi_{\corr}(Y)\Phi_{\corr}(-Y),
\]
we obtain
\begin{align*}
\lim_{\tau\to i\infty}\frac{e^{2\pi iY}-1}{2\pi iY}\Phi_{\calG}^*(-X,-Y)^{-1}&=e^{\pi iY}\Phi_{\corr}(Y)\Phi_{\KZ}(-X,-Y)^{-1}\\
&=\rev(\Phi^*(X,Y)e^{\pi iY}).
\end{align*}
In the last equality we used the identity $\Phi_{\KZ}(X,Y)^{-1}=\rev(\Phi_{\KZ}(-X,-Y))$, which follows from the shuffle antipode relation. For an index $\bk=(k_1,\dots,k_r)$, comparing the coefficients of $X^{k_r-1}Y\cdots X^{k_1-1}Y$ on both sides gives the specialization of $\zeta_{\calG}^{\flat}(\bk)$. Substituting this into the definition of $\zeta_{\calGRS}$ gives the desired identity.
\end{proof}

We next give an Eisenstein analogue of Lemma~\ref{lem:pm_bouillot}. For an index $\bk=(k_1,\dots,k_r)$ and a nonnegative integer $n$, define
\begin{align*}
\zeta_{\calG,n}^{\flat}(\bk)&:=(-1)^n\sum_{\substack{0\leq e_1,\dots,e_r\\e_1+\cdots+e_r=n}}\left(\prod_{j=1}^r\binom{k_j+e_j-1}{e_j}\right)\zeta_{\calG}^{\flat}(k_1+e_1,\dots,k_r+e_r)\\
\zeta_{\calG}^{\flat}(\bk;t)&:=\sum_{0\leq n}\zeta_{\calG,n}^\flat(\bk)t^n.
\end{align*}
We then define a formal Laurent series in $t$ by
\begin{align*}
\widehat{\zeta}_{\calG}^{\flat}(\bk;t)&:=\sum_{i=0}^r(-1)^{k_1+\cdots+k_i}\zeta_\calG^{\flat}(k_i,\dots,k_1;-t)\zeta_{\calG}^*(k_{i+1},\dots,k_r;t)\\
&\qquad+\sum_{i=1}^r(-1)^{k_1+\cdots+k_{i-1}}\zeta_{\calG}^{\flat}(k_{i-1},\dots,k_1;-t)\frac 1{t^{k_i}}\zeta_{\calG}^*(k_{i+1},\dots,k_r;t).
\end{align*}
Recall the definition
\[
\Phi_{\calG}^{\sh}(X,Y):=\sum_{w\in\{X,Y\}^{\times}}\zeta_\calG^{\sh}(w)w.
\]
For a noncommutative power series $\Phi$ in $X,Y$ with constant term $1$, put
\begin{align*}
\Phi_X&:=1+\sum_{w\in\{X,Y\}^{\times}}[wX]\Phi\cdot wX\\
\Phi_Y&:=1+\sum_{w\in\{X,Y\}^{\times}}[Yw]\Phi\cdot Yw.
\end{align*}

\begin{Lem}\label{lem:phi_relation}
Let $\Phi=\Phi_{\calG}^{\sh}(X,Y)$. Then, with coefficients in $\calZ_{\calGRS}$, we have
\[
\pi\cot(\pi X)\Phi-\Phi\pi\cot(\pi Y)=\Phi_X(X^{-1}-Y^{-1})\Phi_Y.
\]
We interpret this as an identity of noncommutative formal power series by subtracting $X^{-1}\Phi_Y-\Phi_XY^{-1}$ from both sides to eliminate $X^{-1},Y^{-1}$.
\end{Lem}

\begin{proof}
Throughout the proof we take all coefficients in $\calZ_{\calGRS}$. Then for every positive integer $k$ we have
\[
\zeta_{\calG}(2k)=\zeta(2k).
\]
Hence Lemma~\ref{lem:gamma_expansion} gives, as an identity of formal power series in $u$,
\[
\frac{\sin_\calG\pi u}{\pi}=\frac{\sin\pi u}{\pi}.
\]
We first show that
\[
\zeta^{\sh}_\calG\left(\frac 1{1-(X+Y)u}X\right)=\zeta^{\sh}_\calG\left(Y\frac 1{1-(X+Y)u}\right)=\frac{\pi}{\sin\pi u}-\frac 1u.
\]
The first equality follows from duality. The harmonic relation gives
\begin{align*}
1+u\zeta_{\calG}^{*}\left(Y\frac 1{1-(X+Y)u}\right)&=\exp\left(\sum_{2\leq k}\frac{\zeta_{\calG}(k)}{k}u^k\right)\\
\zeta_{\calG}^{*}\left(\frac 1{1-Yu}\right)&=\exp\left(\sum_{2\leq k}\frac{(-1)^{k-1}\zeta_{\calG}(k)}{k}u^k\right).
\end{align*}
Hence
\[
1+u\zeta_{\calG}^{\sh}\left(Y\frac 1{1-(X+Y)u}\right)=\frac{1+u\zeta_{\calG}^{*}\left(Y\frac 1{1-(X+Y)u}\right)}{\zeta_{\calG}^{*}\left(\frac 1{1-Yu}\right)}=\exp\left(\sum_{1\leq k}\frac{\zeta_{\calG}(2k)}{k}u^{2k}\right)=\frac{\pi u}{\sin\pi u},
\]
which proves the second equality. By Corollary~\ref{cor:reg},
\begin{align*}
&\left(\frac{\partial}{\partial u}+\frac{\partial}{\partial v}\right)\zeta_\calG^{\sh}\left(\frac 1{1-(X+Y)u}Y\frac 1{1-(X+Y)v}\right)\\*
&=\zeta^{\sh}_\calG\left(\frac 1{1-(X+Y)u}Y\frac 1{1-(X+Y)v}\sh(X+Y)\right)=0.
\end{align*}
Combining this with the preceding formula, we obtain
\[
\zeta_\calG^{\sh}\left(\frac 1{1-(X+Y)u}Y\frac 1{1-(X+Y)v}\right)=\frac{\pi}{\sin\pi(v-u)}-\frac 1{v-u}.
\]
For a word $w$ in $X,Y$, set
\[
f(w;u,v):=\zeta_{\calG}^{\sh}\left(\frac 1{1-(X+Y)u}YwX\frac 1{1-(X+Y)v}\right).
\]
Replacing $w$ by $Y\phi(w)$ in Theorem~\ref{thm:zeta_kxy}~(i), we obtain
\[
\zeta_{\calGK}(Y\phi(w);u,v)=-\frac{\sin\pi(u-v)}{\pi}f(w;u,v).
\]
The antipode relation gives
\[
\zeta_{\calGK}(\bk;u,v)=\sum_{(\bl,\bh)=\bk}\zeta_{\calGK}(\bl;u,0)\zeta_{\calGK}(\bh;0,v).
\]
Applying this identity to $Y\phi(w)$, we obtain
\begin{align*}
\zeta_{\calGK}(Y\phi(w);u,v)&=\zeta_{\calGK}(Y\phi(w);u,0)+\zeta_{\calGK}(Y\phi(w);0,v)\\
&\qquad+\sum_{w_1Xw_2=w}\zeta_{\calGK}(Y\phi(w_1);u,0)\zeta_{\calGK}(Y\phi(w_2);0,v)\\
&\qquad{}-\sum_{w_1Yw_2=w}\zeta_{\calGK}(Y\phi(w_1);u,0)\zeta_{\calGK}(Y\phi(w_2);0,v).
\end{align*}
Combining this with the formula for $\zeta_{\calGK}(Y\phi(w);u,v)$ in terms of $f(w;u,v)$ and the identity
\[
\frac{\pi\sin\pi(v-u)}{\sin\pi u\sin\pi v}=\pi\cot\pi u-\pi\cot\pi v,
\]
we obtain
\begin{align*}
(\pi\cot\pi u-\pi\cot\pi v)f(w;u,v)&=\frac{\pi}{\sin\pi u}f(w;0,v)-\frac{\pi}{\sin\pi v}f(w;u,0)\\
&\qquad+\sum_{w_1Yw_2=w}f(w_1;u,0)f(w_2;0,v)-\sum_{w_1Xw_2=w}f(w_1;u,0)f(w_2;0,v).
\end{align*}
Put
\[
\Psi:=\pi\cot(\pi X)\Phi-\Phi\pi\cot(\pi Y)-\Phi_X(X^{-1}-Y^{-1})\Phi_Y.
\]
Since the terms with negative powers cancel, this is a noncommutative formal power series in $X,Y$. We extend $[\cdot]\Psi$ by linearity to linear combinations of words. For a positive integer $n$, put
\[
c_n:=[t^n]\pi\cot\pi t.
\]
By the definitions of $\Phi_X,\Phi_Y$, for each word $w$ we have
\begin{align*}
[w]\Phi_X(X^{-1}-Y^{-1})\Phi_Y
&=\zeta_\calG^{\sh}(wX)-\zeta_\calG^{\sh}(Yw)\\
&\qquad{}+\sum_{w_1Yw_2=w}\zeta_\calG^{\sh}(w_1X)\zeta_\calG^{\sh}(Yw_2)
-\sum_{w_1Xw_2=w}\zeta_\calG^{\sh}(w_1X)\zeta_\calG^{\sh}(Yw_2).
\end{align*}
It follows that
\begin{align*}
[w]\Psi
&=\zeta_\calG^{\sh}((X+Y)w)-\zeta_\calG^{\sh}(w(X+Y))\\
&\qquad+\sum_{\substack{1\leq n\\X^nw'=w}}c_n\zeta_\calG^{\sh}(w')
-\sum_{\substack{1\leq n\\w'Y^n=w}}c_n\zeta_\calG^{\sh}(w')\\
&\qquad{}-\sum_{w_1Yw_2=w}\zeta_\calG^{\sh}(w_1X)\zeta_\calG^{\sh}(Yw_2)
+\sum_{w_1Xw_2=w}\zeta_\calG^{\sh}(w_1X)\zeta_\calG^{\sh}(Yw_2).
\end{align*}
Apply this identity to
\[
\frac 1{1-(X+Y)u}YwX\frac 1{1-(X+Y)v}.
\]
In the last two sums, the contributions from splitting at the two letters $X$ and $Y$ cancel within each of the factors $\frac 1{1-(X+Y)u}$ and $\frac 1{1-(X+Y)v}$. We therefore obtain
\begin{align*}
&\left[\frac 1{1-(X+Y)u}YwX\frac 1{1-(X+Y)v}\right]\Psi\\
&=\frac{f(w;u,v)-f(w;0,v)}u-\frac{f(w;u,v)-f(w;u,0)}v
+\sum_{1\leq n}c_n(u^n-v^n)f(w;u,v)\\
&\qquad-\zeta_\calG^{\sh}\left(\frac 1{1-(X+Y)u}X\right)f(w;0,v)
+\zeta_\calG^{\sh}\left(Y\frac 1{1-(X+Y)v}\right)f(w;u,0)\\
&\qquad-\sum_{w_1Yw_2=w}f(w_1;u,0)f(w_2;0,v)
+\sum_{w_1Xw_2=w}f(w_1;u,0)f(w_2;0,v)\\
&=(\pi\cot\pi u-\pi\cot\pi v)f(w;u,v)
-\frac{\pi}{\sin\pi u}f(w;0,v)+\frac{\pi}{\sin\pi v}f(w;u,0)\\
&\qquad-\sum_{w_1Yw_2=w}f(w_1;u,0)f(w_2;0,v)
+\sum_{w_1Xw_2=w}f(w_1;u,0)f(w_2;0,v)\\
&=0,
\end{align*}
where the last equality uses the identity for $f(w;u,v)$ obtained above.

Next, note that Corollary~\ref{cor:reg} gives
\[
\zeta_\calG^{\sh}\left(\frac 1{1-(X+Y)u}\right)=1.
\]
A similar calculation using this identity and the preceding ones gives
\begin{align*}
&\left[\frac 1{1-(X+Y)u}Y\frac 1{1-(X+Y)v}\right]\Psi\\
&=(\pi\cot\pi u-\pi\cot\pi v)
\left(\frac{\pi}{\sin\pi(v-u)}-\frac 1{v-u}\right)\\
&\qquad-\frac 1u\left(\frac{\pi}{\sin\pi v}-\frac 1v\right)-\frac 1v\left(\frac{\pi}{\sin\pi u}-\frac 1u\right)
-\sum_{1\leq n}c_n\sum_{j=0}^{n-1}u^jv^{n-1-j}-\left(\frac{\pi}{\sin\pi u}-\frac 1u\right)
\left(\frac{\pi}{\sin\pi v}-\frac 1v\right)\\
&=(\pi\cot\pi u-\pi\cot\pi v)\frac{\pi}{\sin\pi(v-u)}
-\frac{\pi^2}{\sin\pi u\sin\pi v}\\
&=0.
\end{align*}
In the first equality, the term
\[
-\sum_{1\leq n}c_n\sum_{j=0}^{n-1}u^jv^{n-1-j}
\]
comes from the words with suffix $Y^n$ in the expansion of
$\frac 1{1-(X+Y)u}Y\frac 1{1-(X+Y)v}$
for which this suffix contains the central $Y$. In the second equality we used
\[
\sum_{1\leq n}c_n\sum_{j=0}^{n-1}u^jv^{n-1-j}
=\frac 1{u-v}\left(\pi\cot\pi u-\frac 1u-\pi\cot\pi v+\frac 1v\right).
\]
Similarly, we obtain
\[
\left[\frac 1{1-(X+Y)u}\right]\Psi=0.
\]
Finally, observe that the elements
\[
(X+Y)^m,\quad
(X+Y)^mY(X+Y)^n,\quad
(X+Y)^mYwX(X+Y)^n
\qquad(0\leq m,n,\ w\in\{X,Y\}^{\times})
\]
span $\frakH$. Treating $X+Y$ and $Y$ as letters, we argue by induction on the number of occurrences of the letter $Y$ in a word. If $Y$ occurs at least twice, replace the last $Y$ by $(X+Y)-X$. The term obtained by choosing $X+Y$ is covered by induction. In the term obtained by choosing $-X$, expand the letters between the first $Y$ and this $X$ to obtain a linear combination of elements of the third form. Comparing coefficients in $u,v$ in the preceding identities now gives $\Psi=0$.
\end{proof}

\begin{Lem}\label{lem:eisen_bouillot}
For every nonempty index $\bk$, we have
\[
[t^{-1}]((\pi\cot\pi t+\pi i)\widehat{\zeta}_\calG^\flat(\bk;t))=0.
\]
\end{Lem}

\begin{proof} Set
\[
\Phi:=\Phi_{\calG}^*(X,Y),\qquad
\Psi:=\frac{1-e^{-2\pi iY}}{2\pi iY}\Phi_{\calG}^*(X,Y)^{-1}.
\]
By the definition of shuffle regularization,
\[
\Phi_{\calG}^*(X,Y)=\Phi_{\calG}^{\sh}(X,Y)\sum_{0\leq m}\zeta_{\calG}^*(\{1\}^m)Y^m.
\]
Multiplying both sides of the identity in Lemma~\ref{lem:phi_relation} on the right by $\sum_{0\leq m}\zeta_{\calG}^*(\{1\}^m)Y^m$, we obtain
\[
\pi\cot(\pi X)\Phi-\Phi\pi\cot(\pi Y)=\Phi_X(X^{-1}-Y^{-1})\Phi_Y.
\]
Since
\[
\Psi\Phi=\frac{1-e^{-2\pi iY}}{2\pi iY}
\]
is a formal power series in $Y$ alone, we have
\[
\Psi\Phi_X=1+\sum_{w\in\{X,Y\}^{\times}}[wY]\Psi\cdot wY.
\]
Indeed, every word occurring in $\Psi(\Phi-\Phi_X)$ ends in $Y$, so $\Psi\Phi_X$ contains no word ending in $X$. Moreover, every word occurring in $\Psi(\Phi_X-1)$ ends in $X$. On the other hand,
\[
\frac{1-e^{-2\pi iY}}{2\pi iY}\left(\pi\cot(\pi Y)+\pi i\right)=Y^{-1}.
\]
Thus, multiplying the identity involving both cotangents on the left by $\Psi$ and using this formula, we obtain
\begin{align*}
\Psi(\pi\cot(\pi X)+\pi i)\Phi-\Psi\Phi_X X^{-1}\Phi_Y+\Psi\Phi_X Y^{-1}\Phi_Y=Y^{-1}.
\end{align*}

Recall that the derivation $\partial_X$ on noncommutative formal power series in $X,Y$ satisfies
\[
\partial_X(X)=1,\qquad \partial_X(Y)=0.
\]
By Corollary~\ref{cor:reg}, for every word $w$ we have
\[
[w]\partial_X\Phi_{\calG}^{\sh}(X,Y)=\zeta_{\calG}^{\sh}(w\sh X)=0.
\]
Hence
\[
\partial_X\Phi=\partial_X\Psi=0.
\]
For an index $\bk=(k_1,\dots,k_r)$ and a nonnegative integer $n$, expanding the left-hand side of
\[
[X^{k_1-1}Y\cdots X^{k_r-1}YX^n]\partial_X\Psi=0
\]
gives
\begin{align*}
(n+1)[X^{k_1-1}Y\cdots X^{k_r-1}YX^{n+1}]\Psi
&=-\sum_{j=1}^r k_j
[X^{k_1-1}Y\cdots X^{k_{j-1}-1}YX^{k_j}YX^{k_{j+1}-1}Y\cdots X^{k_r-1}YX^n]\Psi.
\end{align*}
Thus, by induction on $n$ and the definition of $\zeta_{\calG,n}^{\flat}$,
\begin{align*}
[X^{k_1-1}Y\cdots X^{k_r-1}YX^n]\Psi
&=(-1)^n\sum_{\substack{0\leq e_1,\dots,e_r\\e_1+\cdots+e_r=n}}
\left(\prod_{j=1}^r\binom{k_j+e_j-1}{e_j}\right)
[X^{k_1+e_1-1}Y\cdots X^{k_r+e_r-1}Y]\Psi\\
&=(-1)^{k_1+\cdots+k_r+n}\zeta_{\calG,n}^{\flat}(k_r,\dots,k_1).
\end{align*}
For a nonempty index $\bk=(k_1,\dots,k_r)$, put
\[
w:=X^{k_1-1}Y\cdots YX^{k_r-1}.
\]
Apart from the constant term, every word in $\Psi\Phi_X$ ends in $Y$ and every word in $\Phi_Y$ begins with $Y$. Hence
\[
[w]\Psi\Phi_X X^{-1}\Phi_Y=0.
\]
Moreover,
\begin{align*}
[w]\Psi\Phi_X Y^{-1}\Phi_Y
&=\sum_{i=0}^r
[X^{k_1-1}Y\cdots X^{k_i-1}Y]\Psi
\cdot[YX^{k_{i+1}-1}\cdots YX^{k_r-1}]\Phi\\
&=\sum_{i=0}^r(-1)^{k_1+\cdots+k_i}
\zeta_{\calG}^{\flat}(k_i,\dots,k_1)
\zeta_{\calG}^*(k_{i+1},\dots,k_r)\\
&=[t^{-1}]\left((\pi\cot\pi t+\pi i)
\sum_{i=0}^r(-1)^{k_1+\cdots+k_i}\zeta_{\calG}^{\flat}(k_i,\dots,k_1;-t)
\zeta_{\calG}^*(k_{i+1},\dots,k_r;t)\right).
\end{align*}
On the other hand, the identity for the coefficients of $\Psi$ proved above gives
\begin{align*}
&[w]\Psi(\pi\cot(\pi X)+\pi i)\Phi\\*
&=\sum_{i=1}^r\sum_{\substack{0\leq a,b\\a+b\leq k_i}}
(-1)^{k_1+\cdots+k_{i-1}+a}
\zeta_{\calG,a}^{\flat}(k_{i-1},\dots,k_1)
\zeta_{\calG,b}^*(k_{i+1},\dots,k_r)
[t^{k_i-1-a-b}](\pi\cot\pi t+\pi i)\\
&=[t^{-1}]\left((\pi\cot\pi t+\pi i)
\sum_{i=1}^r(-1)^{k_1+\cdots+k_{i-1}}
\zeta_{\calG}^{\flat}(k_{i-1},\dots,k_1;-t)
\frac 1{t^{k_i}}\zeta_{\calG}^*(k_{i+1},\dots,k_r;t)\right).
\end{align*}
Now recall the identity
\begin{align*}
\Psi(\pi\cot(\pi X)+\pi i)\Phi-\Psi\Phi_X X^{-1}\Phi_Y+\Psi\Phi_X Y^{-1}\Phi_Y=Y^{-1}.
\end{align*}
Comparing the coefficients of $w$ on both sides, we obtain
\[
[t^{-1}]\left((\pi\cot\pi t+\pi i)\widehat{\zeta}_{\calG}^{\flat}(\bk;t)\right)=0.\qedhere
\]
\end{proof}

The following theorem is an Eisenstein analogue of Lemma~\ref{lem:pm_bouillot}. The reduction formula for multiple $\wp$-functions given by Kanno--Kina~\cite{kk} is another Eisenstein analogue of Bouillot's theorem.
\begin{Thm}\label{thm:eisen_bouillot}
For a nonempty index $\bk=(k_1,\dots,k_r)$, we have, as an identity of formal Laurent series in $t$,
\begin{align*}
\widehat{\zeta}^{\flat}_\calG(\bk;t)=\sum_{i=1}^r\sum_{l=1}^{k_i}\widehat{\zeta}^\flat_{\calG}(l;t)\sum_{\substack{0\leq a,b\\a+b=k_i-l}}(-1)^{k_1+\cdots+k_{i-1}+a}\zeta_{\calG,a}^\flat(k_{i-1},\dots,k_1)\zeta_{\calG,b}^*(k_{i+1},\dots,k_r).
\end{align*}
\end{Thm}

\begin{proof}
First, by the definition of $\zeta_{\calG,n}^{\flat}$, for an index $\bk=(k_1,\dots,k_r)$ we have
\[
\frac{d}{dt}\zeta_{\calG}^{\flat}(\bk;t)
=-\sum_{i=1}^r k_i\zeta_{\calG}^{\flat}(k_1,\dots,k_{i-1},k_i+1,k_{i+1},\dots,k_r;t).
\]
Recall from the proof of Lemma~\ref{lem:eisen_bouillot} that
\[
\partial_X\Phi_{\calG}^*(X,Y)=0.
\]
It follows that the analogous differentiation formula holds for $\zeta_{\calG}^*$. Hence the definition of $\widehat{\zeta}_{\calG}^{\flat}$ gives
\[
\frac{d}{dt}\widehat{\zeta}_{\calG}^{\flat}(\bk;t)
=-\sum_{i=1}^r k_i\widehat{\zeta}_{\calG}^{\flat}(k_1,\dots,k_{i-1},k_i+1,k_{i+1},\dots,k_r;t).
\]
Applying this identity repeatedly and using Lemma~\ref{lem:eisen_bouillot}, we obtain, for any nonempty index $\bk$ and any nonnegative integer $n$,
\[
[t^{-1}]\left((\pi\cot\pi t+\pi i)\left(\frac{d}{dt}\right)^n\widehat{\zeta}_{\calG}^{\flat}(\bk;t)\right)=0.
\]

Set
\[
f(\bk;t):=\widehat{\zeta}_{\calG}^{\flat}(\bk;t)
-\sum_{1\leq l}\left([t^{-l}]\widehat{\zeta}_{\calG}^{\flat}(\bk;t)\right)\widehat{\zeta}_{\calG}^{\flat}(l;t).
\]
The sum on the right is finite, since $[t^{-l}]\widehat{\zeta}_{\calG}^{\flat}(\bk;t)=0$ for $l>\max\{k_1,\dots,k_r\}$. By definition, for every positive integer $l$ we have
\[
\widehat{\zeta}_{\calG}^{\flat}(l;t)-\frac 1{t^l}\in\calZ_{\calGRS}[[t]].
\]
Thus $f(\bk;t)\in\calZ_{\calGRS}[[t]]$. Since
\[
\pi\cot\pi t+\pi i-\frac 1t\in\calZ_{\calGRS}[[t]],
\]
applying the vanishing identity above to each term in the definition of the difference gives, for every nonnegative integer $n$,
\begin{align*}
n![t^n]f(\bk;t)
&=[t^0]\left(\frac{d}{dt}\right)^nf(\bk;t)\\
&=[t^{-1}]\left((\pi\cot\pi t+\pi i)\left(\frac{d}{dt}\right)^nf(\bk;t)\right)\\
&=0.
\end{align*}
Hence $f(\bk;t)=0$ and so
\[
\widehat{\zeta}_{\calG}^{\flat}(\bk;t)
=\sum_{1\leq l}\left([t^{-l}]\widehat{\zeta}_{\calG}^{\flat}(\bk;t)\right)\widehat{\zeta}_{\calG}^{\flat}(l;t).
\]
On the other hand, by the definition of $\widehat{\zeta}_{\calG}^{\flat}$, for each positive integer $l$ we have
\begin{align*}
[t^{-l}]\widehat{\zeta}_{\calG}^{\flat}(\bk;t)
&=\sum_{i=1}^r(-1)^{k_1+\cdots+k_{i-1}}
[t^{k_i-l}]\left(\zeta_{\calG}^{\flat}(k_{i-1},\dots,k_1;-t)
\zeta_{\calG}^*(k_{i+1},\dots,k_r;t)\right)\\
&=\sum_{i=1}^r\sum_{\substack{0\leq a,b\\a+b=k_i-l}}
(-1)^{k_1+\cdots+k_{i-1}+a}
\zeta_{\calG,a}^{\flat}(k_{i-1},\dots,k_1)
\zeta_{\calG,b}^*(k_{i+1},\dots,k_r).
\end{align*}
Substituting this into the preceding identity proves the assertion.
\end{proof}

\begin{Prop}[Harmonic relation]\label{prop:sym_harmonic}
For all indices $\bk,\bl$, we have
\begin{align*}
\zeta_{\calG}^{\flat}(\bk;t)\zeta_{\calG}^{\flat}(\bl;t)&=\zeta_{\calG}^{\flat}(\bk*\bl;t)\\
\widehat{\zeta}_{\calG}^{\flat}(\bk;t)\widehat{\zeta}_{\calG}^{\flat}(\bl;t)&=\widehat{\zeta}_{\calG}^{\flat}(\bk*\bl;t)\\
\zeta_{\calGRS}(\bk)\zeta_{\calGRS}(\bl)&=\zeta_{\calGRS}(\bk*\bl)\\
\zeta_{\calGS}(\bk)\zeta_{\calGS}(\bl)&=\zeta_{\calGS}(\bk*\bl).
\end{align*}
\end{Prop}

\begin{proof}
First, by definition, $\zeta_{\calG}^{\flat}(1)=\pi i$, and for every integer $k$ at least $2$ we have
\begin{align*}
\zeta_{\calG}^{\flat}(k)
&=[X^{k-1}Y]\Phi_{\calG}^*(-X,-Y)^{-1}=(-1)^{k-1}\zeta_{\calG,k-1}^*(1)=\zeta_{\calG}(k).
\end{align*}
Hence
\begin{align*}
\widehat{\zeta}_{\calG}^{\flat}(1;t)
&=-\zeta_{\calG}^{\flat}(1;-t)+\frac 1t+\zeta_{\calG}^*(1;t)=\frac 1t-\pi i-2\sum_{1\leq k}\zeta_{\calG}(2k)t^{2k-1}=\pi\cot\pi t-\pi i.
\end{align*}
Now
\[
\frac{d}{dt}(\pi\cot\pi t-\pi i)
=-(\pi\cot\pi t-\pi i)^2-2\pi i(\pi\cot\pi t-\pi i),
\]
and by the differentiation formula in the proof of Theorem~\ref{thm:eisen_bouillot}, for every positive integer $k$ we have
\[
\widehat{\zeta}_{\calG}^{\flat}(k;t)
=\frac{(-1)^{k-1}}{(k-1)!}\left(\frac{d}{dt}\right)^{k-1}(\pi\cot\pi t-\pi i).
\]
It follows that
\[
\widehat{\zeta}_{\calG}^{\flat}(k;t)
\in(\pi\cot\pi t-\pi i)\calZ_{\calGRS}[\pi\cot\pi t-\pi i].
\]
Thus Theorem~\ref{thm:eisen_bouillot} implies that, for every nonempty index $\bk$,
\[
\widehat{\zeta}_{\calG}^{\flat}(\bk;t)
\in(\pi\cot\pi t-\pi i)\calZ_{\calGRS}[\pi\cot\pi t-\pi i].
\]

We prove the first two identities by induction on $\dep(\bk)+\dep(\bl)$. They are immediate if at least one of $\bk$ and $\bl$ is empty. Suppose henceforth that $\bk$ and $\bl$ are both nonempty. For a nonempty index $\bh=(h_1,\dots,h_s)$, set
\[
f(\bh;t):=\zeta_{\calG}^*(\bh;t)+\frac 1{t^{h_1}}\zeta_{\calG}^*(h_2,\dots,h_s;t)
\]
and put $f(\varnothing;t):=1$. Since $\zeta_{\calG}^*$ satisfies the harmonic relation, the definition of the harmonic product gives
\[
f(\bk;t)f(\bl;t)=f(\bk*\bl;t).
\]
Moreover, by definition,
\[
\widehat{\zeta}_{\calG}^{\flat}(\bk;t)
=\sum_{(\bk_1,\bk_2)=\bk}(-1)^{\wt(\bk_1)}
\zeta_{\calG}^{\flat}(\overleftarrow{\bk_1};-t)f(\bk_2;t).
\]
From the bialgebra structure of the harmonic algebra and the identity
$\overleftarrow{\bk*\bl}=\overleftarrow{\bk}*\overleftarrow{\bl}$
we obtain
\begin{align*}
&\widehat{\zeta}_{\calG}^{\flat}(\bk;t)\widehat{\zeta}_{\calG}^{\flat}(\bl;t)-\widehat{\zeta}_{\calG}^{\flat}(\bk*\bl;t)\\*
&=\sum_{\substack{(\bk_1,\bk_2)=\bk\\(\bl_1,\bl_2)=\bl}}
(-1)^{\wt(\bk_1)+\wt(\bl_1)}f(\bk_2*\bl_2;t)\left(
\zeta_{\calG}^{\flat}(\overleftarrow{\bk_1};-t)
\zeta_{\calG}^{\flat}(\overleftarrow{\bl_1};-t)
-\zeta_{\calG}^{\flat}(\overleftarrow{\bk_1}*\overleftarrow{\bl_1};-t)
\right)\\
&=(-1)^{\wt(\bk)+\wt(\bl)}
\left(
\zeta_{\calG}^{\flat}(\overleftarrow{\bk};-t)
\zeta_{\calG}^{\flat}(\overleftarrow{\bl};-t)
-\zeta_{\calG}^{\flat}(\overleftarrow{\bk}*\overleftarrow{\bl};-t)
\right),
\end{align*}
where we used the induction hypothesis in the last equality.

As shown above, the left-hand side belongs to
$(\pi\cot\pi t-\pi i)\calZ_{\calGRS}[\pi\cot\pi t-\pi i]$
and the right-hand side belongs to $\calZ_{\calGRS}[[t]]$. Since
\[
\pi\cot\pi t-\pi i-\frac 1t\in\calZ_{\calGRS}[[t]],
\]
we have
\[
(\pi\cot\pi t-\pi i)\calZ_{\calGRS}[\pi\cot\pi t-\pi i]
\cap\calZ_{\calGRS}[[t]]=\{0\}.
\]
Thus both sides are $0$, proving the first two identities.

Finally, setting $t=0$ in the first identity gives
\[
\zeta_{\calG}^{\flat}(\bk)\zeta_{\calG}^{\flat}(\bl)
=\zeta_{\calG}^{\flat}(\bk*\bl).
\]
Since $\zeta_{\calG}^*,\zeta_{\calG}^{\flat}$ both satisfy the harmonic relation, the bialgebra structure of the harmonic algebra gives
\begin{align*}
\zeta_{\calGRS}(\bk)\zeta_{\calGRS}(\bl)
&=\sum_{\substack{(\bk_1,\bk_2)=\bk\\(\bl_1,\bl_2)=\bl}}
(-1)^{\wt(\bk_2)+\wt(\bl_2)}
\zeta_{\calG}^*(\bk_1*\bl_1)
\zeta_{\calG}^{\flat}(\overleftarrow{\bk_2}*\overleftarrow{\bl_2})=\zeta_{\calGRS}(\bk*\bl),
\end{align*}
proving the third identity. The fourth follows immediately from the third.
\end{proof}

Write $\calZ_{\calGRS,k},\calZ_{\calGS,k}$ for the degree-$k$ components of $\calZ_{\calGRS},\calZ_{\calGS}$, respectively. The next theorem is an analogue of Yasuda's result~\cite[Theorem~6.1]{yas} that
\[
\calZ_k=\mathrm{span}_{\QQ}\{\zeta^*_\calS(\bk);\bk\in I(k)\}.
\]
Kina~\cite{ki1} gave another proof of this result using multitangent functions.

\begin{Thm}\label{thm:sym_generate}
For every nonnegative integer $k$, we have
\[
\calZ_{\calGRS,k}=\mathrm{span}_\QQ\{\zeta_{\calGRS}(\bk);\bk\in I(k)\}.
\]
In particular,
\[
\calZ_{\calGS,k}=\mathrm{span}_\QQ\{\zeta_{\calGS}(\bk);\bk\in I(k)\}.
\]
\end{Thm}

\begin{proof}
Throughout the proof we work in $\calZ_{\calGRS}$. For a nonnegative integer $k$, put
\[
V_k:=\mathrm{span}_\QQ\{\zeta_{\calGRS}(\bk)|\bk\in I(k)\}.
\]
By Proposition~\ref{prop:sym_harmonic}, for nonnegative integers $k,l$ we have
\begin{align*}
V_kV_l\subset V_{k+l}.
\end{align*}
We argue by induction on the weight $k$. The cases $k=0,1$ are clear from
\[
\zeta_{\calGRS}(\varnothing)=1,\quad\zeta_{\calGRS}(1)=-\pi i.
\]
Suppose that $k\geq 2$ and that the assertion holds for all weights less than $k$. The induction hypothesis gives
\begin{align*}
\calZ_{\calGRS,j}\calZ_{\calGRS,k-j}\subset V_k,\qquad 1\leq j\leq k-1.
\end{align*}
In particular,
\[
\pi i\calZ_{\calGRS,k-1}\subset V_k.
\]
Next, for a word $w$ of weight $k-1$, Corollary~\ref{cor:sym_phi}, proved below, gives
\begin{align*}
\zeta_{\calGRS}(Yw)&=[YwY]\Phi_\calG^{\sh}(X,Y)\frac{1-e^{-2\pi iY}}{2\pi i}\Phi_\calG^{\sh}(X,Y)^{-1}\\
&\equiv [YwY]\Phi_{\calG}^{\sh}(X,Y)Y\Phi_{\calG}^{\sh}(X,Y)^{-1}\\
&\equiv \zeta^{\sh}_\calG(Yw)-\zeta_\calG^{\sh}(wY)\pmod{V_k}.
\end{align*}
In the last congruence we used the fact that every product of two or more elements of positive weight with total weight $k$ belongs to $V_k$. Since the left-hand side belongs to $V_k$, we obtain
\[
\zeta_{\calG}^{\sh}(Yw)\equiv \zeta_{\calG}^{\sh}(wY)\pmod{V_k}.
\]
Combining this with Theorem~\ref{thm:zeta_reg_duality}, we also obtain
\[
\zeta_\calG^{\sh}(Xw)=\zeta_\calG^{\sh}(\iota(w)Y)\equiv \zeta_{\calG}^{\sh}(Y\iota(w))=\zeta_{\calG}^{\sh}(wX)\pmod{V_k}.
\]
Thus, for all $w_1,w_2\in\mathfrak{H}$ satisfying $\wt(w_1)+\wt(w_2)=k$, we have
\[
\zeta_\calG^{\sh}(w_1w_2)\equiv \zeta_\calG^{\sh}(w_2w_1)\pmod{V_k}.
\]
It follows that for every index $(k_1,\dots,k_r)$ of weight $k$ we have
\[
\zeta^{\sh}_\calG(k_1,\dots,k_r)\equiv \zeta_{\calG}^{\sh}(k_r,k_1,\dots,k_{r-1})\pmod{V_k}.
\]
By the definition of shuffle regularization and the induction hypothesis, for such an index $\bk=(k_1,\dots,k_r)$ with a component greater than or equal to $2$ we have
\[
\zeta_\calG^*(\bk)\equiv \zeta_\calG^{\sh}(\bk)\pmod {V_k}.
\]
Hence
\[
\zeta^*_\calG(k_1,\dots,k_r)\equiv \zeta_{\calG}^*(k_r,k_1,\dots,k_{r-1})\pmod{V_k}.
\]
Iterating this congruence and averaging over the cyclic shifts, we obtain, for every such index,
\[
\zeta^*_\calG(k_1,\dots,k_r)\equiv \frac 1r\sum_{i=1}^r\zeta_\calG^*(k_{i+1},\dots,k_r,k_1,\dots,k_i)\pmod{V_k}.
\]
Combining the result of Tanaka--Wakabayashi~\cite[Key Proposition~2.6 (7)]{tw} with the harmonic relation for $\zeta_\calG^*$ and the induction hypothesis gives
\[
\sum_{i=1}^r\zeta_\calG^*(k_{i+1},\dots,k_r,k_1,\dots,k_i)\equiv (-1)^{r-1}\zeta_\calG^*(k)\pmod{V_k}.
\]
Combining the last two congruences, we obtain
\[
\zeta^*_\calG(k_1,\dots,k_r)\equiv \frac{(-1)^{r-1}}{r}\zeta_\calG^*(k)\pmod{V_k}.
\]
For $k\geq 3$, this congruence and duality give
\[
\zeta_\calG(k)=\zeta_\calG(\{1\}^{k-2},2)\equiv \frac{(-1)^k}{k-1}\zeta_{\calG}(k)\pmod{V_k},
\]
whence $\zeta_\calG(k)\in V_k$. For $k=2$, we have
\[
\zeta_{\calG}(2)=\zeta(2)=-\frac{(\pi i)^2}{6}\in V_2.
\]
Thus $\zeta_{\calG}(\bk)\in V_k$ for every admissible index $\bk$ of weight $k$. Combining this with $\pi i\calZ_{\calGRS,k-1}\subset V_k$ gives
\[
\calZ_{\calGRS,k}=\calZ_{\calG,k}+\pi i\calZ_{\calGRS,k-1}\subset V_k.
\]
Consequently, $\calZ_{\calGRS,k}=V_k$.
\end{proof}

\begin{Thm}[Kaneko--Zagier-type theorem]\label{thm:kz}
The following assertions hold.
\begin{enumerate}[(i)]
\item The assignment given for each index $\bk$ by
\[
\zeta_{\calGRS}(\bk)\mapsto \zeta_{\calGC}(\bk)
\]
induces a well-defined isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calGRS}\simeq \calZ_{\calGC}.
\]
In particular, the assignment given for each index $\bk$ by
\[
\zeta_{\calGS}(\bk)\mapsto \zeta_{\calGA}(\bk)
\]
induces a well-defined isomorphism of graded $\QQ$-algebras
\[
\calZ_{\calGS}\simeq \calZ_{\calGA}.
\]
\item The assignment given for each index $\bk$ by
\[
\zeta_{\calGRS}(\bk)\mapsto (-1)^{\wt(\bk)}\zeta_{\calGRS}(\overleftarrow{\bk})
\]
induces a well-defined graded $\QQ$-algebra automorphism
\[
\calZ_{\calGRS}\simeq \calZ_{\calGRS}.
\]
\end{enumerate}
\end{Thm}

Part (i) is an Eisenstein analogue of the conjecture of Kaneko--Zagier~\cite{kz}, and part (ii) corresponds to Proposition~\ref{prop:gc_reverse}. We defer the proof of this theorem to Section~\ref{subsec:kz}. We write the two isomorphisms in (i) as
\begin{align*}
\kappa:\calZ_{\calGRS}&\simeq \calZ_{\calGC},\quad\overline{\kappa}:\calZ_{\calGS}\simeq \calZ_{\calGA}.
\end{align*}

\subsection{Duality and the \texorpdfstring{$3$}{3}-cycle relation}\label{subsec:gc_duality}

For an index $\bk$, put
\[
\zeta_\calGC^\star(\bk):=\zeta_{\calGC}(\bk^\star),\quad \zeta_\calGA^\star(\bk):=\zeta_{\calGA}(\bk^\star).
\]
Taking limits in Theorem~\ref{thm:1var_cycl_duality} gives the following result.
\begin{Thm}[Duality]\label{thm:gc_duality}
For every nonempty index $\bk$, we have
\begin{align*}
\zeta_\calGC^\star(\bk)&=-\overline{\zeta_\calGC^\star(\bk^\vee)}\\
\zeta_\calGA^\star(\bk)&=-\overline{\zeta_\calGA^\star(\bk^\vee)}.
\end{align*}
\end{Thm}

Combining this with the reversal formula above, we may write
\[
\zeta_{\calGC}^{\star}(\bk)=(-1)^{\wt(\bk)+1}\zeta_{\calGC}^{\star}(\overleftarrow{\bk}^\vee).
\]
This is an Eisenstein analogue of the duality for finite multiple harmonic $q$-series at roots of unity proved by Bachmann--Takeyama--Tasaka~\cite[Theorem~1.3]{btt}. We next give a symmetric analogue of this duality. We follow the arguments of Ren~\cite[Theorem~1.2]{re} and Kawamura--Maesaka~\cite[Section~7.1]{km}, both of which use the harmonic antipode relation. We first prove a lemma.
We use the definition of $\Phi_f$ in Section~\ref{subsec:zeta_g_fourier} also for maps $f$ with values in an arbitrary commutative $\QQ$-algebra.
\begin{Lem}\label{lem:antipode}
Let $A$ be a commutative $\QQ$-algebra, and let $f:\mathfrak{H}^1\to A$ be a $\QQ$-linear map satisfying the harmonic relation and $f(\varnothing)=1$. Then
\[
\Phi_f(X,Y)^{-1}Y=Y\rev(\Phi_f(X-Y,-Y)).
\]
\end{Lem}

\begin{proof}We identify indices with words in $\mathfrak{H}^1$ and extend $f$ linearly to sums of indices, in particular to $\bk^\star$. By Hoffman's antipode relation~\cite[Theorem~3.2]{ho2}, for an index $\bk=(k_1,\dots,k_r)$ we have
\begin{align*}
[YX^{k_1-1}\cdots YX^{k_r-1}]\Phi_f(X,Y)^{-1}
&=(-1)^rf((\overleftarrow{\bk})^\star)\\
&=[YX^{k_r-1}\cdots YX^{k_1-1}]\Phi_f(X-Y,-Y),
\end{align*}
which proves the assertion.
\end{proof}

Set
\[
\widehat{\Phi}_{\calG}^{\flat}(X,Y;t):=\Phi_{\widehat{\zeta}^\flat_{\calG}(\cdot;t)}(X,Y)
\]
and define $\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)$ by
\[
\widehat{\Phi}_{\calG}^{\flat}(X,Y;t)=1+Y\widehat{\Psi}_{\calG}^{\flat}(X,Y;t).
\]
\Needspace{6\baselineskip}
\begin{Lem}\label{lem:sym_duality}
We work over $\calZ_{\calGRS}$.
\begin{enumerate}[(i)]
\item In the ring of noncommutative formal power series in $X,Y$ with coefficients in the ring of formal Laurent series in $t$, we have
\begin{align*}
\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)&=\frac{1-e^{-2\pi iY}}{2\pi iY}\Phi_{\calG}^*(X,Y)^{-1}\frac{2\pi i}{e^{2\pi i(t-X)}-1}\Phi_{\calG}^*(X,Y).
\end{align*}
\item For every word $w$, we have
\begin{align*}
\zeta_{\calGRS}(Yw)&=-[X\iota(w)X][t^0]\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)^{-1}.
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
As in the proof of Lemma~\ref{lem:eisen_bouillot}, put
\[
\Phi:=\Phi_{\calG}^*(X,Y),\quad\Psi:=\frac{1-e^{-2\pi iY}}{2\pi iY}\Phi_{\calG}^*(X,Y)^{-1}.
\]

We first prove (i). By the proof of Lemma~\ref{lem:eisen_bouillot}, for an index $\bk=(k_1,\dots,k_r)$ and a nonnegative integer $n$ we have
\[
[X^{k_1-1}Y\cdots X^{k_r-1}YX^n]\Psi
=(-1)^{k_1+\cdots+k_r+n}\zeta_{\calG,n}^{\flat}(k_r,\dots,k_1).
\]
Moreover, by definition,
\[
[X^nYX^{k_1-1}\cdots YX^{k_r-1}]\Phi
=\zeta_{\calG,n}^*(k_1,\dots,k_r).
\]
Thus, as in the proof of Lemma~\ref{lem:phi_bouillot}, we express Theorem~\ref{thm:eisen_bouillot} in terms of noncommutative formal power series and obtain
\[
\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)
=\Psi\left(\sum_{1\leq l}\widehat{\zeta}_{\calG}^{\flat}(l;t)X^{l-1}\right)\Phi.
\]
By the proof of Proposition~\ref{prop:sym_harmonic}, we have
\begin{align*}
\sum_{1\leq l}\widehat{\zeta}_{\calG}^{\flat}(l;t)X^{l-1}
&=\sum_{1\leq l}\frac{(-X)^{l-1}}{(l-1)!}
\left(\frac{d}{dt}\right)^{l-1}(\pi\cot\pi t-\pi i)\\
&=\pi\cot(\pi(t-X))-\pi i\\
&=\frac{2\pi i}{e^{2\pi i(t-X)}-1},
\end{align*}
which proves (i).

We next prove (ii). By (i),
\[
\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)^{-1}
=\Phi^{-1}\frac{e^{2\pi i(t-X)}-1}{2\pi i}\Psi^{-1}.
\]
Hence
\[
-[t^0]\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)^{-1}
=\Phi^{-1}\frac{1-e^{-2\pi iX}}{2\pi i}\Psi^{-1}.
\]
By the definition of shuffle regularization,
\[
\Phi=\Phi_{\calG}^{\sh}(X,Y)\sum_{0\leq m}\zeta_{\calG}^*(\{1\}^m)Y^m.
\]
We also have
\[
\Psi^{-1}=\Phi\frac{2\pi iY}{1-e^{-2\pi iY}}.
\]
Extracting the coefficients of words beginning and ending with $X$, we obtain
\begin{align*}
-[X\iota(w)X][t^0]\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)^{-1}
&=[X\iota(w)X]\Phi_{\calG}^{\sh}(X,Y)^{-1}
\frac{1-e^{-2\pi iX}}{2\pi i}\Phi_{\calG}^{\sh}(X,Y).
\end{align*}
On the other hand, duality gives
\[
\iota(\Phi_{\calG}^{\sh}(X,Y))=\Phi_{\calG}^{\sh}(X,Y).
\]
Since $\iota$ is an anti-automorphism, we obtain
\begin{align*}
-[X\iota(w)X][t^0]\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)^{-1}
&=[YwY]\Phi_{\calG}^{\sh}(X,Y)
\frac{1-e^{-2\pi iY}}{2\pi i}\Phi_{\calG}^{\sh}(X,Y)^{-1}\\
&=[YwY]\Phi\frac{1-e^{-2\pi iY}}{2\pi i}\Phi^{-1}\\
&=[YwY]\Phi Y\Psi\\
&=\zeta_{\calGRS}(Yw).
\end{align*}
The second equality follows from the commutativity of formal power series in $Y$ alone, and the last from the definition of $\zeta_{\calGRS}$.
\end{proof}
The following theorem gives Eisenstein analogues of Jarossay's duality for symmetric multiple zeta values~\cite[Corollaire 1.12]{j1} and Hirose's duality for refined symmetric multiple zeta values~\cite{hi1}.
\begin{Thm}[Duality]\label{thm:sym_duality}
For every nonempty index $\bk$, we have
\begin{align*}
\zeta_{\calGRS}^\star(\bk)&=(-1)^{\wt(\bk)+1}\zeta_{\calGRS}^{\star}(\overleftarrow{\bk}^{\vee})\\
\zeta_{\calGS}^\star(\bk)&=(-1)^{\wt(\bk)+1}\zeta_{\calGS}^{\star}(\overleftarrow{\bk}^{\vee}).
\end{align*}
\end{Thm}

\begin{proof}
By Proposition~\ref{prop:sym_harmonic} and Lemma~\ref{lem:antipode}, we have
\begin{align*}
(1+Y\widehat{\Psi}_{\calG}^{\flat}(X,Y;t))^{-1}Y
&=Y\rev(1-Y\widehat{\Psi}_{\calG}^{\flat}(X-Y,-Y;t))=Y-Y\rev(\widehat{\Psi}_{\calG}^{\flat}(X-Y,-Y;t))Y.
\end{align*}
Hence
\[
(1+Y\widehat{\Psi}_{\calG}^{\flat}(X,Y;t))^{-1}
=1-Y\rev(\widehat{\Psi}_{\calG}^{\flat}(X-Y,-Y;t)).
\]
Multiplying both sides on the left by $1+Y\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)$ and simplifying, we obtain
\[
\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)
=(1+\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)Y)
\rev(\widehat{\Psi}_{\calG}^{\flat}(X-Y,-Y;t)).
\]
The constant term of $\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)$ in $X,Y$ is
\[
\widehat{\zeta}_{\calG}^{\flat}(1;t)=\pi\cot\pi t-\pi i,
\]
which is invertible in $\calZ_{\calGRS}((t))$. Consequently,
\[
\rev(\widehat{\Psi}_{\calG}^{\flat}(X-Y,-Y;t)^{-1})
=\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)^{-1}+Y.
\]
Set
\[
\Phi(X,Y):=-\iota\left([t^0]\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)^{-1}\right).
\]
Applying $-\iota\circ[t^0]$ to both sides of the preceding identity for the inverse series gives
\[
\Phi(X,Y)=X+\rev(\Phi(-X,Y-X)).
\]
On the other hand, by Lemma~\ref{lem:sym_duality}~(ii), for every word $w$ we have
\begin{align*}
[YwY]\Phi(X,Y)
&=-[X\iota(w)X][t^0]\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)^{-1}=\zeta_{\calGRS}(Yw).
\end{align*}
Set
\[
\Phi_{\calGRS}(X,Y):=\sum_{w\in\{X,Y\}^{\times}}\zeta_{\calGRS}(Yw)w.
\]
In the functional equation obtained above, we retain only words of length at least $2$ that begin and end with $Y$. This gives
\[
Y\Phi_{\calGRS}(X,Y)Y=Y\rev(\Phi_{\calGRS}(-X,Y-X))Y.
\]
Hence
\[
\Phi_{\calGRS}(X,Y)=\rev(\Phi_{\calGRS}(-X,Y-X)).
\]
Making the substitution $X\mapsto X+Y$ gives
\[
\Phi_{\calGRS}(X+Y,Y)=\rev(\Phi_{\calGRS}(-X-Y,-X)).
\]
By definition,
\[
\Phi_{\calGRS}(X+Y,Y)=\sum_{w\in\{X,Y\}^{\times}}\zeta_{\calGRS}^\star(Yw)w.
\]
It follows that
\[
\sum_{w\in\{X,Y\}^{\times}}\zeta_{\calGRS}^\star(Yw)w=\sum_{w\in\{X,Y\}^{\times}}(-1)^{\wt(w)}\zeta_{\calGRS}^\star(Yw)\iota(w).
\]
Comparing the coefficients of $w$ on both sides, we obtain
\[
\zeta_{\calGRS}^\star(Yw)=(-1)^{\wt(w)}\zeta_{\calGRS}^\star(Y\iota(w)).
\]
When $\bk=Yw$, we have
\[
Y\iota(w)=\overleftarrow{\bk}^{\vee},\qquad\wt(w)=\wt(\bk)-1,
\]
which gives the first identity. Reducing both sides modulo $\pi i\calZ_{\calGRS}$ gives the second.
\end{proof}

Lemma~\ref{lem:sym_duality}~(ii) can be reformulated as follows. The first identity below is an Eisenstein analogue of the representation of refined symmetric multiple zeta values due to Jarossay~\cite[Definitions~2.3.2 and 2.3.3]{j2} and Hirose~\cite[Proof of Lemma~21]{hi1}. The second is an Eisenstein analogue of Jarossay's representation of symmetric multiple zeta values~\cite[Remarque~1.3]{j1},~\cite[Definition~2.3.1]{j2}, and~\cite[Section~5.2.2, Eq.~(5.4)]{j3}.
\begin{Cor}\label{cor:sym_phi}
For every $w\in\mathfrak{H}^1$, we have
\[
\zeta_{\calGRS}(w)=[wY]\Phi_{\calG}^{\sh}(X,Y)\frac{1-e^{-2\pi iY}}{2\pi i}\Phi_{\calG}^{\sh}(X,Y)^{-1}.
\]
In particular,
\[
\zeta_{\calGS}(w)=[wY]\Phi_{\calG}^{\sh}(X,Y)Y\Phi_{\calG}^{\sh}(X,Y)^{-1}.
\]
\end{Cor}

\begin{proof}
The first identity follows from the proof of Lemma~\ref{lem:sym_duality}~(ii). Since
\[
\frac{1-e^{-2\pi iY}}{2\pi i}
=\sum_{1\leq n}\frac{(-2\pi i)^{n-1}}{n!}Y^n
\equiv Y\pmod{\pi i\calZ_{\calGRS}[[Y]]},
\]
reducing both sides of the first identity modulo $\pi i\calZ_{\calGRS}$ gives the second.
\end{proof}

We next give an Eisenstein analogue of Drinfeld's $3$-cycle relation for the KZ associator~\cite[Eq.~(5.3)]{dr2} (see also Furusho~\cite[Section~3.3, Property~II (II)]{fu1}).

\begin{Thm}[3-cycle relation]\label{thm:3-cycle}
Suppose that $X+Y+Z=0$. Then in the ring of noncommutative formal power series over $\calZ_\calGRS$ we have
\[
e^{\pm\pi iX}\Phi_\calG^{\sh}(X,-Y)
e^{\pm\pi iY}\Phi_\calG^{\sh}(Y,-Z)
e^{\pm\pi iZ}\Phi_\calG^{\sh}(Z,-X)=1.
\]
In particular, in the ring of noncommutative formal power series over $\calZ_\calGS$ we have
\[
\Phi_\calG^{\sh}(X,-Y)
\Phi_\calG^{\sh}(Y,-Z)
\Phi_\calG^{\sh}(Z,-X)=1.
\]
\end{Thm}

\begin{proof}
As in the proof of Theorem~\ref{thm:sym_duality}, set
\[
\Phi(X,Y):=-\iota\left([t^0]\widehat{\Psi}_{\calG}^{\flat}(X,Y;t)^{-1}\right).
\]
Then
\[
\Phi(X,Y)=X+\rev(\Phi(-X,Y-X)).
\]
Put
\[
\Phi_{\corr,\calG}(X):=\sum_{0\leq m}\zeta_\calG^*(\{1\}^m)X^m.
\]
The harmonic relation gives
\begin{align*}
\Phi_{\corr,\calG}(X)\Phi_{\corr,\calG}(-X)
&=\exp\left(-\sum_{1\leq k}\frac{\zeta_\calG(2k)}kX^{2k}\right)=\frac{\sin\pi X}{\pi X}.
\end{align*}
Moreover, by the proof of Lemma~\ref{lem:sym_duality}~(ii), we have
\begin{align*}
\Phi(X,Y)
&=\frac{2\pi iX}{1-e^{-2\pi iX}}\Phi_{\corr,\calG}(X)\Phi_\calG^{\sh}(X,Y)\frac{1-e^{-2\pi iY}}{2\pi i}\Phi_\calG^{\sh}(X,Y)^{-1}\Phi_{\corr,\calG}(X)^{-1}\\
&=e^{\pi iX}\Phi_{\corr,\calG}(-X)^{-1}\Phi_\calG^{\sh}(X,Y)\frac{1-e^{-2\pi iY}}{2\pi i}\Phi_\calG^{\sh}(X,Y)^{-1}\Phi_{\corr,\calG}(X)^{-1}.
\end{align*}
Hence
\begin{align*}
e^{\pi iX}\Phi_\calG^{\sh}(X,Y)e^{-2\pi iY}\Phi_\calG^{\sh}(X,Y)^{-1}
&=e^{\pi iX}-2\pi i\Phi_{\corr,\calG}(-X)\Phi(X,Y)\Phi_{\corr,\calG}(X)\\
&=e^{-\pi iX}-2\pi i\Phi_{\corr,\calG}(-X)\rev(\Phi(-X,Y-X))\Phi_{\corr,\calG}(X)\\
&=\rev\left(e^{-\pi iX}\Phi_\calG^{\sh}(-X,Y-X)e^{-2\pi i(Y-X)}\Phi_\calG^{\sh}(-X,Y-X)^{-1}\right).
\end{align*}
In the second equality we used
\[
2\pi iX\Phi_{\corr,\calG}(X)\Phi_{\corr,\calG}(-X)=e^{\pi iX}-e^{-\pi iX}.
\]

Now make the substitution $(X,Y)\mapsto(Y,-Z)$ in the chain of equalities above. Combining $X+Y+Z=0$ with the duality relation from Theorem~\ref{thm:zeta_reg_duality}
\[
\rev(\Phi_\calG^{\sh}(-Y,X))=\Phi_\calG^{\sh}(X,-Y),
\]
we obtain
\begin{align*}
e^{\pi iY}\Phi_\calG^{\sh}(Y,-Z)e^{2\pi iZ}
\Phi_\calG^{\sh}(Y,-Z)^{-1}e^{\pi iY}
&=\Phi_\calG^{\sh}(X,-Y)^{-1}e^{-2\pi iX}\Phi_\calG^{\sh}(X,-Y).
\end{align*}
Set
\[
T(X,Y,Z):=e^{\pi iX}\Phi_\calG^{\sh}(X,-Y)e^{\pi iY}\Phi_\calG^{\sh}(Y,-Z)e^{\pi iZ}\Phi_\calG^{\sh}(Z,-X).
\]
Rearranging the preceding identity gives
\[
T(X,Y,Z)=e^{-\pi iX}\Phi_\calG^{\sh}(X,-Y)e^{-\pi iY}\Phi_\calG^{\sh}(Y,-Z)e^{-\pi iZ}\Phi_\calG^{\sh}(Z,-X).
\]
Put
\[
A:=\calZ_\calG\otimes_{\widetilde{\calM}}\QQ[\pi^2].
\]
Since $\QQ[\pi i]=\QQ[\pi^2]\oplus\pi i\QQ[\pi^2]$, we have
\[
\calZ_\calGRS=A\oplus\pi iA.
\]
Since all coefficients of $\Phi_\calG^{\sh}(X,Y)$ belong to $A$, this decomposition and the equality of the two expressions for $T(X,Y,Z)$ show that its coefficients also belong to $A$. On the other hand, the two expressions for $T(X,Y,Z)$ give
\begin{align*}
T(X,Y,Z)e^{\pi iX}\Phi_\calG^{\sh}(X,-Y)&=e^{\pi iX}\Phi_\calG^{\sh}(X,-Y)T(Y,Z,X)\\
T(X,Y,Z)e^{-\pi iX}\Phi_\calG^{\sh}(X,-Y)&=e^{-\pi iX}\Phi_\calG^{\sh}(X,-Y)T(Y,Z,X).
\end{align*}
Thus
\[
T(X,Y,Z)e^{2\pi iX}=e^{2\pi iX}T(X,Y,Z).
\]
Consequently, $T(X,Y,Z)$ also commutes with $\log(e^{2\pi iX})=2\pi iX$. Since all coefficients of $T(X,Y,Z)$ belong to $A$ and the map $A\to\pi iA$ given by multiplication by $\pi i$ is injective, we obtain
\[
T(X,Y,Z)X=XT(X,Y,Z).
\]
Thus $T(X,Y,-X-Y)$ is a formal power series in $X$ alone. Finally, Corollary~\ref{cor:reg} gives
\[
\Phi_\calG^{\sh}(X,0)=\Phi_\calG^{\sh}(0,X)
=\Phi_\calG^{\sh}(-X,-X)=1.
\]
Hence
\begin{align*}
T(X,Y,-X-Y)
&=T(X,0,-X)=e^{\pi iX}\Phi_\calG^{\sh}(X,0)\Phi_\calG^{\sh}(0,X)
e^{-\pi iX}\Phi_\calG^{\sh}(-X,-X)=1,
\end{align*}
as required.
\end{proof}

\subsection{Differentiation formula}\label{subsec:gc_diff}

By Ramanujan's differentiation formulas (see Zagier~\cite[Proposition~15]{za2}), we have
\[
D\widetilde{\calM}\subset\widetilde{\calM}.
\]
Since $D=(2\pi i)^2q\frac{d}{dq}$, for every $f\in\widetilde{\calM}$ we also have
\[
\CT(Df)=0.
\]
Thus the rule
\[
D(f\otimes c):=Df\otimes c,\qquad f\in\calZ_\calG,\ c\in\QQ[\pi i]
\]
defines a derivation on $\calZ_{\calGRS}$. Since $D(\pi i)=0$, this derivation induces a derivation on $\calZ_{\calGS}$. In the following proof we use the fact that, for noncommutative formal power series $\Phi,\Psi$ in $X,Y$, the definition of the shuffle product gives
\[
\partial_{YX}(\Phi\Psi)=(\partial_{YX}\Phi)\Psi+(\partial_Y\Phi)(\partial_X\Psi)+\Phi(\partial_{YX}\Psi).
\]

\begin{Thm}
For every index $\bk$, we have
\begin{align*}
D\zeta_{\calGS}(\bk)=\zeta_{\calGS}(\bk\sh (2))-\zeta_{\calGS}(\bk,2).
\end{align*}
\end{Thm}

\begin{proof}
Throughout this proof we take all coefficients in $\calZ_{\calGS}$ and put
\[
\Phi:=\Phi_{\calG}^{\sh}(X,Y),\qquad
\Psi:=\Phi Y\Phi^{-1}.
\]
By Corollary~\ref{cor:sym_phi}, for every nonempty index $\bk$ we have
\[
\zeta_{\calGS}(\bk)=[\bk Y]\Psi.
\]
Corollary~\ref{cor:reg} gives
\[
\partial_X\Phi=\partial_Y\Phi=0,
\]
so
\[
\partial_X\Psi=0,\qquad\partial_Y\Psi=1.
\]
Moreover, since $\zeta_\calG(2)=0$ in $\calZ_{\calGS}$, Theorem~\ref{thm:reg_diff} gives
\[
D\Phi=\partial_{YX}\Phi.
\]
Applying $\partial_{YX}$ to both sides of $\Psi\Phi=\Phi Y$, we obtain
\begin{align*}
(\partial_{YX}\Psi)\Phi+\Psi(\partial_{YX}\Phi)
&=(\partial_{YX}\Phi)Y=(D\Phi)Y=(D\Psi)\Phi+\Psi(D\Phi).
\end{align*}
Hence
\[
D\Psi=\partial_{YX}\Psi.
\]
On the other hand, by the definition of the shuffle product, for every word $w$ we have
\begin{align*}
(wY)\sh YX
&=(w\sh YX)Y+((wY)\sh Y)X=(w\sh YX)Y+(wYX)\sh Y-wYXY.
\end{align*}
Since $\partial_Y\Psi=1$,
\[
[(wYX)\sh Y]\Psi=[wYX]\partial_Y\Psi=0.
\]
Thus, for every nonempty index $\bk$, we obtain
\begin{align*}
D\zeta_{\calGS}(\bk)
&=[\bk Y]D\Psi=[\bk Y]\partial_{YX}\Psi=[(\bk Y)\sh YX]\Psi\\
&=[(\bk\sh YX)Y]\Psi-[\bk YXY]\Psi\\
&=\zeta_{\calGS}(\bk\sh(2))-\zeta_{\calGS}(\bk,2).
\end{align*}
The case of the empty index is clear.
\end{proof}

The corresponding result on the cyclotomic side follows.
\begin{Cor}
The assignment given for each index $\bk$ by
\[
D:\zeta_{\calGA}(\bk)\mapsto \zeta_{\calGA}(\bk\sh (2))-\zeta_{\calGA}(\bk,2)
\]
induces a well-defined derivation
\[
D:\calZ_{\calGA}\to \calZ_{\calGA},\quad D(\calZ_{\calGA,k})\subset \calZ_{\calGA,k+2}.
\]
\end{Cor}

\begin{proof}
It suffices to use the isomorphism $\overline{\kappa}:\calZ_{\calGS}\simeq \calZ_{\calGA}$ of Theorem~\ref{thm:kz} and set
\begin{align*}
D&:=\overline{\kappa}\circ D\circ\overline{\kappa}^{-1}:\calZ_{\calGA}\to \calZ_{\calGA}.\qedhere
\end{align*}
\end{proof}

By Lemma~\ref{lem:partial_sj}, the derivation $\partial_{s,j}$ annihilates $\widetilde{\calM}$ and hence induces a $\QQ[\pi i]$-linear derivation on $\calZ_{\calGRS}$.
Since $\partial_{s,j}(\pi i)=0$, it also induces a derivation on $\calZ_{\calGS}$. We denote both derivations by $\partial_{s,j}$.
\begin{Thm}\label{thm:sym_partial}
For every odd integer $s$ at least $3$ and every nonnegative integer $j$, with coefficients in $\calZ_{\calGRS}$, we have
\[
\partial_{s,j}\left(\Phi_\calG^{\sh}(X,Y)\frac{1-e^{-2\pi iY}}{2\pi i}\Phi_\calG^{\sh}(X,Y)^{-1}\right)=\overline{d}_{s,j}\left(\Phi_\calG^{\sh}(X,Y)\frac{1-e^{-2\pi iY}}{2\pi i}\Phi_\calG^{\sh}(X,Y)^{-1}\right).
\]
In particular, with coefficients in $\calZ_{\calGS}$, we have
\[
\partial_{s,j}\left(\Phi_\calG^{\sh}(X,Y)Y\Phi_\calG^{\sh}(X,Y)^{-1}\right)=\overline{d}_{s,j}\left(\Phi_\calG^{\sh}(X,Y)Y\Phi_\calG^{\sh}(X,Y)^{-1}\right).
\]
\end{Thm}

\begin{proof}

Throughout this proof we take all coefficients in $\calZ_{\calGRS}$ and put
\[
\Phi:=\Phi_{\calG}^{\sh}(X,Y),\qquad
\Psi:=\Phi\frac{1-e^{-2\pi iY}}{2\pi i}\Phi^{-1}.
\]
By Lemma~\ref{lem:partial_sj} and the definition of $\frakd_{s,j}$, we have
\[
(\partial_{s,j}-d_{s,j})\Phi=\sigma_{s,j}\Phi,\qquad
(\partial_{s,j}-d_{s,j})\Phi^{-1}=-\Phi^{-1}\sigma_{s,j}.
\]
The second identity follows by applying $\partial_{s,j}-d_{s,j}$ to both sides of $\Phi\Phi^{-1}=1$.
Since $d_{s,j}(Y)=0$, the operator $\partial_{s,j}-d_{s,j}$ annihilates every element of $\QQ[\pi i][[Y]]$.
Hence
\begin{align*}
(\partial_{s,j}-d_{s,j})\Psi
&=\sigma_{s,j}\Phi\frac{1-e^{-2\pi iY}}{2\pi i}\Phi^{-1}
-\Phi\frac{1-e^{-2\pi iY}}{2\pi i}\Phi^{-1}\sigma_{s,j}=[\sigma_{s,j},\Psi].
\end{align*}
This proves the first identity in the theorem, since $\overline{d}_{s,j}=d_{s,j}+\ad_{\sigma_{s,j}}$.
Since $\frac{1-e^{-2\pi iY}}{2\pi i}\equiv Y\pmod{\pi i\calZ_{\calGRS}[[Y]]}$,
reducing both sides modulo $\pi i\calZ_{\calGRS}$ gives the second identity.
\end{proof}

We also write $\CT$ for the specialization $\calZ_{\calGRS}\to\calZ[\pi i]$ of Proposition~\ref{prop:sym_specialization}.
\begin{Cor}\label{cor:sym_partial_kernel}
We have
\begin{align*}
\bigcap_{\substack{3\leq s:\mathrm{odd}\\0\leq j}}
\ker(\partial_{s,j}:\calZ_{\calGRS}\longrightarrow\calZ_{\calGRS})&=\QQ[\pi i],\\
\bigcap_{\substack{3\leq s:\mathrm{odd}\\0\leq j}}
\ker(\partial_{s,j}:\calZ_{\calGS}\longrightarrow\calZ_{\calGS})&=\QQ.
\end{align*}
\end{Cor}

\begin{proof}
The first identity follows from Theorem~\ref{thm:eisen_polynomial} with $A=\QQ[\pi i]$.
We use the composite map $\widetilde{\calM}\xrightarrow{\CT}\QQ[\pi i]\xrightarrow{\pi i\mapsto0}\QQ$
to regard $\QQ$ as a $\widetilde{\calM}$-algebra. Then
\[
\calZ_{\calGS}\simeq
(\calZ_{\calG}\otimes_{\widetilde{\calM}}\QQ[\pi i])\otimes_{\QQ[\pi i]}\QQ
\simeq\calZ_{\calG}\otimes_{\widetilde{\calM}}\QQ.
\]
Under this isomorphism, $\partial_{s,j}$ acts on the first tensor factor on both sides.
Thus Theorem~\ref{thm:eisen_polynomial} with $A=\QQ$ gives the second identity.
\end{proof}

\begin{Cor}\label{cor:sym_partial_zero}
Let $k$ be a positive integer. The following assertions hold.
\begin{enumerate}[(i)]
\item For $a\in\calZ_{\calGRS,k}$, we have $a=0$ if and only if
$\CT(a)=0$ and $\partial_{s,j}a=0$ for every odd integer $s$ at least $3$ and every nonnegative integer $j$.
\item For $a\in\calZ_{\calGS,k}$, we have $a=0$ if and only if
$\partial_{s,j}a=0$ for every odd integer $s$ at least $3$ and every nonnegative integer $j$.
\end{enumerate}
\end{Cor}

\begin{proof}
Necessity is clear in both cases. In (i), if all the $\partial_{s,j}$ annihilate $a$,
then Corollary~\ref{cor:sym_partial_kernel} gives $a\in\QQ[\pi i]$.
Comparing weights, we see that $a=c(\pi i)^k$ for some $c\in\QQ$.
Since $0=\CT(a)=c(\pi i)^k$, it follows that $c=0$.
In (ii), the same corollary gives $a\in\QQ$. Since $k>0$, we have $a=0$.
\end{proof}

Finally, we describe the action of $\partial_{s,j}$ in Theorem~\ref{thm:sym_partial} in terms of indices.
We identify indices with the corresponding words and extend $[w]\Phi$ by $\QQ$-linearity in $w$.
For a homogeneous polynomial $f\in\frakH$ of positive weight $m$, define a $\QQ$-linear map
$D_f:\frakH^1\to\frakH^1$ by setting, for every index $\bk$ of weight $k$,
\[
 D_f(\bk):=\sum_{\bl\in I(k-m)}
 \big([\bk Y]\overline{d}_f(\bl Y)\big)\bl.
\]
If $k<m$, we set $D_f(\bk)=0$. Extending by linearity in $f$ defines $D_f$ for every $f\in\frakH$ with zero constant term.
For example, if $f$ is a homogeneous polynomial of weight $k$, then $D_f(\bk)=\big([\bk Y](fY-Yf)\big)1$, where $1$ denotes the empty word. For an odd integer $s$ at least $3$ and a nonnegative integer $j$,
we abbreviate $D_{\sigma_2},D_{\sigma_s},D_{\sigma_{s,j}}$ to $D_2,D_s,D_{s,j}$, respectively.

\begin{Prop}\label{prop:df_sym}
The following assertions hold.
\begin{enumerate}[(i)]
\item For $f\in\frakH$ with zero constant term, $w\in\frakH^1$, and a noncommutative formal power series $\Phi$ in $X,Y$, we have
\[
 [wY]\overline{d}_f(\Phi)=[D_f(w)Y]\Phi.
\]
\item For $f,g\in\frakH$ with zero constant terms, we have
\[
 [D_f,D_g]=D_{\{g,f\}}.
\]
In particular, for an odd integer $s$ at least $3$ and a nonnegative integer $j$, we have $[D_2,D_{s,j}]=D_{s,j+1}$.
\item For an odd integer $s$ at least $3$, a nonnegative integer $j$, and $w\in\frakH^1$, we have
\begin{align*}
 \partial_{s,j}\zeta_{\calGRS}(w)&=\zeta_{\calGRS}(D_{s,j}(w)),\\
 \partial_{s,j}\zeta_{\calGS}(w)&=\zeta_{\calGS}(D_{s,j}(w)).
\end{align*}
\end{enumerate}
\end{Prop}

\begin{proof}
(i) By linearity we may assume that $w$ is a word. Since $\overline{d}_f(X)=0$, neither the constant term of $\Phi$ nor the terms beginning with $X$ or ending with $X$ contribute to the left-hand side.
The remaining terms correspond to words of the form $\bl Y$ for indices $\bl$, so the assertion follows from the definition of $D_f$.

(ii) Applying (i) twice, we obtain
\[
[D_fD_g(w)Y]\Phi=[D_g(w)Y]\overline{d}_f(\Phi)=[wY]\overline{d}_g\overline{d}_f(\Phi).
\]
Hence, by Section~\ref{subsec:zeta_g_alg},
\begin{align*}
[([D_f,D_g]w)Y]\Phi&=[wY][\overline{d}_g,\overline{d}_f](\Phi)=[wY]\overline{d}_{\{g,f\}}(\Phi)=[D_{\{g,f\}}(w)Y]\Phi.
\end{align*}
Since this holds for every $\Phi$, the first identity follows.
The second follows from $\sigma_{s,j+1}=\{\sigma_{s,j},\sigma_2\}$.

(iii) Let $\Psi$ be as in the proof of Theorem~\ref{thm:sym_partial}.
By Corollary~\ref{cor:sym_phi} and (i), we obtain
\begin{align*}
 \partial_{s,j}\zeta_{\calGRS}(w)
 &=[wY]\partial_{s,j}\Psi=[wY]\overline{d}_{s,j}(\Psi)
 =[D_{s,j}(w)Y]\Psi=\zeta_{\calGRS}(D_{s,j}(w)).
\end{align*}
Reducing this identity modulo $\pi i\calZ_{\calGRS}$ gives the second.
\end{proof}

\subsection{An analogue of the Fourier expansion}\label{subsec:gc_fourier}

Henceforth, put $\zeta_{\calGQ,N}:=\zeta_{\calGQ,N}^-$. For a positive integer $N$ and an index $\bk$, define
\begin{align*}
\zeta_{\calQC,N}(\bk)&:=\zeta_{\calQ,N}(\bk)(e^{\frac{2\pi i}{N}}),\quad \zeta_{\calGQC,N}(\bk):=\zeta_{\calGQ,N}(\bk)(e^{\frac{2\pi i}{N}})\\
\zeta_{\calQC}(\bk)&:=(\zeta_{\calQC,N}(\bk))_N,\quad \zeta_{\calGQC}(\bk):=(\zeta_{\calGQC,N}(\bk))_N.
\end{align*}
For an index $\bk$ written in the form
\[
(\{1\}^{a_1-1},b_1+1,\dots,\{1\}^{a_s-1},b_s+1,\{1\}^{a_{s+1}-1}),\qquad a_1,\dots,a_{s+1},b_1,\dots,b_s\geq 1,
\]
we then have
\begin{align*}
\zeta_{\calGQC}(\bk)=(-2\pi i)^{\wt(\bk)}\zeta_{\calQC}(P_{a_1}(Y)P_{b_1}(X)\cdots P_{a_s}(Y)P_{b_s}(X)P_{a_{s+1}-1}(Y)),
\end{align*}
where we set $P_0(X):=1$.
\begin{Prop}\label{prop:cycl_fourier}
For every index $\bk$, we have
\begin{align*}
\zeta_{\calGC}(\bk)&=\sum_{\substack{0\leq m\\(\bl,\{1\}^m,\bh)=\bk}}(-1)^{\wt(\bh)}(\zeta^{\sh}\circledast \zeta_{\calGQC})(\bl)\zeta^*(\{1\}^m)\zeta^*(\overleftarrow{\bh};\pi i).
\end{align*}
\end{Prop}

\begin{proof}
Setting $\tau=\frac 1N$ in the identity in the proof of Theorem~\ref{thm:zeta_g_fourier} gives
\[
\sum_{\substack{0\leq j\\(\bk_0,\dots,\bk_j)=\bk\\\bk_1,\dots,\bk_j\neq \varnothing}}\zeta^*(\bk_0)\sum_{0<n_1<\cdots<n_j<N}\prod_{i=1}^j\widehat{\zeta}^-\left(\bk_i;\frac{n_i}{N}\right)=\sum_{\substack{0\leq m\\(\bl,\{1\}^m)=\bk}}(\zeta^{\sh}\circledast\zeta_{\calGQC,N})(\bl)\zeta^*(\{1\}^m).
\]
Substituting this into the defining expression for $\zeta_{\calGC,N}$ and forming the family indexed by $N$ gives the desired identity.
\end{proof}

In particular, this proposition and the definitions show that for each index $\bk$ of weight $k$ there is a family of complex numbers $c_{\bk,\bl}$ such that
\[
\zeta_{\calGC}(\bk)=(-2\pi i)^k\zeta_{\calQC}(\bk)+\sum_{\wt(\bl)<k}c_{\bk,\bl}\zeta_{\calQC}(\bl).
\]
Next, put
\[
\Psi_{\KZ}(X,Y):=\Phi_{\KZ}(X,Y)\frac{1-e^{-2\pi iY}}{2\pi i}\Phi_{\KZ}(X,Y)^{-1}
\]
and define
\[
\Psi_{\calGC,N}(X,Y):=\left(\prod_{j=1}^{N-1}\left(1+\Psi_{\KZ}(X,Y)\frac{2\pi i}{e^{2\pi i\left(\frac jN-X\right)}-1}\right)\right)\Psi_{\KZ}(X,Y).
\]
We then have the following result.

\begin{Prop}\label{prop:gc_psi_coeff}
For every positive integer $N$ and every $w\in\frakH^1$, we have
\[
\zeta_{\calGC,N}(w)=[wY]\Psi_{\calGC,N}(X,Y).
\]
\end{Prop}

\begin{proof}
Setting $\Phi_{\calGQC,N}:=\Phi_{\zeta_{\calGQC,N}}$, we can rewrite Proposition~\ref{prop:cycl_fourier} as
\begin{align*}
&\zeta_{\calGC,N}(w)\\*
&=[wY]\Phi_{\zeta^{\sh}}(X,Y)\Phi_{\calGQC,N}(\Phi_{\KZ}(X,Y)^{-1}X\Phi_{\KZ}(X,Y),Y)\Phi_{\corr}(Y)Ye^{-\pi iY}\Phi_{\corr}(-Y)\Phi_{\KZ}(X,Y)^{-1}\\
&=[wY]\Phi_{\KZ}(X,Y)\Phi_{\calGQC,N}(\Phi_{\KZ}(X,Y)^{-1}X\Phi_{\KZ}(X,Y),Y)\frac{1-e^{-2\pi iY}}{2\pi i}\Phi_{\KZ}(X,Y)^{-1}\\
&=[wY]\Phi_{\calGQC,N}(X,\Phi_{\KZ}(X,Y)Y\Phi_{\KZ}(X,Y)^{-1})\Psi_{\KZ}(X,Y).
\end{align*}
Since
\[
\sum_{1\leq k}\widehat{\zeta}^-(k;t)X^{k-1}=\frac{2\pi i}{e^{2\pi i(t-X)}-1},
\]
Lemma~\ref{lem:phi_gq} gives
\begin{align*}
\Phi_{\calGQC,N}(X,\Phi_{\KZ}(X,Y)Y\Phi_{\KZ}(X,Y)^{-1})&=\prod_{j=1}^{N-1}\left(1+\Psi_{\KZ}(X,Y)\frac{2\pi i}{e^{2\pi i\left(\frac jN-X\right)}-1}\right).
\end{align*}
Substituting this into the preceding expression proves the assertion.
\end{proof}

We next use the preceding proposition to define a motivic analogue of $\zeta_{\calGC,N}$
and prove an identity corresponding to Proposition~\ref{prop:df_sym}~(iii).
In $\mathcal H\otimes_{\QQ}\CC$, we identify $z\in\CC$ with $1\otimes z$
and extend the period map $\per$ and the derivation $\partial_s$ by
\[
\per(a\otimes z):=\per(a)z,\quad \partial_s(a\otimes z):=\partial_s(a)\otimes z, \qquad a\in\mathcal H,\ z\in\CC.
\]
Using $\Phi_{\KZ}^{\frakm}(X,Y)$ defined in Section~\ref{subsec:zeta_g_alg}, we put
\begin{align*}
\Psi_{\KZ}^{\frakm}(X,Y)&:=\Phi_{\KZ}^{\frakm}(X,Y)\frac{1-e^{-2\pi iY}}{2\pi i}\Phi_{\KZ}^{\frakm}(X,Y)^{-1}\\
\Psi_{\calGC,N}^{\frakm}(X,Y)&:=\left(\prod_{j=1}^{N-1}\left(1+\Psi_{\KZ}^{\frakm}(X,Y)\frac{2\pi i}{e^{2\pi i\left(\frac jN-X\right)}-1}\right)\right)\Psi_{\KZ}^{\frakm}(X,Y).
\end{align*}
For a positive integer $N$ and $w\in\frakH^1$, define
\[
\zeta_{\calGC,N}^{\frakm}(w):=[wY]\Psi_{\calGC,N}^{\frakm}(X,Y).
\]
Since $\per(\Phi_{\KZ}^{\frakm}(X,Y))=\Phi_{\KZ}(X,Y)$, the preceding proposition gives
\[
\per(\zeta_{\calGC,N}^{\frakm}(w))=\zeta_{\calGC,N}(w).
\]

\begin{Prop}\label{prop:cycl_motivic_partial}
For every positive integer $N$ and every odd integer $s$ at least $3$, we have
\[
\partial_s\Psi_{\calGC,N}^{\frakm}(X,Y)=\overline{d}_s\big(\Psi_{\calGC,N}^{\frakm}(X,Y)\big).
\]
In particular, for every $w\in\frakH^1$, we have
\[
\partial_s\zeta_{\calGC,N}^{\frakm}(w)=\zeta_{\calGC,N}^{\frakm}(D_s(w)).
\]
\end{Prop}

\begin{proof}
We suppress the arguments $X,Y$ of the generating series throughout this proof. By the proof of Theorem~\ref{thm:eisen_partial},
\[
(\partial_s-d_s)\Phi_{\KZ}^{\frakm}=\sigma_s\Phi_{\KZ}^{\frakm}.
\]
Since $d_s(Y)=0$, the argument in the proof of Theorem~\ref{thm:sym_partial} gives
\[
(\partial_s-d_s)\Psi_{\KZ}^{\frakm}=[\sigma_s,\Psi_{\KZ}^{\frakm}].
\]
Hence, as $\overline{d}_s=d_s+\ad_{\sigma_s}$,
we have $\partial_s\Psi_{\KZ}^{\frakm}=\overline{d}_s(\Psi_{\KZ}^{\frakm})$.
On the other hand, since $\overline{d}_s(X)=0$ and $\partial_s$ annihilates every element of $1\otimes\CC$,
for $1\leq j<N$ we have
\[
\partial_s\left(\frac{2\pi i}{e^{2\pi i(j/N-X)}-1}\right)=\overline{d}_s\left(\frac{2\pi i}{e^{2\pi i(j/N-X)}-1}\right)=0.
\]
The first identity now follows by applying the Leibniz rule to the product in the definition of $\Psi_{\calGC,N}^{\frakm}$.
Applying $[wY]$ to both sides and using Proposition~\ref{prop:df_sym}~(i) gives the second identity.
\end{proof}

By definition, for all indices $\bk,\bl$ the values of $\zeta_{\calQC}$ satisfy the analogue of the harmonic relation
\[
\zeta_{\calQC}(\bk)\zeta_{\calQC}(\bl)=\zeta_{\calQC}(\bk\hast \bl),
\]
where $\widehat{*}$ is the quasi-shuffle product associated with $(k)\circ (l)=(k+l)+(k+l-1)$. Thus, if for each nonnegative integer $k$ we set
\[
\calZ_{\calQC,\leq k}:=\mathrm{span}_{\QQ}\{\zeta_\calQC(\bk);\wt(\bk)\leq k\},
\]
then for any nonnegative integers $k,l$ we have
\[
\calZ_{\calQC,\leq k}\calZ_{\calQC,\leq l}\subset\calZ_{\calQC,\leq k+l}.
\]
We can therefore form the associated graded algebra
\[
\gr\calZ_{\calQC}:=\bigoplus_{0\leq k}\calZ_{\calQC,\leq k}/\calZ_{\calQC,\leq k-1},
\]
with the convention $\calZ_{\calQC,\leq -1}:=0$. Write $[\zeta_{\calQC}(\bk)]$ for the image of $\zeta_{\calQC}(\bk)$ in the component of $\gr\calZ_{\calQC}$ of the corresponding weight. Then for all indices $\bk,\bl$ we have the harmonic relation
\[
[\zeta_{\calQC}(\bk)][\zeta_{\calQC}(\bl)]=[\zeta_{\calQC}(\bk*\bl)].
\]
Moreover, for every index $\bk$, the substitution $n\mapsto N-n$ gives the reversal formula
\[
\zeta_{\calQC}(\overleftarrow{\bk})=\overline{\zeta_{\calQC}(\bk)}.
\]

\subsection{Relation to finite multiple harmonic \texorpdfstring{$q$}{q}-series at roots of unity}\label{subsec:cycl_q}

In this subsection we prove that the assignment $\zeta_{\calGC}(\bk)\mapsto [\zeta_{\calQC}(\bk)]$ induces an isomorphism of graded $\QQ$-algebras $\calZ_{\calGC}\simeq \gr\calZ_{\calQC}$.

Let $N$ be a positive integer. For a reduced fraction $\frac aN$, choose an integer $b$ such that $ab\equiv 1\pmod N$. If $N=1$, take $b=1$. For an index $\bk$, define
\begin{align*}
\zeta_{\calGC}^{\ext}(\bk)\left(\frac aN\right):=N^{-\wt(\bk)}\lim_{\tau\to \frac bN}\zeta_{\calG,N\tau-b}^-(\bk).
\end{align*}
We then have
\begin{align*}
\zeta_{\calGC}^{\ext}(\bk)\left(\frac aN\right)=N^{-\wt(\bk)}\sum_{\substack{0\leq j\\(\bk_0,\dots,\bk_{j+1})=\bk\\\bk_1,\dots,\bk_j\neq \varnothing}}\zeta(\bk_0)\sum_{0<n_1<\cdots<n_j<N}\left(\prod_{l=1}^j\widehat{\zeta}^-\left(\bk_l;\frac{n_lb}{N}\right)\right)(-1)^{\wt(\bk_{j+1})}\zeta^*(\overleftarrow{\bk_{j+1}};\pi i).
\end{align*}
Replacing $b$ by $b+N$ leaves the right-hand side unchanged by the periodicity of $\widehat{\zeta}^-$, so the definition is independent of the choice of $b$. In particular, taking $a=b=1$ gives the first identity below, and taking $a=0$ with $N=1$ gives the second.
\[
\zeta_{\calGC}^{\ext}(\bk)\left(\frac 1N\right)=N^{-\wt(\bk)}\zeta_{\calGC,N}(\bk),\quad \zeta_{\calGC}^{\ext}(\bk)(0)=\zeta_{\calRS}(\bk).
\]
We shall show that this function extends to a right-continuous function on the whole real line. For a real number $x$ and an integer $n$, let $\{\cdot\}$ denote the fractional part and put
\begin{align*}
\fr_n(x):=\lim_{\epsilon\downarrow 0}\{n(x+\epsilon)\}=\begin{cases}
1,&nx\in\ZZ,\ n<0\\
\{nx\},&\mathrm{otherwise}
\end{cases}.
\end{align*}
We give $\ZZ\setminus\{0\}$ the total order $\prec_x$ defined by declaring that $m\prec_x n$ if and only if either $\fr_m(x)<\fr_n(x)$ or both $\fr_m(x)=\fr_n(x)$ and $m<n$. We extend $\prec_x$ to $\ZZ\cup\{0'\}$ by taking $0$ as the least element and $0'$ as the greatest. For a positive integer $M$ and an index $\bk$, put $y_0=0, y_{s+1}=1, y_j=\fr_{n_j}(x),\ 1\leq j\leq s$ and define
\[
\zeta_{\calGC,M}^{\ext}(\bk)(x):=\sum_{\substack{0\leq s,a_1,\dots,a_{s+1}\\1\leq l_1,\dots,l_s\\(\{1\}^{a_1},l_1,\dots,\{1\}^{a_s},l_s,\{1\}^{a_{s+1}})=\bk}}\sum_{\substack{n_1\prec_x\dots\prec_x n_s\\0<|n_1|,\dots,|n_s|\leq M}}\frac 1{n_1^{l_1}\cdots n_s^{l_s}}\prod_{j=1}^{s+1}\frac{(-\pi i(y_j-y_{j-1}))^{a_j}}{a_j!}.
\]
When $s=0$, we take $\bk=(\{1\}^{a_1})$ and interpret the corresponding term as $\frac{(-\pi i)^{a_1}}{a_1!}$. Write the index uniquely in the form
\[
\bk=(\{1\}^{a_1},l_1,\dots,\{1\}^{a_s},l_s,\{1\}^{a_{s+1}}),\qquad a_1,\dots,a_{s+1}\geq 0,\ l_1,\dots,l_s\geq 2.
\]
Grouping the contributions from each run of $1$'s in the definition, we obtain
\begin{align*}
\zeta_{\calGC,M}^{\ext}(\bk)(x)=\sum_{\substack{n_1\prec_x\dots\prec_x n_s\\0<|n_1|,\dots,|n_s|\leq M}}\frac 1{n_1^{l_1}\cdots n_s^{l_s}}\prod_{j=1}^{s+1}\left([t^{a_j}]e^{-\pi i(y_j-y_{j-1})t}\prod_{\substack{n_{j-1}\prec_x n\prec_x n_j\\0<|n|\leq M}}\left(1+\frac{t}{n}\right)\right),
\end{align*}
where we take $n_0=0, n_{s+1}=0'$.
\begin{Lem}\label{lem:uniform}
For every index $\bk$, the sequence $\zeta_{\calGC,M}^{\ext}(\bk)(x)$ converges uniformly in $x$ as $M\to\infty$. Its limit is a bounded right-continuous function of period $1$ and is continuous at every irrational point.
\end{Lem}

\begin{proof}
First, for $n\neq 0$, put
\[
S_{n}^{(M)}(x):=\sum_{\substack{m\prec_x n\\0<|m|\leq M}}\frac 1m.
\]
For each integer $m$, define $c_m^{(M)}$ by setting $c_m^{(M)}=\frac 1m$ for $0<|m|\leq M$ and $c_m^{(M)}=0$ otherwise. If $x$ is irrational, then for $m\neq 0$ we have
\[
1_{\fr_m(x)<\fr_n(x)}=\fr_{m-n}(x)-\fr_m(x)+\fr_n(x).
\]
Since $n\mapsto \fr_n(x)$ is injective and $\sum_{m\in\ZZ}c_m^{(M)}=0$, we obtain
\begin{align*}
S_{n}^{(M)}(x)=\sum_{m\in\ZZ}1_{\fr_m(x)<\fr_n(x)}c_m^{(M)}=\sum_{m\in\ZZ}(\fr_{m-n}(x)-\fr_m(x)+\fr_n(x))c_m^{(M)}=\sum_{m\in\ZZ}(c_{m+n}^{(M)}-c_m^{(M)})\fr_m(x).
\end{align*}
The right-hand side is right-continuous, being a finite linear combination of the right-continuous functions $\fr_m(x)$. Moreover, for fixed $m,n$ and all sufficiently small $\epsilon>0$, we have $m\prec_x n$ if and only if $\{m(x+\epsilon)\}<\{n(x+\epsilon)\}$. Hence $S_{n}^{(M)}(x)$ is also right-continuous, so the identity
\begin{align*}
S_{n}^{(M)}(x)=\sum_{m\in\ZZ}(c_{m+n}^{(M)}-c_m^{(M)})\fr_m(x)
\end{align*}
holds for rational $x$ as well. Next, for each integer $m$, define
\[
c_m:=\begin{cases}
\frac 1m,& m\neq 0\\
0,&m=0
\end{cases}
\]
and, for $n\neq 0$, set
\[
S_n(x):=\sum_{m\in\ZZ}(c_{m+n}-c_m)\fr_m(x).
\]
We first estimate this series. The triangle inequality gives
\begin{align*}
\sum_{|m|\leq 2|n|}|c_{m+n}-c_m|&\leq \sum_{|m|\leq 2|n|}|c_{m+n}|+\sum_{|m|\leq 2|n|}|c_m|\leq 2\sum_{m=1}^{3|n|}\frac 1m+2\sum_{m=1}^{2|n|}\frac 1m\ll \ln(1+|n|).
\end{align*}
For $|m|>2|n|$ we have $|m+n|\geq |m|-|n|>\frac{|m|}2$, so
\begin{align*}
|c_{m+n}-c_m|=\left|\frac{n}{m(m+n)}\right|\leq \frac{2|n|}{m^2}
\end{align*}
implies that
\[
\sum_{2|n|<|m|}|c_{m+n}-c_m|\ll |n|\sum_{2|n|<m}\frac 1{m^2}\ll 1.
\]
Combining these estimates, we obtain
\[
\sum_{m\in\ZZ}|c_{m+n}-c_m|\ll \ln(1+|n|).
\]
In particular, the series defining $S_n(x)$ converges absolutely and uniformly in $x$, and
\[
|S_n(x)|\ll \ln(1+|n|).
\]
Next, we show that $S_n^{(M)}(x)$ converges uniformly to $S_n(x)$. Put
\[
d_m:=c_m-c_m^{(M)}=\begin{cases}
0,&|m|\leq M\\
\frac 1m,&|m|>M
\end{cases}.
\]
Then
\begin{align*}
|S_n(x)-S_n^{(M)}(x)|\leq \sum_{m\in\ZZ}|d_{m+n}-d_m|.
\end{align*}
For $n=1$, the contribution from the positive integers on the right-hand side is
\begin{align*}
\sum_{M\leq m}|d_{m+1}-d_m|=\frac 1{M+1}+\sum_{M<m}\left(\frac 1m-\frac 1{m+1}\right)=\frac{2}{M+1}.
\end{align*}
The negative integers make the same contribution, so
\[
\sum_{m\in\ZZ}|d_{m+1}-d_m|=\frac{4}{M+1}.
\]
Hence, for $n>0$, the identity
\[
d_{m+n}-d_m=\sum_{j=0}^{n-1}(d_{m+j+1}-d_{m+j})
\]
and the triangle inequality give
\[
\sum_{m\in\ZZ}|d_{m+n}-d_m|\leq \sum_{j=0}^{n-1}\sum_{m\in\ZZ}|d_{m+j+1}-d_{m+j}|=\frac{4n}{M+1}.
\]
The case $n<0$ is similar. We thus obtain
\[
\sup_{x\in\RR}|S_n(x)-S_{n}^{(M)}(x)|\leq \frac{4|n|}{M+1},
\]
which shows that $S_n^{(M)}(x)$ converges uniformly to $S_n(x)$. For $0<|n|\leq M$, the preceding estimates give
\[
|S_n^{(M)}(x)|\leq |S_n(x)|+|S_n(x)-S_n^{(M)}(x)|\ll \ln(1+|n|)+\frac{|n|}{M+1}\ll \ln(1+|n|).
\]
For $|n|>M$ we have the direct estimate
\[
|S_n^{(M)}(x)|\leq 2\sum_{m=1}^M\frac 1m\ll\ln(1+|n|).
\]
It follows that
\[
|S_n^{(M)}(x)|\ll\ln(1+|n|)
\]
uniformly in $n,M,x$.

Now write the index $\bk$ uniquely as
\[
(\{1\}^{a_1},l_1,\dots,\{1\}^{a_s},l_s,\{1\}^{a_{s+1}}),\qquad a_1,\dots,a_{s+1}\geq 0,\ l_1,\dots,l_s\geq 2
\]
and consider the expression
\begin{align*}
\zeta_{\calGC,M}^{\ext}(\bk)(x)=\sum_{\substack{n_1\prec_x\dots\prec_x n_s\\0<|n_1|,\dots,|n_s|\leq M}}\frac 1{n_1^{l_1}\cdots n_s^{l_s}}\prod_{j=1}^{s+1}\left([t^{a_j}]e^{-\pi i(y_j-y_{j-1})t}\prod_{\substack{n_{j-1}\prec_x n\prec_x n_j\\0<|n|\leq M}}\left(1+\frac{t}{n}\right)\right).
\end{align*}
Fix $n_1,\dots,n_s$ and consider the values of $x$ for which $n_1\prec_x\dots\prec_x n_s$. In the ring of formal power series we have
\begin{align*}
\ln\left(e^{-\pi i(y_j-y_{j-1})t}\prod_{\substack{n_{j-1}\prec_x n\prec_x n_j\\0<|n|\leq M}}\left(1+\frac tn\right)\right)=-\pi i(y_j-y_{j-1})t+\sum_{0<m}\frac{(-1)^{m-1}}{m}t^m\left(\sum_{\substack{n_{j-1}\prec_x n\prec_x n_j\\0<|n|\leq M}}\frac 1{n^m}\right).
\end{align*}
For $m\geq 2$, the coefficient of $t^m$ in the sum on the right converges uniformly in $x$ as $M\to\infty$, since $\sum_{n\neq 0}\frac 1{|n|^m}<\infty$. Set $S_{0}^{(M)}(x)=S_{0'}^{(M)}(x)=0$. Then
\[
\sum_{\substack{n_{j-1}\prec_x n\prec_x n_j\\0<|n|\leq M}}\frac 1{n}=S_{n_j}^{(M)}(x)-S_{n_{j-1}}^{(M)}(x)-c_{n_{j-1}}^{(M)}.
\]
Thus, for fixed $n_1,\dots,n_s$, the coefficient also converges uniformly in $x$ as $M\to\infty$ in the case $m=1$, and we have the bound
\[
\left|\sum_{\substack{n_{j-1}\prec_x n\prec_x n_j\\0<|n|\leq M}}\frac 1{n}\right|\ll \sum_{i=1}^s\ln(1+|n_i|).
\]
Exponentiating, we see that the coefficient
\begin{align*}
[t^{a_j}]e^{-\pi i(y_j-y_{j-1})t}\prod_{\substack{n_{j-1}\prec_x n\prec_x n_j\\0<|n|\leq M}}\left(1+\frac tn\right)
\end{align*}
converges uniformly in $x$ as $M\to\infty$ and satisfies
\[
\left|[t^{a_j}]e^{-\pi i(y_j-y_{j-1})t}\prod_{\substack{n_{j-1}\prec_x n\prec_x n_j\\0<|n|\leq M}}\left(1+\frac tn\right)\right|\ll \left(1+\sum_{i=1}^s\ln(1+|n_i|)\right)^{a_j}
\]
uniformly in $M,x$. Hence, writing $k:=\wt(\bk)$, we see that each term of $\zeta_{\calGC,M}^{\ext}(\bk)(x)$ indexed by $n_1,\dots,n_s$ converges uniformly in $x$ and satisfies
\begin{align*}
&\left|\frac 1{n_1^{l_1}\cdots n_s^{l_s}}\prod_{j=1}^{s+1}\left([t^{a_j}]e^{-\pi i(y_j-y_{j-1})t}\prod_{\substack{n_{j-1}\prec_x n\prec_x n_j\\0<|n|\leq M}}\left(1+\frac{t}{n}\right)\right)\right|\\
&\ll\frac{\left(1+\sum_{i=1}^s\ln(1+|n_i|)\right)^{a_1+\cdots+a_{s+1}}}{|n_1|^{l_1}\cdots |n_s|^{l_s}}\ll \prod_{i=1}^s\left(\frac{\ln^k(1+|n_i|)}{|n_i|^{l_i}}\right).
\end{align*}
Here we take the term to be $0$ if either of the conditions $n_1\prec_x\cdots\prec_x n_s$ and $0<|n_1|,\dots,|n_s|\leq M$ fails. Since
\[
\prod_{i=1}^s\left(\sum_{n\neq 0}\frac{\ln^k(1+|n|)}{|n|^{l_i}}\right)<\infty,
\]
we can apply the dominated convergence theorem to the supremum over $x$ of the absolute difference between each term of $\zeta_{\calGC,M}^{\ext}(\bk)(x)$ and its limit. It follows that $\zeta_{\calGC,M}^{\ext}(\bk)(x)$ converges uniformly in $x$. Next, since $\fr_n(x+1)=\fr_n(x)$ for every integer $n$, we have $\prec_{x+1}=\prec_x$. Thus, for every $M$,
\[
\zeta_{\calGC,M}^{\ext}(\bk)(x+1)=\zeta_{\calGC,M}^{\ext}(\bk)(x),
\]
and the same holds for the limit. Boundedness follows from the estimates above. By definition, $\fr_n(x)$ is right-continuous, and the order of any finite set of integers is unchanged in a sufficiently small right-hand neighborhood of each point. Thus $\zeta_{\calGC,M}^{\ext}(\bk)(x)$ is right-continuous, and so is its uniform limit. If $x$ is irrational, each $\fr_n$ is continuous in a sufficiently small neighborhood of $x$. The order of any finite set of integers is also unchanged in a sufficiently small neighborhood of $x$. Thus $\zeta_{\calGC,M}^{\ext}(\bk)$ is continuous at all irrational points, and so is its uniform limit.
\end{proof}

\begin{Prop}\label{prop:ext_limit}
For every index $\bk$, the function $\zeta_{\calGC}^{\ext}(\bk)$ defined on the rationals has a unique right-continuous extension to the whole real line. Denoting this extension by the same symbol, we have, for every $x\in\RR$,
\[
\zeta_{\calGC}^{\ext}(\bk)(x)=\lim_{M\to\infty}\zeta_{\calGC,M}^{\ext}(\bk)(x).
\]
\end{Prop}

\begin{proof}
Uniqueness follows from right continuity and the density of $\QQ$. By the preceding lemma, the limit on the right defines a right-continuous function. It therefore suffices to show that its value at each reduced fraction $\frac aN$ is $\zeta_{\calGC}^{\ext}(\bk)\left(\frac aN\right)$. Choose an integer $b$ such that $ab\equiv 1\pmod N$, let $L$ be a positive integer, and set $M=NL$.

We first group the integers $n$ in the definition of $\zeta_{\calGC,NL}^{\ext}(\bk)\left(\frac aN\right)$ according to the value of $\fr_n\left(\frac aN\right)$ and express each sum as a finite multiple harmonic sum. We then show that harmonic regularization of these sums gives the expression for $\zeta_{\calGC}^{\ext}(\bk)\left(\frac aN\right)$. Since the limit as $M\to\infty$ exists by the preceding lemma, it suffices to take $M=NL$ and let $L\to\infty$.

Put $k:=\wt(\bk)$. For each decomposition occurring in $\zeta_{\calGC,NL}^{\ext}(\bk)\left(\frac aN\right)$,
\[
\bk=(\{1\}^{a_1},l_1,\dots,\{1\}^{a_s},l_s,\{1\}^{a_{s+1}}),\qquad a_1,\dots,a_{s+1}\geq 0,l_1,\dots,l_s\geq 1,
\]
we have
\[
N^k\frac 1{n_1^{l_1}\cdots n_s^{l_s}}\prod_{j=1}^{s+1}\frac{(-\pi i(y_j-y_{j-1}))^{a_j}}{a_j!}=\left(\prod_{j=1}^s\left(\frac{N}{n_j}\right)^{l_j}\right)\prod_{j=1}^{s+1}\frac{(-\pi iN(y_j-y_{j-1}))^{a_j}}{a_j!}.
\]

For an integer $n$ satisfying $0<|n|\leq NL$, we call $\fr_n\left(\frac aN\right)$ the \emph{position} of $n$. The possible positions are $0,\frac 1N,\dots,\frac{N-1}N,1$. The order $\prec_{\frac aN}$ lists the integers in increasing order of position and uses the usual order of integers within each position. In particular, the definition of $\fr_n$ places the positive multiples of $N$ at position $0$ in the order
\[
N,2N,\dots,LN
\]
and the negative multiples at position $1$ in the order
\[
-LN,-(L-1)N,\dots,-N.
\]
For $0<j<N$ we have
\[
\fr_n\left(\frac aN\right)=\frac jN\quad\Longleftrightarrow\quad an\equiv j\pmod N\quad\Longleftrightarrow\quad n\equiv jb\pmod N.
\]
Since $\frac{jb}{N}$ is not an integer, setting
\[
c_j:=\left\{\frac{jb}{N}\right\}-1
\]
gives $-1<c_j<0$ and $c_j-\frac{jb}{N}\in\ZZ$. Thus the integers at position $\frac jN$ are of the form $n=N(l+c_j),\ l\in\ZZ$, and
\[
0<|n|\leq NL\quad\Longleftrightarrow\quad -L\leq l+c_j\leq L\quad\Longleftrightarrow\quad -L< l\leq L.
\]
Here $n<0$ for $l=1-L,\dots,0$ and $n>0$ for $l=1,\dots,L$. Thus there are $L$ negative integers and equally many positive integers at this position. In the definition of $\zeta_{\calGC,NL}^{\ext}(\bk)\left(\frac aN\right)$, denote the sum over the integers at position $\frac jN$ for an index $\bh=(h_1,\dots,h_r)$ by
\[
A_{j,L}(\bh):=\sum_{\substack{n_1<\cdots<n_r\\0<|n_1|,\dots,|n_r|\leq NL\\\fr_{n_1}\left(\frac aN\right)=\cdots=\fr_{n_r}\left(\frac aN\right)=\frac jN}}\prod_{i=1}^r\left(\frac{N}{n_i}\right)^{h_i}=\begin{cases}
\zeta_{L+1}(\bh),& j=0\\
\zeta_{-L,L+1}(\bh;c_j),&0< j<N\\
(-1)^{\wt(\bh)}\zeta_{L+1}(\overleftarrow{\bh}),&j=N
\end{cases}.
\]
Grouping the terms by position, we obtain
\begin{align*}
&N^{\wt(\bk)}\zeta_{\calGC,NL}^{\ext}(\bk)\left(\frac aN\right)\\*
&=\sum_{\substack{0\leq s\\0=j_0<j_1<\cdots<j_s<j_{s+1}=N}}\sum_{\substack{0\leq a_1,\dots,a_{s+1}\\(\bl_0,\{1\}^{a_1},\bl_1,\dots,\{1\}^{a_{s+1}},\bl_{s+1})=\bk\\\bl_1,\dots,\bl_s\neq\varnothing}}\left(\prod_{m=0}^{s+1}A_{j_m,L}(\bl_m)\right)\prod_{m=1}^{s+1}\frac{(-\pi i(j_m-j_{m-1}))^{a_m}}{a_m!}.
\end{align*}
Since
\begin{align*}
\frac{(-\pi i(j_m-j_{m-1}))^{a_m}}{a_m!}&=\sum_{\substack{0\leq b_{j_{m-1}+1},\dots,b_{j_m}\\b_{j_{m-1}+1}+\cdots+b_{j_m}=a_m}}\prod_{j_{m-1}<j\leq j_m}\frac{(-\pi i)^{b_j}}{b_j!},
\end{align*}
we can use $A_{j,L}(\varnothing)=1$ to rewrite the preceding expression as
\[
N^{\wt(\bk)}\zeta_{\calGC,NL}^{\ext}(\bk)\left(\frac aN\right)=\sum_{\substack{0\leq b_1,\dots,b_N\\(\bl_0,\{1\}^{b_1},\bl_1,\dots,\{1\}^{b_N},\bl_N)=\bk}}\left(\prod_{j=0}^{N}A_{j,L}(\bl_j)\right)\prod_{j=1}^N\frac{(-\pi i)^{b_j}}{b_j!}.
\]
By the definition of harmonic regularization, for each position and each index there is a polynomial $P(T)$ such that, as $L\to\infty$,
\begin{align*}
A_{j,L}(\bh)=P(\zeta_L(1))+O\left(\frac{\ln^{\dep(\bh)}L}{L}\right)
\end{align*}
with
\begin{align*}
P(0)=\begin{cases}
\zeta(\bh),& j=0\\
\widehat{\zeta}(\bh;c_j),&0< j<N\\
(-1)^{\wt(\bh)}\zeta(\overleftarrow{\bh}),&j=N
\end{cases}.
\end{align*}
Using this and the existence of the limit of $\zeta_{\calGC,NL}^{\ext}(\bk)\left(\frac aN\right)$ as $L\to\infty$, we obtain
\begin{align*}
&\lim_{L\to\infty}N^{\wt(\bk)}\zeta_{\calGC,NL}^{\ext}(\bk)\left(\frac aN\right)\\*
&=\sum_{\substack{0\leq b_1,\dots,b_N\\(\bl_0,\{1\}^{b_1},\bl_1,\dots,\{1\}^{b_N},\bl_N)=\bk}}\zeta(\bl_0)\left(\prod_{j=1}^{N-1}\widehat{\zeta}(\bl_j;c_j)\right)(-1)^{\wt(\bl_N)}\zeta(\overleftarrow{\bl_N})\prod_{j=1}^N\frac{(-\pi i)^{b_j}}{b_j!}\\
&=\sum_{\substack{(\bl_0,\dots,\bl_N)=\bk}}\zeta(\bl_0)\left(\prod_{j=1}^{N-1}\widehat{\zeta}^-\left(\bl_j;\frac{jb}{N}\right)\right)(-1)^{\wt(\bl_N)}\zeta^*(\overleftarrow{\bl_N};\pi i)\\
&=N^{\wt(\bk)}\zeta_{\calGC}^{\ext}(\bk)\left(\frac aN\right),
\end{align*}
as required. The penultimate equality follows from $c_j-\frac{jb}{N}\in\ZZ$, the periodicity of $\widehat{\zeta}$, and, for each index $\bl$, the identities
\begin{align*}
\sum_{\substack{0\leq m\\(\{1\}^m,\bh)=\bl}}\frac{(-\pi i)^m}{m!}\widehat{\zeta}(\bh;t)&=\widehat{\zeta}^-(\bl;t)\\
\sum_{\substack{0\leq m\\(\{1\}^m,\bh)=\bl}}\frac{(-\pi i)^m}{m!}(-1)^{\wt(\bh)}\zeta(\overleftarrow{\bh})&=(-1)^{\wt(\bl)}\zeta^*(\overleftarrow{\bl};\pi i).\qedhere
\end{align*}
\end{proof}

Next, put $\eta_N:=e^{\frac{2\pi i}{N}}$ and, for any integer $b$ satisfying $\gcd(b,N)=1$, set
\[
\zeta_{\calQC,N}(\bk;b):=\zeta_{\calQ,N}(\bk)(\eta_N^b),\quad \zeta_{\calGQC,N}(\bk;b):=\zeta_{\calGQ,N}(\bk)(\eta_N^b).
\]
If $\sigma_b$ denotes the automorphism of $\QQ(\eta_N)$ determined by $\eta_N\mapsto \eta_N^b$, then $\sigma_b(\zeta_{\calQC,N}(\bk))=\zeta_{\calQC,N}(\bk;b)$.

\begin{Lem}\label{lem:cycl_ext_triangle}
For each index $\bk$ of weight $k$, there is a family of complex numbers $c_{\bk,\bl}$ such that, for every positive integer $N$ and all integers $a,b$ satisfying $ab\equiv 1\pmod N$,
\[
N^k\zeta_{\calGC}^{\ext}(\bk)\left(\frac aN\right)=(-2\pi i)^k\zeta_{\calQC,N}(\bk;b)+\sum_{\wt(\bl)<k}c_{\bk,\bl}\zeta_{\calQC,N}(\bl;b).
\]
Moreover, for each fixed index $\bk$ of weight $k$, we have $\zeta_{\calQC,N}(\bk;b)\ll N^k$ uniformly in $a,b$.
\end{Lem}

\begin{proof}
If $1\leq j<N$, then $\frac{jb}N\notin\ZZ$. Hence, in the argument used to prove Proposition~\ref{prop:cycl_fourier},
we may take the limit $\tau\to\frac bN$ in the $-$ case of the identity in the proof of Theorem~\ref{thm:zeta_g_fourier}. Applying this to the expression obtained from the definition of $\zeta_{\calGC}^{\ext}(\bk)\left(\frac aN\right)$ gives
\[
N^k\zeta_{\calGC}^{\ext}(\bk)\left(\frac aN\right)=\sum_{\substack{0\leq m\\(\bl,\{1\}^m,\bh)=\bk}}(-1)^{\wt(\bh)}(\zeta^{\sh}\circledast\zeta_{\calGQC,N}(\cdot;b))(\bl)\zeta^*(\{1\}^m)\zeta^*(\overleftarrow{\bh};\pi i).
\]
The expression in terms of $P_j$ from the preceding subsection also holds for $q=\eta_N^b$, and $P_j$ is a monic polynomial of degree $j$.
Thus $\zeta_{\calGQC,N}(\bl;b)$ is the sum of $(-2\pi i)^{\wt(\bl)}\zeta_{\calQC,N}(\bl;b)$ and terms of lower weight.
In the formula above, the only contribution of weight $k$ comes from the term $1\otimes\bk$ of $\Delta(\bk)$ when $m=0$ and $\bh=\varnothing$.
This proves the first assertion. The coefficients in this expression are independent of $N,a,b$. The second assertion now follows by induction on $k$ from the first and the boundedness of $\zeta_{\calGC}^{\ext}(\bk)$ proved above.
\end{proof}

\begin{Lem}\label{lem:cycl_q_indep}
If $c_1,\dots,c_m\in\CC$ are linearly independent over $\QQ$, then for all but finitely many primes $p$ the numbers $c_1,\dots,c_m$ are linearly independent over $\QQ(\eta_p)$.
\end{Lem}

\begin{proof}
Put $K=\bigcup_{0<N}\QQ(\eta_N)$ and let $e_1,\dots,e_r$ be a basis of the $K$-vector space spanned by $c_1,\dots,c_m$. For some positive integer $M$, we can write
\[
c_i=\sum_{j=1}^ra_{ij}e_j,\qquad a_{ij}\in\QQ(\eta_M).
\]
Let $\varphi$ be Euler's totient function. If $p\nmid M$, then $[\QQ(\eta_M,\eta_p):\QQ(\eta_M)]=\frac{\varphi(Mp)}{\varphi(M)}=p-1$. Now suppose that
\begin{align*}
\sum_{i=1}^mc_i\sum_{l=0}^{p-2}b_{il} \eta_p^l=0,\qquad b_{il}\in\QQ.
\end{align*}
Comparing the coefficients of $e_j$ and then those of $\eta_p^l$ gives $\sum_{i=1}^ma_{ij}b_{il}=0$ for all $j,l$. Hence $\sum_{i=1}^mc_ib_{il}=0$, so by hypothesis all the $b_{il}$ are $0$.
\end{proof}

\begin{Lem}\label{lem:cycl_q_primes}
Let $c=(c_N)_N\in\calZ_{\calQC,\leq k}$. If $c_p=0$ for infinitely many primes $p$, then $c=0$.
\end{Lem}

\begin{proof}
Suppose that $ab\equiv 1\pmod N$. Write $c$ as a rational linear combination of the values $\zeta_{\calQC}(\bl)$ and apply $\sigma_b$ to the $N$th component of this combination. Solving the identity in Lemma~\ref{lem:cycl_ext_triangle} for $\zeta_{\calQC,N}(\bl;b)$ in order of increasing weight, we find complex numbers $d_{\bl}$ independent of $N,a,b$ such that
\[
\sigma_b(c_N)=\sum_{j=0}^kN^jg_j\left(\frac aN\right),\quad g_j(x)=\sum_{\wt(\bl)=j}d_{\bl}\zeta_{\calGC}^{\ext}(\bl)(x).
\]
Fix $0\leq x<1$ and, for each prime $p$ in the hypothesis, set $a_p=\lfloor px\rfloor +1$. For all sufficiently large such primes $p$, we have $1\leq a_p<p$. Choosing $b_p$ so that $a_pb_p\equiv 1\pmod p$, we obtain
\[
0=\frac 1{p^k}\sigma_{b_p}(c_p)=\sum_{j=0}^{k}p^{j-k}g_j\left(\frac{a_p}{p}\right).
\]
Each $g_j$ is bounded and right-continuous. Since $\frac{a_p}{p}\to x+0$ as $p\to\infty$, we obtain $g_k(x)=0$. By periodicity, $g_k$ is identically $0$. Repeating the argument for $j=k-1,\dots,0$, we find that all the $g_j$ are identically $0$, which proves the assertion.
\end{proof}

Finally, as in the definition of $\calZ_{\calGA}$ in Section~\ref{subsec:cycl_def}, we set
\[
 \calZ_{\calQA}:=\frac{\gr\calZ_{\calQC}}{[\zeta_{\calQC}(1)]\gr\calZ_{\calQC}}
\]
and denote the image of $[\zeta_{\calQC}(\bk)]$ in $\calZ_{\calQA}$ by $\zeta_{\calQA}(\bk)$.
Put $\bN=(N)_N$. The identity $\frac1{1-q^n}+\frac1{1-q^{-n}}=1$ gives $\zeta_{\calQC,N}(1)=\frac{N-1}2$, so $\bN=1+2\zeta_{\calQC}(1)$.
Thus the class of $\bN$ in $\calZ_{\calQC,\leq1}/\calZ_{\calQC,\leq0}$ is $2[\zeta_{\calQC}(1)]$.
The weight-$k$ component of the ideal generated by this class is the image of $\bN\calZ_{\calQC,\leq k-1}$ in $\calZ_{\calQC,\leq k}/\calZ_{\calQC,\leq k-1}$. Hence
\[
\calZ_{\calQA}=\bigoplus_{k\geq0}\frac{\calZ_{\calQC,\leq k}}{\calZ_{\calQC,\leq k-1}+\bN\calZ_{\calQC,\leq k-1}}.
\]
In what follows, $\zeta_{\calGC}^{\ext}(w)=0$ means that $\zeta_{\calGC}^{\ext}(w)(x)=0$ for every real number $x$.

\begin{Thm}\label{thm:cycl_q_iso}
The following assertions hold.
\begin{enumerate}[(i)]
\item For a homogeneous element $w\in\frakH^1$ of weight $k$, the following four conditions are equivalent.
\begin{enumerate}[(a)]
\item $\zeta_{\calGC}(w)=0$.
\item $\zeta_{\calGC,p}(w)=0$ for infinitely many primes $p$.
\item $\zeta_{\calQC}(w)\in\calZ_{\calQC,\leq k-1}$.
\item $\zeta_{\calGC}^{\ext}(w)=0$.
\end{enumerate}
\item The assignment $\zeta_{\calGC}(\bk)\mapsto[\zeta_{\calQC}(\bk)]$, taken over all indices $\bk$, induces a well-defined isomorphism of graded $\QQ$-algebras $\calZ_{\calGC}\simeq\gr\calZ_{\calQC}$.
\item The assignment $\zeta_{\calGA}(\bk)\mapsto\zeta_{\calQA}(\bk)$, taken over all indices $\bk$, induces a well-defined isomorphism of graded $\QQ$-algebras $\calZ_{\calGA}\simeq\calZ_{\calQA}$.
\end{enumerate}
\end{Thm}

\begin{proof}
We first prove (i). The case $k=0$ is clear, so assume that $k\geq1$. Clearly, (a) implies (b).
Now assume (b). Applying the identity in Lemma~\ref{lem:cycl_ext_triangle} to each word occurring in $w$ and taking the corresponding linear combination,
we find coefficients $a_{\bl}\in\CC$ such that, whenever $ab\equiv1\pmod N$,
\[
\frac{N^k}{(-2\pi i)^k}\zeta_{\calGC}^{\ext}(w)\left(\frac aN\right)=\zeta_{\calQC,N}(w;b)+\sum_{\wt(\bl)<k}a_{\bl}\zeta_{\calQC,N}(\bl;b).
\]
For any of the infinitely many primes $p$ in (b), take $N=p$ and $a=b=1$.
By the definition of $\zeta_{\calGC}^{\ext}$, the left-hand side is then $0$.
Choose a basis $1,c_2,\dots,c_m$ of the $\QQ$-vector space spanned by $1$ and all the $a_{\bl}$,
and let $b_{\bl}\in\QQ$ be the coefficient of $1$ in the expansion of $a_{\bl}$ in this basis.
By Lemma~\ref{lem:cycl_q_indep}, this basis remains linearly independent over $\QQ(\eta_p)$ for all but finitely many primes $p$.
Comparing the coefficients of $1$ therefore gives, for infinitely many primes $p$,
\[
\zeta_{\calQC,p}(w)+\sum_{\wt(\bl)<k}b_{\bl}\zeta_{\calQC,p}(\bl)=0.
\]
Since the $b_{\bl}$ are independent of $p$, Lemma~\ref{lem:cycl_q_primes} gives (c).

Next, assume (c). Write $\zeta_{\calQC}(w)$ as a rational linear combination of the values $\zeta_{\calQC}(\bl)$ of weight less than $k$.
Apply $\sigma_b$ to the $N$th component and substitute the result into the expression for $\frac{N^k}{(-2\pi i)^k}\zeta_{\calGC}^{\ext}(w)\left(\frac aN\right)$ above. Lemma~\ref{lem:cycl_ext_triangle} then gives
\[
\zeta_{\calGC}^{\ext}(w)\left(\frac aN\right)=O\left(\frac1N\right),\qquad\gcd(a,N)=1.
\]
Thus, as in the proof of Lemma~\ref{lem:cycl_q_primes}, we fix $0\leq x<1$,
take $N=p$ and $a=\lfloor px\rfloor+1$ for sufficiently large primes $p$, and let $p\to\infty$. Right continuity and periodicity give (d).
Finally, (d) implies (a) by the identity $\zeta_{\calGC}^{\ext}(w)\left(\frac1N\right)=N^{-k}\zeta_{\calGC,N}(w)$.

We next prove (ii). By the equivalence of (a) and (c) in (i), for each weight $k$ the rational linear relations among the values $\zeta_{\calGC}(\bk)$
are precisely those among their counterparts $[\zeta_{\calQC}(\bk)]$. Thus the assignment induces an isomorphism of graded $\QQ$-vector spaces.
It preserves multiplication by Proposition~\ref{prop:gc_harmonic} and the harmonic relation at the end of the preceding subsection.

For (iii), the isomorphism in (ii) sends $\zeta_{\calGC}(1)$ to $[\zeta_{\calQC}(1)]$, so it suffices to take the quotients by the respective ideals generated by these elements.
\end{proof}

As an application of this theorem, we express relations for $\zeta_{\calGA}$ as congruences for the
finite multiple harmonic $q$-series at roots of unity introduced by Bachmann--Takeyama--Tasaka~\cite{btt}.
For a positive integer $m$, put $[m]_q:=\frac{1-q^m}{1-q}$.
With the components of the index $\bk=(k_1,\dots,k_r)$ ordered according to our convention, we have for $N>1$
\[
\sum_{0<m_1<\cdots<m_r<N}\prod_{i=1}^r\frac{q^{(k_i-1)m_i}}{[m_i]_q^{k_i}}=(1-q)^{\wt(\bk)}\zeta_{\calQ,N}(\bk)(q).
\]
In particular, for $q=\eta_N$ the right-hand side becomes $(1-\eta_N)^{\wt(\bk)}\zeta_{\calQC,N}(\bk)$.

\begin{Cor}\label{cor:cycl_q_congruence}
For a homogeneous element $w\in\frakH^1$ of weight $k$, the following three conditions are equivalent.
\begin{enumerate}[(i)]
\item $\zeta_{\calGA}(w)=0$.
\item $\zeta_{\calQA}(w)=0$.
\item There exist rational numbers $a_{\bl},b_{\bl}$ $(\wt(\bl)<k)$ independent of $p$ such that, for infinitely many primes $p$,
\[
\zeta_{\calQ,p}(w)(q)\equiv\sum_{\wt(\bl)<k}(a_{\bl}+p b_{\bl})\zeta_{\calQ,p}(\bl)(q)\pmod{[p]_q}.
\]
\end{enumerate}
Moreover, in (iii) we may equivalently require the congruence to hold for all sufficiently large primes or for all primes.
\end{Cor}

\begin{proof}
The equivalence of (i) and (ii) follows from Theorem~\ref{thm:cycl_q_iso}~(iii).
For a prime $p$, the polynomial $[p]_q$ is the minimal polynomial of $\eta_p$ over $\QQ$. For $0<m<p$, the polynomial $1-q^m$ is relatively prime to $[p]_q$.
Thus, after clearing denominators, we may regard the congruence in (iii) as a congruence in $\QQ[q]$.
It is equivalent to the equality obtained by setting $q=\eta_p$,
\[
\zeta_{\calQC,p}(w)=\sum_{\wt(\bl)<k}(a_{\bl}+p b_{\bl})\zeta_{\calQC,p}(\bl).
\]

By the definition of $\calZ_{\calQA}$, condition (ii) is equivalent to
\[
\zeta_{\calQC}(w)\in\calZ_{\calQC,\leq k-1}+\bN\calZ_{\calQC,\leq k-1}.
\]
Thus, if we assume (ii), there exist $a_{\bl},b_{\bl}\in\QQ$ such that
\[
\zeta_{\calQC}(w)=\sum_{\wt(\bl)<k}(a_{\bl}+\bN b_{\bl})\zeta_{\calQC}(\bl).
\]
Since $\bN=(N)_N$, taking the $p$th component gives the equality corresponding to (iii) for every prime $p$.
Conversely, assume (iii). Since $\bN=1+2\zeta_{\calQC}(1)\in\calZ_{\calQC,\leq1}$, we have
\[
\zeta_{\calQC}(w)-\sum_{\wt(\bl)<k}(a_{\bl}+\bN b_{\bl})\zeta_{\calQC}(\bl)\in\calZ_{\calQC,\leq k},
\]
and by the congruence in (iii) the $p$th component of this difference is $0$ for infinitely many primes $p$.
By Lemma~\ref{lem:cycl_q_primes}, the difference is therefore $0$, proving (ii).
\end{proof}

Since $1-q$ is relatively prime to $[p]_q$, the congruence in (iii) is equivalent to the one obtained by multiplying both sides by $(1-q)^k$.
Thus, when we use finite multiple harmonic $q$-series, the coefficient of the sum indexed by $\bl$ on the right-hand side is
$(a_{\bl}+p b_{\bl})(1-q)^{k-\wt(\bl)}$.
The resulting congruence for all sufficiently large primes is a special case of the relations among $\calQ$-multiple zeta values
considered by Takeyama--Tasaka~\cite[Eq.~(2.11)]{tt} (see also~\cite[Remark~2.9]{tt}).
Moreover, the proof of Corollary~\ref{cor:cycl_q_congruence} shows that if we require all the $b_{\bl}$ in (iii) to vanish, then the resulting condition is equivalent to
\[
\zeta_{\calQC}(w)\in\calZ_{\calQC,\leq k-1}.
\]
By Theorem~\ref{thm:cycl_q_iso}~(i), this is equivalent to $\zeta_{\calGC}(w)=0$.

For an index $\bk=(k_1,\dots,k_r)$, we write the finite multiple zeta value introduced by Kaneko--Zagier~\cite{kz} as
\[
\zeta_{\calA}(\bk):=\left(\sum_{0<n_1<\cdots<n_r<p}\frac 1{n_1^{k_1}\cdots n_r^{k_r}}\pmod p\right)_p\in\left(\prod_{p:\mathrm{prime}}\FF_p\right)/\left(\bigoplus_{p:\mathrm{prime}}\FF_p\right),
\]
where $\FF_p:=\ZZ/p\ZZ$. In this quotient, the two families $(a_p)_p,(b_p)_p$ represent the same element if and only if $a_p=b_p$ for all but finitely many primes $p$. The following specialization is closely related to the specialization of $\calQ$-multiple zeta values to finite multiple zeta values given by Takeyama--Tasaka~\cite[Theorem~2.8]{tt}.
\begin{Cor}\label{cor:qa_specialization}
The assignment given for each index $\bk$ by
\[
\zeta_{\calQA}(\bk)\mapsto\zeta_{\calA}(\bk)
\]
induces a well-defined homomorphism of $\QQ$-algebras.
In particular, the assignment
\[
\zeta_{\calGA}(\bk)\mapsto\zeta_{\calA}(\bk)
\]
induces a well-defined homomorphism of $\QQ$-algebras.
\end{Cor}

\begin{proof}
Let $w\in\frakH^1$ be a homogeneous element of weight $k$ and suppose that $\zeta_{\calQA}(w)=0$. By Corollary~\ref{cor:cycl_q_congruence}, there exist rational numbers $a_{\bl},b_{\bl}$ independent of $p$ such that, for every prime $p$,
\[
\zeta_{\calQC,p}(w)=\sum_{\wt(\bl)<k}(a_{\bl}+pb_{\bl})\zeta_{\calQC,p}(\bl).
\]
Multiply both sides by $(1-\eta_p)^k$. For $0<n<p$ we have
\[
[n]_{\eta_p}\equiv n\pmod{1-\eta_p}.
\]
Hence, for all sufficiently large primes $p$, we may reduce the equality modulo $1-\eta_p$. The right-hand side becomes $0$ since $k-\wt(\bl)>0$, and the left-hand side becomes the finite multiple harmonic sum defining $\zeta_{\calA}(w)$, reduced modulo $p$. Thus $\zeta_{\calA}(w)=0$. The first assertion now follows from the grading of $\calZ_{\calQA}$ and the harmonic relation. The second follows from Theorem~\ref{thm:cycl_q_iso}~(iii).
\end{proof}

\subsection{Proof of the Kaneko--Zagier-type theorem}\label{subsec:kz}
For a noncommutative formal power series $\Phi(X,Y)$ with complex coefficients, we write $\overline{\Phi(X,Y)}$ for the series obtained by taking the complex conjugate of each coefficient. For $u=f_{s_1}\cdots f_{s_r}\in\{f_3,f_5,\dots\}^\times$, in analogy with $\partial_u$, we put $D_u:=D_{s_r}\cdots D_{s_1}$ and set $D_{\varnothing}:=\mathrm{id}$. Let $w\in\frakH^1$ be a word of weight $k$. Fix a real number $x$ and a positive integer $M$. For all sufficiently small $\epsilon>0$, if $0<|n|\leq M$ then $n(x-\epsilon)\notin \ZZ$ and
\[
\fr_n(x-\epsilon)=\{n(x-\epsilon)\}=\{(-n)(-x+\epsilon)\}=\fr_{-n}(-x+\epsilon).
\]
For distinct $m,n$ in this range, we may also assume that $\fr_m(x-\epsilon)\neq \fr_n(x-\epsilon)$, so
\[
m\prec_{x-\epsilon}n\quad \Longleftrightarrow \quad -m\prec_{-x+\epsilon} -n.
\]
Thus, making the substitution $n_j\mapsto -n_j$ in the definition of $\zeta_{\calGC,M}^{\ext}(w)$, we obtain
\begin{align*}
\zeta_{\calGC,M}^{\ext}(w)(x-\epsilon)&=(-1)^k\overline{\sum_{\substack{0\leq s,a_1,\dots,a_{s+1}\\1\leq l_1,\dots,l_s\\(\{1\}^{a_1},l_1,\dots,\{1\}^{a_s},l_s,\{1\}^{a_{s+1}})=w}}\sum_{\substack{n_1\prec_{-x+\epsilon}\dots\prec_{-x+\epsilon} n_s\\0<|n_1|,\dots,|n_s|\leq M}}\frac 1{n_1^{l_1}\cdots n_s^{l_s}}\prod_{j=1}^{s+1}\frac{(-\pi i(y_j-y_{j-1}))^{a_j}}{a_j!}}\\
&=(-1)^k\overline{\zeta_{\calGC,M}^{\ext}(w)(-x+\epsilon)},
\end{align*}
where $y_0=0, y_{s+1}=1, y_j=\fr_{n_j}(-x+\epsilon)$. Letting first $\epsilon\down 0$ and then $M\to\infty$, we see from the right continuity of the finite sums, the uniform convergence in Lemma~\ref{lem:uniform}, and Proposition~\ref{prop:ext_limit} that the left-hand limit exists and satisfies
\[
\zeta_{\calGC}^{\ext}(w)(x-)=(-1)^k\overline{\zeta_{\calGC}^{\ext}(w)(-x)}.
\]
For $x\in\RR$ and $w\in\frakH^1$, put
\[
\zeta_\calGC^\jump(w)(x):=\zeta^{\ext}_\calGC(w)(x)-\zeta_{\calGC}^{\ext}(w)(x-).
\]
By Lemma~\ref{lem:uniform}, we have $\zeta_{\calGC}^\jump(w)(x)=0$ for every irrational $x$. At rational points we have the following result.

\begin{Prop}[Jump formula]\label{prop:jump}
For $w\in\frakH^1$ and any reduced fraction $\frac aN, \ N>0$, we have
\[
\zeta_{\calGC}^{\jump}(w)\left(\frac aN\right)=-\sum_{\substack{u\in\{f_3,f_5,\dots\}^\times\\u\neq \varnothing}}\frac{\rel(u)}{N^{|u|}}\zeta_{\calGC}^{\ext}(D_uw)\left(\frac aN\right).
\]
In particular, for fixed $w$ the left-hand side is $O(N^{-3})$ uniformly in $a$.
\end{Prop}

\begin{proof}
By linearity we may assume that $w$ is homogeneous of weight $k$. Choose an integer $b$ such that $ab\equiv 1\pmod N$. First, as in Proposition~\ref{prop:gc_psi_coeff}, put
\begin{align*}
\Psi_{\calGC,N}^\frakm(X,Y;b)&:=\left(\prod_{j=1}^{N-1}\left(1+\Psi_{\KZ}^{\frakm}(X,Y)\frac{2\pi i}{\eta_N^{jb}e^{-2\pi iX}-1}\right)\right)\Psi_{\KZ}^\frakm(X,Y)\\
\zeta_{\calGC,N}^{\frakm}(w;b)&:=[wY]\Psi_{\calGC,N}^\frakm(X,Y;b).
\end{align*}
Then
\[
\per(\zeta_{\calGC,N}^{\frakm}(w;b))=N^k\zeta_{\calGC}^{\ext}(w)\left(\frac aN\right).
\]
Next, the argument in the proof of Proposition~\ref{prop:cycl_motivic_partial} gives
\[
\partial_s\Psi_{\calGC,N}^{\frakm}(X,Y;b)=\overline{d}_s\Psi_{\calGC,N}^{\frakm}(X,Y;b).
\]
Hence Proposition~\ref{prop:df_sym}~(i) yields
\[
\partial_u(\zeta_{\calGC,N}^{\frakm}(w;b))=\zeta_{\calGC,N}^{\frakm}(D_uw;b).
\]
Since $D_uw$ is homogeneous of weight $k-|u|$, we obtain
\[
\per(\partial_u(\zeta_{\calGC,N}^{\frakm}(w;b)))=N^{k-|u|}\zeta_{\calGC}^{\ext}(D_uw)\left(\frac aN\right).
\]
Define an algebra homomorphism $\per^-$ on $\calH\otimes_\QQ\CC$ by
\[
\per^-(a\otimes z):=(-1)^l\per(a)z,\qquad a\in\calH_l,\ z\in\CC.
\]
Since the period of each element of $\calH$ is real, restricting Lemma~\ref{lem:per}~(i) to $\calH$ and extending by $\CC$-linearity gives
\[
\per^-=\sum_{u\in\{f_3,f_5,\dots\}^\times}\rel(u)(\per\circ\partial_u).
\]
By definition,
\[
\per^-(\Phi^\frakm_\KZ(X,Y))=\Phi_\KZ(-X,-Y),
\]
so
\begin{align*}
\per^-(\Psi_{\calGC,N}^\frakm(X,Y;b))&=-\left(\prod_{j=1}^{N-1}\left(1-\overline{\Psi_{\KZ}(-X,-Y)}\frac{2\pi i}{\eta_N^{jb}e^{-2\pi iX}-1}\right)\right)\overline{\Psi_{\KZ}(-X,-Y)}\\
&=-\overline{\per(\Psi_{\calGC,N}^\frakm(-X,-Y;-b))}.
\end{align*}
Comparing coefficients and combining the preceding identities, we obtain
\begin{align*}
N^k\zeta_{\calGC}^{\ext}(w)\left(\frac aN-\right)&=(-1)^k\overline{\per(\zeta^\frakm_{\calGC,N}(w;-b))}=\per^-(\zeta^\frakm_{\calGC,N}(w;b))\\
&=\sum_{u\in\{f_3,f_5,\dots\}^\times}\rel(u)\per(\zeta_{\calGC,N}^\frakm(D_uw;b))\\
&=\sum_{u\in\{f_3,f_5,\dots\}^\times}\rel(u) N^{k-|u|}\zeta_{\calGC}^{\ext}(D_uw)\left(\frac aN\right).
\end{align*}
Moving the term corresponding to the empty word to the left gives the desired identity. If $u\neq \varnothing$, then $|u|\geq 3$. Since the sum on the right is finite and each function is bounded, the estimate follows as well.
\end{proof}

\begin{Prop}[Variation formula]\label{prop:variation}
For $w\in\frakH^1$ and real numbers $s<t$, we have
\[
\zeta_{\calGC}^\ext(w)(t)-\zeta_\calGC^\ext(w)(s)=\pi i\int_s^t\zeta_{\calGC}^\ext(D_2w)(x)\,dx+\sum_{x\in\QQ\cap (s,t]}\zeta_\calGC^{\jump}(w)(x).
\]
The sum on the right converges absolutely.
\end{Prop}

We defer the proof of this formula to Section~\ref{subsec:variation} and first prove Theorem~\ref{thm:kz}.

\begin{Prop}\label{prop:gc_ext_constant}
For $w\in\frakH^1$, the function $\zeta^{\ext}_\calGC(w)$ is constant if and only if $\zeta_\calGC^{\ext}(D_{s,j}w)=0$ for every odd integer $s$ at least $3$ and every nonnegative integer $j$. In this case we also have $\zeta_{\calGC}^{\ext}(D_2w)=0$.
\end{Prop}

\begin{proof}
First suppose that $\zeta_{\calGC}^{\ext}(w)$ is constant. All its jumps vanish, so Proposition~\ref{prop:variation} implies that the integral of $\zeta_{\calGC}^{\ext}(D_2w)$ over any interval is $0$. Hence, for $x\in\RR$, right continuity gives
\begin{align*}
\zeta_{\calGC}^{\ext}(D_2w)(x)=\lim_{h\down 0}\frac 1h\int_x^{x+h}\zeta_\calGC^{\ext}(D_2w)(y)\,dy=0.
\end{align*}
We next prove by induction on $s$ that $\zeta_{\calGC}^{\ext}(D_sw)=0$ for every such $w$. Each letter of a nonempty word $u$ with $|u|\leq s$ and $u\neq f_s$ has weight less than $s$. Thus, writing $u=f_{s_1}\cdots f_{s_l}$, we first obtain $\zeta_{\calGC}^{\ext}(D_{s_1}w)=0$ by the induction hypothesis. In particular, the function on the left is constant, so we may apply the induction hypothesis to $D_{s_1}w$ as well. Repeating this argument gives $\zeta_{\calGC}^{\ext}(D_uw)=0$. Multiplying both sides of the jump formula in Proposition~\ref{prop:jump} by $N^s$ and using $\rel(f_s)=-2\zeta(s)$, we obtain
\[
0=2\zeta(s)\zeta_{\calGC}^{\ext}(D_sw)\left(\frac aN\right)-\sum_{s<|u|}\frac{\rel(u)}{N^{|u|-s}}\zeta_{\calGC}^{\ext}(D_uw)\left(\frac aN\right).
\]
If $|u|$ exceeds the maximum weight of the words occurring in $w$, then $D_uw=0$. Thus, for fixed $w,s$,
\[
2\zeta(s)\zeta_{\calGC}^{\ext}(D_sw)\left(\frac aN\right)=O\left(\frac 1N\right).
\]
Here we have used the boundedness of each function to estimate the error term. For any $x\in\RR$, take distinct reduced fractions $\frac aN$ approaching $x$ from the right. Then $N\to\infty$, so the assertion follows from right continuity and the fact that $\zeta(s)\neq 0$. This argument also covers the case $s=3$. We have thus shown that if $\zeta^{\ext}_\calGC(w)$ is constant, then $D_2w,D_sw\in\ker\zeta_{\calGC}^{\ext}$. In particular, $D_2,D_s$ preserve this kernel. Since $D_{s,0}=D_s, [D_2,D_{s,j}]=D_{s,j+1}$, each $D_{s,j}$ likewise maps every element with constant image into the kernel. This proves necessity. Conversely, let $A$ be the set of all $w$ such that $\zeta_\calGC^{\ext}(D_{s,j}w)=0$ for every odd integer $s$ at least $3$ and every nonnegative integer $j$. For $w\in A$, Proposition~\ref{prop:df_sym}~(ii) gives
\[
\zeta_\calGC^{\ext}(D_{s,j}D_2w)=\zeta_{\calGC}^{\ext}(D_2D_{s,j}w)-\zeta_{\calGC}^{\ext}(D_{s,j+1}w)=0,
\]
where the last equality holds because $D_2$ preserves $\ker\zeta_{\calGC}^\ext$, as shown above. Thus $D_2A\subset A$. Moreover, if $w\in A$, then $D_uw\in\ker\zeta_{\calGC}^{\ext}$ for every nonempty word $u$. By Proposition~\ref{prop:jump}, the function $\zeta_\calGC^{\ext}(w)$ has no jumps. It follows that for every nonnegative integer $m$, the function $\zeta_{\calGC}^{\ext}(D_2^mw)$ has no jumps. In particular, for $x\geq 0$ we have
\[
\zeta_{\calGC}^{\ext}(D_2^mw)(x)=\zeta_{\calGC}^{\ext}(D_2^mw)(0)+\pi i\int_0^x\zeta_{\calGC}^{\ext}(D_2^{m+1}w)(y)\,dy.
\]
The same identity holds for $x<0$ upon reversing the orientation of the integral. Since $D_2$ lowers the weight by $2$, we have $D_2^mw=0$ for all sufficiently large $m$. Applying Proposition~\ref{prop:variation} successively in descending order of $m$, we see that $\zeta_{\calGC}^{\ext}(w)$ is a polynomial in $x$. Since it has period $1$, it is constant.
\end{proof}
Thus for $\zeta_{\calGC}^{\ext}$ we have obtained a counterpart of Corollary~\ref{cor:sym_partial_kernel} for $\calZ_{\calGRS}$. We now use these results to prove the Kaneko--Zagier-type theorem.
\begin{proof}[Proof of Theorem~\ref{thm:kz}]
The case $k=0$ is clear. Now let $w\in\frakH^1$ be a homogeneous element of positive weight $k$. By Proposition~\ref{prop:gc_ext_constant}, Corollary~\ref{cor:sym_partial_zero}~(i), and Proposition~\ref{prop:df_sym}~(iii), with $s$ ranging over the odd integers at least $3$ and $j$ over the nonnegative integers, we have
\begin{align*}
\zeta_{\calGC}^{\ext}(w)=0&\ \Longleftrightarrow\ \zeta_{\calGC}^{\ext}(w)(0)=0,\quad\zeta_{\calGC}^{\ext}(D_{s,j}w)=0\quad\forall s,j,\\
\zeta_{\calGRS}(w)=0&\ \Longleftrightarrow\ \zeta_{\calGC}^{\ext}(w)(0)=0,\quad\zeta_{\calGRS}(D_{s,j}w)=0\quad\forall s,j.
\end{align*}
Indeed, we have
\[
\CT(\zeta_{\calGRS}(w))=\zeta_{\calRS}(w)=\zeta_{\calGC}^{\ext}(w)(0),
\]
and if the conditions involving all the $D_{s,j}$ in the second equivalence hold, then Corollary~\ref{cor:sym_partial_kernel} gives $\zeta_{\calGRS}(w)=c(\pi i)^k,\ c\in\QQ$. We then have $\CT(\zeta_{\calGRS}(w))=c(\pi i)^k$, so $c=0$ if this constant term is $0$. Since $D_{s,j}$ lowers the weight by $s+2j$, induction on $k$ gives
\[
\zeta_{\calGRS}(w)=0\quad \Longleftrightarrow\quad \zeta_{\calGC}^{\ext}(w)=0.
\]
Hence, by Theorem~\ref{thm:cycl_q_iso}~(i),
\[
\zeta_{\calGRS}(w)=0\quad \Longleftrightarrow\quad \zeta_{\calGC}(w)=0.
\]
The algebras $\calZ_{\calGRS},\calZ_{\calGC}$ are graded direct sums and both satisfy the harmonic relation. Together with Theorem~\ref{thm:sym_generate}, the preceding equivalence therefore gives the first isomorphism in (i). This isomorphism sends $-\pi i=\zeta_{\calGRS}(1)$ to $\zeta_{\calGC}(1)$, so in weight $k$ it maps $\pi i\calZ_{\calGRS,k-1}$ onto $\zeta_{\calGC}(1)\calZ_{\calGC,k-1}$. Passing to the quotients gives the second isomorphism. Finally, by Proposition~\ref{prop:gc_reverse},
\[
\overline{\zeta_{\calGC}(\bk)}=(-1)^{\wt(\bk)}\zeta_{\calGC}(\overleftarrow{\bk}).
\]
Componentwise complex conjugation is an automorphism of the graded $\QQ$-algebra $\calZ_{\calGC}$. Transporting this automorphism to $\calZ_{\calGRS}$ via the first isomorphism in (i) proves (ii).
\end{proof}

\subsection{Proof of the variation formula}\label{subsec:variation}

We call two reduced fractions $\frac aN<\frac{b}{M}$ adjacent if $bN-aM=1$. For a positive integer $N$, put
\[
\varphi_N(t):=\frac 1N\widehat{\zeta}^-\left(1;\frac tN\right)=\frac{2\pi i}{N(e^{\frac{2\pi it}N}-1)}.
\]
The definition gives, in particular, the identities
\begin{align*}
\varphi_N(t+N)&=\varphi_N(t)\\
\Res_{t=0}\varphi_N(t)&=1\\
\varphi_N(t)+\varphi_N(-t)&=-\frac{2\pi i}{N}\\
\varphi_N'(t)&=-\frac{\pi^2}{N^2\sin^2\frac{\pi t}{N}}\\
\varphi_N(s)\varphi_N(t)&=\varphi_N(s+t)(\varphi_N(s)-\varphi_N(-t)).
\end{align*}
We use these and similar identities without further comment.

Suppose that the adjacent reduced fractions $x=\frac aN<y=\frac bM$ satisfy $N\leq M\leq 2N$. Since
\[
(-M)a\equiv 1\pmod N,\quad Nb\equiv 1\pmod M,
\]
the product representations in the proof of Proposition~\ref{prop:jump} give, for $w\in\frakH^1$,
\begin{align*}
\zeta_{\calGC}^{\ext}(w)(x)&=N[wY]\left(\prod_{j=1}^{N-1}\left(1+N\Psi_{\KZ}\left(\frac XN,\frac YN\right)\varphi_N(-jM-X)\right)\right)\Psi_{\KZ}\left(\frac XN,\frac YN\right)\\
\zeta_{\calGC}^{\ext}(w)(y-)&=-M[wY]\left(\prod_{j=1}^{M-1}\left(1-M\overline{\Psi_{\KZ}\left(-\frac XM,-\frac YM\right)}\varphi_M(jN-X)\right)\right)\overline{\Psi_{\KZ}\left(-\frac XM,-\frac YM\right)}.
\end{align*}
To compare these expressions, we seek a noncommutative formal power series such that, for every $w\in\frakH^1$,
\[
[wY]\left(\prod_{j=1}^{N-1}\left(1+Y\varphi_N(-jM-X)\right)\right)Y=[wY]\left(\prod_{j=1}^{M-1}\left(1+\Psi(X,Y)\varphi_M(jN-X)\right)\right)\Psi(X,Y),
\]
where $\Psi(X,Y)$ denotes the series in question. Indeed, applying this identity with the substitution $Y\mapsto N\Psi_{\KZ}\left(\frac XN,\frac YN\right)$ to the first expression would put it in the same form as the second and thus allow us to compare them. Such a series $\Psi$ is not unique. We construct one satisfying, for each fixed word $w$,
\[
[w]\Psi(X,Y)=O(N^{1-\wt(w)}).
\]
We denote this series by $\Psi_{N,M}^{\rec}(X,Y)$, where ``rec'' stands for ``reciprocity.''

First, for $r\geq 1$, put $s_0=M-x_0,s_r=N-x_r$ and define a function of $x_0,\dots,x_r$ by
\begin{align*}
\Psi_{N,M}^{\com}(x_0,\dots,x_r):=\left(\frac{\pi}{M}\right)^{r-1}\int_{\Re(s_1)=c_1}\cdots\int_{\Re(s_{r-1})=c_{r-1}}\frac{\sin\frac{\pi(s_0-s_r)}{M}}{\prod_{j=0}^{r-1}\sin\frac{\pi(s_j-s_{j+1})}{M}}\prod_{j=1}^{r-1}\varphi_N(-s_j-x_j)\frac{ds_j}{2\pi i}.
\end{align*}
Here $0<c_1<\cdots<c_{r-1}<N$, and each contour is oriented upwards. For $r=1$ we interpret the right-hand side as $1$. We also set $\Psi_{N,M}^{\com}(x_0):=0$. For nonnegative integers $r, m_0,\dots,m_r$, put
\begin{align*}
\psi_{N,M}^{\rec}(X^{m_0}YX^{m_1}\cdots YX^{m_r})&:=[x_0^{m_0}\cdots x_r^{m_r}]\Psi_{N,M}^{\com}(x_0,\dots,x_r).
\end{align*}
We then define
\begin{align*}
\Psi^{\rec}_{N,M}(X,Y)=\sum_{w\in\{X,Y\}^\times}\psi^{\rec}_{N,M}(w)w.
\end{align*}
By definition, the component of $\Psi_{N,M}^{\rec}(X,Y)$ of degree $1$ in $Y$ is $Y$.

\begin{Lem}\label{lem:psi_bound}
The integral defining $\Psi_{N,M}^{\com}(x_0,\dots,x_r)$ converges absolutely in a neighborhood of the origin and defines a holomorphic function there that is independent of the choice of contours. Moreover, for each fixed word $w$ we have, uniformly for $N\leq M\leq 2N$,
\[
\psi_{N,M}^{\rec}(w)=O(N^{1-\wt(w)}).
\]
\end{Lem}

\begin{proof}
The cases $r=0,1$ follow immediately from the definition. Suppose that $r\geq 2$ and fix $0<c_1<\cdots<c_{r-1}<N$. Since $N\leq M$, for $x_0,\dots,x_r$ sufficiently close to the origin we have
\[
0<c_1+\Re(x_0)<M,\quad 0<c_j+\Re(x_j)<N,\quad 0<N-\Re(x_r)-c_{r-1}<M,\qquad 1\leq j<r.
\]
Thus each monotangent function is bounded on its contour. Moreover, since
\[
\left|\sin\frac{\pi s}{M}\right|^2=\sin^2\frac{\pi\Re(s)}{M}+\sinh^2\frac{\pi\Im(s)}{M}\geq \sin^2\frac{\pi\Re(s)}{M}\cosh^2\frac{\pi\Im(s)}{M},
\]
the absolute value of the integrand is bounded by a constant multiple of
\[
\prod_{j=0}^{r-1}e^{-\frac{\pi}{M}|\Im(s_j)-\Im(s_{j+1})|}.
\]
If we omit the last factor and take $\Im(s_j)-\Im(s_{j+1}),\ 0\leq j<r-1$ as our variables, the integral of this bound separates into a product of one-dimensional integrals. This gives absolute and locally uniform convergence, hence holomorphy near the origin. For any two choices of contours, we can take a common neighborhood of the origin and move the contours one at a time while preserving the inequalities above.
No pole is crossed, and the estimate above shows that the integrals over the upper and lower edges tend to $0$. Thus Fubini's theorem and Cauchy's integral theorem show that the integral is unchanged. Now take $c_j=\frac{jN}r$. Then the inequalities above hold for $|x_j|\leq \frac{N}{4r}$. Making the change of variables $s_j\mapsto Ns_j$ in the definition of $\Psi_{N,M}^{\com}$ gives
\begin{align*}
&\Psi_{N,M}^{\com}(x_0,\dots,x_r)\\*
&=\left(\frac{\pi}{M}\right)^{r-1}\int_{\Re(s_1)=\frac 1r}\cdots\int_{\Re(s_{r-1})=\frac{r-1}r}\frac{\sin\frac{N\pi(s_0-s_r)}{M}}{\prod_{j=0}^{r-1}\sin\frac{N\pi(s_j-s_{j+1})}{M}}\prod_{j=1}^{r-1}N\varphi_N(-Ns_j-x_j)\frac{ds_j}{2\pi i},
\end{align*}
where $s_0=\frac{M-x_0}N, s_r=1-\frac{x_r}N$. For fixed $r$, the sine in the numerator and the scaled monotangent factors are uniformly bounded. Since $1\leq \frac{M}{N}\leq 2$, the real part of each sine argument in the denominator, after division by $\pi$, lies at least $\frac 1{4r}$ away from every integer. Thus the same estimate as above gives
\[
\Psi_{N,M}^{\com}(x_0,\dots,x_r)=O(N^{1-r}).
\]
Hence, for $w=X^{m_0}YX^{m_1}\cdots YX^{m_r}$ with $r, w$ fixed, Cauchy's estimate gives
\[
|\psi_{N,M}^{\rec}(w)|\ll N^{1-r}\left(\frac{4r}{N}\right)^{m_0+\cdots+m_r}\ll N^{1-\wt(w)}.\qedhere
\]
\end{proof}

\begin{Lem}\label{lem:psi_diff}
Suppose that $N\leq M\leq 2N,\ r\geq 2$. Expand $\Psi_{N,M}^{\com}(x_0,\dots,x_r)$ in a Taylor series in $x_0,\dots,x_{r-1}$ about the origin. Each coefficient, regarded as a function of $x_r$, extends meromorphically to the half-plane $\Re(x_r)<N$. The following identities hold.
\begin{enumerate}[(i)]
\item We have
\begin{align*}
\Psi_{N,M}^{\com}(x_0,\dots,x_{r-1},x_r-M)-\Psi_{N,M}^{\com}(x_0,\dots,x_r)
&=\Psi_{N,M}^{\com}(x_0,\dots,x_{r-2},x_r)\varphi_N(x_r-x_{r-1}).
\end{align*}
\item We have
\begin{align*}
&\Psi_{N,M}^{\com}(x_0,\dots,x_{r-1},x_r-N)-\Psi_{N,M}^{\com}(x_0,\dots,x_r)\\
&=\sum_{j=1}^{r-1}\Psi_{N,M}^{\com}(x_0,\dots,x_j)\varphi_M(x_r-x_j-N)\Psi_{N,M}^{\com}(x_j,\dots,x_r).
\end{align*}
\end{enumerate}
\end{Lem}

\begin{proof}
Fix $x_r$ with $-M<\Re(x_r)<N$. We can then choose
\[
\max(0,N-M-\Re(x_r))<c_{r-1}<\min(N,N-\Re(x_r)).
\]
Take $x_0,\dots,x_{r-1}$ in a sufficiently small neighborhood of the origin. Since $0<N-\Re(x_r)-c_{r-1}<M$, the same argument as near the origin shows that the integral defining $\Psi_{N,M}^{\com}(x_0,\dots,x_r)$ converges absolutely and locally uniformly and is independent of the choice of contours satisfying the conditions above. Thus $\Psi_{N,M}^{\com}(x_0,\dots,x_r)$ extends holomorphically to this region. Setting $s_0=M-x_0,s_r=N-x_r$, we recall the defining integral representation
\begin{align*}
\Psi_{N,M}^{\com}(x_0,\dots,x_r)=\left(\frac{\pi}{M}\right)^{r-1}\int_{\Re(s_1)=c_1}\cdots\int_{\Re(s_{r-1})=c_{r-1}}\frac{\sin\frac{\pi(s_0-s_r)}{M}}{\prod_{j=0}^{r-1}\sin\frac{\pi(s_j-s_{j+1})}{M}}\prod_{j=1}^{r-1}\varphi_N(-s_j-x_j)\frac{ds_j}{2\pi i}.
\end{align*}
The sine in the numerator satisfies
\[
\left|\sin\frac{\pi(s_0-s_r)}{M}\right|\ll e^{\frac{\pi}{M}|\Im(x_r)|},
\]
and for the last factor in the denominator we have
\[
\left|\frac 1{\sin\frac{\pi(s_{r-1}-s_r)}{M}}\right|\ll 1.
\]
Estimating the remaining factors as in Lemma~\ref{lem:psi_bound}, we obtain, for fixed $N,M$ and uniformly as $\Re(x_r)$ ranges over any compact subset of $(-M,N)$,
\[
\Psi_{N,M}^{\com}(x_0,\dots,x_r)=O(e^{\frac{\pi}{M}|\Im(x_r)|}).
\]
The trigonometric addition formulas give
\[
\varphi_M(s-N+x_r)-\varphi_M(s+x_0)=\frac{\pi\sin\frac{\pi(s_0-s_r)}{M}}{M\sin\frac{\pi(s_0-s)}{M}\sin\frac{\pi(s-s_r)}{M}}.
\]
For $r\geq 2$, applying this identity in the definition of $\Psi_{N,M}^{\com}(x_0,\dots,x_r)$ and writing $s,c$ for $s_{r-1},c_{r-1}$, respectively, we obtain
\begin{align*}
&\Psi_{N,M}^{\com}(x_0,\dots,x_r)\\
&=\left(\frac{\pi}{M}\right)^{r-2}\int_{\Re(s_1)=c_1}\cdots\int_{\Re(s_{r-2})=c_{r-2}}\int_{\Re(s)=c}\frac{\sin\frac{\pi(s_0-s)}{M}}{\prod_{j=0}^{r-2}\sin\frac{\pi(s_j-s_{j+1})}{M}}\left(\prod_{j=1}^{r-2}\varphi_N(-s_j-x_j)\frac{ds_j}{2\pi i}\right)\\*
&\qquad\cdot(\varphi_M(s-N+x_r)-\varphi_M(s+x_0))\varphi_N(-s-x_{r-1})\frac{ds}{2\pi i}\\
&=\int_{\Re(s)=c}\Psi_{N,M}^{\com}(x_0,\dots,x_{r-2},N-s)(\varphi_M(s-N+x_r)-\varphi_M(s+x_0))\varphi_N(-s-x_{r-1})\frac{ds}{2\pi i}.
\end{align*}
The same estimates as above show that the two terms in parentheses can be integrated separately. We prove (i) for $0<\Re(x_r)<N$. Replacing $x_r$ by $x_r-M$ in this representation leaves the integrand unchanged, but $c$ now satisfies $N-\Re(x_r)<c<N$. Comparing the two contours by the residue theorem, we find that the difference of the two integrals is given by the residue at $s=N-x_r$,
\begin{align*}
&\Res_{s=N-x_r}\Psi_{N,M}^{\com}(x_0,\dots,x_{r-2},N-s)(\varphi_M(s-N+x_r)-\varphi_M(s+x_0))\varphi_N(-s-x_{r-1})\\
&=\Psi_{N,M}^{\com}(x_0,\dots,x_{r-2},x_r)\varphi_N(x_r-x_{r-1}).
\end{align*}
This proves (i). We next prove (ii) by induction on $r$ in the strip $N-M<\Re(x_r)<N$. Making the substitution $x_r\mapsto x_r-N$ in the integral representation above and subtracting the original expression gives
\begin{align*}
&\Psi_{N,M}^{\com}(x_0,\dots,x_{r-1},x_r-N)-\Psi_{N,M}^{\com}(x_0,\dots,x_r)\\
&=\int_{\Re(s)=c'}\Psi_{N,M}^{\com}(x_0,\dots,x_{r-2},N-s)\varphi_M(s-2N+x_r)\varphi_N(-s-x_{r-1})\frac{ds}{2\pi i}\\
&\qquad-\int_{\Re(s)=c}\Psi_{N,M}^{\com}(x_0,\dots,x_{r-2},N-s)\varphi_M(s-N+x_r)\varphi_N(-s-x_{r-1})\frac{ds}{2\pi i},
\end{align*}
where
\[
0<c<\min(N,N-\Re(x_r)),\quad \max(0,2N-M-\Re(x_r))<c'<N.
\]
In the first integral, make the substitution $s\mapsto s+N$ and compare the resulting contour with that of the second integral. The only possible pole of the integrand in the strip $c'-N<\Re(s)<c$ is at $s=-x_{r-1}$. Thus the residue theorem gives
\begin{align*}
&\int_{\Re(s)=c'-N}\Psi_{N,M}^{\com}(x_0,\dots,x_{r-2},-s)\varphi_M(s-N+x_r)\varphi_N(-s-x_{r-1})\frac{ds}{2\pi i}\\
&=\int_{\Re(s)=c}\Psi_{N,M}^{\com}(x_0,\dots,x_{r-2},-s)\varphi_M(s-N+x_r)\varphi_N(-s-x_{r-1})\frac{ds}{2\pi i}\\
&\qquad+\Psi_{N,M}^{\com}(x_0,\dots,x_{r-1})\varphi_M(x_r-x_{r-1}-N).
\end{align*}
Substituting this expression, we obtain
\begin{align*}
&\Psi_{N,M}^{\com}(x_0,\dots,x_{r-1},x_r-N)-\Psi_{N,M}^{\com}(x_0,\dots,x_r)\\
&=\int_{\Re(s)=c}(\Psi_{N,M}^{\com}(x_0,\dots,x_{r-2},-s)-\Psi_{N,M}^{\com}(x_0,\dots,x_{r-2},N-s))\varphi_M(s-N+x_r)\varphi_N(-s-x_{r-1})\frac{ds}{2\pi i}\\
&\qquad+\Psi_{N,M}^{\com}(x_0,\dots,x_{r-1})\varphi_M(x_r-x_{r-1}-N).
\end{align*}
When $r=2$, the integrand is $0$, which proves (ii). When $r\geq 3$, the induction hypothesis gives
\begin{align*}
&\Psi_{N,M}^{\com}(x_0,\dots,x_{r-2},-s)-\Psi_{N,M}^{\com}(x_0,\dots,x_{r-2},N-s)\\
&=\sum_{j=1}^{r-2}\Psi_{N,M}^{\com}(x_0,\dots,x_j)\varphi_M(-s-x_j)\Psi_{N,M}^{\com}(x_j,\dots,x_{r-2},N-s).
\end{align*}
Substituting this and using the identity
\[
\varphi_M(s-N+x_r)\varphi_M(-s-x_j)=\varphi_M(x_r-x_j-N)(\varphi_M(s-N+x_r)-\varphi_M(s+x_j)),
\]
we obtain the desired equality from the integral representation above. Finally, consider the individual Taylor coefficients in $x_0,\dots,x_{r-1}$. Since $\Psi_{N,M}^\com(x_0,x_1)=1$, we may assume by induction on $r$ that each coefficient on the right-hand side of (i) is meromorphic in $\Re(x_r)<N$. Repeatedly using (i) to define the value at $x_r-M$ in terms of the value at $x_r$ extends each coefficient meromorphically to $\Re(x_r)<N$. By the identity theorem, (ii) also holds throughout this half-plane.
\end{proof}

\begin{Lem}
Let $N,M$ be coprime integers satisfying $N\leq M\leq 2N$. For every $w\in\frakH^1$, we have
\[
[wY]\left(\prod_{j=1}^{N-1}\left(1+Y\varphi_N(-jM-X)\right)\right)Y=[wY]\left(\prod_{j=1}^{M-1}\left(1+\Psi^{\rec}_{N,M}(X,Y)\varphi_M(jN-X)\right)\right)\Psi^{\rec}_{N,M}(X,Y).
\]
\end{Lem}

\begin{proof}
By linearity we may assume that $w$ is a word. Let $r$ be the number of occurrences of $Y$ in $wY$. If $r=1$, both sides are $1$, so we assume that $r\geq 2$. First, when $x_0=0,x_r=N-M$, we have $s_0=s_r=M$. The numerator in the defining integral therefore gives
\[
\Psi_{N,M}^{\com}(0,x_1,\dots,x_{r-1},N-M)=0.
\]
Setting $x_r=N-jM$ in Lemma~\ref{lem:psi_diff}~(i) gives
\begin{align*}
&\Psi_{N,M}^{\com}(0,x_1,\dots,x_{r-1},N-(j+1)M)-\Psi_{N,M}^{\com}(0,x_1,\dots,x_{r-1},N-jM)\\
&=\Psi_{N,M}^{\com}(0,x_1,\dots,x_{r-2},N-jM)\varphi_N(-jM-x_{r-1}).
\end{align*}
Since $N,M$ are coprime, we have $N\nmid jM$ for $1\leq j<N$. Hence $\varphi_N(-jM-x_{r-1})$ is holomorphic near $x_{r-1}=0$. Iterating the identity above, we obtain by induction on $r$
\[
\Psi_{N,M}^{\com}(0,x_1,\dots,x_{r-1},N-NM)=\sum_{0<j_1<\cdots<j_{r-1}<N}\prod_{l=1}^{r-1}\varphi_N(-j_lM-x_l).
\]
Next, setting $x_r=(j+1-M)N$ in Lemma~\ref{lem:psi_diff}~(ii) gives
\begin{align*}
&\Psi_{N,M}^{\com}(x_0,\dots,x_{r-1},(j-M)N)\\
&=\Psi_{N,M}^{\com}(x_0,\dots,x_{r-1},(j+1-M)N)\\
&\qquad+\sum_{k=1}^{r-1}\Psi_{N,M}^{\com}(x_0,\dots,x_k)\varphi_M(jN-x_k)\Psi_{N,M}^{\com}(x_k,\dots,x_{r-1},(j+1-M)N).
\end{align*}
Applying this formula successively for $j=1,\dots,M-1$, we obtain by induction
\begin{align*}
&\Psi_{N,M}^{\com}(x_0,\dots,x_{r-1},N-NM)\\
&=\sum_{s=1}^r\sum_{0=k_0<k_1<\cdots<k_s=r}\sum_{0<j_1<\cdots<j_{s-1}<M}\left(\prod_{l=1}^s\Psi_{N,M}^{\com}(x_{k_{l-1}},\dots,x_{k_l})\right)\prod_{l=1}^{s-1}\varphi_M(j_lN-x_{k_l}),
\end{align*}
where $x_r=0$ on the right-hand side. Setting $x_0=0$ and comparing this with our first expression gives
\begin{align*}
&\sum_{0<j_1<\cdots<j_{r-1}<N}\prod_{l=1}^{r-1}\varphi_N(-j_lM-x_l)\\
&=\sum_{s=1}^r\sum_{0=k_0<k_1<\cdots<k_s=r}\sum_{0<j_1<\cdots<j_{s-1}<M}\left(\prod_{l=1}^s\Psi_{N,M}^{\com}(x_{k_{l-1}},\dots,x_{k_l})\right)\prod_{l=1}^{s-1}\varphi_M(j_lN-x_{k_l}).
\end{align*}
Write $w=YX^{m_1}\cdots YX^{m_{r-1}}$. Comparing the coefficients of $x_1^{m_1}\cdots x_{r-1}^{m_{r-1}}$ on both sides, we can write the resulting identity as
\[
[wY]\left(\prod_{j=1}^{N-1}\left(1+Y\varphi_N(-jM-X)\right)\right)Y=[wY]\left(\prod_{j=1}^{M-1}\left(1+\Psi^{\rec}_{N,M}(X,Y)\varphi_M(jN-X)\right)\right)\Psi^{\rec}_{N,M}(X,Y),
\]
as required.
\end{proof}
Suppose that the adjacent reduced fractions $x=\frac aN<y=\frac bM$ satisfy $N\leq M\leq 2N$. The finite product identity in the preceding lemma holds for the coefficients of all words beginning with $Y$ and ending with $Y$. Thus, before we extract coefficients, every word in the difference of the two series begins with $X$ or ends with $X$. This property is preserved when we substitute $N\Psi_{\KZ}(\frac XN,\frac YN)$ for $Y$. Hence
\begin{align*}
&\zeta_{\calGC}^{\ext}(w)(x)\\*
&=[wY]\left(\prod_{j=1}^{M-1}\left(1+\Psi_{N,M}^{\rec}
\left(X,N\Psi_{\KZ}\left(\frac XN,\frac YN\right)\right)\varphi_M(jN-X)\right)\right)\Psi_{N,M}^{\rec}
\left(X,N\Psi_{\KZ}\left(\frac XN,\frac YN\right)\right)\\
&\zeta_{\calGC}^{\ext}(w)(y-)\\*
&=-M[wY]\left(\prod_{j=1}^{M-1}\left(1-M\overline{\Psi_{\KZ}\left(-\frac XM,-\frac YM\right)}\varphi_M(jN-X)\right)\right)\overline{\Psi_{\KZ}\left(-\frac XM,-\frac YM\right)}.
\end{align*}
To compare these expressions, we first prove the following lemma. In the proofs below, we call the two series on the right, before coefficient extraction, the first and second finite products, respectively. We include the factor $-M$ in the second product.
\begin{Lem}\label{lem:psi_comp}
Let $N,M$ be coprime positive integers satisfying $N\leq M\leq 2N$.
The term of lowest degree in
\begin{align*}
&\Psi_{N,M}^{\rec}
\left(X,N\Psi_{\KZ}\left(\frac XN,\frac YN\right)\right)
+M\overline{\Psi_{\KZ}
\left(-\frac XM,-\frac YM\right)}
\end{align*}
is
\[
-\frac{\pi i}{NM}[X,Y^2].
\]
\end{Lem}

\begin{proof}
As $N,M$ are coprime, we can choose integers $a,b$ satisfying $bN-aM=1$. Put $x=\frac aN,y=\frac bM$. Since $\Phi_{\KZ}(X,0)=1$ and $\Psi_{N,M}^{\com}(x_0,x_1)=1$, the two series
\begin{align*}
\Psi_{N,M}^{\rec}
\left(X,N\Psi_{\KZ}\left(\frac XN,\frac YN\right)\right),\quad -M\overline{\Psi_{\KZ}\left(-\frac XM,-\frac YM\right)}
\end{align*}
both have linear part $Y$, and every other term contains at least two occurrences of $Y$. The formula obtained by grouping runs of ones shows directly that $\zeta_{\calGC}^{\ext}$ is constant for the indices $(1),(1,1),(2)$. Thus the coefficients of $YY,YYY,YXY$ agree in the two finite products. In particular, agreement of the coefficients of $YY$ shows that the two series above agree through degree two. Hence the corresponding terms involving at least two copies of these series differ only in degrees four and higher. It follows that, through degree three, the first finite product minus the second agrees with
\begin{align*}
\Psi_{N,M}^{\rec}
\left(X,N\Psi_{\KZ}\left(\frac XN,\frac YN\right)\right)+M\overline{\Psi_{\KZ}\left(-\frac XM,-\frac YM\right)}.
\end{align*}
In degrees at most three, all coefficients of this difference except possibly those of $XYY,YYX$ are $0$. We therefore write its part of degree at most three as
\[
uXYY+vYYX,\qquad u,v\in\CC.
\]
The cubic part of $\Psi_{\KZ}(X,Y)$ containing exactly two occurrences of $Y$ is
\[
\zeta(2)(2YXY-XYY-YYX),
\]
so the definition of $\psi^{\rec}_{N,M}$ gives
\begin{align*}
ux_0+vx_2&=[t]\Psi_{N,M}^{\com}(tx_0,tx_1,tx_2)+\zeta(2)\left(\frac 1{N^2}-\frac 1{M^2}\right)(2x_1-x_0-x_2).
\end{align*}
If $x_1=\frac{x_0+x_2}2$, the second term on the right vanishes. Taking $r=2,c=\frac N2$ in the integral representation obtained in the proof of Lemma~\ref{lem:psi_diff} gives
\begin{align*}
\Psi_{N,M}^{\com}(tx_0,tx_1,tx_2)=\int_{\Re(s)=c}(\varphi_M(s-N+tx_2)-\varphi_M(s+tx_0))\varphi_N(-s-tx_1)\frac{ds}{2\pi i}.
\end{align*}
We take $s+tx_1$ as the new variable and denote it again by $s$. For sufficiently small $t$, we may move the contour back to its original position without crossing a pole. Thus
\begin{align*}
ux_0+vx_2&=[t]\Psi_{N,M}^{\com}(tx_0,tx_1,tx_2)\\
&=[t]\Psi_{N,M}^{\com}(t\frac{x_0-x_2}2,0,-t\frac{x_0-x_2}2)\\
&=\frac{x_0-x_2}2[t]\Psi_{N,M}^{\com}(t,0,-t).
\end{align*}
Extracting the coefficient of $t$ in the integral representation above, we obtain
\begin{align*}
[t]\Psi_{N,M}^{\com}(t,0,-t)&=-\int_{\Re(s)=c}(\varphi'_M(s-N)+\varphi'_M(s))\varphi_N(-s)\frac{ds}{2\pi i}\\
&=-\int_{\Re(s)=c}\varphi'_M(s)(\varphi_N(s)+\varphi_N(-s))\frac{ds}{2\pi i}\\
&=\frac 1N[\varphi_M(s)]_{c-i\infty}^{c+i\infty}\\
&=-\frac{2\pi i}{NM}.
\end{align*}
In the second equality we replaced $s$ by $N-s$ in the first term, and in the third we used $\varphi_N(s)+\varphi_N(-s)=-\frac{2\pi i}{N}$. Thus
\[
u=-v=-\frac{\pi i}{NM},
\]
as desired.
\end{proof}

Since $\overline{d}_2(Y)=[X,Y^2]$, the contribution of the cubic term in the preceding lemma to the full finite product gives rise to the operator $D_2$, which lowers the weight by $2$. In this respect, the next lemma is analogous to the asymptotic modularity of multiple Eisenstein series proved by Bachmann--Kanno~\cite[Proposition~4.1]{bka}. Indeed, putting $\tau_N=\frac 1{N-\tau}$, they showed that for each index $\bk$ of maximal height and weight $k$, there exists a constant $C\geq 0$ such that, as $N\to\infty$,
\[
\tau_N^k\zeta_{\calG}(\bk)(\tau_N)-\zeta_\calG(\bk)(\tau)=\pi i\tau_N(\delta_2\zeta_{\calG}(\bk))(\tau)+O\left(\frac{\ln^C N}{N^2}\right)
\]
locally uniformly on the upper half-plane. Using the estimate of Kina~\cite[Lemma~2.6]{ki} in the proof of~\cite[Proposition~4.1]{bka}, one can in fact take $C=0$.
\begin{Lem}\label{lem:gc_modular}
Let $x=\frac aN<y=\frac bM$ be adjacent reduced fractions and let $w\in\frakH^1$. If $N\leq M\leq 2N$, then
\begin{align*}
\zeta_{\calGC}^{\ext}(w)(y-)-\zeta_{\calGC}^{\ext}(w)(x)=\pi i(y-x)\zeta_\calGC^{\ext}(D_2w)(y-)+O(N^{-3}).
\end{align*}
\end{Lem}

\begin{proof}
In what follows, $O$-estimates for noncommutative formal power series refer to the coefficient of each fixed word. By linearity we may assume that $w$ is a word. Write
\begin{align*}
A&:=\Psi_{N,M}^{\rec}\left(X,N\Psi_{\KZ}\left(\frac XN,\frac YN\right)\right)\\
B&:=-M\overline{\Psi_{\KZ}\left(-\frac{X}{M},-\frac{Y}{M}\right)}.
\end{align*}
By Lemma~\ref{lem:psi_bound}, the coefficient of any fixed word $u$ in either series is $O(N^{1-\wt(u)})$. Indeed, substituting a series with zero constant term and the same bound for $Y$ preserves the bound. Thus each coefficient of degree at least four is $O(N^{-3})$. By Lemma~\ref{lem:psi_bound} we have
\[
A=Y+O(N^{-1}),\quad B=Y+O(N^{-1}),
\]
and by Lemma~\ref{lem:psi_comp},
\begin{align*}
B-A&=\frac{\pi i}{NM}[X,Y^2]+O(N^{-3}).
\end{align*}
We also write $u(X,Y)$ for a word $u$ viewed as a polynomial in $X,Y$. Using the fact that $\overline{d}_2$ is a derivation and the estimates above, we obtain, for each fixed word $u$,
\begin{align*}
u(X,B)-u(X,A)&=\sum_{u_1Yu_2=u}u_1(X,A)(B-A)u_2(X,B)\\
&=\frac{\pi i}{NM}\overline{d}_2(u)+O(N^{-3}).
\end{align*}
Put
\[
P(X,Y)=\left(\prod_{j=1}^{M-1}(1+Y\varphi_M(jN-X))\right)Y.
\]
Every word occurring in $P(X,Y)$ begins with $Y$ and ends with $Y$, so it has the form $uY,\ u\in\frakH^1$. For each such $u$, Lemma~\ref{lem:uniform} and
Proposition~\ref{prop:ext_limit} show that the common value of the two sides of
\[
[uY]P(X,B)=\zeta_{\calGC}^{\ext}(u)(y-)
\]
is bounded uniformly in $N,M$. Since the linear part of $B$ is $Y$, induction on the weight of a word shows that each coefficient of $P(X,Y)$ is also bounded uniformly in $N,M$. Moreover, $B=Y+O(N^{-1})$ implies $P(X,B)=P(X,Y)+O(N^{-1})$. We thus obtain
\begin{align*}
[wY](P(X,B)-P(X,A))&=\sum_{\wt(u)<\wt(w)}([u]P(X,Y))[wY](u(X,B)-u(X,A))\\
&=\frac{\pi i}{NM}[wY]\overline{d}_2(P(X,Y))+O(N^{-3})\\
&=\frac{\pi i}{NM}[wY]\overline{d}_2(P(X,B))+O(N^{-3}).
\end{align*}
Hence, by Proposition~\ref{prop:df_sym}~(i),
\begin{align*}
\zeta_{\calGC}^{\ext}(w)(y-)-\zeta_{\calGC}^{\ext}(w)(x)
&=[wY](P(X,B)-P(X,A))\\
&=\frac{\pi i}{NM}[wY]\overline{d}_2(P(X,B))+O(N^{-3})\\
&=\frac{\pi i}{NM}\zeta_{\calGC}^{\ext}(D_2w)(y-)+O(N^{-3}).
\end{align*}
Since $\frac 1{NM}=y-x$, this proves the desired identity.
\end{proof}

Finally, we use the preceding lemma to prove Proposition~\ref{prop:variation}.
\begin{proof}
By dividing the interval at the integers and translating each subinterval by an integer, we may assume by periodicity that $0\leq s<t\leq 1$. There are at most $d+1$ reduced fractions of denominator $d$ in $[0,1]$, and each jump is $O(d^{-3})$ by Proposition~\ref{prop:jump}. The sum of the jumps therefore converges absolutely. Put
\begin{align*}
f(x):=\zeta_{\calGC}^{\ext}(w)(x)-\sum_{u\in \QQ\cap(0,x]}\zeta_{\calGC}^{\jump}(w)(u)-\pi i\int_0^x\zeta_{\calGC}^{\ext}(D_2w)(u)\,du.
\end{align*}
By Lemma~\ref{lem:uniform} and Proposition~\ref{prop:ext_limit}, the integrand is a uniform limit of piecewise continuous functions and hence is Riemann integrable. The sum in the second term converges uniformly and cancels exactly the jumps of the first term, which is right-continuous and has left-hand limits. Thus $f$ is continuous. Let $x=\frac aN<y=\frac bM$ be adjacent reduced fractions in $[0,1]$. If $x<\frac cd<y$, then, as is well known, we can write
\[
c=la+mb,\quad d=lN+mM,\qquad l=bd-cM>0, m=cN-ad>0
\]
with positive integers $l,m$. Thus every reduced fraction in this open interval has denominator at least $N+M$. First suppose that $N\leq M\leq 2N$. In $f(y)-f(x)$, subtracting the jump at $y$ gives
\[
\zeta_{\calGC}^{\ext}(w)(y)-\zeta_{\calGC}^{\jump}(w)(y)=\zeta_{\calGC}^{\ext}(w)(y-).
\]
Moreover, the sum of the absolute values of the jumps in the interior satisfies
\[
\sum_{t\in \QQ\cap(x,y)}|\zeta_{\calGC}^{\jump}(w)(t)|\ll\sum_{1\leq l,m}\frac 1{(lN+mM)^3}\leq \frac 1{N^3}\sum_{1\leq l,m}\frac 1{(l+m)^3}\ll\frac 1{N^3}.
\]
It follows from Lemma~\ref{lem:gc_modular} that
\[
f(y)-f(x)=\pi i\int_x^y(\zeta_{\calGC}^{\ext}(D_2w)(y-)-\zeta_{\calGC}^{\ext}(D_2w)(u))\,du+O(N^{-3}).
\]
Combining this with $y-x=\frac 1{NM}$ gives
\begin{align*}
\frac{|f(y)-f(x)|}{y-x}\leq\pi\sup_{x<u<y}|\zeta_{\calGC}^{\ext}(D_2w)(y-)-\zeta_{\calGC}^{\ext}(D_2w)(u)|+O(N^{-1}).
\end{align*}
Given $\epsilon>0$, by Lemma~\ref{lem:uniform} and Proposition~\ref{prop:ext_limit} we may choose a positive integer $L$ so large that, for every $u\in[0,1]$,
\[
|\zeta_{\calGC}^{\ext}(D_2w)(u)-\zeta_{\calGC,L}^{\ext}(D_2w)(u)|\leq\frac{\epsilon}{4\pi}.
\]
The same estimate holds for the left-hand limits at $y$. Fix such an $L$. Then $\zeta_{\calGC,L}^{\ext}(D_2w)$ is a polynomial on each of the open intervals cut out by finitely many rational points. Let $C$ be a common upper bound for the absolute values of the derivatives of these polynomials on their respective intervals. Every reduced fraction in $(x,y)$ has denominator at least $N+M$. Hence, for sufficiently large $N$, the interval $(x,y)$ contains no rational breakpoint of $\zeta_{\calGC,L}^{\ext}$. Thus, for $x<u<y$, we obtain from $y-x=\frac 1{NM}\leq \frac 1{N^2}$ the estimate
\begin{align*}
|\zeta_{\calGC}^{\ext}(D_2w)(y-)-\zeta_{\calGC}^{\ext}(D_2w)(u)|\leq \frac{\epsilon}{2\pi}+|\zeta_{\calGC,L}^{\ext}(D_2w)(y-)-\zeta_{\calGC,L}^{\ext}(D_2w)(u)|\leq \frac{\epsilon}{2\pi}+\frac{C}{N^2}.
\end{align*}
It follows that
\begin{align*}
\frac{|f(y)-f(x)|}{y-x}\leq \frac{\epsilon}{2}+O(N^{-1}).
\end{align*}
Hence there exists a positive integer $K$ such that, for all adjacent reduced fractions $x=\frac aN<y=\frac bM$ satisfying $K\leq N\leq M\leq 2N$,
\[
|f(y)-f(x)|\leq\epsilon (y-x).
\]
We now show that this inequality holds for all $0\leq x<y\leq 1$. Between two adjacent reduced fractions $x=\frac aN<y=\frac bM$ insert the mediant $z=\frac{a+b}{N+M}$. Since
\[
N(a+b)-a(N+M)=b(N+M)-M(a+b)=bN-aM=1,
\]
the pairs $x,z$ and $z,y$ are again pairs of adjacent reduced fractions. Suppose first that $K,M\leq N$. Since
\[
K\leq N\leq N+M\leq 2N,
\]
we have $|f(z)-f(x)|\leq \epsilon(z-x)$ on the left subinterval. On the right subinterval, the denominator of the left endpoint is again at least $K$ and is greater than that of the right endpoint. We can therefore repeat the subdivision on the right subinterval. Denoting the last point inserted by $z'$, we sum the resulting inequalities and use the triangle inequality to obtain
\[
|f(y)-f(x)|\leq |f(y)-f(z')|+\epsilon(z'-x).
\]
As we repeat this subdivision, $z'$ tends to $y$. The continuity of $f$ therefore gives $|f(y)-f(x)|\leq \epsilon(y-x)$. Now let $N,M$ satisfy the more general condition $N+M\geq K$. Applying the case just proved to the right subinterval gives
\[
|f(y)-f(z)|\leq \epsilon(y-z).
\]
The sum of the denominators of the endpoints of the left subinterval is also at least $K$. Repeating the subdivision on the left subinterval, we obtain a sequence of points converging to $x$, so the same argument gives $|f(y)-f(x)|\leq \epsilon(y-x)$. Finally, start with $\frac 01, \frac 11$ and repeatedly subdivide all intervals between consecutive points simultaneously. After $n$ subdivisions, the sum of the denominators of the endpoints of each subinterval is at least $n+2$. The length of the subinterval is the reciprocal of their product and hence is at most $\frac 1{n+1}$. Thus, if $n+2\geq K$, the inequality applies to every subinterval and consequently holds between any two points of the partition. The union of these sets of partition points is dense in $[0,1]$. By continuity of $f$, we obtain, for all $0\leq x<y\leq 1$,
\[
|f(y)-f(x)|\leq \epsilon(y-x).
\]
Since $\epsilon>0$ was arbitrary, $f$ is constant. The desired identity now follows from the definition of $f$.
\end{proof}

\subsection{Families of relations}\label{subsec:gc_relations}

The second identity in (i) below is an Eisenstein analogue of Murahara's derivation relation for finite multiple zeta values~\cite{mu1} (see also Horikawa--Murahara--Oyama~\cite[Theorem~3.1]{homo}). Taking limits in Theorem~\ref{thm:1var_cycl_derivation} gives the following result.
\begin{Thm}[Derivation relations]
The following assertions hold.
\begin{enumerate}[(i)]
\item For every positive integer $n$ and every $w\in\QQ\oplus Y\mathfrak{H}$, we have
\begin{align*}
\zeta_\calF(\partial_n(wX)X^{-1})&=(-1)^{n+1}\zeta_\calF(n)\zeta_\calF(w),\qquad \calF\in\{\calGC,\calGRS\}\\
\zeta_\calF(\partial_n(wX)X^{-1})&=0,\qquad \calF\in\{\calGA,\calGS\}.
\end{align*}
\item In the ring of formal power series in $u$, for every $w\in\QQ\oplus Y\mathfrak{H}$ we have
\begin{align*}
\zeta_\calF(\Delta_u(wX)X^{-1})&=\zeta_\calF(w)\zeta_\calF\left(\frac 1{1+Yu}\right),\qquad \calF\in\{\calGC,\calGRS\}\\
\zeta_\calF(\Delta_u(wX)X^{-1})&=\zeta_\calF(w),\qquad \calF\in\{\calGA,\calGS\}.
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
Letting $x\to-i\infty$ in the identities for $\chi_\calGC$ in Theorem~\ref{thm:1var_cycl_derivation} and applying Proposition~\ref{prop:gc_limit} gives the first identity in each of (i) and (ii) for $\calF=\calGC$.

On the other hand, for every positive integer $n$, the definition gives
\[
\zeta_\calGC(1)=-i\varpi,\quad \zeta_\calGC(2n)=\frac{2\zeta(2n)}{\pi^{2n}}\varpi^{2n},\quad \zeta_\calGC(2n+1)=0,
\]
so Euler's formula implies that $\zeta_\calGA(n)=0$. Thus, by the identity of Ihara--Kaneko--Zagier~\cite[Eq.~(4.6)]{ikz} and Proposition~\ref{prop:gc_harmonic},
\begin{align*}
\zeta_\calGA\left(\frac1{1+Yu}\right)&=\exp\left(-\sum_{n=1}^\infty\frac{\zeta_\calGA(n)}nu^n\right)=1.
\end{align*}
This proves the second identity in each of (i) and (ii) for $\calF=\calGA$. The remaining cases follow from Theorem~\ref{thm:kz}~(i).
\end{proof}

For nonempty indices $\bk,\bl$ admissible at both ends, the identity
\[
\zeta_{\calRS}(({}_{\down}(\bk*\bl)_{\down})^{\vee})=0
\]
was proved by Hirose~\cite[Theorem~9]{hi2}. It can be viewed as an analogue of the linear part of Kawashima's relation~\cite[Corollary~5.5]{kaw}. In our earlier work~\cite{ma1}, we gave an analogue of Hirose's relation for finite multiple harmonic $q$-series at roots of unity. Combining that result with Theorem~\ref{thm:cycl_q_iso}~(i) gives the following Eisenstein analogue.
\begin{Thm}[Kawashima-type relation]
Let $\calF\in\{\calGC,\calGRS\}$. For nonempty indices $\bk,\bl$ admissible at both ends, we have
\begin{align*}
\zeta_\calF(({}_{\down}(\bk*\bl)_{\down})^\vee)&=0.
\end{align*}
\end{Thm}

\begin{proof}
By our earlier result~\cite[Theorem~2.5]{ma1}, we have
\[
\zeta_\calQC(({}_{\down}(\bk\hast\bl)_{\down})^\vee)=0.
\]
Put $k=\wt(\bk)+\wt(\bl)-2$.
Since the part of maximal weight in $\bk\hast\bl$ is $\bk*\bl$
and the Hoffman dual preserves weight, we obtain
\[
\zeta_\calQC(({}_{\down}(\bk*\bl)_{\down})^\vee)
\in\calZ_{\calQC,\leq k-1}.
\]
The case $\calF=\calGC$ follows from Theorem~\ref{thm:cycl_q_iso}~(i) and the case $\calF=\calGRS$ from Theorem~\ref{thm:kz}~(i).
\end{proof}
Taking the limit $x\to i\infty$ in Corollary~\ref{cor:cycl_cyclic_analog}~(i) and applying Proposition~\ref{prop:gc_limit} and Theorem~\ref{thm:kz}~(i) gives the following result.
\begin{Cor}\label{cor:gc_cyclic_analog}
Let $\calF\in\{\calGC,\calGRS\}$. For every nonempty index $\bk=(k_1,\dots,k_r)$ of maximal height, we have
\begin{align*}
\sum_{i=1}^r\zeta_\calF(({}_{\down}(k_{i+1},\dots,k_r,k_1,\dots,k_i)_{\down})^{\vee})=(-1)^{r-1}\zeta_{\calF}(\{1\}^{k-2}),
\end{align*}
where $k:=\wt(\bk)$.
\end{Cor}

For an index $\bk$, put
\begin{align*}
\zeta_{\calGC}^t(\bk):=\zeta_{\calGC}(S^t(\bk)),\quad \zeta_{\calGA}^t(\bk):=\zeta_{\calGA}(S^t(\bk))
\end{align*}
and denote the $N$th component of $\zeta_{\calGC}^t(\bk)$ by $\zeta_{\calGC,N}^t(\bk)$. In the ring of formal power series in $u,v,w$, define
\begin{align*}
\Phi_{\calGC}^t(u,v,w)&:=\sum_{0\leq k,r,s}\left(\sum_{\bk\in I(k,r,s)}\zeta_{\calGC}^t(\bk)\right)u^{k-r-s}v^{r-s}w^s\\
\Phi_{\calGC,0}^t(u,v,w)&:=\sum_{0< k,r,s}\left(\sum_{\bk\in I_0(k,r,s)}\zeta_{\calGC}^t(\bk)\right)u^{k-r-s}v^{r-s}w^{s-1}.
\end{align*}
We give analogous definitions with $\calGC$ replaced by $\calGA$. We denote the $N$th components of $\Phi_{\calGC}^t, \Phi_{\calGC,0}^t$ by $\Phi_{\calGC,N}^t,\Phi_{\calGC,0,N}^t$, respectively. Bachmann--Takeyama--Tasaka~\cite[Proposition~4.2]{btt2} established Ohno--Zagier-type relations for refined symmetric multiple zeta values and their star versions. Li--Pan~\cite[Theorem~1.3]{lp} gave an Ohno--Zagier-type relation for interpolated finite multiple harmonic $q$-series at roots of unity. We obtain the following analogue.

\begin{Thm}\label{thm:gc_t-ohno-zagier}
Let $t,u,v,w$ be indeterminates. Define $\alpha,\beta,\gamma,\delta$ by the conditions
\begin{align*}
\alpha+\beta&=u+tv,\quad \alpha\beta=t(uv-w)\\
\gamma+\delta&=u+(t-1)v,\quad \gamma\delta=(t-1)(uv-w).
\end{align*}
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v,w$, we have
\begin{align*}
\Phi^t_{\calGC}(u,v,w)&=e^{-i\varpi v}\frac{\alpha\beta\sin\varpi \gamma\sin\varpi \delta}{\gamma\delta\sin\varpi\alpha\sin\varpi\beta}.
\end{align*}
\item In the ring of formal power series in $u,v,w$, we have
\begin{align*}
\Phi_{\calGC,0}^t(u,v,w)&=\frac 1{\gamma\delta}\left(\GCH{2}{-\gamma,-\delta}{1-\alpha,1-\beta}{1,e^{-2\pi iv}}-1\right).
\end{align*}
\item In the ring of formal power series in $u,v,w$, we have
\begin{align*}
\Phi_{\calGC,0}^t(u,v,w)&=\Phi_{\calGC}^t(u,v,w)\overline{\Phi_{\calGC,0}^{1-t}(-u,v,-w)}\\
\Phi_{\calGA,0}^t(u,v,w)&=\overline{\Phi_{\calGA,0}^{1-t}(-u,v,-w)}.
\end{align*}
\end{enumerate}
\end{Thm}

\begin{proof}
Fix a positive integer $N$. First, since
\[
\lim_{x\to-i\infty}\frac{\sin N\pi x}{\sin N\pi(x+v)}=e^{-N\pi iv},
\]
we obtain (i) by letting $x\to-i\infty$ in the third identity of Theorem~\ref{thm:1var_cycl_t-ohno-zagier}~(i) and applying Proposition~\ref{prop:gc_limit}.

Next, as in the proof of Theorem~\ref{thm:1var_cycl_t-ohno-zagier}~(ii), for $0\preceq\omega\prec 0',\omega=m\frac1N+n\in\ZZ(\frac1N)$ we have
\[
\lim_{x\to-i\infty}\frac{[x]_{\omega,N}}{[x+v]_{\omega,N}}=e^{-2\pi imv},
\]
and we may interchange the limit and the sum. Thus (ii) follows by letting $x\to-i\infty$ in the third identity of Theorem~\ref{thm:1var_cycl_t-ohno-zagier}~(ii) and applying Proposition~\ref{prop:gc_limit}.

Finally, we obtain the first identity in (iii) by letting $x\to-i\infty$ in the third identity of Proposition~\ref{prop:1var_cycl_t-ohno-zagier} and applying Proposition~\ref{prop:gc_limit}. By (i) and $\zeta_\calGC(1)=-i\varpi$, we have $\Phi_\calGA^t(u,v,w)=1$, which gives the second.
\end{proof}

Put $\Phi_{\calGC}:=\Phi_{\calGC}^0, \Phi_{\calGC,0}:=\Phi_{\calGC,0}^0, \Phi_{\calGC,0}^\star:=\Phi_{\calGC,0}^1$. Taking limits in Theorem~\ref{thm:1var_cycl_li} gives the following analogue of Sakurada's Li-type theorem~\cite{sa}.

\begin{Thm}
Suppose that $\alpha+\beta=u+v,\alpha\beta=w$.

\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v,w$, we have
\begin{align*}
\frac{u\Phi_{\calGC,0}(u,v,w)}{\Phi_{\calGC}(u,v,w)}-\frac{v\Phi_{\calGC,0}(v,u,w)}{\Phi_{\calGC}(v,u,w)}&=\frac{v-u}{uv-w}-\varpi(\cot\varpi(u-\alpha)+\cot\varpi(u-\beta)).
\end{align*}
In particular, for positive integers $m,n,s$, we have
\begin{align*}
\sum_{\bk\in I_0(m+n+1,n+1,s)}\zeta_\calGA(\bk)=\sum_{\bk\in I_0(m+n+1,m+1,s)}\zeta_\calGA(\bk).
\end{align*}
\item In the ring of formal power series in $u,v,w$, we have
\begin{align*}
u\Phi_{\calGC,0}^\star(-u,v,-w)-v\Phi_{\calGC,0}^\star(-v,u,-w)&=\frac{v-u}{uv-w}-\varpi(\cot\varpi(u-\alpha)+\cot\varpi(u-\beta)).
\end{align*}
In particular, for positive integers $m,n,s$, we have
\begin{align*}
(-1)^m\sum_{\bk\in I_0(m+n+1,n+1,s)}\zeta_\calGC^\star(\bk)-(-1)^n\sum_{\bk\in I_0(m+n+1,m+1,s)}\zeta_\calGC^\star(\bk)&\in\QQ\varpi^{m+n+1}\\
(-1)^m\sum_{\bk\in I_0(m+n+1,n+1,s)}\zeta_\calGA^\star(\bk)-(-1)^n\sum_{\bk\in I_0(m+n+1,m+1,s)}\zeta_\calGA^\star(\bk)&=0.
\end{align*}
\end{enumerate}
\end{Thm}

Taking limits in Theorem~\ref{thm:1var_cycl_aoki-ohno}~(i) gives the following result.
\begin{Prop}[Aoki--Ohno-type relation]
For a positive even integer $k$ and a positive integer $s$ satisfying $k\geq 2s$, we have
\begin{align*}
\sum_{\bk\in I_0(k,*,s)}\zeta_\calGC^\star(\bk)&=\binom{k-1}{2s-2}\zeta_\calGC(k).
\end{align*}
\end{Prop}

In the ring of formal power series in $u,v,w$, put
\begin{align*}
\Psi_{\calGC}(u,v)&:=\sum_{0\leq r\leq k}u^{k-r}v^r\sum_{\bk\in I(k,r)}\zeta_{\calGC}(\bk)\\
\Psi_{\calGC}(u,v,w)&:=\sum_{1\leq i\leq r<k}u^{k-r-1}v^{i-1}w^{r-i}\sum_{\bk\in I_i(k,r)}\zeta_{\calGC}(\bk).
\end{align*}
The variables $u,v$ in $\Psi_{\calGC}(u,v)$ commute. The series $\Psi_{\calGC,N}(X,Y)$ introduced in Section~\ref{subsec:gc_fourier} is noncommutative. The following theorem shows that $Z_{\calGC}(k)$ belongs to $\calZ_{\calGC}$. We therefore denote its image in $\calZ_{\calGA}$ by $Z_{\calGA}(k)$. Although the same notation is used for an element of a different space in Section~\ref{sec:1var_cycl}, the ambient space will be clear from the context. Part (iii) is an analogue of the sum formula for finite multiple zeta values proved by Saito--Wakabayashi~\cite[Theorem~1.4]{sw} and of the sum formula for symmetric multiple zeta values proved by Murahara~\cite[Theorem~1.2]{mu2}.

\begin{Thm}\label{thm:gc_i-adm}
The following assertions hold.
\begin{enumerate}[(i)]
\item In the ring of formal power series in $u,v$, we have
\begin{align*}
\Psi_{\calGC}(u,v)&=e^{-i\varpi v}\frac{u\sin\varpi(u-v)}{(u-v)\sin\varpi u}.
\end{align*}
\item In the ring of formal power series in $u,v,w$, we have
\begin{align*}
\Psi_{\calGC}(u,v,w)&=\frac{\Psi_{\calGC}(u,w)}{v-u}(\psi_{\calGC}(u-w)-\psi_{\calGC}(v-w))\\
&\qquad{}+\frac{\Psi_{\calGC}(u,v)}{w-u}(\psi_{\calGC}(v-w)-\psi_{\calGC}(1+u-v)-i\varpi).
\end{align*}
\item For positive integers $i,r,k$ satisfying $i\leq r<k$, we have
\[
\sum_{\bk\in I_i(k,r)}\zeta_{\calGA}(\bk)=\left((-1)^{r-i}\binom{k-1}{r-i}-(-1)^{i-1}\binom{k-1}{i-1}\right)Z_{\calGA}(k).
\]
\end{enumerate}
\end{Thm}

\begin{proof}
We first prove (i). By definition, $\Psi_{\calGC}(u,v)=\Phi_{\calGC}^0(u,v,uv)$. Taking $t=0,w=uv$ in Theorem~\ref{thm:gc_t-ohno-zagier}~(i), we may choose $\alpha=u,\beta=0,\gamma=u-v,\delta=0$, which gives (i).

We next prove (ii). The definition of the cyclotomic digamma function and the asymptotic expansion of the ordinary digamma function~\cite[Eq.~(5.11.2)]{dlmf} give
\begin{align*}
\lim_{x\to-i\infty}(\psi_{\calGC}(x+v)-\psi_{\calGC}(x+u))&=0\\
\lim_{x\to-i\infty}(\psi_{\calGC}(x+u)-\psi_{\calGC}(1-x-w))&=-i\varpi.
\end{align*}
Thus (ii) follows by letting $x\to-i\infty$ in the third identity of Theorem~\ref{thm:1var_cycl_i-adm} and applying Proposition~\ref{prop:gc_limit}.

Finally, we prove (iii). We have
\[
\psi_{\calGC}(1+z)=\psi_{\calGC}(1)+\sum_{k=2}^\infty(-1)^kZ_{\calGC}(k)z^{k-1}
\]
and
\[
\psi_{\calGC}(1+z)-\psi_{\calGC}(1-z)=\frac1z-\varpi\cot\varpi z.
\]
Hence, for every positive integer $n$,
\[
Z_{\calGC}(2n)=\frac12\zeta_{\calGC}(2n)\in\QQ\varpi^{2n}.
\]
We now prove $Z_{\calGC}(k)\in\calZ_{\calGC,k}$ and the desired identity simultaneously by induction on $k$.

By (i), every coefficient of the homogeneous component of $\Psi_{\calGC}(u,v)$ of degree $j$ belongs to $\QQ(i\varpi)^j$. Since $\psi_{\calGC}(z)=\psi_{\calGC}(1+z)-\frac1z$, it follows from (ii) and the induction hypothesis that the homogeneous component of $\Psi_{\calGC}(u,v,w)$ of degree $k-2$ is congruent, coefficientwise modulo $\zeta_{\calGC}(1)\calZ_{\calGC,k-1}$, to $0$ for even $k$ and, if $k$ is odd, to
\[
\left(\frac{(v-w)^{k-1}-(u-w)^{k-1}}{v-u}+\frac{(u-v)^{k-1}-(v-w)^{k-1}}{w-u}\right)Z_{\calGC}(k).
\]
When $k$ is odd, we have
\begin{align*}
\frac{(v-w)^{k-1}-(u-w)^{k-1}}{v-u}
&=\sum_{j=0}^{k-2}(-1)^j\binom{k-1}jw^j\sum_{l=0}^{k-j-2}u^{k-j-l-2}v^l\\
\frac{(u-v)^{k-1}-(v-w)^{k-1}}{w-u}
&=-\sum_{j=0}^{k-2}(-1)^j\binom{k-1}jv^j\sum_{l=0}^{k-j-2}u^{k-j-l-2}w^l,
\end{align*}
so comparing the coefficients of $u^{k-r-1}v^{i-1}w^{r-i}$ gives
\[
\sum_{\bk\in I_i(k,r)}\zeta_{\calGC}(\bk)-\left((-1)^{r-i}\binom{k-1}{r-i}-(-1)^{i-1}\binom{k-1}{i-1}\right)Z_{\calGC}(k)\in\zeta_{\calGC}(1)\calZ_{\calGC,k-1}.
\]
This also holds when $k$ is even. In particular, for $k\geq 3$, taking $r=i=2$ gives
\[
\sum_{a=1}^{k-2}\zeta_{\calGC}(a,k-a)-kZ_{\calGC}(k)\in\zeta_{\calGC}(1)\calZ_{\calGC,k-1}.
\]
Proposition~\ref{prop:gc_harmonic} therefore implies $Z_{\calGC}(k)\in\calZ_{\calGC,k}$. Taking the image of the general congruence in $\calZ_{\calGA,k}$ proves the desired identity.
\end{proof}

\subsection{Special value formulas}\label{subsec:gc_special_values}

Bachmann--Takeyama--Tasaka~\cite[Corollary~4.1]{btt2} showed that for positive integers $k,n$,
\[
\zeta_{\calRS}(\{k\}^n)\in\QQ(2\pi i)^{kn},
\]
and gave explicit formulas for $k=1,2,3$. We have the following analogue.
\begin{Prop}\label{prop:gc_same}
Let $n$ be a nonnegative integer and $N$ a positive integer.
\begin{enumerate}[(i)]
\item If $k$ is a positive even integer, then
\begin{align*}
\zeta_{\calGC,N}(\{k\}^n)=N^{kn}\sum_{j=0}^n\zeta(\{k\}^j)\zeta(\{k\}^{n-j}).
\end{align*}
\item If $k$ is an odd integer at least $3$, then
\begin{align*}
\zeta_{\calGC,N}(\{k\}^{2n})&=(-1)^nN^{2kn}\zeta(\{2k\}^n)\\
\zeta_{\calGC,N}(\{k\}^{2n+1})&=0.
\end{align*}
\item We have
\begin{align*}
\zeta_{\calGC}(\{1\}^{n})=\frac{(-2\varpi i)^n}{(n+1)!}.
\end{align*}
\end{enumerate}
\end{Prop}

\begin{proof}
For every integer $m$ at least $2$, we have
\[
\zeta_{\calGC,N}(m)=\begin{cases}
2N^m\zeta(m),&m:\mathrm{even}\\
0,&m:\mathrm{odd}
\end{cases}.
\]
Moreover, the identity of Ihara--Kaneko--Zagier~\cite[Eq.~(4.6)]{ikz} and Proposition~\ref{prop:gc_harmonic} give
\[
\sum_{n=0}^\infty\zeta_{\calGC,N}(\{k\}^n)t^n
=\exp\left(\sum_{m=1}^\infty\frac{(-1)^{m-1}}m\zeta_{\calGC,N}(km)t^m\right).
\]

(i) For $k$ a positive even integer, we have
\begin{align*}
\sum_{n=0}^\infty\zeta_{\calGC,N}(\{k\}^n)t^n
&=\exp\left(2\sum_{m=1}^\infty\frac{(-1)^{m-1}}m\zeta(km)(N^kt)^m\right)=\left(\sum_{n=0}^\infty\zeta(\{k\}^n)(N^kt)^n\right)^2.
\end{align*}
Comparing the coefficients of $t^n$ on both sides proves (i).

(ii) For $k$ an odd integer at least $3$, we have
\begin{align*}
\sum_{n=0}^\infty\zeta_{\calGC,N}(\{k\}^n)t^n
&=\exp\left(-\sum_{m=1}^\infty\frac1m\zeta(2km)(N^kt)^{2m}\right)=\sum_{n=0}^\infty(-1)^n\zeta(\{2k\}^n)(N^kt)^{2n}.
\end{align*}
Comparing the coefficients of $t^{2n},t^{2n+1}$ on both sides proves (ii).

(iii) Theorem~\ref{thm:gc_i-adm}~(i) gives
\begin{align*}
\sum_{n=0}^\infty\zeta_{\calGC}(\{1\}^n)v^n
=\Psi_{\calGC}(0,v)
=e^{-i\varpi v}\frac{\sin\varpi v}{\varpi v}
=\frac{e^{-2i\varpi v}-1}{-2i\varpi v}.
\end{align*}
Comparing the coefficients of $v^n$ on both sides proves (iii).
\end{proof}
The second identities in (i) and (ii) below are analogues of the
formulas of Hessami Pilehrood--Hessami Pilehrood--Tauraso~\cite[Theorem~4.5]{hphpt}
for finite multiple zeta values and their star versions, respectively.
For the symmetric counterparts, see Ono--Sakurada--Seki~\cite[Theorem~3.8]{oss}.
The second identity in (iii) is an analogue of the formula for finite
double zeta values in terms of Bernoulli numbers
(see Hoffman~\cite[Theorem~6.1]{ho3} and Zhao~\cite[Theorem~3.1]{zh2}).
\begin{Thm}
The following assertions hold.
\begin{enumerate}[(i)]
\item For nonnegative integers $n,m$, put $k=n+m+2$. Then
\begin{align*}
&\zeta_{\calGC}(\{1\}^n,2,\{1\}^m)\\*
&=(-1)^{n+1}\sum_{j=2}^k\zeta_{\calGC}(\{1\}^{k-j})\left(\binom{j-1}{n+1}+(-1)^{k-j}\binom{j-1}{m+1}\right)Z_{\calGC}(j)-\zeta_{\calGC}(\{1\}^k).
\end{align*}
In particular,
\begin{align*}
\zeta_{\calGA}(\{1\}^n,2,\{1\}^m)&=(-1)^{n+1}\binom{k}{n+1}Z_{\calGA}(k).
\end{align*}
\item For nonnegative integers $n,m$, put $k=n+m+2$. Then
\begin{align*}
\zeta_{\calGC}^\star(\{1\}^n,2,\{1\}^m)&=(-1)^m\binom{k}{n+1}Z_{\calGC}(k)-(-1)^m\sum_{j=n+2}^{k-1}\binom{j-1}{n}Z_{\calGC}(j)\zeta_{\calGC}(k-j)\\
&\qquad -(-1)^n\sum_{j=m+2}^{k-1}(-1)^j\binom{j-1}{m}Z_{\calGC}(j)\zeta_{\calGC}(k-j).
\end{align*}
In particular,
\begin{align*}
\zeta_{\calGA}^\star(\{1\}^n,2,\{1\}^m)&=(-1)^m\binom{k}{n+1}Z_{\calGA}(k).
\end{align*}
\item For positive integers $a,b$, put $k=a+b$. Then
\begin{align*}
\zeta_{\calGC}(a,b)&=\zeta_{\calGC}(a)\zeta_{\calGC}(b)+(-1)^{a-1}\binom kaZ_{\calGC}(k)+(-1)^a\sum_{j=a+1}^{k-1}\binom{j-1}{a-1}Z_{\calGC}(j)\zeta_{\calGC}(k-j)\\
&\qquad +(-1)^b\sum_{j=b+1}^{k-1}(-1)^j\binom{j-1}{b-1}Z_{\calGC}(j)\zeta_{\calGC}(k-j).
\end{align*}
In particular,
\[
\zeta_{\calGA}(a,b)=(-1)^{a-1}\binom kaZ_{\calGA}(k).
\]
\end{enumerate}
\end{Thm}

\begin{proof}
We first prove (i). Setting $u=0$ in Theorem~\ref{thm:gc_i-adm}~(ii) gives
\begin{align*}
\Psi_{\calGC}(0,v,w)
&=\frac{\Psi_{\calGC}(0,w)}v(\psi_{\calGC}(-w)-\psi_{\calGC}(v-w))+\frac{\Psi_{\calGC}(0,v)}w(\psi_{\calGC}(v-w)-\psi_{\calGC}(1-v)-i\varpi).
\end{align*}
Since
\[
\psi_{\calGC}(-z)=\frac1z+\psi_{\calGC}(1)-\sum_{j=2}^\infty Z_{\calGC}(j)z^{j-1},
\]
we obtain
\begin{align*}
\Psi_{\calGC}(0,v,w)
&=\frac{\Psi_{\calGC}(0,w)-\Psi_{\calGC}(0,v)}{w(v-w)}-\frac{i\varpi}w\Psi_{\calGC}(0,v)\\
&\qquad+\frac{\Psi_{\calGC}(0,w)}v\sum_{j=2}^\infty Z_{\calGC}(j)((w-v)^{j-1}-w^{j-1})\\
&\qquad{}+\frac{\Psi_{\calGC}(0,v)}w\sum_{j=2}^\infty Z_{\calGC}(j)(v^{j-1}-(w-v)^{j-1}).
\end{align*}
On the other hand, by definition,
\begin{align*}
\Psi_{\calGC}(0,v)&=\sum_{n=0}^\infty\zeta_{\calGC}(\{1\}^n)v^n\\
\Psi_{\calGC}(0,v,w)&=\sum_{0\leq n,m}\zeta_{\calGC}(\{1\}^n,2,\{1\}^m)v^nw^m.
\end{align*}
The first identity now follows by applying the binomial theorem and comparing the coefficients of $v^nw^m$.

Moreover, by Proposition~\ref{prop:gc_same}~(iii), we have $\zeta_{\calGA}(\{1\}^l)=0$ for every positive integer $l$. Hence
\begin{align*}
\zeta_{\calGA}(\{1\}^n,2,\{1\}^m)
&=(-1)^{n+1}\left(\binom{n+m+1}{n+1}+\binom{n+m+1}{m+1}\right)Z_{\calGA}(n+m+2)\\
&=(-1)^{n+1}\binom{n+m+2}{n+1}Z_{\calGA}(n+m+2),
\end{align*}
proving the second identity.

We next prove (ii) and (iii). Proposition~\ref{prop:gc_harmonic} and the antipode relation give
\begin{align*}
\sum_{0\leq n,m}(-1)^{n+m}\zeta_{\calGC}^\star(\{1\}^m,2,\{1\}^n)v^nw^m
&=\frac{\Psi_{\calGC}(0,v,w)}{\Psi_{\calGC}(0,v)\Psi_{\calGC}(0,w)}.
\end{align*}
Also, by Theorem~\ref{thm:gc_i-adm}~(i),
\[
\frac1{\Psi_{\calGC}(0,v)}=\varpi v\cot\varpi v+i\varpi v
=1-\sum_{j=1}^\infty\zeta_{\calGC}(j)v^j.
\]
Using the expression for $\Psi_{\calGC}(0,v,w)$ obtained in the proof of (i) and comparing the coefficients of $v^{a-1}w^{b-1}$, we obtain, with $k=a+b$,
\begin{align*}
&(-1)^k\zeta_{\calGC}^\star(\{1\}^{b-1},2,\{1\}^{a-1})\\
&=-\zeta_{\calGC}(k)-\zeta_{\calGC}(a)\zeta_{\calGC}(b)+(-1)^a\binom kaZ_{\calGC}(k)\\
&\qquad-(-1)^a\sum_{j=a+1}^{k-1}\binom{j-1}{a-1}Z_{\calGC}(j)\zeta_{\calGC}(k-j)
-(-1)^b\sum_{j=b+1}^{k-1}(-1)^j\binom{j-1}{b-1}Z_{\calGC}(j)\zeta_{\calGC}(k-j).
\end{align*}
On the other hand, Theorem~\ref{thm:gc_duality} and Proposition~\ref{prop:gc_reverse} give
\begin{align*}
(-1)^k\zeta_{\calGC}^\star(\{1\}^{b-1},2,\{1\}^{a-1})
&=(-1)^{k+1}\overline{\zeta_{\calGC}^\star(b,a)}
=-\zeta_{\calGC}(a,b)-\zeta_{\calGC}(k).
\end{align*}
Comparing these two expressions proves the first identity in (iii). Interchanging $a$ and $b$ in the last display and applying Proposition~\ref{prop:gc_harmonic}, we obtain
\begin{align*}
\zeta_{\calGC}^\star(\{1\}^{a-1},2,\{1\}^{b-1})
&=(-1)^{k+1}\zeta_{\calGC}^\star(b,a)
=(-1)^k(\zeta_{\calGC}(a,b)-\zeta_{\calGC}(a)\zeta_{\calGC}(b)),
\end{align*}
which, together with the first identity in (iii), proves the first identity in (ii). Finally, since $\zeta_{\calGA}(j)=0$ for all positive integers $j$, the second identities in (ii) and (iii) follow.
\end{proof}

We next determine the images of the Eisenstein series of depth $1$ under the isomorphism $\kappa$ of Theorem~\ref{thm:kz}~(i).
\begin{Prop}\label{prop:kappa_depth_one}
For every integer $k$ at least $2$, we have
\[
\kappa(\zeta_{\calG}(k))=Z_{\calGC}(k).
\]
In particular,
\[
\overline{\kappa}(\zeta_{\calG}(k)\bmod\widetilde{\calM}_+\calZ_{\calG})=Z_{\calGA}(k).
\]
\end{Prop}

\begin{proof}
First, $\kappa(\pi i)=-\kappa(\zeta_{\calGRS}(1))=-\zeta_{\calGC}(1)=i\varpi$.
If $k$ is even, then $\zeta_{\calG}(k)\in\widetilde{\calM}$,
so we have $\zeta_{\calG}(k)=\zeta(k)$ in $\calZ_{\calGRS}$.
Hence Euler's formula and the proof of Theorem~\ref{thm:gc_i-adm}~(iii) give
\[
\kappa(\zeta_{\calG}(k))=\frac{\zeta(k)}{\pi^k}\varpi^k
=\frac12\zeta_{\calGC}(k)=Z_{\calGC}(k).
\]

Now let $k$ be an odd integer at least $3$. We compare $\zeta_{\calGRS}(1,k-1)$ and $\zeta_{\calGC}(1,k-1)$.
We first work in $\calZ_{\calGRS}$. By Corollary~\ref{cor:reg}, for every positive integer $l$,
\[
\zeta_{\calG}^{\sh}(X^lY)=(-1)^l\zeta_{\calG}(l+1).
\]
Every word occurring in $\Phi_{\calG}^{\sh}(X,Y)-1$ contains at least one occurrence of $Y$. Thus the expansion $\Phi_{\calG}^{\sh}(X,Y)^{-1}=\sum_{n\geq0}(-1)^n(\Phi_{\calG}^{\sh}(X,Y)-1)^n$ yields
\begin{align*}
[X^{k-2}Y]\Phi_{\calG}^{\sh}(X,Y)^{-1}&=-[X^{k-2}Y]\Phi_{\calG}^{\sh}(X,Y)=\zeta_{\calG}(k-1),\\
[YX^{k-2}Y]\Phi_{\calG}^{\sh}(X,Y)^{-1}&=-[YX^{k-2}Y]\Phi_{\calG}^{\sh}(X,Y)+\sum_{j=1}^{k-3}([YX^j]\Phi_{\calG}^{\sh}(X,Y))([X^{k-2-j}Y]\Phi_{\calG}^{\sh}(X,Y))\\
&=-\zeta_{\calG}^{\sh}(k-1,1)+\sum_{j=1}^{k-3}(-1)^{k-j}\zeta_{\calG}(j+1)\zeta_{\calG}(k-1-j).
\end{align*}
Since $k$ is odd, the terms indexed by $j$ and $k-2-j$ in the last sum cancel in pairs, so the sum is $0$.
Hence, by Corollary~\ref{cor:sym_phi},
\begin{align*}
\zeta_{\calGRS}(1,k-1)
&=[YYX^{k-2}Y]\Phi_{\calG}^{\sh}(X,Y)\frac{1-e^{-2\pi iY}}{2\pi i}\Phi_{\calG}^{\sh}(X,Y)^{-1}\\
&=[YYX^{k-2}]\Phi_{\calG}^{\sh}(X,Y)+[YX^{k-2}Y]\Phi_{\calG}^{\sh}(X,Y)^{-1}-\pi i[X^{k-2}Y]\Phi_{\calG}^{\sh}(X,Y)^{-1}\\
&=\zeta_{\calG}(1,k-1)-\zeta_{\calG}^{\sh}(k-1,1)-\pi i\zeta_{\calG}(k-1).
\end{align*}
For an index with a single trailing $1$, the shuffle regularization $\zeta^{\sh}_\calG$ coincides with the harmonic regularization. The harmonic relation therefore gives
\begin{align*}
\zeta_{\calG}^{\sh}(k-1,1)+\zeta_{\calG}(1,k-1)+\zeta_{\calG}(k)=0.
\end{align*}
Also, by Proposition~\ref{prop:zeta_g_harmonic} and the sum formula in depth $2$,
\begin{align*}
\sum_{j=2}^{k-2}\zeta_{\calG}(j)\zeta_{\calG}(k-j)&=2\sum_{j=2}^{k-2}\zeta_{\calG}(j,k-j)+(k-3)\zeta_{\calG}(k)=(k-1)\zeta_{\calG}(k)-2\zeta_{\calG}(1,k-1).
\end{align*}
Combining these identities gives
\[
\zeta_{\calGRS}(1,k-1)=k\zeta_{\calG}(k)-\pi i\zeta_{\calG}(k-1)-\sum_{j=2}^{k-2}\zeta_{\calG}(j)\zeta_{\calG}(k-j).
\]

On the other hand, taking $a=1,\ b=k-1$ in part (iii) of the preceding theorem gives
\begin{align*}
\zeta_{\calGC}(1,k-1)
&=\zeta_{\calGC}(1)\zeta_{\calGC}(k-1)+kZ_{\calGC}(k)
-\sum_{j=2}^{k-1}Z_{\calGC}(j)\zeta_{\calGC}(k-j)\\
&=kZ_{\calGC}(k)-\varpi iZ_{\calGC}(k-1)-\sum_{j=2}^{k-2}Z_{\calGC}(j)Z_{\calGC}(k-j).
\end{align*}
The last equality follows from the identities, valid for positive integers $l$,
\[
\zeta_{\calGC}(2l)=2Z_{\calGC}(2l),\quad \zeta_{\calGC}(2l+1)=0
\]
and the fact that $k$ is odd. Combining the two expressions above with
\[
\kappa(\zeta_{\calGRS}(1,k-1))=\zeta_{\calGC}(1,k-1),
\]
we obtain the first identity by induction on $k$. For $k=3$, the sums in both expressions are empty, so no induction hypothesis is needed. Taking the image of this identity in $\calZ_{\calGA}$ gives the second identity by the definition of $\overline{\kappa}$.
\end{proof}

\begin{Thm}
For nonnegative integers $a,b,n$, put $k=(a+b+4)n+a+b+2$. If $k$ is even, then
\begin{align*}
\Re\,\zeta_{\calGC}(\{\{1\}^a,2,\{1\}^b,2\}^n,\{1\}^a,2,\{1\}^b)=-\frac{(2\varpi i)^k}{2(k+1)!(n+1)},
\end{align*}
and if $k$ is odd, then
\begin{align*}
\Im\,\zeta_{\calGC}(\{\{1\}^a,2,\{1\}^b,2\}^n,\{1\}^a,2,\{1\}^b)=\frac{(-1)^{\frac{k-1}2}(2\varpi)^k}{2(k+1)!(n+1)}.
\end{align*}
\end{Thm}

\begin{proof}
Put $\bk=(\{\{1\}^a,2,\{1\}^b,2\}^n,\{1\}^a,2,\{1\}^b)$. Applying Corollary~\ref{cor:gc_cyclic_analog} to $(\{a+2,b+2\}^{n+1})$ and using Proposition~\ref{prop:gc_same}~(iii), we obtain
\[
(n+1)(\zeta_{\calGC}(\bk)+\zeta_{\calGC}(\overleftarrow{\bk}))
=-\zeta_{\calGC}(\{1\}^k)=-\frac{(-2\varpi i)^k}{(k+1)!}.
\]
Hence, by Proposition~\ref{prop:gc_reverse},
\[
\zeta_{\calGC}(\bk)+(-1)^k\overline{\zeta_{\calGC}(\bk)}
=-\frac{(-2\varpi i)^k}{(k+1)!(n+1)},
\]
which proves the desired identities.
\end{proof}

\subsection{Algebraic structure}\label{subsec:gc_alg}

\begin{Thm}\label{thm:gc_polynomial}
The following assertions hold.
\begin{enumerate}[(i)]
\item $\calZ_{\calGC}$ is a polynomial ring over $\QQ[i\varpi]$.
\item $\gr\calZ_{\calQC}$ is a polynomial ring over $\QQ[\,[\zeta_{\calQC}(1)]\,]$.
\item The algebras $\calZ_{\calGA}, \calZ_{\calQA}$ are both polynomial rings over $\QQ$.
\end{enumerate}
\end{Thm}

\begin{proof}
By Theorem~\ref{thm:eisen_polynomial}, the algebra $\calZ_{\calG}$ is a polynomial ring over $\widetilde{\calM}$. Hence the algebra defined by
\[
\calZ_{\calGRS}=\calZ_{\calG}\otimes_{\widetilde{\calM}}\QQ[\pi i]
\]
is a polynomial ring over $\QQ[\pi i]$, and $\calZ_{\calGS}$ is a polynomial ring over $\QQ$. Under the isomorphism in Theorem~\ref{thm:kz}~(i), we have
\[
\kappa(\pi i)=-\kappa(\zeta_{\calGRS}(1))=-\zeta_{\calGC}(1)=i\varpi,
\]
which gives (i) and the assertion about $\calZ_{\calGA}$ in (iii). The rest follows from Theorem~\ref{thm:cycl_q_iso}~(ii) and~(iii).
\end{proof}

\begin{Cor}\label{cor:gc_dim}
In the ring of formal power series in $u$, we have
\begin{align*}
\sum_{0\leq k}(\dim_\QQ\calZ_{\calGA,k})u^k&=(1-u)\sum_{0\leq k}(\dim_\QQ\calZ_{\calGC,k})u^k\\
&=(1-u^2)(1-u^4)(1-u^6)\sum_{0\leq k}(\dim_\QQ\calZ_{\calG,k})u^k.
\end{align*}
\end{Cor}

\begin{proof}
In the presentation of $\calZ_{\calG}$ as a polynomial ring over $\widetilde{\calM}$ obtained in the proof of Theorem~\ref{thm:eisen_polynomial}, the variables $x_{m,i}$ are homogeneous of weight $m$. Matching each variable with its image under the maps used in the proof of Theorem~\ref{thm:gc_polynomial}, we obtain isomorphisms of graded $\QQ$-algebras
\[
\calZ_{\calG}\simeq\widetilde{\calM}\otimes_\QQ\calZ_{\calGA},\quad \calZ_{\calGC}\simeq \QQ[\varpi i]\otimes_\QQ\calZ_{\calGA}.
\]
Since $\widetilde{\calM}=\QQ[\zeta_\calG(2),\zeta_\calG(4),\zeta_\calG(6)]$ is a polynomial ring on generators of weights $2,4,6$ and $\varpi i$ has weight $1$, it suffices to compare the dimensions of the corresponding weight spaces on both sides.
\end{proof}

For nonnegative integers $k,d$, let $\calF_d\calZ_{\calGC,k},\calF_d\calZ_{\calGA,k}$ denote the $\QQ$-vector spaces spanned by the values $\zeta_{\calGC}(\bk),\zeta_{\calGA}(\bk)$, respectively, for indices of weight $k$ and depth at most $d$. Set
\begin{align*}
\gr_d\calZ_{\calGC,k}:=\calF_d\calZ_{\calGC,k}/\calF_{d-1}\calZ_{\calGC,k},\quad \gr_d\calZ_{\calGA,k}:=\calF_d\calZ_{\calGA,k}/\calF_{d-1}\calZ_{\calGA,k},
\end{align*}
where $\calF_{-1}\calZ_{\calGC,k}:=\calF_{-1}\calZ_{\calGA,k}:=0$.

\begin{Conj}\label{conj:gc_dim}
In the ring of formal power series in $u,v$, we have
\begin{align*}
\sum_{0\leq k,d}(\dim_\QQ\gr_d\calZ_{\calGC,k})u^kv^d&=\frac{1+uv-v(1-v)((1-u)\OO(u)+u^{-1}\SS(u)v((1-u)(1+v)+u^2))}{1-(u^2+\OO(u))v+\SS(u)v^2(1+v)}\\
\sum_{0\leq k,d}(\dim_\QQ\gr_d\calZ_{\calGA,k})u^kv^d&=1-v+\frac{v(1-u^2v)}{1-(u^2+\OO(u))v+\SS(u)v^2(1+v)}.
\end{align*}
\end{Conj}

The first and second identities in this conjecture agree with the numerical data in Tables~\ref{tab:gc-computed-dimensions} and~\ref{tab:ga-computed-dimensions}, respectively.
The totals for each weight in the two tables are also consistent with the first equality in Corollary~\ref{cor:gc_dim}.

Setting $v=1$ in Conjecture~\ref{conj:gc_dim} gives the respective conjectural identities
\begin{align*}
\sum_{0\leq k}(\dim_\QQ\calZ_{\calGC,k})u^k&\overset{\text{?}}=\frac{1+u}{1-u^2-\OO(u)+2\SS(u)}\\
\sum_{0\leq k}(\dim_\QQ\calZ_{\calGA,k})u^k&\overset{\text{?}}=\frac{1-u^2}{1-u^2-\OO(u)+2\SS(u)}.
\end{align*}
Since
\[
\MM(u)=1+u^2\EE(u)+\SS(u)=\frac 1{(1-u^4)(1-u^6)},
\]
it follows from Corollary~\ref{cor:gc_dim} that each of these identities is equivalent to the specialization of Conjecture~\ref{conj:dim}~(i) at $v=1$, namely
\[
\sum_{0\leq k}(\dim_\QQ\calZ_{\calG,k})u^k=\frac{\MM(u)}{1-u^2-\OO(u)+2\SS(u)}.
\]

Finally, we give a conjectural description of all linear relations among
cyclotomic multiple Eisenstein series. This is motivated by the expectation
expressed by Bachmann--Takeyama--Tasaka~\cite[Remark~3.9]{btt}
for their cyclotomic analogues of finite multiple zeta values.

Let $\frakR_{\calGC}$ be the ideal of the harmonic algebra $(\frakH^1,*)$
generated by the elements
\[
\bk^\star+(-1)^{\wt(\bk)}(\overleftarrow{\bk}^\vee)^\star
\]
for all nonempty indices $\bk$.
By Propositions~\ref{prop:gc_harmonic} and~\ref{prop:gc_reverse}
and Theorem~\ref{thm:gc_duality}, we have
$\frakR_{\calGC}\subset\ker\zeta_{\calGC}$.

\begin{Conj}\label{conj:gc_relations}
We have
\[
\ker\zeta_{\calGC}=\frakR_{\calGC}.
\]
\end{Conj}

By Theorem~\ref{thm:kz}~(i), this conjecture is equivalent to
$\ker\zeta_{\calGRS}=\frakR_{\calGC}$.
Moreover, since $\calZ_{\calGA}$ is the quotient of $\calZ_{\calGC}$
by the ideal generated by $\zeta_{\calGC}(1)$, the conjecture implies
\[
\ker\zeta_{\calGA}=\ker\zeta_{\calGS}
=\frakR_{\calGC}+Y*\frakH^1,
\]
where $Y$ corresponds to the index $(1)$.

\section*{Acknowledgements}

The author is grateful to his advisor, Professor Hiroyuki Ochiai,
for his guidance and encouragement.
The author also thanks Henrik Bachmann for his helpful comments
on the proof of Theorem~\ref{thm:sym_generate}.

\section*{AI disclosure}

The author used ChatGPT and Codex, both developed by OpenAI,
to assist with mathematical discussions, the discovery of results,
the development and verification of proofs, computational checks,
literature searches, and the translation and editing of the manuscript.
The author takes full responsibility for the content of this paper.

\appendix
\numberwithin{table}{section}
\renewcommand{\thetable}{\Alph{section}.\arabic{table}}
\section{Tables of dimension estimates}
\label{app:dimension-tables}

We give estimates of the depth-graded dimensions of the spaces studied in this paper. In each table, $k,d$ denote the weight and depth, respectively.
For each space, we use the class of indices specified in its definition in the main text. Let $\calF_d V_k$ be the $\QQ$-vector space spanned by the values corresponding to such indices of weight $k$ and depth at most $d$. The entry in the row for depth $d$ and the column for weight $k$ is an estimate of
\[
\dim_\QQ\gr_d V_k=\dim_\QQ\calF_d V_k-\dim_\QQ\calF_{d-1}V_k,
\]
and the total at the foot of each column, when given, estimates the dimension in that weight.
We take $\calF_{-1}V_k:=0$. An em dash (\textemdash) indicates that no numerical value is given.

In one approach, we computed the ranks of matrices formed from finitely many coefficients of series expansions or from values at cyclotomic points.
In another, we used relations to express each element as a linear combination of basis elements and computed the rank of the resulting coefficient matrix.
We also performed computations over finite fields to reduce the computational cost.

\begingroup
\renewcommand{\arraystretch}{1.08}
\setlength{\belowcaptionskip}{3pt}
\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\xi_{\mathcal G}$}
\label{tab:xi-eisenstein-half-bk-to30}
\setlength{\tabcolsep}{2.4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 1 & 3 & 3 & 5 & 5 & 7 & 7 & 9 & 8 & 11 & 11 & 13 & 12 & 15 & 14 & 17 & 16 & 19 & 18 & 21 & 19 & 23 & 22 & 25 & 23 & 27 & 25\\
3 & 0 & 0 & 0 & 0 & 2 & 2 & 8 & 8 & 17 & 17 & 30 & 30 & 45 & 43 & 65 & 63 & 87 & 83 & 113 & 107 & 142 & 134 & 175 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4 & 4 & 19 & 20 & 50 & 50 & 103 & 104 & 181 & 178 & 293 & 287 & 441 & 427 & 632 & 610 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 8 & 8 & 45 & 47 & 137 & 139 & 323 & 327 & 642 & 640 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 17 & 17 & 105 & 109 & 363 & 370 & 956 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 36 & 36 & 244 & 252 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\lambda_{\mathcal G}$}
\label{tab:lambda-eisenstein-half-bk-to30}
\setlength{\tabcolsep}{2.1pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 1 & 3 & 3 & 5 & 5 & 7 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 13 & 15 & 15 & 17 & 17 & 19 & 18 & 21 & 20 & 23 & 22 & 25 & 23 & 27\\
3 & 0 & 0 & 0 & 0 & 2 & 2 & 8 & 8 & 17 & 18 & 28 & 31 & 42 & 46 & 59 & 67 & 78 & 89 & 100 & 115 & 125 & 145 & 152 & 178 & 182 & 213 & 215 & 254 & 250\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4 & 4 & 19 & 21 & 49 & 53 & 99 & 109 & 170 & 190 & 271 & 306 & 402 & 458 & 570 & 655 & 777 & 899 & 1030 & \textemdash & \textemdash & \textemdash\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 8 & 9 & 45 & 49 & 135 & 148 & 313 & 345 & 612 & 681 & 1083 & 1216 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 17 & 19 & 105 & 115 & 359 & 393 & 933 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 36 & 40 & 244 & 267 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 76 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
\hline
Total & 1 & 2 & 2 & 4 & 6 & 8 & 14 & 20 & 29 & 46 & 67 & 100 & 152 & 224 & 336 & 504 & 748 & 1120 & 1673 & 2492 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
\hline
\end{tabular}%
}
\end{table}
\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\zeta_\mathcal{GC}^{\diamondsuit}$}
\label{tab:gcd-computed-dimensions}
\setlength{\tabcolsep}{2.1pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|*{29}{r}}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 0 & 0 & 2 & 2 & 4 & 3 & 6 & 5 & 7 & 6 & 9 & 8 & 11 & 9 & 12 & 11 & 14 & 12 & 16 & 14 & 17 & 15 & 19 & 17 & 21 & 18 & 22 & 20\\
3 & 0 & 0 & 0 & 0 & 0 & 0 & 4 & 4 & 11 & 10 & 21 & 19 & 33 & 28 & 48 & 43 & 66 & 57 & 86 & 75 & 109 & 95 & 135 & 118 & 163 & 141 & 194 & 170 & 228\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 8 & 9 & 28 & 26 & 66 & 62 & 122 & 109 & 205 & 185 & 316 & 280 & 461 & 409 & 642 & 565 & 867 & 765 & 1136 & 995\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 17 & 19 & 69 & 67 & 191 & 182 & 407 & 374 & 767 & 701 & 1313 & 1183 & 2104 & \textemdash & \textemdash & \textemdash & \textemdash\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 36 & 40 & 168 & 166 & 526 & 508 & 1263 & 1180 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 76 & 84 & 402 & 403 & 1399 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 160 & 177 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
\hline
Total & 1 & 1 & 1 & 3 & 3 & 5 & 8 & 11 & 17 & 26 & 37 & 57 & 85 & 125 & 189 & 281 & 418 & 627 & 933 & 1392 & 2081 & 3101 & 4629 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\zeta_\mathcal{GA}^{\diamondsuit}$}
\label{tab:gad-computed-dimensions}
\setlength{\tabcolsep}{4.2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|*{29}{r}}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24\\
\hline
1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0\\
2 & 0 & 0 & 0 & 1 & 2 & 1 & 3 & 1 & 5 & 1 & 6 & 1 & 8 & 1 & 9 & 1 & 11 & 1 & 12 & 1 & 14 & 1 & 15\\
3 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 4 & 4 & 9 & 5 & 18 & 8 & 27 & 9 & 41 & 11 & 55 & 13 & 73 & 15 & 92 & 16\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4 & 9 & 11 & 24 & 20 & 58 & 33 & 103 & 49 & 175 & 67 & 266 & 89 & 391\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 8 & 19 & 28 & 63 & 64 & 171 & 121 & 352 & 205 & 662 & 320\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 17 & 40 & 69 & 158 & 187 & 480 & 402 & 1112\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 36 & 84 & 168 & 386 & 517 \\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 76 & 177 \\
\hline
Total & 0 & 1 & 0 & 2 & 2 & 2 & 5 & 6 & 9 & 15 & 20 & 31 & 48 & 68 & 104 & 156 & 229 & 346 & 515 & 765 & 1148 & 1709 & 2548 \\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\lambda_{\alt,\mathcal G}$}
\label{tab:lambda-alt-eisenstein-half-bk-to30}
\setlength{\tabcolsep}{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|*{30}{r}}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 2 & 2 & 4 & 4 & 6 & 6 & 8 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 14 & 16 & 16 & 18 & 18 & 20 & 19 & 22 & 21 & 24 & 23 & 26 & 24 & 28\\
3 & 0 & 0 & 1 & 3 & 2 & 7 & 6 & 15 & 14 & 26 & 26 & 38 & 41 & 54 & 58 & 73 & 81 & 93 & 105 & 117 & 133 & 144 & 165 & 172 & 200 & 204 & 237 & 239 & 280 & 275\\
4 & 0 & 0 & 0 & 1 & 4 & 3 & 10 & 8 & 24 & 21 & 52 & 51 & 96 & 99 & 164 & 173 & 256 & 278 & 379 & 419 & 536 & 600 & 733 & 830 & 970 & 1110 & 1257 & \textemdash & \textemdash & \textemdash\\
5 & 0 & 0 & 0 & 0 & 1 & 5 & 6 & 14 & 16 & 36 & 38 & 84 & 88 & 181 & 190 & 360 & 379 & 655 & 701 & 1106 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
6 & 0 & 0 & 0 & 0 & 0 & 1 & 6 & 10 & 19 & 31 & 53 & 80 & 133 & 178 & 306 & 373 & 669 & 764 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 7 & 15 & 27 & 52 & 79 & 149 & 213 & 361 & 517 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\xi_{\mathcal{GC}}$}
\label{tab:xi-gc-half-odd-dimensions-1-25}
\setlength{\tabcolsep}{3pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|*{27}{r}}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27\\
\hline
1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0\\
2 & 0 & 0 & 1 & 0 & 2 & 0 & 3 & 0 & 4 & 0 & 5 & 0 & 6 & 0 & 7 & 0 & 8 & 0 & 9 & 0 & 10 & 0 & 11 & 0 & 12 & 0 & 13\\
3 & 0 & 0 & 0 & 0 & 1 & 2 & 2 & 5 & 3 & 9 & 4 & 14 & 5 & 21 & 6 & 29 & 7 & 38 & 8 & 49 & 9 & 61 & 10 & 74 & 11 & 89 & 12\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 4 & 7 & 13 & 13 & 28 & 22 & 51 & 32 & 83 & 45 & 128 & 59 & 186 & 76 & 260 & 94 & 352 & 115 & 464\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4 & 9 & 18 & 33 & 42 & 85 & 84 & 175 & 143 & 320 & 225 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 8 & 19 & 42 & 82 & 119 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 17 & 40 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
\hline
Total & 0 & 1 & 1 & 1 & 3 & 3 & 5 & 8 & 11 & 17 & 26 & 37 & 57 & 85 & 125 & 189 & 281 & 418 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\lambda_{\mathcal{GC}}$}
\label{tab:lambda-gc-half-odd-dimensions-1-25}
\setlength{\tabcolsep}{3.8pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|*{25}{r}}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25\\
\hline
1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0\\
2 & 0 & 0 & 1 & 0 & 2 & 0 & 3 & 0 & 4 & 0 & 4 & 0 & 5 & 0 & 6 & 0 & 6 & 0 & 7 & 0 & 8 & 0 & 8 & 0 & 9\\
3 & 0 & 0 & 0 & 0 & 1 & 2 & 2 & 5 & 3 & 9 & 5 & 13 & 6 & 18 & 7 & 23 & 9 & 29 & 10 & 35 & 11 & 42 & 13 & 49 & 14\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 4 & 7 & 13 & 14 & 28 & 25 & 49 & 38 & 76 & 54 & 110 & 73 & 151 & 95 & 200 & 119 & 256\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4 & 9 & 18 & 33 & 44 & 85 & 91 & 171 & 161 & 303 & 260 & \textemdash & \textemdash & \textemdash & \textemdash\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 8 & 19 & 42 & 82 & 123 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 17 & 40 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
\hline
Total & 0 & 1 & 1 & 1 & 3 & 3 & 5 & 8 & 11 & 17 & 26 & 37 & 57 & 85 & 125 & 189 & 281 & 418 & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash & \textemdash\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\xi_{\calGA}$}
\label{tab:xi-ga-computed-dimensions}
\setlength{\tabcolsep}{8.0pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|*{18}{r}}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18\\
\hline
1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
2 & 0 & 0 & 1 & 0 & 2 & 0 & 2 & 0 & 2 & 0 & 2 & 0 & 2 & 0 & 2 & 0 & 2 & 0\\
3 & 0 & 0 & 0 & 0 & 0 & 2 & 0 & 5 & 0 & 9 & 0 & 11 & 0 & 16 & 0 & 18 & 0 & 22\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4 & 0 & 13 & 0 & 28 & 0 & 47 & 0 & 74 & 0\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 9 & 1 & 32 & 0 & 84 & 0 & 165\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 19 & 2 & 80 & 2\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 40\\
\hline
Total & 0 & 0 & 1 & 0 & 2 & 2 & 2 & 5 & 6 & 9 & 15 & 20 & 31 & 48 & 68 & 104 & 156 & 229\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\lambda_{\calGA}$}
\label{tab:lambda-ga-computed-dimensions}
\setlength{\tabcolsep}{8.0pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|*{18}{r}}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18\\
\hline
1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
2 & 0 & 0 & 1 & 0 & 2 & 0 & 2 & 0 & 2 & 0 & 2 & 0 & 2 & 0 & 2 & 0 & 2 & 0\\
3 & 0 & 0 & 0 & 0 & 0 & 2 & 0 & 5 & 0 & 8 & 0 & 10 & 0 & 14 & 0 & 16 & 0 & 19\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4 & 1 & 13 & 1 & 26 & 2 & 43 & 2 & 65 & 3\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 9 & 3 & 32 & 4 & 80 & 9 & 154\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 19 & 6 & 80 & 13\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 40\\
\hline
Total & 0 & 0 & 1 & 0 & 2 & 2 & 2 & 5 & 6 & 9 & 15 & 20 & 31 & 48 & 68 & 104 & 156 & 229\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\zeta_{\mathcal G}^{\natural}$}
\label{tab:zeta-natural-eisenstein-dimensions}
\setlength{\tabcolsep}{3.1pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|*{23}{r}}
\hline
$d\backslash k$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24\\
\hline
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
2 & 0 & 1 & 1 & 2 & 2 & 3 & 3 & 4 & 4 & 5 & 5 & 6 & 6 & 7 & 7 & 8 & 8 & 9 & 9 & 10 & 10 & 11 & 11\\
3 & 0 & 0 & 1 & 2 & 3 & 4 & 6 & 7 & 10 & 11 & 14 & 16 & 20 & 21 & 26 & 28 & 33 & 35 & 41 & 43 & 50 & 52 & 59\\
4 & 0 & 0 & 0 & 1 & 2 & 5 & 7 & 11 & 15 & 21 & 27 & 35 & 42 & 54 & 64 & 78 & 90 & 109 & 123 & 146 & 163 & 191 & 211\\
5 & 0 & 0 & 0 & 0 & 1 & 3 & 7 & 11 & 19 & 27 & 41 & 55 & 77 & 99 & 130 & 162 & 207 & 251 & 311 & 370 & 449 & 525 & 628\\
6 & 0 & 0 & 0 & 0 & 0 & 1 & 3 & 10 & 17 & 32 & 47 & 77 & 106 & 158 & 208 & 292 & 373 & 499 & 623 & 807 & 986 & 1243 & 1495\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 4 & 13 & 24 & 51 & 79 & 137 & 196 & 308 & 419 & 615 & 806 & 1129 & \textemdash & \textemdash & \textemdash & \textemdash\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\zeta_\mathcal{GC}$}
\label{tab:gc-computed-dimensions}
\setlength{\tabcolsep}{5.8pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20\\
\hline
1 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1\\
2 & 0 & 0 & 2 & 1 & 2 & 1 & 3 & 1 & 4 & 1 & 4 & 1 & 5 & 1 & 6 & 1 & 6 & 1 & 7 & 1\\
3 & 0 & 0 & 0 & 0 & 2 & 3 & 3 & 5 & 5 & 8 & 7 & 11 & 8 & 15 & 10 & 19 & 12 & 24 & 13 & 29\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 5 & 6 & 10 & 14 & 17 & 22 & 27 & 34 & 37 & 50 & 50 & 68 & 65\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 7 & 11 & 18 & 29 & 39 & 52 & 70 & 89 & 111 & 138 & 171\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 9 & 18 & 31 & 54 & 81 & 114 & 161 & 218 & 284\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 11 & 27 & 51 & 94 & 155 & 233 & 344\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 13 & 38 & 80 & 156 & 278\\
9 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 15 & 51 & 120\\
10 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 17\\
\hline
Total & 1 & 1 & 2 & 2 & 4 & 5 & 8 & 12 & 17 & 27 & 38 & 57 & 84 & 125 & 185 & 273 & 405 & 598 & 886 & 1310\\
\hline
\end{tabular}%
}
\end{table}

\begin{table}[H]
\centering
\caption{Estimated depth-graded dimensions for $\zeta_\mathcal{GA}$}
\label{tab:ga-computed-dimensions}
\setlength{\tabcolsep}{5.8pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{c|rrrrrrrrrrrrrrrrrrrrrr}
\hline
$d\backslash k$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21\\
\hline
1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
2 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1\\
3 & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 2 & 1 & 3 & 1 & 3 & 1 & 5 & 1 & 5 & 1 & 6 & 1 & 7 & 1\\
4 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 2 & 2 & 4 & 4 & 5 & 7 & 7 & 9 & 9 & 14 & 10 & 18 & 12 & 23\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 3 & 4 & 7 & 10 & 12 & 17 & 21 & 25 & 31 & 38 & 45 & \textemdash\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 4 & 7 & 12 & 20 & 27 & 38 & 52 & 66 & 84 & \textemdash\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 5 & 11 & 20 & 36 & 55 & 80 & 116 & \textemdash\\
8 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 6 & 16 & 32 & 61 & 103 & \textemdash\\
9 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 7 & 22 & 49 & \textemdash\\
10 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 8 & \textemdash\\
\hline
Total & 0 & 0 & 1 & 0 & 2 & 1 & 3 & 4 & 5 & 10 & 11 & 19 & 27 & 41 & 60 & 88 & 132 & 193 & 288 & 424 & \textemdash\\
\hline
\end{tabular}%
}
\end{table}
\endgroup

\begingroup
\hypersetup{hidelinks}
\newcommand{\NotationRef}[1]{\hyperref[#1]{\ref*{#1}}}

\section*{Index of notation}
\addcontentsline{toc}{section}{Index of notation}

We group related symbols together. The rightmost column lists the sections in which the symbols are defined or explained.
For one-variable series we take $f\in\{\xi,\lambda,\chi\}$ unless otherwise stated.
The domains of the maps are as specified in the text. Spans of values are taken over $\QQ$, and the subscript $k$ denotes the weight.

\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\newcommand{\NotationEntry}[3]{%
  $#1$ & {\raggedright #2\par} & {\raggedright #3\par}\\
}
\newcommand{\NotationGroup}[1]{%
  \multicolumn{3}{@{}l}{\textbf{#1}}\\*[3pt]
}

\begin{longtable}{@{}p{0.38\textwidth}p{0.474\textwidth}p{0.11\textwidth}@{}}
\hline
\textbf{Notation} & \textbf{Description} & \textbf{Section}\\
\hline
\endfirsthead
\multicolumn{3}{r}{Index of notation (continued)}\\
\hline
\textbf{Notation} & \textbf{Description} & \textbf{Section}\\
\hline
\endhead
\hline
\multicolumn{3}{r}{Continued on next page}\\
\endfoot
\hline
\endlastfoot

\NotationGroup{Basic notation}

\NotationEntry{\NN,\ [n]}
{The set of positive integers and the set $\{1,\ldots,n\}$}
  {\NotationRef{subsec:eisen_isom}, \NotationRef{subsec:drop1}}

\NotationEntry{A\ll B,\ B\gg A,\ \dist(t,S)}
{$|A|\leq C|B|$ for some uniform constant $C>0$, and the distance from $t$ to the set $S$}
  {\NotationRef{subsec:2var_eisen}, \NotationRef{subsec:1var_def}}

\NotationEntry{[t^n]F(t)}
{Coefficient of $t^n$ in a formal series}
  {\NotationRef{subsec:zeta_g_fourier}, \NotationRef{subsec:gc_duality}}

\NotationGroup{Indices and operations on indices}

\NotationEntry{\bk=(k_1,\ldots,k_r),\ \varnothing}
{An index and the empty index}
  {\NotationRef{sec:introduction}, \NotationRef{subsec:intro_eisen}}

\NotationEntry{\wt(\bk),\ \dep(\bk),\ \height(\bk)}
{Weight, depth, and height (the number of components at least $2$)}
  {\NotationRef{subsec:intro_hypergeometric}}

\NotationEntry{\{k_1,\ldots,k_r\}^n}
{Concatenation of $n$ copies of $(k_1,\ldots,k_r)$}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\overleftarrow{\bk}}
{Index with the components in reverse order}
  {\NotationRef{subsec:intro_eisen}, \NotationRef{subsec:2var_eisen}}

\NotationEntry{\bl\preceq\bk}
{$\bl$ is obtained from $\bk$ by replacing zero or more commas by $+$ signs}
  {\NotationRef{subsec:intro_hypergeometric}}

\NotationEntry{\bk^\star}
{Formal sum $S(\bk)$ of all $\bl$ such that $\bl\preceq\bk$}
  {\NotationRef{subsec:kxy}}

\NotationEntry{f^\star(\bk)}
{$f(\bk^\star)$. The superscript $\star$ indicates application of $S$ to the index}
  {\NotationRef{subsec:algebraic}, \NotationRef{sec:2var_cycl}}

\NotationEntry{S^t(\bk)}
{Sum over $\bl\preceq\bk$ with coefficients $t^{\dep(\bk)-\dep(\bl)}$}
  {\NotationRef{subsec:intro_hypergeometric}, \NotationRef{subsec:ellip_t-ohno-zagier}}

\NotationEntry{\bk^\vee}
{Hoffman dual of a nonempty index}
  {\NotationRef{subsec:kxy}}

\NotationEntry{(0)^\vee}
{Taken to be $\varnothing$ when a downward arrow produces $(0)$}
  {\NotationRef{subsec:cycl_kawashima}}

\NotationEntry{\bk^\dagger}
{Dual of an admissible index}
  {\NotationRef{subsec:ellip_relations}}

\NotationEntry{\bk_{\up},\ \bk_{\to}}
{Adding $1$ to the last component and appending a final $1$, respectively}
  {\NotationRef{subsec:kxy}}

\NotationEntry{{}_{\down}\bk,\ \bk_{\down}}
{Indices obtained by subtracting $1$ from the first and last components, respectively}
  {\NotationRef{subsec:cycl_kawashima}}

\NotationEntry{\bk_{\up^\varepsilon}}
{Index obtained by adding $\varepsilon$ to the last component}
  {\NotationRef{subsec:1var_aoki-ohno}}

\NotationEntry{\bk^\sharp}
  {$\sum_{\bl\preceq\bk}2^{\dep(\bl)}\bl$}
  {\NotationRef{subsec:1var_two-one_block_shuffle}}

\NotationEntry{I_+,\ I_{+,0},\ I_0}
{Nonempty indices, nonempty admissible indices, and all admissible indices including the empty index}
  {\NotationRef{subsec:1var_aoki-ohno}, \NotationRef{subsec:drop1}}

\NotationEntry{I(k),\ I_0(k)}
{Indices of weight $k$ and the admissible ones among them}
  {\NotationRef{subsec:eisen_isom}}

\NotationEntry{I(k,r),\ I(k,r,s)}
{Indices of weight $k$ and depth $r$, and those of height $s$ among them}
  {\NotationRef{subsec:cycl_t-ohno-zagier}, \NotationRef{subsec:cycl_sum}}

\NotationEntry{I_0(k,r),\ I_0(k,r,s)}
{Admissible indices of weight $k$ and depth $r$, and those of height $s$ among them}
  {\NotationRef{subsec:ellip_relations}}

\NotationEntry{I_0(k,*,s)}
{Admissible indices of weight $k$ and height $s$}
  {\NotationRef{subsec:1var_aoki-ohno}}

\NotationEntry{I_i(k,r)\quad(1\leq i\leq r)}
{Elements of $I(k,r)$ whose $i$th component is at least $2$}
  {\NotationRef{subsec:cycl_sum}}

\NotationGroup{Words, algebras, and products}

\NotationEntry{\QQ L,\ \QQ\langle L\rangle}
{Vector space with basis $L$ and free noncommutative algebra on $L$, respectively}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\circ,\ *}
{Product of letters and the associated quasi-shuffle product}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{S}
{Map summing over all ways of merging adjacent letters by $\circ$}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\mathfrak{X},\ z_{k,x_i}}
{Free noncommutative algebra for the shifts $x_1,\dots,x_R$ and its generators}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\mathfrak X_k,\ z_{k,x}\circ z_{l,y}}
{Degree-$k$ component of $\mathfrak X$ and the product $\delta_{x,y}z_{k+l,x}$ of letters}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{S_y,\ S_{y_1,\dots,y_r}}
{Map merging only letters with shift $y$, and a composition of such maps}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{z_k,\ \frakH}
{Letter $z_{k,0}$ and free noncommutative algebra $\QQ\langle X,Y\rangle$. In the word representation of indices, $z_k=YX^{k-1}$}
  {\NotationRef{subsec:algebraic}, \NotationRef{subsec:ellip_relations}}

\NotationEntry{\{X,Y\}^\times,\ \rev(w)}
{Set of all words in $X,Y$, including the empty word, and reversal of a word}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{\frakH^1,\ \frakH^0}
{$\QQ\oplus Y\frakH$ and $\QQ\oplus Y\frakH X$}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{\mathfrak S_{N,M}}
{Shuffles of $N$ letters with $M$ letters}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{\sh,\ *}
{Shuffle and harmonic products of indices}
  {\NotationRef{subsec:intro_eisen}, \NotationRef{subsec:algebraic}}

\NotationEntry{\ish}
{Shuffle product treating each component of an index as a single letter}
  {\NotationRef{subsec:1var_special_values}}

\NotationEntry{\star}
{Star harmonic product $S^{-1}(S(\bk)*S(\bl))$}
  {\NotationRef{subsec:ellip_relations}}

\NotationEntry{\bk\circledast\bl}
{Harmonic product of the indices with their last components removed, followed by the sum of those components}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\mu,\ \mu^{-1}}
{Bijection on indices used in the block shuffle relations and its inverse}
  {\NotationRef{subsec:ellip_two-one_formula}}

\NotationEntry{\widetilde{\sh}}
{Block shuffle product}
  {\NotationRef{subsec:ellip_two-one_formula}}

\NotationEntry{\hsh,\ \exp_H}
{Quasi-shuffle product merging only identical letters, and the corresponding Hoffman exponential}
  {\NotationRef{subsec:diff}}

\NotationEntry{\hast}
{Quasi-shuffle product defined by $(k)\circ(l)=(k+l)+(k+l-1)$}
  {\NotationRef{subsec:gc_fourier}}

\NotationEntry{\partial_n,\ \Delta_u}
{Derivations defined by $\partial_n(X)=-\partial_n(Y)=Y(Y+X)^{n-1}X$, and the exponential of their weighted generating series}
  {\NotationRef{subsec:ellip_relations}}

\NotationEntry{\calI_0,\ \calT_0,\ \frakR_\xi}
{Harmonic algebra of admissible indices, its symmetric algebra, and the differential ideal used in the conjecture on relations for $\xi_\calG$}
  {\NotationRef{subsec:1var_alg}}

\NotationEntry{\partial_1:\calT_0\to\calT_0}
{Derivation obtained by applying the rule $\partial_1(X)=YX,\ \partial_1(Y)=-YX$ to one factor at a time and summing}
  {\NotationRef{subsec:1var_alg}}

\NotationEntry{\iota}
{Anti-automorphism interchanging $X,Y$}
  {\NotationRef{subsec:ellip_bailey}}

\NotationEntry{\phi}
{Automorphism defined by $X\mapsto X+Y,\ Y\mapsto -Y$}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\eta_u}
{Map replacing $k_i$ by $k_i+e_i$, multiplying by $\prod_i\binom{k_i+e_i-1}{e_i}u^{e_i}$, and summing over all $e_i\geq0$}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\overline{\Phi(X,Y)}}
{Coefficientwise complex conjugation}
  {\NotationRef{subsec:kz}}

\NotationGroup{Ordered sets, frames, and lattices}

\NotationEntry{\ZZ(\tau),\ \ZZ_+(\tau)}
{$\ZZ+\ZZ\tau$ and its positive part in the lexicographic order}
  {\NotationRef{sec:introduction}, \NotationRef{subsec:2var_eisen}}

\NotationEntry{\ZZ(\tau,\sigma),\ \ZZ_+(\tau,\sigma)}
{$\ZZ+\ZZ\tau+\ZZ\sigma$ and its positive part}
  {\NotationRef{subsec:intro_2var_eisen}, \NotationRef{subsec:ellip_diamond}}

\NotationEntry{\ZZ^x,\ \ZZ_{\calX}}
{$\ZZ+x$ and the ordered disjoint union of the $\ZZ^{x_i}$ for $\calX=(x_1,\dots,x_R)$}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\calX,\ \widehat{\calX},\ \ZZ_{\widehat{\calX}}}
{Frame ($R=4$), sequence of frames, and its lattice}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\prec,\ \preceq}
{Strict order on the lattice and the corresponding non-strict order}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\triangleleft}
{$\prec$ with equality allowed only on the lattices of components $2$ and $4$}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\trianglelefteq}
{$\prec$ with equality allowed only on the lattices of components $1$ and $4$}
  {\NotationRef{subsec:algebraic}, \NotationRef{subsec:kxy}}

\NotationEntry{z_{k,\calX},\ \epsilon_k^\calX(n)}
{Linear combination of letters associated with a frame and the coefficient of the letter corresponding to the copy containing $n$}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\bk|\calX,\ \pi_{i,j},\ (\bk|\calX)_{i,j}}
{Linear combination of words associated with a frame, projection retaining only letters of components $i,j$, and the resulting image}
  {\NotationRef{subsec:1var_def}}

\NotationEntry{\calX^*}
{Frame $(-x_2,-x_1,1-x_3,1-x_4)$ used in the reversal formula for the star version}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\calX^-,\ \zeta^-(\bk|\calX)}
{Frame with all signs reversed and $(-1)^{\wt(\bk)}\zeta_{-\infty,0}(\overleftarrow{\bk}|\calX^-)$}
  {\NotationRef{subsec:2var_eisen}}

\NotationEntry{\calX^t,\ \calX_{M,N}(\tau)}
{Translated frame and the sequence of $\calX^{m\tau}$ for $M\leq m\leq N$}
  {\NotationRef{subsec:2var_eisen}}

\NotationEntry{\calX_{a,b}^{(y)}}
{Frame with only components $a,b$ shifted by $y$}
  {\NotationRef{subsec:1var_def}}

\NotationEntry{\calX(\tau),\ \ZZ_{\calX}(\tau)}
{Eisenstein frame and its lattice}
  {\NotationRef{subsec:2var_eisen}}

\NotationEntry{\widehat{\calX}(\tau),\ \ZZ_{\widehat{\calX}}(\tau)}
{Sequence of Eisenstein frames and its lattice}
  {\NotationRef{subsec:ellip_diamond}}

\NotationEntry{\calX_{M,N}(\tau,\sigma),\ \calX(\tau,\sigma)}
{Sequences of $\calX^{l\sigma}(\tau)$ for $M\leq l\leq N$ and $l\in\ZZ$, respectively}
  {\NotationRef{subsec:ellip_diamond}}

\NotationEntry{\ZZ_\calX(\tau,\sigma),\ \ZZ^x(\tau,\sigma)}
{Lattice of $\calX(\tau,\sigma)$ and the translate $\ZZ(\tau,\sigma)+x$}
  {\NotationRef{subsec:ellip_diamond}, \NotationRef{subsec:kxy}}

\NotationEntry{\calX_{x,y}^+,\ \calX_{x,y}^-}
{$(0,x,1-y,x+y)$ and $(-x-y,-y,1-x-2y,0)$}
  {\NotationRef{subsec:2var_eisen}}

\NotationEntry{\widehat{\calX}_{x,y},\ \widehat{\calX}_{x,y}(\tau)}
{Sequence of the positive and negative frames in that order, and its Eisenstein analogue}
  {\NotationRef{subsec:2var_eisen}, \NotationRef{subsec:ellip_diamond}}

\NotationEntry{\ZZ_{x,y}^{\pm},\ \ZZ_{x,y}^+(\tau),\ \ZZ_{x,y}^+(\tau,\sigma)}
{Lattices of $\calX_{x,y}^{\pm}$ and the two extensions for the positive frame}
  {\NotationRef{subsec:2var_eisen}, \NotationRef{subsec:ellip_diamond}}

\NotationEntry{0^+,\ 0^-,\ 0'}
{Copies of $0$ in the lattices of $\calX_{x,y}^\pm$, respectively, and the copy of $0$ at the upper endpoint of a diamond series}
  {\NotationRef{subsec:2var_eisen}, \NotationRef{subsec:eisen_isom}}

\NotationEntry{\ZZ\left(\tau,\frac 1N\right),\ \ZZ\left(\frac 1N\right),\ 0'}
{Formal direct sums used to specify the order. The point $0'$ corresponds to $N\cdot\frac 1N-1$}
  {\NotationRef{subsec:cycl_kawashima}, \NotationRef{subsec:cycl_t-ohno-zagier}}

\NotationEntry{\epsilon_k^{\widehat{\calX}}(n),\ \epsilon_k^{\calX(\tau)}(\omega),\ \epsilon_k(\omega)}
{Coefficients determined by the frame containing the lattice point, and their abbreviated notation}
  {\NotationRef{subsec:algebraic}, \NotationRef{subsec:ellip_diamond}}

\NotationGroup{Sums associated with frames and two-variable multiple Eisenstein series}

\NotationEntry{\zeta_{M,N}^{\prec}(w;t),\ \widehat{\zeta}^{\prec}(w;t)}
{Strict multiple sum for shifted letters and the corresponding regularized bilateral sum}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\zeta_{M,\infty}^{\prec}(w;t),\ \zeta_{-\infty,N}^{\prec}(w;t)}
{Constant terms of the regularization polynomials in the asymptotic expansions at the respective endpoints}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\zeta_{M,N}(\bk|\calX;t),\ \zeta_{M,N}^\star(\bk|\calX;t)}
{Multiple sum associated with a frame and the star version of this sum}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\zeta_{M,N}(\bk|\widehat{\calX};t),\ \widehat{\zeta}(\bk|\calX;t)}
{Multiple sum for a sequence of frames and bilateral infinite sum for a single frame}
  {\NotationRef{subsec:algebraic}}

\NotationEntry{\zeta_N(\bk|\calX),\ \zeta(\bk|\calX)}
{Sums with lower endpoint $0$ and upper endpoints $N,\infty$, respectively}
  {\NotationRef{subsec:2var_eisen}}

\NotationEntry{\zeta_{\calG,\omega,\Omega}(\bk|\calX;t)}
{Multiple sum with endpoints $\omega,\Omega$ on the lattice of $\calX(\tau)$}
  {\NotationRef{subsec:2var_eisen}}

\NotationEntry{\zeta(\bk|\calX(\tau);t),\ \widehat\zeta(\bk|\calX(\tau);t)}
{Sums with upper endpoint $\infty\tau$ and lower endpoints $0,-\infty\tau$, respectively}
  {\NotationRef{subsec:2var_eisen}}

\NotationEntry{\zeta_{\calE,\omega,\Omega}(\bk|\calX;t)}
{Multiple sum with endpoints $\omega,\Omega$ on the lattice of $\calX(\tau,\sigma)$}
  {\NotationRef{subsec:ellip_diamond}}

\NotationEntry{\zeta_{\calG,\Omega}(\bk|\calX;t),\ \zeta_{\calE,\Omega}(\bk|\calX;t)}
{Multiple sums with lower endpoint $0$}
  {\NotationRef{subsec:2var_eisen}, \NotationRef{subsec:ellip_diamond}}

\NotationEntry{\zeta_{\calE,\Omega}(k),\ \zeta_{\calE,\Omega}(\bk)}
{Sums over $0\prec\omega_1\prec\cdots\prec\omega_r\prec\Omega$. For $\omega=l\sigma+m\tau+n$, sum over $n,m,l$ in that order}
  {\NotationRef{subsec:ellip_relations}, \NotationRef{subsec:ellip_two-one_formula}}

\NotationEntry{\zeta_{\calE,\Omega}(k|x),\ \zeta_{\calE,\Omega}(k;t)}
{Sums of depth $1$ with shifted denominators. Only the first includes the lattice point $0$}
  {\NotationRef{subsec:ellip_relations}}

\NotationEntry{\xi^\pm(\bk|x,y),\ \xi(\bk|x,y)}
{Positive and negative parts of a two-variable multiple zeta value and their combination}
  {\NotationRef{subsec:intro_2var_eisen}, \NotationRef{subsec:2var_eisen}}

\NotationEntry{\xi_N^+(\bk|x,y),\ \xi_N^\diamondsuit(\bk|x)}
{Finite sum for the positive part and its specialization at $y=1-x-N$}
  {\NotationRef{subsec:eisen_isom}}

\NotationEntry{\zeta^\diamondsuit(\bk)}
{Limit of $\xi^\diamondsuit(\bk|x)$ as $x\to i\infty$}
  {\NotationRef{sec:1var_eisen}}

\NotationEntry{\xi^\diamondsuit(\bk|x)}
{Family of $\xi_N^\diamondsuit(\bk|x)$ indexed by $N$}
  {\NotationRef{subsec:eisen_isom}}

\NotationEntry{\xi_{\calG,\Omega}^+(\bk|x,y;t),\ \xi_\calG^\pm(\bk|x,y)}
{Eisenstein analogues of the positive part with upper endpoint $\Omega$ and of the positive and negative infinite sums}
  {\NotationRef{subsec:2var_eisen}}

\NotationEntry{\xi_\calG(\bk|x,y)}
{Two-variable multiple Eisenstein series}
  {\NotationRef{subsec:2var_eisen}}

\NotationEntry{\xi_{\calG,\Omega}^\diamondsuit(\bk|x),\ \xi_\calG^\diamondsuit(\bk|x)}
{Specialization of $\xi_{\calG,\Omega}^+$ at $y=1-x-\Omega$ and the corresponding family}
  {\NotationRef{subsec:eisen_isom}}

\NotationEntry{\xi_{\calE,\Omega}^+(\bk|x,y;t)}
{Elliptic analogue of the positive part associated with $\calX^+_{x,y}(\tau,\sigma)$}
  {\NotationRef{subsec:ellip_diamond}}

\NotationEntry{\xi_{\calE,\Omega}^\diamondsuit(\bk|x),\ \xi_\calE^\diamondsuit(\bk|x)}
{Elliptic diamond series and the family indexed by $\Omega$}
  {\NotationRef{subsec:ellip_diamond}}

\NotationEntry{\xi_{\calE,\Omega}^{\diamondsuit,\star}(\bk|x),\ \xi_\calE^{\diamondsuit,\star}(\bk|x)}
{Star version of the elliptic diamond series and the corresponding family}
  {\NotationRef{subsec:ellip_diamond}}

\NotationGroup{Connectors, connected sums, and Kaneko--Xu--Yamamoto-type identities}

\NotationEntry{\xi_{\calEK,\Omega}^+(\bk|x,y)}
{Signed sum with reversed index, lower endpoint $1-x-y-\Omega$, and upper endpoint $0$}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\xi_{\calEK,\Omega}^\diamondsuit(\bk|x;t)}
{Specialization of $\xi_{\calEK,\Omega}^+$ at $y=1-x-\Omega-t$}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\xi_{\calEK,\Omega}^{\diamondsuit,\star}(\bk|x;t)}
{Star version of $\xi_{\calEK,\Omega}^\diamondsuit$}
  {\NotationRef{subsec:kxy}}

\NotationEntry{C_u(\omega,\nu),\ Z^\star_\Omega(\bk;\bl|x;t,u)}
{Connector and connected sum for elliptic diamond series}
  {\NotationRef{subsec:kxy}}

\NotationEntry{\calX_{x,y}^{\calK,-}}
{Frame $(x+y-1,0,x,y)$ used for the negative part}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\xi_{\calGK}^{\pm}(\bk|x,y;t)}
{Positive and negative parts defined using $\calX^+_{1-x-y,y}$ and $\calX^{\calK,-}_{x,y}$, respectively}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\xi_{\calGK}(\bk|x,y;u,v),\ \xi_{\calGK}^\star(\bk|x,y;u,v)}
{Sum combining the positive and negative parts, and its star version}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\xi_{\calGK}(\bk|x,y;t)}
  {$\xi_{\calGK}(\bk|x,y;0,t)$}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\xi_\calG(\bk|x,y;u,v)}
{Sum with the denominators of the positive and negative parts shifted by $u,-v$, respectively}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\calX_{x,y}^\vee,\ \ZZ_{x,y}^\vee}
{Frame $(1-x-y,1-x,2-2x-y,1)$ and its lattice}
  {\NotationRef{subsec:cycl_kawashima}}

\NotationEntry{D_{u,v}(\omega,\nu),\ Z_\Omega^\vee(\bk;\bl|x,y;u,v)}
{Connector and connected sum used in the Kawashima-type relation}
  {\NotationRef{subsec:cycl_kawashima}}

\NotationEntry{D_{u,v,N}(\omega,\nu)}
{Specialization of $D_{u,v}(\omega,\nu)$ at $\sigma=\frac{1-u-v}{N}$}
  {\NotationRef{subsec:cycl_kawashima}}

\NotationEntry{Z_{\calEC,N}^\vee(\bk;\bl|x,y;u,v)}
{Limit of the connected sum with $\Omega=N\sigma-1$ as $\sigma\to\frac{1-u-v}N$}
  {\NotationRef{subsec:cycl_kawashima}}

\NotationEntry{D_N,\ Z_{\calEC,N}^\vee(\bk;\bl|x,y)}
{Specializations of $D_{u,v,N}$ and $Z_{\calEC,N}^{\vee}$ at $u=v=0$}
  {\NotationRef{subsec:cycl_kawashima}}

\NotationEntry{Z_{\calGRS}^\vee}
{Connected sum $Z_{\calEC,1}^\vee$}
  {\NotationRef{subsec:sym_kxy}}

\NotationGroup{Regularization and two-variable cyclotomic and symmetric analogues}

\NotationEntry{\widetilde{\xi}_\calG^-(\bk|x,y;s),\ \xi^-_\calG(\{1\}^n,\bk|x,y)}
{Shifted negative part and the extension to indices with leading $1$'s}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\widetilde{\xi}_\calG(w|x,y),\ \xi_\calG^{\sh}(w|x,y)}
{Auxiliary value formed from the positive and negative parts, and its regularization}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\Gamma_\calG^{\sh}(u,v)}
{Correction factor in the regularization of two-variable multiple Eisenstein series}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\xi_\calG^{\star,\sh}(\bk|x,y)}
{Regularization of the star version using coefficients of $\xi_{\calGK}^\star$}
  {\NotationRef{subsec:reg_kxy}}

\NotationEntry{\xi_{\calGC,N}(\bk|x,y),\ \xi_{\calGC}(\bk|x,y)}
{$N$th component of the two-variable cyclotomic Eisenstein series and the full family}
  {\NotationRef{sec:2var_cycl}}

\NotationEntry{\xi_{\calEC,N}(\bk|x,y),\ \xi_{\calEC}(\bk|x,y)}
{$N$th component of the elliptic analogue of the two-variable cyclotomic Eisenstein series and the full family}
  {\NotationRef{sec:2var_cycl}}

\NotationEntry{\xi_{\calRS}^-(\bk|x,y),\ \xi_{\calRS}(\bk|x,y)}
{Negative part of the two-variable refined symmetric multiple zeta value and the value itself, $\xi_{\calGC,1}$}
  {\NotationRef{sec:2var_cycl}}

\NotationEntry{\xi_{\calGRS}(\bk|x,y)}
{Two-variable symmetric multiple Eisenstein series $\xi_{\calEC,1}(\bk|x,y)$}
  {\NotationRef{sec:2var_cycl}}

\NotationEntry{\xi_{\calEC,N}^\vee(\bk|x,y),\ \xi_{\calEC}^{\vee,\star}(\bk|x,y)}
{Cyclotomic limit defined using $\calX_{x,y}^\vee$ and the star version of the resulting family}
  {\NotationRef{subsec:cycl_kawashima}, \NotationRef{subsec:cycl_relations}}

\NotationEntry{\xi_\calEC^\vee(\bk|x,y)}
{Family of $\xi_{\calEC,N}^\vee(\bk|x,y)$}
  {\NotationRef{subsec:cycl_kawashima}}

\NotationEntry{\xi_{\calGRS}(\bk|x,y;u,v),\ \xi_{\calGRS}^\vee(\bk|x,y;u,v)}
{Shifted symmetric analogues defined using $\calX_{x,y}^+$ and $\calX_{x,y}^\vee$, respectively}
  {\NotationRef{subsec:sym_kxy}}

\NotationEntry{\xi_\calGC^\vee(\bk|x,y)}
{Family of $\xi_{\calGC,N}^\vee(\bk|x,y)$ indexed by $N$}
  {\NotationRef{subsec:1var_cycl_kawashima}}

\NotationGroup{Shifted factorials, special functions, and hypergeometric series}

\NotationEntry{p,\ q}
  {$e^{2\pi i\sigma},\ e^{2\pi i\tau}$}
  {\NotationRef{subsec:ellip_t-ohno-zagier}}

\NotationEntry{(a)_\nu,\ (a_1,\dots,a_r)_\nu}
{Rising factorial $\Gamma(a+\nu)/\Gamma(a)$ and products of such factorials}
  {\NotationRef{subsec:ellip_t-ohno-zagier}}

\NotationEntry{(a;q)_n,\ (a_1,\dots,a_r;q)_n}
{$q$-shifted factorial and products thereof}
  {\NotationRef{subsec:ellip_t-ohno-zagier}}

\NotationEntry{\theta(a;q),\ \theta(a_1,\dots,a_r;q)}
{Theta function and products of theta functions}
  {\NotationRef{subsec:ellip_t-ohno-zagier}}

\NotationEntry{(a;p,q)_n,\ (a_1,\dots,a_r;p,q)_n}
{Elliptic shifted factorial defined using theta functions, and products thereof}
  {\NotationRef{subsec:ellip_t-ohno-zagier}}

\NotationEntry{\left[\begin{smallmatrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{smallmatrix}\right]_\Omega(\tau,\sigma)}
{Lattice product expressing a ratio of elliptic shifted factorials}
  {\NotationRef{subsec:ellip_t-ohno-zagier}}

\NotationEntry{\Gamma_\calG(a),\ \sin_\calG(a)}
{Eisenstein analogues of the gamma and sine functions}
  {\NotationRef{subsec:intro_hypergeometric}, \NotationRef{subsec:reg_kxy}}

\NotationEntry{\psi_\calG(a),\ \cot_\calG(a)}
{Logarithmic derivatives of $\Gamma_\calG(a)$ and $\sin_\calG(a)$}
  {\NotationRef{subsec:eisen_li}}

\NotationEntry{[a]_\nu,\ [a_1,\dots,a_r]_\Omega}
{Eisenstein shifted factorial $\Gamma_\calG(a+\nu)/\Gamma_\calG(a)$ and products thereof}
  {\NotationRef{subsec:eisen_t-ohno-zagier}}

\NotationEntry{\left[\begin{smallmatrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{smallmatrix}\right]_\Omega(\tau)}
{Ratio of Eisenstein shifted factorials for $0\preceq\Omega\in\ZZ(\tau)$}
  {\NotationRef{subsec:eisen_t-ohno-zagier}}

\NotationEntry{[a]_\Omega\quad(0\preceq\Omega\in\ZZ(\tau,\sigma))}
{Shifted factorial used to factor the ratio of elliptic shifted factorials}
  {\NotationRef{subsec:cycl_sum}}

\NotationEntry{\left[\begin{smallmatrix}a_1,\dots,a_r\\b_1,\dots,b_r\end{smallmatrix}\right]_{\omega,N}(\tau),\ [a]_{\omega,N}}
{Cyclotomic analogues of a ratio of elliptic shifted factorials and of an Eisenstein shifted factorial}
  {\NotationRef{subsec:cycl_t-ohno-zagier}}

\NotationEntry{{}_{r}H_{r}^{\calE,+},\ {}_{r+1}F_r^\calE}
{Elliptic hypergeometric series and the specialization of ${}_{r+1}H_{r+1}^{\calE,+}$ with last lower parameter equal to $1$}
  {\NotationRef{subsec:ellip_t-ohno-zagier}}

\NotationEntry{{}_{r}H_{r}^{\calG,+},\ {}_{r+1}F_r^\calG}
{Eisenstein hypergeometric series}
  {\NotationRef{subsec:eisen_t-ohno-zagier}, \NotationRef{subsec:eisen_hyp}}

\NotationEntry{{}_{r}H_{r}^{\calG}}
{Bilateral Eisenstein hypergeometric series summed over all of $\ZZ(\tau)$}
  {\NotationRef{subsec:eisen_bihyp}, \NotationRef{subsec:eisen_vwp_bihyp}}

\NotationEntry{{}_{r+1}F_r,\ {}_rH_r}
{Unilateral and bilateral hypergeometric series}
  {\NotationRef{subsec:eisen_bihyp}}

\NotationEntry{{}_{r+1}\phi_r,\ {}_r\psi_r}
{Unilateral and bilateral basic hypergeometric series}
  {\NotationRef{subsec:eisen_bihyp}}

\NotationEntry{{}_{r}H_{r}^{\calEC,N},\ {}_{r+1}F_r^{\calEC,N}}
{Cyclotomic analogues of elliptic hypergeometric series}
  {\NotationRef{subsec:cycl_t-ohno-zagier}}

\NotationEntry{{}_{r}H_{r}^{\calGC,N},\ {}_{r+1}F_r^{\calGC,N}}
{Cyclotomic analogues of Eisenstein hypergeometric series}
  {\NotationRef{subsec:cycl_t-ohno-zagier}}

\NotationEntry{\sin_{\calEC,N}(a),\ \cot_{\calEC,N}(a)}
{$\sin_\calG(Na)(N\tau)$ and its logarithmic derivative with respect to $a$}
  {\NotationRef{subsec:cycl_t-ohno-zagier}}

\NotationEntry{\sin_\calGC(a),\ \cot_\calGC(a)}
{$(N\sin(Na))_N$ and $(N\cot(Na))_N$}
  {\NotationRef{subsec:cycl_t-ohno-zagier}}

\NotationEntry{\psi_{\calEC,N}(a),\ \psi_{\calGC,N}(a)}
{$\psi_\calG$ and the digamma function, corrected by weighted sums of the Eisenstein and ordinary cotangent functions, respectively}
  {\NotationRef{subsec:cycl_sum}}

\NotationGroup{One-variable multiple Eisenstein series and their specializations}

\NotationEntry{\xi(\bk|x),\ \lambda(\bk|x),\ \chi(\bk|x)}
{Limits of $\xi(\bk|x,y),\xi(\bk|y,x),\xi(\bk|x-y,y)$ as $y\to i\infty$}
  {\NotationRef{sec:1var_eisen}}

\NotationEntry{\ZZ_x,\ \mathfrak{I}_x,\ \ZZ_x(\tau)}
{Ordered set and free noncommutative algebra associated with $(0,x)$, and the Eisenstein analogue of the lattice}
  {\NotationRef{subsec:1var_def}}

\NotationEntry{\triangleleft,\ \epsilon_k^\xi(\omega),\ \epsilon_k^\lambda(\omega)}
{$\prec$ with equality allowed only on $\ZZ^x(\tau)$, and the coefficients in the one-variable sums}
  {\NotationRef{subsec:1var_def}}

\NotationEntry{\zeta_{\calG,\omega,\Omega}(w;t),\ \zeta_\calG(w;t)}
{Lattice sum for a word in shifted letters and its specialization at $\omega=0,\Omega=\infty\tau$}
  {\NotationRef{subsec:1var_def}}

\NotationEntry{\zeta_\calG(z_{k_1}\cdots z_{k_r};t)}
{For admissible indices, the value in Section~6 equals $\zeta_\calG^\natural(\bk;t)$ in Section~8}
  {\NotationRef{subsec:1var_def}, \NotationRef{subsec:def_zeta}}

\NotationEntry{\xi(\bk|x;t),\ \widehat{\xi}(\bk|x;t)}
{Shifted one-variable multiple zeta value and its bilateral version}
  {\NotationRef{subsec:1var_def}}

\NotationEntry{\lambda^\pm(\bk|x;t),\ \widehat{\lambda}^\pm(\bk|x;t)}
{Positive and negative parts of the one-variable function $\lambda$ and their bilateral versions}
  {\NotationRef{subsec:1var_def}}

\NotationEntry{\chi^+(\bk|x;t),\ \widehat{\chi}^+(\bk|x;t)}
{$\chi^+$ and its bilateral version}
  {\NotationRef{subsec:def_zeta}}

\NotationEntry{\xi_\calG(\bk|x;t),\ \lambda_\calG(\bk|x)}
{Eisenstein analogues of the one-variable functions $\xi$ and $\lambda$}
  {\NotationRef{subsec:1var_def}}

\NotationEntry{\lambda_\calG^\pm(\bk|x;t),\ \chi_\calG^+(\bk|x;t)}
{Positive and negative parts of $\lambda_\calG$ and the positive part of $\chi_\calG$}
  {\NotationRef{subsec:1var_def}}

\NotationEntry{\widehat\xi_N(\bk;t),\ \xi_{\calG,M}(\bk|x;t)}
{Sum on $\ZZ_x$ with endpoints $-N,N$, and sum with the index in the $\tau$-direction bounded above by $M$}
  {\NotationRef{subsec:1var_def}, \NotationRef{subsec:1var_reg_kxy}}

\NotationEntry{f_\calG(\bk),\ \chi_\calG(\bk|x)}
{$f_\calG(\bk|1/2)$ and $\chi_\calG^{\sh}(\bk|x)$}
  {\NotationRef{subsec:1var_def}, \NotationRef{subsec:drop1}}

\NotationEntry{\zeta_{\calG,\Omega}^\diamondsuit(\bk),\ \zeta_\calG^\diamondsuit(\bk)}
{Multiple sum with upper endpoint $\Omega$ and shift $1-\Omega$, and the corresponding family}
  {\NotationRef{subsec:1var_def}}

\NotationEntry{\zeta_\calG^{\diamondsuit,t}(\bk),\ \zeta_{\calG,\Omega}^{\diamondsuit,\star}(\bk)}
{Interpolated value of $\zeta_\calG^\diamondsuit$ and the star version of the component indexed by $\Omega$}
  {\NotationRef{subsec:1var_t-ohno-zagier}, \NotationRef{subsec:1var_special_values}}

\NotationEntry{\zeta_{\calGC,N}^\diamondsuit(\bk),\ \zeta_\calGC^\diamondsuit(\bk)}
{Limit of $\zeta_{\calG,N\tau}^\diamondsuit$ as $\tau\to \frac 1{2N}$ and the corresponding family}
  {\NotationRef{subsec:1var_def}}

\NotationEntry{\zeta_\calGA^\diamondsuit(\bk)}
{Class of $\zeta_\calGC^\diamondsuit(\bk)$ modulo multiples of $\zeta_\calGC^\diamondsuit(2)$}
  {\NotationRef{subsec:1var_aoki-ohno}}

\NotationEntry{\xi_\calG^*(\bk|x;t),\ \xi_{\calG,n}^*(\bk|x)}
{Harmonic regularization of $\xi_\calG$ and its coefficient of $t^n$}
  {\NotationRef{subsec:1var_reg_kxy}}

\NotationEntry{\widetilde{\lambda}_\calG^-(\bk|x;s),\ \widetilde{\lambda}_\calG(w|x)}
{Shifted sum for the negative part of $\lambda_\calG$ and an auxiliary value used in regularization}
  {\NotationRef{subsec:1var_reg_kxy}}

\NotationEntry{f_\calG^{\sh}(w|x),\ f_\calG^{\sh}(w)}
{One-variable regularization and its value at $x=\frac 12$}
  {\NotationRef{subsec:1var_reg_kxy}, \NotationRef{subsec:1var_regularization}}

\NotationEntry{\Phi_{\calG,f}^{\sh}(X,Y),\ \widetilde{\Phi}_{\calG,\chi}^{\sh}(X,Y)}
{Noncommutative generating function of $f_\calG^{\sh}$ and, for $\chi$, the series obtained by multiplying it by gamma factors on the left and right}
  {\NotationRef{subsec:1var_regularization}}

\NotationEntry{f_{\calGK}(\bk|x;u,v)}
{Sum with two shifts used in regularization and duality}
  {\NotationRef{subsec:1var_reg_kxy}, \NotationRef{subsec:1var_regularization}}

\NotationEntry{\xi_{\calGK,\Omega}^\diamondsuit(\bk;t),\ \xi_\calGK^\diamondsuit(\bk;t)}
{Sum with $x=1-\Omega-t$ and the corresponding family}
  {\NotationRef{subsec:1var_reg_kxy}}

\NotationEntry{\xi_{\calGK,\Omega}^\diamondsuit(\bk|x;t)}
{$\xi_{\calEK,\Omega}^\diamondsuit(\bk|x;t)$ for $\Omega\in\ZZ_+(\tau)$}
  {\NotationRef{subsec:1var_reg_kxy}}

\NotationEntry{\xi_\calG^{\star,\sh}(\bk|x),\ \lambda_\calG^{\star,\sh}(\bk|x)}
{Regularizations of the star versions, defined using coefficients of $\chi_\calGK^\star$ and $\lambda_\calGK^\star$, respectively}
  {\NotationRef{subsec:1var_reg_kxy}}

\NotationEntry{\widetilde{\zeta}_\calGC^\diamondsuit(k),\ \widetilde{\zeta}_{\sgn,\calGC}^\diamondsuit(k)}
{In odd weight, two sums involving the fractional part $\left\{\frac{n}{2N}\right\}$, the second with alternating signs. Both are $0$ in even weight}
  {\NotationRef{subsec:1var_relations}, \NotationRef{subsec:1var_special_values}}

\NotationEntry{\zeta_{\sgn,\calG}(k)}
{Eisenstein series with sign $(-1)^m$ at $\omega=m\tau+n$}
  {\NotationRef{subsec:1var_aoki-ohno}, \NotationRef{subsec:1var_special_values}}

\NotationEntry{\zeta_{\od,\calG}(k)}
  {$\zeta_\calG\left(k\big|\frac 12\right)$}
  {\NotationRef{subsec:1var_special_values}}

\NotationEntry{\zeta(\bk|x)}
{Multiple zeta value summed over $0\leq n_1<\cdots<n_r$, with each summation index shifted by $x$ in the denominator}
  {\NotationRef{subsec:drop1}}

\NotationGroup{Block transforms, cyclic operations, and the Drop1 operator}

\NotationEntry{\zeta^\sharp(\bk),\ \zeta_\od(\bk),\ \zeta_\od^\sharp(\bk)}
{The first is $\zeta(\bk^\sharp)$. The second is a multiple sum over positive half-integers $n+\frac 12$, and the third is its $\sharp$-version.}
  {\NotationRef{subsec:1var_two-one_block_shuffle}}

\NotationEntry{\xi_{\rot,\calG}^\sharp(\bk),\ \xi_{\rod,\calG}^\sharp(\bk)}
{Signed sums using $\zeta^\sharp$ and $\zeta_\od^\sharp$, respectively, on the initial segment}
  {\NotationRef{subsec:1var_two-one_block_shuffle}}

\NotationEntry{\xi_{\rot,\calG}(\bk),\ \xi_{\rod,\calG}(\bk)}
{Maps whose values at $\bk^\sharp$ give the respective $\sharp$-versions above}
  {\NotationRef{subsec:1var_two-one_block_shuffle}}

\NotationEntry{\lambda_{\rot,\calG}(\bk),\ \block(\bk)}
{$\xi_{\rot,\calG}(\bk^\dagger)$ and signed block notation}
  {\NotationRef{subsec:1var_two-one_block_shuffle}}

\NotationEntry{\sblock,\ \sblock^{-1}}
{Unsigned version of $\block$ and the inverse of the restriction specified in the text}
  {\NotationRef{subsec:1var_two-one_block_shuffle}}

\NotationEntry{\lambda_{\alt,\calG}^+(\bk|x),\ \lambda_{\alt,\calG}(\bk|x)}
{Positive part of $\lambda_{\alt,\calG}$ and the analogue defined using $\chi_\calG^+$}
  {\NotationRef{subsec:1var_two-one_block_shuffle}}

\NotationEntry{\lambda_{\alt}(\bk),\ \lambda_{\alt,\calG}(\bk)}
{Specializations of $\lambda_{\alt}(\bk|x)$ and its Eisenstein analogue at $x=\frac 12$}
  {\NotationRef{subsec:1var_two-one_block_shuffle}}

\NotationEntry{\lambda_{\od,\calG}^+(\bk),\ \chi_{\od,\calG}^+(\bk;t)}
{Positive parts with half-integer shifts}
  {\NotationRef{subsec:1var_two-one_block_shuffle}}

\NotationEntry{\lambda_{\od,\calGK}(\bk;t),\ \lambda_{\od,\calGK,1}(\bk)}
{Sum formed from $\lambda_{\od,\calG}^+$ and $\chi_{\od,\calG}^{+,\star}$, and its coefficient of $t$}
  {\NotationRef{subsec:1var_two-one_block_shuffle}}

\NotationEntry{\cyc(w),\ \alpha_W(w),\ C_W(w)}
{Sum of cyclic permutations, the map that replaces a final $W$ by $X$ and sends all other words to $0$, and $Y\alpha_W(\cyc(w))$}
  {\NotationRef{subsec:1var_twisted_cyclic}}

\NotationEntry{\widetilde c,\ c^\dagger,\ \widetilde C_W,\ C_W^\dagger}
{Maps transforming the last letter and moving it to the front, and twisted cyclic sums}
  {\NotationRef{subsec:1var_twisted_cyclic}}

\NotationEntry{A_\ev,\ A_\od}
{Even and odd parts of the set $A$}
  {\NotationRef{subsec:drop1}}

\NotationEntry{\bl_{=1},\ \bl_{>1},\ \bl_{A,B}}
{Sets of positions where the component equals $1$ and where it exceeds $1$, respectively, and the index obtained by subtracting $1$ from the components at positions in $B$ and then deleting those at positions in $A$}
  {\NotationRef{subsec:drop1}}

\NotationEntry{\eo(S),\ \oe(S)}
{Families of subsets of $S$ formed from pairs of an even integer and the next odd integer, or an odd integer and the next even integer, respectively}
  {\NotationRef{subsec:drop1}}

\NotationEntry{\eo_\times(S),\ \oe_\times(S)}
{Families of subsets of $S$ containing no complete pair of the respective kind above}
  {\NotationRef{subsec:drop1}}

\NotationEntry{\mathfrak D,\ \calD}
{Map on indices of even depth and the Drop1 operator defined in terms of it}
  {\NotationRef{subsec:drop1}}

\NotationEntry{2^{\dep},\ (-1)^{\wt-\dep}}
{Maps multiplying each index by a coefficient depending on depth and by a sign depending on weight and depth, respectively}
  {\NotationRef{subsec:1var_alg}}

\NotationEntry{\rho,\ \rho^\dagger}
{Block transform $2^{\dep}\circ S\circ(-1)^{\wt-\dep}\circ\mu^{-1}\circ S^{-1}$ and the composition $\rho\circ\iota$}
  {\NotationRef{subsec:1var_alg}}

\NotationEntry{\widehat{\rho},\ \sym(f)}
{Symmetric block transform and the map $\frac12 f\circ\widehat{\rho}^{-1}\circ(1+\phi)$ obtained from an admissible mould $f$}
  {\NotationRef{subsec:1var_cycl_sym_block_transform}}

\NotationEntry{\zeta_{\rot,\calGC}^\diamondsuit,\ \lambda_{\rot,\calGC}}
{$\lambda_\calGC\circ\widehat{\rho}$ and $\sym(\zeta_\calGC^\diamondsuit)$}
  {\NotationRef{subsec:1var_cycl_sym_block_transform}}

\NotationGroup{One-variable cyclotomic and symmetric analogues and their special values}

\NotationEntry{f_{\calG,\Omega}^+(\bk|x)}
{One-variable positive part truncated at $\Omega$}
  {\NotationRef{subsec:1var_cycl_def}}

\NotationEntry{f_{\calGC,N}(\bk|x),\ f_\calGC(\bk|x)}
{Limit of the positive part with $\Omega=N\tau-1$ as $\tau\to\frac 1N$ and the corresponding family}
  {\NotationRef{subsec:1var_cycl_def}}

\NotationEntry{f_{\calGC,N}(\bk),\ f_\calGC(\bk)}
{Specialization at $x=\frac 12$ for odd moduli and the corresponding family}
  {\NotationRef{subsec:1var_cycl_def}}

\NotationEntry{f_\calGA(\bk)}
{Class of $f_\calGC(\bk)$ modulo multiples of $f_\calGC(2)$}
  {\NotationRef{subsec:1var_cycl_kz}}

\NotationEntry{f_\calGS^{\sh}(\bk),\ f_\calGS(\bk)}
{Symmetric sum defined using shuffle regularization and its image modulo $\widetilde{\calM}^{(2)}_+\calZ_\calG^\xi$}
  {\NotationRef{subsec:1var_cycl_kz}}

\NotationEntry{\zeta_{\sgn,\calGC,N}(k),\ \zeta_{\sgn,\calGC}(k)}
{Cyclotomic sum with sign $(-1)^m$ at the lattice point $\frac mN+n$ and the corresponding family}
  {\NotationRef{subsec:1var_cycl_relations}}

\NotationEntry{\varpi}
  {$(N\pi)_N$}
  {\NotationRef{subsec:1var_cycl_relations}}

\NotationEntry{\zeta_\calGC(k|x),\ \chi_\calGC^\vee(\bk|x)}
{Shifted cyclotomic sum of depth $1$ and the sum on the dual side for $\chi$}
  {\NotationRef{subsec:1var_cycl_kawashima}}

\NotationEntry{Z_\calGC(k),\ Z_{\od,\calGC}(k)}
{Negatives of the coefficients of $z^{k-1}$ in $\psi_\calGC(1-z)$ and $\psi_\calGC\left(\frac 12-z\right)$, respectively}
  {\NotationRef{subsec:1var_cycl_sum}}

\NotationEntry{c_N,\ \psi_{\calGC,N}^{(0)}(z),\ \psi_{\calGC,N}^{(1)}(z)}
{Correction coefficient $Z_{\calGC,N}(3)/\zeta_{\calGC,N}(2)$ and the functions corrected at the two expansion points $1$ and $\frac12$, respectively}
  {\NotationRef{subsec:1var_cycl_sum}}

\NotationEntry{\widetilde Z_\calGC(k),\ \widetilde Z_{\od,\calGC}(k)}
{Negatives of the coefficients of $z^{k-1}$ in $\psi_\calGC^{(0)}(-z),\psi_\calGC^{(1)}(-z)$, respectively}
  {\NotationRef{subsec:1var_cycl_sum}}

\NotationEntry{Z_\calGA(k),\ Z_{\od,\calGA}(k),\ Z_\calGA^{(2)}(k)}
{Images of the two corrected values in the quotient space and their sum}
  {\NotationRef{subsec:1var_cycl_aoki-ohno}, \NotationRef{subsec:1var_cycl_sum}}

\NotationEntry{\zeta_{\sgn,\calGA}(k)}
{Image of $\zeta_{\sgn,\calGC}(k)$ in the quotient space}
  {\NotationRef{subsec:cycl_special_value}}

\NotationEntry{F_f(v),\ R_\xi(v,w),\ R_\lambda(v,w),\ R_\chi(v,w)}
{Generating function of $f_\calGC(\{1\}^n)$ and auxiliary functions of two variables used in the special value formulas}
  {\NotationRef{subsec:cycl_special_value}}

\NotationGroup{Regularization of multiple zeta values and multiple Eisenstein series}

\NotationEntry{\zeta(\bk),\ \zeta_N(\bk)}
{Multiple zeta value and the finite sum with largest summation index less than $N$}
  {\NotationRef{subsec:intro_eisen}, \NotationRef{subsec:1var_def}}

\NotationEntry{G(\bk),\ G^\diamondsuit(\overleftarrow{\bk})}
{Multiple Eisenstein series for indices of maximal height and its extension via the Drop1 operator}
  {\NotationRef{sec:introduction}, \NotationRef{subsec:intro_eisen}}

\NotationEntry{\zeta_\calG(k|x),\ \widehat{\zeta}_\calG(k|x)}
{Sums of $(\omega+x)^{-k}$ over the nonnegative part of $\ZZ(\tau)$ and over the entire lattice}
  {\NotationRef{subsec:eisen_relations}, \NotationRef{subsec:cycl_isom}}

\NotationEntry{\zeta^*(\bk;t;T),\ \zeta^*(\bk;T)}
{Harmonic regularization polynomial of a shifted multiple zeta value and its value at $t=0$}
  {\NotationRef{subsec:def_zeta}}

\NotationEntry{\zeta(\bk;t),\ \zeta(\bk)}
{$\zeta^*(\bk;t;0)$ and $\zeta^*(\bk;0)$}
  {\NotationRef{subsec:def_zeta}}

\NotationEntry{\widehat{\zeta}^*(\bk;t;T),\ \widehat{\zeta}(\bk;t)}
{Regularized multitangent function and its value at $T=0$}
  {\NotationRef{subsec:def_zeta}}

\NotationEntry{\widehat{\zeta}^{\pm}(\bk;t)}
  {$\widehat{\zeta}^*(\bk;t;\pm\pi i)$}
  {\NotationRef{subsec:def_zeta}}

\NotationEntry{\zeta_\calG(\bk;t),\ \zeta_\calG^\natural(\bk;t)}
{Multiple Eisenstein series for admissible indices, defined using $\widehat\zeta^-$ and $\widehat\zeta$, respectively}
  {\NotationRef{subsec:def_zeta}}

\NotationEntry{\zeta_\calG^+(\bk;t)}
{Multiple Eisenstein series for arbitrary indices, defined using $\widehat\zeta^+$}
  {\NotationRef{subsec:def_zeta}}

\NotationEntry{\chi^+_{M,N}(\bk|x;t),\ \lambda_{M,N}^+(\bk|x;t)}
{Sums defining $\chi^+$ and $\lambda^+$, restricted to the interval with endpoints $M$ and $N$}
  {\NotationRef{subsec:def_zeta}}

\NotationEntry{\zeta_\calG^*(\bk;t),\ \zeta_{\calG,n}^*(\bk)}
{Harmonic regularization of multiple Eisenstein series and its coefficient of $t^n$}
  {\NotationRef{subsec:zeta_g_reg_kxy}}

\NotationEntry{\zeta_\calG^{\sh}(w)}
{Shuffle regularization of multiple Eisenstein series used in this paper}
  {\NotationRef{subsec:zeta_g_reg_kxy}}

\NotationEntry{\zeta_\calG^\star(\bk),\ \zeta_\calG^{\star,\sh}(\bk)}
{$\zeta_\calG(\bk^\star)$ and its regularization using the circled harmonic product $\circledast$}
  {\NotationRef{subsec:1var_reg_kxy}}

\NotationEntry{\zeta_\calGK(\bk;u,v),\ \zeta_\calGK^\star(\bk;u,v)}
{Sum defined using $\zeta_\calG^+$ and its star version, and the star version of this sum}
  {\NotationRef{subsec:zeta_g_reg_kxy}}

\NotationEntry{\zeta_\calG^{\natural,\star}(\bk),\ \zeta_\calG^{\natural,\sharp}(\bk)}
{Values of $\zeta_\calG^\natural$ at $\bk^\star,\bk^\sharp$, respectively}
  {\NotationRef{subsec:zeta_g_relations}}

\NotationEntry{\zeta^{\sh}(w),\ \zeta_n^{\sh}(\bk)}
{Shuffle regularization of multiple zeta values and the value obtained by prefixing $n$ copies of $X$ to the word}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{\zeta_n^*(\bk;T),\ \zeta_n^*(\bk)}
{Coefficient of $t^n$ in $\zeta^*(\bk;t;T)$ and its value at $T=0$}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationGroup{Multiple $q$-zeta values, the coproduct, and Fourier expansions}

\NotationEntry{\zeta_{\calQ,N}^\diamondsuit(\bk),\ \zeta_\calQ^\diamondsuit(\bk)}
{$q$-analogue of the finite sum over $\ZZ_{1-N}$ and the corresponding family}
  {\NotationRef{subsec:drop1}}

\NotationEntry{\zeta_\calQ(\bk),\ \zeta_\calQ^+(\bk)}
{Multiple $q$-zeta values with numerators $q^{n_i(k_i-1)},q^{n_i}$, respectively}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{\zeta_{\calQ,N}^\pm(\bk),\ \zeta_{\calQ,N}(\bk)}
{Versions with summation indices less than $N$, with $\zeta_{\calQ,N}=\zeta_{\calQ,N}^-$}
  {\NotationRef{subsec:zeta_g_fourier}, \NotationRef{subsec:diff}}

\NotationEntry{\genfrac{\{}{\}}{0pt}{}{k}{j},\ P_k(X),\ P_k^\pm(X)}
{Stirling numbers of the second kind and associated polynomials, with $P_k^-(X)=P_k(X),\ P_k^+(X)=(-1)^kP_k(-X)$}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{\zeta_\calGQ(\bk),\ \zeta_\calGQ^+(\bk)}
{Multiple $q$-zeta values obtained by replacing successive powers of $X,Y$ by the corresponding polynomials and multiplying by $(-2\pi i)^{\wt(\bk)}$}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{\zeta_{\calGQ,N}^\pm(\bk),\ \zeta_{\calG,N}^\pm(\bk)}
{Transformed finite $q$-sums and lattice sums with the coefficient of $\tau$ restricted to values less than $N$}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{I(a_0;a_1,\dots,a_N;a_{N+1}),\ \widehat{\calI}}
{Formal iterated integrals and the algebra they generate}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{\widehat{\calI}^1,\ \Delta}
{Quotient algebra modulo $I(0;0;1)$ and Goncharov's coproduct}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{\nabla,\ f\circledast g}
{Multiplication in the target algebra and the convolution defined using the coproduct, $\nabla\circ(f\otimes g)\circ\Delta$}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{[w]\Phi,\ \Phi_f(X,Y)}
{Coefficient of the word $w$ in $\Phi$, and the generating function with coefficient $f(w)$ for the empty word $w=1$ and for words beginning with $Y$}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{\Phi_\KZ(X,Y),\ \Phi_\corr(Y)}
{KZ associator and correction factor for harmonic regularization}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{\widehat{\Phi}^{\pm}(X,Y;t),\ \Phi_{\calGQ,N}^{\pm}(X,Y)}
{Noncommutative generating functions of $\widehat{\zeta}^{\pm}(\cdot;t)$ and $\zeta_{\calGQ,N}^\pm$}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{\zeta_\calGQ^{\sh}(w),\ \Phi_\calGQ^{\sh}(X,Y)}
{Shuffle regularization of $\zeta_\calGQ$ and its noncommutative generating function}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationEntry{\partial_u\Phi\quad(u\in\frakH)}
{Operator defined by $[w]\partial_u\Phi=[w\sh u]\Phi$}
  {\NotationRef{subsec:zeta_g_fourier}}

\NotationGroup{Differentiation, derivations, and motivic multiple zeta values}

\NotationEntry{D}
{$2\pi i\frac{d}{d\tau}$, the induced derivation on the symmetric quotient, and its transport to the cyclotomic quotient}
  {\NotationRef{subsec:drop1}, \NotationRef{subsec:gc_diff}}

\NotationEntry{\delta_2}
{On an index of maximal height, remove the last component if it is $2$
and return $0$ otherwise. This defines a derivation on $\calZ_\calG$.}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{[w_1,w_2],\ \ad_{w_1}w_2,\ (\ad D_1)D_2}
{Commutator and adjoint actions, with products of operators denoting composition}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{d_f,\ \overline d_f}
{Derivations with values $([X,f],0)$ and $(0,[f,Y])$, respectively, on the pair $X,Y$}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\frakd_f(\Phi)}
  {$f\Phi+d_f(\Phi)=\overline d_f(\Phi)+\Phi f$}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\{f,g\}}
{Ihara bracket $[f,g]+d_f(g)-d_g(f)$}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\Phi\circ\Psi}
{Product $\Psi(X,\Phi Y\Phi^{-1})\Phi$ describing the Ihara action}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\calH,\ \calH_k,\ \zeta^\frakm(w)}
{Algebra of motivic multiple zeta values, its weight-$k$ part, and shuffle-regularized values}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\per,\ \LL^\frakm,\ \calH_{\LL}}
{Period map, element of weight $1$ with period $2\pi i$, and the algebra obtained by adjoining it to $\calH$}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\per^-}
{Map that multiplies a motivic coefficient of weight $l$ by $(-1)^l$ and then takes its period}
  {\NotationRef{subsec:kz}}

\NotationEntry{\phi_f,\ f_2,\ f_3,\ f_5,\dots}
{Isomorphism giving the $f$-alphabet representation, the polynomial variable $f_2$, and letters of odd weight}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\{f_3,f_5,\dots\}^{\times},\ |u|}
{Set of words in letters of odd weight and the weight of the word $u$}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\partial_s\quad(s=3,5,\dots)}
{Derivation that removes the first letter of a word if it is $f_s$ and gives $0$ otherwise, and the induced derivations}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\partial_u\quad(u=f_{s_1}\cdots f_{s_r})}
{$\partial_{s_r}\cdots\partial_{s_1}$, with the identity map for the empty word}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\rel(u)}
{Coefficient of $\per(\partial_u a)$ in the expansion of the signed complex conjugate of a period}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\Phi_\KZ^\frakm(X,Y),\ \sigma_s}
{Motivic KZ associator and the result of applying $\partial_s$ to its weight-$s$ part for odd $s\geq3$}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\sigma_2,\ \sigma_{s,0},\ \sigma_{s,j+1}}
  {$XY+YX,\ \sigma_s,\ \{\sigma_{s,j},\sigma_2\}$}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{d_2,\ d_s,\ d_{s,j}}
{Abbreviations for $d_{\sigma_2},d_{\sigma_s},d_{\sigma_{s,j}}$, and similarly for $\overline d,\frakd$}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\partial_{s,j}}
{$(\ad\delta_2)^j\partial_s$, a derivation lowering the weight by $s+2j$}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\calZ_\calG^\frakm}
{Algebra of motivic multiple Eisenstein series for indices of maximal height}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\Phi_\calGQ^\frakm(X,Y),\ \Phi_\calG^\frakm(X,Y)}
{Motivic series corresponding to $\Phi_\calGQ^{\sh}(X,Y)$ and $\Phi_\calG^{\sh}(X,Y)$}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\frakl,\ \frakl_m,\ r_m}
{Lie algebra generated by the $\partial_{s,j}$, its homogeneous component lowering the weight by $m$, and the dimension of that component}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\theta_{m,i},\ x_{m,i}}
{Basis of $\frakl_m$ and elements satisfying $\theta_{m,i}(x_{m,h})=\delta_{i,h}$}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\calZ_\calG^{(m)}}
{Elements annihilated by $\frakl_n$ for all $n>m$}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{D_f}
{Map on $\frakH^1$ for which the coefficient of $\bl$ in the image of $\bk$ is $[\bk Y]\overline d_f(\bl Y)$}
  {\NotationRef{subsec:gc_diff}}

\NotationEntry{D_2,\ D_s,\ D_{s,j},\ D_u}
{$D_{\sigma_2},D_{\sigma_s},D_{\sigma_{s,j}}$ and, for $u=f_{s_1}\cdots f_{s_r}$, the composition $D_{s_r}\cdots D_{s_1}$}
  {\NotationRef{subsec:gc_diff}, \NotationRef{subsec:kz}}

\NotationGroup{Cyclotomic multiple Eisenstein series and their symmetric analogues}

\NotationEntry{\zeta^-_{-\infty,n}(\bk;t)}
{Signed value of the harmonic regularization of the reversed index with shift $-n-t$ and regularization parameter $T=\pi i$}
  {\NotationRef{subsec:cycl_def}}

\NotationEntry{\zeta^-_{\calG,\Omega}(\bk)}
{Lattice sum with upper endpoint $\Omega$ regularized using $\widehat{\zeta}^-$ and $\zeta^-_{-\infty,n}$}
  {\NotationRef{subsec:cycl_def}}

\NotationEntry{\zeta_{\calGC,N}(\bk),\ \zeta_\calGC(\bk)}
{Limit of $\zeta^-_{\calG,N\tau-1}$ as $\tau\to\frac 1N$ and the corresponding family (cyclotomic multiple Eisenstein series)}
  {\NotationRef{subsec:cycl_def}}

\NotationEntry{\zeta_\calGA(\bk)}
{Class of $\zeta_\calGC(\bk)$ modulo multiples of $\zeta_\calGC(1)$}
  {\NotationRef{subsec:cycl_def}}

\NotationEntry{\zeta_\calRS(\bk)}
{Refined symmetric multiple zeta value $\zeta_{\calGC,1}(\bk)$}
  {\NotationRef{subsec:cycl_def}}

\NotationEntry{\zeta_\calGC^\star(\bk),\ \zeta_\calGA^\star(\bk)}
{Values of $\zeta_\calGC,\zeta_\calGA$ at $\bk^\star$}
  {\NotationRef{subsec:gc_duality}}

\NotationEntry{\CT}
{Constant term of a quasimodular form and the specialization $\calZ_{\calGRS}\to\calZ[\pi i]$}
  {\NotationRef{subsec:gc_sym}, \NotationRef{subsec:gc_diff}}

\NotationEntry{\Phi_\calG^*(X,Y),\ \Phi_\calG^{\sh}(X,Y)}
{Noncommutative generating functions of the harmonic and shuffle regularizations of multiple Eisenstein series}
  {\NotationRef{subsec:gc_sym}}

\NotationEntry{\Phi^*(X,Y)}
{$\Phi_\KZ(X,Y)\Phi_\corr(Y)$, corresponding to the harmonic regularization of multiple zeta values}
  {\NotationRef{subsec:gc_sym}}

\NotationEntry{\zeta_\calG^\flat(\bk)}
{Coefficient of $X^{k_r-1}Y\cdots X^{k_1-1}Y$ in $\frac{e^{2\pi iY}-1}{2\pi iY}\Phi_\calG^*(-X,-Y)^{-1}$}
  {\NotationRef{subsec:gc_sym}}

\NotationEntry{\zeta_\calGRS(\bk),\ \zeta_\calGS(\bk)}
{Symmetric analogue defined using $\zeta_\calG^*$ and $\zeta_\calG^\flat$, and its image modulo $\pi i$}
  {\NotationRef{subsec:gc_sym}}

\NotationEntry{\zeta_\calS^*(\bk),\ \zeta_\calS(\bk)}
{Symmetric sum defined using harmonic regularization, and the symmetric multiple zeta value}
  {\NotationRef{subsec:gc_sym}}

\NotationEntry{\zeta_{\calG,n}^\flat(\bk),\ \zeta_\calG^\flat(\bk;t)}
{Coefficient of $t^n$ in the shift of $\zeta_\calG^\flat$ and the generating function of these coefficients}
  {\NotationRef{subsec:gc_sym}}

\NotationEntry{\widehat{\zeta}_\calG^\flat(\bk;t),\ \widehat{\Phi}_\calG^\flat(X,Y;t)}
{Formal Laurent series for the bilateral sum formed from $\zeta_\calG^\flat$ and $\zeta_\calG^*$, and its noncommutative generating function}
  {\NotationRef{subsec:gc_sym}, \NotationRef{subsec:gc_duality}}

\NotationEntry{\widehat{\Psi}_\calG^\flat(X,Y;t)}
{Series defined by $\widehat{\Phi}_\calG^\flat=1+Y\widehat{\Psi}_\calG^\flat$}
  {\NotationRef{subsec:gc_duality}}

\NotationEntry{\Phi_X,\ \Phi_Y}
{Series obtained from $\Phi$ by retaining the terms ending in $X$ or those beginning with $Y$, respectively, and adding $1$}
  {\NotationRef{subsec:gc_sym}}

\NotationEntry{\kappa,\ \overline{\kappa}}
{Index-preserving isomorphisms $\calZ_\calGRS\simeq\calZ_\calGC$ and $\calZ_\calGS\simeq\calZ_\calGA$}
  {\NotationRef{subsec:gc_sym}}

\NotationEntry{\Phi_\calGRS(X,Y)}
{Noncommutative generating function in which the coefficient of the word $w$ is $\zeta_\calGRS(Yw)$}
  {\NotationRef{subsec:gc_duality}}

\NotationEntry{\Phi_{\corr,\calG}(X)}
{Correction factor with $\zeta_\calG^*(\{1\}^m)$ as the coefficient of $X^m$}
  {\NotationRef{subsec:gc_duality}}

\NotationEntry{\Psi_\KZ(X,Y)}
{Conjugate of $\frac{1-e^{-2\pi iY}}{2\pi i}$ by $\Phi_\KZ(X,Y)$}
  {\NotationRef{subsec:gc_fourier}}

\NotationEntry{\Psi_{\calGC,N}(X,Y)}
{Series constructed from $\Psi_\KZ$ with coefficient $\zeta_{\calGC,N}(w)$ at $wY$ for $w\in\frakH^1$}
  {\NotationRef{subsec:gc_fourier}}

\NotationEntry{\Psi_\KZ^\frakm(X,Y),\ \Psi_{\calGC,N}^\frakm(X,Y)}
{Series obtained by replacing the KZ associator by the motivic KZ associator}
  {\NotationRef{subsec:gc_fourier}}

\NotationEntry{\zeta_{\calGC,N}^\frakm(w)}
  {$[wY]\Psi_{\calGC,N}^\frakm(X,Y)$}
  {\NotationRef{subsec:gc_fourier}}

\NotationGroup{Finite $q$-sums, extension to the real line, and the variation formula}

\NotationEntry{\eta_N,\ [n]_q,\ \bN}
  {$e^{\frac{2\pi i}{N}},\ \frac{1-q^n}{1-q},\ (N)_N$}
  {\NotationRef{subsec:intro_analogues}, \NotationRef{subsec:cycl_q}}

\NotationEntry{\zeta_{\calQC,N}(\bk),\ \zeta_{\calGQC,N}(\bk)}
{Values of $\zeta_{\calQ,N}$ and $\zeta_{\calGQ,N}$ at $q=\eta_N$}
  {\NotationRef{subsec:gc_fourier}}

\NotationEntry{\zeta_{\calGQ,N}(\bk)}
{Abbreviation for $\zeta_{\calGQ,N}^-(\bk)$}
  {\NotationRef{subsec:gc_fourier}}

\NotationEntry{\zeta_\calQC(\bk),\ \zeta_\calGQC(\bk)}
{Families formed from $\zeta_{\calQC,N}$ and $\zeta_{\calGQC,N}$ as $N$ varies}
  {\NotationRef{subsec:gc_fourier}}

\NotationEntry{\Phi_{\calGQC,N}(X,Y)}
{Noncommutative generating function of $\zeta_{\calGQC,N}$}
  {\NotationRef{subsec:gc_fourier}}

\NotationEntry{\zeta_{\calQC,N}(\bk;b),\ \zeta_{\calGQC,N}(\bk;b)}
{Values at $q=\eta_N^b$ for relatively prime $b$ and $N$}
  {\NotationRef{subsec:cycl_q}}

\NotationEntry{[\zeta_\calQC(\bk)],\ \zeta_\calQA(\bk)}
{Element of the associated graded algebra for the weight filtration and its image modulo $[\zeta_\calQC(1)]$}
  {\NotationRef{subsec:gc_fourier}, \NotationRef{subsec:cycl_q}}

\NotationEntry{\zeta_\calA(\bk)}
{Finite multiple zeta value represented by the family of multiple sums with all summation indices less than the prime $p$, each sum taken modulo $p$}
  {\NotationRef{subsec:cycl_q}}

\NotationEntry{\zeta_\calGC^\ext(\bk)\left(\frac aN\right)}
{For a reduced fraction $\frac aN$, the limit normalized by weight, taken using $b$ such that $ab\equiv1\bmod N$}
  {\NotationRef{subsec:cycl_q}}

\NotationEntry{\{x\},\ \fr_n(x)}
{Fractional part of $x$ and right-hand limit of $\{nx\}$, with $\fr_n(x)=1$ when $nx\in\ZZ,\ n<0$}
  {\NotationRef{subsec:1var_relations}, \NotationRef{subsec:cycl_q}}

\NotationEntry{\prec_x}
{Order on the nonzero integers obtained by comparing the pairs $(\fr_n(x),n)$ lexicographically, with $0$ and $0'$ adjoined as the least and greatest elements, respectively}
  {\NotationRef{subsec:cycl_q}}

\NotationEntry{\zeta_{\calGC,M}^\ext(\bk)(x)}
{Sum in the order $\prec_x$ truncated to $0<|n|\leq M$}
  {\NotationRef{subsec:cycl_q}}

\NotationEntry{\zeta_\calGC^\ext(\bk)(x)}
{Right-continuous function of period $1$ obtained as the uniform limit of the preceding sums, with value $N^{-\wt(\bk)}\zeta_{\calGC,N}(\bk)$ at $x=\frac 1N$}
  {\NotationRef{subsec:cycl_q}}

\NotationEntry{\zeta_\calGC^\ext(w)(x-),\ \zeta_\calGC^\jump(w)(x)}
{Left-hand limit and jump at $x$, the latter being the value there minus the left-hand limit}
  {\NotationRef{subsec:kz}}

\NotationEntry{\Psi_{\calGC,N}^\frakm(X,Y;b),\ \zeta_{\calGC,N}^\frakm(w;b)}
{Motivic series with $\eta_N$ replaced by $\eta_N^b$ and its coefficient of $wY$}
  {\NotationRef{subsec:kz}}

\NotationEntry{\varphi_N(t)}
  {$\frac 1N\widehat{\zeta}^-\left(1;\frac tN\right)=\frac{2\pi i}{N(e^{2\pi it/N}-1)}$}
  {\NotationRef{subsec:variation}}

\NotationEntry{\Psi_{N,M}^\com(x_0,\dots,x_r)}
{Function of commuting variables used in the reciprocity formula, with values $0,1$ for $r=0,1$, respectively}
  {\NotationRef{subsec:variation}}

\NotationEntry{\psi_{N,M}^\rec(w),\ \Psi_{N,M}^\rec(X,Y)}
{Coefficient extracted from $\Psi_{N,M}^\com$ for the word $w$ and the corresponding noncommutative generating function}
  {\NotationRef{subsec:variation}}

\NotationGroup{Generating functions for interpolation and sum formulas}

\NotationEntry{\zeta^t(\bk),\ \xi_{\calE,\Omega}^{\diamondsuit,t}(\bk|x)}
{Interpolated values obtained by applying $S^t$ to $\bk$, with $t=0,1$ giving the ordinary and star versions, respectively}
  {\NotationRef{subsec:intro_hypergeometric}, \NotationRef{subsec:ellip_t-ohno-zagier}}

\NotationEntry{\Phi_{\calE,\Omega}^{\diamondsuit,t}(u,v,w|x)}
{Interpolated Ohno--Zagier-type generating function for elliptic diamond series}
  {\NotationRef{subsec:ellip_t-ohno-zagier}}

\NotationEntry{W(s,t,u,v,w)}
{Generating function used in the elliptic analogue of Bailey's transformation, with values in a noncommutative algebra}
  {\NotationRef{subsec:ellip_bailey}}

\NotationEntry{\xi_\calG^t(\bk|x,y),\ \Phi_{\calG,0}^t(u,v,w|x,y)}
{Interpolated values in two variables and generating function for the sums over nonempty admissible indices of fixed weight, depth, and height}
  {\NotationRef{subsec:eisen_t-ohno-zagier}}

\NotationEntry{\Phi_\calEC^t(u,v,w|x,y),\ \Phi_{\calEC,0}^t(u,v,w|x,y)}
{Generating functions of $\xi_\calEC^t$ over all indices and over nonempty admissible indices}
  {\NotationRef{subsec:cycl_t-ohno-zagier}}

\NotationEntry{\Phi_\calGC^t(u,v,w|x,y),\ \Phi_{\calGC,0}^t(u,v,w|x,y)}
{Corresponding generating functions of $\xi_\calGC^t$}
  {\NotationRef{subsec:cycl_t-ohno-zagier}}

\NotationEntry{\Phi_\calGRS^t(u,v,w|x,y),\ \Phi_{\calGRS,0}^t(u,v,w|x,y)}
{Corresponding generating functions of $\xi_\calGRS^t$}
  {\NotationRef{subsec:sym_t-ohno-zagier}}

\NotationEntry{\Psi_\calEC(u,v|x,y),\ \Psi_\calEC(u,v,w|x,y)}
{Generating functions for the sums of $\xi_\calEC$ over $I(k,r)$ and $I_i(k,r)$}
  {\NotationRef{subsec:cycl_sum}}

\NotationEntry{\Psi_\calGC(u,v|x,y),\ \Psi_\calGC(u,v,w|x,y)}
{Two generating functions used in the sum formulas for $\xi_\calGC$}
  {\NotationRef{subsec:cycl_sum}}

\NotationEntry{\Psi_\calGRS(u,v|x,y),\ \Psi_\calGRS(u,v,w|x,y)}
{Two generating functions used in the sum formulas for $\xi_\calGRS$}
  {\NotationRef{subsec:sym_sum}}

\NotationEntry{\Phi_{\calG,f,0}^t(u,v,w|x),\ \Phi_{\calG,f,0}^t(u,v,w)}
{Generating function for the interpolated one-variable values of $f=\xi,\lambda$ and the specialization of this function at $x=1/2$}
  {\NotationRef{subsec:1var_t-ohno-zagier}}

\NotationEntry{\Phi_{\calG,0}^{\diamondsuit,t}(u,v,w)}
{Generating function of $\zeta_\calG^{\diamondsuit,t}$ over nonempty admissible indices}
  {\NotationRef{subsec:1var_t-ohno-zagier}}

\NotationEntry{\Phi_{\calGC,f}^t(u,v,w|x),\ \Phi_{\calGC,f,0}^t(u,v,w|x)}
{Generating functions of $f_\calGC^t$ over all indices and over nonempty admissible indices}
  {\NotationRef{subsec:1var_cycl_t-ohno-zagier}}

\NotationEntry{\Psi_{\calGC,f}(u,v|x),\ \Psi_{\calGC,f}(u,v,w|x)}
{Two generating functions used in the sum formulas for $f_\calGC$}
  {\NotationRef{subsec:1var_cycl_sum}}

\NotationEntry{\zeta_\calG^t(\bk),\ \Phi_{\calG,0}^t(u,v,w)}
{Interpolated multiple Eisenstein series and their generating function over nonempty admissible indices}
  {\NotationRef{subsec:zeta_g_relations}}

\NotationEntry{\zeta_\calGC^t(\bk),\ \zeta_\calGA^t(\bk)}
{Interpolated cyclotomic multiple Eisenstein series and their images in the quotient}
  {\NotationRef{subsec:gc_relations}}

\NotationEntry{\Phi_\calGC^t(u,v,w),\ \Phi_{\calGC,0}^t(u,v,w)}
{Generating functions of $\zeta_\calGC^t$ over all indices and over nonempty admissible indices}
  {\NotationRef{subsec:gc_relations}}

\NotationEntry{\Psi_\calGC(u,v),\ \Psi_\calGC(u,v,w)}
{Generating functions for the sums of $\zeta_\calGC$ over $I(k,r)$ and $I_i(k,r)$}
  {\NotationRef{subsec:gc_relations}}

\NotationGroup{Modular forms and spaces generated by values of depth $1$}

\NotationEntry{\Delta(\tau),\ E_{2k}(\tau)}
{Ramanujan's delta function and the Eisenstein series normalized to have constant term $1$}
  {\NotationRef{subsec:cycl_isom}}

\NotationEntry{D_\calEC,\ D_\calG}
{$\big((2\pi N)^{12}\Delta(N\tau)\big)_N$ and $(2\pi)^{12}\Delta(\tau)$}
  {\NotationRef{subsec:cycl_isom}, \NotationRef{subsec:1var_alg}}

\NotationEntry{\calM_k,\ \calM_k^{(2)}}
{Spaces spanned by monomials of weight $k$ in $\zeta_\calG(4),\zeta_\calG(6)$ and in $\xi_\calG(2),\xi_\calG(4)$, respectively}
  {\NotationRef{subsec:1var_relations}}

\NotationEntry{\widetilde{\calM},\ \widetilde{\calM}^{(2)}}
{Algebras of quasimodular forms of levels $1,2$, respectively}
  {\NotationRef{subsec:1var_regularization}, \NotationRef{subsec:zeta_g_relations}}

\NotationEntry{\widetilde{\calM}_+,\ \calM_+^{(2)},\ \widetilde{\calM}_+^{(2)}}
{Positive-weight parts of the respective algebras}
  {\NotationRef{subsec:1var_regularization}, \NotationRef{subsec:gc_sym}}

\NotationEntry{\calR_{\calG,k},\ \calR_{\calG,k}^{(2)}}
{Weight-$k$ spaces spanned by products of depth-$1$ values of $\zeta_\calG$ alone or with those of $\xi_\calG$}
  {\NotationRef{subsec:1var_relations}}

\NotationEntry{\calR_{\calGC,k},\ \calR_{\calGC,k}^{(2)}}
{Weight-$k$ spaces spanned by products of depth-$1$ values of $\zeta_\calGC^\diamondsuit$ alone or with those of $\widetilde\zeta_\calGC^\diamondsuit$}
  {\NotationRef{subsec:1var_relations}}

\NotationEntry{\calR_{\sgn,\calGC,k}}
{Weight-$k$ space spanned by products of $\varpi^2$ and values of $\zeta_{\sgn,\calGC}$ of odd weight at least $3$}
  {\NotationRef{subsec:1var_cycl_relations}}

\NotationEntry{\calR_\calG,\ \widehat{\calR}_\calG,\ \widehat{\calR}_\calG^+}
{Algebra generated by depth-$1$ values of $\zeta_\calG$, and the algebras generated by the respective depth-$1$ values of $\zeta_\calG$ and $\zeta_\calG^+$ together with all their iterated $D$-derivatives}
  {\NotationRef{subsec:zeta_g_special_values}}

\NotationGroup{Spaces spanned by values, quotients, and depth filtrations}

\NotationEntry{\calZ_k^{x,y},\ \calZ_k^{\diamondsuit,x}}
{Spaces spanned by the weight-$k$ values of $\xi(\bk|x,y),\xi^\diamondsuit(\bk|x)$, respectively}
  {\NotationRef{subsec:eisen_isom}}

\NotationEntry{\calZ_{\calG,k}^{x,y},\ \calZ_{\calG,k}^{\diamondsuit,x}}
{Spaces of weight-$k$ values of $\xi_\calG(\bk|x,y),\xi_\calG^\diamondsuit(\bk|x)$, respectively}
  {\NotationRef{subsec:eisen_isom}}

\NotationEntry{\calZ_{\calE,k}^{\diamondsuit,x}}
{Space spanned by elliptic diamond series of weight $k$}
  {\NotationRef{subsec:ellip_diamond}}

\NotationEntry{\calZ_\calG^{x,y},\ \calZ_\calG^{\diamondsuit,x},\ \calZ_\calE^{\diamondsuit,x}}
{Formal direct sums of the corresponding weight spaces}
  {\NotationRef{subsec:eisen_isom}, \NotationRef{subsec:ellip_diamond}}

\NotationEntry{\calZ_{\calEC,k}^{x,y},\ \calZ_{\calGC,k}^{x,y},\ \calZ_{\calGRS,k}^{x,y},\ \calZ_{\calRS,k}^{x,y}}
{Weight-$k$ spaces of the two-variable cyclotomic and symmetric analogues}
  {\NotationRef{subsec:cycl_isom}}

\NotationEntry{\calZ_\calEC^{x,y,\alg},\ \calZ_\calGC^{x,y,\alg},\ \calZ_\calGRS^{x,y,\alg},\ \calZ_\calRS^{x,y,\alg}}
{Graded algebras generated by the respective direct sums}
  {\NotationRef{subsec:cycl_isom}}

\NotationEntry{\calZ_k^{f,x},\ \calZ_{\calG,k}^{f,x},\ \calZ_{\calG,k}^f}
{One-variable spaces for $f,f_\calG$ and the specialization of the latter}
  {\NotationRef{subsec:drop1}}

\NotationEntry{\calZ_k^\diamondsuit,\ \calZ_{\calG,k}^\diamondsuit,\ \calZ_{\calGC,k}^\diamondsuit,\ \calZ_{\calGA,k}^\diamondsuit}
{Spaces for $\zeta^\diamondsuit$, its Eisenstein and cyclotomic analogues, and the quotient on the cyclotomic side}
  {\NotationRef{subsec:1var_aoki-ohno}, \NotationRef{subsec:drop1}, \NotationRef{subsec:1var_alg}}

\NotationEntry{\calZ_{\calQ,<k}^\diamondsuit}
{Space spanned by the values of $\zeta_\calQ^\diamondsuit$ at admissible indices of weight less than $k$}
  {\NotationRef{subsec:drop1}}

\NotationEntry{\calZ_{\rot,\calG,k},\ \calZ_{\rod,\calG,k},\ \calZ_{\rod,\calG,k}^{\max}}
{Spaces for $\xi_{\rot,\calG},\xi_{\rod,\calG}$ and the part of the latter corresponding to indices of maximal height}
  {\NotationRef{subsec:1var_alg}}

\NotationEntry{\calZ_{\alt,k}^{\lambda,x},\ \calZ_{\alt,\calG,k}^{\lambda,x},\ \calZ_{\alt,k}^\lambda,\ \calZ_{\alt,\calG,k}^\lambda}
{Spaces for $\lambda_\alt$ and its Eisenstein analogue, and their specializations}
  {\NotationRef{subsec:1var_alg}}

\NotationEntry{\calZ_{\calGC,k}^{f,x},\ \calZ_{\calGC,k}^f,\ \calZ_{\calGA,k}^f}
{Weight-$k$ spaces for $f_\calGC(\bk|x)$ and $f_\calGC(\bk)$, and the quotient of the latter modulo multiples of $f_\calGC(2)$}
  {\NotationRef{subsec:1var_cycl_kz}}

\NotationEntry{\calZ_{\calGS}^{f,\sh},\ \calZ_{\calGS}^f}
{Space spanned by the values of $f_\calGS^{\sh}$ and its quotient by its intersection with $\widetilde{\calM}^{(2)}_+\calZ_\calG^\xi$}
  {\NotationRef{subsec:1var_cycl_kz}}

\NotationEntry{\calZ_{\rot,\calGC,k}^\diamondsuit,\ \calZ_{\rot,\calGC,k}^\lambda}
{Spaces spanned by the values of $\zeta_{\rot,\calGC}^\diamondsuit,\lambda_{\rot,\calGC}$, respectively}
  {\NotationRef{subsec:1var_cycl_sym_block_transform}}

\NotationEntry{\calZ_{\calG,k},\ \calZ_{\calG,k}^+,\ \calZ_{\calG,k}^\natural}
{Spaces spanned by the values of $\zeta_\calG,\zeta_\calG^+,\zeta_\calG^\natural$ of weight $k$, respectively}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\calZ_\calG,\ \calZ_\calG^+,\ \calZ_\calG^\natural}
{Direct sums of $\calZ_{\calG,k},\calZ_{\calG,k}^+,\calZ_{\calG,k}^\natural$ over the weights, respectively}
  {\NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\calZ_k,\ \calZ,\ \calZ[\pi i]}
{Space of multiple zeta values of weight $k$, the formal direct sum over all weights, and the algebra obtained by adjoining $\pi i$}
  {\NotationRef{subsec:gc_sym}}

\NotationEntry{\calZ_\calGRS,\ \calZ_\calGS}
{$\calZ_\calG\otimes_{\widetilde{\calM}}\QQ[\pi i]$ and its quotient modulo $\pi i$}
  {\NotationRef{subsec:gc_sym}}

\NotationEntry{\calZ_{\calGC,k},\ \calZ_{\calGA,k}}
{Weight-$k$ space on the cyclotomic side and its quotient modulo multiples of $\zeta_\calGC(1)$}
  {\NotationRef{subsec:cycl_def}}

\NotationEntry{\calZ_\calGC,\ \calZ_\calGA}
{Direct sums of $\calZ_{\calGC,k},\calZ_{\calGA,k}$ over the weights, respectively}
  {\NotationRef{subsec:cycl_def}}

\NotationEntry{\calZ_{\calQC,\leq k},\ \gr\calZ_\calQC}
{Space spanned by the values of $\zeta_\calQC$ of weight at most $k$ and the graded algebra associated with the weight filtration}
  {\NotationRef{subsec:gc_fourier}}

\NotationEntry{\calZ_\calQA}
{Quotient of $\gr\calZ_\calQC$ by the ideal generated by $[\zeta_\calQC(1)]$}
  {\NotationRef{subsec:cycl_q}}

\NotationEntry{\calF_d\calZ_{\calG,k}^f,\ \calF_d\calZ_{\calGC,k}^f}
{Subspaces spanned by values of depth at most $d$, the first taken over admissible indices for $f=\xi,\lambda$}
  {\NotationRef{subsec:1var_alg}, \NotationRef{subsec:1var_cycl_alg}}

\NotationEntry{\gr_d\calZ_{\calG,k},\ \gr_d\calZ_{\calGC,k}}
{Quotients of the parts of depth at most $d$ by those of depth at most $d-1$}
  {\NotationRef{subsec:zeta_g_alg}, \NotationRef{subsec:gc_alg}}

\NotationGroup{Generating functions for the dimension conjectures}

\NotationEntry{\EE(u),\ \OO(u),\ \SS(u),\ \SS_2(u)}
{Generating functions for even weights, odd weights, and cusp forms of levels $1$ and $2$ used in the dimension conjectures}
  {\NotationRef{subsec:1var_alg}}

\NotationEntry{\MM_2(u),\ \MM_2(u,v),\ \MM(u),\ \MM(u,v)}
{Generating functions for dimensions of spaces of modular forms, the first two for level $2$ and the last two for level $1$}
  {\NotationRef{subsec:1var_alg}, \NotationRef{subsec:zeta_g_alg}}

\NotationEntry{\OO_1(u),\ F(u,v)}
{$\frac{u}{1-u^2}$ and the function used in the dimension conjectures for the cyclotomic analogues}
  {\NotationRef{subsec:1var_cycl_alg}}

\end{longtable}
\endgroup

\clearpage
\renewcommand{\UrlFont}{\small\ttfamily}\def\UrlBreakPenalty{10000}\def\UrlBigBreakPenalty{10000}

\medskip
\noindent\textsc{Graduate School of Mathematics, Kyushu University,
744 Motooka, Nishi-ku, Fukuoka 819-0395, Japan}\par
\noindent\textit{Email address: }
\href{mailto:nozaki.takumi.912@s.kyushu-u.ac.jp}%
  {\nolinkurl{nozaki.takumi.912@s.kyushu-u.ac.jp}}\par

\end{document}